\documentclass[11pt]{article}
\usepackage[a4paper,left=19.5mm,right=19.5mm,top=21.5mm,bottom=20.5mm,headheight=16pt,headsep=11pt,footskip=25pt]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{textcomp}
\usepackage[ngerman,french,english]{babel}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{mathtools}
\usepackage{array}
\usepackage{graphicx}
\usepackage{newunicodechar}
\usepackage{needspace}
\usepackage{url}
\usepackage[protrusion=true,expansion=false]{microtype}
\microtypesetup{letterspace=150}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor={blue!50!black},urlcolor={blue!50!black},bookmarksnumbered=false,bookmarksopen=true,bookmarksopenlevel=0,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage[user,abspage,lastpage]{zref}
\makeatletter\g@addto@macro\UrlBreaks{\do\-}\makeatother
\input{glyphtounicode}\pdfgentounicode=1

\newunicodechar{§}{\S{}}
\usepackage{bookmark}
\usepackage{etoolbox}
\usepackage{multicol}
\definecolor{Ink}{HTML}{182D3E}
\definecolor{Sea}{HTML}{185966}
\definecolor{Ochre}{HTML}{88471F}
\definecolor{Hairline}{HTML}{A8BCC0}
\newcommand{\BookAuthor}{Hermann Minkowski}
\newcommand{\DestPrefix}{Minkowski-1910-}
\newcommand{\PdfTitle}{Hermann Minkowski, Geometrie der Zahlen, 1910. Original text with an AI translation into English}
\newcommand{\PdfSubject}{Minkowski's book on the geometry of numbers, in German and English. Generated under the coordination of Floris Alderliefste.}
\newcommand{\OrigCode}{de}
\newcommand{\OrigName}{German}
\newcommand{\OrigBabel}{ngerman}

\hypersetup{pdflinkmargin=0pt,pdftitle={\PdfTitle},pdfsubject={\PdfSubject},pdfauthor={\BookAuthor},pdfdisplaydoctitle=true,pdfstartview=FitH,linkcolor=Sea,urlcolor=Sea}
\pdftrailerid{}
\makeatletter
\newcommand{\AtKey}[1]{\Hy@raisedlink{\hypertarget{#1}{}}\zref@labelbyprops{#1}{abspage}}
\newcommand{\PageFor}[1]{\zref@extractdefault{#1}{abspage}{--}}
\newcommand{\Go}[2]{\hyperlink{#1}{\textcolor{Sea}{#2}}}
\newcommand{\Drop}[3]{\AtKey{#1}\bookmark[dest=\DestPrefix#1,level=#2]{#3}}
\newcommand{\Rule}{{\color{Hairline}\hrule height .48pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Ochre}\textls[97]{#1}}}
\newcommand{\Banner}[2]{\par\noindent\Series{#1}\par\vspace{7pt}{\huge\color{Ink}\noindent #2\par}\vspace{9pt}\Rule\vspace{12pt}}
\newcommand{\Subhead}[1]{\par\addvspace{12pt}\needspace{5\baselineskip}\noindent{\large\bfseries\color{Ink}#1}\par\nobreak\smallskip}
\newcommand{\Here}{\OrigCode}\newcommand{\Other}{en}
\newcommand{\HereName}{\OrigName}\newcommand{\OtherName}{English}
\newcommand{\EnterOriginal}{\edef\Here{\OrigCode}\def\Other{en}\let\HereName\OrigName\def\OtherName{English}\expandafter\selectlanguage\expandafter{\OrigBabel}}
\newcommand{\EnterEnglish}{\def\Here{en}\edef\Other{\OrigCode}\def\HereName{English}\let\OtherName\OrigName\selectlanguage{english}}
\newmarks\PaperMarks
\newcommand{\TopID}{\firstmarks\PaperMarks}
\newcommand{\Code}[1]{\uppercase\expandafter{#1}}
\newcommand{\LangCodes}{\ifnum\pdfstrcmp{\Here}{en}=0 \Go{\OrigCode-\Current}{\Code\OrigCode}\hskip.5em{\bfseries EN}\else{\bfseries\Code\OrigCode}\hskip.5em\Go{en-\Current}{EN}\fi}
\newcommand{\UnitName}[3]{\@namedef{U@#1@#2}{#3}}
\newcommand{\UName}[1]{\@nameuse{U@\Here @#1}}
\newcommand{\ReadHeader}{%
 \begingroup\normalfont\sffamily\footnotesize\color{Ink}\edef\Current{\TopID}%
 \vbox{\hbox to\textwidth{\Go{cover}{\bfseries \BookAuthor}\quad\HereName\enspace\textcolor{Hairline}{/}\enspace\ifx\Current\@empty\else\UName{\Current}\fi
 \hfil\Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\qquad\LangCodes}\kern4pt\Rule}\endgroup}
\newcommand{\GuideHeader}{\vbox{\hbox to\textwidth{\normalfont\sffamily\footnotesize\color{Ink}\Go{cover}{\bfseries \BookAuthor}\quad Editorial appendix\hfil
 \Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}}\kern4pt\Rule}}
\def\ps@reading{\def\@oddhead{\ReadHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\def\ps@guide{\def\@oddhead{\GuideHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\newlength{\PageCol}\newlength{\TitleCol}
\AtBeginDocument{\setlength{\TitleCol}{\dimexpr\linewidth-20mm-2\PageCol\relax}}
\newcommand{\PagePair}[1]{\makebox[\PageCol][r]{\sffamily\small\Go{\OrigCode-#1}{\PageFor{\OrigCode-#1}}}\makebox[\PageCol][r]{\sffamily\small\Go{en-#1}{\PageFor{en-#1}}}}
\newcommand{\THead}{\noindent\hbox to\linewidth{\sffamily\footnotesize\bfseries\color{Ink}\hfil\makebox[\PageCol][r]{\Code\OrigCode}\makebox[\PageCol][r]{EN}}\par\vskip 6pt\Rule}
\newcommand{\URow}[5]{\par\vfil
\noindent\hbox to\linewidth{\vtop{\hsize=19mm\raggedright\noindent\sffamily\color{Ochre}\bfseries \if\relax\detokenize{#2}\relax\else\strut#2\par\vskip 1pt\fi{\normalfont\sffamily\footnotesize\color{Ink}\strut#3\par}}%
\parbox[t]{\TitleCol}{\raggedright\Go{\OrigCode-#1}{\foreignlanguage{\OrigBabel}{\strut#4}}\par\vskip 1pt\Go{en-#1}{\itshape\strut#5\strut}}%
\hfil\PagePair{#1}}\par\vfil\Rule}
\newcommand{\SRow}[4]{\par\vfil
\noindent\hbox to\linewidth{\vtop{\hsize=19mm\raggedright\noindent\sffamily\small\color{Ink}\strut\enspace#2\par}%
\parbox[t]{\TitleCol}{\small\raggedright\Go{\OrigCode-s-#1}{\foreignlanguage{\OrigBabel}{\strut#3}}\par\Go{en-s-#1}{\itshape\strut#4\strut}}%
\hfil\PagePair{s-#1}}\par\vfil\Rule}
\newcommand{\ContentsFoot}{\vskip 12pt\par\noindent{\sffamily\small\Go{cover}{Title}\hfill\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}\hfill\thepage}\par}
\newcommand{\PaperStart}[2]{%
 \ifnum#1=1 \else\par\addvspace{24pt plus 2pt minus 3pt}\Needspace{17\baselineskip}\fi
 \marks\PaperMarks{#1}\nobreak
 \Drop{\Here-#1}{1}{#2}\nobreak
 \noindent\hbox to\linewidth{\sffamily\small\color{Ochre}\bfseries \UName{#1}\hfil
 \normalfont\small\sffamily\Go{\Other-#1}{\OtherName\enspace\PageFor{\Other-#1}\enspace\(\rightarrow\)}}\par\nobreak
 \vskip 4pt\Rule\nobreak\ignorespaces}
\newif\ifAfterTitle
\newcommand{\PartTitle}[2]{\par\nobreak\vskip 14pt{\centering\normalfont\large\color{Ink}#1\par}\nobreak
 \if\relax\detokenize{#2}\relax\else\vskip 7pt\nobreak{\centering\LARGE\color{Ink}\interlinepenalty=10000 #2\par}\nobreak\fi\vskip 7pt\nobreak\global\AfterTitletrue}
\newcommand{\Sect}[4]{\par\ifAfterTitle\global\AfterTitlefalse\nobreak\vskip 11pt\nobreak\else\addvspace{17pt plus 3pt minus 2pt}\needspace{5\baselineskip}\fi
 {\centering\AtKey{\Here-s-#1}\bookmark[dest=\DestPrefix\Here-s-#1,level=2]{#4}\normalfont\large\bfseries\color{Ink}\interlinepenalty=10000 #2\if\relax\detokenize{#3}\relax\else\par\nobreak\vskip 2pt \normalsize #3\fi\par}\nobreak\vskip 6pt\nobreak\@afterindentfalse\@afterheading}
\newcommand{\SmallHead}[1]{\par\addvspace{11pt plus 2pt}\needspace{4\baselineskip}{\centering\normalfont\bfseries\color{Ink}#1\par}\nobreak\vskip 4pt\nobreak\@afterindentfalse\@afterheading}
\newcommand{\HEAD}[1]{\par\addvspace{16pt plus 3pt}\needspace{5\baselineskip}{\centering\normalfont\Large\color{Ink}#1\par}\nobreak\vskip 8pt\nobreak\@afterindentfalse\@afterheading}
\newcommand{\TocLine}[4]{\par{\noindent\hangindent=#1\hangafter=1\rightskip=4.2em plus 1fil\parfillskip=-\rightskip\relax#2#3\nobreak\enspace\leaders\hbox to .6em{\hss.\hss}\hfill\nobreak\makebox[4em][r]{#4}\par}}

\newcommand{\PlacePrint}[4]{\csgappto{Side@#3}{\put(192mm,\dimexpr#4sp-\paperheight\relax){%
 \makebox[13mm][l]{\normalfont\sffamily\footnotesize\Go{#1-p-#2}{#2}}}}}
\AddToHook{shipout/foreground}{\csname Side@\number\c@page\endcsname}
\newcommand{\Pg}[1]{\AtKey{\Here-p-#1}\pdfsavepos
 \begingroup\edef\X{\endgroup\noexpand\write\noexpand\@auxout{\string\PlacePrint{\Other}{#1}{\noexpand\number\noexpand\c@page}{\noexpand\number\noexpand\pdflastypos}}}\X\ignorespaces}
\newcommand{\Example}[1]{\AtKey{\Here-example-#1}}
\newcommand{\Sic}[1]{\hyperlink{sic-#1}{\textcolor{Ochre}{\raisebox{.72ex}{\scalebox{.62}{$\circ$}}}}}
\newcommand{\Mis}[5]{\par\noindent\begin{minipage}{\linewidth}\vskip 2.5pt\small\AtKey{sic-#1}\parbox[t]{.085\linewidth}{\sffamily\Go{\OrigCode-p-#2}{p.~#2}}\parbox[t]{.30\linewidth}{\raggedright\strut #3\strut}\hspace{.01\linewidth}\parbox[t]{.30\linewidth}{\raggedright\strut #4\strut}\hfill\parbox[t]{.29\linewidth}{\raggedright\footnotesize\strut #5\strut}\vskip 2.5pt\end{minipage}\par\nointerlineskip\Rule}
\newcommand{\MisHead}{\noindent{\small\sffamily\bfseries\color{Ochre}\makebox[.085\linewidth][l]{Page}\makebox[.31\linewidth][l]{Print}\makebox[.30\linewidth][l]{Read}\hfill\makebox[.29\linewidth][l]{Note}}\par\smallskip\Rule}
\newcommand{\TermHeading}{\noindent{\small\sffamily\bfseries\color{Ochre}%
\makebox[.056\linewidth][l]{No.}\makebox[.378\linewidth][l]{\OrigName\ term}English\hfill
\makebox[.082\linewidth][r]{\OrigName}\makebox[.091\linewidth][r]{English}}\par\smallskip\Rule}
\newcommand{\TermRow}[4]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}
\vspace*{3.2pt}%
\noindent\AtKey{g-#1}\makebox[.056\linewidth][l]{\textcolor{Ochre}{\sffamily\small #1}}%
\parbox[t]{.362\linewidth}{\raggedright\foreignlanguage{\OrigBabel}{\Go{\OrigCode-example-#1}{\bfseries\strut#2}}}%
\hspace{.016\linewidth}\parbox[t]{.376\linewidth}{\raggedright\Go{en-example-#1}{\itshape\strut#3}}%
\hfill\makebox[.082\linewidth][r]{\sffamily\Go{\OrigCode-example-#1}{\PageFor{\OrigCode-example-#1}}}%
\makebox[.091\linewidth][r]{\sffamily\Go{en-example-#1}{\PageFor{en-example-#1}}}\par
\vskip 1pt
\begingroup\raggedright\leftskip=.056\linewidth\small\color{Ink}\noindent #4\strut\par\endgroup
\vskip 3pt\Rule\end{minipage}\par\penalty0}
\newcommand{\GRef}[3]{\par\addvspace{5pt}\noindent\begin{minipage}{\linewidth}
\raggedright\small\AtKey{ref-#1}\makebox[.067\linewidth][l]{\sffamily\bfseries\color{Ochre}[#1]}%
\parbox[t]{.926\linewidth}{\raggedright\strut#2\par\vskip 2pt{\sffamily\footnotesize\raggedright Entries\enspace #3\strut\par}}\par\vskip 5pt\Rule\end{minipage}\par}
\newcommand{\Sym}[3]{\par\addvspace{8pt}\noindent\begin{minipage}{\linewidth}\raggedright
 \noindent{\color{Ink}\large #2}\hfill{\sffamily\small p.~#1\quad\Go{\OrigCode-p-#1}{\OrigName}\quad\Go{en-p-#1}{English}}\par\smallskip #3\par\vskip 6pt\Rule\end{minipage}\par}

\makeatother
\allowdisplaybreaks
\newunicodechar{–}{--}
\newunicodechar{—}{---}
\providecommand{\Alpha}{\mathrm{A}}
\providecommand{\Beta}{\mathrm{B}}

\providecommand{\Zeta}{\mathrm{Z}}
\providecommand{\Eta}{\mathrm{H}}

\newcommand{\RunIn}[1]{\emph{#1}}
\newcommand{\FA}[1]{\AtKey{\Here-f-#1}}
\newcommand{\FR}[2]{\Go{\Here-f-#1}{#2}}
\AtBeginDocument{\setlength{\lineskip}{2.4pt}\setlength{\lineskiplimit}{1.6pt}}
\let\NoteText\footnotetext \renewcommand{\footnotetext}[1]{\NoteText{#1}\ignorespaces}
\makeatletter
\newcommand{\UnitLevelIs}[2]{\@namedef{UL@#1}{#2}}
\UnitLevelIs{1}{1}
\UnitLevelIs{2}{1}
\UnitLevelIs{3}{1}
\UnitLevelIs{4}{2}
\UnitLevelIs{5}{2}
\UnitLevelIs{6}{2}
\UnitLevelIs{7}{2}
\UnitLevelIs{8}{2}
\UnitLevelIs{9}{2}
\UnitLevelIs{10}{2}
\UnitLevelIs{11}{2}
\UnitLevelIs{12}{2}
\UnitLevelIs{13}{2}
\UnitLevelIs{14}{2}
\UnitLevelIs{15}{2}
\UnitLevelIs{16}{2}
\UnitLevelIs{17}{2}
\UnitLevelIs{18}{2}
\UnitLevelIs{19}{2}
\UnitLevelIs{20}{2}
\UnitLevelIs{21}{2}
\UnitLevelIs{22}{2}
\UnitLevelIs{23}{2}
\UnitLevelIs{24}{2}
\UnitLevelIs{25}{2}
\UnitLevelIs{26}{2}
\UnitLevelIs{27}{2}
\UnitLevelIs{28}{2}
\UnitLevelIs{29}{2}
\UnitLevelIs{30}{2}
\UnitLevelIs{31}{2}
\UnitLevelIs{32}{2}
\UnitLevelIs{33}{2}
\UnitLevelIs{34}{2}
\UnitLevelIs{35}{2}
\UnitLevelIs{36}{2}
\UnitLevelIs{37}{2}
\UnitLevelIs{38}{2}
\UnitLevelIs{39}{2}
\UnitLevelIs{40}{2}
\UnitLevelIs{41}{2}
\UnitLevelIs{42}{2}
\UnitLevelIs{43}{2}
\UnitLevelIs{44}{2}
\UnitLevelIs{45}{2}
\UnitLevelIs{46}{2}
\UnitLevelIs{47}{2}
\UnitLevelIs{48}{2}
\UnitLevelIs{49}{2}
\UnitLevelIs{50}{2}
\UnitLevelIs{51}{2}
\UnitLevelIs{52}{2}
\UnitLevelIs{53}{2}
\UnitLevelIs{54}{2}
\UnitLevelIs{55}{2}
\UnitLevelIs{56}{2}
\UnitLevelIs{57}{2}
\UnitLevelIs{58}{2}
\UnitLevelIs{59}{2}
\UnitLevelIs{60}{2}

\newif\ifAfterOpening
\newcommand{\KOpening}[5]{\par\ifAfterOpening\nobreak\vskip 11mm\nobreak\else\clearpage\vspace*{10mm}\fi\Drop{\Here-#1}{#2}{#5}%
 {\centering\color{Ink}\interlinepenalty=10000 {\large #3\par}\nobreak\vskip 9pt\nobreak{\LARGE #4\par}}\nobreak\vskip 9mm\nobreak\global\AfterOpeningtrue\@afterindentfalse\@afterheading}
\renewcommand{\PaperStart}[2]{%
 \ifnum#1=1 \else\par\ifAfterOpening\if@nobreak\else\global\AfterOpeningfalse\fi\fi 
 \ifAfterOpening\nobreak\vskip 4pt\nobreak\else\addvspace{26pt plus 4pt minus 3pt}\Needspace{13\baselineskip}\fi\fi\global\AfterOpeningfalse
 \marks\PaperMarks{#1}\nobreak
 \begingroup\edef\X{\endgroup\noexpand\Drop{\Here-#1}{\@nameuse{UL@#1}}}\X{#2}\nobreak
 \noindent\hbox to\linewidth{\sffamily\small\color{Ochre}\bfseries \UName{#1}\hfil
 \normalfont\small\sffamily\Go{\Other-#1}{\OtherName\enspace\PageFor{\Other-#1}\enspace\(\rightarrow\)}}\par\nobreak
 \vskip 4pt\Rule\nobreak\ignorespaces}
\newcommand{\SecTitle}[2]{\par\nobreak\vskip 11pt\nobreak{\centering\normalfont\large\bfseries\color{Ink}\interlinepenalty=10000 #1\enspace#2\par}\nobreak\vskip 8pt\nobreak\@afterindentfalse\@afterheading}
\newcommand{\FrontTitle}[1]{\par\nobreak\vskip 14pt\nobreak{\centering\normalfont\LARGE\color{Ink}\interlinepenalty=10000 #1\par}\nobreak\vskip 11pt\nobreak\@afterindentfalse\@afterheading}
\newcommand{\DedicTitle}[1]{\par\nobreak\vskip 12mm\nobreak{\centering\normalfont\large\color{Ink}\interlinepenalty=10000 \linespread{1.35}\selectfont #1\par}\nobreak\vskip 10mm}
\newif\ifRowAfterRow
\newcommand{\ORow}[4]{\par\ifRowAfterRow\nobreak\vskip 7pt\nobreak\else\@ifundefined{JoinRow@#2}{\vskip 0pt plus 1fil\penalty-300\vskip 13pt\Needspace{9\baselineskip}}{\nobreak\vskip 13pt}\fi\global\RowAfterRowtrue\noindent
 \hbox to\linewidth{\parbox[t]{\dimexpr\linewidth-2\PageCol-4mm\relax}{\raggedright\ifnum\pdfstrcmp{#1}{B}=0 \large\bfseries\else\normalsize\bfseries\fi\Go{\OrigCode-#2}{\foreignlanguage{\OrigBabel}{\strut#3}}\par\vskip 1pt\Go{en-#2}{\mdseries\itshape\strut#4\strut}}\hfil\PagePair{#2}}\par\nobreak\vskip 3pt\nobreak\Rule\nobreak}
\renewcommand{\URow}[5]{\global\RowAfterRowfalse\par\vfil
\noindent\hbox to\linewidth{\vtop{\hsize=19mm\raggedright\noindent\sffamily\small\color{Ochre}\bfseries \if\relax\detokenize{#2}\relax\else\strut#2\par\fi{\normalfont\sffamily\scriptsize\color{Ink}\strut p.~#3\par}}%
\parbox[t]{\TitleCol}{\small\raggedright\Go{\OrigCode-#1}{\foreignlanguage{\OrigBabel}{\strut#4}}\par\Go{en-#1}{\itshape\strut#5\strut}}%
\hfil\PagePair{#1}}\par\vfil\Rule}
\makeatother

\UnitName{de}{1}{Anzeige}
\UnitName{de}{2}{Ankündigung}
\UnitName{de}{3}{Widmung}
\UnitName{de}{4}{Erstes Kapitel, Abschnitt~1}
\UnitName{de}{5}{Erstes Kapitel, Abschnitt~2}
\UnitName{de}{6}{Erstes Kapitel, Abschnitt~3}
\UnitName{de}{7}{Erstes Kapitel, Abschnitt~4}
\UnitName{de}{8}{Erstes Kapitel, Abschnitt~5}
\UnitName{de}{9}{Erstes Kapitel, Abschnitt~6}
\UnitName{de}{10}{Erstes Kapitel, Abschnitt~7}
\UnitName{de}{11}{Erstes Kapitel, Abschnitt~8}
\UnitName{de}{12}{Erstes Kapitel, Abschnitt~9}
\UnitName{de}{13}{Erstes Kapitel, Abschnitt~10}
\UnitName{de}{14}{Erstes Kapitel, Abschnitt~11}
\UnitName{de}{15}{Erstes Kapitel, Abschnitt~12}
\UnitName{de}{16}{Erstes Kapitel, Abschnitt~13}
\UnitName{de}{17}{Erstes Kapitel, Abschnitt~14}
\UnitName{de}{18}{Erstes Kapitel, Abschnitt~15}
\UnitName{de}{19}{Erstes Kapitel, Abschnitt~16}
\UnitName{de}{20}{Erstes Kapitel, Abschnitt~17}
\UnitName{de}{21}{Erstes Kapitel, Abschnitt~18}
\UnitName{de}{22}{Erstes Kapitel, Abschnitt~19}
\UnitName{de}{23}{Zweites Kapitel, Abschnitt~20}
\UnitName{de}{24}{Zweites Kapitel, Abschnitt~21}
\UnitName{de}{25}{Zweites Kapitel, Abschnitt~22}
\UnitName{de}{26}{Zweites Kapitel, Abschnitt~23}
\UnitName{de}{27}{Zweites Kapitel, Abschnitt~24}
\UnitName{de}{28}{Zweites Kapitel, Abschnitt~25}
\UnitName{de}{29}{Zweites Kapitel, Abschnitt~26}
\UnitName{de}{30}{Zweites Kapitel, Abschnitt~27}
\UnitName{de}{31}{Zweites Kapitel, Abschnitt~28}
\UnitName{de}{32}{Zweites Kapitel, Abschnitt~29}
\UnitName{de}{33}{Drittes Kapitel, Abschnitt~30}
\UnitName{de}{34}{Drittes Kapitel, Abschnitt~31}
\UnitName{de}{35}{Drittes Kapitel, Abschnitt~32}
\UnitName{de}{36}{Drittes Kapitel, Abschnitt~33}
\UnitName{de}{37}{Drittes Kapitel, Abschnitt~34}
\UnitName{de}{38}{Drittes Kapitel, Abschnitt~35}
\UnitName{de}{39}{Viertes Kapitel, Abschnitt~36}
\UnitName{de}{40}{Viertes Kapitel, Abschnitt~37}
\UnitName{de}{41}{Viertes Kapitel, Abschnitt~38}
\UnitName{de}{42}{Viertes Kapitel, Abschnitt~39}
\UnitName{de}{43}{Viertes Kapitel, Abschnitt~40}
\UnitName{de}{44}{Viertes Kapitel, Abschnitt~41}
\UnitName{de}{45}{Viertes Kapitel, Abschnitt~42}
\UnitName{de}{46}{Viertes Kapitel, Abschnitt~43}
\UnitName{de}{47}{Viertes Kapitel, Abschnitt~44}
\UnitName{de}{48}{Viertes Kapitel, Abschnitt~45}
\UnitName{de}{49}{Fünftes Kapitel, Abschnitt~46}
\UnitName{de}{50}{Fünftes Kapitel, Abschnitt~47}
\UnitName{de}{51}{Fünftes Kapitel, Abschnitt~48}
\UnitName{de}{52}{Fünftes Kapitel, Abschnitt~49}
\UnitName{de}{53}{Fünftes Kapitel, Abschnitt~50}
\UnitName{de}{54}{Fünftes Kapitel, Abschnitt~51}
\UnitName{de}{55}{Fünftes Kapitel, Abschnitt~52}
\UnitName{de}{56}{Fünftes Kapitel, Abschnitt~53}
\UnitName{de}{57}{Fünftes Kapitel, Abschnitt~54}
\UnitName{de}{58}{Fünftes Kapitel, Abschnitt~55}
\UnitName{de}{59}{Fünftes Kapitel, Abschnitt~56}
\UnitName{de}{60}{Fünftes Kapitel, Abschnitt~57}
\UnitName{en}{1}{Notice}
\UnitName{en}{2}{Announcement}
\UnitName{en}{3}{Dedication}
\UnitName{en}{4}{Chapter One, Section~1}
\UnitName{en}{5}{Chapter One, Section~2}
\UnitName{en}{6}{Chapter One, Section~3}
\UnitName{en}{7}{Chapter One, Section~4}
\UnitName{en}{8}{Chapter One, Section~5}
\UnitName{en}{9}{Chapter One, Section~6}
\UnitName{en}{10}{Chapter One, Section~7}
\UnitName{en}{11}{Chapter One, Section~8}
\UnitName{en}{12}{Chapter One, Section~9}
\UnitName{en}{13}{Chapter One, Section~10}
\UnitName{en}{14}{Chapter One, Section~11}
\UnitName{en}{15}{Chapter One, Section~12}
\UnitName{en}{16}{Chapter One, Section~13}
\UnitName{en}{17}{Chapter One, Section~14}
\UnitName{en}{18}{Chapter One, Section~15}
\UnitName{en}{19}{Chapter One, Section~16}
\UnitName{en}{20}{Chapter One, Section~17}
\UnitName{en}{21}{Chapter One, Section~18}
\UnitName{en}{22}{Chapter One, Section~19}
\UnitName{en}{23}{Chapter Two, Section~20}
\UnitName{en}{24}{Chapter Two, Section~21}
\UnitName{en}{25}{Chapter Two, Section~22}
\UnitName{en}{26}{Chapter Two, Section~23}
\UnitName{en}{27}{Chapter Two, Section~24}
\UnitName{en}{28}{Chapter Two, Section~25}
\UnitName{en}{29}{Chapter Two, Section~26}
\UnitName{en}{30}{Chapter Two, Section~27}
\UnitName{en}{31}{Chapter Two, Section~28}
\UnitName{en}{32}{Chapter Two, Section~29}
\UnitName{en}{33}{Chapter Three, Section~30}
\UnitName{en}{34}{Chapter Three, Section~31}
\UnitName{en}{35}{Chapter Three, Section~32}
\UnitName{en}{36}{Chapter Three, Section~33}
\UnitName{en}{37}{Chapter Three, Section~34}
\UnitName{en}{38}{Chapter Three, Section~35}
\UnitName{en}{39}{Chapter Four, Section~36}
\UnitName{en}{40}{Chapter Four, Section~37}
\UnitName{en}{41}{Chapter Four, Section~38}
\UnitName{en}{42}{Chapter Four, Section~39}
\UnitName{en}{43}{Chapter Four, Section~40}
\UnitName{en}{44}{Chapter Four, Section~41}
\UnitName{en}{45}{Chapter Four, Section~42}
\UnitName{en}{46}{Chapter Four, Section~43}
\UnitName{en}{47}{Chapter Four, Section~44}
\UnitName{en}{48}{Chapter Four, Section~45}
\UnitName{en}{49}{Chapter Five, Section~46}
\UnitName{en}{50}{Chapter Five, Section~47}
\UnitName{en}{51}{Chapter Five, Section~48}
\UnitName{en}{52}{Chapter Five, Section~49}
\UnitName{en}{53}{Chapter Five, Section~50}
\UnitName{en}{54}{Chapter Five, Section~51}
\UnitName{en}{55}{Chapter Five, Section~52}
\UnitName{en}{56}{Chapter Five, Section~53}
\UnitName{en}{57}{Chapter Five, Section~54}
\UnitName{en}{58}{Chapter Five, Section~55}
\UnitName{en}{59}{Chapter Five, Section~56}
\UnitName{en}{60}{Chapter Five, Section~57}

\begin{document}
\Drop{cover}{0}{Hermann Minkowski}
\noindent\Series{READING EDITION IN TWO LANGUAGES}\hfill{\sffamily\small\color{Sea}1896 / 1910}\par
\vspace*{12mm}
\noindent{\LARGE\color{Ink}Hermann Minkowski}\par
\vskip 6mm
\noindent{\fontsize{26}{31}\selectfont\color{Ink}\raggedright Geometrie der Zahlen\par}
\vskip 5mm
\noindent{\Large\color{Ink}\raggedright Geometry of Numbers\par}
\vskip 8mm\Rule\vskip 7mm
\noindent{\large Minkowski's book on whole numbers and volumes. Its leading idea is that a body without dents, symmetric about a lattice point, contains further lattice points as soon as its volume is large enough. From this he draws theorems on linear forms, on algebraic numbers and their units, on continued fractions and on quadratic forms. He called it Geometry of Numbers because spatial intuition had led him to the methods, although every proof is analytic. The first 240 pages came out in 1896. The rest was found among his papers and printed in 1910, after his death.\par}
\vskip 10mm
\begingroup
\newcommand{\ReadingChoice}[3]{\par\vskip 9pt\noindent
 \Go{#1}{\hbox to\linewidth{\vbox{\hbox{\fontsize{21}{25}\selectfont #2}\kern 5pt\hbox{\large\color{Ink}#3}}\hfil\raisebox{10pt}{\large\sffamily PDF p.~\PageFor{#1}\enspace{\Large\(\longrightarrow\)}}}}\par\vskip 9pt\Rule}
\noindent\Series{READ THE TEXT}\par\vskip 7pt\Rule
\ReadingChoice{de-1}{Original text}{German, Leipzig and Berlin 1910}
\ReadingChoice{en-1}{English translation}{AI translation of the whole book}
\endgroup
\vskip 10mm
\noindent\begin{minipage}[t]{.49\linewidth}
\Series{CONTENTS}\par\vskip 7pt
\large\raggedright
\Go{list-1}{The book in German and English}\par\smallskip
\Go{en-33}{The theorem on lattice points}\par\smallskip
\Go{en-48}{Continued fractions in the plane}\par
\end{minipage}\hfill
\begin{minipage}[t]{.49\linewidth}
\Series{EDITORIAL APPENDIX}\par\vskip 7pt
\large\raggedright
\Go{glossary}{German--English glossary}\par\smallskip
\Go{symbols}{Notation}\par\smallskip
\Go{misprints}{Misprints of the print}\par\smallskip
\Go{edition}{Text, sources and credits}\par
\end{minipage}\par
\vfill
\noindent\begin{minipage}{.91\linewidth}
\raggedright\small The letters at the top of a page lead to the same section in the other language. The numbers in the margin are the page numbers of the print; each leads to the same page in the other language.\par
\end{minipage}
\vskip 6mm\Rule\vskip 4mm
\noindent{\sffamily\small\color{Ink}Generated under the coordination of Floris Alderliefste}\par
\clearpage

\Drop{list-1}{0}{Contents}
\Banner{CONTENTS}{The book in German and English}
\THead
\URow{1}{}{IV--V}{Anzeige zur Geometrie der Zahlen}{Notice on Geometrie der Zahlen}
\URow{2}{}{VI}{Ankündigung}{Announcement}
\URow{3}{}{IX}{Widmung}{Dedication}
\ORow{B}{C1}{Erstes Kapitel. Von den nirgends concaven Flächen}{Chapter One. On nowhere concave surfaces}
\URow{4}{1}{1--2}{Eine Functionalungleichung}{A functional inequality}
\URow{5}{2}{2--3}{Distanzcoefficienten}{Distance coefficients}
\URow{6}{3}{3--4}{Obere Grenze für einhellige Distanzcoefficienten}{Upper bound for concordant distance coefficients}
\URow{7}{4}{4--5}{Stetigkeit einhelliger Strahldistanzen}{Continuity of concordant radial distances}
\URow{8}{5}{5--7}{Ueber Punktmengen mit unendlich vielen Punkten}{On sets of points with infinitely many points}
\URow{9}{6}{7--9}{Untere Grenze für einhellige Distanzcoefficienten}{Lower bound for concordant distance coefficients}
\URow{10}{7}{9--11}{Die Aichfläche und der Aichkörper von Strahldistanzen}{The gauge surface and the gauge body of radial distances}
\URow{11}{8}{11--14}{Der Aichkörper einhelliger Strahldistanzen}{The gauge body of concordant radial distances}
\URow{12}{9}{14--17}{Die einfachsten, durch Ebenen bestimmten Bereiche}{The simplest regions defined by planes}
\URow{13}{10}{17--18}{Zellen im Aichkörper}{Cells in the gauge body}
\URow{14}{11}{18--20}{Die Aichfläche als Begrenzung des Aichkörpers}{The gauge surface as the boundary of the gauge body}
\URow{15}{12}{20--25}{Ein Hülfssatz über die Begrenzung einer Vereinigung von Zellen}{A lemma on the boundary of a union of cells}
\URow{16}{13}{25--28}{Annäherung an die Aichfläche durch eingeschriebene Flächenzellen}{Approximation to the gauge surface by inscribed surface cells}
\URow{17}{14}{28--31}{Weitere Annäherung an die Aichfläche}{Further approximation to the gauge surface}
\URow{18}{15}{31--33}{Annäherung an die Aichfläche vom Aeusseren des Aichkörpers her}{Approximation to the gauge surface from outside the gauge body}
\URow{19}{16}{33--35}{Die Stützebenen der Aichfläche}{The supporting planes of the gauge surface}
\URow{20}{17}{35--38}{Die nirgends concaven Flächen}{Nowhere concave surfaces}
\URow{21}{18}{38--39}{Die überall convexen Flächen}{Everywhere convex surfaces}
\URow{22}{19}{39--45}{Anhang über lineare Ungleichungen}{Appendix on linear inequalities}
\ORow{B}{C2}{Zweites Kapitel. Vom Volumen der Körper}{Chapter Two. On the volume of bodies}
\URow{23}{20}{46--48}{Untere und obere Grenze einer Menge von Grössen}{Lower and upper bounds of a set of quantities}
\URow{24}{21}{48--50}{Verhalten einer stetigen Function in Bezug auf die Grenzen ihrer Werthe}{Behavior of a continuous function with respect to the bounds of its values}
\URow{25}{22}{50--52}{Gleichmässige Stetigkeit in abgeschlossenen Punktmengen}{Uniform continuity on closed sets of points}
\URow{26}{23}{53--54}{Bemerkungen über Bereiche, die aus Würfeln zusammengesetzt sind}{Remarks on regions composed of cubes}
\URow{27}{24}{55--56}{Strahlenkörper}{Star bodies}
\URow{28}{25}{56--62}{Volumen eines Strahlenkörpers}{Volume of a star body}
\URow{29}{26}{62--63}{Volumen einer Vereinigung von Strahlenkörpern}{Volume of a union of star bodies}
\URow{30}{27}{63--69}{Volumen eines Parallelepipedum}{Volume of a parallelepiped}
\URow{31}{28}{69--70}{Verhalten der Volumina bei linearer Transformation der Coordinaten}{Behavior of volumes under linear transformation of the coordinates}
\URow{32}{29}{71--72}{Untere Grenze für einhellige Distanzcoefficienten}{Lower bound for concordant distance coefficients}
\ORow{B}{C3}{Drittes Kapitel. Körper, die infolge ihres Volumens mehr als einen Punkt mit ganzzahligen Coordinaten enthalten}{Chapter Three. Bodies that, by virtue of their volume, contain more than one point with integral coordinates}
\URow{33}{30}{73--77}{Arithmetischer Satz über die nirgends concaven Körper mit Mittelpunkt}{An arithmetic theorem on nowhere concave bodies with a center}
\URow{34}{31}{77--80}{Stufen im Zahlengitter}{Steps in the number lattice}
\URow{35}{32}{81--85}{Stufen grössten Volumens}{Steps of greatest volume}
\URow{36}{33}{86--90}{Weiteres über den lückenlosen Aufbau von Stufen grössten Volumens}{More on how steps of greatest volume fit together without gaps}
\URow{37}{34}{91--96}{Ebene Begrenzung bei den Stufen grössten Volumens}{Plane boundaries of steps of greatest volume}
\URow{38}{35}{96--101}{Aneinanderfügung der Wände in Stufen grössten Volumens}{How the walls fit together in steps of greatest volume}
\ORow{B}{C4}{Viertes Kapitel. Anwendungen der vorhergehenden Untersuchung}{Chapter Four. Applications of the preceding investigation}
\URow{39}{36}{102--104}{Lineare Formen mit ganzzahligen Unbestimmten und mit beliebigen reellen Coefficienten}{Linear forms with integral indeterminates and with arbitrary real coefficients}
\URow{40}{37}{104--108}{Arithmetischer Satz über $n$ lineare Formen mit $n$ Variabeln}{Arithmetic theorem on $n$ linear forms with $n$ variables}
\URow{41}{38}{108--112}{Annäherung an reelle Grössen durch rationale Zahlen}{Approximation of real quantities by rational numbers}
\URow{42}{39}{113--115}{Lineare Formen mit complexen Coefficienten}{Linear forms with complex coefficients}
\URow{43}{40}{115--123}{Summen von Potenzen linearer Formen}{Sums of powers of linear forms}
\URow{44}{41}{123--133}{Die kritischen Primzahlen zu einer algebraischen Zahl}{The critical prime numbers for an algebraic number}
\URow{45}{42}{133--135}{Untere Grenze für den absoluten Betrag einer Discriminante}{Lower bound for the absolute value of a discriminant}
\URow{46}{43}{135--136}{Einheitswurzeln in einem Gattungsbereich algebraischer Zahlen}{Roots of unity in a genus domain of algebraic numbers}
\URow{47}{44}{137--147}{Theorem von Dirichlet über die complexen Einheiten}{Dirichlet's theorem on complex units}
\URow{48}{45}{147--171}{Arithmetische Theorie eines Linienpaars; Theorie der Kettenbrüche und der reellen quadratischen Irrationalzahlen}{Arithmetic theory of a pair of lines; theory of continued fractions and of real quadratic irrational numbers}
\ORow{B}{C5}{Fünftes Kapitel. Eine weitere analytisch-arithmetische Ungleichung}{Chapter Five. A further analytic-arithmetic inequality}
\URow{49}{46}{172--176}{Reduction des Zahlengitters in Bezug auf gegebene Richtungen}{Reduction of the number lattice with respect to given directions}
\URow{50}{47}{176--179}{Kleinstes System von Strahldistanzen im Zahlengitter}{Smallest system of radial distances in the number lattice}
\URow{51}{48}{180--181}{Eine Anwendung auf die endlichen Gruppen ganzzahliger linearer Substitutionen}{An application to finite groups of integral linear substitutions}
\URow{52}{49}{182--187}{Von den positiven quadratischen Formen und ihren ganzzahligen Transformationen in sich}{On positive quadratic forms and their integral transformations into themselves}
\URow{53}{50}{187--196}{Oekonomie der kleinsten Strahldistanzen}{Economy of the smallest radial distances}
\URow{54}{51}{196--199}{Arithmetisches über Ellipsoide. Endlichkeit von Klassenanzahlen bei positiven quadratischen Formen}{Arithmetic of ellipsoids. Finiteness of class numbers for positive quadratic forms}
\URow{55}{52}{199--211}{Berechnung eines Volumens durch successive Integrationen}{Calculating a volume by successive integrations}
\URow{56}{53}{211--219}{Beweis der neuen analytisch-arithmetischen Ungleichung}{Proof of the new analytic-arithmetic inequality}
\URow{57}{54}{219--224}{Weitere Hülfssätze über Volumina}{Further lemmas on volumes}
\URow{58}{55}{224--236}{Die extremen Aichkörper}{Extremal gauge bodies}
\URow{59}{56}{236--243}{Eine Hülfsbetrachtung über Ovale}{An auxiliary discussion of ovals}
\URow{60}{57}{243--254}{Ungleichung zwischen den Volumina dreier Parallelschnitte eines nirgends concaven Körpers}{Inequality between the volumes of three parallel sections of a nowhere concave body}
\ContentsFoot\clearpage

\pagestyle{reading}
\begingroup\EnterOriginal
\bookmark[dest=\DestPrefix\OrigCode-1,level=0]{\OrigName: the original text}
\setcounter{footnote}{0}\setcounter{footnote}{0}\PaperStart{1}{Anzeige zur Geometrie der Zahlen}
\FrontTitle{\Pg{IV}Anzeige zur Geometrie der Zahlen.}

{\centering (Mitteilungen von B. G. Teubner, 1893 S. 7.)\par}

Diese Schrift enthält eine neue Art Anwendungen der Analysis des Unendlichen auf die Zahlentheorie oder, besser gesagt, knüpft ein neues Band zwischen diesen zwei Gebieten. Es werden hier in Bezug auf eine Klasse von vielfachen Integralen einige Ungleichungen entwickelt, die eine fundamentale Bedeutung haben für Fragen über approximative Auflösung von Gleichungen durch rationale Zahlen und für Probleme, welche mit derartigen Fragen zusammenhängen.

Die wesentlichste Anregung verdankt diese Schrift den Briefen von Herrn Hermite an Jacobi „sur différents objets de la théorie des nombres“ im 40. Bande des Crelle'schen Journals. Herr Hermite stellt dort den Satz auf, dass man in einer positiven \Example{65}quadratischen Form für die Variabeln immer solche ganze Zahlen, die nicht sämtlich Null sind, einsetzen kann, dass der Werth der Form eine, ganz allein durch die Determinante der Form ausgedrückte Grenze nicht überschreitet, und er erweist diesen Satz als ein mächtiges Hülfsmittel der Zahlentheorie in solchen Fragen, wie sie soeben bezeichnet wurden.

Die ebenfalls im 40. Bande des Crelle'schen Journals gedruckte Abhandlung von Dirichlet „Über die \Example{68}Reduction der positiven quadratischen Formen mit drei unbestimmten ganzen Zahlen“ legte es mir nahe, die jenem Satze von Herrn Hermite entsprechende Eigenschaft des Ellipsoids geometrisch zu deuten, und ich erhielt zunächst für jenen Satz einen neuen und ergiebigeren Beweis, den ich im 107. Bande des Crelle'schen Journals auseinander gesetzt habe. In der Folge bemerkte ich, dass die betreffende Eigenschaft des Ellipsoids allein in dem Umstande ihren Grund hat, dass das Ellipsoid eine \Example{55}nirgends concave Fläche mit Mittelpunkt ist, und ich wurde dadurch auf ein arithmetisches Princip von besonderer Fruchtbarkeit aufmerksam; es beruht die vielseitige Verwendung dieses Princips auf der Mannigfaltigkeit von Einzelgestalten, die eine nirgends concave Fläche mit Mittelpunkt darzubieten imstande ist.

Dieses Princip ist, mit einigen Zusätzen, im dritten Kapitel der angezeigten Schrift entwickelt. Das erste Kapitel enthält eine eingehende Begründung der Eigenschaften der nirgends concaven Flächen. Im zweiten habe ich, um über den Boden, auf dem diese Unter\Pg{V}suchungen sich aufbauen, Klarheit zu verschaffen, und auch, um ihren elementaren Charakter besser hervortreten zu lassen, einige hier zu verwendende bekannte Sätze aus der Functionenlehre mit ihren Beweisen dargestellt. Das vierte bis siebente Kapitel enthalten Anwendungen des in Rede stehenden Princips auf die approximative Auflösung von Gleichungen durch rationale Zahlen und durch ganze Zahlen, auf die Theorie der \Example{5}algebraischen Zahlen, auf die Theorie der quadratischen Formen usw., und das achte Kapitel endlich eine besondere Untersuchung, die mit jenem Principe in loserem Zusammenhange steht.

\emph{Geometrie der Zahlen} habe ich diese Schrift betitelt, weil ich zu den Methoden, die in ihr arithmetische Sätze liefern, durch räumliche Anschauung geführt bin. Doch ist die Darstellung durchweg analytisch, wie dies schon durch den Umstand geboten war, dass ich von Anfang an eine \Example{52}\Example{61}Mannigfaltigkeit beliebiger Ordnung betrachte.

\setcounter{footnote}{0}\PaperStart{2}{Ankündigung}
\FrontTitle{\Pg{VI}Ankündigung.}

{\centering (2. Umschlagseite der ersten Lieferung dieses Werkes.)\par}

Die in diesem Buche mitgetheilten Untersuchungen berühren grundlegende Fragen der mathematischen Wissenschaft. Sie bringen einige allgemeine und sehr fruchtbare Principien über die Annäherung an beliebige Grössen mittelst der Reihe der ganzen Zahlen. Ich bin zu meinen Sätzen durch räumliche Anschauungen gekommen (über ihre Vorgeschichte s. die Mittheilungen von B. G. Teubner, 1893 S. 7 (vgl. \Go{\Here-p-IV}{S. IV und V} dieses Werkes)). Weil aber die Beschränkung auf eine Mannigfaltigkeit von drei Dimensionen unthunlich erschien, so habe ich die Darstellung hier rein analytisch gefasst, nur befleissige ich mich des Gebrauchs solcher Ausdrücke, die geeignet sind, geometrische Vorstellungen wachzurufen. Die Beweise der Sätze offenbaren den intimsten Zusammenhang des hier erörterten Theils der Zahlentheorie mit den Fundamenten der Analysis des Unendlichen. Um diese Verknüpfung recht in's Licht zu setzen, ist hier auch manches Bekannte von Grund aus entwickelt. Die Lectüre des Buches erfordert daher nur geringe Vorkenntnisse, wenn auch selbstverständlich eine gewisse mathematische Bildung.

Der behandelte Stoff betrifft vielfach Gebiete, die gegenwärtig im Vordergrund des mathematischen Interesses stehen. Da nun die vollständige Fertigstellung des Buches erst in einigen Monaten zu erwarten ist, so habe ich mich entschlossen, um mehreren mir geäusserten Wünschen zu entsprechen, einen seit längerer Zeit gedruckten Theil schon jetzt zu publiciren. Diese Lieferung entwickelt bereits die meisten allgemeinen Theoreme. Die Schlusslieferung wird noch mancherlei Anwendungen derselben bringen; sie soll im Laufe des Sommers erscheinen. Ihr Umfang wird nicht 10 Bogen übersteigen. Über ihren Inhalt entnimmt man Einiges aus meinen Aufsätzen im Bulletin des sciences mathématiques, Januar 1893 und in den Annales de l'ecole \Example{57}normale superieure, Februar 1896. Der verehrlichen Verlagsbuchhandlung bin ich für vielfaches Entgegenkommen während des Drucks wie jetzt bei der Theilung dieser Publication sehr zu Dank verpflichtet.

\setcounter{footnote}{0}\PaperStart{3}{Widmung}
\DedicTitle{\Pg{IX}HERRN\\ CHARLES HERMITE\\ ZUM SIEBZIGSTEN GEBURTSTAGE\\ IN GRÖSSTER VEREHRUNG\\ GEWIDMET\\ VOM\\ VERFASSER.}

\KOpening{C1}{1}{\Pg{1}Erstes Kapitel.}{Von den nirgends concaven Flächen.}{Erstes Kapitel. Von den nirgends concaven Flächen}

\setcounter{footnote}{0}\PaperStart{4}{1. Eine Functionalungleichung}
\SecTitle{1.}{Eine \Example{28}Functionalungleichung.}

Es bedeute $n$ irgend eine Anzahl, und die $n$ Zeichen $x_1, \ldots x_n$ sollen, ein jedes unabhängig von den anderen, jeden reellen Werth vorstellen dürfen. Ein einzelnes System von Werthen dieser Zeichen heisse ein \emph{Punkt}, die Werthe selbst die \emph{Coordinaten} des Punktes.

Man denke sich eine Function von zwei Punkten --- sie möge, wenn der erste Punkt $\mathfrak{a}$, der zweite $\mathfrak{b}$ heisst, mit $S(\mathfrak{a}\mathfrak{b})$ bezeichnet werden --- von folgender Art: Es soll $S(\mathfrak{a}\mathfrak{b})$ für einen beliebigen Punkt $\mathfrak{a}$ und einen beliebigen Punkt $\mathfrak{b}$ stets einen bestimmten Werth haben; dieser Werth soll immer positiv sein, wenn $\mathfrak{b}$ von $\mathfrak{a}$ verschieden ist, und immer Null, wenn $\mathfrak{b}$ mit $\mathfrak{a}$ identisch ist. Ferner soll diese Function folgende Functional\emph{gleichung} erfüllen:

{\itshape Stehen vier Punkte $\mathfrak{a}, \mathfrak{b}, \mathfrak{c}, \mathfrak{d}$ mit den Coordinaten $a_1, \ldots a_n$; $b_1, \ldots b_n$; $c_1, \ldots c_n$; $d_1, \ldots d_n$, von denen $\mathfrak{a}$ und $\mathfrak{b}$ verschieden sein mögen, zu einander in der Beziehung, dass
\[d_1 - c_1 = t(b_1 - a_1), \ldots d_n - c_n = t(b_n - a_n)\]
und dabei $t$ positiv ist, so soll immer
\[S(\mathfrak{c}\mathfrak{d}) = tS(\mathfrak{a}\mathfrak{b})\]
sein.\par}

Es möge $S(\mathfrak{a}\mathfrak{b})$ die Benennung \emph{\Example{75}Strahldistanz von $\mathfrak{a}$ nach $\mathfrak{b}$} (oder des Punktes $\mathfrak{b}$ von $\mathfrak{a}$) erhalten; und unter Strahldistanzen überhaupt sollen die Werthe irgend einer Function $S(\mathfrak{a}\mathfrak{b})$ mit den eben genannten Eigenschaften verstanden werden.

In diesem Kapitel soll das Wesen derjenigen Strahldistanzen aufgeklärt werden, welche noch folgende Functional\emph{ungleichung} erfüllen:

{\itshape Für irgend drei verschiedene Punkte $\mathfrak{a}, \mathfrak{b}, \mathfrak{c}$ soll immer
\[S(\mathfrak{a}\mathfrak{c}) \leq S(\mathfrak{a}\mathfrak{b}) + S(\mathfrak{b}\mathfrak{c})\]
sein.\par}

\Pg{2}Strahldistanzen, welche dieser Forderung genügen, mögen \emph{\Example{22}einhellig} heissen.

Unter \emph{\Example{90}wechselseitigen} Strahldistanzen sollen solche verstanden werden, bei welchen zwischen $S(\mathfrak{b}\mathfrak{a})$ und $S(\mathfrak{a}\mathfrak{b})$ immer Gleichheit besteht. Die folgende Untersuchung setzt nicht durchaus wechselseitige Strahldistanzen voraus.

\setcounter{footnote}{0}\PaperStart{5}{2. Distanzcoefficienten}
\SecTitle{2.}{\Example{18}Distanzcoefficienten.}

Gute Dienste wird das einfachste Beispiel von Strahldistanzen leisten.

Sind $a_1, \ldots a_n$ und $b_1, \ldots b_n$ die Coordinaten zweier Punkte $\mathfrak{a}$ und $\mathfrak{b}$, so sollen die Differenzen $b_1 - a_1, \ldots b_n - a_n$ die \emph{\Example{70}relativen Coordinaten} von $\mathfrak{b}$ in Bezug auf $\mathfrak{a}$ heissen.

Unter einem \emph{Würfel} soll hier \emph{ganz ausschliesslich} ein solcher \Example{14}Bereich von Punkten $x_1, \ldots x_n$ verstanden werden, wie ihn die Ungleichungen
\[- t \leq x_1 - a_1 \leq t, \cdots - t \leq x_n - a_n \leq t\]
bei irgend welchen Werthen von $a_1, \ldots a_n$ und einem positiven Werthe von $t$ definiren. Der Punkt mit den Coordinaten $a_1, \ldots a_n$ soll dabei der \emph{Mittelpunkt}, die Grösse $2t$ die \emph{Kante} des Würfels heissen.

Das Maximum unter den absoluten Beträgen der $n$ relativen Coordinaten eines Punktes $\mathfrak{b}$ in Bezug auf einen Punkt $\mathfrak{a}$ soll die \emph{\Example{74}Spanne} von $\mathfrak{a}$ nach $\mathfrak{b}$ (oder des Punktes $\mathfrak{b}$ von $\mathfrak{a}$) heissen und mit $E(\mathfrak{a}\mathfrak{b})$ bezeichnet werden. Diese Function $E(\mathfrak{a}\mathfrak{b})$ genügt offenbar der Functional\emph{gleichung} in \Go{\Here-4}{1.} und ferner ist immer $E(\mathfrak{b}\mathfrak{a}) = E(\mathfrak{a}\mathfrak{b})$; sie genügt aber auch der Functional\emph{ungleichung} in \Go{\Here-4}{1.} Denn es bedeutet $E(\mathfrak{a}\mathfrak{b})$, wenn $a_1, \ldots a_n$ und $b_1, \ldots b_n$ die Coordinaten von $\mathfrak{a}$ und $\mathfrak{b}$ sind, die \emph{kleinste} Grösse, welche allen $n$ Ungleichungen
\[\operatorname{abs}(b_h - a_h) \leq E(\mathfrak{a}\mathfrak{b}) \qquad (h = 1, \ldots n)\]
genügt; durch das Vorsetzen von \emph{abs} soll der absolute Betrag einer Grösse bezeichnet werden. Ist nun $\mathfrak{c}$ mit den Coordinaten $c_1, \ldots c_n$ ein dritter Punkt, so wird immer
\[\operatorname{abs}(c_h - a_h) \leq \operatorname{abs}(b_h - a_h) + \operatorname{abs}(c_h - b_h) \qquad (h = 1, \ldots n)\]
sein, und daraus folgt zunächst
\[\operatorname{abs}(c_h - a_h) \leq E(\mathfrak{a}\mathfrak{b}) + E(\mathfrak{b}\mathfrak{c}) \qquad (h = 1, \ldots n)\]
und sodann
\[E(\mathfrak{a}\mathfrak{c}) \leq E(\mathfrak{a}\mathfrak{b}) + E(\mathfrak{b}\mathfrak{c}).\]

\Pg{3}Wenn $\mathfrak{a}$ und $\mathfrak{b}$ zwei \emph{verschiedene} Punkte sind, so soll unter der \emph{Richtung} von $\mathfrak{a}$ nach $\mathfrak{b}$ (oder der Richtung $\mathfrak{a}\mathfrak{b}$) dasjenige System von $n$ Grössen verstanden werden, welches sich ergiebt, wenn jede der $n$ relativen Coordinaten von $\mathfrak{b}$ in Bezug auf $\mathfrak{a}$ durch $E(\mathfrak{a}\mathfrak{b})$ dividirt wird; es soll auch gesagt werden, $\mathfrak{b}$ liege in der betreffenden Richtung von $\mathfrak{a}$ aus, und wenn zwei Punkte $\mathfrak{b}$ und $\mathfrak{c}$ in einer und derselben Richtung von einem Punkte $\mathfrak{a}$ aus liegen und dabei die Spanne $E(\mathfrak{a}\mathfrak{b})$ kleiner als die Spanne $E(\mathfrak{a}\mathfrak{c})$ ist, soll gesagt werden, $\mathfrak{b}$ liege in der betreffenden Richtung von $\mathfrak{a}$ aus \emph{vor} $\mathfrak{c}$, und $\mathfrak{c}$ \emph{über $\mathfrak{b}$ hinaus.}

Indem die Spannen specielle Strahldistanzen vorstellen, kann die wesentliche Bedingung für Strahldistanzen auch so gefasst werden:

Für je zwei von einander verschiedene Punkte $\mathfrak{a}$ und $\mathfrak{b}$, welche ein und dieselbe Richtung $\mathfrak{a}\mathfrak{b}$ darbieten, soll der Quotient
\[\frac{S(\mathfrak{a}\mathfrak{b})}{E(\mathfrak{a}\mathfrak{b})}\]
aus Strahldistanz und Spanne von $\mathfrak{a}$ nach $\mathfrak{b}$ immer einen und denselben, und zwar regelmässig einen positiven Werth haben. Dieser für eine Richtung constante Werth möge der \emph{Distanzcoefficient} der Richtung heissen; es gilt dann also die Regel: \emph{Eine Strahldistanz $S(\mathfrak{a}\mathfrak{b})$ ist, wenn $\mathfrak{a}$ und $\mathfrak{b}$ verschieden sind, gleich der Spanne $E(\mathfrak{a}\mathfrak{b})$, multiplicirt in den Distanzcoefficienten der Richtung $\mathfrak{a}\mathfrak{b}$.}

\setcounter{footnote}{0}\PaperStart{6}{3. Obere Grenze für einhellige Distanzcoefficienten}
\SecTitle{3.}{\Example{86}Obere Grenze für einhellige Distanzcoefficienten.}

Es bedeute $\mathfrak{o}$ den \emph{\Example{59}Nullpunkt}, den Punkt mit den Coordinaten $x_1 = 0, \ldots x_n = 0$. Es liegt in jeder Richtung von $\mathfrak{o}$ aus ein bestimmter Punkt, nach dem die Spanne von $\mathfrak{o}$ \emph{Eins} beträgt. Dieser Punkt repräsentirt geradezu die Richtung nach der Definition einer Richtung in \Go{\Here-5}{2.}; die Strahldistanz von $\mathfrak{o}$ nach diesem Punkte ist dann unmittelbar der Distanzcoefficient der Richtung.

Der Bereich sämmtlicher Punkte, nach welchen die Spanne von $\mathfrak{o}$ Eins beträgt, möge $\mathfrak{W}$ heissen. Es sind dies diejenigen Punkte, welch den\Sic{1} Ungleichungen
\[- 1 \leq x_1 \leq 1, \ldots - 1 \leq x_n \leq 1\]
so genügen, dass mindestens eines der $2n$ Gleichheitszeichen darin für sie statthat.

Bei einhelligen Strahldistanzen existirt eine einfache obere Grenze für die sämmtlichen Distanzcoefficienten.

\Pg{4}Es mögen $\mathfrak{o}_1, \ldots \mathfrak{o}_n$ die $n$ besonderen Punkte aus $\mathfrak{W}$ vorstellen, für welche jedesmal eine Coordinate, nämlich entweder $x_1, \ldots$ oder $x_n$ gleich $1$ und die übrigen $n - 1$ Coordinaten sämmtlich gleich Null sind; und es sei, unter $S(\mathfrak{a}\mathfrak{b})$ irgend welche einhellige Strahldistanzen verstanden, $\frac{G}{n}$ das Maximum unter den $2n$ Grössen:
\[S(\mathfrak{o}\mathfrak{o}_1), \ldots S(\mathfrak{o}\mathfrak{o}_n); \quad S(\mathfrak{o}_1\mathfrak{o}), \ldots S(\mathfrak{o}_n\mathfrak{o}).\]
Dann gilt der Satz:

{\centering \emph{Jeder Distanzcoefficient ist $\leq G$.}\par}

Denn es sei $w_1, \ldots w_n$ oder $\mathfrak{w}$ irgend ein Punkt des Bereichs $\mathfrak{W}$, so dass also jedenfalls $\operatorname{abs} w_1 \leq 1, \ldots \operatorname{abs} w_n \leq 1$ ist, und es bedeute sodann für $h = 1, \ldots n - 1$ jedesmal $\mathfrak{w}_h$ denjenigen Punkt, der in den Coordinaten $x_1, \ldots x_h$ mit dem Punkte $\mathfrak{w}$ übereinstimmt und die weiteren Coordinaten sämmtlich gleich Null hat. Durch wiederholte Benutzung der Eigenschaft einhelliger Strahldistanzen ergiebt sich:
\[S(\mathfrak{o}\mathfrak{w}) \leq S(\mathfrak{o}\mathfrak{w}_1) + S(\mathfrak{w}_1\mathfrak{w}_2) + \cdots + S(\mathfrak{w}_{n-1}\mathfrak{w}).\]
Rechts stehen hier $n$ Strahldistanzen; in der $h$\textsuperscript{ten} $(h = 1, \ldots n)$ hat der zweite Punkt von seinen $n$ relativen Coordinaten in Bezug auf den ersten Punkt die $h$\textsuperscript{te} gleich $w_h$, die übrigen gleich Null, sind also die zwei Punkte identisch oder verschieden, je nachdem $w_h = 0$ oder $\gtrless 0$ ist, und ist im letzteren Falle die Richtung vom ersten nach dem zweiten Punkte bei positivem $w_h$ die Richtung $\mathfrak{o}\mathfrak{o}_h$, bei negativem $w_h$ die Richtung $\mathfrak{o}_h\mathfrak{o}$. Auf Grund der Regel am Schlusse von \Go{\Here-5}{2.} findet sich danach, indem $\operatorname{abs} w_h \leq 1$ ist, die $h$\textsuperscript{te} jener Strahldistanzen $\leq \frac{G}{n}$, die Summe auf der rechten Seite also $\leq G$.

\setcounter{footnote}{0}\PaperStart{7}{4. Stetigkeit einhelliger Strahldistanzen}
\SecTitle{4.}{Stetigkeit einhelliger Strahldistanzen.}

{\itshape Einhellige Strahldistanzen $S(\mathfrak{a}\mathfrak{b})$ stellen eine stetige Function der Coordinaten des Punktes $\mathfrak{b}$ sowohl als der des Punktes $\mathfrak{a}$ vor.\par}

Denn es seien $S(\mathfrak{a}\mathfrak{b})$ und $S(\mathfrak{a}\mathfrak{c})$ irgend zwei Strahldistanzen mit demselben ersten, aber zwei \emph{verschiedenen} zweiten Punkten, und es sei etwa $S(\mathfrak{a}\mathfrak{c}) \geq S(\mathfrak{a}\mathfrak{b})$. Nach der Eigenschaft einhelliger Strahldistanzen ist dann die Differenz $S(\mathfrak{a}\mathfrak{c}) - S(\mathfrak{a}\mathfrak{b}) \leq S(\mathfrak{b}\mathfrak{c})$. Die Strahldistanz $S(\mathfrak{b}\mathfrak{c})$ aber ist nach dem Satze in \Go{\Here-6}{3.} und der Regel am Schlusse von \Go{\Here-5}{2.} $\leq GE(\mathfrak{b}\mathfrak{c})$. Indem noch die Spanne $E(\mathfrak{c}\mathfrak{b}) = E(\mathfrak{b}\mathfrak{c})$ ist, ergiebt sich, dass in jedem Falle der absolute Betrag der Differenz \Pg{5}$S(\mathfrak{a}\mathfrak{c}) - S(\mathfrak{a}\mathfrak{b})$ kleiner als eine irgendwie angenommene positive Grösse $\sigma$ sein wird, so lange die absoluten Beträge der relativen Coordinaten von $\mathfrak{c}$ in Bezug auf $\mathfrak{b}$ sämmtlich kleiner als $\varepsilon = \frac{\sigma}{G}$ sind, und ein derartiger Umstand bedeutet eben die Stetigkeit von $S(\mathfrak{a}\mathfrak{b})$ als Function der Coordinaten von $\mathfrak{b}$. Die Stetigkeit von $S(\mathfrak{a}\mathfrak{b})$ als Function der Coordinaten von $\mathfrak{a}$ folgt dann aus der einfachen Bemerkung, dass eine Function $S^*(\mathfrak{a}\mathfrak{b})$, die mit der Function $S(\mathfrak{a}\mathfrak{b})$ durch die \Example{27}Functionalgleichung $S^*(\mathfrak{a}\mathfrak{b}) = S(\mathfrak{b}\mathfrak{a})$ verbunden ist, ebenfalls einhellige Strahldistanzen bezeichnet.

\setcounter{footnote}{0}\PaperStart{8}{5. Ueber Punktmengen mit unendlich vielen Punkten}
\SecTitle{5.}{Ueber Punktmengen mit unendlich vielen Punkten.}

Eine unendliche Reihe von Punkten
\[\mathfrak{p}_0, \; \mathfrak{p}_1, \; \mathfrak{p}_2, \ldots\]
mit der Eigenschaft, dass zu jeder positiven Grösse $\varepsilon$ ein \Example{40}Index $l$ existirt, so dass die Spannen von $\mathfrak{p}_l$ nach allen folgenden Punkten
\[\mathfrak{p}_{l+1}, \; \mathfrak{p}_{l+2}, \; \ldots\]
$< \varepsilon$ sind, convergirt nach einem bestimmten \emph{Grenzpunkte}. Denn die Voraussetzung besagt: wenn zu $\varepsilon$ ein geeigneter Index $l$ genommen wird, sind für jede einzelne der $n$ Coordinaten ihre Werthe für $\mathfrak{p}_{l+1}, \mathfrak{p}_{l+2}, \ldots$ um weniger als $\varepsilon$ von ihrem Werthe für $\mathfrak{p}_l$ verschieden, und convergirt hiernach jede einzelne der $n$ Coordinaten in der angenommenen Reihe von Punkten nach einem bestimmten Grenzwerthe.

Unter einer \emph{\Example{64}Punktmenge} wird eine irgendwie wohldefinirte Vereinigung von lauter verschiedenen Punkten verstanden. \emph{\Example{36}Häufungsstelle} einer Punktmenge heisst jeder solche, sei es nun in ihr enthaltene oder nicht enthaltene Punkt $\mathfrak{p}$, welcher die Eigenschaft hat, dass, wie klein auch eine positive Grösse $\varepsilon$ angenommen werden mag, die Punktmenge mindestens einen, von $\mathfrak{p}$ verschiedenen Punkt mit einer Spanne $< \varepsilon$ von $\mathfrak{p}$ enthält.

Eine Punktmenge mit einer endlichen Anzahl von Punkten lässt immer eine einzige Anordnung nach dem Principe zu, dass von zwei Punkten stets derjenige vorangehen soll, bei dem in der Reihe der Coordinaten $x_1, \ldots x_n$ zuerst eine kleinere Grösse auftritt, d. h. also, dass ein Punkt $a_1, \ldots a_n$ vor allen anderen Punkten $b_1, \ldots b_n$ aufgeführt wird, bei welchen die erste nicht verschwindende der Differenzen $b_1 - a_1, \ldots b_n - a_n$ positiv ausfällt.

{\itshape Eine Punktmenge, welche in einem gegebenen Würfel mit endlicher Kante unendlich viele Punkte enthält, besitzt in \Pg{6}dem Würfel mindestens eine Häufungsstelle. \textup{(Ein Theorem von Weierstrass.)}\par}

Es ist für den Beweis eine unbegrenzte Reihe von wachsenden positiven ganzen Zahlen zu Hülfe zu nehmen:
\[\Omega_0 = 1, \; \Omega_1, \; \Omega_2, \; \ldots,\]
welche mit 1 beginnen und in der jede spätere Zahl ein Vielfaches der ihr vorangehenden sein muss, wie etwa die Reihe der sämmtlichen Potenzen von 2 von der nullten an.

Es sei $P$ die Punktmenge, und sie habe unendlich viele ihrer Punkte in dem Würfel mit $\mathfrak{p}_0$ als Mittelpunkt und der Kante $2t$ liegen. Das Intervall von $-t$ bis $t$ von der Breite $2t$ werde in $\Omega_1$ an einander anschliessende Intervalle je von der Breite $\frac{2t}{\Omega_1}$ getheilt, und jedes dieser Intervalle immer mit Einschluss seiner beiden Grenzen aufgefasst. Wird jede der $n$ relativen Coordinaten eines unbestimmten Punktes $\mathfrak{x}$ in Bezug auf den Punkt $\mathfrak{p}_0$ auf je ein einziges dieser $\Omega_1$ Intervalle verwiesen, so wird dadurch als Bereich von $\mathfrak{x}$ ein Würfel von der Kante $\frac{2t}{\Omega_1}$ definirt, in welchem also alle Punkte vom Mittelpunkte eine Spanne $\leq \frac{t}{\Omega_1}$ haben. Solcher Würfel von der Kante $\frac{2t}{\Omega_1}$ sind, indem $\Omega_1$ Intervalle zur Verfügung stehen, im Ganzen $\Omega_1^n$ vorhanden, und diese setzen, wobei sie auch unter einander Punkte gemeinsam haben, genau den Ausgangswürfel zusammen. Indem nun die vorausgesetzte Punktmenge $P$ in diesem ersten Würfel unendlich viele Punkte liegen haben sollte, wird sie auch in einem oder in mehreren der in \Example{15}beschränkter Anzahl vorhandenen neuen Würfel, welche vereinigt den ersten ergeben, unendlich viele Punkte enthalten müssen. Es mögen alle von den neuen Würfeln, bei welchen sich solches ereignet, bestimmt und es möge aus ihrer Mitte ein Würfel ausgewählt werden, nach sicherem Principe, etwa indem den Mittelpunkten der Würfel die oben erwähnte Anordnung nach der Grösse der Coordinaten mit Berücksichtigung von deren Numerirung ertheilt, und sodann derjenige Würfel ausgewählt wird, dessen Mittelpunkt bei dieser Anordnung als erster Punkt auftritt. Der Mittelpunkt des ausgewählten Würfels von der Kante $\frac{2t}{\Omega_1}$ heisse $\mathfrak{p}_1$.

Wie nun mit Rücksicht auf die gegebene Punktmenge $P$ aus $\mathfrak{p}_0$ und der Grösse $2t$ unter Benutzung des Verhältnisses $\Omega_1 : 1$ der Punkt $\mathfrak{p}_1$ gewonnen ist, nach demselben Verfahren kann aus $\mathfrak{p}_1$ und $\frac{2t}{\Omega_1}$ unter Benutzung des Verhältnisses $\Omega_2 : \Omega_1$ ein bestimmter Punkt $\mathfrak{p}_2$ \Pg{7}ermittelt werden, u. s. f. Es ist so durch ein bestimmtes Gesetz eine unbegrenzte Reihe von Punkten definirt:
\[\mathfrak{p}_0, \; \mathfrak{p}_1, \; \mathfrak{p}_2, \; \ldots\]
Dabei ist dann für jeden in Betracht kommenden Index $l$ die Spanne von $\mathfrak{p}_l$ nach $\mathfrak{p}_{l+1}, \mathfrak{p}_{l+2} \ldots$ stets $< \frac{t}{\Omega_l}$. Indem die Zahlen $\Omega_0, \Omega_1, \Omega_2, \ldots$ fortwährend wachsen, convergirt infolge dieses Umstandes die Reihe $\mathfrak{p}_0, \mathfrak{p}_1, \mathfrak{p}_2, \ldots$ nach einem bestimmten Grenzpunkte $\mathfrak{p}$. Dann ist die Spanne von $\mathfrak{p}$ nach $\mathfrak{p}_l$ immer $\leq \frac{t}{\Omega_l}$, da sie offenbar keine bestimmte Grösse $> \frac{t}{\Omega_l}$ sein kann; und weil dieses auch für $l = 0$ gilt, ist $\mathfrak{p}$ ein Punkt im Ausgangswürfel. Wie nun jeder Punkt $\mathfrak{p}_l$ zu bestimmen ist, enthält die Punktmenge $P$ unendlich viele Punkte, darunter also auch von $\mathfrak{p}$ verschiedene Punkte, mit einer Spanne $\leq \frac{t}{\Omega_l}$ von $\mathfrak{p}_l$, und eine solche bedeutet nach dem soeben Bemerkten jedenfalls eine Spanne $\leq \frac{2t}{\Omega_l}$ von $\mathfrak{p}$. Indem $\frac{2t}{\Omega_l}$ mit wachsendem Index $l$ kleiner als jede positive Grösse $\varepsilon$ wird, erweist sich dadurch $\mathfrak{p}$ als eine Häufungsstelle für die Punktmenge $P$.

\setcounter{footnote}{0}\PaperStart{9}{6. Untere Grenze für einhellige Distanzcoefficienten}
\SecTitle{6.}{Untere Grenze für einhellige Distanzcoefficienten.}

Der Bereich der Punkte mit einer Spanne Eins vom Nullpunkte, $\mathfrak{W}$, zerlegt sich unmittelbar in $2n$ Bereiche, von denen ein jeder durch eine Gleichung und $2n - 2$ Ungleichungen definirt wird. Der alle diese $2n$ Bereiche umfassende Ausdruck lautet:
\[x_h = \vartheta_h, \quad -1 \leq x_{h_1} \leq 1, \quad \ldots -1 \leq x_{h_{n-1}} \leq 1,\]
unter $h$ eine der Zahlen $1, \ldots n$, unter $h_1, \ldots h_{n-1}$ sodann die übrigen dieser Zahlen und unter $\vartheta_h$ entweder $1$ oder $-1$ verstanden.

Diese Bereiche sollen nun weiter zerlegt werden. Es bedeute $\Omega$ irgend eine positive ganze Zahl. Das Intervall von $-1$ bis $1$ werde in $\Omega$ an einander anschliessende Intervalle je von der Breite $\frac{2}{\Omega}$ getheilt, und man lasse ein jedes der $n - 1$ Zeichen $w_{h_1}, \ldots w_{h_{n-1}}$, unabhängig von den anderen, die sämmtlichen Mitten dieser $\Omega$ Intervalle, also die Grössen
\[-1 + \frac{1}{\Omega}, \quad -1 + \frac{3}{\Omega}, \ldots 1 - \frac{3}{\Omega}, \quad 1 - \frac{1}{\Omega}\]
bedeuten; ferner verstehe man unter $\vartheta_{h_1}, \ldots \vartheta_{h_{n-1}}$ jedesmal von Neuem entweder $1$ oder $-1$. Dann ergeben die insgesammt $2n(2\Omega)^{n-1}$ Bereiche, deren Ausdruck \Pg{8}
\[x_h = \vartheta_h, \quad 0 \leq \vartheta_{h_1}(x_{h_1} - w_{h_1}) \leq \frac{1}{\Omega}, \; \ldots \; 0 \leq \vartheta_{h_{n-1}}(x_{h_{n-1}} - w_{h_{n-1}}) \leq \frac{1}{\Omega}\]
ist, vereinigt genau den Bereich $\mathfrak{W}$. Jeder der hier construirten Theilbereiche ist so beschaffen, dass die Spanne von irgend einem Punkte nach irgend einem anderen in ihm niemals $\frac{1}{\Omega}$ übersteigt. Ferner enthält jeder dieser Bereiche einen der $2n\Omega^{n-1}$ Punkte:
\[x_h = \vartheta_h, \quad x_{h_1} = w_{h_1}, \; \ldots \; x_{h_{n-1}} = w_{h_{n-1}};\]
es wird also jeder beliebige Punkt $\mathfrak{x}$ aus $\mathfrak{W}$ von mindestens einem dieser besonderen Punkte in endlicher Anzahl eine Spanne $\leq \frac{1}{\Omega}$ haben, und dann wird nach \Go{\Here-7}{4.} die Strahldistanz $S(\mathfrak{o}\mathfrak{x})$ vom Nullpunkte $\mathfrak{o}$ nach $\mathfrak{x}$ gewiss nicht um mehr als $\frac{G}{\Omega}$ unter der Strahldistanz von $\mathfrak{o}$ nach diesem besonderen Punkte liegen. Es bezieht sich diese Betrachtung auf einhellige Strahldistanzen.

Es mögen nun unter diesen besonderen Punkten in endlicher Anzahl diejenigen aufgesucht werden, nach welchen die Strahldistanz von $\mathfrak{o}$ am kleinsten ausfällt; diese Punkte mögen $(\mathfrak{p}_\Omega)$ heissen, und $S(\mathfrak{o}\mathfrak{p}_\Omega)$ sei ihre Strahldistanz von $\mathfrak{o}$. Dann wird für jeden beliebigen Punkt $\mathfrak{x}$ in $\mathfrak{W}$ sein:
\[S(\mathfrak{o}\mathfrak{x}_\Omega)\Sic{2} \geq S(\mathfrak{o}\mathfrak{p}_\Omega) - \frac{G}{\Omega}.\]

Nun stelle man sich die unendliche Reihe der Gruppen von Punkten
\[(\mathfrak{p}_1), \; (\mathfrak{p}_2), \; (\mathfrak{p}_3), \; \ldots\]
für alle positiven ganzen Zahlen $\Omega$ vor, so sind nur zwei Möglichkeiten denkbar. Entweder treten in diesen Gruppen nur eine endliche Anzahl verschiedener Punkte auf; dann muss mindestens einer dieser Punkte darin sich unendlich oft wiederholen, und es sei $\mathfrak{p}$ ein solcher Punkt. Oder aber in diesen Gruppen ist eine Punktmenge mit unendlich vielen Punkten definirt. Dann muss es nach \Go{\Here-8}{5.}, da alle diese Punkte einem Würfel von endlicher Kante angehören, mindestens \emph{eine} Häufungsstelle für diese Punkte geben, und es bedeute $\mathfrak{p}$ nun eine solche Stelle. In beiden Fällen hat dann $\mathfrak{p}$ die Eigenschaft, dass, wie eine ganze Zahl $\Omega$ und eine positive Grösse $\varepsilon$ auch angenommen werden mögen, selbst wenn man jene Gruppen erst von der $\Omega$\textsuperscript{ten} an betrachtet, in ihnen immer noch mindestens ein Punkt mit einer Spanne $< \varepsilon$ von $\mathfrak{p}$ vorhanden ist. Indem die Spanne von $\mathfrak{o}$ nach diesem Punkte Eins sein wird, weil er zu $\mathfrak{W}$ gehört, ergiebt sich für $\mathfrak{p}$ dadurch $1 - \varepsilon < E(\mathfrak{o}\mathfrak{p}) < 1 + \varepsilon$; und ferner wird für jeden Punkt $\mathfrak{x}$ in $\mathfrak{W}$:
\[S(\mathfrak{o}\mathfrak{x}) > S(\mathfrak{o}\mathfrak{p}) - G\left(\frac{1}{\Omega} + \varepsilon\right)\]
\Pg{9}sein müssen. Nun bedeuten $E(\mathfrak{o}\mathfrak{p})$ und $S(\mathfrak{o}\mathfrak{p})$ bestimmte Werthe. Wäre der erstere von Eins verschieden, so könnte $\varepsilon$ so klein angenommen werden, dass sich hier ein Widerspruch herausstellte; also gehört $\mathfrak{p}$ ebenfalls zu $\mathfrak{W}$ und ist daher gewiss von $\mathfrak{o}$ verschieden. Wäre ferner für irgend einen bestimmten Punkt $\mathfrak{x}$ in $\mathfrak{W}$: $S(\mathfrak{o}\mathfrak{p}) > S(\mathfrak{o}\mathfrak{x})$, so könnte $\Omega$ so gross und $\varepsilon$ so klein gewählt werden, dass an zweiter Stelle ein Widerspruch aufträte. Also muss für jeden Punkt $\mathfrak{x}$ in $\mathfrak{W}$ sein:
\[S(\mathfrak{o}\mathfrak{x}) \geq S(\mathfrak{o}\mathfrak{p}).\]

Da nun $\mathfrak{p}$ von $\mathfrak{o}$ verschieden ist, muss $S(\mathfrak{o}\mathfrak{p})$ nach der allerersten Festsetzung in \Go{\Here-4}{1.} von Null verschieden und positiv sein, und danach existirt gewiss eine wesentlich positive Grösse $g$ von solcher Art, dass die Strahldistanzen $S(\mathfrak{o}\mathfrak{x})$ für alle Punkte $\mathfrak{x}$ in $\mathfrak{W}$, also die Distanzcoefficienten durchweg $\geq g$ sind. (Vgl. \Go{\Here-32}{29.})

Der Satz in \Go{\Here-6}{3.} und dieses Resultat nun führen auf die folgenden Ungleichungen, von denen vielfach Gebrauch gemacht werden wird:
\[g E(\mathfrak{a}\mathfrak{b}) \leq S(\mathfrak{a}\mathfrak{b}) \leq G E(\mathfrak{a}\mathfrak{b}),\]
oder:
\[\frac{1}{G} S(\mathfrak{a}\mathfrak{b}) \leq E(\mathfrak{a}\mathfrak{b}) \leq \frac{1}{g} S(\mathfrak{a}\mathfrak{b}).\]

\setcounter{footnote}{0}\PaperStart{10}{7. Die Aichfläche und der Aichkörper von Strahldistanzen}
\SecTitle{7.}{Die \Example{3}Aichfläche und der \Example{4}Aichkörper von Strahldistanzen.}

Es mögen wieder unter $S(\mathfrak{a}\mathfrak{b})$ irgend welche Strahldistanzen verstanden werden. Es liegt dann in jeder Richtung vom Nullpunkte $\mathfrak{o}$ aus ein einziger Punkt $\mathfrak{x}$, für den $S(\mathfrak{o}\mathfrak{x}) = 1$ ist. Dieser Punkt ist dadurch gegeben, dass für ihn $E(\mathfrak{o}\mathfrak{x})$, die Spanne vom Nullpunkte aus, gleich dem reciproken Werthe des Distanzcoefficienten der betreffenden Richtung sein muss. Andererseits erscheint dieser Punkt hierdurch geeignet, allein durch seine Lage auf den bezüglichen Distanzcoefficienten schliessen zu lassen, und durch alle Punkte von dieser Bedeutung in allen möglichen Richtungen vom Nullpunkte aus, werden daher alle möglichen Distanzcoefficienten und damit auch alle möglichen Werthe $S(\mathfrak{a}\mathfrak{b})$ festgelegt sein. Die Menge dieser Punkte $\mathfrak{x}$, für welche $S(\mathfrak{o}\mathfrak{x}) = 1$ ist, möge die \emph{Aich\Example{24}fläche} der Strahldistanzen $S(\mathfrak{a}\mathfrak{b})$ heissen. Der Bereich $\mathfrak{W}$ stellt eine specielle solche Aichfläche vor.

Ferner möge die Menge derjenigen Punkte $\mathfrak{x}$, für welche $S(\mathfrak{o}\mathfrak{x}) \leq 1$ ist, der \emph{Aichkörper} der Strahldistanzen $S(\mathfrak{a}\mathfrak{b})$ heissen. Die Aichfläche und der Aichkörper bestimmen einander gegenseitig, indem in jeder Richtung vom Nullpunkte aus ein einziger Punkt der Aichfläche \Pg{10}und alle Punkte mit nicht grösserer Spanne von $\mathfrak{o}$ als dieser eine Punkt dem Aichkörper angehören; dazu enthält der Aichkörper noch den Nullpunkt selbst.

Umgekehrt gehören zu jeder Punktmenge, welche die Eigenschaft hat, dass ihr in jeder Richtung vom Nullpunkte aus ein einziger Punkt, der Nullpunkt selbst aber nicht angehört, ganz bestimmte Strahldistanzen $S(\mathfrak{a}\mathfrak{b})$, für welche die Punktmenge als die Aichfläche erscheint.

Es soll der Ausdruck gebraucht werden: Eine Punktmenge $Q$ \emph{reproducire} um einen Punkt $\mathfrak{b}$ in einem Verhältnisse $t : 1$ eine zweite Punktmenge $P$ um einen Punkt $\mathfrak{a}$ (wobei $t$ positiv zu denken ist), wenn die Werthsysteme der relativen Coordinaten in Bezug auf $\mathfrak{a}$ für die Punkte von $P$, mit $t$ multiplicirt, genau die Werthsysteme der relativen Coordinaten in Bezug auf $\mathfrak{b}$ für die Punkte von $Q$ ergeben. Wenn dabei $\mathfrak{b}$ und $\mathfrak{a}$ identisch sind, soll die Herleitung von $Q$ aus $P$ auch als \emph{Dilatation} der Punktmenge $P$ von $\mathfrak{a}$ aus im Verhältnisse $t : 1$ bezeichnet werden.

Die Menge derjenigen Punkte $\mathfrak{x}$, welche einer Beziehung
\[S(\mathfrak{a}\mathfrak{x}) = t (\leq t) \text{ oder } S(\mathfrak{x}\mathfrak{a}) = t (\leq t)\]
genügen, unter $\mathfrak{a}$ einen festen Punkt und unter $t$ eine positive Grösse verstanden, soll die \emph{Fläche} (der \emph{Körper}) der Strahldistanz $t$ (der Strahldistanzen $\leq t$) \emph{von} dem Punkte $\mathfrak{a}$ beziehlich \emph{nach} dem Punkte $\mathfrak{a}$ heissen.

{\itshape Die Fläche der Strahldistanz $t$ (der Körper der Strahldistanzen $\leq t$) von einem Punkte $\mathfrak{a}$ reproducirt um $\mathfrak{a}$ im Verhältniss $t : 1$ die Aichfläche (den Aichkörper) der Strahldistanzen um den Nullpunkt.\par}

Wird ein Punkt $\mathfrak{a}$ festgehalten, so gehört zu jedem Punkte $\mathfrak{x}$ ein bestimmter Punkt $\mathfrak{x}^*$, der in Bezug auf $\mathfrak{a}$ dieselben relativen Coordinaten hat wie $\mathfrak{a}$ in Bezug auf $\mathfrak{x}$. Es ist dann $S(\mathfrak{x}^*\mathfrak{a}) = S(\mathfrak{a}\mathfrak{x})$. Die Beziehung von $\mathfrak{x}$ und $\mathfrak{x}^*$ ist eine gegenseitige; $\mathfrak{x}^*$ soll der zu $\mathfrak{x}$ in Bezug auf $\mathfrak{a}$ \emph{symmetrische} Punkt heissen. Der Punkt $\mathfrak{x}^*$ ist von $\mathfrak{a}$ verschieden, wenn es $\mathfrak{x}$ ist, und dann hängt die Richtung $\mathfrak{a}\mathfrak{x}^*$ allein von der Richtung $\mathfrak{a}\mathfrak{x}$ ab; zwei solche Richtungen sollen \emph{entgegengesetzt} heissen. Endlich sollen zwei Punktmengen zu einander symmetrisch in Bezug auf $\mathfrak{a}$ heissen, wenn die eine genau aus den, zu den Punkten der anderen in Bezug auf $\mathfrak{a}$ symmetrischen Punkten besteht.

{\itshape Die Fläche der Strahldistanz $t$ (der Körper der Strahldistanzen $\leq t$) nach einem Punkte $\mathfrak{a}$ ist der Fläche der Strahl\Pg{11}distanz $t$ (dem Körper der Strahldistanzen $\leq t$) von dem Punkte $\mathfrak{a}$ in Bezug auf $\mathfrak{a}$ symmetrisch.\par}

Von einer Punktmenge, die zu sich selbst symmetrisch in Bezug auf einen Punkt $\mathfrak{a}$ ist, soll gesagt werden, sie habe den Punkt $\mathfrak{a}$ als \emph{Mittelpunkt}.

Dass zwischen $S(\mathfrak{a}\mathfrak{b})$ und $S(\mathfrak{b}\mathfrak{a})$ bei beliebigen Punkten $\mathfrak{a}$ und $\mathfrak{b}$ immer Gleichheit bestehe, ist offenbar gleichbedeutend mit der Forderung, dass zu je zwei entgegengesetzten Richtungen immer derselbe Distanzcoefficient gehöre. Solches wird dann und nur dann der Fall sein, wenn die Aichfläche der Strahldistanzen zu sich selbst symmetrisch in Bezug auf den Nullpunkt ist, den Nullpunkt als Mittelpunkt hat.

\setcounter{footnote}{0}\PaperStart{11}{8. Der Aichkörper einhelliger Strahldistanzen}
\SecTitle{8.}{Der Aichkörper einhelliger Strahldistanzen.}

Von nun an wird in diesem Kapitel nur noch von einhelligen Strahldistanzen die Rede sein. Beliebige Strahldistanzen sind nach \Go{\Here-10}{7.} immer schon durch ihre Aichfläche vollkommen festgelegt. Danach ist einleuchtend, dass die Aichfläche einhelliger Strahldistanzen besondere Eigenschaften wird darbieten müssen.

\AtKey{\Here-sub-8-I}I. Sind $\mathfrak{a}$ und $\mathfrak{b}$ mit den Coordinaten $a_1, \ldots a_n$ und $b_1, \ldots b_n$ zwei verschiedene Punkte, so heisse der Bereich der Punkte mit Coordinaten von der Form
\[(1 - t)a_1 + tb_1, \ldots (1 - t)a_n + tb_n\]
die durch $\mathfrak{a}$ und $\mathfrak{b}$ gehende \emph{gerade Linie} und der Bereich derjenigen Punkte dieser geraden Linie, für welche sowohl $1 - t \geq 0$ wie $t \geq 0$ ist, die, $\mathfrak{a}$ und $\mathfrak{b}$ verbindende \emph{Strecke} (auch die Strecke $\mathfrak{a}\mathfrak{b}$ oder von $\mathfrak{a}$ nach $\mathfrak{b}$).

Es werden hier Formeln Verwendung finden:
\[\alpha\mathfrak{a} + \cdots = \cdots + \varkappa\mathfrak{k},\]
worin $\mathfrak{a}, \ldots \mathfrak{k}$ Zeichen für Punkte und $\alpha, \ldots \varkappa$ Grössen und zwar von solcher Art sein werden, dass die Summe dieser Grössen auf jeder \Example{96}Seite der Gleichung denselben Werth ergiebt; eine solche Formel soll immer dasjenige System von $n$ Gleichungen vertreten, das aus ihr hervorgeht, wenn die Zeichen für die Punkte durchweg einmal durch die erste, $\ldots$, einmal durch die $n$\textsuperscript{te} Coordinate der Punkte ersetzt werden.

Die Eigenschaften von Strahldistanzen $S(\mathfrak{a}\mathfrak{b})$ sind dann kurz folgende: Es soll sein: $S(\mathfrak{a}\mathfrak{b}) = 0$, wenn $\mathfrak{b} - \mathfrak{a} = 0$ ist, $S(\mathfrak{a}\mathfrak{b}) > 0$, wenn $\mathfrak{b} - \mathfrak{a}$ nicht $= 0$ ist, ferner $S(\mathfrak{c}\mathfrak{d}) = tS(\mathfrak{a}\mathfrak{b})$, wenn $\mathfrak{d} - \mathfrak{c} = t(\mathfrak{b} - \mathfrak{a})$ und darin $t > 0$ ist.

\Pg{12}Für einhellige Strahldistanzen trägt nun der Aichkörper folgenden Charakter:

{\itshape Gehören irgend zwei Punkte dem Aichkörper an, so ist dasselbe mit jedem Punkte der sie verbindenden Strecke der Fall.\par}

Denn es seien $\mathfrak{y}$ und $\mathfrak{z}$ irgend zwei verschiedene Punkte im Aichkörper, $\mathfrak{w} = (1 - t)\mathfrak{y} + t\mathfrak{z}$ irgend ein Punkt der sie verbindenden Strecke, also $t$ dabei $\geq 0$ und $\leq 1$, ferner sei $\mathfrak{v}$ derjenige Punkt, für den $\mathfrak{v} - \mathfrak{o} = (1 - t)(\mathfrak{y} - \mathfrak{o})$ ist, sodass noch $\mathfrak{w} - \mathfrak{v} = t(\mathfrak{z} - \mathfrak{o})$ sein wird. Dann ist nach der Eigenschaft einhelliger Strahldistanzen:
\[S(\mathfrak{o}\mathfrak{w}) \leq S(\mathfrak{o}\mathfrak{v}) + S(\mathfrak{v}\mathfrak{w}),\]
und nach der Eigenschaft von Strahldistanzen überhaupt:
\[S(\mathfrak{o}\mathfrak{v}) = (1 - t)S(\mathfrak{o}\mathfrak{y}), \quad S(\mathfrak{v}\mathfrak{w}) = tS(\mathfrak{o}\mathfrak{z}).\]
Nach der über $\mathfrak{y}$ und $\mathfrak{z}$ gemachten Voraussetzung soll nun
\[S(\mathfrak{o}\mathfrak{y}) \leq 1, \quad S(\mathfrak{o}\mathfrak{z}) \leq 1\]
sein, und so folgt auch: $S(\mathfrak{o}\mathfrak{w}) \leq (1 - t) + t = 1$. --- Wenn dabei $S(\mathfrak{o}\mathfrak{y}) < 1$, $S(\mathfrak{o}\mathfrak{z}) < 1$ ist, also $\mathfrak{y}$ und $\mathfrak{z}$ beide nicht auf der Aichfläche liegen, gilt auch dieses für jeden einzigen Punkt der $\mathfrak{y}$ und $\mathfrak{z}$ verbindenden Strecke.

Umgekehrt, wenn der Aichkörper von Strahldistanzen $S(\mathfrak{a}\mathfrak{b})$ die Eigenschaft hat, dass mit irgend zwei Punkten $\mathfrak{y}$ und $\mathfrak{z}$, die ihm, aber nicht der Aichfläche angehören, stets jeder einzige Punkt der, $\mathfrak{y}$ und $\mathfrak{z}$ verbindenden Strecke dem Aichkörper angehört, so sind die Strahldistanzen einhellig.

Denn sollte für irgend drei bestimmte Punkte $\mathfrak{a}$, $\mathfrak{b}$, $\mathfrak{c}$ einmal
\[S(\mathfrak{a}\mathfrak{c}) > S(\mathfrak{a}\mathfrak{b}) + S(\mathfrak{b}\mathfrak{c})\]
sein, so müssten, da doch die Eigenschaften von Strahldistanzen bestehen sollen, jedenfalls $\mathfrak{a}$ und $\mathfrak{c}$ von $\mathfrak{b}$ verschieden und auch die Richtungen $\mathfrak{a}\mathfrak{b}$ und $\mathfrak{b}\mathfrak{c}$ verschieden sein. Es könnte eine positive Grösse $\tau$ bestimmt werden, so dass
\[S(\mathfrak{a}\mathfrak{c}) > \tau > S(\mathfrak{a}\mathfrak{b}) + S(\mathfrak{b}\mathfrak{c})\]
wäre, und wären dann $\mathfrak{v}$ und $\mathfrak{w}$ die Punkte, für welche man
\[\mathfrak{v} - \mathfrak{o} = \frac{1}{\tau}(\mathfrak{b} - \mathfrak{a}), \quad \mathfrak{w} - \mathfrak{v} = \frac{1}{\tau}(\mathfrak{c} - \mathfrak{b})\]
hätte, so wäre $\mathfrak{v}$ von $\mathfrak{o}$ und $\mathfrak{w}$ verschieden, und nach der Eigenschaft von Strahldistanzen würde sich
\[S(\mathfrak{o}\mathfrak{v}) > 1\Sic{3}, \quad S(\mathfrak{o}\mathfrak{v}) + S(\mathfrak{v}\mathfrak{w}) < 1\]
\Pg{13}herausstellen. Zugleich wäre $t = \frac{S(\mathfrak{v}\mathfrak{w})}{S(\mathfrak{o}\mathfrak{v}) + S(\mathfrak{v}\mathfrak{w})} > 0$ und $< 1$, und für die Punkte $\mathfrak{y}$ und $\mathfrak{z}$, die den Formeln
\[\mathfrak{y} - \mathfrak{o} = \frac{\mathfrak{v} - \mathfrak{o}}{1 - t}, \quad \mathfrak{z} - \mathfrak{o} = \frac{\mathfrak{w} - \mathfrak{v}}{t}\]
genügten, fände sich
\[S(\mathfrak{o}\mathfrak{y}) = S(\mathfrak{o}\mathfrak{v}) + S(\mathfrak{v}\mathfrak{w}), \quad S(\mathfrak{o}\mathfrak{z}) = S(\mathfrak{o}\mathfrak{v}) + S(\mathfrak{v}\mathfrak{w});\]
diese Punkte wären verschieden, weil sie von $\mathfrak{o}$ aus in den verschiedenen Richtungen $\mathfrak{a}\mathfrak{b}$ und $\mathfrak{b}\mathfrak{c}$ lägen, und sie gehörten dem Aichkörper und nicht der Aichfläche an; es wäre aber $\mathfrak{w}$ ein Punkt der sie verbindenden Strecke und gehörte nicht dem Aichkörper an. Also wäre ein Widerspruch vorhanden.

\AtKey{\Here-sub-8-II}II. Unter einer \emph{Ebene} werde ein Bereich von Punkten $x_1, \ldots x_n$ verstanden, die einer Gleichung
\[\beta_0 + \beta_1 x_1 + \cdots + \beta_n x_n = 0\]
genügen, in der $\beta_0, \beta_1, \ldots \beta_n$ irgend welche Grössen und die letzten $n$ darunter nicht sämmtlich Null sind. \emph{Parallel} heissen zwei Ebenen, wenn für sie derartige Gleichungen mit denselben Grössen $\beta_1, \ldots \beta_n$ gelten. Dass eine Ebene zwei Punkte \emph{trennt}, soll besagen, ein für die Ebene verschwindender ganzer linearer Ausdruck in $x_1, \ldots x_n$ fällt für die Coordinaten des einen Punktes positiv, für die des anderen negativ aus. Wenn eine Ebene von den Punkten einer gegebenen Punktmenge keine zwei von einander trennt, soll gesagt werden, die Ebene \emph{durchschneidet nicht} die Punktmenge; wenn zudem die Ebene noch mindestens einen Punkt der Punktmenge selbst enthält, soll sie eine \emph{\Example{80}Stützebene} an die Punktmenge heissen.

Der oben gefundene Satz wird nun soweit verarbeitet werden, dass sich schliesslich (in \Go{\Here-19}{16.}) ergeben wird:

{\itshape Die Aichfläche einhelliger Strahldistanzen besitzt durch jeden ihrer Punkte mindestens eine Stützebene.\par}

Schon jetzt sei bemerkt, dass eine jede solche Ebene auch den Aichkörper nicht durchschneiden wird. Denn werden irgend zwei entgegengesetzte Richtungen aufgesucht, die der Ebene nicht angehören, d. h. also die von den Punkten in der Ebene aus ihr heraus führen, und sind $\mathfrak{a}$ und $\mathfrak{b}$ die Punkte der Aichfläche in diesen Richtungen von $\mathfrak{o}$ aus, so gehört wenigstens einer dieser Punkte nicht der Ebene an, und es sei $\mathfrak{a}$ ein solcher Punkt. Weil die Ebene $\mathfrak{a}$ und $\mathfrak{b}$ nicht trennen darf, kann sie dann von der Strecke $\mathfrak{a}\mathfrak{b}$ höchstens den einen Punkt $\mathfrak{b}$ enthalten, und weil $\mathfrak{o}$ auf dieser Strecke liegt, aber von $\mathfrak{b}$ verschieden ist, wird sie also auch $\mathfrak{o}$ nicht enthalten, und auch \Pg{14}$\mathfrak{o}$ und $\mathfrak{a}$ nicht trennen. Dass sie die Aichfläche nicht durchschneidet, ist dann damit identisch, dass sie keinen Punkt der Aichfläche von $\mathfrak{o}$ trennt, und nach der Zusammensetzung des Aichkörpers aus den Strecken von $\mathfrak{o}$ nach den Punkten der Aichfläche wird sie nun auch keinen Punkt des Aichkörpers von $\mathfrak{o}$ trennen und so auch eine Stützebene an den Aichkörper bilden, endlich von den Punkten des Aichkörpers gewiss nur solche enthalten, die zugleich der Aichfläche angehören, d. h. also \emph{für alle Punkte $\mathfrak{x}$ einer Stützebene an die Aichfläche wird $S(\mathfrak{o}\mathfrak{x}) \geq 1$ sein.}

\setcounter{footnote}{0}\PaperStart{12}{9. Die einfachsten, durch Ebenen bestimmten Bereiche}
\SecTitle{9.}{Die einfachsten, durch Ebenen bestimmten Bereiche.}

\AtKey{\Here-sub-9-I}I. Es sei eine Ebene gegeben und $\mathfrak{a}$ mit den Coordinaten $a_1, \ldots a_n$ ein der Ebene nicht angehörender Punkt. Die Gleichung der Ebene kann dann auf eine und nur eine Art in die Form
\FA{9-1}\[\alpha - \alpha_1(x_1 - a_1) - \cdots - \alpha_n(x_n - a_n) = 0 \tag{1}\]
gesetzt werden, so dass $\alpha > 0$ und
\[\operatorname{abs} \alpha_1 + \cdots + \operatorname{abs} \alpha_n = 1\]
ist. Diese Form möge die \emph{\Example{37}Hauptform} der Gleichung der Ebene für den Punkt $\mathfrak{a}$ heissen. \emph{Dabei bedeutet} dann \emph{$\alpha$ die kleinste mögliche Spanne von $\mathfrak{a}$ nach einem Punkte der Ebene.} Denn solange $\operatorname{abs}(x_1 - a_1), \ldots \operatorname{abs}(x_n - a_n)$ sämmtlich $< \alpha$ sind, fällt die linke Seite von \FR{9-1}{(1)} immer positiv aus, aber sie wird Null, wenn für jeden von Null verschiedenen unter den Coefficienten $\alpha_h$ $(h = 1, \ldots n)$ immer $x_h - a_h = \pm \alpha$ mit dem Vorzeichen von $\alpha_h$ und für jeden etwa vorhandenen verschwindenden Coefficienten $\alpha_h$ irgendwie $x_h$ der Bedingung $\operatorname{abs}(x_h - a_h) \leq \alpha$ gemäss angenommen wird.

Wenn $n$ Richtungen so beschaffen sind, dass ein erster Punkt mit $n$ weiteren Punkten in diesen Richtungen vom ersten Punkte aus nicht zusammen in einer einzigen Ebene enthalten sein kann, sollen die Richtungen $n$ \emph{\Example{85}unabhängige Richtungen} heissen.

Es seien $\mathfrak{a}, \mathfrak{a}_1, \ldots \mathfrak{a}_n$ irgend $n + 1$ Punkte, die in keiner Ebene zusammen enthalten sind. Dann bestimmen je $n$ von ihnen immer eine einzige Ebene, welcher sie alle angehören und welcher dann der letzte Punkt nicht mehr angehört. Damit die Punkte einen solchen Charakter tragen, müssen sie verschieden sein, und müssen die Richtungen von $\mathfrak{a}$ nach $\mathfrak{a}_1, \ldots \mathfrak{a}_n$ $n$ unabhängige Richtungen vorstellen. Es seien $a_1, \ldots a_n$; $a^{(k)}_1, \ldots a^{(k)}_n$ $(k = 1, \ldots n)$ die Coordinaten von $\mathfrak{a}$ und $\mathfrak{a}_k$ $(k = 1, \ldots n)$. Die über die Punkte gemachte Voraussetzung ist dann gleichbedeutend damit, dass die Determinante \Pg{15}
\[\begin{vmatrix} a_1^{(1)} - a_1, & \ldots & a_1^{(n)} - a_1 \\ \dots & \dots & \dots \\ \dots & \dots & \dots \\ \dots & \dots & \dots \\ a_n^{(1)} - a_n, & \ldots & a_n^{(n)} - a_n \end{vmatrix}\]
von Null verschieden sei. Infolge dieses Umstandes gehören dann zu jedem Punkte $\mathfrak{x}$ oder Systeme von Coordinaten $x_1, \ldots x_n$ vermöge der $n$ Gleichungen
\FA{9-2}\[x_h - a_h = y_1(a_h^{(1)} - a_h) + \cdots + y_n(a_h^{(n)} - a_h) \qquad (h = 1, \ldots n) \tag{2}\]
immer ganz bestimmte Werthe $y_1, \ldots y_n$. Nach der in \Go{\Here-11}{8.} getroffenen Festsetzung ist dieses System von $n$ Gleichungen durch die eine Formel:
\[\mathfrak{x} - \mathfrak{a} = y_1(\mathfrak{a}_1 - \mathfrak{a}) + \cdots + y_n(\mathfrak{a}_n - \mathfrak{a})\]
darzustellen.

Es möge nun \FR{9-1}{(1)} die Gleichung der die Punkte $\mathfrak{a}_1, \ldots \mathfrak{a}_n$ enthaltenden Ebene in ihrer Hauptform für den Punkt $\mathfrak{a}$ vorstellen. Werden die Ausdrücke \FR{9-2}{(2)} für die relativen Coordinaten eines beliebigen Punktes $\mathfrak{x}$ in Bezug auf $\mathfrak{a}$ in diese Gleichung eingeführt, so geht ihre linke Seite, indem sie für $\mathfrak{a}_1, \ldots \mathfrak{a}_n$ Null wird, in $(1 - y_1 - \cdots - y_n)\alpha$ über, und da nun $\alpha$ von Null verschieden ist, nimmt die Bedingung für die Punkte $\mathfrak{x}$ in dieser Ebene selbst den Ausdruck an:
\FA{9-3}\[1 - y_1 - \cdots - y_n = 0. \tag{3}\]

\AtKey{\Here-sub-9-II}II. Mit Rücksicht hierauf und auf \FR{9-2}{(2)} sind für die Punkte dieser Ebene selbst die Werthe $y_1, \ldots y_n$ offenbar unabhängig davon, welchen Punkt ausserhalb dieser Ebene der Punkt $\mathfrak{a}$ vorstellt. Der Bereich derjenigen Punkte in dieser Ebene, welche ausser \FR{9-3}{(3)} noch die Ungleichungen
\FA{9-4}\[y_1 \geq 0, \ldots y_n \geq 0 \tag{4}\]
erfüllen, wird danach von $\mathfrak{a}_1, \ldots \mathfrak{a}_n$ allein abhängen, welches hierbei beliebige $n$ Punkte sein dürfen, durch die nur eine Ebene möglich ist. Ein Bereich von dieser Entstehungsweise möge eine \emph{\Example{25}Flächenzelle} und die zu Grunde liegenden $n$ Punkte $\mathfrak{a}_1, \ldots \mathfrak{a}_n$ deren \emph{Ecken} heissen; ein solcher Bereich liegt also namentlich ganz in einer einzigen Ebene.

Mittelst der Gleichungen
\FA{9-5}\[y_1 = z_1, \quad y_2 = z_2 - z_1, \ldots y_n = z_n - z_{n-1}, \tag{5}\]
deren Determinante 1 ist, gehen die Bedingungen \FR{9-3}{(3)} und \FR{9-4}{(4)} für einen solchen Bereich über in:
\FA{9-6}\[0 \leq z_1 \leq \cdots \leq z_{n-1} \leq 1, \quad z_n = 1 \tag{6}\]
\Pg{16}dabei stellen dann $z_1, \ldots z_n$, ebenso wie es $y_1, \ldots y_n$ thaten, ganze homogene lineare Ausdrücke in $x_1 - a_1, \ldots x_n - a_n$ mit nicht verschwindender Determinante vor. Sind umgekehrt $a_1, \ldots a_n$ irgend $n$ Constanten und $z_1, \ldots z_n$ Ausdrücke der hier bezeichneten Art in $x_1 - a_1, \ldots x_n - a_n$, so führen diese Ausdrücke vermöge \FR{9-5}{(5)} zu Gleichungen wie \FR{9-2}{(2)} und damit zu bestimmten $n$ Punkten
\[a_1^{(k)}, \ldots a_n^{(k)} \qquad (k = 1, \ldots n),\]
durch die nur eine Ebene geht, und es erweisen sich dann die Ungleichungen \FR{9-6}{(6)} genau als der Ausdruck für die Flächenzelle mit diesen Punkten als Ecken.

Der Bereich derjenigen Punkte der durch \FR{9-3}{(3)} und \FR{9-4}{(4)} definirten Flächenzelle, für welche noch $y_h = 0$ ist, unter $h$ irgend eine feste der Zahlen $1, \ldots n$ verstanden, möge die $h$\textsuperscript{te} \emph{\Example{66}Randpartie} dieser Flächenzelle heissen. Für diese Punkte erfahren, wie aus \FR{9-2}{(2)} hervorgeht, die Werthe $y_1, \ldots y_n$ keine Aenderung, wenn $\mathfrak{a}$ und $\mathfrak{a}_h$ irgendwie abgeändert werden, doch so, dass $\mathfrak{a}, \mathfrak{a}_1, \ldots \mathfrak{a}_n$ nicht zusammen in eine Ebene zu liegen kommen, und hängt danach dieser Bereich von Punkten nur von den $n - 1$ Punkten $\mathfrak{a}_k$ ($k = 1, \ldots n$ mit Ausnahme von $h$) ab.

Endlich möge der Bereich derjenigen Punkte, welche die Ungleichungen:
\FA{9-7}\[\begin{gathered} y_1 \geq 0, \ldots y_n \geq 0, \\ 1 \geq y_1 + \cdots + y_n, \end{gathered} \tag{7}\]
oder, was dasselbe ist, die Ungleichungen:
\FA{9-8}\[0 \leq z_1 \leq \cdots \leq z_{n-1} \leq z_n \leq 1 \tag{8}\]
erfüllen, schlechtweg eine \emph{\Example{98}Zelle}, der Punkt $\mathfrak{a}$ deren \emph{Spitze} und die durch \FR{9-3}{(3)} und \FR{9-4}{(4)} (oder durch \FR{9-6}{(6)}) definirte Flächenzelle deren \emph{Basis} heissen. Offenbar besteht eine solche Zelle aus der Spitze, welche kein Punkt der Ebene der Basis ist, und dazu in jeder Richtung von der Spitze nach einem Punkte der Basis aus allen Punkten mit nicht grösserer Spanne von der Spitze als der Punkt der Basis. Wird $\mathfrak{a}$ festgehalten, und werden $\mathfrak{a}_1, \ldots \mathfrak{a}_n$ geändert, doch so, dass sie von $\mathfrak{a}$ verschieden und die Richtungen von $\mathfrak{a}$ nach ihnen dieselben bleiben, so bleibt auch die Gesammtheit der Richtungen von $\mathfrak{a}$ nach der Flächenzelle mit $\mathfrak{a}_1, \ldots \mathfrak{a}_n$ als Ecken ungeändert.

Wird $1 - y_1 - \cdots - y_n = y$ gesetzt, so kann die Formel nach Gleichung \FR{9-2}{(2)} geschrieben werden:
\[\mathfrak{x} = y\mathfrak{a} + y_1\mathfrak{a}_1 + \cdots + y_n\mathfrak{a}_n;\]
und hierin gehen nun die $n + 1$ Punkte $\mathfrak{a}, \mathfrak{a}_1, \ldots \mathfrak{a}_n$ in gleicher Weise ein, so dass auch an der Zelle keiner dieser Punkte an sich ausgezeichnet \Pg{17}ist. Bei einer derartigen Auffassung der Zelle mögen diese $n + 1$ Punkte die Ecken derselben heissen. Aus der letzten Formel und den Ungleichungen \FR{9-7}{(7)} ist zu entnehmen: Die Punkte $\mathfrak{x}$ der Zelle mit den Ecken $\mathfrak{a}, \mathfrak{a}_1, \ldots \mathfrak{a}_n$ oder der Flächenzelle mit den Ecken $\mathfrak{a}_1, \ldots \mathfrak{a}_n$ oder der $h$\textsuperscript{ten} Randpartie dieser Flächenzelle haben beziehungsweise die Eigenschaft, dass jede Ebene, welche die Punktmenge
\[\mathfrak{a}, \mathfrak{a}_1, \ldots \mathfrak{a}_n \text{ oder } \mathfrak{a}_1, \ldots \mathfrak{a}_n \text{ oder } \mathfrak{a}_1, \ldots \mathfrak{a}_{h-1}, \mathfrak{a}_{h+1} \ldots \mathfrak{a}_n\]
nicht durchschneidet, jedesmal auch die betreffende Punktmenge mit Hinzunahme von $\mathfrak{x}$ nicht durchschneidet.

Andererseits ist jeder Punkt $\mathfrak{x}$, der diese Eigenschaft in Bezug auf die Ebenen $y = 0, y_1 = 0, \ldots y_n = 0$ oder in Bezug auf alle Ebenen $y = \text{const.}, y_1 = 0, \ldots y_n = 0$, oder in Bezug auf alle Ebenen $y = \text{const.}, y_h = \text{const.}, y_1 = 0, \ldots y_{h-1} = 0, y_{h+1} = 0, \ldots y_n = 0$ besitzt, ein Punkt in dem ersten oder zweiten oder dritten jener Bereiche. Aus der vorigen Bemerkung folgt auch, dass an diesen Bereichen die zu ihrer Ableitung dienenden und in ihnen enthaltenen $n + 1$ oder $n$ oder $n - 1$ Punkte so ausgezeichnet sind, dass sie sich aus den Bereichen eindeutig ergeben. Beispielsweise kann die Flächenzelle mit den Ecken $\mathfrak{a}_1, \ldots \mathfrak{a}_n$ nicht zugleich eine Flächenzelle mit einem anderen Systeme von Ecken $\mathfrak{b}_1, \ldots \mathfrak{b}_n$ sein. Denn käme unter den letzteren Punkten etwa $\mathfrak{a}_h$ nicht vor, so müssten, da wegen \FR{9-3}{(3)} und \FR{9-4}{(4)} in dieser Flächenzelle die Gleichung $y_h = 1$ nur für \emph{einen} Punkt, nämlich für $\mathfrak{a}_h$, gilt, die Werthe von $y_h$ für die Punkte $\mathfrak{b}_1, \ldots \mathfrak{b}_n$ durchweg $< 1$ sein, und dann könnte eine solche Ebene $y_h = \text{const.}$ angegeben werden, welche die Punktmenge $\mathfrak{b}_1, \ldots \mathfrak{b}_n$ nicht durchschneidet, aber $\mathfrak{a}_h$ von diesen Punkten trennt; also gehörte $\mathfrak{a}_h$ nicht der Flächenzelle mit den Ecken $\mathfrak{b}_1, \ldots \mathfrak{b}_n$ an.

\setcounter{footnote}{0}\PaperStart{13}{10. Zellen im Aichkörper}
\SecTitle{10.}{Zellen im Aichkörper.}

Der in \Go{\Here-sub-8-I}{8. I.} bewiesene Satz lässt folgende Verallgemeinerung zu:

{\itshape Eine Zelle mit der Spitze im Nullpunkte und den $n$ Basisecken auf der Aichfläche gehört mit jedem Punkte dem Aichkörper an.\par}

Denn es seien in irgend $n$ unabhängigen Richtungen von $\mathfrak{o}$ aus $\mathfrak{a}_1, \ldots \mathfrak{a}_n$ die Punkte auf der Aichfläche, für die also:
\[S(\mathfrak{o}\mathfrak{a}_1) = 1, \ldots S(\mathfrak{o}\mathfrak{a}_n) = 1\]
ist. Dann gehört nach \Go{\Here-12}{9.} zu jedem beliebigen Punkte $\mathfrak{x}$ ein einziges Werthsystem $y_1, \ldots y_n$, welches der Formel \Pg{18}
\[\mathfrak{x} - \mathfrak{o} = y_1(\mathfrak{a}_1 - \mathfrak{o}) + \cdots + y_n(\mathfrak{a}_n - \mathfrak{o})\]
genügt, die $n$ Gleichungen zusammenfasst. Für die Punkte $\mathfrak{o}, \mathfrak{a}_1, \ldots \mathfrak{a}_n$ können diese Werthsysteme $y_1, \ldots y_n$ offenbar keine anderen sein als:
\[0, 0, \ldots 0; \quad 1, 0, \ldots 0; \ldots 0, 0, \ldots 1.\]

Die Zelle mit $\mathfrak{o}$ als Spitze und $\mathfrak{a}_1, \ldots \mathfrak{a}_n$ als Basisecken ist nun der Bereich derjenigen Punkte $\mathfrak{x}$, für die man
\[y_1 \geq 0, \ldots y_n \geq 0, \quad y_1 + \cdots + y_n \leq 1\]
hat. Es sei $\mathfrak{x}$ irgend ein Punkt dieser Zelle, und es bedeute sodann $\mathfrak{x}_h$ für $h = 1, \ldots n - 1$ jedesmal denjenigen Punkt, für den die ersten $h$ der ihm zugehörigen Werthe $y_1, \ldots y_n$ dieselben sind wie für $\mathfrak{x}$ und die übrigen dieser Werthe sämmtlich gleich Null. Dann wird nach der Eigenschaft einhelliger Strahldistanzen sein:
\[S(\mathfrak{o}\mathfrak{x}) \leq S(\mathfrak{o}\mathfrak{x}_1) + S(\mathfrak{x}_1\mathfrak{x}_2) + \cdots + S(\mathfrak{x}_{n-1}\mathfrak{x}).\]
In dem $h$\textsuperscript{ten} der rechts stehenden Ausdrücke ($h = 1, \ldots n$) erweisen sich nun die relativen Coordinaten des zweiten Punktes in Bezug auf den ersten gleich den relativen Coordinaten von $\mathfrak{a}_h$ in Bezug auf $\mathfrak{o}$, multiplicirt mit $y_h$, und danach wird dieser Ausdruck, weil $y_h \geq 0$ sein soll, $= y_h S(\mathfrak{o}\mathfrak{a}_h) = y_h$ sein. Die ganze rechts stehende Summe ergiebt sich so $= y_1 + \cdots + y_n$, d. i. nach der letzten oben hingeschriebenen Bedingung für die Punkte der Zelle $\leq 1$, also findet sich $S(\mathfrak{o}\mathfrak{x}) \leq 1$.

\setcounter{footnote}{0}\PaperStart{14}{11. Die Aichfläche als Begrenzung des Aichkörpers}
\SecTitle{11.}{Die Aichfläche als \Example{12}Begrenzung des Aichkörpers.}

In \Go{\Here-8}{5.} ist auseinandergesetzt, was man unter einer Häufungsstelle einer Punktmenge versteht. Eine Punktmenge, welche alle Punkte, die Häufungsstellen von ihr sind, selbst enthält, wird \emph{\Example{1}abgeschlossen} genannt.

In Bezug auf eine irgendwie gegebene Punktmenge $P$ kann ein gegebener Punkt $\mathfrak{a}$ von dreierlei Art sein\footnote{C. Jordan, Remarques sur les intégrales définies, Journ. de Math., 4. série, tome 8, 1892, p. 72.}. Es stelle $P_1$ die Menge aller Punkte vor (soweit solche vorhanden sind), welche nicht zu $P$ gehören. Sodann stelle $P'$ die Menge aller Punkte vor (soweit solche vorhanden sind), welche Häufungsstellen für $P$ sind, und $P_1'$ die Menge aller Häufungsstellen für $P_1$ (soweit solche vorhanden sind). Es ist dabei zuzulassen, dass für eine oder zwei der Mengen $P_1, P', P_1'$ überhaupt kein Punkt vorhanden ist, was bei der folgenden Betrachtung \Pg{19}nicht stören wird; dann ist eben jeder bestimmte Punkt $\mathfrak{a}$ als nicht zu der betreffenden Menge gehörig anzusehen.

Entweder gehört $\mathfrak{a}$ zur Menge $P$, dabei aber nicht zur Menge $P_1'$ dann existirt nach dem Begriffe einer Häufungsstelle für $\mathfrak{a}$ eine positive Grösse $\varepsilon$ so, dass kein Punkt mit einer Spanne $< \varepsilon$ von $\mathfrak{a}$ zu $P_1$ gehört, jeder solche Punkt also ein Punkt von $P$ ist. In diesem Falle heisst $\mathfrak{a}$ ein \emph{\Example{42}innerer} Punkt von $P$ (oder ein Punkt \emph{im Inneren} von $P$). Dann wird zugleich ein jeder Punkt mit einer Spanne $< \varepsilon$ von $\mathfrak{a}$ ein innerer Punkt von $P$ sein.

Oder $\mathfrak{a}$ gehört zu $P_1$, aber nicht zu $P'$. Dann existirt eine positive Grösse $\varepsilon$ so, dass kein Punkt mit einer Spanne $< \varepsilon$ von $\mathfrak{a}$ zu $P$, jeder solche Punkt also zu $P_1$ gehört. In diesem Falle heisst $\mathfrak{a}$ ein \emph{\Example{8}äusserer} Punkt von $P$. Zugleich wird dann ein jeder Punkt mit einer Spanne $< \varepsilon$ von $\mathfrak{a}$ ein äusserer Punkt von $P$ sein.

Oder endlich $\mathfrak{a}$ gehört zu einer der Mengen $P$, $P_1$ und ist gleichzeitig eine Häufungsstelle der anderen dieser Mengen. Die Menge aller Punkte $\mathfrak{a}$ dieser Art heisst die \emph{Begrenzung} von $P$.

Es wird später (in \Go{\Here-23}{20.}) gezeigt werden, dass, wenn $P$ nicht gerade die Menge aller möglichen Punkte vorstellt, es immer Punkte der Begrenzung von $P$ giebt. Aber schon jetzt leuchtet ein, dass \emph{die Begrenzung einer Punktmenge $P$}, wenn sie existirt und für sie Häufungsstellen da sind, alle eigenen Häufungsstellen selbst enthalten, also \emph{immer eine abgeschlossene Punktmenge} sein wird. Denn ist $\mathfrak{a}$ ein innerer oder ein äusserer Punkt von $P$, so giebt es, wie bemerkt, eine positive Grösse $\varepsilon$ so, dass alle Punkte mit einer Spanne $< \varepsilon$ von $\mathfrak{a}$ durchweg innere oder durchweg äussere Punkte von $P$, jedenfalls also nicht Punkte der Begrenzung von $P$ sind, und danach kann ein innerer oder ein äusserer Punkt von $P$ auch niemals Häufungsstelle für die Begrenzung von $P$ sein, also sind als solche Häufungsstellen nur Punkte der Begrenzung selbst denkbar.

Wenn $P$ eine abgeschlossene Punktmenge vorstellt, ein Fall, der zumeist in Betracht kommen wird, wenn also alle Punkte von $P'$ zugleich auch Punkte von $P$ selbst sind, ist jeder einzige Punkt, der nicht zu $P$ gehört, ein äusserer Punkt von $P$, und besteht die Begrenzung von $P$ genau aus denjenigen Punkten von $P$, die Häufungsstellen der äusseren Punkte von $P$ sind.

Der Aichkörper einhelliger Strahldistanzen stellt eine abgeschlossene Punktmenge vor, und die Begrenzung derselben bildet genau die Aichfläche. Denn der Aichkörper ist der Bereich derjenigen Punkte $\mathfrak{x}$, für die $S(\mathfrak{o}\mathfrak{x}) \leq 1$ ist. Die Function $S(\mathfrak{o}\mathfrak{x})$ hat aber hier nach \Go{\Here-7}{4.} die \Pg{20}Eigenschaft, dass, wenn $\mathfrak{a}$ irgend einen Punkt und $\sigma$ eine positive Grösse bedeutet, $\operatorname{abs}(S(\mathfrak{o}\mathfrak{x}) - S(\mathfrak{o}\mathfrak{a})) < \sigma$ bleibt, solange die Spanne $E(\mathfrak{a}\mathfrak{x}) < \frac{\sigma}{G}$ ist. Danach wird zunächst \emph{jeder} Punkt $\mathfrak{a}$, für den $S(\mathfrak{o}\mathfrak{a}) > 1$ ist, ein äusserer Punkt des Aichkörpers sein, niemals ein Punkt seiner Begrenzung; also stellt der Aichkörper eine abgeschlossene Punktmenge vor. Ferner wird jeder Punkt $\mathfrak{a}$, für den $S(\mathfrak{o}\mathfrak{a}) < 1$ ist, ein innerer Punkt des Aichkörpers sein. Die Begrenzung des Aichkörpers kann nunmehr nur aus Punkten der Aichfläche bestehen; jeder Punkt $\mathfrak{a}$ der Aichfläche aber gehört zu dieser Begrenzung, indem dann die Punkte in der Richtung $\mathfrak{o}\mathfrak{a}$ von $\mathfrak{o}$ über $\mathfrak{a}$ hinaus nicht zum Aichkörper gehören.

Eine Vereinigung aus einer beschränkten Anzahl abgeschlossener Punktmengen, und ebenso die einer beschränkten Anzahl von abgeschlossenen Punktmengen gemeinsame Punktmenge stellen wieder abgeschlossene Punktmengen vor; denn jede Häufungsstelle der Vereinigung wird auch für mindestens eine der \Example{81}Theilmengen und jede Häufungsstelle der gemeinsamen Menge für jede einzelne, der dieselbe enthaltenden Mengen Häufungsstelle sein. Indem die Punktmenge, für welche ein ganzer linearer Ausdruck in $x_1, \ldots x_n \geq 0$ ausfällt, offenbar abgeschlossen ist, geht hieraus hervor, dass jede Zelle, jede Flächenzelle, jede Strecke eine abgeschlossene Punktmenge vorstellt.

Wenn eine Punktmenge ganz in einer Ebene enthalten ist, wie z. B. eine Flächenzelle, so gehört auch die Begrenzung der Menge ganz der Ebene an, und giebt es keinen einzigen inneren Punkt der Menge. Dann soll jeder Punkt $\mathfrak{a}$ der Menge, für den eine positive Grösse $\varepsilon$ vorhanden ist, so dass wenigstens in der Ebene, in der die Menge liegt, ein jeder Punkt mit einer Spanne $< \varepsilon$ von $\mathfrak{a}$ zur Menge gehört, ein \emph{\Example{43}inwendiger} Punkt der Menge heissen; und unter dem \emph{Rand} der Punktmenge sollen sämmtliche Punkte der Begrenzung der Menge verstanden werden, welche keine inwendigen Punkte der Menge sind.

\setcounter{footnote}{0}\PaperStart{15}{12. Ein Hülfssatz über die Begrenzung einer Vereinigung von Zellen}
\SecTitle{12.}{Ein \Example{39}Hülfssatz über die Begrenzung einer Vereinigung von Zellen.}

Für die weitere Untersuchung der Aichfläche einhelliger Strahldistanzen bedarf es nunmehr eines Hülfssatzes über die Begrenzung solcher Bereiche, die durch Vereinigung einer endlichen Anzahl von Zellen entstehen.

\AtKey{\Here-sub-12-I}I. Zunächst kann in Bezug auf eine einzelne Zelle, $\mathfrak{C}$, für jeden Punkt $\mathfrak{x}$ eine positive Grösse, $E(\mathfrak{x}\mathfrak{C})$, angegeben werden, von der sich \Pg{21}Folgendes aussagen lässt: In jeder Richtung von $\mathfrak{x}$ aus gehören die Punkte mit einer Spanne $< E(\mathfrak{x}\mathfrak{C})$ und $> 0$ von $\mathfrak{x}$ entweder \emph{sämmtlich} zu $\mathfrak{C}$ oder es gehört keiner dieser Punkte zu $\mathfrak{C}$.

Nämlich es seien $\mathfrak{a}, \mathfrak{a}_1, \ldots \mathfrak{a}_n$ die $n + 1$ Ecken der Zelle $\mathfrak{C}$, und $\alpha, \alpha_1, \ldots \alpha_n$ die kleinsten Spannen von diesen einzelnen Punkten nach der jedesmal durch die übrigen der Punkte gehenden Ebene; ferner seien $y, y_1, \ldots y_n$ diejenigen durch den Punkt $\mathfrak{x}$ eindeutig bestimmten Werthe, welche die Formel
\[\mathfrak{x} = y\mathfrak{a} + y_1\mathfrak{a}_1 + \cdots + y_n\mathfrak{a}_n\]
erfüllen und als Summe $1$ ergeben. Dann stellen die absoluten Beträge von $y\alpha, y_1\alpha_1, \ldots y_n\alpha_n$ die kleinsten Spannen von $\mathfrak{x}$ nach den genannten Ebenen vor, und jede dieser Grössen selbst ist regelmässig $\geq 0$ oder $< 0$, je nachdem $\mathfrak{x}$ durch die betreffende Ebene von der ausser ihr liegenden Ecke von $\mathfrak{C}$ nicht getrennt oder getrennt wird. Eine Bestimmung von $E(\mathfrak{x}\mathfrak{C})$ ergiebt sich daraus in folgender Weise mit Hülfe des Umstandes, dass die kleinsten Spannen von zwei Punkten nach einer und derselben Ebene niemals um mehr als die wechselseitige Spanne der zwei Punkte differiren können.

Gehört $\mathfrak{x}$ nicht der Zelle $\mathfrak{C}$ an, so ist mindestens eine der Grössen $y\alpha, y_1\alpha_1, \ldots y_n\alpha_n$ negativ. In diesem Falle kann für $E(\mathfrak{x}\mathfrak{C})$ das Maximum unter den absoluten Beträgen der vorhandenen negativen dieser Grössen genommen werden. Für jeden Punkt mit einer Spanne $< E(\mathfrak{x}\mathfrak{C})$ von $\mathfrak{x}$ ist dann noch mindestens eine jener Grössen negativ; $\mathfrak{x}$ ist hier ein äusserer Punkt von $\mathfrak{C}$.

Sind $y\alpha, y_1\alpha_1, \ldots y_n\alpha_n$ für $\mathfrak{x}$ sämmtlich positiv, so kann für $E(\mathfrak{x}\mathfrak{C})$ das Minimum dieser Grössen genommen werden, und für jeden Punkt mit einer Spanne $\leq E(\mathfrak{x}\mathfrak{C})$ von $\mathfrak{x}$ werden noch die entsprechenden Grössen durchweg $\geq 0$ sein; $\mathfrak{x}$ ist hier ein innerer Punkt von $\mathfrak{C}$.

Indem $y, y_1, \ldots y_n$ als Summe $1$ ergeben, also nicht sämmtlich Null sein können, bleibt allein der Fall, dass für $\mathfrak{x}$ ein Theil der Grössen $y\alpha, y_1\alpha_1, \ldots y_n\alpha_n$ Null, die übrigen dieser Grössen positiv sind, in welchem Falle in jeder Richtung von $\mathfrak{x}$ nach einem inneren Punkte von $\mathfrak{C}$ alle Punkte mit nicht grösserer Spanne von $\mathfrak{x}$ als der innere Punkt ebenfalls innere Punkte von $\mathfrak{C}$, und in der entgegengesetzten Richtung von $\mathfrak{x}$ jedesmal alle Punkte äussere Punkte von $\mathfrak{C}$ sein werden. Dann gehört $\mathfrak{x}$ der Begrenzung von $\mathfrak{C}$ an, und für $E(\mathfrak{x}\mathfrak{C})$ kann das Minimum unter den nichtverschwindenden der Grössen $y\alpha, y_1\alpha_1, \ldots y_n\alpha_n$ genommen werden. Die ganze Begrenzung von $\mathfrak{C}$ setzt sich so aus den $n + 1$ Flächenzellen mit je $n$ der Punkte $\mathfrak{a}, \mathfrak{a}_1, \ldots \mathfrak{a}_n$ als Ecken zusammen; dieselben mögen die \emph{Wände}, oder \Pg{22}auch eine darunter die \emph{Basis}, die anderen die \emph{\Example{73}Seitenwände} der Zelle heissen.

\AtKey{\Here-sub-12-II}II. Es seien eine beschränkte Anzahl, $l$, Ebenen gegeben, es sei $\mathfrak{w}$ mit den Coordinaten $w_1, \ldots w_n$ irgend ein Punkt und $\varepsilon$ irgend eine positive Grösse. Dann lässt sich in folgender Weise ein Punkt $\mathfrak{c}$ mit einer Spanne $< \varepsilon$ von $\mathfrak{w}$, der keiner dieser Ebenen angehört, ausfindig machen. Für die Ebenen bestehen $l$ Gleichungen:
\[\beta_0 + \beta_1 x_1 + \cdots + \beta_n x_n = 0,\]
und in keiner davon sind $\beta_1, \ldots \beta_n$ sämmtlich Null. Werden $l + 1$ verschiedene Werthe für $x_1$ betrachtet, so muss mindestens ein Werth darunter sein, für den $\beta_0 + \beta_1 x_1$ in allen denjenigen von diesen Gleichungen, wo $\beta_1 \gtrless 0$ ist, von Null verschieden ausfällt. Wird ein solcher Werth für $x_1$ festgehalten, und werden dazu $l + 1$ verschiedene Werthe für $x_2$ betrachtet, so muss hierunter mindestens ein Werth sein, für den $\beta_0 + \beta_1 x_1 + \beta_2 x_2$ in allen von diesen Gleichungen, wo nicht zugleich $\beta_1 = 0$, $\beta_2 = 0$ ist, von Null verschieden ausfällt u. s. f. Danach hat man nur nöthig, eine jede der Grössen $x_1, \ldots x_n$ für sich $l + 1$ solche verschiedene Werthe durchlaufen zu lassen, dass die Beträge $\operatorname{abs}(x_1 - w_1), \ldots \operatorname{abs}(x_n - w_n)$ dabei durchweg $< \varepsilon$ sind; und unter den so zu Stande kommenden $(l + 1)^n$ Systemen $x_1, \ldots x_n$ wird mindestens ein Punkt $\mathfrak{c}$ von der gewünschten Beschaffenheit auftreten.

Es sei wieder eine beschränkte Anzahl von Ebenen gegeben, und $\mathfrak{b}$ und $\mathfrak{w}$ seien zwei verschiedene Punkte und $\varepsilon$ eine positive Grösse $\leq E(\mathfrak{b}\mathfrak{w})$. Dann lässt sich ein Punkt $\mathfrak{c}$ mit einer Spanne $< \varepsilon$ von $\mathfrak{w}$ bestimmen so, dass die Strecke $\mathfrak{b}\mathfrak{c}$ in keiner dieser Ebenen ganz liegt und, ausser vielleicht in $\mathfrak{b}$, auch keinen Punkt enthält, der zweien dieser Ebenen gleichzeitig angehört.

Denn es seien $\eta_1 = 0$, $\eta_2 = 0, \ldots$ die Gleichungen derjenigen von diesen Ebenen, soweit solche vorhanden sind, welche $\mathfrak{b}$ enthalten, und $\xi_1 = 0$, $\xi_2 = 0$, $\xi_3 = 0, \ldots$ die Gleichungen der übrigen von diesen Ebenen, soweit solche vorhanden sind, ferner $\varkappa_1, \varkappa_2, \varkappa_3, \ldots$ die Werthe von $\xi_1, \xi_2, \xi_3, \ldots$ für den Punkt $\mathfrak{b}$. Die Ausdrücke
\[\frac{\xi_1}{\varkappa_1} - \frac{\xi_2}{\varkappa_2}, \quad \frac{\xi_1}{\varkappa_1} - \frac{\xi_3}{\varkappa_3}, \quad \frac{\xi_2}{\varkappa_2} - \frac{\xi_3}{\varkappa_3}, \cdots,\]
soweit sie zu bilden sind, verschwinden für den Punkt $\mathfrak{b}$, aber nicht identisch, weil die Ebenen $\xi_1 = 0$, $\xi_2 = 0$, $\xi_3 = 0, \ldots$ verschieden sein sollen. Nach dem vorher Bewiesenen kann nun ein Punkt $\mathfrak{c}$ mit einer Spanne $< \varepsilon$ von $\mathfrak{w}$ bestimmt werden, so dass für $\mathfrak{c}$ keiner dieser Ausdrücke und ferner keiner der Ausdrücke $\eta_1, \eta_2, \ldots$ verschwindet. Dann aber werden diese sämmtlichen Ausdrücke, da sie für $\mathfrak{b}$ durchweg \Pg{23}Null sind, für keinen, von $\mathfrak{b}$ verschiedenen Punkt der Strecke $\mathfrak{b}\mathfrak{c}$ verschwinden, und können danach auch für keinen solchen Punkt zwei der Ausdrücke $\xi_1$, $\xi_2$, $\xi_3$, $\ldots$ $\eta_1$, $\eta_2$, $\ldots$ zugleich verschwinden.

\AtKey{\Here-sub-12-III}III. Es möge nun ein Bereich $\mathfrak{P}$ als die Vereinigung einer endlichen Anzahl von Zellen, $\mathfrak{C}_1$, $\mathfrak{C}_2$, $\ldots$ erscheinen, d. h. es soll $\mathfrak{P}$ die Menge aller derjenigen Punkte vorstellen, welche mindestens einer der Zellen $\mathfrak{C}_1$, $\mathfrak{C}_2$, $\ldots$ angehören.

Ein Punkt $\mathfrak{a}$, der für mindestens eine der Zellen $\mathfrak{C}_1$, $\mathfrak{C}_2$, $\ldots$ ein innerer Punkt ist, ist auch immer für $\mathfrak{P}$ ein innerer Punkt. Ist ferner ein Punkt $\mathfrak{a}$ ein äusserer Punkt für jede der Zellen $\mathfrak{C}_1$, $\mathfrak{C}_2$, $\ldots$, so sei $E(\mathfrak{a}\mathfrak{P})$ das Minimum unter den Grössen $E(\mathfrak{a}\mathfrak{C}_1)$, $E(\mathfrak{a}\mathfrak{C}_2)$, $\ldots$, und dann gehört ein jeder Punkt mit einer Spanne $< E(\mathfrak{a}\mathfrak{P})$ von $\mathfrak{a}$ weder zu $\mathfrak{C}_1$, noch zu $\mathfrak{C}_2$, $\ldots$, also auch nicht zu $\mathfrak{P}$, und $\mathfrak{a}$ ist auch ein äusserer Punkt von $\mathfrak{P}$.

Der Begrenzung von $\mathfrak{P}$ kann danach ein Punkt $\mathfrak{a}$ sicherlich nur dann angehören, wenn er der Begrenzung mindestens einer der Zellen $\mathfrak{C}_1$, $\mathfrak{C}_2$, $\ldots$ angehört und für keine derselben ein innerer Punkt ist. Für die nächsten Untersuchungen ist nun folgender Satz von Bedeutung:

{\itshape Gehört ein Punkt $\mathfrak{a}$ der Begrenzung eines Bereichs $\mathfrak{P}$ an, der sich als die Vereinigung einer beschränkten Anzahl von Zellen $\mathfrak{C}_1$, $\mathfrak{C}_2$, $\ldots$ darstellt, so giebt es unter denjenigen Wänden dieser Zellen, welche $\mathfrak{a}$ enthalten, immer mindestens eine, in der ein inwendiger Punkt zur Begrenzung von $\mathfrak{P}$ gehört.\par}

Der Punkt $\mathfrak{a}$, wie er hier vorausgesetzt wird, darf für keine der Zellen $\mathfrak{C}_1$, $\mathfrak{C}_2$, $\ldots$ ein innerer Punkt sein und gehört bei mindestens einer derselben den Wänden an. Es sei $E(\mathfrak{a}\mathfrak{P})$ das Minimum unter den Grössen $E(\mathfrak{a}\mathfrak{C}_1)$, $E(\mathfrak{a}\mathfrak{C}_2)$, $\ldots$ Dann gehören in jeder Richtung von $\mathfrak{a}$ aus entweder alle Punkte mit einer Spanne $< E(\mathfrak{a}\mathfrak{P})$ von $\mathfrak{a}$ zu $\mathfrak{P}$, oder es gehört keiner dieser Punkte zu $\mathfrak{P}$. Der Begrenzung von $\mathfrak{P}$ wird danach $\mathfrak{a}$ dann und nur dann angehören, wenn es einen Punkt $\mathfrak{b}$ mit einer Spanne $< E(\mathfrak{a}\mathfrak{P})$ von $\mathfrak{a}$ giebt, der nicht zu $\mathfrak{P}$ gehört. Andernfalls wird $\mathfrak{a}$ ein innerer Punkt von $\mathfrak{P}$ sein. Wie ein solcher Punkt $\mathfrak{b}$ im ersteren Falle ermittelt werden kann, wird in \Go{\Here-sub-12-IV}{IV}. erörtert werden. Jetzt möge ein solcher Punkt $\mathfrak{b}$ einfach vorausgesetzt werden.

Nach der Entstehung der Grösse $E(\mathfrak{a}\mathfrak{P})$ haben in jeder von den Zellen $\mathfrak{C}_1$, $\mathfrak{C}_2$, $\ldots$, der $\mathfrak{a}$ nicht angehört, alle Punkte und in den übrigen von diesen Zellen jedenfalls die Wände, die $\mathfrak{a}$ nicht enthalten, in allen Punkten eine Spanne $\geq E(\mathfrak{a}\mathfrak{P})$ von $\mathfrak{a}$. Punkte mit einer Spanne $< E(\mathfrak{a}\mathfrak{P})$ von $\mathfrak{a}$ in Wänden von Zellen $\mathfrak{C}_1$, $\mathfrak{C}_2$, $\ldots$ kommen daher nur \Pg{24}in solchen von diesen Wänden vor, die auch $\mathfrak{a}$ enthalten, und können dann den Rändern dieser Wände gewiss nur angehören, wenn sie in mindestens zwei verschiedenen Ebenen liegen, welche solche, mit $\mathfrak{a}$ versehene Wände aufnehmen. Es seien $\xi_1 = 0$, $\xi_2 = 0$, $\ldots$ die Gleichungen der sämmtlichen in dieser Hinsicht in Betracht kommenden Ebenen.

Sodann sei $\mathfrak{C}$ eine solche von den Zellen $\mathfrak{C}_1$, $\mathfrak{C}_2$, $\ldots$, welche den Punkt $\mathfrak{a}$ enthält, und in der Richtung von $\mathfrak{a}$ nach irgend einem inneren Punkte von $\mathfrak{C}$ sei $\mathfrak{w}$ ein Punkt mit einer Spanne $< E(\mathfrak{a}\mathfrak{P})$ von $\mathfrak{a}$, also wieder ein innerer Punkt von $\mathfrak{C}$, und deshalb auch von $\mathfrak{P}$. Ganz dieselben Eigenschaften wie hier $\mathfrak{w}$ wird nun auch jeder beliebige Punkt $\mathfrak{c}$ haben, für welchen die Spanne $E(\mathfrak{w}\mathfrak{c}) < E(\mathfrak{w}\mathfrak{C})$ und zugleich $< E(\mathfrak{a}\mathfrak{P}) - E(\mathfrak{a}\mathfrak{w})$ ist. In diesem Spielraume aber kann nach \Go{\Here-sub-12-II}{II}. der Punkt $\mathfrak{c}$ so bestimmt werden, dass auf der Strecke $\mathfrak{b}\mathfrak{c}$, von $\mathfrak{b}$ abgesehen, in keinem Punkte zwei der Ausdrücke $\xi_1$, $\xi_2$, $\ldots$ (wenn deren Anzahl überhaupt zwei erreicht) zugleich verschwinden und auch keiner dieser Ausdrücke in $\mathfrak{b}$ und $\mathfrak{c}$ gleichzeitig Null ist.

Mit $\mathfrak{b}$ und $\mathfrak{c}$ werden nun alle Punkte der Strecke $\mathfrak{b}\mathfrak{c}$ eine Spanne $< E(\mathfrak{a}\mathfrak{P})$ von $\mathfrak{a}$ haben (Satz in \Go{\Here-11}{8.}). Auf dieser Strecke verschwinden $\xi_1$, $\xi_2$, $\ldots$ jedenfalls nur in vereinzelten Punkten. Wenn nun ein Punkt mit einer Spanne $< E(\mathfrak{a}\mathfrak{P})$ von $\mathfrak{a}$ zu $\mathfrak{P}$ gehört und für ihn $\xi_1$, $\xi_2$, $\ldots$ sämmtlich von Null verschieden sind, so gehört nach der Bildung der Grösse $E(\mathfrak{a}\mathfrak{P})$ ein jeder Punkt mit einer Spanne $< E(\mathfrak{a}\mathfrak{P})$ von $\mathfrak{a}$, für den keiner der Ausdrücke $\xi_1$, $\xi_2$, $\ldots$ ein anderes Vorzeichen hat wie für den ersten Punkt, aber diese Ausdrücke nach Belieben auch Null sein dürfen, ebenfalls zu $\mathfrak{P}$, nämlich gewiss zu denjenigen der Zellen $\mathfrak{C}_1$, $\mathfrak{C}_2$, $\ldots$, zu denen der erste Punkt gehört. Mit Rücksicht hierauf und ferner mit Rücksicht auf den Umstand, dass $\mathfrak{b}$ nicht zu $\mathfrak{P}$, wohl aber $\mathfrak{c}$ zu $\mathfrak{P}$ gehört, ist klar, dass der Punkt mit kleinster Spanne von $\mathfrak{b}$ auf der Strecke $\mathfrak{b}\mathfrak{c}$, der zu $\mathfrak{P}$ gehört, einer von jenen Punkten sein muss, in dem einer der Ausdrücke $\xi_1$, $\xi_2$, $\ldots$ verschwindet. Heisst dieser Punkt $\mathfrak{d}$, so gehört $\mathfrak{d}$ zur Begrenzung von $\mathfrak{P}$, weil alle Punkte der Strecke $\mathfrak{d}\mathfrak{b}$, von $\mathfrak{d}$ abgesehen, nicht zu $\mathfrak{P}$ gehören, und stellt, indem nur ein einziger der Ausdrücke $\xi_1$, $\xi_2$, $\ldots$ in $\mathfrak{d}$ verschwindet, einen inwendigen Punkt in einer solchen \Example{89}Wand der Zellen $\mathfrak{C}_1$, $\mathfrak{C}_2$, $\ldots$ vor, die auch $\mathfrak{a}$ enthält; damit ist der ausgesprochene Satz bewiesen.

\AtKey{\Here-sub-12-IV}IV. Ob ein Punkt $\mathfrak{b}$ mit einer Spanne $< E(\mathfrak{a}\mathfrak{P})$ von $\mathfrak{a}$ existirt, welcher nicht zu $\mathfrak{P}$ gehört, würde in folgender Weise festzustellen sein. Giebt es einen solchen Punkt $\mathfrak{b}$, so trägt jeder Punkt mit einer Spanne von $\mathfrak{b}$, die $< E(\mathfrak{b}\mathfrak{P})$ und gleichzeitig $< E(\mathfrak{a}\mathfrak{P}) - E(\mathfrak{a}\mathfrak{b})$ ist, denselben Charakter, und in diesem Spielraum wird es nach \Go{\Here-sub-12-II}{II}. immer möglich sein, einen Punkt zu finden, der in keiner der Ebenen $\xi_1 = 0$, $\xi_2 = 0$, $\ldots$ \Pg{25}liegt. Es möge $\mathfrak{b}$ bereits selbst von solcher Art sein, so dass also $\xi_1$, $\xi_2$, $\ldots$ für $\mathfrak{b}$ bestimmte Vorzeichen haben.

Dass ein Punkt mit einer Spanne $< E(\mathfrak{a}\mathfrak{P})$ von $\mathfrak{a}$ zu $\mathfrak{C}_1$ gehört, oder zu $\mathfrak{C}_2$, $\ldots$, ist jedesmal gleichbedeutend damit, dass für gewisse der Ausdrücke $\xi_1$, $\xi_2$, $\ldots$ bestimmte Vorzeichencombinationen nicht statthaben; die Gesammtheit aller denkbaren, in dieser Art sowohl bei $\mathfrak{C}_1$, wie bei $\mathfrak{C}_2$, $\ldots$ ausgeschlossenen Vorzeichencombinationen für $\xi_1$, $\xi_2$, $\ldots$ ist dann vollkommen charakteristisch für solche Punkte mit einer Spanne $< E(\mathfrak{a}\mathfrak{P})$ von $\mathfrak{a}$, die weder zu $\mathfrak{C}_1$, noch zu $\mathfrak{C}_2$, $\ldots$, also überhaupt nicht zu $\mathfrak{P}$ gehören und auch keinen der Ausdrücke $\xi_1$, $\xi_2$, $\ldots$ zu Null machen. Um das Vorhandensein eines Punktes wie $\mathfrak{b}$ zu erkennen, ist danach mit Benutzung einer jeden dieser Vorzeichencombinationen das System von Ungleichungen
\[\pm \xi_1 > 0, \ \pm \xi_2 > 0, \ \ldots\]
aufzustellen und auf seine Lösbarkeit zu prüfen. (Vgl. \Go{\Here-22}{19.}) Stellt sich dabei mindestens einmal ein lösbares System heraus, so giebt es, da diese Ungleichungen homogen in den relativen Coordinaten in Bezug auf den Punkt $\mathfrak{a}$ sind, Punkte mit jeder beliebigen Spanne von $\mathfrak{a}$, die dem betreffenden Systeme genügen, und also auch solche Punkte $\mathfrak{b}$, die darauf schliessen lassen, dass $\mathfrak{a}$ zur Begrenzung von $\mathfrak{P}$ gehört. Erweist sich keines jener Systeme als lösbar, so ist $\mathfrak{a}$ ein innerer Punkt von $\mathfrak{P}$.

\setcounter{footnote}{0}\PaperStart{16}{13. Annäherung an die Aichfläche durch eingeschriebene Flächenzellen}
\SecTitle{13.}{Annäherung an die Aichfläche durch eingeschriebene Flächenzellen.}

Wie in \Go{\Here-9}{6.} bedeute $\Omega$ irgend eine positive ganze Zahl. Der Bereich der Punkte mit der Spanne Eins vom Nullpunkte, $\mathfrak{W}$, wurde dort in die $2n(2\Omega)^{n-1}$ Bereiche vom Ausdrucke:
\[x_h = \vartheta_h, \quad 0 \leq \vartheta_{h_1}(x_{h_1} - w_{h_1}) \leq \frac{1}{\Omega}, \ \ldots \ 0 \leq \vartheta_{h_{n-1}}(x_{h_{n-1}} - w_{h_{n-1}}) \leq \frac{1}{\Omega}\]
zerlegt; darin ist jedesmal einzusetzen für $h$ eine der Zahlen $1, \ldots n$, für $h_1$, $\ldots$ $h_{n-1}$ sodann die übrigen dieser Zahlen, für jede der Grössen $\vartheta_h$, $\vartheta_{h_1}$, $\ldots$ $\vartheta_{h_{n-1}}$ entweder $1$ oder $-1$, für jede der Grössen $w_{h_1}$, $\ldots$ $w_{h_{n-1}}$ endlich irgend eine der Mitten der $\Omega$ Intervalle von der Breite $\frac{2}{\Omega}$, in welche sich das Intervall von $-1$ bis $1$ zerlegt. Jeder dieser Bereiche ist von solcher Art, dass die Spanne irgend zweier Punkte in ihm nicht $\frac{1}{\Omega}$ übersteigt. Diese Eigenschaft wird nun, wenn die Bereiche noch weiter zerlegt werden, für die neu einzuführenden Bereiche bestehen bleiben.

\Pg{26}Es zerlegt sich nun jeder dieser Bereiche sehr einfach in $(n - 1)!$ Bereiche nach den $(n - 1)!$ möglichen Anordnungen, welche für die Punkte in ihm die Ausdrücke
\[\vartheta_{h_1}(x_{h_1} - w_{h_1}), \ \ldots \ \vartheta_{h_{n-1}}(x_{h_{n-1}} - w_{h_{n-1}})\]
der Grösse nach darbieten können. Der Bereich $\mathfrak{W}$ zerlegt sich damit in die, insgesammt $n!\,2^n\Omega^{n-1}$ Bereiche:
\FA{13-1}\[x_h = \vartheta_h, \ 0 \leq \vartheta_{h_1}(x_{h_1} - w_{h_1}) \leq \cdots \leq \vartheta_{h_{n-1}}(x_{h_{n-1}} - w_{h_{n-1}}) \leq \frac{1}{\Omega}, \tag{1}\]
wo nun für $h$, $h_1$, $\ldots$ $h_{n-1}$ alle möglichen $n!$ Permutationen der Zahlen $1, 2, \ldots n$ einzutreten haben. Diese Bereiche stellen nach einer Bemerkung bei \FR{9-6}{(6)} in \Go{\Here-12}{9.} lauter \emph{Flächenzellen} vor; sie mögen die Flächenzellen $\mathfrak{E}$ heissen; sie sind nach ihrer Entstehung in ihren inwendigen Punkten durchweg von einander verschieden. Die $n$ Randpartien (vgl. \Go{\Here-12}{9.}) jeder Flächenzelle $\mathfrak{E}$ mögen nach der Ordnung der Ungleichheitszeichen in den vorstehenden Ungleichungen numerirt werden. Zu jeder Flächenzelle $\mathfrak{E}$ giebt es dann in Bezug auf jede ihrer $n$ Randpartien eine bestimmte andere solche Flächenzelle, welche mit ihr genau diese Randpartie, also auch die in derselben gelegenen $n - 1$ Ecken gemein hat. Gelten die Beziehungen \FR{13-1}{(1)} für die erste Flächenzelle $\mathfrak{E}$, so ergeben sich daraus die Beziehungen für diese andere Flächenzelle, wenn es sich um die erste Randpartie handelt, durch Einführen von $-\vartheta_{h_1}$ für $\vartheta_{h_1}$, bei der zweiten Randpartie durch Vertauschung von $h_1$ und $h_2$, $\ldots$ bei der $n - 1$\textsuperscript{ten} durch Vertauschung von $h_{n-2}$ und $h_{n-1}$, bei der $n$\textsuperscript{ten} endlich, entweder indem in \FR{13-1}{(1)} $\vartheta_{h_{n-1}}$ durch $-\vartheta_{h_{n-1}}$ ersetzt und $w_{h_{n-1}} + \frac{2\vartheta_{h_{n-1}}}{\Omega}$ anstatt $w_{h_{n-1}}$ geschrieben, oder aber, falls gerade $w_{h_{n-1}} = \vartheta_{h_{n-1}}\left(1 - \frac{1}{\Omega}\right)$ ist, indem $h_{n-1}$ mit $h$ und umgekehrt vertauscht und $w_h = \vartheta_h\left(1 - \frac{1}{\Omega}\right)$ eingeführt wird.

Nun werde die Aichfläche irgendwelcher einhelliger Strahldistanzen $S(\mathfrak{a}\mathfrak{b})$ betrachtet. Aus jeder Flächenzelle $\mathfrak{E}$ mögen diejenigen $n$ Punkte abgeleitet werden, die in den Richtungen von $\mathfrak{o}$ nach den $n$ Ecken von $\mathfrak{E}$ auf dieser Aichfläche liegen. Indem solche $n$ Richtungen immer $n$ unabhängige Richtungen vorstellen, können diese neuen $n$ Punkte wieder als Ecken einer Flächenzelle dienen; diese Flächenzellen mögen die Flächenzellen $\mathfrak{S}$ heissen; und jede solche Flächenzelle $\mathfrak{S}$ ist weiter geeignet, die Basis für eine bestimmte Zelle mit $\mathfrak{o}$ als Spitze abzugeben, die dann $\mathfrak{o}\mathfrak{S}$ heissen möge. Indem die inneren Punkte einer Zelle $\mathfrak{o}\mathfrak{S}$ in den Richtungen von $\mathfrak{o}$ nach den inwendigen Punkten von $\mathfrak{S}$ oder auch der auf $\mathfrak{S}$ führenden Flächenzelle $\mathfrak{E}$ liegen, sind ver\Pg{27}schiedene der Zellen $\mathfrak{o}\mathfrak{S}$ stets \Example{41}in ihren inneren Punkten durchaus verschieden. Der durch Vereinigung aller dieser Zellen $\mathfrak{o}\mathfrak{S}$ entstehende Bereich endlich möge der Körper $P$ heissen. Nach dem Satze in \Go{\Here-13}{10.} gehört jede Zelle $\mathfrak{o}\mathfrak{S}$ mit allen Punkten dem Aichkörper der Strahldistanzen an, und so ergiebt sich:

{\itshape Der Körper $P$ ist vollständig im Aichkörper enthalten.\par}

Durch den Satz in \Go{\Here-sub-12-III}{12. III.} erlangt man nun Aufschluss über die Begrenzung des Körpers $P$. Die Begrenzung einer einzelnen Zelle $\mathfrak{o}\mathfrak{S}$ besteht aus der Basis $\mathfrak{S}$ und $n$ Seitenwänden; letztere entsprechen den einzelnen Randpartien von $\mathfrak{S}$ in der Weise, dass sie jedesmal aus den Strecken von $\mathfrak{o}$ nach den Punkten einer solchen Randpartie zusammengesetzt erscheinen. Nach dem, was vorhin über die Flächenzellen $\mathfrak{E}$ bemerkt wurde, und nach der Ableitung der Flächenzellen $\mathfrak{S}$ aus den Flächenzellen $\mathfrak{E}$, wird nun zu jeder Zelle $\mathfrak{o}\mathfrak{S}$ in Bezug auf jede ihrer $n$ Seitenwände immer eine bestimmte andere solche Zelle vorhanden sein, welche mit ihr genau diese Seitenwand gemeinschaftlich hat. Danach kann niemals ein inwendiger Punkt $\mathfrak{a}$ in einer solchen Seitenwand der Begrenzung von $P$ angehören. Denn es seien $\mathfrak{Z}'$ und $\mathfrak{Z}''$ die Zellen $\mathfrak{o}\mathfrak{S}$, welche die betreffende Seitenwand gemeinschaftlich haben, und $\mathfrak{c}'$ und $\mathfrak{c}''$ die nicht in der Seitenwand gelegenen Ecken von $\mathfrak{Z}'$ und $\mathfrak{Z}''$. Dann gehören alle Punkte mit einer Spanne $\leq E(\mathfrak{a}\mathfrak{Z}')$ von $\mathfrak{a}$, die nicht durch die Ebene der Seitenwand von $\mathfrak{c}'$ getrennt werden, zu $\mathfrak{Z}'$, und alle Punkte mit einer Spanne $\leq E(\mathfrak{a}\mathfrak{Z}'')$ von $\mathfrak{a}$, die durch diese Ebene nicht von $\mathfrak{c}''$ getrennt werden, zu $\mathfrak{Z}''$. Da nun $\mathfrak{Z}'$ und $\mathfrak{Z}''$ keine inneren Punkte gemein haben dürfen, müssen $\mathfrak{c}'$ und $\mathfrak{c}''$ durch jene Ebene getrennt sein, und dann gehört jeder Punkt mit einer Spanne von $\mathfrak{a}$, die gleichzeitig $\leq E(\mathfrak{a}\mathfrak{Z}')$ und $\leq E(\mathfrak{a}\mathfrak{Z}'')$ ist, mindestens einer der Zellen $\mathfrak{Z}'$ und $\mathfrak{Z}''$, also immer dem Körper $P$ an, und ist also $\mathfrak{a}$ ein innerer Punkt von $P$.

Nach dem Satze in \Go{\Here-sub-12-III}{12. III.} können nunmehr nur Punkte in den Flächenzellen $\mathfrak{S}$ der Begrenzung von $P$ angehören. In jeder Richtung von $\mathfrak{o}$ aus aber giebt es immer nur einen einzigen Punkt, welcher den Flächenzellen $\mathfrak{S}$ angehört, und der alsdann gewiss ein Punkt der Begrenzung von $P$ sein wird, weil die Punkte über ihn hinaus in der Richtung dann nicht zu $P$ gehören. Sollten nämlich in einer und derselben Richtung von $\mathfrak{o}$ aus verschiedene Punkte in verschiedenen Flächenzellen $\mathfrak{S}$ vorhanden sein, so wäre doch die Anzahl dieser Punkte jedenfalls endlich, und es seien dann unter ihnen, wie sie nach der Grösse ihrer Spanne von $\mathfrak{o}$ aufeinanderfolgen, $\mathfrak{a}'$ und $\mathfrak{a}''$ zwei benachbarte Punkte, $\mathfrak{a}'$ derjenige mit kleinerer Spanne von $\mathfrak{o}$, und $\mathfrak{S}'$ und $\mathfrak{S}''$ solche von den Flächenzellen $\mathfrak{S}$, welchen diese Punkte angehörten. \Pg{28}Dann würde jeder von $\mathfrak{a}'$ und $\mathfrak{a}''$ verschiedene Punkt der Strecke $\mathfrak{a}'\mathfrak{a}''$ einerseits nicht zur Begrenzung von $P$ gehören, da er in keiner Flächenzelle $\mathfrak{S}$ läge, andererseits würde er doch dieser Begrenzung angehören, da auf einer Strecke von ihm nach irgend einem inwendigen Punkte von $\mathfrak{S}'$ alle Punkte, von den Endpunkten abgesehen, äussere Punkte von $P$ wären, indem sie von $\mathfrak{o}$ aus in Richtungen nach inwendigen Punkten von $\mathfrak{S}'$ lägen, aber doch nicht zur Zelle $\mathfrak{o}\mathfrak{S}'$ gehörten.

Es besteht so die Begrenzung des Körpers $P$ aus den sämmtlichen Flächenzellen $\mathfrak{S}$, und die Vereinigung dieser Flächenzellen bietet einen einzigen Punkt in jeder Richtung von $\mathfrak{o}$ aus dar.

\setcounter{footnote}{0}\PaperStart{17}{14. Weitere Annäherung an die Aichfläche}
\SecTitle{14.}{Weitere Annäherung an die Aichfläche.}

Es soll jetzt gezeigt werden, dass durch jede Ecke von den Flächenzellen $\mathfrak{S}$ eine Ebene geht, welche den Körper $P$ nicht durchschneidet.

Es mögen alle Punkte, welche Ecken von Flächenzellen $\mathfrak{S}$ sind, zusammengefasst und aus ihrer Mitte auf alle möglichen Arten $n$ solche herausgegriffen werden, die in $n$ unabhängigen Richtungen von $\mathfrak{o}$ aus liegen; je $n$ solche Punkte können immer mit $\mathfrak{o}$ zusammen als Ecken für eine Zelle dienen; diese neuen Zellen werden aber nicht mehr in ihren inneren Punkten durchweg verschieden sein. Die Vereinigung aller so zu bildenden Zellen möge der Körper $Q$ heissen. Der Körper $Q$ wird den Körper $P$ ganz in sich enthalten und selbst, wie dieser, nach dem Satze in \Go{\Here-13}{10.} ganz im Aichkörper enthalten sein.

Es ist nun vor Allem die Begrenzung von $Q$ festzustellen, wobei wieder der Satz in \Go{\Here-sub-12-III}{12. III.} dienlich ist. Die einzelnen Zellen, deren Vereinigung $Q$ vorstellt, besitzen jede als Begrenzung eine Basis, die $\mathfrak{o}$ nicht enthält, und dazu $n$ Seitenwände. In diesen \emph{Seitenwänden} nun kann niemals ein inwendiger Punkt zur Begrenzung von $Q$ gehören; denn indem die Ebene einer solchen Seitenwand den Punkt $\mathfrak{o}$ enthält, $\mathfrak{o}$ aber ein innerer Punkt von $P$ ist, durchschneidet die Ebene den Körper $P$, trennt also Punkte von $P$, und dann auch mindestens zwei von den Basisecken derjenigen Zellen $\mathfrak{o}\mathfrak{S}$, welchen diese Punkte angehören; zwei solche Ecken aber bestimmen, als $n+1$\textsuperscript{te} Ecke zu den $n$ Ecken in der vorausgesetzten Seitenwand genommen, zwei unter den Zellen aus $Q$, welche genau die betreffende Seitenwand und sonst keine Punkte gemein haben; und nach einer Betrachtung in \Go{\Here-16}{13.} sind dann die inwendigen Punkte der Seitenwand nothwendig innere Punkte für die Vereinigung dieser zwei Zellen, umsomehr also für den Körper $Q$, in welchen beide Zellen eingehen.

\Pg{29}Es seien $\mathfrak{o}$, $\mathfrak{a}_1, \ldots \mathfrak{a}_n$ die Ecken irgend einer der zur Ableitung von $Q$ verwandten Zellen. Hinsichtlich der \emph{Basis} mit den Ecken $\mathfrak{a}_1, \ldots \mathfrak{a}_n$ sind dann zwei Fälle zu unterscheiden:

\AtKey{\Here-sub-14-I}I. Entweder durchschneidet die Ebene dieser Basis den Körper $Q$. Dann ist, da diese Ebene $\mathfrak{o}$ nicht enthält, ein solcher Punkt von $Q$ zu finden, der durch diese Ebene von $\mathfrak{o}$ getrennt wird; der Punkt gehört mindestens einer der Zellen an, deren Vereinigung $Q$ vorstellt, und dann muss auch mindestens eine Ecke der Zelle durch die nämliche Ebene von $\mathfrak{o}$ getrennt sein. Es bedeute $\mathfrak{b}$ eine solche Ecke; dann gehört $\mathfrak{b}$ zu den Ecken der Zellen $\mathfrak{S}$. Nun wird gezeigt werden, dass die Zelle mit den Ecken $\mathfrak{b}$, $\mathfrak{a}_1, \ldots \mathfrak{a}_n$ ganz in $Q$ enthalten ist, und daraus geht dann wieder hervor, indem diese Zelle mit der Ausgangszelle die Wand mit den Ecken $\mathfrak{a}_1, \ldots \mathfrak{a}_n$ und sonst keine Punkte gemein hat, dass auch in dieser Wand kein inwendiger Punkt der Begrenzung von $Q$ angehört.

Nach \Go{\Here-12}{9.} giebt es für jeden beliebigen Punkt $\mathfrak{x}$ ganz bestimmte Werthe, für die man
\FA{14-1}\[\begin{aligned} \mathfrak{x} &= y\mathfrak{o} + y_1\mathfrak{a}_1 + \cdots + y_n\mathfrak{a}_n, \\ 1 &= y + y_1 + \cdots + y_n \end{aligned} \tag{1}\]
hat; die betreffenden Werthe für den Punkt $\mathfrak{b}$ mögen $q, q_1, \ldots q_n$ heissen. Dass die Ebene durch $\mathfrak{a}_1, \ldots \mathfrak{a}_n$, d. h. die Ebene $y = 0$ die Punkte $\mathfrak{o}$ und $\mathfrak{b}$ trennt, findet seinen Ausdruck darin, dass $q$ eine negative Grösse wird; unter den Grössen $q_1, \ldots q_n$, welche mit $q$ die Summe $1$ ergeben, muss dann mindestens eine positiv sein. Wird aus \FR{14-1}{(1)} und aus:
\FA{14-2}\[\mathfrak{b} = q\mathfrak{o} + q_1\mathfrak{a}_1 + \cdots + q_n\mathfrak{a}_n \tag{2}\]
das Zeichen $\mathfrak{o}$ eliminirt, so ergiebt sich
\[\mathfrak{x} = \frac{y}{q}\mathfrak{b} + \left(y_1 - q_1\frac{y}{q}\right)\mathfrak{a}_1 + \cdots + \left(y_n - q_n\frac{y}{q}\right)\mathfrak{a}_n,\]
wobei die Summe der Coefficienten der Punkte auf der rechten Seite wieder, wie in \FR{14-1}{(1)} und \FR{14-2}{(2)}, gleich der entsprechenden Grösse für die linke Seite, also $= 1$ sein wird. Die Punkte in der Zelle mit den Ecken $\mathfrak{b}$, $\mathfrak{a}_1, \ldots \mathfrak{a}_n$ sind nun durch die Bedingungen:
\[\frac{y}{q} \geq 0, \quad y_1 - q_1\frac{y}{q} \geq 0, \ldots y_n - q_n\frac{y}{q} \geq 0\]
charakterisirt; nach diesen ist, unter $h$ jede der Zahlen $1, \ldots n$ verstanden: $y_h \geq 0$, wenn $q_h = 0$ ist; $\frac{y_h}{q_h} \geq \frac{y}{q}$, wenn $q_h > 0$ ist; $\frac{y_h}{q_h} \leq \frac{y}{q}$, wenn $q_h < 0$ ist; und endlich ist noch $\frac{y}{q} \geq 0$.

\Pg{30}Sowie nun für einen Werth $k\ (= 1, \ldots n)$ die Grösse $q_k$ von Null verschieden ist, liegt $\mathfrak{b}$ nicht in der Ebene durch $\mathfrak{o}$ und die $n - 1$ von $\mathfrak{a}_k$ verschiedenen der Punkte $\mathfrak{a}_1, \ldots \mathfrak{a}_n$, und kommt daher unter den zur Bildung von $Q$ verwandten Zellen auch die Zelle mit den Ecken $\mathfrak{o}$, $\mathfrak{b}$, $\mathfrak{a}_h$ ($h = 1, \ldots n$ mit Ausnahme von $k$) vor. Um die Bedingungen für die Punkte dieser Zelle zu erhalten, hat man aus \FR{14-1}{(1)} und \FR{14-2}{(2)} $\mathfrak{a}_k$ zu eliminiren; dadurch entsteht die Formel
\[\begin{gathered} \mathfrak{x} = \left(y - q\frac{y_k}{q_k}\right)\mathfrak{o} + \frac{y_k}{q_k}\mathfrak{b} + \cdots + \left(y_h - q_h\frac{y_k}{q_k}\right)\mathfrak{a}_h + \cdots \\ (h = 1, \ldots n \text{ mit Ausnahme von } k), \end{gathered}\]
aus der für die Punkte dieser Zelle
\[y - q\frac{y_k}{q_k} \geq 0, \quad \frac{y_k}{q_k} \geq 0, \ldots y_h - q_h\frac{y_k}{q_k} \geq 0, \cdots \qquad (h \gtrless k)\]
folgt, d. i. $\frac{y_k}{q_k} > 0$\Sic{4} und $\frac{y_k}{q_k} \geq \frac{y}{q}$, ferner für ein $h \gtrless k$, wenn $q_h = 0$ ist, $y_h \geq 0$; wenn $q_h > 0$ ist, $\frac{y_h}{q_h} \geq \frac{y_k}{q_k}$; wenn $q_h < 0$ ist, $\frac{y_h}{q_h} < \frac{y_k}{q_k}$\Sic{5}.

Beziehen sich nun die Werthe $y, y_1, \ldots y_n$ auf einen Punkt $\mathfrak{x}$ in der Zelle mit den Ecken $\mathfrak{b}$, $\mathfrak{a}_1, \ldots \mathfrak{a}_n$, und wird unter $k$ ein solcher der Werthe $1, \ldots n$ verstanden, für den $q_k > 0$ und dabei $\frac{y_k}{q_k}$ so klein als nur möglich ist, so gehört der betreffende Punkt $\mathfrak{x}$ offenbar auch der im Vorstehenden definirten Zelle und damit dem Körper $Q$ an. Also gehört hier in der That die Zelle mit den Ecken $\mathfrak{b}$, $\mathfrak{a}_1, \ldots \mathfrak{a}_n$ vollständig dem Körper $Q$ an.

\AtKey{\Here-sub-14-II}II. Die zweite Möglichkeit für die Flächenzelle mit den Ecken $\mathfrak{a}_1, \ldots \mathfrak{a}_n$ ist, dass die Ebene dieser Flächenzelle den Körper $Q$ nicht durchschneidet. Dann ist jeder Punkt dieser Flächenzelle ein Punkt der Begrenzung von $Q$, indem in der Richtung von $\mathfrak{o}$ nach dem Punkte über ihn hinaus nur äussere Punkte von $Q$ vorhanden sind. Ferner wird für jeden inwendigen Punkt $\mathfrak{x}$ dieser Flächenzelle deren Ebene immer die \emph{einzige} Ebene durch $\mathfrak{x}$ sein, welche $Q$ nicht durchschneidet. Denn es giebt dann für $\mathfrak{x}$ immer eine solche positive Grösse $\varepsilon$, dass alle Punkte mit einer Spanne $< \varepsilon$ von $\mathfrak{x}$ in dieser Ebene ebenfalls noch der Flächenzelle angehören; der so definirte Bereich von Punkten aber würde von jeder anderen durch $\mathfrak{x}$ gelegten Ebene durchschnitten werden.

Um die Begrenzung von $Q$ zu erhalten, hat man so mit Rücksicht auf den Satz in \Go{\Here-sub-12-III}{12. III.} unter allen Zellen, aus denen $Q$ abgeleitet wird, diejenigen aufzusuchen, bei welchen die Ebene der Basis \Pg{31}die endliche Punktmenge aus den sämmtlichen Ecken der Zellen $\mathfrak{S}$ nicht durchschneidet. Die verschiedenen Ebenen, in welchen diese besonderen Zellen ihre Basis liegen haben, sind dann die für die Begrenzung von $Q$ \emph{wesentlichen} Ebenen und bestimmen diese Begrenzung folgendermassen. \emph{Erstens} muss jeder Punkt der Begrenzung von $Q$ in diesen Ebenen liegen. Nun muss in jeder Richtung von $\mathfrak{o}$ aus mindestens ein Punkt der Begrenzung von $Q$ vorhanden sein; denn jede von den zur Bildung von $Q$ verwandten Zellen, welche in der betreffenden Richtung von $\mathfrak{o}$ aus überhaupt Punkte enthält, hat in der Richtung auch einen Punkt ihrer Basis liegen und von allen derartigen Punkten ist der mit grösster Spanne von $\mathfrak{o}$ gewiss ein Punkt der Begrenzung von $Q$. Es giebt also \emph{zweitens} in jeder Richtung von $\mathfrak{o}$ aus mindestens einen Punkt in jenen Ebenen; unter allen solchen Punkten in einer und derselben Richtung von $\mathfrak{o}$, welche jenen Ebenen angehören, ist dann \emph{drittens} derjenige mit kleinster Spanne von $\mathfrak{o}$ und nur dieser ein Punkt der Begrenzung von $Q$, denn über ihn hinaus können keine Punkte von $Q$ mehr vorhanden sein, da alle jene Ebenen $Q$ nicht durchschneiden. Wenn \emph{viertens} Ebenen in beschränkter Anzahl gefordert werden, welche zusammen jeden Punkt der Begrenzung von $Q$ enthalten und dabei $Q$ niemals durchschneiden sollen, so sind die in Rede stehenden Ebenen dazu offenbar ausreichend, aber es kann auch keine jener Ebenen dabei entbehrt werden; denn jede von ihnen enthält mindestens eine Flächenzelle, welche ganz der Begrenzung von $Q$ angehört, und ist dann, wie oben bemerkt wurde, für jeden inwendigen Punkt derselben die einzige Ebene durch den Punkt, welche $Q$ nicht durchschneidet. Die Menge sämmtlicher Punkte von $Q$ in einer \Example{91}wesentlichen Stützebene von $Q$ soll als eine \emph{Wand} von $Q$ bezeichnet werden.

Die Ecken der Zellen $\mathfrak{S}$ müssen nun sämmtlich der \emph{Begrenzung} von $Q$ angehören; denn sie gehören der Begrenzung des Aichkörpers, der Aichfläche, an, und der Aichkörper enthält den Körper $Q$. Die zur Begrenzung von $Q$ wesentlichen Ebenen ergeben so Stützebenen durch sämmtliche Ecken von Zellen $\mathfrak{S}$ an den Körper $Q$, und da dieser den Körper $P$ enthält, auch an den Körper $P$.

\setcounter{footnote}{0}\PaperStart{18}{15. Annäherung an die Aichfläche vom Aeusseren des Aichkörpers her}
\SecTitle{15.}{Annäherung an die Aichfläche vom Aeusseren des Aichkörpers her.}

Der Körper $P$ war ganz in dem Aichkörper enthalten. Nun soll durch eine \emph{Dilatation} (s. \Go{\Here-10}{7.}) des Körpers $P$ vom Nullpunkte aus ein Körper gewonnen werden, der wieder seinerseits den Aichkörper enthält.

\Pg{32}Es bedeute $\mathfrak{c}$ einen beliebigen Punkt mit der Spanne Eins von $\mathfrak{o}$, also im Bereiche $\mathfrak{W}$, und es sei in der Richtung $\mathfrak{o}\mathfrak{c}$ von $\mathfrak{o}$ aus $\mathfrak{b}$ der Punkt auf der Begrenzung des Körpers $P$ und $\mathfrak{a}$ der Punkt auf der Aichfläche. Es wird dann jedenfalls $E(\mathfrak{o}\mathfrak{a}) \geq E(\mathfrak{o}\mathfrak{b})$ sein. Zu dem angegebenen Zwecke bedarf es einer oberen Grenze für das Verhältniss $\frac{E(\mathfrak{o}\mathfrak{a})}{E(\mathfrak{o}\mathfrak{b})}$ bei beliebiger Wahl der Richtung $\mathfrak{o}\mathfrak{c}$. Dieses Verhältniss wird mit dem Verhältniss der Strahldistanzen $\frac{S(\mathfrak{o}\mathfrak{a})}{S(\mathfrak{o}\mathfrak{b})}$ identisch sein.

Wie der Bereich $\mathfrak{W}$ in die Flächenzellen $\mathfrak{E}$ zerlegt wurde, hat in einer Flächenzelle $\mathfrak{E}$ eine Coordinate $x_h$ einen festen Werth ($1$ oder $-1$), und sind die übrigen der Coordinaten dem absoluten Betrage nach $\leq 1$. In der aus $\mathfrak{E}$ abgeleiteten Flächenzelle $\mathfrak{S}$ wird dann ebenfalls die Coordinate $x_h$ in jedem Punkte keinen kleineren absoluten Betrag ergeben als die übrigen Coordinaten, also für die Spanne von $\mathfrak{o}$ massgebend sein, und danach wird in einer Flächenzelle $\mathfrak{S}$ das Minimum der Spanne von $\mathfrak{o}$ gewiss bei mindestens einer der Ecken (wenn auch vielleicht noch in anderen Punkten) eintreten.

In einer und derselben Flächenzelle $\mathfrak{S}$ mit dem zu betrachtenden Punkte $\mathfrak{b}$ bedeute nun $\mathfrak{v}$ eine Ecke mit einem Minimum der Spanne von $\mathfrak{o}$, so dass gewiss $E(\mathfrak{o}\mathfrak{v}) \leq E(\mathfrak{o}\mathfrak{b})$ ist; sodann sei in der Richtung $\mathfrak{o}\mathfrak{v}$ von $\mathfrak{o}$ aus $\mathfrak{w}$ derjenige Punkt, für den $E(\mathfrak{o}\mathfrak{w}) = E(\mathfrak{o}\mathfrak{c}) = 1$ ist und $\mathfrak{u}$ derjenige Punkt, für den $E(\mathfrak{o}\mathfrak{u}) = E(\mathfrak{o}\mathfrak{a})$ ist; es ergiebt sich dann
\[\frac{E(\mathfrak{o}\mathfrak{u})}{E(\mathfrak{o}\mathfrak{v})} \geq \frac{E(\mathfrak{o}\mathfrak{a})}{E(\mathfrak{o}\mathfrak{b})},\]
und damit ist
\[\frac{S(\mathfrak{o}\mathfrak{u})}{S(\mathfrak{o}\mathfrak{v})} \geq \frac{S(\mathfrak{o}\mathfrak{a})}{S(\mathfrak{o}\mathfrak{b})}\]
identisch; ferner wird $S(\mathfrak{o}\mathfrak{u}) \geq S(\mathfrak{o}\mathfrak{v})$ sein. Da nun $\mathfrak{w}$ und $\mathfrak{c}$ in einer und derselben Flächenzelle $\mathfrak{E}$ liegen, so wird nach \Go{\Here-16}{13.} $E(\mathfrak{c}\mathfrak{w}) \leq \frac{1}{\Omega}$ sein, unter $\Omega$ die für die Flächenzellen $\mathfrak{E}$ charakteristische ganze Zahl verstanden. Nun gehen die Coordinaten von $\mathfrak{a}$ aus denen von $\mathfrak{c}$ durch Multiplication mit $E(\mathfrak{o}\mathfrak{a})$ und die Coordinaten von $\mathfrak{u}$ aus denen von $\mathfrak{w}$ durch Multiplication mit $E(\mathfrak{o}\mathfrak{u})$ hervor, und es ist $E(\mathfrak{o}\mathfrak{u}) = E(\mathfrak{o}\mathfrak{a})$. Also wird nach der Eigenschaft von Strahldistanzen
\[E(\mathfrak{a}\mathfrak{u}) = E(\mathfrak{o}\mathfrak{a})\, E(\mathfrak{c}\mathfrak{w})\]
sein. Weil ferner $\mathfrak{a}$ der Aichfläche angehört, ist $S(\mathfrak{o}\mathfrak{a}) = 1$, also nach \Go{\Here-9}{6.} $E(\mathfrak{o}\mathfrak{a}) \leq \frac{1}{g}$, und so folgt $E(\mathfrak{a}\mathfrak{u}) \leq \frac{1}{\Omega g}$ und weiter nach \Go{\Here-9}{6.} $S(\mathfrak{a}\mathfrak{u}) \leq \frac{G}{\Omega g}$. Aus $S(\mathfrak{o}\mathfrak{u}) \leq S(\mathfrak{o}\mathfrak{a}) + S(\mathfrak{a}\mathfrak{u})$ ergiebt sich sodann $S(\mathfrak{o}\mathfrak{u}) \leq 1 + \frac{G}{\Omega g}$, und indem $\mathfrak{v}$ als Ecke einer Flächenzelle $\mathfrak{S}$ wieder der Aichfläche \Pg{33}angehört, also $S(\mathfrak{o}\mathfrak{v}) = 1$ ist, endlich $1 + \frac{G}{\Omega g} \geq \frac{S(\mathfrak{o}\mathfrak{u})}{S(\mathfrak{o}\mathfrak{v})}$, welch letzteres Verhältniss $\geq \frac{S(\mathfrak{o}\mathfrak{a})}{S(\mathfrak{o}\mathfrak{b})}$ war. \emph{Danach entsteht durch Dilatation des Körpers $P$ vom Nullpunkte aus im Verhältniss $1 + \frac{G}{\Omega g} : 1$ ein Körper, der den Aichkörper ganz in sich enthält.} Dieser Körper heisse $P_1$.

Ferner sei $Q_1$ der Körper, der aus dem Körper $Q$ durch dieselbe Dilatation vom Nullpunkte aus hervorgeht. Weil der Körper $Q$ den Körper $P$ enthält, wird der Körper $Q_1$ den Körper $P_1$ und also wieder den Aichkörper enthalten. Bei der Dilatation wird aus der Begrenzung von $Q$ die Begrenzung von $Q_1$. Also sind für $Q_1$ eine beschränkte Anzahl von Ebenen vorhanden, welche Stützebenen an $Q_1$ sind, jeden Punkt der Begrenzung von $Q_1$ aufnehmen und von denen zu diesem Zwecke auch keine entbehrt werden kann; \emph{die Stützebenen an $Q_1$ aber werden solche Ebenen sein, welche den Aichkörper nicht durchschneiden.}

Für eine spätere Anwendung ist noch zu bemerken, dass, wenn der Aichkörper zu sich selbst symmetrisch in Bezug auf den Nullpunkt ist, der Körper $Q_1$ sich in derselben Weise herausstellt.

\setcounter{footnote}{0}\PaperStart{19}{16. Die Stützebenen der Aichfläche}
\SecTitle{16.}{Die Stützebenen der Aichfläche.}

Es sei, anknüpfend an die Bezeichnungen in \Go{\Here-18}{15.}, $\mathfrak{v}_1$ derjenige Punkt auf der Begrenzung von $P_1$, der bei der Dilatation von $P$ in $P_1$ aus dem Punkte $\mathfrak{v}$ entsteht, der also von $\mathfrak{o}$ aus in der Richtung $\mathfrak{o}\mathfrak{v}$ so liegt, dass $S(\mathfrak{o}\mathfrak{v}_1) = 1 + \frac{G}{\Omega g}$ ist. Der Punkt $\mathfrak{u}$, für den $\frac{S(\mathfrak{o}\mathfrak{u})}{S(\mathfrak{o}\mathfrak{v})} \geq 1$ und $\leq 1 + \frac{G}{\Omega g}$ war, gehört dann nothwendig der Strecke $\mathfrak{v}\mathfrak{v}_1$ an. Weil $\mathfrak{v}$ als Ecke einer Flächenzelle $\mathfrak{S}$ der Begrenzung von $Q$ angehört, wird $\mathfrak{v}_1$ der Begrenzung von $Q_1$ angehören, und wird also mindestens eine der wesentlichen Stützebenen von $Q_1$ durch $\mathfrak{v}_1$ gehen. Es sei nun für eine solche, durch $\mathfrak{v}_1$ gehende Ebene
\FA{16-1}\[f(\mathfrak{x}) = \beta_0 - \beta_1 x_1 - \cdots - \beta_n x_n \tag{1}\]
der daselbst verschwindende lineare Ausdruck in $x_1, \ldots x_n$ und zwar in \emph{der} Form, dass
\FA{16-2}\[\operatorname{abs} \beta_1 + \cdots + \operatorname{abs} \beta_n = 1 \tag{2}\]
und $\beta_0 > 0$ ist; die Ebene geht nicht durch den Nullpunkt. Indem diese Ebene nun nach \Go{\Here-18}{15.} den Aichkörper nicht durchschneidet, wird für jeden Punkt $\mathfrak{x}$ des Aichkörpers \Pg{34}
\FA{16-3}\[f(\mathfrak{x}) \geq 0 \qquad (S(\mathfrak{o}\mathfrak{x}) \leq 1) \tag{3}\]
sein. Sind nun $a_1, \ldots a_n$ die Coordinaten des Punktes $\mathfrak{a}$, und wird $f(\mathfrak{x})$ auf die Form
\[\beta - \beta_1 (x_1 - a_1) - \cdots - \beta_n (x_n - a_n)\]
gebracht, so wird $\beta \geq 0$ sein, weil auch $\mathfrak{a}$ einen Punkt des Aichkörpers vorstellt, und nach \Go{\Here-12}{9.} wird $\beta$ die kleinste Spanne von $\mathfrak{a}$ nach dieser Ebene bedeuten. Diese Spanne ist nun, da die Ebene durch $\mathfrak{v}_1$ geht, $\leq E(\mathfrak{a}\mathfrak{v}_1) \leq E(\mathfrak{a}\mathfrak{u}) + E(\mathfrak{u}\mathfrak{v}_1)$, und hierin ist nach \Go{\Here-18}{15.} $E(\mathfrak{a}\mathfrak{u}) \leq \frac{1}{\Omega g}$; weil ferner $\mathfrak{u}$ ein Punkt der Strecke $\mathfrak{v}\mathfrak{v}_1$ ist, ergiebt sich
\[E(\mathfrak{u}\mathfrak{v}_1) \leq E(\mathfrak{v}\mathfrak{v}_1) \leq \frac{G}{\Omega g g},\]
indem $S(\mathfrak{v}\mathfrak{v}_1) = \frac{G}{\Omega g}$ war. Schliesslich findet sich also
\FA{16-4}\[0 \leq \beta \leq \frac{1}{\Omega g} \left(1 + \frac{G}{g}\right). \tag{4}\]

Hier ist nun für $\Omega$ eine bestimmte positive ganze Zahl zu Grunde gelegt; $\mathfrak{a}$ stellt einen völlig beliebigen Punkt der Aichfläche vor, $\mathfrak{v}$ bedeutet eine, aus $\mathfrak{a}$ in gewisser Weise abgeleitete Ecke der Flächenzellen $\mathfrak{S}$. Durch die vorstehende Betrachtung sind, wenn die Wahl von $\mathfrak{v}$ und die Wahl der durch $\mathfrak{v}_1$ gehenden Stützebene an $Q_1$ auf alle hier zulässigen Arten geschieht, für $\mathfrak{a}$ eine beschränkte Anzahl ganz bestimmter Ausdrücke $f(\mathfrak{x})$ angewiesen, welche die Bedingungen bei \FR{16-2}{(2)}, \FR{16-3}{(3)} und \FR{16-4}{(4)} erfüllen. Und nun kann auf Grund der in \Go{\Here-8}{5.} auseinandergesetzten Principien geschlossen werden, dass durch den Punkt $\mathfrak{a}$ mindestens eine Stützebene an den Aichkörper vorhanden ist.

Stellt man sich die hier angewiesene Gruppe von Ausdrücken $f(\mathfrak{x})$ für $\Omega = 1$, $\Omega = 2$, u. s. f., für alle positiven ganzzahligen Werthe von $\Omega$ vor, so sind nur zwei Möglichkeiten denkbar. Entweder treten in allen diesen Gruppen zusammengenommen nur eine endliche Anzahl verschiedener Systeme $\beta_1, \ldots \beta_n$ auf, dann muss mindestens eines davon in diesen Gruppen unendlich oft wiederkehren, und es sei $\varphi_1, \ldots \varphi_n$ ein solches System; oder aber in diesen sämmtlichen Ausdrücken $f(\mathfrak{x})$ treten unendlich viele verschiedene Systeme $\beta_1, \ldots \beta_n$ auf; dann muss es für diese Systeme, weil sie immer der Bedingung \FR{16-2}{(2)} genügen, also $\operatorname{abs} \beta_1, \ldots \operatorname{abs} \beta_n$ in ihnen gewiss $\leq 1$ sind, mindestens eine Häufungsstelle geben, und es bedeute jetzt $\varphi_1, \ldots \varphi_n$ eine solche Stelle. In beiden Fällen giebt es dann, wie eine positive Grösse $\varepsilon$ und eine positive ganze Zahl $\Omega$ auch angenommen werden mögen, in jenen Gruppen, selbst wenn man sie erst von der $\Omega$\textsuperscript{ten} an betrachtet, immer noch mindestens einen Ausdruck $f(\mathfrak{x})$, in dem die Coefficienten $\beta_1, \ldots \beta_n$ die Bedingungen \Pg{35}
\FA{16-5}\[\operatorname{abs}(\varphi_1 - \beta_1) < \varepsilon, \ldots \operatorname{abs}(\varphi_n - \beta_n) < \varepsilon \tag{5}\]
erfüllen. Daraus folgt dann zunächst mit Rücksicht auf \FR{16-2}{(2)}
\[1 - n\varepsilon < \operatorname{abs} \varphi_1 + \cdots + \operatorname{abs} \varphi_n < 1 + n\varepsilon.\]
Indem die hier in Grenzen eingeschlossene Summe einen bestimmten Werth hat, $\varepsilon$ aber beliebig klein angenommen werden kann, vermag diese Summe nicht von 1 verschieden zu sein, ist also mindestens eine der Grössen $\varphi_1, \ldots \varphi_n$ von Null verschieden, und stellt so
\[- \varphi_1(x_1 - a_1) - \cdots - \varphi_n(x_n - a_n) = 0\]
eine bestimmte Ebene durch den Punkt $\mathfrak{a}$ vor.

Ist sodann $\mathfrak{x}$ irgend ein bestimmter Punkt des Aichkörpers, so folgt aus $E(\mathfrak{a}\mathfrak{x}) \leq E(\mathfrak{a}\mathfrak{o}) + E(\mathfrak{o}\mathfrak{x}) \leq \frac{2}{g}$ (vgl. 6), dass die absoluten Beträge von $\mathfrak{x}$ in Bezug auf $\mathfrak{a}$ sämmtlich $\leq \frac{2}{g}$ sind; aus \FR{16-3}{(3)}, \FR{16-4}{(4)} und \FR{16-5}{(5)} geht dann hervor, dass die linke Seite der zuletzt hingeschriebenen Gleichung für den Punkt $\mathfrak{x}$
\[\geq - \frac{1}{\Omega g}\left(1 + \frac{G}{g}\right) - \frac{2n\varepsilon}{g}\]
ausfallen muss. Indem nun diese Seite für $\mathfrak{x}$ einen ganz bestimmten Werth hat, $\Omega$ aber hier beliebig gross, $\varepsilon$ beliebig klein angenommen werden kann, vermag der betreffende Werth nicht eine negative Grösse zu sein und ist also $\geq 0$. Danach ist hier in der That eine Stützebene an den Aichkörper durch den Punkt $\mathfrak{a}$ angezeigt, der ein ganz beliebiger Punkt der Aichfläche war.

\setcounter{footnote}{0}\PaperStart{20}{17. Die nirgends concaven Flächen}
\SecTitle{17.}{Die nirgends concaven Flächen.}

\AtKey{\Here-sub-17-I}I. Es sei ein Punkt $\mathfrak{e}$ und eine Punktmenge $F$ mit folgenden Eigenschaften gegeben:

(A.) \emph{In jeder Richtung von $\mathfrak{e}$ aus soll mindestens ein Punkt von $F$ liegen} (es ist ein Punkt mit bestimmten endlichen Coordinaten und verschieden von $\mathfrak{e}$ gemeint, denn zu einer Richtung bedarf es zweier verschiedener Punkte, vgl. 2).

{\itshape (B.) Durch jeden Punkt von $F$ soll mindestens eine Ebene vorhanden sein, welche die Punktmenge $F$ nicht durchschneidet.\par}

\emph{Unter diesen Voraussetzungen gehört der Punkt $\mathfrak{e}$ gewiss nicht zu $F$}; denn es müsste sonst auch durch $\mathfrak{e}$ eine Ebene gehen, welche $F$ nicht durchschneidet. Werden aber irgend zwei einander \Pg{36}entgegengesetzte Richtungen betrachtet, die in dieser Ebene nicht vorkommen, und in diesen Richtungen von $\mathfrak{e}$ aus zwei Punkte von $F$ aufgesucht, so würde die Ebene diese Punkte trennen, also $F$ durchschneiden. Es geht daraus zugleich hervor, dass es überhaupt keine Ebene durch $\mathfrak{e}$ geben kann, welche $F$ nicht durchschneidet, und nun zeigt sich, \emph{dass in einer und derselben Richtung von $\mathfrak{e}$ aus auch niemals mehr als ein Punkt von $F$ liegen kann.} Denn gäbe es zwei verschiedene Punkte aus $F$ in derselben Richtung von $\mathfrak{e}$ aus, $\mathfrak{v}$ und $\mathfrak{w}$, so möge von $\mathfrak{e}$ aus etwa $\mathfrak{v}$ vor $\mathfrak{w}$ liegen, und es sei $\mathfrak{w}^*$ ein Punkt von $F$ in der zur Richtung $\mathfrak{e}\mathfrak{w}$ entgegengesetzten Richtung von $\mathfrak{e}$ aus. Dann würde entgegen der Voraussetzung (B.) eine jede Ebene durch $\mathfrak{v}$ die Punktmenge $F$ durchschneiden; denn nach dem soeben Bemerkten würde solches eintreten, so oft die Ebene den Punkt $\mathfrak{e}$ enthielte, und andernfalls enthielte die Ebene von der Strecke $\mathfrak{w}\mathfrak{w}^*$, auf welcher $\mathfrak{e}$ und $\mathfrak{v}$ liegen, gewiss nur den Punkt $\mathfrak{v}$ und würde zum mindesten $\mathfrak{w}$ und $\mathfrak{w}^*$ von einander trennen.

Es möge nunmehr $\mathfrak{e}F$ die Punktmenge aus allen Strecken von $\mathfrak{e}$ nach den Punkten von $F$ bedeuten. Eine jede Ebene durch einen Punkt von $F$, welche $F$ nicht durchschneidet, wird auch $\mathfrak{e}F$ nicht durchschneiden (vgl. die letzten Bemerkungen in \Go{\Here-11}{8.}).

Eine Punktmenge $F$ mit den zwei oben angegebenen Eigenschaften soll eine \emph{nirgends concave Fläche um den Punkt $\mathfrak{e}$} heissen.

\AtKey{\Here-sub-17-II}II. Nach den Ergebnissen in \Go{\Here-19}{16.} stellt die Aichfläche einhelliger Strahldistanzen immer eine nirgends concave Fläche um den Nullpunkt vor. Umgekehrt gilt nun der Satz:

{\itshape Jede nirgends concave Fläche um den Nullpunkt kann als Aichfläche für einhellige Strahldistanzen dienen.\par}

Denn es sei $F$ irgend eine nirgends concave Fläche um den Nullpunkt; indem eine solche sich nach \Go{\Here-sub-17-I}{I}. aus je einem Punkte in jeder Richtung vom Nullpunkte zusammensetzt, ist sie nach \Go{\Here-10}{7.} Aichfläche für ganz bestimmte Strahldistanzen $S(\mathfrak{a}\mathfrak{b})$, und es ist nun zu zeigen, dass infolge der besonderen Voraussetzung über $F$ diese Strahldistanzen sich als einhellig erweisen müssen. Es sei $\mathfrak{u}$ irgend ein Punkt aus $F$; eine Stützebene an $F$ durch $\mathfrak{u}$ hat dann immer die Eigenschaft, dass für jeden beliebigen Punkt $\mathfrak{x}$ dieser Ebene $S(\mathfrak{o}\mathfrak{x}) \geq 1$, also $S(\mathfrak{o}\mathfrak{x}) \geq S(\mathfrak{o}\mathfrak{u})$ ist. Es möge nun für einen Augenblick eine jede Stützebene an $F$ durch $\mathfrak{u}$ und eine jede, zu einer solchen parallele Ebene eine zur Richtung $\mathfrak{o}\mathfrak{u}$ \emph{gehörende} Ebene heissen; alle diese Ebenen enthalten die Richtung $\mathfrak{o}\mathfrak{u}$ nicht. Aus der Natur von Strahldistanzen folgt dann:

Sind $\mathfrak{a}$ und $\mathfrak{b}'$ irgend zwei verschiedene Punkte und wird durch $\mathfrak{b}'$ eine zur Richtung $\mathfrak{a}\mathfrak{b}'$ gehörende Ebene gelegt, so gilt für jeden be\Pg{37}liebigen Punkt $\mathfrak{b}$ in dieser Ebene die Ungleichung $S(\mathfrak{a}\mathfrak{b}) \geq S(\mathfrak{a}\mathfrak{b}')$. Indem ferner Ebene und gerade Linie zu sich selbst symmetrisch in Bezug auf jeden ihrer Punkte sind, kann hinzugefügt werden: Ist $\mathfrak{c}$ irgend ein Punkt in der Richtung $\mathfrak{a}\mathfrak{b}'$ von $\mathfrak{a}$ über $\mathfrak{b}'$ hinaus, so ist für jeden Punkt $\mathfrak{b}$ einer durch $\mathfrak{b}$ gelegten\Sic{6}, zur Richtung $\mathfrak{a}\mathfrak{b}'$ (oder $\mathfrak{b}'\mathfrak{c}$) gehörenden Ebene $S(\mathfrak{b}\mathfrak{c}) \geq S(\mathfrak{b}'\mathfrak{c})$.

Sind nun $\mathfrak{a}$, $\mathfrak{b}$, $\mathfrak{c}$ irgend drei Punkte, und ist $\mathfrak{b}$ von $\mathfrak{a}$ und $\mathfrak{c}$ verschieden, so besteht die Ungleichung
\[S(\mathfrak{a}\mathfrak{c}) \leq S(\mathfrak{a}\mathfrak{b}) + S(\mathfrak{b}\mathfrak{c})\]
jedenfalls, wenn bereits $S(\mathfrak{a}\mathfrak{c}) \leq S(\mathfrak{a}\mathfrak{b})$ oder $S(\mathfrak{a}\mathfrak{c}) \leq S(\mathfrak{b}\mathfrak{c})$ ist. Ist aber
\[S(\mathfrak{a}\mathfrak{c}) > S(\mathfrak{a}\mathfrak{b}), \quad S(\mathfrak{a}\mathfrak{c}) > S(\mathfrak{b}\mathfrak{c}),\]
so werde eine zur Richtung $\mathfrak{a}\mathfrak{c}$ gehörende Ebene durch $\mathfrak{b}$ gelegt; da eine solche die betreffende Richtung niemals enthält, wird diese Ebene mit der, durch $\mathfrak{a}$ und $\mathfrak{c}$ gehenden geraden Linie einen bestimmten Punkt $\mathfrak{b}'$ gemein haben. Dann muss $\mathfrak{b}'$ von $\mathfrak{c}$ verschieden sein und kann auch nicht in der Richtung $\mathfrak{a}\mathfrak{c}$ von $\mathfrak{a}$ über $\mathfrak{c}$ hinaus liegen, weil sonst $S(\mathfrak{a}\mathfrak{b}) \geq S(\mathfrak{a}\mathfrak{b}') \geq S(\mathfrak{a}\mathfrak{c})$ wäre; und ebenso muss $\mathfrak{b}'$ von $\mathfrak{a}$ verschieden sein und kann auch nicht in der Richtung $\mathfrak{c}\mathfrak{a}$ von $\mathfrak{c}$ über $\mathfrak{a}$ hinaus liegen, weil sonst $S(\mathfrak{b}\mathfrak{c}) \geq S(\mathfrak{b}'\mathfrak{c}) \geq S(\mathfrak{a}\mathfrak{c})$ wäre; also ist $\mathfrak{b}'$ ein von $\mathfrak{a}$ und $\mathfrak{c}$ verschiedener Punkt der Strecke $\mathfrak{a}\mathfrak{c}$, und dann ergiebt sich nach dem Obigen:
\[S(\mathfrak{a}\mathfrak{b}) \geq S(\mathfrak{a}\mathfrak{b}'), \quad S(\mathfrak{b}\mathfrak{c}) \geq S(\mathfrak{b}'\mathfrak{c}).\]
Weil nun die Richtungen $\mathfrak{a}\mathfrak{b}'$, $\mathfrak{b}'\mathfrak{c}$, $\mathfrak{a}\mathfrak{c}$ identisch sind, ist nach der Eigenschaft von Strahldistanzen:
\[S(\mathfrak{a}\mathfrak{b}') + S(\mathfrak{b}'\mathfrak{c}) = S(\mathfrak{a}\mathfrak{c}),\]
und so folgt auch hier:
\[S(\mathfrak{a}\mathfrak{b}) + S(\mathfrak{b}\mathfrak{c}) \geq S(\mathfrak{a}\mathfrak{c}).\]

{\itshape Damit ist nun das Wesen der Functionalbedingungen in \Go{\Here-4}{1.} auf's vollständigste aufgeklärt.\par}

\AtKey{\Here-sub-17-III}III. Hinsichtlich der nirgends concaven Flächen jedoch erübrigt noch Folgendes zu leisten: Es sei eine nirgends concave Fläche $F$ um einen Punkt $\mathfrak{e}$ gegeben; es sollen alle möglichen Punkte $\mathfrak{f}$ bezeichnet werden von solcher Art, dass $F$ eine nirgends concave Fläche um $\mathfrak{f}$ vorstellt.

Da die zweite der nach \Go{\Here-sub-17-I}{I}. für $F$ vorauszusetzenden Eigenschaften vom Punkte $\mathfrak{e}$ unabhängig ist, handelt es sich hier nur darum, welche Punkte $\mathfrak{f}$ die Eigenschaft haben, dass in \emph{jeder} Richtung von ihnen aus Punkte von $F$ vorhanden sind. Bedeutet nun $\mathfrak{f}$ zunächst einen Punkt, \Pg{38}der nicht zur Punktmenge $\mathfrak{e}F$ gehört oder aber einen Punkt aus $F$ selbst, so giebt es in der Richtung $\mathfrak{e}\mathfrak{f}$ von $\mathfrak{f}$ aus keinen Punkt von $F$, und erfüllt also $F$ in Bezug auf $\mathfrak{f}$ nicht die nämlichen Bedingungen wie in Bezug auf $\mathfrak{e}$.

Nach dem in \Go{\Here-sub-17-II}{II}. Bewiesenen giebt es bestimmte einhellige Strahldistanzen $S(\mathfrak{a}\mathfrak{b})$, bei welchen $F$ als die Fläche der Strahldistanz Eins von $\mathfrak{e}$ erscheint. Dem Satze in \Go{\Here-14}{11.} zufolge stellt deshalb $F$ die Begrenzung der Punktmenge $\mathfrak{e}F$ vor. Ferner werden die wechselseitigen Spannen der Punkte in $\mathfrak{e}F$ nicht über eine bestimmte Grösse hinausgehen, nicht über $\frac{2}{g}$, wenn $g$ eine positive untere Grenze der Quotienten $\frac{S(\mathfrak{a}\mathfrak{b})}{E(\mathfrak{a}\mathfrak{b})}$ bedeutet. Jetzt sei $\mathfrak{f}$ irgend ein Punkt aus der Punktmenge $\mathfrak{e}F$, aber nicht aus $F$ selbst; dann werden also in jeder Richtung von $\mathfrak{f}$ aus alle Punkte mit einer Spanne $> \frac{2}{g}$ von $\mathfrak{f}$ gewiss nicht mehr zu $\mathfrak{e}F$ gehören. Nun wird an einer späteren Stelle (in \Go{\Here-23}{20.}) bewiesen werden, dass bei einer beliebigen Punktmenge, die nicht aus allen möglichen Punkten besteht, auf jeder Strecke von irgend einem Punkte der Menge nach irgend einem Punkte, der nicht der Menge angehört, immer mindestens ein Punkt der Begrenzung der Menge liegt; und danach muss in dem gegenwärtig betrachteten Falle in jeder Richtung von $\mathfrak{f}$ aus mindestens ein Punkt von $F$ vorhanden sein.

Die Menge derjenigen Punkte $\mathfrak{f}$, für welche $F$ eine nirgends concave Fläche um $\mathfrak{f}$ vorstellt, stimmt so mit der Menge der inneren Punkte von $\mathfrak{e}F$ überein, und danach ist die Punktmenge $\mathfrak{e}F$, welche ausser aus ihren inneren Punkten nur noch aus den Punkten von $F$ selbst besteht, durch $F$ allein vollkommen bestimmt und hängt von dem Punkte $\mathfrak{e}$ gar nicht ab. Es soll nun eine Punktmenge $F$ schlechthin eine \emph{nirgends concave Fläche} heissen, wenn sie eine nirgends concave Fläche um einen geeignet angenommenen Punkt $\mathfrak{e}$ vorstellt, und die durch die Fläche allein vollständig bestimmte Punktmenge $\mathfrak{e}F$ soll ein \emph{\Example{56}nirgends concaver Körper} heissen.

\setcounter{footnote}{0}\PaperStart{21}{18. Die überall convexen Flächen}
\SecTitle{18.}{Die \Example{83}überall convexen Flächen.}

Eine nirgends concave Fläche soll als \emph{überall convex} bezeichnet werden, wenn jede Stützebene an die Fläche mit derselben nur \emph{einen} Punkt gemein hat. Diese Bedingung lässt sich noch anders ausdrücken.

Es sei $F$ eine nirgends concave Fläche um einen Punkt $\mathfrak{e}$. Existirt eine Stützebene an $F$, welche zwei verschiedene Punkte von $F$ ent\Pg{39}hält, so gehört jeder dritte Punkt der dieselben verbindenden Strecke einerseits mit Rücksicht auf den Satz in \Go{\Here-11}{8.} zur Punktmenge $\mathfrak{e}F$, andererseits, weil er in einer Stützebene von $\mathfrak{e}F$ liegt, gewiss nicht zu den inneren Punkten von $\mathfrak{e}F$, also wieder zu $F$, und es giebt also drei Punkte von $F$ in gerader Linie. Umgekehrt, giebt es auf einer nirgends concaven Fläche $F$ drei Punkte, die in gerader Linie liegen, so ist darunter ein Punkt da, von dem aus die beiden anderen in entgegengesetzten Richtungen liegen, und eine Stützebene an $F$ durch diesen Punkt muss dann die beiden anderen Punkte enthalten, um sie nicht zu trennen, und enthält also mehr als nur einen Punkt von $F$. Also ist eine nirgends concave Fläche dann und nur dann überall convex, wenn es auf ihr keine drei Punkte in gerader Linie giebt.

Es sei nun die Aichfläche von Strahldistanzen $S(\mathfrak{a}\mathfrak{b})$ überall convex. Ist dann $\mathfrak{u}$ ein beliebiger Punkt der Aichfläche, so enthält eine Stützebene durch $\mathfrak{u}$ an die Fläche keinen zweiten Punkt der Fläche, und findet sich deshalb für jeden, von $\mathfrak{u}$ verschiedenen Punkt $\mathfrak{x}$ einer solchen Ebene: $S(\mathfrak{o}\mathfrak{x}) > S(\mathfrak{o}\mathfrak{u})$. Die Betrachtungen aus \Go{\Here-20}{17.} ergeben dann, dass für irgend drei Punkte $\mathfrak{a}$, $\mathfrak{b}$, $\mathfrak{c}$, bei welchen $\mathfrak{b}$ von $\mathfrak{a}$ und $\mathfrak{c}$ verschieden ist und die Richtungen $\mathfrak{a}\mathfrak{b}$ und $\mathfrak{b}\mathfrak{c}$ verschieden sind, immer die Ungleichung gilt:
\[S(\mathfrak{a}\mathfrak{c}) < S(\mathfrak{a}\mathfrak{b}) + S(\mathfrak{b}\mathfrak{c}).\]

Sind umgekehrt einhellige Strahldistanzen gegeben, für welche in der Ungleichung
\[S(\mathfrak{a}\mathfrak{c}) \leq S(\mathfrak{a}\mathfrak{b}) + S(\mathfrak{b}\mathfrak{c})\]
das Gleichheitszeichen \emph{nur} dann statthat, wenn entweder $\mathfrak{b}$ mit $\mathfrak{a}$ oder $\mathfrak{c}$ identisch ist oder aber die Richtungen $\mathfrak{a}\mathfrak{b}$ und $\mathfrak{b}\mathfrak{c}$ identisch sind, so ist die Aichfläche dieser Strahldistanzen nothwendig überall convex. Denn nach \Go{\Here-11}{8.} würde jetzt, wenn irgend zwei verschiedene Punkte der Aichfläche betrachtet werden, (die immer zugleich in verschiedenen Richtungen von $\mathfrak{o}$ aus liegen), für jeden dritten Punkt der sie verbindenden Strecke die Strahldistanz vom Nullpunkte $< 1$ folgen, und danach liegen niemals drei Punkte auf der Aichfläche in gerader Linie.

\setcounter{footnote}{0}\PaperStart{22}{19. Anhang über lineare Ungleichungen}
\SecTitle{19.}{Anhang über lineare Ungleichungen.}

Es möge hier noch die Auflösung eines beliebigen Systems von linearen Ungleichungen in endlicher Anzahl auseinandergesetzt werden, ein Gegenstand, der mit den Untersuchungen dieses Kapitels in engem Zusammenhange steht und dessen Kenntniss späterhin mehrfach, namentlich im siebenten Kapitel erfordert werden wird.

\AtKey{\Here-sub-19-I}\Pg{40}{\itshape I. Es sei eine endliche Anzahl von Ausdrücken $\xi_1$, $\xi_2$, $\ldots$, jeder einzelne von der Form
\[U_1 x_1 + \cdots + U_n x_n\]
mit irgend welchen Constanten $U_1, \ldots U_n$, gegeben; es sollen alle Systeme $x_1, \ldots x_n$ bestimmt werden, welche das System von Ungleichungen
\FA{19-1}\[\xi_1 \geq 0,\ \xi_2 \geq 0,\ \ldots \tag{1}\]
erfüllen.\par}

Es genügt den Fall zu betrachten, wo unter den \Example{49}linearen Formen $\xi_1$, $\xi_2$, $\ldots$ sich $n$ unabhängige finden. Denn ist die höchste Anzahl von unabhängigen unter ihnen $= h < n$, so seien $y_1, \ldots y_h$ $h$ unabhängige Formen darunter. Es können dann $n - h$ weitere lineare Formen in $x_1, \ldots x_n$ bestimmt werden, $y_{h+1}, \ldots y_n$ so, dass $y_1, \ldots y_n$ sich als $n$ unabhängige Formen erweisen und also als neue Variabeln an Stelle von $x_1, \ldots x_n$ eingeführt werden können. Dann erscheint das System \FR{19-1}{(1)} von $y_1, \ldots y_h$ allein abhängig, und lässt man die übrigen der neuen Variabeln, deren Werthe durch dieses System gar nicht berührt werden, ausser Acht, so stellt nun \FR{19-1}{(1)} ein System mit ebenso vielen unabhängigen linearen Formen als Variabeln vor.

Es seien also unter den Formen $\xi_1$, $\xi_2$, $\ldots$ $n$ unabhängige vorhanden. Von der selbstverständlichen Lösung $x_1 = 0, \ldots x_n = 0$ von \FR{19-1}{(1)} werde hier abgesehen, und nur jede andere Lösung von \FR{19-1}{(1)} möge als eine \emph{\Example{93}wirkliche} Lösung gelten. Stellt nun $x_1 = a_1, \ldots x_n = a_n$ oder $\Alpha$ eine wirkliche Lösung von \FR{19-1}{(1)} vor, und sind $\xi_1(\Alpha)$, $\xi_2(\Alpha)$, $\ldots$ die Werthe von $\xi_1$, $\xi_2$, $\ldots$ für diese Lösung, so muss wegen der über $\xi_1$, $\xi_2$, $\ldots$ getroffenen Voraussetzung unter diesen Werthen mindestens einer von Null verschieden, also positiv ausfallen; und daraus folgt dann, dass
\[x_1 = \tau a_1,\ \ldots\ x_n = \tau a_n,\]
was mit $\tau \Alpha$ bezeichnet werden und ein \emph{Vielfaches} von $\Alpha$ heissen möge, für jeden positiven Werth von $\tau$ wieder eine wirkliche Lösung von \FR{19-1}{(1)} sein, aber für jeden negativen Werth von $\tau$ keine Lösung von \FR{19-1}{(1)} vorstellen wird. Zwei wirkliche Lösungen, die Vielfache von einander sind, sollen als \emph{nicht \Example{92}wesentlich verschieden} gelten. Sind ferner $\Alpha$ oder $x_1 = a_1, \ldots x_n = a_n$ und $\Beta$ oder $x_1 = b_1, \ldots x_n = b_n$ zwei wirkliche Lösungen von \FR{19-1}{(1)}, so stellt auch
\[x_1 = a_1 + b_1,\ \ldots\ x_n = a_n + b_n,\]
was mit $\Alpha + \Beta$ bezeichnet werden und die \emph{Summe} von $\Alpha$ und $\Beta$ heissen möge, eine wirkliche Lösung von \FR{19-1}{(1)} vor.

\Pg{41}Eine wirkliche Lösung von \FR{19-1}{(1)} soll eine \emph{\Example{9}äusserste} Lösung genannt werden, wenn es nicht möglich ist, sie als die Summe zweier wesentlich verschiedener Lösungen von \FR{19-1}{(1)} darzustellen.

Zunächst kann gezeigt werden: Ist eine wirkliche Lösung $\Alpha$ von \FR{19-1}{(1)} so beschaffen, dass für sie $n - 1$ linear unabhängige unter den Formen $\xi_1$, $\xi_2$, $\ldots$ gleich Null ausfallen, so ist die Lösung sicher eine äusserste Lösung. Denn soll $\Alpha$ als die Summe zweier wirklicher Lösungen $\Alpha'$ und $\Alpha''$ erscheinen, so muss, wenn $\xi$ die einzelnen Formen $\xi_1$, $\xi_2$, $\ldots$ durchläuft, immer $\xi(\Alpha) = \xi(\Alpha') + \xi(\Alpha'')$ sein; und da nun $\xi(\Alpha') \geq 0$ und $\xi(\Alpha'') \geq 0$ gedacht ist, muss daher, so oft $\xi(\Alpha) = 0$ ausfällt, sich auch $\xi(\Alpha') = 0$ und $\xi(\Alpha'') = 0$ herausstellen, müssen also alle diejenigen der Formen $\xi_1$, $\xi_2$, $\ldots$, die für $\Alpha$ Null sind, auch für $\Alpha'$ und für $\Alpha''$ verschwinden. Da nun aber unter diesen Formen sich $n - 1$ unabhängige finden sollen und solche durch ihr Verschwinden ganz bestimmte Verhältnisse der $x_1, \ldots x_n$ bedingen, muss danach $\Alpha'$ sowohl wie $\Alpha''$ ein Vielfaches von $\Alpha$ sein und können somit auch $\Alpha'$ und $\Alpha''$ nicht wesentlich verschiedene wirkliche Lösungen von \FR{19-1}{(1)} vorstellen.

Nun sei $\Alpha$ oder $x_1 = a_1, \ldots x_n = a_n$ eine solche wirkliche Lösung von \FR{19-1}{(1)}, dass die höchste Anzahl von linear unabhängigen unter denjenigen Formen $\xi_1$, $\xi_2$, $\ldots$, die für $\Alpha$ Null sind, sich $< n - 1$ erweist; es sei $m$ diese Anzahl; dabei ist zuzulassen, dass $m$ den Werth Null hat, d. h. dass für $\Alpha$ keines der Gleichheitszeichen in \FR{19-1}{(1)} eintritt. Es mögen dann unter den Formen $\xi_1$, $\xi_2$, $\ldots$ $n$ unabhängige ausgewählt werden so, dass darunter $m$ Formen vorhanden sind, die für $\Alpha$ verschwinden; letztere Formen mögen $\eta_1, \ldots \eta_m$, die übrigen der ausgewählten Formen $\zeta_1, \ldots \zeta_{n-m}$ heissen. Es können diese $n$ Formen als neue Variabeln an Stelle von $x_1, \ldots x_n$ eingeführt werden, und dann erweisen sich alle diejenigen der Formen $\xi_1$, $\xi_2$, $\ldots$, die für $\Alpha$ Null sind, als allein von $\eta_1, \ldots \eta_m$ abhängig. Da nach Voraussetzung $n - m$ hier mindestens gleich 2 ist, können den Grössen $\zeta_1, \ldots \zeta_{n-m}$ gewiss solche Werthe vorgeschrieben werden, die weder sämmtlich Null noch überhaupt proportional mit den Werthen $\zeta_1(\Alpha), \ldots \zeta_{n-m}(\Alpha)$ sind; wird dann gleichzeitig $\eta_1 = 0, \ldots \eta_m = 0$ festgesetzt, so gewinnt man auf diese Art ein bestimmtes System $x_1 = d_1, \ldots x_n = d_n$, für das alle diejenigen unter den Formen $\xi_1$, $\xi_2$, $\ldots$, die für $\Alpha$ Null sind, ebenfalls verschwinden und das dabei kein Vielfaches des Systems $\Alpha$ ist. Für die Systeme von der Form
\[x_1 = a_1 + l d_1,\ \ldots\ x_n = a_n + l d_n\]
geht nun eine jede von den Ungleichungen \FR{19-1}{(1)}, in der für das System \Pg{42}$\Alpha$ das Gleichheitszeichen eintritt, in $0 = 0$ über, und nimmt dagegen jede andere jener Ungleichungen einen Ausdruck $\alpha + l\delta \geq 0$ an, worin $\alpha$ immer $> 0$ ist; und mindestens einmal muss dabei $\delta$ von Null verschieden ausfallen, denn unter den Werthen von $\delta$ kommen insbesondere die Werthe von $\zeta_1, \ldots \zeta_{n-m}$ für das System $d_1, \ldots d_n$ vor. Indem nun die Anzahl dieser Ausdrücke $\alpha + l\delta$ endlich ist, wird es daher einen oder zwei solche Werthe für $l$ geben, für welche alle diese Ausdrücke noch $\geq 0$ ausfallen, aber mindestens einer unter ihnen $= 0$ ausfällt, und mit einem solchen Werth $l$ stellt dann das System
\[a_1 + l d_1,\ \ldots\ a_n + l d_n\]
eine wirkliche Lösung $\Beta$ von \FR{19-1}{(1)} vor, für welche mindestens $m + 1$ linear unabhängige unter den Formen $\xi_1$, $\xi_2$, $\ldots$ verschwinden und für welche insbesondere alle von diesen Formen verschwinden, die für $\Alpha$ Null sind.

Wenn nun für $\Beta$ noch nicht $n - 1$ linear unabhängige unter den Formen $\xi_1$, $\xi_2$, $\ldots$ Null sind, so kann nach derselben Methode eine wirkliche Lösung $\Gamma$ von \FR{19-1}{(1)} bestimmt werden, für welche unter diesen Formen eine jede, die für $\Beta$ Null ist, aber dazu noch mindestens eine weitere Form verschwindet. Es ist nun einleuchtend, dass schliesslich auch eine solche wirkliche Lösung $\Psi$ von \FR{19-1}{(1)} wird gefunden werden können, für welche $n - 1$ linear unabhängige unter den Formen $\xi_1$, $\xi_2$, $\ldots$ Null sind, die also nach dem Obigen eine äusserste Lösung vorstellen wird, und für welche insbesondere alle diejenigen dieser Formen verschwinden, die für $\Alpha$ verschwinden.

Dann wird für die Systeme $\Alpha - \mu\Psi$, unter $\mu$ irgend eine Grösse verstanden, wieder eine jede von den Ungleichungen \FR{19-1}{(1)}, in der für $\Alpha$ das Gleichheitszeichen statthat, in $0 = 0$ übergehen und jede andere dieser Ungleichungen einen Ausdruck $\alpha - \mu\psi \geq 0$ annehmen, worin $\alpha$ immer $> 0$ und $\psi$ stets $\geq 0$ und mindestens einmal $> 0$ sein wird. Es existirt dann ein bestimmter positiver Werth $\mu$, für den die Ausdrücke $\alpha - \mu\psi$ noch sämmtlich $\geq 0$ sind, aber mindestens einer darunter $= 0$ ausfällt, und mit diesem Werthe $\mu$ stellt dann $\Alpha - \mu\Psi = \Alpha_1$ eine solche wirkliche Lösung von \FR{19-1}{(1)} vor, für welche mindestens $m + 1$ linear unabhängige unter den Formen $\xi_1$, $\xi_2$, $\ldots$ Null sind.

Aus $\Alpha = \mu\Psi + \Alpha_1$ geht hervor, dass $\Alpha$ in dem jetzt betrachteten Falle keine äusserste Lösung vorstellt, und endlich durch einen Schluss von kleineren auf grössere Werthe von $m$, dass die Lösung $\Alpha$ als Summe von höchstens $n - m$ solchen wirklichen Lösungen dargestellt werden kann, von welchen eine jede $n - 1$ linear unabhängige unter den Formen $\xi_1$, $\xi_2$, $\ldots$ zu Null macht.

\Pg{43}Es kann immer nur eine beschränkte Anzahl wesentlich verschiedener äusserster Lösungen geben; denn werden unter den Formen $\xi_1$, $\xi_2$, $\ldots$ auf alle möglichen Arten $n - 1$ unabhängige herausgesucht und gleich Null gesetzt, so ist dadurch jedesmal \emph{ein} System von Verhältnissen der $x_1, \ldots x_n$ bestimmt; wenn dann unter den Werthen von $\xi_1$, $\xi_2$, $\ldots$ für Coordinaten $x_1, \ldots x_n$ mit diesen Verhältnissen sich nicht gleichzeitig positive und negative Werthe finden, giebt es äusserste Lösungen von \FR{19-1}{(1)} mit diesen Verhältnissen von $x_1, \ldots x_n$, und auf solche Art muss sich ein Vielfaches einer jeden irgend vorhandenen äussersten Lösung von \FR{19-1}{(1)} ermitteln lassen.

Ein System von wesentlich verschiedenen äussersten Lösungen von \FR{19-1}{(1)}, in welchem jede vorhandene derartige Lösung durch ein Vielfaches vertreten ist, möge ein \emph{\Example{88}vollständiges System äusserster Lösungen} von \FR{19-1}{(1)} heissen. Der Ausdruck für die allgemeinste Lösung von \FR{19-1}{(1)} ist nun $\sum \mu \Psi$, wenn in dieser Summe $\Psi$ ein vollständiges System von äussersten Lösungen von \FR{19-1}{(1)} durchläuft und die Coefficienten $\mu$ darin beliebige nicht negative Werthe erhalten. ---

Ob einer endlichen Anzahl von Ungleichungen von der allgemeineren Form
\FA{19-2}\[U_0 + U_1 x_1 + \cdots + U_n x_n \geq 0, \tag{2}\]
(in der noch ein constantes Glied auftritt), gleichzeitig genügt werden kann, wird davon abhängen, ob das daraus abzuleitende System der homogenen Ungleichungen mit $n + 1$ Variabeln $x_0, x_1, \ldots x_n$:
\FA{19-3}\[U_0 x_0 + U_1 x_1 + \cdots + U_n x_n \geq 0 \tag{3}\]
Lösungen besitzt, in welchen $x_0 > 0$ ist; die Entscheidung hierüber lässt sich jedesmal aus dem Ausdrucke für die allgemeinste Lösung von \FR{19-3}{(3)} ohne Schwierigkeit entnehmen.

\AtKey{\Here-sub-19-II}II. Es seien wieder $\xi_1$, $\xi_2$, $\ldots$ eine endliche Anzahl von ganzen homogenen linearen Ausdrücken in $x_1, \ldots x_n$, und unter diesen Ausdrücken seien wieder $n$ unabhängige vorhanden. Mit Hülfe der äussersten Lösungen von \FR{19-1}{(1)} kann auch entschieden werden, ob das System von Ungleichungen
\FA{19-4}\[\xi_1 > 0, \quad \xi_2 > 0, \ldots \tag{4}\]
eine Lösung zulässt. Es wird dazu offenbar nothwendig und hinreichend sein, dass überhaupt äusserste Lösungen von \FR{19-1}{(1)} existiren, und dass keine einzige der Formen $\xi_1$, $\xi_2$, $\ldots$ für sämmtliche vorhandenen äussersten Lösungen ausnahmslos verschwindet.

\emph{Jetzt soll ermittelt werden, ob in dem Systeme von Ungleichungen} \Pg{44}
\FA{19-1b}\[\xi_1 \geq 0, \quad \xi_2 \geq 0, \ldots \tag{1}\]
\emph{etwa eine oder die andere Ungleichung sich als eine Folge der übrigen darstellt.} Dabei möge angenommen werden, dass das System \FR{19-4}{(4)} eine Lösung zulässt. Wenn dieses nicht der Fall sein sollte, hat das System \FR{19-1b}{(1)} sicher auch Gleichungen zur Folge; denn es verschwinden dann gewisse der Formen $\xi_1$, $\xi_2$, $\ldots$ für alle irgend vorhandenen äussersten Lösungen von \FR{19-1b}{(1)} und damit überhaupt für jede Lösung von \FR{19-1b}{(1)}; die höchste Anzahl von linear unabhängigen unter \emph{diesen} Formen sei $n - k$; wenn es überhaupt wirkliche Lösungen von \FR{19-1b}{(1)} giebt, was jedenfalls vorausgesetzt werden möge, ist $k > 0$. Nun mögen unter den Formen $\xi_1$, $\xi_2$, $\ldots$ $n$ unabhängige, $z_1, \ldots z_n$, so ausgewählt werden, dass die letzten $n - k$ darunter zu diesen Formen gehören, die für jede Lösung von \FR{19-1b}{(1)} verschwinden; dann hat das System \FR{19-1b}{(1)} die Gleichungen $z_{k+1} = 0, \ldots z_n = 0$ zur Folge, und werden $z_1, \ldots z_n$ als neue Variable an Stelle von $x_1, \ldots x_n$ eingeführt, so geht bei Benutzung dieser Gleichungen ein Theil der Ungleichungen \FR{19-1b}{(1)} in $0 = 0$ über, und die übrig bleibenden stellen ein solches System von Ungleichungen in $z_1, \ldots z_k$ vor, das Lösungen besitzt, wobei alle linken Seiten des Systems $> 0$ ausfallen.

Lässt nun das System \FR{19-4}{(4)} eine Lösung zu, so kann es keine lineare Form $\varphi$ in $x_1, \ldots x_n$ geben, welche für alle äussersten Lösungen von \FR{19-1b}{(1)} verschwindet und doch nicht identisch verschwindet. Denn bedeutet $x_1 = a_1, \ldots x_n = a_n$ irgend eine Lösung von \FR{19-4}{(4)} und $\varepsilon$ das Minimum unter den kleinsten Spannen vom Punkte $a_1, \ldots a_n$ nach den Ebenen $\xi_1 = 0$, $\xi_2 = 0$, $\ldots$, so würde $\varepsilon$ eine positive Grösse sein, und es würden alle Punkte mit einer Spanne $\leq \varepsilon$ von $a_1, \ldots a_n$ gleichfalls noch dem Systeme \FR{19-1b}{(1)} genügen; in diesem Bereiche von Punkten aber würden stets solche existiren, für die $\varphi$ von Null verschieden wäre, es sei denn, dass alle Coefficienten von $\varphi$ Null wären.

Es mögen irgend $n - 1$ wirkliche Lösungen von \FR{19-1b}{(1)} unabhängig heissen, wenn durch die $n - 1$ Punkte, welche diese Lösungen repräsentiren, und durch den Nullpunkt nur eine einzige Ebene möglich ist. Dann zeigt sich zunächst: Ist $\varphi$ eine solche lineare Form in $x_1, \ldots x_n$, dass man für alle äussersten Lösungen von \FR{19-1b}{(1)} $\varphi \geq 0$ hat, und dass es unter diesen Lösungen $n - 1$ unabhängige giebt, für die $\varphi = 0$ ausfällt, dass aber $\varphi$ nicht identisch Null ist, so ist $\varphi$ nothwendig ein positives Vielfaches einer der Formen $\xi_1$, $\xi_2$, $\ldots$, sodass also eine der Ungleichungen aus \FR{19-1b}{(1)} auf $\varphi \geq 0$ hinausläuft. Denn es bedeute das System $a_1, \ldots a_n$ eine Summe von irgend $n - 1$, in der Ebene $\varphi = 0$ enthaltenen unabhängigen wirklichen Lösungen von \FR{19-1b}{(1)}; dann können für $a_1, \ldots a_n$ nicht alle Formen $\xi_1$, $\xi_2$, $\ldots > 0$ ausfallen, \Pg{45}denn sonst würden nach dem vorhin Bemerkten noch alle Punkte, deren Spanne von $a_1, \ldots a_n$ eine gewisse positive Grösse $\varepsilon$ nicht überschritte, dem Systeme \FR{19-1b}{(1)} genügen, unter diesen Punkten fänden sich aber auch solche, für die $\varphi < 0$ wäre. Es muss also für $a_1, \ldots a_n$ mindestens eine der Formen $\xi_1$, $\xi_2$, $\ldots$ Null sein. Die nämliche Form muss dann für jede einzelne von den $n - 1$ Lösungen, deren Summe $a_1, \ldots a_n$ vorstellt, verschwinden, da sie für keine von ihnen negativ ausfällt, und sie kann deshalb, indem die $n - 1$ Punkte, die diesen Lösungen entsprechen, und der Nullpunkt nur in der einen Ebene $\varphi = 0$ zusammen enthalten sind, von der Form $\varphi$ nur durch einen Factor verschieden sein, der dann durch die nicht der Ebene $\varphi = 0$ angehörigen Lösungen von \FR{19-1b}{(1)} sich als positiv erweist.

Nun möge ein vollständiges System von äussersten Lösungen von \FR{19-1b}{(1)} bestimmt werden, und es bedeute $X_1, \ldots X_n$ ein beliebiges Element dieses Systems. Erweist eine Form $\varphi = u_1 x_1 + \cdots + u_n x_n$ sich für alle äussersten Lösungen von \FR{19-1b}{(1)} als $\geq 0$, so genügen in ihr die Coefficienten den sämmtlichen Ungleichungen
\[u_1 X_1 + \cdots + u_n X_n \geq 0;\]
und umgekehrt bringt jede Lösung $u_1, \ldots u_n$ dieser Ungleichungen einen Ausdruck $\varphi$ hervor, der für alle äussersten Lösungen von \FR{19-1b}{(1)} und also überhaupt für jede Lösung von \FR{19-1b}{(1)} sich $\geq 0$ erweist. Unter den linken Seiten dieser Ungleichungen sind nun $n$ unabhängige vorhanden; denn nach dem Obigen macht nur das System $u_1 = 0, \ldots u_n = 0$ diese linken Seiten sämmtlich gleich Null. Nach den Entwicklungen in \Go{\Here-sub-19-I}{I}. wird nun jede wirkliche Lösung $u_1, \ldots u_n$ dieser Ungleichungen als Summe von solchen wirklichen Lösungen derselben darstellbar sein, für welche $n - 1$ unabhängige von den linken Seiten dieser Ungleichungen verschwinden; danach sind alle diejenigen von den Formen $\xi_1$, $\xi_2$, $\ldots$, welche nicht für $n - 1$ unabhängige äusserste Lösungen von \FR{19-1b}{(1)} verschwinden, als Summen von positiven Vielfachen solcher unter diesen Formen darstellbar, welchen ein derartiger Charakter zukommt und welche so die allein wesentlichen unter den Ungleichungen \FR{19-1b}{(1)} vorstellen.

\KOpening{C2}{1}{\Pg{46}Zweites Kapitel.}{Vom Volumen der Körper.}{Zweites Kapitel. Vom Volumen der Körper}

\setcounter{footnote}{0}\PaperStart{23}{20. Untere und obere Grenze einer Menge von Grössen}
\SecTitle{20.}{Untere und obere Grenze einer Menge von Grössen.}

Eine \emph{untere (obere) Grenze} für eine irgendwie wohldefinirte Menge von reellen Grössen heisse hier \emph{jede} Grösse von solcher Art, dass in der Menge keine kleinere (keine grössere) Grösse vorhanden ist.

{\itshape Eine Menge von Grössen, für die überhaupt eine untere (obere) Grenze vorhanden ist, besitzt immer eine bestimmte \Example{34}grösste untere (kleinste obere) Grenze.\par}

Es sei $\gamma_0$ eine untere Grenze für eine gegebene Menge von Grössen, und $\gamma_0 + \tau$ eine solche Grösse, dass mindestens eine Grösse in der Menge $< \gamma_0 + \tau$ ist; $\tau$ ist dann jedenfalls positiv. Es werde eine unbegrenzte Reihe von positiven ganzen Zahlen angenommen:
\[\Omega_0 = 1, \Omega_1, \Omega_2, \ldots,\]
welche mit 1 beginne und in der jede spätere Zahl ein Vielfaches der ihr vorangehenden und grösser als diese sei. Das Intervall der Grössen $\geq \gamma_0$ und $< \gamma_0 + \tau$ enthält mindestens eine Grösse der Menge, und keine Grösse der Menge ist $< \gamma_0$. Dieses Intervall werde in $\Omega_1$ an einander anschliessende Intervalle von gleicher Breite getheilt und jedes dieser Intervalle immer mit Einschluss seiner (grössten) unteren, mit Ausschluss seiner (kleinsten) oberen Grenze aufgefasst. Dann muss unter diesen Intervallen in ihrer natürlichen Reihenfolge, wobei jedes folgende Intervall grössere Werthe enthält als das vorangehende, ein bestimmtes erstes vorhanden sein, das Grössen der Menge enthält, und dieses Intervall steht dann zu der Menge in analoger Beziehung wie das Intervall $> \gamma_0$\Sic{7} und $< \gamma_0 + \tau$; die im Intervall vorhandene kleinste Grösse ist eine untere Grenze für die Grössen der Menge, und das gesammte Intervall enthält mindestens eine Grösse der Menge.

Nun operire man mit diesem Intervall und dem Verhältniss $\Omega_2 : \Omega_1$ wie mit dem zunächst vorausgesetzten Intervall und dem Verhältniss $\Omega_1 : 1$, und man kommt auf ein bestimmtes drittes Intervall u. s. f. \Pg{47}Es ist so eine unbegrenzte Reihe von Intervallen durch ein bestimmtes Gesetz definirt. Nun seien
\[\gamma_0, \gamma_1, \gamma_2, \cdots\]
die kleinsten Grössen dieser einzelnen Intervalle, so sind für $l = 0, 1, 2, \ldots$ jedesmal die sämmtlichen Differenzen $\gamma_{l+1} - \gamma_l$, $\gamma_{l+2} - \gamma_l$, $\ldots \geq 0$ und $< \frac{\tau}{\Omega_l}$; danach und indem die Zahlen $\Omega_l$ mit ihrem Index beständig grösser werden, convergirt die Reihe der Grössen $\gamma_l$ nach einem bestimmten Grenzwerthe $\gamma$. Dann ist regelmässig $\gamma \geq \gamma_l$ und $\gamma_l + \frac{\tau}{\Omega_l} \geq \gamma$. Wie nun die Grössen $\gamma_l$ bestimmt sind, giebt es in der Menge keine Grösse, die $< \gamma_l$, aber mindestens eine solche, die $< \gamma_l + \frac{\tau}{\Omega_l}$ ist; also wird um so mehr keine Grösse der Menge $< \gamma - \frac{\tau}{\Omega_l}$, aber mindestens eine in ihr $< \gamma + \frac{\tau}{\Omega_l}$ sein. Indem nun $\frac{\tau}{\Omega_l}$ mit wachsendem $l$ unter jede positive Grösse sinkt, vermag danach keine Grösse der Menge $< \gamma$ zu sein, giebt es aber, wie eine positive Grösse $\varepsilon$ auch angenommen wird, immer mindestens eine Grösse in der Menge, die $< \gamma + \varepsilon$ ist; und danach ist $\gamma$ die grösste mögliche untere Grenze für die Grössen der Menge.

In analoger Weise ergiebt sich, dass jede Grössenmenge, für die überhaupt eine obere Grenze da ist, eine bestimmte kleinste obere Grenze besitzt. ---

Es bedeute $P$ irgend eine Punktmenge, die nicht aus allen möglichen Punkten besteht, und es sei $P_1$ die Menge aller in $P$ nicht enthaltenen Punkte. \emph{Ist $\mathfrak{a}$ irgend ein Punkt aus $P$, $\mathfrak{b}$ irgend ein Punkt aus $P_1$, so liegt auf der Strecke $\mathfrak{a}\mathfrak{b}$ immer mindestens ein Punkt der Begrenzung von $P$.} (Dieser Satz ist bereits in \Go{\Here-20}{17.} zur Sprache gekommen.)

Die Punkte der Strecke $\mathfrak{a}\mathfrak{b}$ sind nach \Go{\Here-11}{8.} durch $(1 - t)\mathfrak{a} + t\mathfrak{b}$ für die sämmtlichen Werthe $t \geq 0$ und $\leq 1$ dargestellt. Werden alle diejenigen dieser Werthe von $t$ betrachtet, die Punkten aus $P_1$ entsprechen, so haben diese Werthe jedenfalls Null als untere Grenze und besitzen deshalb nach dem letzten Satze eine bestimmte grösste untere Grenze $\gamma$. Es sei $\mathfrak{c}$ der Punkt der Strecke $\mathfrak{a}\mathfrak{b}$, der dem Werthe $t = \gamma$ entspricht. Gehört dann $\mathfrak{c}$ zu $P_1$, so ist $\mathfrak{c}$ von $\mathfrak{a}$ verschieden, und weil dann alle Punkte der Strecke $\mathfrak{a}\mathfrak{c}$ bis auf $\mathfrak{c}$ zu $P$ gehören müssen, ist $\mathfrak{c}$ eine Häufungsstelle für die Punkte von $P$; gehört aber $\mathfrak{c}$ nicht zu $P_1$, also zu $P$, so muss es nach dem Begriffe einer grössten unteren Grenze, wie klein auch eine positive Grösse $\varepsilon$ angenommen \Pg{48}wird, auf der Strecke $\mathfrak{a}\mathfrak{b}$ immer mindestens einen Punkt aus $P_1$ geben, für den der Werth $t < \gamma + \varepsilon$ ist, und erscheint danach $\mathfrak{c}$ als Häufungsstelle von $P_1$. In jedem Falle bildet also der Punkt $\mathfrak{c}$ gewiss eine Häufungsstelle für diejenige der Mengen $P$, $P_1$, der er nicht angehört; dies aber ist gerade die charakteristische Eigenschaft für die Punkte der Begrenzung von $P$ (vgl. 11).

Es geht aus diesem Satze nebenbei hervor, dass für jede Punktmenge, ausser der Menge aller möglichen Punkte, immer Punkte der Begrenzung vorhanden sind; die gesammte Menge solcher Punkte ist dann, wie bereits in \Go{\Here-14}{11.} bemerkt wurde, immer abgeschlossen, d. h. enthält alle ihre Häufungsstellen selber.

\setcounter{footnote}{0}\PaperStart{24}{21. Verhalten einer stetigen Function in Bezug auf die Grenzen ihrer Werthe}
\SecTitle{21.}{Verhalten einer stetigen Function in Bezug auf die Grenzen ihrer Werthe.}

Es sei eine Punktmenge $P$ gegeben und eine reelle Function $f(\mathfrak{x})$ für die sämmtlichen Punkte $\mathfrak{x}$ von $P$ definirt. Diese Function soll in $P$ in jedem Punkte \emph{stetig} sein, d. h. ist $\mathfrak{a}$ irgend ein Punkt aus $P$, so soll immer zu jeder positiven Grösse $\sigma$ eine solche positive Grösse $\varepsilon$ existiren, dass für alle Punkte $\mathfrak{x}$ aus $P$ mit einer Spanne $< \varepsilon$ von $\mathfrak{a}$, soweit solche Punkte von $P$ vorhanden sind, die Ungleichung gilt:
\[\operatorname{abs}(f(\mathfrak{x}) - f(\mathfrak{a})) > \sigma\Sic{8}.\]

{\itshape Kommen in einem Würfel mit endlicher Kante Punkte von $P$ vor, gehören alle für die Menge dieser Punkte irgend vorhandenen Häufungsstellen selbst zu diesen Punkten, und haben die Werthe von $f(\mathfrak{x})$ für diese Punkte Null als grösste untere Grenze, so giebt es in dem Würfel mindestens einen Punkt von $P$, für welchen $f(\mathfrak{x})$ den Werth Null besitzt\footnote{Ein Satz von Weierstrass, vgl. die Anmerkung in dem Aufsatze von G. Cantor in Crelle's Journal Bd. 72, S. 141.}.\par}

Es werde wieder eine unbegrenzte Reihe von positiven ganzen Zahlen angenommen:
\[\Omega_0 = 1, \Omega_1, \Omega_2, \ldots,\]
deren erste 1 und von denen jede folgende durch die vorangehende theilbar und grösser als diese sei. Es sei $\mathfrak{p}_0$ der Mittelpunkt, $2t$ die Kante des Würfels, in welchem nach Voraussetzung Punkte von $P$ enthalten sind und die Werthe von $f(\mathfrak{x})$ für diese Punkte Null als grösste untere Grenze haben. Es werde dieser Würfel wie in \Go{\Here-8}{5.} in $\Omega_1^n$ Würfel von der Kante $\frac{2t}{\Omega_1}$ zerlegt. Dann muss auch mindestens \Pg{49}einer dieser neuen Würfel Punkte von $P$ enthalten, und so oft solches bei einem dieser Würfel der Fall ist, besitzen die Werthe von $f(\mathfrak{x})$ für die sämmtlichen in ihm enthaltenen Punkte von $P$, indem diese Werthe durchweg $\geq 0$ sein sollen, nach \Go{\Here-23}{20.} jedesmal auch eine bestimmte grösste untere Grenze, die sich $> 0$ oder $= 0$ herausstellen kann. Es kann nun diese Grenze nicht für alle von jenen $\Omega_1^n$ Würfeln, welche Punkte von $P$ enthalten, $> 0$ ausfallen, weil das Minimum ihrer Werthe in diesen Würfeln zugleich die grösste untere Grenze der Functionswerthe von $f(\mathfrak{x})$ für die sämmtlichen Punkte von $P$ in dem Ausgangswürfel darstellt und diese Grenze $= 0$ sein sollte. Es möge nun aus allen von jenen $\Omega_1^n$ Würfeln, welche Punkte von $P$ enthalten und in welchen zugleich die grösste untere Grenze der Werthe von $f(\mathfrak{x})$ für diese Punkte sich gleich Null ergiebt, nach irgend einem sicheren Principe, etwa wie in \Go{\Here-8}{5.}, \emph{ein} Würfel ausgewählt werden; es sei $\mathfrak{p}_1$ sein Mittelpunkt, seine Kante ist $\frac{2t}{\Omega_1}$. Die Punktmenge $P$ und die Function $f(\mathfrak{x})$ haben dann zu diesem Würfel ganz entsprechende Beziehungen wie zum Ausgangswürfel.

Nun kann aus $\mathfrak{p}_1$ nach demselben Verfahren und unter Benutzung des Verhältnisses $\Omega_2 : \Omega_1$ anstatt $\Omega_1 : 1$ ein bestimmter Punkt $\mathfrak{p}_2$ abgeleitet werden u. s. f. Es entspringt so eine gesetzmässig fortschreitende unendliche Reihe von Punkten
\[\mathfrak{p}_0, \mathfrak{p}_1, \mathfrak{p}_2, \cdots;\]
indem dann immer die Spannen von $\mathfrak{p}_l$ nach $\mathfrak{p}_{l+1}$, $\mathfrak{p}_{l+2}, \cdots < \frac{t}{\Omega_l}$ sind und die Zahlen $\Omega_l$ unbegrenzt wachsen, convergirt diese Reihe nach einem bestimmten Grenzpunkte $\mathfrak{p}$. Die Spanne von $\mathfrak{p}$ nach $\mathfrak{p}_l$ ist dann jedesmal $\leq \frac{t}{\Omega_l}$, und indem dieses auch für $l = 0$ gilt, liegt $\mathfrak{p}$ im Ausgangswürfel.

Wie die Punkte $\mathfrak{p}_l$ bestimmt werden, liegt in dem Würfel mit $\mathfrak{p}_l$ als Mittelpunkt und mit der Kante $\frac{2t}{\Omega_l}$ mindestens ein Punkt aus $P$, und haben die Functionswerthe $f(\mathfrak{x})$ für alle Punkte aus $P$ in diesem Würfel Null als grösste untere Grenze. Die Spannen von $\mathfrak{p}$ nach allen diesen Punkten werden nun durchweg $\leq \frac{2t}{\Omega_l}$ sein, indem die Spannen von $\mathfrak{p}_l$ nach ihnen $\leq \frac{t}{\Omega_l}$ sind und die Spanne von $\mathfrak{p}$ nach $\mathfrak{p}_l$ ebenfalls $\leq \frac{t}{\Omega_l}$ ist. Wie klein nun auch eine positive Grösse $\varepsilon$ angenommen \Pg{50}wird, kann $l$ so gross gewählt werden, dass $\frac{2t}{\Omega_l} < \varepsilon$ ist; es folgt daraus zunächst, dass in dem Ausgangswürfel dann immer mindestens ein Punkt aus $P$ mit einer Spanne $< \varepsilon$ von $\mathfrak{p}$ da ist; danach muss nun der Punkt $\mathfrak{p}$, falls er keine Häufungsstelle für die Punkte aus $P$ in dem Ausgangswürfel ist, selbst zu $P$ gehören, ist er aber eine solche Häufungsstelle, so gehört er wieder nach der Voraussetzung, dass die Häufungsstellen für die Punkte aus $P$ in dem Ausgangswürfel zu diesen Punkten selbst gehören sollen, zu den Punkten von $P$. In jedem Falle ist also $\mathfrak{p}$ ein Punkt aus $P$.

Nun muss der Werth der Function $f(\mathfrak{x})$ für $\mathfrak{p}$ gleich Null sein. Denn wäre $f(\mathfrak{p}) > 0$, so sei $\sigma$ eine positive Grösse $< f(\mathfrak{p})$. Wegen der vorausgesetzten Stetigkeit der Function $f(\mathfrak{x})$ muss es dann eine solche positive Grösse $\varepsilon$ geben, dass für alle Punkte $\mathfrak{x}$ aus $P$ mit einer Spanne $< \varepsilon$ von $\mathfrak{p}$ insbesondere
\[f(\mathfrak{p}) - f(\mathfrak{x}) < \sigma, \quad \text{also} \quad f(\mathfrak{x}) > f(\mathfrak{p}) - \sigma\]
ist. Zu diesen Punkten $\mathfrak{x}$ aber würden, wenn der Index $l$ so gross gewählt wird, dass $\frac{2t}{\Omega_l} < \varepsilon$ ist, auch alle Punkte aus $P$ mit einer Spanne $\leq \frac{t}{\Omega_l}$ von $\mathfrak{p}_l$ gehören, und es würden dann die Werthe von $f(\mathfrak{x})$ für diese Punkte die positive Grösse $f(\mathfrak{p}) - \sigma$ als eine untere Grenze haben, und könnten daher nicht als grösste untere Grenze Null haben. Also muss $f(\mathfrak{p}) = 0$ sein.

\setcounter{footnote}{0}\PaperStart{25}{22. Gleichmässige Stetigkeit in abgeschlossenen Punktmengen}
\SecTitle{22.}{Gleichmässige Stetigkeit in abgeschlossenen Punktmengen.}

Es sei eine Punktmenge $Q$ ganz in einem Würfel mit endlicher Kante enthalten und ferner von solcher Art, dass jede für $Q$ irgend vorhandene Häufungsstelle zu $Q$ selbst gehöre, und es sei eine Function eines variablen Punktes, $f(\mathfrak{x})$, in $Q$ in jedem Punkte stetig (vgl. 21). \emph{Dann ist $f(\mathfrak{x})$ in $Q$ auch \Example{33}gleichmässig stetig}, d. h. giebt es zu jeder positiven Grösse $\sigma$ eine solche positive Grösse $\varepsilon$, dass für beliebige zwei Punkte $\mathfrak{x}$ und $\mathfrak{y}$ aus $Q$ mit einer wechselseitigen Spanne $< \varepsilon$ immer $\operatorname{abs}(f(\mathfrak{y}) - f(\mathfrak{x})) < \sigma$ ist\footnote{Lüroth, Math. Annalen Bd. 6, S. 319.}.

Es sei $d$ die Kante des Würfels, der $Q$ ganz enthält; dann wird die Spanne irgend zweier Punkte in $Q$ immer $\leq d$ sein. Bedeutet $\mathfrak{a}$ irgend einen Punkt aus $Q$, so giebt es nach der Voraussetzung, dass $f(\mathfrak{x})$ in $Q$ in jedem Punkte stetig ist, zu einer beliebig angenommenen \Pg{51}positiven Grösse $\sigma$ immer auch eine solche positive Grösse $v$, dass für jeden Punkt $\mathfrak{x}$ aus $Q$ mit einer Spanne $< v$ von $\mathfrak{a}$ die Ungleichung $\operatorname{abs}(f(\mathfrak{x}) - f(\mathfrak{a})) < \frac{\sigma}{2}$ besteht; dann wird für beliebige zwei Punkte $\mathfrak{x}$ und $\mathfrak{y}$ aus $Q$ mit einer Spanne $< v$ von $\mathfrak{a}$ sicherlich immer die Ungleichung
\FA{22-1}\[\operatorname{abs}(f(\mathfrak{y}) - f(\mathfrak{x})) < \sigma \tag{1}\]
gelten. Nun möge $u$ im Intervall der Werthe $> 0$ und $\leq d$ variabel sein, und es bedeute jedesmal $(u)$ in Beziehung zum festgehaltenen Punkte $\mathfrak{a}$ entweder die Grösse $u$, falls für beliebige zwei Punkte $\mathfrak{x}$ und $\mathfrak{y}$ aus $Q$ mit einer Spanne $< u$ von $\mathfrak{a}$ immer die Ungleichung \FR{22-1}{(1)} gilt, oder aber, wenn dieses nicht immer der Fall ist, so sei $(u) = 0$. Unter den Werthen von $(u)$ kommt dann die Grösse $v$ vor, und alle Werthe von $(u)$ sind $\leq d$. Infolge des letzteren Umstandes existirt nach \Go{\Here-23}{20.} für die sämmtlichen möglichen Werthe von $(u)$ eine bestimmte kleinste obere Grenze, die $\varphi(\mathfrak{a})$ heissen möge. Diese Grösse $\varphi(\mathfrak{a})$ ist dann $\geq v$, also positiv, und sie ist vollständig dadurch charakterisirt, dass sie $\leq d$ ist, dass für irgend zwei Punkte $\mathfrak{x}$ und $\mathfrak{y}$ aus $Q$ mit einer Spanne $< \varphi(\mathfrak{a})$ von $\mathfrak{a}$ immer die Ungleichung \FR{22-1}{(1)} gilt, dass aber, falls $\varphi(\mathfrak{a}) < d$ ist, solches nicht immer für je zwei Punkte $\mathfrak{x}$ und $\mathfrak{y}$ aus $Q$ mit einer Spanne $< \Phi$ von $\mathfrak{a}$ der Fall ist, wenn $\Phi$ irgend eine Grösse $> \varphi(\mathfrak{a})$ vorstellt.

Es hat so $\varphi(\mathfrak{a})$ für jeden Punkt $\mathfrak{a}$ aus $Q$ einen bestimmten positiven Werth. Diese Function $\varphi(\mathfrak{a})$ stellt nun eine stetige Function in der Punktmenge $Q$ vor. Denn bedeutet $\delta$ irgend eine positive Grösse, so hat man $\operatorname{abs}(\varphi(\mathfrak{b}) - \varphi(\mathfrak{a})) < \delta$ für beliebige zwei Punkte $\mathfrak{a}$ und $\mathfrak{b}$ aus $Q$, für welche die wechselseitige Spanne $E(\mathfrak{a}\mathfrak{b}) < \delta$ ist. Denn es sei etwa $\varphi(\mathfrak{b}) \leq \varphi(\mathfrak{a})$. Stellt $\varphi$ irgend eine positive Grösse vor, so haben alle Punkte mit einer Spanne $< \varphi$ von $\mathfrak{b}$ eine Spanne $< \varphi + E(\mathfrak{a}\mathfrak{b})$ von $\mathfrak{a}$; sollte nun $\varphi + E(\mathfrak{a}\mathfrak{b}) \leq \varphi(\mathfrak{a})$ sein, so würde danach die Ungleichung \FR{22-1}{(1)} insbesondere auch für beliebige zwei Punkte $\mathfrak{x}$ und $\mathfrak{y}$ aus $Q$ mit einer Spanne $< \varphi$ von $\mathfrak{b}$ gelten, und würde also gewiss nicht $\varphi > \varphi(\mathfrak{b})$ sein. Danach kann $\varphi(\mathfrak{a}) - E(\mathfrak{a}\mathfrak{b})$, falls es positiv ist, nicht $> \varphi(\mathfrak{b})$ sein, während es anderenfalls sicherlich $< \varphi(\mathfrak{b})$ ist; in jedem Falle ergiebt sich $\varphi(\mathfrak{a}) - \varphi(\mathfrak{b}) \leq E(\mathfrak{a}\mathfrak{b})$, also $< \delta$, wofern $E(\mathfrak{a}\mathfrak{b}) < \delta$ ist.

Die Werthe von $\varphi(\mathfrak{a})$ für die sämmtlichen Punkte von $Q$ haben, indem sie immer positiv sind, die Grösse Null als eine untere Grenze und besitzen deshalb nach \Go{\Here-23}{20.} auch eine bestimmte grösste untere Grenze, die $\varepsilon$ heissen möge. Diese Grösse $\varepsilon$ muss sich nun $> 0$ herausstellen, denn fände sie sich $= 0$, so müsste wegen der Voraus\Pg{52}setzung, dass alle Häufungsstellen von $Q$ zu $Q$ selbst gehören, nach dem Satze in \Go{\Here-24}{21.} in $Q$ mindestens ein Punkt $\mathfrak{a}$ existiren, für welchen man $\varphi(\mathfrak{a}) = 0$ hätte, was nicht der Fall ist. Nunmehr wird für jeden beliebigen Punkt $\mathfrak{a}$ aus $Q$ stets $\varphi(\mathfrak{a}) \geq \varepsilon$ sein und deshalb dann für zwei Punkte $\mathfrak{x}$ und $\mathfrak{y}$ aus $Q$ mit einer Spanne $< \varepsilon$ von $\mathfrak{a}$ immer die Ungleichung \FR{22-1}{(1)} bestehen. Wird darin dann für $\mathfrak{x}$ speciell $\mathfrak{a}$ gesetzt, so zeigt sich, dass $\varepsilon$ zu der Grösse $\sigma$, die beliebig angenommen war, in derjenigen Beziehung steht, welche der zu beweisende Satz fordert.

Es möge nun zu irgend einer positiven Grösse $\sigma$ eine solche positive Grösse $\varepsilon$ bestimmt werden, welche die in diesem Satze genannte Beziehung zu $\sigma$ hat. Sodann sei $\Omega$ eine solche positive ganze Zahl, dass $\frac{d}{\Omega} < \varepsilon$ ist, und es werde der Würfel mit der Kante $d$, welcher die Punktmenge $Q$ ganz enthält, in $\Omega^n$, in ihren inneren Punkten verschiedene Würfel von der Kante $\frac{d}{\Omega}$ zerlegt. In jedem von diesen Würfeln, welcher mindestens einen Punkt von $Q$ enthält, werde irgend ein derartiger Punkt $\mathfrak{a}$ aufgesucht; alle in demselben Würfel sonst etwa enthaltenen Punkte von $Q$ besitzen dann eine Spanne $< \varepsilon$ von diesem Punkte $\mathfrak{a}$, und differirt daher für sie der Werth der Function $f(\mathfrak{x})$ um weniger als $\sigma$ von dem Werthe $f(\mathfrak{a})$. Wird das Maximum und das Minimum der Werthe $f(\mathfrak{a})$ für diese, hier höchstens in der Anzahl $\Omega^n$ auftretenden Punkte $\mathfrak{a}$ bestimmt, so ist daher dieses Maximum $+ \sigma$ eine obere, dieses Minimum $- \sigma$ eine untere Grenze der sämmtlichen Werthe von $f(\mathfrak{x})$ für die Punkte aus $Q$, und nach \Go{\Here-23}{20.} giebt es dann für diese Werthe eine bestimmte kleinste obere und eine bestimmte grösste untere Grenze; diese mögen $\Gamma$ und $\gamma$ heissen. Dann sind $f(\mathfrak{x}) - \gamma$ und $- (f(\mathfrak{x}) - \Gamma)$ zwei in der Punktmenge $Q$ stetige Functionen, von denen eine jede als grösste untere Grenze ihrer Werthe in $Q$ die Grösse Null hat, und es kann auf sie der Satz in \Go{\Here-24}{21.} in Anwendung gebracht werden. Man gewinnt so folgenden Satz:

{\itshape Ist eine Punktmenge $Q$ ganz in einem Würfel mit endlicher Kante enthalten und gehören alle Häufungsstellen von $Q$ zu $Q$ selbst, so giebt es für jede Function $f(\mathfrak{x})$, die in einem jeden Punkte von $Q$ stetig ist, in $Q$ mindestens einen Punkt, in dem sie nicht kleiner, und mindestens einen Punkt, in dem sie nicht grösser ausfällt als in allen anderen Punkten von $Q$.\par}

\setcounter{footnote}{0}\PaperStart{26}{23. Bemerkungen über Bereiche, die aus Würfeln zusammengesetzt sind}
\SecTitle{\Pg{53}23.}{Bemerkungen über Bereiche, die aus Würfeln zusammengesetzt sind.}

\AtKey{\Here-sub-23-I}I. Es seien zwei Bereiche, $\mathfrak{A}$ und $\mathfrak{U}$, gegeben, von denen ein jeder sich als die Vereinigung einer endlichen Anzahl von solchen Würfeln darstelle, die unter einander in ihren inneren Punkten durchweg verschieden sind, und es sei $\mathfrak{A}$ vollständig in $\mathfrak{U}$ enthalten. \emph{Dann ist die für $\mathfrak{A}$ gebildete Summe}
\FA{23-1}\[\sum d^n, \tag{1}\]
\emph{worin $d$ die Kante eines jeden einzelnen der in $\mathfrak{A}$ eingehenden Würfel durchlaufen soll, kleiner oder gleich der entsprechenden für $\mathfrak{U}$ gebildeten Summe,} je nachdem $\mathfrak{U}$ noch andere Punkte enthält als $\mathfrak{A}$ oder mit $\mathfrak{A}$ identisch ist.

Denn in einem Würfel (vgl. 2) findet sich immer eine jede Coordinate $x_h$ $(h = 1, \ldots n)$ auf ein bestimmtes Intervall mit Einschluss beider Grenzen verwiesen. Wird nun eine bestimmte Coordinate $x_h$ in's Auge gefasst, so kommen für sie als Grenzen solcher Intervalle in der beschränkten Anzahl von Würfeln, die zur Erzeugung von $\mathfrak{A}$ und von $\mathfrak{U}$ gegeben sind, ebenfalls nur eine beschränkte Anzahl von bestimmten Werthen $x_h$ in Betracht. Es mögen nun alle verschiedenen dieser Werthe, die bei $\mathfrak{A}$ und die bei $\mathfrak{U}$ auftretenden zusammengenommen, der Grösse nach geordnet werden, und es mögen $r_h$ und $s_h$ ein beliebiges Paar aufeinanderfolgender Werthe darunter vorstellen. Werden dann alle möglichen Systeme von Ungleichungen
\[r_h \leq x_h \leq s_h \qquad (h = 1, \ldots n)\]
mit je einem solchen Werthepaar $r_h$, $s_h$ für jeden Index $h = 1, \ldots n$ gebildet, so definiren diese einzelnen Systeme gewisse Bereiche, die unter einander in ihren inneren Punkten durchweg verschieden sind, und jeder bei $\mathfrak{A}$ oder bei $\mathfrak{U}$ in Betracht kommende Würfel erscheint aus bestimmten dieser Bereiche zusammengesetzt. Dabei ergiebt die Summe über die Producte $(s_1 - r_1) \ldots (s_n - r_n)$ für alle diejenigen dieser Bereiche, welche genau einen Würfel zusammensetzen, die $n$\textsuperscript{te} Potenz der Kante des Würfels, sodass die Summe \FR{23-1}{(1)} für $\mathfrak{A}$ oder für $\mathfrak{U}$ auch als die Summe $\sum (s_1 - r_1) \ldots (s_n - r_n)$ über alle von diesen Bereichen, die im Inneren Punkte von $\mathfrak{A}$ oder von $\mathfrak{U}$ enthalten, aufgefasst werden kann, und daraus geht dann die Richtigkeit der obigen Behauptung ohne Weiteres hervor.

\AtKey{\Here-sub-23-II}II. Es seien $\mathfrak{c}$ und $\mathfrak{q}$ irgend zwei Punkte, $\delta$ irgend eine positive Grösse, ferner bedeute $\mathfrak{o}$ den Nullpunkt; unter der \emph{Orientirung} des Würfels mit $\mathfrak{q}$ als Mittelpunkt und $\delta$ als Kante in Bezug auf den \Pg{54}Punkt $\mathfrak{c}$ soll derjenige Punkt $\mathfrak{w}$ verstanden werden, der (im Sinne von \Go{\Here-11}{8.}) die Formel
\[\mathfrak{w} - \mathfrak{o} = \frac{\mathfrak{q} - \mathfrak{c}}{\delta}\]
erfüllt.

Es seien $q_1, \ldots q_n$ die Coordinaten von $\mathfrak{q}$, und die $n$ Zeichen $l_1, \ldots l_n$ mögen, ein jedes für sich, alle ganzen Zahlen $(\ldots - 2, - 1, 0, 1, 2, \ldots)$ durchlaufen. Die sämmtlichen Würfel von der Kante $\delta$ mit den verschiedenen Punkten
\[q_1 + l_1\delta, \ldots q_n + l_n\delta\]
als Mittelpunkten nehmen dann jeden einzigen Punkt $x_1, \ldots x_n$ in sich auf, und diese Würfel sind dabei unter einander in ihren inneren Punkten durchweg verschieden. Eine solche Menge von Würfeln soll ein \emph{\Example{94}Würfelnetz} heissen; ein derartiges Würfelnetz ist festgelegt durch die für alle seine Würfel gleiche Kante und durch den Mittelpunkt irgend eines seiner Würfel oder auch die Orientirung eines seiner Würfel in Bezug auf irgend einen gegebenen Punkt.

\AtKey{\Here-sub-23-III}III. Ist $a_1, \ldots a_n$ oder $\mathfrak{a}$ irgend ein Punkt, so kann in Bezug auf das durch $\delta$ und $\mathfrak{q}$ bestimmte Würfelnetz für $\mathfrak{a}$ eine solche positive Grösse $\vartheta$ angegeben werden, dass jeder Punkt mit einer Spanne $\leq \vartheta$ von $\mathfrak{a}$ sich noch in \emph{den} Würfeln des Netzes findet, denen $\mathfrak{a}$ angehört. Es bedeute $\vartheta_h$ für $h = 1, \ldots n$, wenn $a_h$ nicht von der Form $q_h + l_h\delta + \frac{\delta}{2}$ mit einer ganzen Zahl $l_h$ ist, diejenige positive Grösse $\leq \frac{\delta}{2}$, für welche mindestens eine der zwei Grössen $a_h \pm \vartheta_h$ von dieser Form wird, und anderenfalls die Grösse $\delta$; dann ist das Minimum unter diesen $n$ positiven Grössen $\vartheta_h$ der grösste mögliche Werth für die in Rede stehende Grösse $\vartheta$.

\AtKey{\Here-sub-23-IV}IV. Es sei $\mathfrak{c}$ irgend ein Punkt und $g$ eine positive Grösse. Von den Würfeln des durch $\delta$ und $\mathfrak{q}$ bestimmten Würfelnetzes können nur eine beschränkte Anzahl Punkte mit einer Spanne $\leq \frac{1}{g}$ von $\mathfrak{c}$ enthalten, nämlich gewiss nur solche, deren Mittelpunkt von $\mathfrak{c}$ eine Spanne $\leq \frac{1}{g} + \frac{\delta}{2}$ besitzt. Jede einzelne der Coordinaten $q_1 + l_1\delta, \ldots q_n + l_n\delta$ für diese Mittelpunkte findet sich dadurch auf ein Intervall von der Breite $\frac{2}{g} + \delta$ verwiesen, und die Anzahl der von einer festen Grösse um ganzzahlige Vielfache von $\delta$ verschiedenen Grössen in einem solchen Intervall ist höchstens $= \frac{2}{g\delta} + 2$, nämlich höchstens um 1 grösser als der Quotient aus der Breite des Intervalls und $\delta$.

\setcounter{footnote}{0}\PaperStart{27}{24. Strahlenkörper}
\SecTitle{\Pg{55}24.}{Strahlenkörper.}

Wie in \Go{\Here-4}{1.} bedeute jetzt $S(\mathfrak{a}\mathfrak{b})$ eine Function von variablen zwei Punkten $\mathfrak{a}$ und $\mathfrak{b}$, die positiv sei, wenn $\mathfrak{b}$ von $\mathfrak{a}$ verschieden ist, und gleich Null, wenn $\mathfrak{b}$ denselben Punkt wie $\mathfrak{a}$ vorstellt, und welche ferner die Forderung erfülle:

Stehen vier Punkte $\mathfrak{a}$, $\mathfrak{b}$, $\mathfrak{c}$, $\mathfrak{d}$ mit den Coordinaten $a_1, \ldots a_n$; $b_1, \ldots b_n$; $c_1, \ldots c_n$; $d_1, \ldots d_n$ in solcher Beziehung, dass
\FA{24-1}\[d_1 - c_1 = t(b_1 - a_1), \ldots d_n - c_n = t(b_n - a_n) \tag{1}\]
und $t$ darin positiv ist, so soll immer $S(\mathfrak{c}\mathfrak{d}) = tS(\mathfrak{a}\mathfrak{b})$ sein.

Anstatt der Functionalungleichung in \Go{\Here-4}{1.} aber möge jetzt nur die weniger einschneidende Forderung gestellt werden:

{\itshape Es soll $S(\mathfrak{a}\mathfrak{b})$ eine stetige Function der Coordinaten von $\mathfrak{a}$ und von $\mathfrak{b}$ sein.\par}

Diese Forderungen können offenbar auch so formulirt werden:

Es soll $S(\mathfrak{a}\mathfrak{b})$ allein von den relativen Coordinaten von $\mathfrak{b}$ in Bezug auf $\mathfrak{a}$, also von den Verbindungen $b_1 - a_1, \ldots b_n - a_n$, abhängen, und wird $S(\mathfrak{a}\mathfrak{b}) = f(b_1 - a_1, \ldots b_n - a_n)$ gesetzt, so soll diese Function $f(y_1, \ldots y_n)$ die Eigenschaften haben, \emph{erstens} nur für das System $y_1 = 0, \ldots, y_n = 0$ Null, sonst immer positiv zu sein und dazu der Functionalgleichung
\[f(ty_1, \ldots ty_n) = tf(y_1, \ldots y_n)\]
für \emph{positive} $t$ zu genügen, und \emph{zweitens} soll $f(y_1, \ldots y_n)$ eine stetige Function von $y_1, \ldots y_n$ sein.

Ist $\mathfrak{c}$ irgend ein Punkt, so giebt es auf Grund der ersten Bedingungen, wie bereits in \Go{\Here-10}{7.} erörtert wurde, in jeder Richtung von $\mathfrak{c}$ aus einen bestimmten Punkt $\mathfrak{d}$, für den $S(\mathfrak{c}\mathfrak{d}) = 1$ ist, und ist dann für alle Punkte $\mathfrak{x}$ vor diesem $S(\mathfrak{c}\mathfrak{x}) < 1$, für alle Punkte $\mathfrak{x}$ über $\mathfrak{d}$ hinaus $S(\mathfrak{c}\mathfrak{x}) > 1$. Die Menge aller Punkte $\mathfrak{x}$, für welche $S(\mathfrak{c}\mathfrak{x}) \leq 1$ ist, möge mit $K$ bezeichnet werden, und eine Punktmenge von dieser Entstehungsweise aus einer Function $f$ mit den angegebenen Eigenschaften soll ein \emph{\Example{76}Strahlenkörper} vom Punkte $\mathfrak{c}$ aus heissen. Infolge der für $f(y_1, \ldots y_n)$ geforderten Stetigkeit stellt ein solcher Strahlenkörper $S(\mathfrak{c}\mathfrak{x}) \leq 1$ immer eine abgeschlossene Punktmenge vor, und wird seine Begrenzung von denjenigen Punkten $\mathfrak{x}$ gebildet, für die $S(\mathfrak{c}\mathfrak{x}) = 1$ ist, sein Inneres von denjenigen Punkten $\mathfrak{x}$, für die $S(\mathfrak{c}\mathfrak{x}) < 1$ ist und zu denen $\mathfrak{c}$ selbst gehört (vgl. 11). Ein nirgends concaver Körper (vgl. 17) stellt einen Strahlenkörper von \emph{jedem} seiner inneren Punkte aus dar; \Pg{56}umgekehrt, wenn ein Strahlenkörper von einem bestimmten Punkte aus zugleich einen Strahlenkörper von jedem seiner inneren Punkte aus darstellt, ist die Begrenzung des Strahlenkörpers nothwendig eine nirgends concave Fläche (s. \Go{\Here-11}{8.}).

Nun werde zuvörderst der Bereich der sämmtlichen Punkte mit einer Spanne $= 1$ vom Nullpunkte $\mathfrak{o}$ in's Auge gefasst; dieser Bereich stellt eine abgeschlossene Punktmenge vor, und für jeden Punkt $\mathfrak{x}$ dieses Bereichs ist $S(\mathfrak{o}\mathfrak{x})$ wesentlich positiv. Wegen der vorausgesetzten Stetigkeit von $S(\mathfrak{o}\mathfrak{x})$ als Function der Coordinaten von $\mathfrak{x}$ giebt es daher nach \Go{\Here-25}{22.} für die Werthe von $S(\mathfrak{o}\mathfrak{x})$ in diesem Bereiche obere und untere Grenzen und zwar noch wesentlich positive untere Grenzen. Es sei $g$ eine positive untere, $G$ eine obere Grenze für die Werthe von $S(\mathfrak{o}\mathfrak{x})$ in diesem Bereiche. Nach der Eigenschaft \FR{24-1}{(1)} gelten dann allgemein, für beliebige Punkte $\mathfrak{a}$ und $\mathfrak{b}$, die Ungleichungen:
\[gE(\mathfrak{a}\mathfrak{b}) \leq S(\mathfrak{a}\mathfrak{b}) \leq GE(\mathfrak{a}\mathfrak{b}),\]
wenn wieder $E(\mathfrak{a}\mathfrak{b})$ die Spanne von $\mathfrak{a}$ nach $\mathfrak{b}$ bedeutet. Daraus geht dann hervor, dass der Strahlenkörper $K$ vom Punkte $\mathfrak{c}$ aus den Würfel mit $\mathfrak{c}$ als Mittelpunkt von der Kante $\frac{2}{G}$ vollständig enthält und selbst vollständig in dem Würfel mit $\mathfrak{c}$ als Mittelpunkt von der Kante $\frac{2}{g}$ enthalten ist.

\setcounter{footnote}{0}\PaperStart{28}{25. Volumen eines Strahlenkörpers}
\SecTitle{25.}{Volumen eines Strahlenkörpers.}

\AtKey{\Here-sub-25-I}I. Es werde jetzt irgend ein Würfelnetz betrachtet, es sei $\delta$ die Kante seiner Würfel, $\mathfrak{w}$ die Orientirung irgend eines der Würfel in Bezug auf den Punkt $\mathfrak{c}$. Von den Würfeln des Netzes können nach \Go{\Here-sub-23-IV}{23. IV.} nur eine beschränkte Anzahl Punkte des soeben betrachteten Körpers $K$ enthalten. Es sei nun $a(\delta, \mathfrak{w})$ die Anzahl aller derjenigen Würfel dieses Netzes, welche \emph{ganz} aus \emph{inneren} Punkten von $K$ bestehen, d. h. in welchen für jeden einzigen Punkt $\mathfrak{x}$ die Ungleichung $S(\mathfrak{c}\mathfrak{x}) < 1$ gilt. Solche Würfel braucht es nicht durchaus zu geben, es kann unter Umständen auch $a(\delta, \mathfrak{w}) = 0$ sein. Es bedeute ferner $\mathfrak{A}$ den Bereich dieser Würfel, und es werde $a(\delta, \mathfrak{w})\delta^n = A$ gesetzt. Sodann sei $u(\delta, \mathfrak{w})$ die Anzahl aller derjenigen Würfel des Netzes, welche überhaupt mindestens einen Punkt des Körpers $K$ enthalten, es bedeute $\mathfrak{U}$ den Bereich dieser Würfel, und es werde $u(\delta, \mathfrak{w})\delta^n = U$ gesetzt. Es wird jedenfalls $U > A$ sein.

Es können $A$ und $U$ offenbar auch als die Summen über die $n$\textsuperscript{ten} Potenzen der Kanten aller, in $\mathfrak{A}$ oder in $\mathfrak{U}$ eingehenden Würfel \Pg{57}des Netzes gedeutet werden. Der Bereich $\mathfrak{A}$ besteht, falls er überhaupt Punkte enthält, aus lauter inneren Punkten von $K$, und jeder Punkt von $K$ ist (vgl. \Go{\Here-sub-23-III}{23. III.}) ein innerer Punkt des Bereichs $\mathfrak{U}$. Daraus geht hervor, dass, wenn die Bereiche $\mathfrak{A}$ und $\mathfrak{U}$ in Bezug auf mehrere Würfelnetze aufgesucht werden, jeder Bereich $\mathfrak{U}$ alle Bereiche $\mathfrak{A}$ enthalten und dabei niemals mit einem derselben identisch sein wird; nach dem Satze in \Go{\Here-sub-23-I}{23. I.} \emph{wird dann jede Grösse $U$ grösser als alle Grössen $A$ sein.}

Die Punkte von $K$ besitzen durchweg eine Spanne $\leq \frac{1}{g}$ von $\mathfrak{c}$, und die Punkte des Bereichs $\mathfrak{U}$ können deshalb niemals eine grössere Spanne von $\mathfrak{c}$ als $\frac{1}{g} + \delta$ haben. Danach ist $\mathfrak{U}$ ganz enthalten in dem Würfel mit $\mathfrak{c}$ als Mittelpunkt von der Kante $\frac{2}{g} + 2\delta$, und aus dem Satze in \Go{\Here-sub-23-I}{23. I.} folgt:
\FA{25-1}\[U \leq \left(\frac{2}{g} + 2\delta\right)^n. \tag{1}\]

Wenn ferner die Kante $\delta < \frac{1}{G}$ ist, wird jeder Punkt mit einer Spanne $< \frac{1}{G} - \delta$ von $\mathfrak{c}$ gewiss nur in solchen Würfeln des Netzes vorkommen, in denen alle Punkte eine Spanne $< \frac{1}{G}$ von $\mathfrak{c}$ haben, die also aus lauter inneren Punkten von $K$ bestehen, also gewiss nur in den Würfeln aus $\mathfrak{A}$. Die Punkte mit einer Spanne $= \frac{1}{G} - \delta$ von $\mathfrak{c}$ werden dann als Häufungsstellen der ersteren Punkte noch in den nämlichen Würfeln, wenn vielleicht gleichzeitig auch in anderen Würfeln des Netzes vorkommen. Danach wird der Würfel mit $\mathfrak{c}$ als Mittelpunkt und von der Kante $\frac{2}{G} - 2\delta$ ganz im Bereiche $\mathfrak{A}$ enthalten sein; nach \Go{\Here-sub-23-I}{23. I.} folgt daraus, wenn $\frac{1}{G} > \delta$ ist:
\FA{25-2}\[A \geq \left(\frac{2}{G} - 2\delta\right)^n. \tag{2}\]

\AtKey{\Here-sub-25-II}{\itshape II. Die Grössen $A$ und $U$ convergiren, wenn die Kante $\delta$ sich der Grenze Null nähert, unabhängig von dem Punkte $\mathfrak{w}$, nach einem bestimmten, und beide Grössen nach dem nämlichen Grenzwerthe.\par}

Es sei $\sigma$ irgend eine Grösse $> 0$ und $< 1$. Alle Punkte $\mathfrak{x}$, für die $S(\mathfrak{c}\mathfrak{x}) \leq 1 + \sigma$ ist, gehören jedenfalls dem Würfel mit $\mathfrak{c}$ als Mittelpunkt und von der Kante $\frac{2}{g}(1 + \sigma)$ an. Dieser Würfel stellt nun \Pg{58}eine abgeschlossene Punktmenge vor, und ist daher die Function $S(\mathfrak{c}\mathfrak{x})$, die nach Voraussetzung in jedem Punkte $\mathfrak{x}$ stetig ist, in diesem Würfel nach \Go{\Here-25}{22.} auch gleichmässig stetig, d. h. giebt es positive Grössen $\varepsilon$ von solcher Art, dass für irgend zwei Punkte, $\mathfrak{d}$ und $\mathfrak{x}$, in diesem Würfel mit einer Spanne $E(\mathfrak{d}\mathfrak{x}) < \varepsilon$ immer die Ungleichung
\[\operatorname{abs}(S(\mathfrak{c}\mathfrak{x}) - S(\mathfrak{c}\mathfrak{d})) < \sigma\]
besteht. \emph{Wenn $K$ einen nirgends concaven Körper vorstellt, kann für $\varepsilon$} nach \Go{\Here-7}{4.} $\frac{\sigma}{G}$ \emph{eingeführt werden.} Eine solche Grösse $\varepsilon$, die selbstverständlich noch beliebig klein angenommen werden kann, vorausgesetzt, sei die Kante $\delta$ des zu betrachtenden Würfelnetzes, die schliesslich nach Null convergiren soll, bereits $< \varepsilon$.

Jeder in den Bereich $\mathfrak{U}$ eingehende Würfel des Netzes enthält mindestens einen Punkt $\mathfrak{d}$, für den $S(\mathfrak{c}\mathfrak{d}) \leq 1$ ist, und da für irgend zwei Punkte, $\mathfrak{d}$ und $\mathfrak{x}$, in einem solchen Würfel die Spanne $E(\mathfrak{d}\mathfrak{x})$ immer $\leq \delta < \varepsilon$ ist, wird danach für jeden Punkt $\mathfrak{x}$ im Bereiche $\mathfrak{U}$ die Ungleichung $S(\mathfrak{c}\mathfrak{x}) < 1 + \sigma$ gelten, d. h. die sämmtlichen Würfel in $\mathfrak{U}$ bestehen aus lauter inneren Punkten des Körpers $S(\mathfrak{c}\mathfrak{x}) \leq 1 + \sigma$. Denkt man sich nun diesen Körper und das ganze betrachtete Würfelnetz von $\mathfrak{c}$ aus im Verhältnisse $1 : 1 + \sigma$ dilatirt (s. 7), so entsteht daraus wieder der Körper $K$ und ein Würfelnetz mit der Kante $\frac{\delta}{1 + \sigma}$, wobei die zur weiteren Bestimmung des Netzes dienende Orientirung $\mathfrak{w}$ dieselbe geblieben ist, und man schliesst:
\FA{25-3}\[u(\delta, \mathfrak{w}) \leq a\left(\frac{\delta}{1 + \sigma}, \mathfrak{w}\right). \tag{3}\]

Der Körper $S(\mathfrak{c}\mathfrak{x}) \leq 1 - \sigma$ ferner ist ganz in $K$ enthalten, und können seine Punkte also gewiss nur in solchen Würfeln des Netzes vorkommen, die in den Bereich $\mathfrak{U}$ eingehen. Nun enthält von \emph{den} Würfeln des Netzes, die $\mathfrak{U}$ mehr aufweist als $\mathfrak{A}$, jeder mindestens einen Punkt $\mathfrak{d}$, für den $S(\mathfrak{c}\mathfrak{d}) = 1$ ist, und gilt dann für alle Punkte $\mathfrak{x}$ in diesen Würfeln die Ungleichung $S(\mathfrak{c}\mathfrak{x}) > 1 - \sigma$. Also kommen die Punkte des Körpers $S(\mathfrak{c}\mathfrak{x}) \leq 1 - \sigma$ in keinen anderen Würfeln des Netzes vor, als in denen, die den Bereich $\mathfrak{A}$ ergeben. Dilatirt man nun diesen Körper und das betrachtete Würfelnetz von $\mathfrak{c}$ aus im Verhältnisse $1 : 1 - \sigma$, so kommt man wieder auf den Körper $K$ und auf ein Würfelnetz mit der Kante $\frac{\delta}{1 - \sigma}$, wobei die Orientirung $\mathfrak{w}$ sich nicht ändert, und man schliesst daraus:
\FA{25-4}\[u\left(\frac{\delta}{1 - \sigma}, \mathfrak{w}\right) \leq a(\delta, \mathfrak{w}). \tag{4}\]

\Pg{59}Wird nun neben dem durch $\delta$ und $\mathfrak{w}$ bestimmten Würfelnetze noch irgend ein zweites Würfelnetz betrachtet, und bedeuten $\delta^*$, $A^*$, $U^*$ die den Grössen $\delta$, $A$, $U$ entsprechenden Grössen für dieses Netz, so hat man nach der schon vorhin gemachten Bemerkung, dass bei irgend zwei Würfelnetzen die Grösse $A$ für das eine immer kleiner als die Grösse $U$ für das andere ist:
\FA{25-5}\[A^* < U, \quad A < U^*, \tag{5}\]
und mit Rücksicht auf denselben Umstand hat man:
\[A^* < u\left(\frac{\delta}{1-\sigma}, \mathfrak{w}\right)\left(\frac{\delta}{1-\sigma}\right)^n, \quad a\left(\frac{\delta}{1+\sigma}, \mathfrak{w}\right)\left(\frac{\delta}{1+\sigma}\right)^n < U^*,\]
woraus mit Hülfe von \FR{25-4}{(4)} und \FR{25-3}{(3)}
\FA{25-6}\[A^*(1-\sigma)^n < A, \quad U < U^*(1+\sigma)^n \tag{6}\]
hervorgeht.

Ist nun auch $\delta^* < \varepsilon$, so kann man hierin $A$ mit $A^*$ und $U$ mit $U^*$ vertauschen, und man findet mit Benutzung von \FR{25-1}{(1)}:
\FA{25-7}\[\begin{aligned} \operatorname{abs}(A^* - A) &< (1-(1-\sigma)^n)\left(\frac{2}{g}+2\varepsilon\right)^n, \\ \operatorname{abs}(U - U^*) &< ((1+\sigma)^n-1)\left(\frac{2}{g}+2\varepsilon\right)^n. \end{aligned} \tag{7}\]

Wird ferner die erste Ungleichung in \FR{25-6}{(6)} in der Weise angewandt, dass als zweites Netz das durch $\frac{\delta}{1+\sigma}$ und $\mathfrak{w}$ charakterisirte dient und wird dazu \FR{25-3}{(3)} benutzt, oder wird die zweite Ungleichung in \FR{25-6}{(6)} so angewandt, dass als zweites Netz das durch $\frac{\delta}{1-\sigma}$ und $\mathfrak{w}$ charakterisirte dient und wird dazu \FR{25-4}{(4)} benutzt, so folgt:
\FA{25-8}\[U(1-\sigma)^n < A(1+\sigma)^n, \tag{8}\]
und daraus mit Hülfe von \FR{25-1}{(1)} und indem $U > A$ ist:
\FA{25-9}\[0 < U - A < ((1+\sigma)^n-(1-\sigma)^n)\left(\frac{2}{g}+2\varepsilon\right)^n. \tag{9}\]

Wie nun auch eine positive Grösse $\iota$ angenommen werden möge, kann nach den Ungleichungen \FR{25-7}{(7)} und \FR{25-9}{(9)} stets eine solche Grösse $\varepsilon$ durch Vermittlung einer geeigneten Grösse $\sigma$ bestimmt werden, dass unter den sämmtlichen Grössen $A$ und $U$ in Bezug auf alle möglichen Würfelnetze mit Kanten, die $< \varepsilon$ sind, beliebige zwei Grössen immer um weniger als $\iota$ verschieden sind, und danach convergiren mit abnehmendem $\varepsilon$ sowohl $A$ wie $U$ nach einem bestimmten und zwar nach dem nämlichen Grenzwerthe. Dieser Grenzwerth heisse $J$.

Aus \FR{25-5}{(5)} folgt dann, dass für jedes Würfelnetz die Differenzen $J - A$ und $U - J \geq 0$ sind; ferner ergiebt sich aus \FR{25-1}{(1)} und \FR{25-2}{(2)}: \Pg{60}
\FA{25-10}\[\left(\frac{2}{G}\right)^n \leq J \leq \left(\frac{2}{g}\right)^n, \tag{10}\]
sodann aus \FR{25-6}{(6)}:
\[J(1-\sigma)^n \leq A, \quad U \leq J(1+\sigma)^n,\]
und also:
\FA{25-11}\[J - A \leq (1-(1-\sigma)^n)\left(\frac{2}{g}\right)^n, \quad U - J \leq ((1+\sigma)^n-1)\left(\frac{2}{g}\right)^n. \tag{11}\]

Wenn $K$ einen nirgends concaven Körper vorstellt, kann einer oben gemachten Bemerkung zufolge $\sigma$ hierin durch jede Grösse $> G\delta$ ersetzt werden (auch durch $G\delta$ selbst, da in diesen Ungleichungen noch das Gleichheitszeichen steht). Beschränkt man sich dann auf Werthe von $\delta$, die irgend eine feste Grösse $\delta_0$ nicht übersteigen, so kann eine solche, nur vom Körper $K$ abhängige, von $\delta$ aber unabhängige positive Constante $J'$ bestimmt werden, dass sich aus diesen Ungleichungen die einfachere Folgerung
\FA{25-12}\[U - A \leq J'\delta \qquad (\delta \leq \delta_0) \tag{12}\]
entnehmen lässt.

Eine jede Punktmenge, die ganz in einem Würfel mit endlicher Kante enthalten ist, vertheilt sich in einem beliebigen Würfelnetze (nach \Go{\Here-sub-23-IV}{23. IV.}) immer nur auf eine beschränkte Anzahl von Würfeln, und können dann jedesmal diejenigen Würfel des Netzes gezählt werden, die ganz im Inneren der Punktmenge aufgehen, und wieder alle, die überhaupt mindestens einen Punkt der Menge aufnehmen, und können aus diesen Anzahlen durch Multiplication mit der $n$\textsuperscript{ten} Potenz der Kante des Netzes, wie hier für einen Strahlenkörper, zwei bestimmte Grössen $A$ und $U$ hergeleitet werden. Herr C. Jordan\footnote{\emph{Remarques sur les intégrales définies}, Journ. de Math. 4. série, tome 8, 1892, p. 77.} hat nachgewiesen, dass dann immer mit abnehmender Kante des Würfelnetzes die Grösse $A$ und desgleichen die Grösse $U$ je nach einem bestimmten Grenzwerth convergiren; doch kann der Grenzwerth für $U$ dabei anders ausfallen als der für $A$. Stellt es sich bei einer Punktmenge heraus, dass für sie $A$ und $U$ auf die bezeichnete Art nach einem und demselben Grenzwerthe convergiren, wie solches hier für einen Strahlenkörper dargethan ist, so soll der betreffende Grenzwerth das \emph{Volumen} der Punktmenge \emph{in} $x_1, \ldots x_n$ heissen oder, wo der letztere Zusatz überflüssig erscheint, auch schlechthin das Volumen der Punktmenge.

Es ist einleuchtend, dass das Volumen eines Strahlenkörpers $S(\mathfrak{c}\mathfrak{x}) \leq t$, unter $t$ irgend eine positive Grösse verstanden, das $t^n$-fache des Volumens des Strahlenkörpers $S(\mathfrak{c}\mathfrak{x}) \leq 1$ sein wird, indem bei dem ersteren Körper die Würfelnetze von der Kante $t\delta$ auf dieselben An\Pg{61}zahlen $a$ und $u$ führen, wie bei dem letzteren die Würfelnetze von der Kante $\delta$, und $t\delta$ und $\delta$ sich gleichzeitig der Null nähern. Ferner werden die Volumina eines Strahlenkörpers $S(\mathfrak{c}\mathfrak{x}) \leq 1$ von einem Punkte $\mathfrak{c}$ aus und des zugehörigen Strahlenkörpers $S(\mathfrak{o}\mathfrak{x}) \leq 1$ vom Nullpunkte $\mathfrak{o}$ aus identisch sein.

Das Volumen eines Würfels ergiebt sich, indem für einen Würfel $g = G =$ dem Reciproken der halben Kante genommen werden kann, aus \FR{25-1}{(1)} und \FR{25-2}{(2)} gleich der $n$\textsuperscript{ten} Potenz der Kante.

\AtKey{\Here-sub-25-III}III. Es ist noch die folgende speciellere Bedeutung des Volumens eines Strahlenkörpers $S(\mathfrak{c}\mathfrak{x}) \leq 1$ zu erwähnen.

Es sei $\Omega$ irgend eine positive Grösse und $j$ die Anzahl aller solchen Punkte $\mathfrak{x}$, für welche jede der Coordinaten $x_1, \ldots x_n$ eine ganze Zahl ist und dabei die Ungleichung $S(\mathfrak{c}\mathfrak{x}) \leq \Omega$ gilt. \emph{Dann convergirt der Quotient $\frac{j}{\Omega^n}$ mit unbegrenzt wachsendem $\Omega$ nach dem Volumen des Körpers $S(\mathfrak{c}\mathfrak{x}) \leq 1$.}

Denn denkt man sich den Körper $S(\mathfrak{c}\mathfrak{x}) \leq \Omega$ und die Menge aller Punkte mit lauter ganzzahligen Coordinaten $x_1, \ldots x_n$ vom Punkte $\mathfrak{c}$ aus im Verhältnisse $1 : \Omega$ dilatirt, so entstehen daraus der Körper $S(\mathfrak{c}\mathfrak{x}) \leq 1$ und die Mittelpunkte der sämmtlichen Würfel eines gewissen Würfelnetzes von der Kante $\frac{1}{\Omega}$, und $j$ bedeutet dann die Anzahl derjenigen unter diesen Mittelpunkten, die der Ungleichung $S(\mathfrak{c}\mathfrak{x}) \leq 1$ genügen. Darunter finden sich nun die Mittelpunkte aller von diesen Würfeln, die nach \Go{\Here-sub-25-I}{I}. den Bereich $\mathfrak{A}$ ergeben, und sicherlich nur die Mittelpunkte solcher von diesen Würfeln, die nach \Go{\Here-sub-25-I}{I}. in den Bereich $\mathfrak{U}$ eingehen, und daraus folgt dann in Bezug auf dieses Würfelnetz von der Kante $\frac{1}{\Omega}$:
\FA{25-13}\[A \leq \frac{j}{\Omega^n} \leq U. \tag{13}\]
Diese Ungleichungen nun beweisen mit Rücksicht auf die Resultate aus \Go{\Here-sub-25-II}{II}. die aufgestellte Behauptung.

Unter gewissen Umständen, wie beispielsweise, wenn $S(\mathfrak{c}\mathfrak{x}) \leq 1$ einen nirgends concaven Körper vorstellt, kann man noch über die Differenz $\frac{j}{\Omega^n} - J$ eine bemerkenswerthe Aussage machen. Nämlich in dem genannten Falle giebt es, wenn $\Omega_0$ irgend eine positive Grösse bedeutet, nach \FR{25-12}{(12)} immer eine solche Constante $J'$, dass man für alle Würfelnetze mit Kanten $\frac{1}{\Omega}$, die $\leq \frac{1}{\Omega_0}$ sind, \Pg{62}
\[U - A \leq \frac{J'}{\Omega}\]
hat, und daraus folgt dann mit Rücksicht auf \FR{25-13}{(13)}:
\FA{25-14}\[\operatorname{abs}(j - J\Omega^n) \leq J'\Omega^{n-1} \qquad (\Omega \geq \Omega_0). \tag{14}\]

\setcounter{footnote}{0}\PaperStart{29}{26. Volumen einer Vereinigung von Strahlenkörpern}
\SecTitle{26.}{Volumen einer Vereinigung von Strahlenkörpern.}

\AtKey{\Here-sub-26-I}I. Es seien $K_1$, $K_2$, $\ldots$ eine endliche Anzahl von Strahlenkörpern, die nach Belieben aufeinander fallen können, und es bedeute $K$ die Punktmenge, welche durch Vereinigung der Punkte aller dieser Körper entsteht. Dann hat auch $K$ ein bestimmtes Volumen.

Denn es werde irgend ein Würfelnetz betrachtet, man bilde in Bezug auf dieses gemäss \Go{\Here-sub-25-II}{25. II.} die Grössen $A$ und $U$ für $K$, und es seien $A_1$, $U_1$, $A_2$, $U_2$, $\ldots$ die entsprechenden Grössen für $K_1$, $K_2$, $\ldots$ Dann stellt die Differenz $U - A$ das Volumen aller derjenigen Würfel des Netzes vor, die mindestens einen Punkt der Begrenzung von $K$ enthalten, und $U_1 - A_1$, $U_2 - A_2$, $\ldots$ haben die entsprechende Bedeutung für $K_1$, $K_2$, $\ldots$; jeder Punkt der Begrenzung von $K$ aber muss auch bei mindestens einem der Körper $K_1$, $K_2$, $\ldots$ der Begrenzung angehören, indem ein solcher Punkt für keinen dieser Körper ein innerer Punkt und auch nicht für alle zugleich ein äusserer Punkt sein kann, und danach ergiebt sich:
\[(U - A) \leq (U_1 - A_1) + (U_2 - A_2) + \cdots.\]
Mit abnehmender Kante des Netzes convergirt nach 24. \FR{25-9}{(9)}\Sic{9} jeder der Summanden rechts nach Null, und wird dasselbe also auch mit der Differenz auf der linken Seite der Fall sein, d. h. wie eine positive Grösse $\iota$ auch angenommen wird, existirt stets eine solche positive Grösse $\varepsilon$, dass man in Bezug auf jedes Würfelnetz mit einer Kante $< \varepsilon$ hat:
\[U - A < \iota.\]

Nun mögen $A$, $U$ sich auf irgend ein erstes Würfelnetz beziehen, und es mögen $A^*$, $U^*$ die entsprechenden Grössen für $K$ in Bezug auf irgend ein zweites Würfelnetz sein. Nach \Go{\Here-sub-23-I}{23. I.} ist dann immer $A^* < U$, $A < U^*$, also
\[A^* - A < U - A, \quad U - U^* < U - A,\]
und wenn beide Würfelnetze je eine Kante $< \varepsilon$ haben, geht so
\[\operatorname{abs}(A^* - A) < \iota, \quad \operatorname{abs}(U - U^*) < \iota\]
hervor. Die gefundenen Ungleichungen zeigen, dass mit abnehmender \Pg{63}Kante des Netzes sowohl $A$ wie $U$ nach einem bestimmten und beide nach demselben Grenzwerthe convergiren.

\AtKey{\Here-sub-26-II}II. Es sei eine endliche Anzahl von Punktmengen gegeben, $K_1$, $K_2$, $\ldots$, die in ihren inneren Punkten durchweg verschieden seien und von denen jede ein bestimmtes Volumen habe, und es sei $K$ eine Punktmenge ebenfalls mit bestimmtem Volumen, welche jede der Punktmengen $K_1$, $K_2$, $\ldots$ enthalte. Wird in Bezug auf irgend ein Würfelnetz für $K$ die Grösse $A$ nach \Go{\Here-sub-25-II}{25. II.} gebildet, und sind $A_1$, $A_2$, $\ldots$ die entsprechenden Grössen für $K_1$, $K_2$, $\ldots$, so ist dann immer:
\[A_1 + A_2 + \cdots \leq A;\]
denn die Würfel des Netzes, die aus lauter inneren Punkten von $K_1$ bestehen, diejenigen, die aus lauter inneren Punkten von $K_2$ bestehen, u. s. w., alle diese Würfel sind unter einander durchweg verschieden, und sie gehören sämmtlich zu \emph{den} Würfeln des Netzes, die aus lauter inneren Punkten von $K$ bestehen. Diese Ungleichung führt dann, wenn man die Kante des Würfelnetzes sich der Null nähern lässt, zu der Folgerung, dass das Volumen von $K$ nicht kleiner als die Summe der Volumina von $K_1$, $K_2$, $\ldots$ ist.

\AtKey{\Here-sub-26-III}III. Es seien $K$, $K_1$, $K_2$, $\ldots$ eine endliche Anzahl von Punktmengen, von denen jede ein bestimmtes Volumen habe, und es sei $K$ ganz enthalten in der Vereinigung aus $K_1$, $K_2$, $\ldots$ Wird in Bezug auf irgend ein Würfelnetz für $K$ die Grösse $U$ nach \Go{\Here-sub-25-II}{25. II.} gebildet, und sind $U_1$, $U_2$, $\ldots$ die entsprechenden Grössen für $K_1$, $K_2$, $\ldots$, so ergiebt sich immer:
\[U \leq U_1 + U_2 + \cdots;\]
denn jeder Punkt aus $K$ gehört mindestens einer der Punktmengen $K_1$, $K_2$, $\ldots$ an, und kommt infolgedessen jeder Würfel des Netzes, der sein Volumen zur Grösse $U$ beiträgt, auch bei der Bildung mindestens einer der Grössen $U_1$, $U_2$, $\ldots$ in Betracht. Diese Ungleichung führt dann zu der Folgerung, dass das Volumen von $K$ nicht grösser als die Summe der Volumina von $K_1$, $K_2$, $\ldots$ ist.

\setcounter{footnote}{0}\PaperStart{30}{27. Volumen eines Parallelepipedum}
\SecTitle{27.}{Volumen eines Parallelepipedum.}

\AtKey{\Here-sub-27-I}I. Es seien
\FA{27-1}\[\begin{aligned} \xi_1 &= a_{11}x_1 + \cdots + a_{n1}x_n, \\ \dots &\dots\dots\dots \\ \xi_n &= a_{1n}x_1 + \cdots + a_{nn}x_n \end{aligned} \tag{1}\]
$n$ lineare Formen in $x_1, \ldots x_n$ mit reellen Coefficienten und einer von Null verschiedenen Determinante; dieselbe heisse $D$. Durch solche \Pg{64}Gleichungen werden alle möglichen Werthsysteme $x_1, \ldots x_n$ und alle möglichen Werthsysteme $\xi_1, \ldots \xi_n$ eindeutig auf einander bezogen, und unter einem Punkt kann nun zu gleicher Zeit ein System $x_1, \ldots x_n$ und das vermöge \FR{27-1}{(1)} dazu gehörige System $\xi_1, \ldots \xi_n$ verstanden werden. Es mögen ferner für die Systeme $\xi_1, \ldots \xi_n$ die Begriffe \emph{Spanne}, \emph{Richtung}, \emph{Würfel} in analoger Weise definirt werden wie in \Go{\Here-5}{2.} für die Systeme $x_1, \ldots x_n$, und zur Unterscheidung dieser neuen Begriffe von den gleich benannten, die sich auf Systeme $x_1, \ldots x_n$ beziehen, möge bei letzteren der Zusatz „in $x_1, \ldots x_n$“, bei ersteren der Zusatz „in $\xi_1, \ldots \xi_n$“ gemacht werden. Bedeuten $\mathfrak{a}$ und $\mathfrak{b}$ zwei verschiedene Punkte, so sind dann die Spannen von $\mathfrak{a}$ nach $\mathfrak{b}$ und ebenso die Richtungen $\mathfrak{a}\mathfrak{b}$ in $x_1, \ldots x_n$ und in $\xi_1, \ldots \xi_n$ eindeutig durch einander bestimmt, und es entsprechen ferner einander Paare entgegengesetzter Richtungen in $x_1, \ldots x_n$ und in $\xi_1, \ldots \xi_n$. Daraus geht dann hervor, dass jeder Strahlenkörper, jede nirgends concave Fläche, jede Punktmenge mit Mittelpunkt in $\xi_1, \ldots \xi_n$ denselben Charakter auch in $x_1, \ldots x_n$ trägt und umgekehrt.

Die Würfel in $\xi_1, \ldots \xi_n$, wenn $\xi_1, \ldots \xi_n$ irgendwie in der bei \FR{27-1}{(1)} angegebenen Weise von $x_1, \ldots x_n$ abhängen, sind diejenigen Bereiche, welche \emph{Parallelepipeda} in der Mannigfaltigkeit der Systeme $x_1, \ldots x_n$ heissen. Es soll jetzt das Volumen eines beliebigen Parallelepipedum in $x_1, \ldots x_n$ bestimmt werden. Es wird nach einer Bemerkung am Schlusse von \Go{\Here-sub-25-II}{25. II.} genügen, ein Parallelepipedum mit dem Nullpunkte als Mittelpunkt zu betrachten.

\AtKey{\Here-sub-27-II}II. Der Bereich
\FA{27-2}\[-1 \leq \xi_1 \leq 1, \ldots -1 \leq \xi_n \leq 1 \tag{2}\]
repräsentirt, wenn $\xi_1, \ldots \xi_n$ die bei \FR{27-1}{(1)} angegebene Bedeutung haben, bereits ein beliebiges Parallelepipedum mit dem Nullpunkt als Mittelpunkt. Es mögen diejenigen Strahldistanzen $S(\mathfrak{a}\mathfrak{b})$ eingeführt werden, für welche dieses Parallelepipedum den Aichkörper, den Körper $S(\mathfrak{o}\mathfrak{x}) \leq 1$, darstellt. Dann bedeutet $S(\mathfrak{a}\mathfrak{b})$ das Maximum unter den absoluten Beträgen von $\xi_1, \ldots \xi_n$, wenn in diese Formen für $x_1, \ldots x_n$ die relativen Coordinaten von $\mathfrak{b}$ in Bezug auf $\mathfrak{a}$ eingesetzt werden. Die in \Go{\Here-6}{3.} eingeführte Grösse $\frac{G}{n}$ erweist sich gleich dem Maximum unter den absoluten Beträgen der $n^2$ Coefficienten $a_{hk}$ in \FR{27-1}{(1)}.

Die Auflösung der Gleichungen \FR{27-1}{(1)} nach $x_1, \ldots x_n$ laute:
\FA{27-3}\[x_h = \alpha_{h1}\xi_1 + \cdots + \alpha_{hn}\xi_n \qquad (h = 1, \ldots n), \tag{3}\]
und es sei $\frac{\Gamma}{n}$ das Maximum unter den absoluten Beträgen der $n^2$ Coefficienten $\alpha_{hk}$. Für jeden Punkt $\mathfrak{x}$ der Fläche $S(\mathfrak{o}\mathfrak{x}) = 1$, d. i. auf der \Pg{65}Begrenzung des Parallelepipedum \FR{27-2}{(2)}, gelten, wie überall in diesem Parallelepipedum, die Ungleichungen $\operatorname{abs} \xi_1 \leq 1, \ldots \operatorname{abs} \xi_n \leq 1$, und ergiebt sich aus \FR{27-3}{(3)} dann das Maximum unter den absoluten Beträgen der Coordinaten $x_1, \ldots x_n$ von $\mathfrak{x}$, d. i. die Spanne $E(\mathfrak{o}\mathfrak{x})$, jedesmal $\leq \Gamma$. Nach der Natur von Strahldistanzen ist dann $\Gamma$ zugleich eine obere Grenze für alle Quotienten $\frac{E(\mathfrak{a}\mathfrak{b})}{S(\mathfrak{a}\mathfrak{b})}$, und kann daher für die Grösse $g$ in \Go{\Here-27}{24.}, d. i. als positive untere Grenze der Distanzcoefficienten, die Grösse $\frac{1}{\Gamma}$ verwandt werden.

\AtKey{\Here-sub-27-III}III. Die gestellte Aufgabe soll nun zunächst unter der Annahme erledigt werden, dass die $n^2$ Coefficienten $a_{hk}$ aus den Formen $\xi_1, \ldots \xi_n$ in lauter rationalen Verhältnissen zu einander stehen. Dann wird es eine positive Grösse $\lambda$ von solcher Art geben, dass die Producte $\lambda a_{hk}$ sämmtlich gleich ganzen Zahlen werden.

Es bedeute $\Omega$ irgend eine positive Grösse und $j$ die Anzahl aller Punkte mit lauter ganzzahligen Coordinaten $x_1, \ldots x_n$, welche der Bedingung $S(\mathfrak{o}\mathfrak{x}) \leq \Omega$ genügen. Nach \Go{\Here-sub-25-III}{25. III.} ist das Volumen des Körpers $S(\mathfrak{o}\mathfrak{x}) \leq 1$ identisch mit der Grenze des Quotienten $\frac{j}{\Omega^n}$ für ein unbegrenzt wachsendes $\Omega$. Um die Anzahl $j$ angenähert zu erhalten, bemerke man, dass, wenn in einer linearen Substitution
\FA{27-4}\[x_h = l_{h1}y_1 + \cdots + l_{hn}y_n \qquad (h = 1, \ldots n) \tag{4}\]
zur Einführung von neuen Variabeln $y_1, \ldots y_n$ an Stelle von $x_1, \ldots x_n$ die Coefficienten $l_{hk}$ sämmtlich ganze Zahlen sind und ihre Determinante $= \pm 1$ ist, durch die Substitution die verschiedenen ganzzahligen Systeme $x_1, \ldots x_n$ eindeutig den verschiedenen ganzzahligen Systemen $y_1, \ldots y_n$ zugeordnet werden; es wird dann $j$ zugleich die Anzahl derjenigen ganzzahligen Systeme $y_1, \ldots y_n$ sein, welche der Bedingung $S(\mathfrak{o}\mathfrak{x}) \leq \Omega$ genügen, nachdem in dieser für die Coordinaten $x_1, \ldots x_n$ von $\mathfrak{x}$ die Ausdrücke \FR{27-4}{(4)} eingeführt sind. Wenn nun die Coefficienten $a_{hk}$ in lauter rationalen Verhältnissen zu einander stehen, kann eine solche Substitution \FR{27-4}{(4)} mit ganzzahligen Coefficienten und einer Determinante $\pm 1$ gefunden werden, dass die Formen $\xi_1, \ldots \xi_n$ in $y_1, \ldots y_n$ Ausdrücke erlangen:
\FA{27-5}\[\begin{aligned} \xi_1 &= b_{11}y_1, \\ \dots &\dots\dots \\ \xi_n &= b_{1n}y_1 + \cdots + b_{nn}y_n, \end{aligned} \tag{5}\]
welche die Bedingungen erfüllen:
\[b_{hk} = 0 \quad (h > k), \quad b_{hh} > 0 \quad (h, k = 1, \ldots n).\]
\Pg{66}Nach dem Multiplicationssatze der Determinanten wird dabei $b_{11} \ldots b_{nn}$ gleich dem absoluten Betrage von $D$ werden.

Um den Beweis für diese Behauptung zu erbringen, hat man nur nöthig, die Wirkung folgender vier speciellen Substitutionen mit ganzzahligen Coefficienten und mit einer Determinante $\pm 1$ auf die Formen $\xi_1, \ldots \xi_n$ in \FR{27-1}{(1)} zu erwägen. Die neuen Variabeln in diesen Substitutionen mögen $u_1, \ldots u_n$ heissen, und es möge in der ersten Substitution $x_h = u_h - u_k$, in der zweiten $x_h = u_h + u_k$, in der dritten $x_h = u_m$, $x_m = u_h$, in der vierten $x_m = -u_m$ gesetzt werden, unter $h$ und $k$ oder $h$ und $m$ zwei verschiedene oder unter $m$ irgend eine der Zahlen $1, \ldots n$ verstanden; die hier nicht genannten der Variabeln $x_1, \ldots x_n$ aber mögen jede einfach gleich der neuen Variable mit demselben Index gesetzt werden. Das quadratische Schema der Coefficienten von $\xi_1, \ldots \xi_n$ nach diesen Substitutionen geht dann aus dem Schema der Coefficienten in \FR{27-1}{(1)}:
\[\begin{vmatrix} a_{11}, & \ldots & a_{n1} \\ \dots & \dots & \dots \\ a_{1n}, & \ldots & a_{nn} \end{vmatrix}\]
hervor, bei der ersten Substitution, indem hier in jeder Horizontalreihe von der $k$\textsuperscript{ten} Grösse die $h$\textsuperscript{te} subtrahirt wird, bei der zweiten, indem in jeder Horizontalreihe zu der $k$\textsuperscript{ten} Grösse die $h$\textsuperscript{te} addirt wird, bei der dritten, indem in jeder Horizontalreihe die $h$\textsuperscript{te} und $m$\textsuperscript{te} Grösse vertauscht werden, bei der vierten, indem in jeder Horizontalreihe die $m$\textsuperscript{te} Grösse mit $-1$ multiplicirt wird.

Wenn nun die Formen $\xi_1, \ldots \xi_n$ in \FR{27-1}{(1)} nicht schon die bei \FR{27-5}{(5)} bezeichneten Bedingungen erfüllen, so sei unter ihnen $\xi_m$ die erste Form, die diesen Bedingungen nicht entspricht; falls $m > 1$ ist, sind dann gemäss \FR{27-5}{(5)} in $\xi_1, \ldots \xi_{m-1}$ insbesondere die Coefficienten vom $m$\textsuperscript{ten} an durchweg Null, und es können alsdann, und ebenso wenn $m = 1$ ist, nicht die Coefficienten $a_{mm}, \ldots a_{nm}$ in $\xi_m$ sämmtlich Null sein, indem sich sonst die Determinante von $\xi_1, \ldots \xi_n$ gleich Null herausstellen würde. Sind nun unter diesen Coefficienten mindestens zwei von Null verschieden, z. B. $a_{hm}$ und $a_{km}$ ($h \geq m$, $k \geq m$, $h \gtrless k$) und ist etwa $\operatorname{abs} a_{hm} < \operatorname{abs} a_{km}$\Sic{10}, so tritt bei Anwendung der ersten oder zweiten Substitution, je nachdem $a_{hm}$ und $a_{km}$ gleiche oder verschiedene Vorzeichen haben, eine Verringerung in der Function $\operatorname{abs} \lambda a_{km}$ der Ausdrücke \FR{27-1}{(1)} ein, die eine \emph{ganze Zahl} ist; wenn ferner unter jenen Coefficienten nur einer von Null verschieden ist, dies jedoch nicht $a_{mm}$, sondern etwa $a_{hm}$ ($h > m$) ist, bewirkt die dritte Substitution eine Vertauschung dieses Coefficienten mit dem $m$\textsuperscript{ten}, und \Pg{67}endlich, wenn von jenen Coefficienten der $m$\textsuperscript{te} allein von Null verschieden, aber negativ ist, ersetzt ihn die vierte Substitution durch die entgegengesetzte positive Grösse. Falls $m > 1$ ist, erfahren bei allen diesen Substitutionen die der Form $\xi_m$ in der Reihe $\xi_1, \ldots \xi_n$ vorangehenden Formen wegen des schon oben hervorgehobenen Umstandes keine Aenderung in ihren Coefficienten.

Wenn nun nach der für jeden Fall hier bezeichneten Substitution die neuen Ausdrücke von $\xi_1, \ldots \xi_n$ in $u_1, \ldots u_n$ noch nicht den Bedingungen bei \FR{27-5}{(5)} entsprechen, kann nach demselben Principe mit diesen Ausdrücken weiter operirt werden; und aus dem Umstande, dass eine positive ganze Zahl nur eine beschränkte Anzahl von Verringerungen zulässt, nach denen sie diesen Charakter behält, und andererseits, dass die Zahl $m$ hier nur eine beschränkte Anzahl von Vergrösserungen zulässt, leuchtet ein, dass nach einer endlichen Anzahl derartiger Operationen an Stelle von $x_1, \ldots x_n$ solche Variabeln $y_1, \ldots y_n$ durch eine \Example{30}ganzzahlige Substitution mit einer Determinante $\pm 1$ werden eingeführt sein, dass in ihnen $\xi_1, \ldots \xi_n$ wie in \FR{27-5}{(5)} ausfallen.

Nun mögen für $\xi_1, \ldots \xi_n$ die Ausdrücke \FR{27-5}{(5)} zu Grunde gelegt werden; $j$ bedeutet die Anzahl der ganzzahligen Systeme $y_1, \ldots y_n$, die den Bedingungen
\[-\Omega \leq \xi_1 \leq \Omega, \ldots \quad -\Omega \leq \xi_n \leq \Omega\]
genügen. Von diesen Bedingungen enthält jetzt die erste nur $y_1$, die zweite nur $y_1$ und $y_2$, u. s. w. Die erste dieser Bedingungen kann
\[-\frac{\Omega}{b_{11}} \leq y_1 \leq \frac{\Omega}{b_{11}}\]
geschrieben werden. Die Anzahl der ganzen Zahlen $y_1$, welche ihr genügen, ist jedenfalls $\leq \frac{2\Omega}{b_{11}} + 1$ und $> \frac{2\Omega}{b_{11}} - 1$. Zu jeder dieser Zahlen $y_1$ kann es Zahlen $y_2$ geben, die der zweiten Bedingung genügen, u. s. f. Ist $m \leq n$ und stellt $y_1, \ldots y_{m-1}$ irgend ein bestimmtes System von ganzen Zahlen vor, welches die $m - 1$ ersten jener Bedingungen erfüllt, so ergiebt sich die Anzahl der ganzen Zahlen $y_m$, welche mit diesem Systeme verbunden, die $m$\textsuperscript{te} Bedingung erfüllen, $\leq \frac{2\Omega}{b_{mm}} + 1$ und $\geq \frac{2\Omega}{b_{mm}} - 1$. Nun möge die Grösse $\Omega$, die schliesslich über jede Grenze wachsen soll, bereits grösser als alle $n$ Grössen $\frac{b_{11}}{2}, \cdots \frac{b_{nn}}{2}$ sein. Dann ergiebt sich daraus die Anzahl $j$
\[< \left(\frac{2\Omega}{b_{11}} + 1\right)\Sic{11} \cdots \left(\frac{2\Omega}{b_{nn}} + 1\right) \quad \text{und} \quad > \left(\frac{2\Omega}{b_{11}} - 1\right) \cdots \left(\frac{2\Omega}{b_{nn}} - 1\right),\]
\Pg{68}und als Grenze des Quotienten $\frac{j}{\Omega^n}$ für ein unbegrenzt wachsendes $\Omega$ findet man $\frac{2^n}{b_{11} \ldots b_{nn}}$.

{\itshape Danach ist das Volumen des Parallelepipedum \FR{27-2}{(2)} gleich $\frac{2^n}{\operatorname{abs} D}$.\par}

\AtKey{\Here-sub-27-IV}IV. Dieses Resultat ist zunächst nur unter der Annahme bewiesen, dass die Coefficienten in den Formen $\xi_1, \ldots \xi_n$ in lauter rationalen Verhältnissen zu einander stehen. Nun seien diese Coefficienten $a_{hk}$ beliebige reelle Grössen. Es sei $\varepsilon$ irgend eine positive Grösse, und es mögen irgend $n^2$ Grössen $\varepsilon_{hk}$ $(h, k = 1, \ldots n)$ angenommen werden, für die durchweg $\operatorname{abs} \varepsilon_{hk} \leq \varepsilon$ ist; sodann werde
\[\eta_k = (a_{1k} + \varepsilon_{1k}) x_1 + \cdots + (a_{nk} + \varepsilon_{nk}) x_n \qquad (k = 1, \ldots n),\]
also
\[\eta_k = \xi_k + \varepsilon_{1k} x_1 + \cdots + \varepsilon_{nk} x_n \qquad (k = 1, \ldots n)\]
gesetzt. Auf der Begrenzung des Parallelepipedum \FR{27-2}{(2)}, auf der Fläche $S(\mathfrak{o}\mathfrak{x}) = 1$, sind in jedem Punkte $\mathfrak{x}$ die Grössen $\operatorname{abs} \xi_1, \ldots \operatorname{abs} \xi_n$ sämmtlich $\leq 1$ und ist beständig mindestens eine unter ihnen gleich 1, und sind ferner nach \Go{\Here-sub-27-II}{II}. $\operatorname{abs} x_1, \ldots \operatorname{abs} x_n$ sämmtlich $\leq \Gamma$. In jedem Punkte $\mathfrak{x}$ auf dieser Fläche werden infolgedessen die Grössen
\[\operatorname{abs} \eta_1, \ldots \operatorname{abs} \eta_n\]
sämmtlich $\leq 1 + n\varepsilon\Gamma$, und wird immer mindestens eine unter ihnen $\geq 1 - n\varepsilon\Gamma$ sein. Nun möge $\varepsilon < \frac{1}{n\Gamma}$ gewählt sein; dann können $\eta_1, \ldots \eta_n$ in keinem Punkte $\mathfrak{x}$ auf dieser Fläche und daher überhaupt in keinem, vom Nullpunkte verschiedenen Punkte sämmtlich verschwinden. Die Determinante $|a_{hk} + \varepsilon_{hk}|$ dieser Formen ist dann also für alle möglichen Werthe $\varepsilon_{hk}$ mit absoluten Beträgen $\leq \varepsilon$ von Null verschieden, und da sie von jeder dieser Grössen linear abhängt (als stetige Function dieser Grössen) auch stets von demselben Vorzeichen, also dem Vorzeichen von $|a_{hk}| = D$; es kann ferner eine positive, nur von $\varepsilon$, nicht von den $\varepsilon_{hk}$ abhängige Grösse $\delta$ angegeben werden, die mit $\varepsilon$ zugleich nach Null convergirt, so dass immer $\operatorname{abs}(|a_{hk} + \varepsilon_{hk}| - |a_{hk}|) \leq \delta$ ist.

Nun mögen für einen Augenblick mit $T(\mathfrak{a}\mathfrak{b})$ diejenigen Strahldistanzen bezeichnet werden, für welche das Parallelepipedum
\[-1 \leq \eta_1 \leq 1, \ldots -1 \leq \eta_n \leq 1\]
den Aichkörper vorstellt. Auf der Fläche $S(\mathfrak{o}\mathfrak{x}) = 1$ ist dann nach dem vorhin Bemerkten in jedem Punkte $T(\mathfrak{o}\mathfrak{x}) \leq 1 + n\varepsilon\Gamma$ und $T(\mathfrak{o}\mathfrak{x}) \geq 1 - n\varepsilon\Gamma$. Also wird das Parallelepipedum $S(\mathfrak{o}\mathfrak{x}) \leq 1$ das \Pg{69}Parallelepipedum $T(\mathfrak{o}\mathfrak{x}) \leq 1 - n\varepsilon\Gamma$ ganz in sich enthalten und selbst ganz in dem Parallelepipedum $T(\mathfrak{o}\mathfrak{x}) \leq 1 + n\varepsilon\Gamma$ enthalten sein, und wird deshalb das gesuchte Volumen des ersten Parallelepipedum, $J$, gewiss nicht kleiner als das Volumen des an zweiter Stelle, nicht grösser als das Volumen des an dritter Stelle genannten Parallelepipedums sein (vgl. \Go{\Here-sub-26-II}{26. II.} oder \Go{\Here-sub-26-III}{III}). Wie man nun auch $\varepsilon$ angenommen hat, können die Grössen $\varepsilon_{hk}$ in dem durch die Ungleichungen $\operatorname{abs} \varepsilon_{hk} \leq \varepsilon$ gegebenen Spielraume stets so gewählt werden, dass alle $n^2$ Summen $a_{hk} + \varepsilon_{hk}$ rationale Zahlen werden; dann können die Volumina der zwei letzten Parallelepipeda nach \Go{\Here-sub-27-III}{III}. berechnet werden, und man erhält:
\[\frac{2^n (1 - n\varepsilon\Gamma)^n}{\operatorname{abs} |a_{hk} + \varepsilon_{hk}|} \leq J \leq \frac{2^n (1 + n\varepsilon\Gamma)^n}{\operatorname{abs} |a_{hk} + \varepsilon_{hk}|}\]
Indem nun $\varepsilon$ beliebig klein gewählt und damit zugleich $|a_{hk} + \varepsilon_{hk}|$ der Grösse $|a_{hk}| = D$ beliebig genähert werden kann, geht daraus $J = \frac{2^n}{\operatorname{abs} D}$ hervor. Nachdem dieser Ausdruck für das Volumen eines Parallelepipedum als allgemein gültig erkannt ist, gilt die vorstehende Ungleichung auch für beliebige $\varepsilon_{hk}$, für die man $\operatorname{abs} \varepsilon_{hk} \leq \varepsilon$ hat, und es giebt dies noch zu folgender nützlichen Bemerkung Anlass: Ist $\varepsilon$ eine positive Grösse $< \frac{1}{n\Gamma}$ und werden irgend $n^2$ Grössen $\varepsilon_{hk}$ mit absoluten Beträgen $\leq \varepsilon$ angenommen, so liegt der Werth der Determinante $|a_{hk} + \varepsilon_{hk}|$ immer in dem durch $|a_{hk}| (1 - n\varepsilon\Gamma)^n$ und $|a_{hk}| (1 + n\varepsilon\Gamma)^n$ begrenzten Intervalle, die Grenzen eingeschlossen.

\setcounter{footnote}{0}\PaperStart{31}{28. Verhalten der Volumina bei linearer Transformation der Coordinaten}
\SecTitle{28.}{Verhalten der Volumina bei linearer Transformation der Coordinaten.}

Es sei
\FA{28-1}\[x_h = c_{h1} z_1 + \cdots + c_{hn} z_n \qquad (h = 1, \ldots n) \tag{1}\]
eine lineare Substitution mit reellen Coefficienten und einer von Null verschiedenen Determinante $|c_{hk}|$, und es sei $K$ eine Punktmenge mit bestimmtem Volumen in $z_1, \ldots z_n$, welches $J_z$ heissen möge. \emph{Dann besitzt $K$ auch ein bestimmtes Volumen in $x_1, \ldots x_n$, und zwar ist dieses $= J_z \operatorname{abs} |c_{hk}|$.} Denn es werde irgend ein Würfelnetz in $z_1, \ldots z_n$ betrachtet, es sei $\varkappa$ die Kante seiner Würfel, und es seien $K_1, \ldots K_a$ diejenigen Würfel des Netzes, die ganz aus inneren Punkten von $K$ bestehen, und $K_{a+1}, \ldots K_u$ die sonstigen Würfel des Netzes, welche mindestens einen Punkt von $K$ enthalten. Der Voraussetzung nach kann dadurch, dass $\varkappa$ unter einer geeigneten Grenze angenommen wird, erzielt werden, dass $a\varkappa^n$ und $u\varkappa^n$ von $J_z$ beliebig \Pg{70}wenig differiren. Die Würfel $K_1, \ldots K_u$ stellen in $x_1, \ldots x_n$ Parallelepipeda vor, und von diesen sind $K_1, \ldots K_a$ ganz in $K$ enthalten und dazu in ihren inneren Punkten durchweg verschieden, und andererseits ist $K$ ganz in $K_1, \ldots K_u$ enthalten.

Wird nun irgend ein Würfelnetz in $x_1, \ldots x_n$ betrachtet, und werden in Bezug auf dasselbe nach \Go{\Here-sub-25-II}{25. II.} für $K$ die Grössen $A$ und $U$ gebildet, und werden die entsprechenden Grössen für $K_1, \ldots$ mit $A_1, U_1, \ldots$ bezeichnet, so findet man (nach \Go{\Here-sub-26-II}{26. II.} und \Go{\Here-sub-26-III}{III}):
\[A_1 + \cdots + A_a \leq A, \quad U \leq U_1 + \cdots + U_u.\]
Mit abnehmender Kante \emph{dieses} Würfelnetzes nun werden sich nach dem in \Go{\Here-30}{27.} Bewiesenen die Grössen $A_1, \ldots A_a$; $U_1, \ldots U_u$ eine jede der Grösse $\varkappa^n \operatorname{abs} |c_{hk}|$ nähern, und nähern sich damit die hier enthaltene untere Grenze für $A$ und obere Grenze für $U$ zwei Grössen, die von $J_z \operatorname{abs} |c_{hk}|$ Differenzen haben, die durch Verkleinerung von $\varkappa$ beliebig klein zu machen sind. Daraus geht nun in der That hervor, dass die Punktmenge $K$ in $x_1, \ldots x_n$ ein bestimmtes Volumen $= J_z \operatorname{abs} |c_{hk}|$ besitzt.

Mit Hülfe dieses Satzes kann beispielsweise das Volumen einer Zelle (vgl. \Go{\Here-12}{9.}) gefunden werden. Eine Zelle mit der Spitze im Nullpunkte wird nach \Go{\Here-12}{9.} durch Ungleichungen
\[0 \leq z_1 \leq \cdots \leq z_n \leq 1\]
definirt, in welchen $z_1, \ldots z_n$ mit $x_1, \ldots x_n$ durch Gleichungen von der Form \FR{28-1}{(1)} zusammenhängen; die Determinante dieser Gleichungen ist dabei gleich der Determinante aus den $n$ Reihen der Coordinaten der $n$ Basisecken der Zelle. Das Volumen der Zelle in $x_1, \ldots x_n$ ist dann gleich dem absoluten Betrage dieser Determinante, multiplicirt in das Volumen der Zelle in $z_1, \ldots z_n$. Letzteres Volumen erweist sich, indem man solche Würfelnetze in $z_1, \ldots z_n$ betrachtet, die als Mittelpunkt eines der Würfel den Nullpunkt haben, als gleich für die $n!$ Zellen, die durch
\[0 \leq z_{h_1} \leq \ldots \leq z_{h_n} \leq 1\]
dargestellt werden, unter $h_1, \ldots h_n$ eine jede Permutation von $1, \ldots n$ verstanden. Diese $n!$ Zellen sind nun in ihren inneren Punkten durchweg verschieden und ergeben zusammengenommen genau den Bereich
\[0 \leq z_1 < 1, \ldots \quad 0 < z_n \leq 1\Sic{12}\]
vom Volumen 1 in $z_1, \ldots z_n$; das Volumen jeder einzelnen dieser Zellen ergiebt sich daraus nach den Sätzen in \Go{\Here-sub-26-II}{26. II.} und \Go{\Here-sub-26-III}{III}. gleich $\frac{1}{n!}$.

\setcounter{footnote}{0}\PaperStart{32}{29. Untere Grenze für einhellige Distanzcoefficienten}
\SecTitle{\Pg{71}29.}{Untere Grenze für einhellige Distanzcoefficienten.}

Für die Distanzcoefficienten bei einhelligen Strahldistanzen hatte sich in \Go{\Here-6}{3.} eine gewisse obere Grenze $G$ sehr einfach ergeben. Es verdient nun Erwähnung, dass sich aus dem Volumen des Aichkörpers der Strahldistanzen, welches $J$ heissen möge, und dieser Grösse $G$ auch eine \emph{positive untere} Grenze für die Distanzcoefficienten ohne Weiteres entnehmen lässt. Die Bedeutung von $G$ (vgl. \Go{\Here-6}{3.}) war wesentlich die, dass die $2n$ Punkte, für welche jedesmal eine der Coordinaten $x_1, \ldots x_n$ gleich $\pm \frac{n}{G}$ ist und die $n - 1$ übrigen Coordinaten gleich Null sind, sämmtlich dem Aichkörper angehören, und, worauf es indess hier nicht ankommt, dass mindestens einer dieser Punkte auf der Aichfläche liegt.

Es sei $\gamma$ die \emph{grösste} untere Grenze für die Distanzcoefficienten, dann giebt es auf der Aichfläche mindestens einen Punkt $\mathfrak{c}$ mit einer Spanne $\frac{1}{\gamma}$ vom Nullpunkte. Es seien $c_1, \ldots c_n$ die Coordinaten eines solchen Punktes $\mathfrak{c}$, und es habe etwa $c_h$ einen absoluten Betrag $= \frac{1}{\gamma}$; sodann durchlaufe $k$ die $n - 1$ von $h$ verschiedenen der Zahlen $1, \ldots n$, und es bedeute $\vartheta_k$ jedesmal entweder $1$ oder $-1$. Der durch
\[\begin{gathered} x_h = c_h y_h, \quad x_k = c_k y_h + \frac{\vartheta_k n}{G} y_k \qquad \left(\begin{gathered} k = 1, \ldots n \\ \text{mit Ausn. von } h \end{gathered}\right) \\ y_1 \geq 0, \ldots y_n \geq 0, \quad y_1 + \cdots + y_n \leq 1 \end{gathered}\]
definirte Bereich stellt dann eine Zelle mit einer Ecke im Nullpunkte, einer Ecke in $\mathfrak{c}$ und den $n - 1$ weiteren Ecken in den vorhin genannten Punkten vor, und da die letzten $n$ Ecken sämmtlich dem Aichkörper angehören, ist nach \Go{\Here-13}{10.} diese Zelle jedesmal vollständig im Aichkörper enthalten. Alle so zu bildenden $2^{n-1}$ Zellen sind nun in ihren inneren Punkten durchweg verschieden; denn für einen inneren Punkt einer solchen Zelle ist regelmässig $y_k > 0$ und sind dann aus
\[\frac{G}{n}\left(x_k - \frac{c_k}{c_h} x_h\right) = \vartheta_k y_k\]
die für die Zelle charakteristischen Vorzeichen $\vartheta_k$ sicher zu entnehmen. Jede dieser Zellen hat nach \Go{\Here-31}{28.} ein Volumen $\frac{n^{n-1}}{n!\, G^{n-1} \gamma}$ Ferner\Sic{13} ist in allen diesen Zellen $\frac{x_h}{c_h} \geq 0$, und der Aichkörper enthält noch innere Punkte, für die $\frac{x_h}{c_h} < 0$ ist. Nach \Go{\Here-sub-26-II}{26. II.} geht daraus nun \Pg{72}
\[\frac{(2n)^{n-1}}{n!\, G^{n-1} \gamma} < J\]
hervor, sodass die positive Grösse $\frac{(2n)^{n-1}}{n!\, G^{n-1} J}$ sich $< \gamma$ und also als eine specielle positive untere Grenze der Distanzcoefficienten herausstellt.

Sind noch die Strahldistanzen wechselseitig, so hat der Aichkörper den Nullpunkt als Mittelpunkt und gehört der Bereich, der zu dem Bereiche der soeben betrachteten $2^{n-1}$ Zellen in Bezug auf den Nullpunkt symmetrisch ist, ebenfalls vollständig dem Aichkörper an, und diese zwei Bereiche sind in ihren inneren Punkten durchweg verschieden, indem $\frac{x_h}{c_h}$ in dem einen $\geq 0$, in dem anderen $\leq 0$ ist. Dann ergiebt sich sogar noch $\frac{2^n n^{n-1}}{n!\, G^{n-1} J} \leq \gamma$.

\KOpening{C3}{1}{\Pg{73}Drittes Kapitel.}{Körper, die infolge ihres Volumens mehr als einen Punkt mit ganzzahligen Coordinaten enthalten.}{Drittes Kapitel. Körper, die infolge ihres Volumens mehr als einen Punkt mit ganzzahligen Coordinaten enthalten}

\setcounter{footnote}{0}\PaperStart{33}{30. Arithmetischer Satz über die nirgends concaven Körper mit Mittelpunkt}
\SecTitle{30.}{Arithmetischer Satz über die nirgends concaven Körper mit Mittelpunkt.}

Die Menge aller Punkte mit lauter ganzzahligen Coordinaten, d. i. aller Systeme $x_1, \ldots x_n$, in welchen sowohl $x_1$ u. s. f. wie $x_n$ ganze Zahlen sind, möge das \emph{\Example{97}Zahlengitter} genannt werden. Ein einzelner Punkt aus dieser Menge soll kurzweg ein \emph{\Example{32}Gitterpunkt} heissen. Die relativen Coordinaten der sämmtlichen Gitterpunkte in Bezug auf einen festen Gitterpunkt ergeben jedesmal von Neuem alle möglichen Werthsysteme von $n$ ganzen Zahlen. In diesem und den nächsten Kapiteln sollen einige Eigenschaften des Zahlengitters entwickelt werden, die sich ebenso durch Anschaulichkeit auszeichnen wie sie mannigfache wichtige Anwendungen zulassen.

Es mögen mit $S(\mathfrak{a}\mathfrak{b})$ irgend welche \emph{Strahldistanzen} bezeichnet werden, d. h. nach den Erklärungen in \Go{\Here-4}{1.}, es soll $S(\mathfrak{a}\mathfrak{b})$ für einen beliebigen Punkt $\mathfrak{a}$ und einen beliebigen Punkt $\mathfrak{b}$ immer einen bestimmten Werth vorstellen, und zwar einen positiven Werth, wenn $\mathfrak{a}$ und $\mathfrak{b}$ verschieden sind, und sonst den Werth Null, und es soll bei verschiedenen Punkten $\mathfrak{a}$ und $\mathfrak{b}$ der Quotient $\frac{S(\mathfrak{a}\mathfrak{b})}{E(\mathfrak{a}\mathfrak{b})}$, unter $S(\mathfrak{a}\mathfrak{b})$\Sic{14} die \emph{Spanne} von $\mathfrak{a}$ nach $\mathfrak{b}$ verstanden (vgl. \Go{\Here-5}{2.}), allein von der \emph{Richtung} $\mathfrak{a}\mathfrak{b}$ abhängen; dieser Quotient hat die Benennung \emph{Distanzcoefficient} der Richtung $\mathfrak{a}\mathfrak{b}$ erhalten.

Es möge ferner angenommen werden, dass für die sämmtlichen Distanzcoefficienten eine \emph{positive} untere Grenze $g$ vorhanden sei. Dann giebt es unter den sämmtlichen Strahldistanzen von einem festen Gitterpunkte nach allen anderen Gitterpunkten immer eine bestimmte kleinste Grösse. Denn wie in \Go{\Here-6}{3.} bedeute $\frac{G}{n}$ das Maximum unter den $2n$ Strahldistanzen vom Nullpunkte $\mathfrak{o}$ nach denjenigen $2n$ Gitterpunkten, welche \Pg{74}jedesmal eine der Coordinaten $x_1, \ldots x_n$ gleich $\pm 1$ und die $n - 1$ übrigen gleich Null haben. Die Spanne von $\mathfrak{o}$ nach jedem dieser Gitterpunkte beträgt Eins; Eins ist offenbar auch die kleinste Spanne, die von einem Gitterpunkte nach anderen Gitterpunkten möglich ist. Es existiren also sicherlich Gitterpunkte, die vom Nullpunkte verschieden sind und nach welchen die Strahldistanz vom Nullpunkte $\leq \frac{G}{n}$ ist. Solche Gitterpunkte giebt es aber gewiss nur in beschränkter Anzahl, denn nach Punkten mit einer Strahldistanz $\leq \frac{G}{n}$ vom Nullpunkte muss die Spanne vom Nullpunkte $\leq \frac{G}{ng}$ sein, d. h. für solche Punkte müssen alle $n$ Coordinaten $x_1, \ldots x_n$ absolute Beträge $< \frac{G}{ng}$\Sic{15} haben, und dieser Bedingung können nur eine beschränkte Anzahl von ganzen Zahlen $x_1, \ldots x_n$ entsprechen. Man kann hiernach sämmtliche, von $\mathfrak{o}$ verschiedenen Gitterpunkte ausfindig machen, die eine Strahldistanz $\leq \frac{G}{n}$ von $\mathfrak{o}$ haben, und unter diesen dann diejenigen heraussuchen, für welche die betreffende Strahldistanz den kleinsten Werth hat; der betreffende kleinste Werth heisse $M$. Dann ist $M$ die kleinstmögliche Strahldistanz vom Nullpunkte nach anderen Gitterpunkten und offenbar überhaupt die \emph{\Example{47}kleinstmögliche Strahldistanz im Zahlengitter}, d. h. von irgend einem Gitterpunkte nach anderen Gitterpunkten. Indem die Spanne zweier verschiedener Gitterpunkte immer $\geq 1$ ist, wird $M$ jedenfalls $\geq g$ sein.

Nun möge weiter vorausgesetzt werden, dass die Strahldistanzen $S(\mathfrak{a}\mathfrak{b})$ \emph{einhellig} seien, dass also für irgend drei Punkte $\mathfrak{a}$, $\mathfrak{b}$, $\mathfrak{c}$ immer
\[S(\mathfrak{a}\mathfrak{c}) \leq S(\mathfrak{a}\mathfrak{b}) + S(\mathfrak{b}\mathfrak{c})\]
gelte. Wie in \Go{\Here-9}{6.} bewiesen ist, zieht diese Forderung die Existenz einer positiven unteren Grenze $g$ für die sämmtlichen Distanzcoefficienten nach sich. Es möge nun für irgend einen Gitterpunkt $\mathfrak{a}$ der Körper der Strahldistanzen $\leq \frac{M}{2}$ \emph{von} $\mathfrak{a}$ (vgl. 7) und für irgend einen \emph{anderen} Gitterpunkt $\mathfrak{c}$ der Körper der Strahldistanzen $\leq \frac{M}{2}$ \emph{nach} $\mathfrak{c}$ construirt werden. Dann kann der erstere Körper keinen inneren Punkt mit dem letzteren Körper gemein haben, denn für einen Punkt $\mathfrak{b}$ im Inneren des ersteren Körpers hat man stets $S(\mathfrak{a}\mathfrak{b}) < \frac{M}{2}$; wäre nun einmal $S(\mathfrak{b}\mathfrak{c}) \leq \frac{M}{2}$, so würde daraus $S(\mathfrak{a}\mathfrak{c}) < M$ folgen, während nach der Bedeutung von $M$ doch $S(\mathfrak{a}\mathfrak{c}) \geq M$ sein muss.

Endlich möge noch vorausgesetzt werden, dass die Strahldistanzen $S(\mathfrak{a}\mathfrak{b})$ auch \emph{wechselseitig} seien, dass also stets $S(\mathfrak{b}\mathfrak{a}) = S(\mathfrak{a}\mathfrak{b})$ ist; \Pg{75}dann dient also als \emph{Aichfläche} der Strahldistanzen (als Fläche $S(\mathfrak{o}\mathfrak{x})=1$) ein beliebige\Sic{16} nirgends concave Fläche mit dem Nullpunkt als Mittelpunkt, und es sind die Flächen constanter Strahldistanz von einem Punkte $\mathfrak{a}$ immer mit den Flächen derselben Strahldistanzen nach $\mathfrak{a}$ identisch. Daraus geht dann mit Rücksicht auf das soeben Bewiesene hervor, dass, wenn für jeden einzigen Gitterpunkt $\mathfrak{a}$ der Körper der Strahldistanz $\leq\frac{M}{2}$ von $\mathfrak{a}$ construirt wird, beliebige zwei von diesen Körpern immer in ihren inneren Punkten durchweg verschieden sein werden. Dieser Umstand bewirkt nun, \emph{dass für die kleinste Strahldistanz im Zahlengitter,} für $M$, \emph{eine obere Grenze existirt, die allein vom Volumen des Aichkörpers der Strahldistanzen,} des Körpers $S(\mathfrak{o}\mathfrak{x})\leq 1$, \emph{abhängt}, ein Satz, der nach meinem Dafürhalten zu den fruchtbarsten in der Zahlenlehre zu rechnen ist.

Es bedeute $\Omega$ irgend eine positive ganze und zwar \emph{gerade} Zahl, und es mögen alle vorhandenen Gitterpunkte betrachtet werden, welche eine Spanne $\leq\frac{\Omega}{2}$ vom Nullpunkte $\mathfrak{o}$ haben. Es sind dies diejenigen Gitterpunkte, für welche jede der Coordinaten $x_1, \ldots x_n$ einer der Zahlen $0, \pm 1, \pm 2, \ldots \pm\frac{\Omega}{2}$ gleich ist; die Anzahl dieser Gitterpunkte beträgt also $(\Omega+1)^n$. Für jeden dieser Gitterpunkte werde der Körper der Strahldistanzen $\leq\frac{M}{2}$ von dem betreffenden Punkte construirt. Jeder solche Körper ist, indem man nach dem Obigen $M<\frac{G}{n}$\Sic{17} hat, immer in dem Körper der Spannen $\leq\frac{G}{2ng}$ von dem nämlichen Gitterpunkte enthalten, und jene $(\Omega+1)^n$ Körper insgesammt werden daher vollständig in dem Körper der Spannen $\leq\frac{\Omega}{2}+\frac{G}{2ng}$ vom Nullpunkte, d. i. in dem Würfel mit der Kante $\Omega+\frac{G}{ng}$ und dem Nullpunkte als Mittelpunkt, enthalten sein. Da nun jene Körper in ihren inneren Punkten durchweg verschieden sind, kann daher nach \Go{\Here-sub-26-II}{26. II.} das Volumen des letzteren Würfels nicht kleiner als die Summe der Volumina jener $(\Omega+1)^n$ Körper sein. Das Volumen jedes einzelnen dieser Körper ist $\left(\frac{M}{2}\right)^n J$, unter $J$ das Volumen des Aichkörpers, d. i. des Körpers $S(\mathfrak{o}\mathfrak{x})<1$\Sic{18}, verstanden. Danach ergiebt sich die Ungleichung:
\[\left(\Omega+\frac{G}{ng}\right)^n\geq(\Omega+1)^n\left(\frac{M}{2}\right)^n J,\]
oder:
\[\left(\begin{matrix}1+\frac{G}{ng\Omega}\\ 1+\frac{1}{\Omega}\end{matrix}\Sic{19}\right)^n\geq\left(\frac{M}{2}\right)^n J\]

\Pg{76}Indem nun hierin $M$ und $J$ bestimmte Werthe bedeuten, für $\Omega$ aber jede, noch so grosse positive gerade ganze Zahl gesetzt werden kann, enthält diese Ungleichung einen Widerspruch gegen jede Annahme über $M$ und $J$, aus der $\left(\frac{M}{2}\right)^n J>1$ folgen würde, und gestattet so den Schluss, dass
\[1\geq\left(\frac{M}{2}\right) J\Sic{20}\]
ist. Es muss danach, wenn $J=2^n$ ist, $M\leq 1$, und, wenn $J>2^n$ ist, $M<1$ sein; dieses Resultat lässt sich in folgender Weise aussprechen unter Hinzunahme des Umstandes, dass das Zahlengitter wie in Bezug auf den Nullpunkt so in Bezug auf jeden seiner Punkte zu sich selbst symmetrisch ist:

{\itshape Ein nirgends concaver Körper mit einem Mittelpunkt in einem Punkte des Zahlengitters und von einem Volumen $=2^n$ enthält immer noch mindestens zwei weitere Punkte des Zahlengitters, sei es im Inneren, sei es auf der Begrenzung.\par}

Ein nirgends concaver Körper mit einem Mittelpunkt in einem Punkte des Zahlengitters und von einem Volumen $>2^n$ enthält immer noch mindestens zwei weitere Punkte des Zahlengitters im Inneren.

Es ist evident, dass ein Würfel mit einem Gitterpunkt als Mittelpunkt und von einem Volumen $<2^n$, d. i. also von einer Kante $<2$, keine weiteren Gitterpunkte mehr enthält.

Diesen Sätzen kann die folgende, rein analytische Fassung gegeben werden (vgl. \Go{\Here-27}{24.}):

{\itshape Es sei $f(x_1, \ldots x_n)$ irgend eine Function von $x_1, \ldots x_n$, welche für das eine System $x_1=0, \ldots x_n=0$ den Werth Null hat und für jedes andere System $x_1, \ldots x_n$ einen bestimmten positiven Werth besitzt, welche ferner in vollem Umfange die Functionalbedingungen erfüllt:
\FA{30-I}\[f(tx_1, \ldots tx_n)=tf(x_1, \ldots x_n),\ \textup{wenn}\ t>0\ \textup{ist},\tag{I}\]
\FA{30-II}\[f(y_1+z_1, \ldots y_n+z_n)\leq f(y_1, \ldots y_n)+f(z_1, \ldots z_n),\tag{II}\]
\FA{30-III}\[f(-x_1, \ldots -x_n)=f(x_1, \ldots x_n).\tag{III}\]
Nach \Go{\Here-28}{25.} besitzt dann das $n$-fache Integral $\int dx_1 \ldots dx_n$, \Example{53}mit lauter positiven Integrationsrichtungen über den Bereich $f(x_1, \ldots x_n)\leq 1$ erstreckt, immer einen bestimmten Werth; dieser Werth heisse $J$. Dann giebt es immer mindestens ein System von ganzen Zahlen $l_1, \ldots l_n$, für das man \Pg{77}
\[0<f(l_1, \ldots l_n)\leq\frac{2}{\sqrt[n]{J}}\]
hat. \textup{Dieselbe Relation wird zufolge \FR{30-III}{(III)} jedesmal auch für das entgegengesetzte System $-l_1, \ldots -l_n$ gelten.}\par}

\setcounter{footnote}{0}\PaperStart{34}{31. Stufen im Zahlengitter}
\SecTitle{31.}{\Example{77}Stufen im Zahlengitter.}

Von jetzt an wird, mit Ausnahme des letzten Kapitels, nur noch von solchen Strahldistanzen die Rede sein, welche sowohl einhellig wie wechselseitig sind. Bestimmte derartige Strahldistanzen vorausgesetzt, mögen die Körper der Strahldistanzen $\leq\frac{M}{2}$ von den einzelnen Gitterpunkten, die nach \Go{\Here-33}{30.} durchweg in ihren inneren Punkten verschieden sind, aber unter einander Punkte der Begrenzungen gemein haben, \emph{Stufen} im Zahlengitter genannt werden, und zwar möge ein einzelner dieser Körper die Stufe um denjenigen Gitterpunkt heissen, welchen der Körper enthält. Ein solches System von Stufen im Zahlengitter ist durch die Stufe um den Nullpunkt immer vollständig bestimmt, und zur Stufe um den Nullpunkt eignet sich jeder nirgends concave Körper mit dem Nullpunkt als Mittelpunkt, der im Inneren ausser dem Nullpunkte keinen Punkt mit Coordinaten $\frac{l_1}{2}, \ldots \frac{l_n}{2}$ enthält, worin $l_1, \ldots l_n$ ganze Zahlen sind, der aber solche Punkte auf der Begrenzung liegen hat. Mit einer bestimmten ersten Stufe haben genau diejenigen anderen Stufen mindestens einen Punkt gemein, deren Gitterpunkte vom Gitterpunkte der ersten die kleinstmögliche Strahldistanz $M$ besitzen; diese Stufen mögen der ersten Stufe \emph{benachbart} heissen.

Nach dem Satze in \Go{\Here-33}{30.} ist in einem Systeme von Stufen im Zahlengitter das Volumen einer jeden Stufe $\leq 1$. Die nirgends concaven Flächen mit Mittelpunkt geben aber nicht allein zu \emph{Ungleichungen} Anlass, in denen ganze Zahlen figuriren; sie bieten auch Eigenschaften dar, die sich in \emph{Congruenzen} ausdrücken.

Nach der Bedeutung von $M$ hat der Körper der Strahldistanzen $\leq M$ vom Nullpunkte keinen Gitterpunkt ausser dem Nullpunkte im Inneren liegen, aber mindestens zwei Gitterpunkte auf der Begrenzung. Die Anzahl der verschiedenen Gitterpunkte, die der Begrenzung dieses Körpers angehören, ist nach den Betrachtungen am Anfange von \Go{\Here-33}{30.} jedenfalls eine beschränkte; diese Anzahl heisse $A$. Die Richtungen vom Nullpunkte nach diesen $A$ Gitterpunkten stellen die \emph{\Example{72}Richtungen} \Pg{78}\emph{kleinster Strahldistanz im Zahlengitter} vor, insofern als von einem jeden Gitterpunkte $\mathfrak{l}$ aus in diesen Richtungen und in keinen sonst sich andere Gitterpunkte mit der Strahldistanz $M$ von $\mathfrak{l}$ vorfinden. Zugleich ist dann $A$ die Anzahl der einer festen Stufe benachbarten Stufen.

Es sei $a_1, \ldots a_n$ ein beliebiger der $A$ Gitterpunkte auf der Fläche der Strahldistanz $M$ vom Nullpunkte, dann liegt auf dieser, in Bezug auf den Nullpunkt zu sich selbst symmetrischen Fläche gleichzeitig der Punkt $-a_1, \ldots -a_n$; die genannten $A$ Richtungen bestehen so aus lauter Paaren entgegengesetzter Richtungen, und ist danach $A$ jedenfalls eine gerade Zahl.

Bedeutet $q$ irgend eine ganze Zahl $>1$, so können niemals $a_1, \ldots a_n$ sämmtlich durch $q$ aufgehen, also nicht $\equiv 0, \ldots 0 \pmod{q}$ sein; denn sonst würde auch $\frac{a_1}{q}, \ldots \frac{a_n}{q}$ einen Gitterpunkt vorstellen derselbe\Sic{21} wäre vom Nullpunkte verschieden, und die Strahldistanz vom Nullpunkte nach ihm wäre $=\frac{M}{q}<M$, was gegen die Bedeutung von $M$ streitet.

Bedeutet ferner $p$ eine ganze Zahl $>2$, so können, wenn es auf der Fläche der Strahldistanz $M$ vom Nullpunkte noch einen dritten, von $a_1, \ldots a_n$ und $-a_1, \ldots -a_n$ verschiedenen Gitterpunkt $b_1, \ldots b_n$ giebt, niemals zu gleicher Zeit die sämmtlichen Congruenzen bestehen:
\[b_1\equiv a_1, \ldots b_n\equiv a_n \pmod{p}.\]
Denn mit $-a_1, \ldots -a_n$ und $b_1, \ldots b_n$ gehört, nach der Natur der nirgends concaven Körper, jeder einzige Punkt der diese beiden verbindenden Strecke, also auch der Punkt $\frac{b_1-a_1}{2}, \ldots \frac{b_n-a_n}{2}$ dem Körper der Strahldistanzen $\leq M$ vom Nullpunkte an. Die Strahldistanz vom Nullpunkte nach dem Punkte $\frac{b_1-a_1}{p}, \ldots \frac{b_n-a_n}{p}$ wird dann $\leq\frac{2}{p}M<M$ sein, und es kann deshalb dieser Punkt, da er vom Nullpunkte verschieden ist, zufolge der Bedeutung von $M$ kein Gitterpunkt sein, was zu beweisen war. Desgleichen bestehen, wenn $p<2$\Sic{22} ist, nach dem vorhin Bemerkten auch niemals auf einmal die $n$ Congruenzen:
\[-a_1\equiv a_1, \ldots -a_n\equiv a_n \pmod{p}.\]

Danach ist jede Richtung vom Nullpunkte nach einem Gitterpunkte mit der Strahldistanz $M$ vom Nullpunkte immer schon durch die Reste der Coordinaten des betreffenden Gitterpunktes in Bezug auf einen beliebigen Modul $p>2$ eindeutig bestimmt.

\Pg{79}Wird beispielsweise $p = 3$ angenommen, so kommen für die Reste $a_1, \ldots a_n \pmod{3}$ bei jenen $A$ Gitterpunkten, indem noch das eine System $0, \ldots 0 \pmod{3}$ bei ihnen ausgeschlossen ist, im Ganzen $3^n - 1$ Systeme in Betracht, von denen jedes bei höchstens einem jener Punkte auftreten kann, und ergiebt sich danach:
\[A \leq 3^n - 1.\]

{\itshape Ein nirgends concaver Körper mit einem Mittelpunkt in einem Punkte des Zahlengitters und ohne weitere Gitterpunkte im Inneren enthält niemals mehr als $3^n - 1$ Gitterpunkte auf der Begrenzung.\par}

Der Würfel mit dem Nullpunkt als Mittelpunkt und von der Kante 2 ist ein Körper von der hier in Rede stehenden Art; auf seiner Begrenzung liegen alle diejenigen Gitterpunkte, für welche jede der $n$ Coordinaten einen der drei Werthe $0, 1, -1$ hat und nicht alle Coordinaten zugleich Null sind; das sind genau $3^n - 1$ Gitterpunkte. Bedeuten ferner $l_{hk} (h, k = 1, \ldots n)$ irgend $n^2$ ganze Zahlen mit einer Determinante $|l_{hk}| = \pm 1$ und sind dazu $l_1, \ldots l_n$ beliebige ganze Zahlen, so entsprechen vermöge der Substitution
\[x_h = l_{h1} y_1 + \cdots + l_{hn} y_n + l_h \qquad (h = 1, \ldots n)\]
den ganzzahligen Systemen $x_1, \ldots x_n$ ganzzahlige Systeme $y_1, \ldots y_n$ und umgekehrt, und wird daher das durch
\[-1 \leq y_1 \leq 1, \ldots -1 \leq y_n \leq 1\]
definirte Parallelepipedum regelmässig ebenfalls von solcher Art sein, dass es den Mittelpunkt als einzigen Gitterpunkt im Inneren und auf der Begrenzung genau $3^n - 1$ Gitterpunkte enthält.

Die letzte Betrachtung hat nichts in Bezug auf den Modul 2 ergeben. Nun bedeute wieder $a_1, \ldots a_n$ einen beliebigen der $A$ Gitterpunkte auf der Fläche der Strahldistanz $M$ vom Nullpunkte. Für den gleichzeitig auf dieser Fläche gelegenen Gitterpunkt $-a_1, \ldots -a_n$ hat man dann gewiss:
\[-a_1 \equiv a_1, \ldots -a_n \equiv a_n \pmod{2}.\]
Soll nun auf dieser Fläche ein dritter, von diesen beiden verschiedener Gitterpunkt $b_1, \ldots b_n$ existiren, für den
\[b_1 \equiv a_1, \ldots b_n \equiv a_n \pmod{2}\]
ist, so würde sich auch $\frac{b_1 - a_1}{2}, \ldots \frac{b_n - a_n}{2}$ als ein Gitterpunkt und zwar nach dem Obigen mit einer Strahldistanz $\leq M$ vom Nullpunkte erweisen; da nun dieser Gitterpunkt vom Nullpunkte verschieden wäre, \Pg{80}müsste dann seine Strahldistanz vom Nullpunkte ebenfalls $= M$ sein; ferner würde dieser Punkt auf der Strecke von $-a_1, \ldots -a_n$ nach $b_1, \ldots b_n$ liegen, von diesen Endpunkten aber verschieden sein. Also würde es auf der Fläche der Strahldistanz $M$ vom Nullpunkte drei verschiedene Punkte in gerader Linie geben.

Nach \Go{\Here-21}{18.} ist Letzteres bei einer überall convexen Fläche ausgeschlossen. Wenn also zunächst die in Rede stehende Fläche diesen Charakter trägt, können auf ihr immer nur je zwei, in Bezug auf den Nullpunkt symmetrische Gitterpunkte dieselben Reste der Coordinaten modulo 2 ergeben, und da für diese Reste noch das eine System $0, \ldots 0 \pmod{2}$ ausgeschlossen ist, also nur $2^n - 1$ Systeme möglich sind, folgt daraus:

{\itshape Ein von einer überall convexen Fläche begrenzter Körper mit einem Mittelpunkt in einem Gitterpunkt und ohne weitere Gitterpunkte im Inneren enthält niemals mehr als $2^{n+1} - 2$ Gitterpunkte auf der Begrenzung.\par}

Allgemein würde aus den zuletzt angenommenen Congruenzen noch Folgendes zu schliessen sein. Es müsste sowohl $\frac{b_1 - a_1}{2}, \ldots \frac{b_n - a_n}{2}$ wie $\frac{b_1 + a_1}{2}, \ldots \frac{b_n + a_n}{2}$ je einen Gitterpunkt auf der Fläche der Strahldistanz $M$ vom Nullpunkte vorstellen; durch jeden dieser Punkte würde sich dann mindestens eine Stützebene an diese Fläche construiren lassen, d. h. eine Ebene, welche diese Fläche nicht durchschneidet (vgl. \Go{\Here-11}{8.}); eine solche Ebene durch den ersten Punkt müsste, weil derselbe ein von den Endpunkten verschiedener Punkt der Strecke von $-a_1, \ldots -a_n$ nach $b_1, \ldots b_n$ wäre, diese zwei Punkte enthalten, und eine solche Ebene durch den zweiten Punkt müsste aus dem entsprechenden Grunde die Punkte $a_1, \ldots a_n$ und $b_1, \ldots b_n$ enthalten. Nun kann eine Stützebene an jene Fläche nicht den Nullpunkt, und also auch nicht $a_1, \ldots a_n$ und $-a_1, \ldots -a_n$ zugleich enthalten. Also würden durch $b_1, \ldots b_n$ mindestens zwei verschiedene Stützebenen an jene Fläche möglich sein. Daraus ergiebt sich die später anzuwendende Folgerung: Ist durch einen Gitterpunkt $b_1, \ldots b_n$ auf der Fläche der Strahldistanz $M$ vom Nullpunkte nur eine einzige Stützebene an diese Fläche möglich, so giebt es auf dieser Fläche ausser diesem Punkte und dem Punkte $-b_1, \ldots -b_n$ keinen weiteren Gitterpunkt mit den nämlichen Resten der Coordinaten modulo 2 wie dieser Punkt.

\setcounter{footnote}{0}\PaperStart{35}{32. Stufen grössten Volumens}
\SecTitle{\Pg{81}32.}{\Example{78}Stufen grössten Volumens.}

Es diene wieder irgend ein nirgends concaver Körper mit einem Mittelpunkt im Nullpunkt als Aichkörper von Strahldistanzen $S(\mathfrak{a}\mathfrak{b})$, es sei $J$ das Volumen dieses Körpers und $M$ die kleinste Strahldistanz im Zahlengitter; dann gilt nach \Go{\Here-33}{30.} die Ungleichung
\FA{32-1}\[M^n J \leq 2^n. \tag{1}\]

Es soll nun untersucht werden, unter welchen Umständen in dieser Ungleichung das Gleichheitszeichen statthat, also wann Stufen im Zahlengitter das grösste für sie mögliche Volumen, ein Volumen $= 1$, besitzen. Derartige Stufen sollen \emph{Stufen grössten Volumens} heissen; es kommen ihnen eine Reihe von ausgezeichneten Eigenschaften zu, die kennen zu lernen von grossem Interesse ist. Zunächst kann gezeigt werden: \emph{In der Ungleichung \FR{32-1}{(1)} hat dann und nur dann das Gleichheitszeichen statt, wenn die Körper der Strahldistanzen $\leq \frac{M}{2}$ von den einzelnen Gitterpunkten,} also die Stufen im Zahlengitter, \emph{jeden beliebigen Punkt $x_1, \ldots x_n$ in sich aufnehmen,} die Mannigfaltigkeit der $x_1, \ldots x_n$ sozusagen \Example{51}lückenlos überdecken.

\AtKey{\Here-sub-32-I}I. Um dieses nachzuweisen, bedarf es vor Allem eines Kriteriums, aus dem das Eintreten der zuletzt genannten Erscheinung ersehen werden kann. Jedem beliebigen Punkt $\mathfrak{x}$ nun kommt eine bestimmte kleinste Strahldistanz von den Punkten des Zahlengitters zu, d. h. ein Minimum der Werthe $S(\mathfrak{l}\mathfrak{x})$, während $\mathfrak{l}$ die sämmtlichen Gitterpunkte durchläuft. Denn stellt man sich die Würfel von der Kante 1 mit den einzelnen Gitterpunkten als Mittelpunkten vor, so nimmt dieses Netz von Würfeln jeden beliebigen Punkt $\mathfrak{x}$ in sich auf, d. h. jeder Punkt $\mathfrak{x}$ gehört mindestens einem dieser Würfel zu. Vom Mittelpunkte eines solchen, $\mathfrak{x}$ enthaltenden Würfels nach $\mathfrak{x}$ ist dann die Spanne $\leq \frac{1}{2}$, die Strahldistanz also $\leq \frac{1}{2} G$. Danach giebt es immer mindestens einen Gitterpunkt, von dem nach $\mathfrak{x}$ die Strahldistanz $\leq \frac{1}{2} G$ ist; dieser Bedingung aber genügen gewiss nur diejenigen Gitterpunkte, von welchen nach $\mathfrak{x}$ die Spanne $\leq \frac{G}{2g}$ ist, also nur eine endliche Anzahl von Gitterpunkten, und das Minimum unter den Strahldistanzen von allen diesen Gitterpunkten nach $\mathfrak{x}$ ist dann die kleinstmögliche Strahldistanz vom Zahlengitter nach $\mathfrak{x}$; dieses Minimum heisse $\varphi(\mathfrak{x})$. Es wird $\varphi(\mathfrak{x}) = 0$ oder $> 0$ sein, je nachdem $\mathfrak{x}$ selbst ein Gitterpunkt ist oder nicht.

\Pg{82}Diese Function $\varphi(\mathfrak{x})$ nun stellt eine stetige Function der Coordinaten von $\mathfrak{x}$ vor. Denn bedeutet $\mathfrak{y}$ einen zweiten Punkt, so ist die Strahldistanz nach $\mathfrak{y}$ von einem solchen Gitterpunkte, von dem sie nach $\mathfrak{x}$ gleich $\varphi(\mathfrak{x})$ ist, jedenfalls $\leq \varphi(\mathfrak{x}) + S(\mathfrak{x}\mathfrak{y})$, ergiebt sich also:
\[\varphi(\mathfrak{y}) \leq \varphi(\mathfrak{x}) + S(\mathfrak{x}\mathfrak{y}), \varphi(\mathfrak{y}) - \varphi(\mathfrak{x}) \leq G E(\mathfrak{x}\mathfrak{y});\]
und danach liegt $\operatorname{abs} (\varphi(\mathfrak{y}) - \varphi(\mathfrak{x}))$ unter einer irgendwie angenommenen positiven Grösse $\sigma$, so lange die Spanne von $\mathfrak{x}$ nach $\mathfrak{y}$ kleiner als $\varepsilon = \frac{\sigma}{G}$ ist.

Diese Function $\varphi(\mathfrak{x})$ hat ferner für Punkte, bei welchen die entsprechenden Coordinaten sich durchweg um ganze Zahlen unterscheiden, immer denselben Werth, und nimmt danach alle für sie überhaupt möglichen Werthe bereits in dem Würfel mit dem Nullpunkt $\mathfrak{o}$ als Mittelpunkt und von der Kante 1 an. Da nun dieser Würfel eine abgeschlossene Punktmenge ist, existirt daher nach \Go{\Here-25}{22.} in ihm mindestens ein solcher Punkt $\mathfrak{p}$, für welchen der Werth von $\varphi(\mathfrak{x})$ nicht kleiner ausfällt als in jedem anderen Punkte dieses Würfels, und also überhaupt nicht kleiner als für irgend einen Punkt $\mathfrak{x}$. Es sei dann $\frac{1}{2} \mathsf{M}$ der Werth von $\varphi(\mathfrak{p})$, so ist $\frac{1}{2} \mathsf{M}$ der grösste Betrag, den die kleinste Strahldistanz vom Zahlengitter für irgend einen Punkt anzunehmen im Stande ist. Es wird jedenfalls $\frac{1}{2} \mathsf{M} \geq \frac{1}{2} M$ sein; denn ist $\mathfrak{x}$ ein beliebiger Punkt, für den $S(\mathfrak{x}\mathfrak{o}) = \frac{M}{2}$ gilt, so muss nach der Bedeutung von $M$ von jedem anderen Gitterpunkte als $\mathfrak{o}$ nach $\mathfrak{x}$ die Strahldistanz $> \frac{M}{2}$\Sic{23} sein, und da ausserdem wechselseitige Strahldistanzen vorausgesetzt sind, ist zugleich $\mathrm{S}(\mathfrak{o}\mathfrak{x}) = S(\mathfrak{x}\mathfrak{o}) = \frac{M}{2}$, und wird danach für einen solchen Punkt $\mathfrak{x}$ immer $\varphi(\mathfrak{x}) = \frac{M}{2}$ sein. Es leuchtet nun ein: Wenn $\frac{1}{2} \mathsf{M}$ sich $= \frac{1}{2} M$ erweist, ist jeder einzige Punkt $\mathfrak{x}$ in mindestens einer der um die Gitterpunkte vorausgesetzten Stufen enthalten, wenn dagegen $\frac{1}{2} \mathsf{M} > \frac{1}{2} M$ ausfällt, ist gewiss der Punkt $\mathfrak{p}$ ein äusserer Punkt für jede dieser Stufen ohne Ausnahme.

Nun werde zuvörderst der Fall $\mathsf{M} = M$ in Betracht gezogen. Die Stufen, die Körper der Strahldistanzen $\leq \frac{M}{2}$ von den einzelnen Gitterpunkten, überdecken dann die Mannigfaltigkeit der $x_1, \ldots x_n$ lückenlos; jede Stufe enthält nun, indem $M \leq \frac{G}{n}$ ist (vgl. \Go{\Here-33}{30.}), gewiss nur solche \Pg{83}Punkte, die vom Gitterpunkte der Stufe eine Spanne $\leq \frac{G}{2ng}$ haben. Es bedeute nun $\Omega$ irgend eine solche positive gerade ganze Zahl, dass $\frac{\Omega}{2} > \frac{G}{2ng}$ ist, und man betrachte wie in \Go{\Here-33}{30.} ausschliesslich die Stufen um diejenigen Gitterpunkte, welche eine Spanne $\leq \frac{\Omega}{2}$ vom Nullpunkte haben; die Anzahl dieser Gitterpunkte beträgt $(\Omega + 1)^n$. Die Stufen um diese Gitterpunkte sind dann sicherlich die einzigen Stufen, in welchen Punkte eine Spanne $\leq \frac{\Omega}{2} - \frac{G}{2ng}$ vom Nullpunkte haben können, und wird daher der Körper der Spannen $\leq \frac{\Omega}{2} - \frac{G}{2ng}$ vom Nullpunkte ganz in diesen $(\Omega + 1)^n$ Stufen enthalten sein müssen. Jede derselben hat ein Volumen $\left(\frac{M}{2}\right)^n J$, unter $J$ das Volumen der Aichkörpers\Sic{24} der Strahldistanzen verstanden, und ergiebt sich danach aus \Go{\Here-sub-26-III}{26. III.}:
\[(\Omega + 1)^n \left(\frac{M}{2}\right)^n J \geq \left(\Omega - \frac{G}{ng}\right)^n\]
Indem nun hierin alle Grössen bis auf $\Omega$ bestimmte Werthe vorstellen, $\Omega$ aber grösser als ein beliebiger Betrag festgesetzt werden kann, widerspricht diese Ungleichung jeder Annahme, die nicht auf
\[M^n J \geq 2^n\]
hinausläuft, und hat so diese andere Ungleichung zur Folge. Daraus sieht man nun zunächst, da auch die Ungleichung $M^n J \leq 2^n$ besteht, dass in letzterer Ungleichung das Gleichheitszeichen dann sicher gilt, wenn $\frac{1}{2} \mathsf{M}$, das Maximum, welches die kleinste Strahldistanz vom Zahlengitter für einen Punkt zu erreichen vermag, sich $= \frac{1}{2} M$ erweist.

Ist zweitens $\frac{1}{2} \mathsf{M} > \frac{1}{2} M$, so lässt sich dagegen immer ein bestimmter positiver Betrag anweisen, um den mindestens $M^n J$ kleiner als $2^n$ sein muss. Denn es bedeute, $\frac{1}{2} \mathsf{M} > \frac{1}{2} M$ vorausgesetzt, wie oben $\mathfrak{p}$ einen solchen Punkt mit einer Spanne $\leq \frac{1}{2}$ von $\mathfrak{o}$, für den die kleinste Strahldistanz vom Zahlengitter sich $= \frac{1}{2} \mathsf{M}$ herausstellt. Construirt man für $\mathfrak{p}$ und für alle Punkte, welche als relative Coordinaten in Bezug auf $\mathfrak{p}$ lauter ganze Zahlen haben, die Körper der Strahldistanzen $\leq \frac{1}{2} N$ nach diesen einzelnen Punkten, unter $N$ irgend eine feste positive Grösse $\leq \mathsf{M} - M$ verstanden, so werden diese Körper niemals innere Punkte mit den Stufen um die Gitterpunkte gemein haben. Wie ferner die letzteren Körper, die Stufen, unter einander \Pg{84}in ihren inneren Punkten durchweg verschieden sind, so werden auch die soeben construirten Körper noch unter einander in ihren inneren Punkten durchweg verschieden sein, wenn man $N \leq M$ wählt; denn die Punkte, welche als relative Coordinaten in Bezug auf $\mathfrak{p}$ lauter ganze Zahlen haben, bieten unter einander offenbar genau dieselben Strahldistanzen dar wie die Gitterpunkte unter einander. Den beiden genannten Bedingungen für $N$ wird man nun gerecht und wählt dabei zugleich $N$ möglichst gross, indem man $N = \mathsf{M} - M$ festsetzt, falls $\mathsf{M} - M \leq M$ ist, und $N = M$, falls $\mathsf{M} - M > M$ ist; in jedem Falle hat dann $N$ einen bestimmten positiven Werth, und sind dabei die Körper aus den zwei definirten Reihen, alle zusammengenommen, unter einander in ihren inneren Bunkten\Sic{25} durchweg verschieden.

Nun werde jeder einzelnen \Example{79}Stufe um einen Gitterpunkt derjenige Körper aus der zweiten Reihe von Körpern zugeordnet, dessen Mittelpunkt in Bezug auf den Gitterpunkt dieselben relativen Coordinaten hat wie $\mathfrak{p}$ in Bezug auf $\mathfrak{o}$. Indem die Spanne von $\mathfrak{o}$ nach $\mathfrak{p} \leq \frac{1}{2}$ und $N \leq M \leq \frac{G}{n}$ ist, wird jedes solche System, bestehend aus einer Stufe und dem ihr zugeordneten Körper, dann von dem Mittelpunkte der Stufe in allen Punkten eine Spanne $\leq \frac{1}{2} + \frac{G}{2ng}$ haben. Werden nun allein diejenigen dieser Systeme betrachtet, die sich auf Gitterpunkte mit einer Spanne $\leq \frac{\Omega}{2}$ vom Nullpunkte beziehen, unter $\Omega$ irgend eine positive gerade ganze Zahl verstanden, so werden alle diese Systeme daher vollständig in dem Körper der Spannen $\leq \frac{\Omega}{2} + \frac{1}{2} + \frac{G}{2ng}$ vom Nullpunkte enthalten sein. Die Anzahl der hier herausgehobenen Gitterpunkte ist $(\Omega + 1)^n$, und von den je zwei Körpern in einem einzelnen Systeme hat regelmässig der eine ein Volumen $\left(\frac{M}{2}\right)^n J$, der andere ein Volumen $\left(\frac{N}{2}\right)^n J$. Nach \Go{\Here-sub-26-II}{26. II.} ergiebt sich daraus die Ungleichung:
\[\left(\Omega + 1 + \frac{G}{ng}\right)^n \geq (\Omega + 1)^n \left(\frac{M}{2}\right)^n J + (\Omega + 1)^n \left(\frac{N}{2}\right)^n J.\]
Indem hier nun wieder alle Grössen bis auf $\Omega$ bestimmte Werthe haben, $\Omega$ aber grösser als ein beliebiger Werth festgesetzt werden kann, würde diese Ungleichung jeder Annahme, welche der Ungleichung
\[2^n \geq M^n J + N^n J\]
entgegen wäre, von einer gewissen Grösse der Zahl $\Omega$ an widersprechen, und sie gipfelt so in dieser anderen Ungleichung. Nun ist hier $N$ eine wesentlich positive Grösse. Diese Ungleichung zeigt also, dass in dem jetzt betrachteten Falle $M^n J$ mindestens um den positiven \Pg{85}Betrag $N^n J$ kleiner als $2^n$ ist, und ergiebt so als eine nothwendige Bedingung für Stufen grössten Volumens, was durch die vorige Betrachtung bereits als hinreichendes Merkmal für Stufen dieser Art erkannt worden ist, nämlich dass aus solchen Stufen die Mannigfaltigkeit der $x_1, \ldots x_n$ sich lückenlos aufbaut.

\AtKey{\Here-sub-32-II}II. Es seien nun irgend welche Stufen im Zahlengitter vom Volumen 1 gegeben, und wie in \Go{\Here-34}{31.} bedeute $A$ die Anzahl der einer einzelnen Stufe \Example{13}benachbarten Stufen. Stellt $l_1, \ldots l_n$ irgend ein System von $n$ ganzen Zahlen vor, die nicht $\equiv 0, \ldots 0 \pmod{2}$ sind, so ist der Punkt mit den Coordinaten $\frac{l_1}{2}, \ldots \frac{l_n}{2}$ kein Gitterpunkt, und es kann nach der Bedeutung von Stufen im Zahlengitter dieser Punkt auch niemals im Innern einer Stufe liegen; denn läge dieser Punkt etwa im Innern der Stufe um einen Gitterpunkt $m_1, \ldots m_n$, so müsste dieser Punkt dann als Mittelpunkt der Strecke vom Gitterpunkt $m_1, \ldots m_n$ nach dem Gitterpunkt $l_1 - m_1, \ldots l_n - m_n$ sich auch im Innern der Stufe um diesen letzteren Gitterpunkt befinden, und hätten danach zwei verschiedene Stufen einen inneren Punkt gemein, was nicht der Fall sein kann. Stufen grössten Volumens nehmen aber, wie gezeigt ist, jeden einzigen Punkt in sich auf, und wird daher ein solcher Punkt $\frac{l_1}{2}, \ldots \frac{l_n}{2}$, für den $l_1, \ldots l_n$ ganze Zahlen, aber nicht sämmtlich gerade sind, da er bei keiner Stufe im Innern liegen kann, immer bei mindestens einer Stufe der Begrenzung angehören müssen; es sei dieses für den fraglichen Punkt der Fall in Bezug auf die Stufe um den Gitterpunkt $m_1, \ldots m_n$; dann wird der Punkt mit den Coordinaten $\frac{l_1}{2} - m_1, \ldots \frac{l_n}{2} - m_n$ der Begrenzung der Stufe um den Nullpunkt angehören, und danach die Stufe um den Gitterpunkt $l_1 - 2m_1, \ldots l_n - 2m_n$ der Stufe um den Nullpunkt benachbart sein; das gleiche wird dann auch von der Stufe um den Gitterpunkt $-l_1 + 2m_1, \ldots -l_n + 2m_n$ gelten. Die Coordinaten dieser zwei Gitterpunkte sind nun $\equiv l_1, \ldots l_n \pmod{2}$; es ergiebt sich in dieser Weise, dass unter den Coordinaten der Gitterpunkte in den Stufen, die der Stufe um den Nullpunkt benachbart sind, sich jedes beliebige Restsystem $l_1, \ldots l_n \pmod{2}$, das von $0, \ldots 0 \pmod{2}$ verschieden ist, mindestens zweimal einstellt, und daraus folgt dann:
\[A \geq 2^{n+1} - 2.\]

{\itshape Wenn ein nirgends concaver Körper mit einem Mittelpunkt in einem Gitterpunkt und ohne weitere Gitterpunkte im Inneren ein Volumen $= 2^n$ besitzt, so liegen immer mindestens $2^{n+1} - 2$ Gitterpunkte auf der Begrenzung des Körpers.\par}

\setcounter{footnote}{0}\PaperStart{36}{33. Weiteres über den lückenlosen Aufbau von Stufen grössten Volumens}
\SecTitle{\Pg{86}33.}{Weiteres über den lückenlosen Aufbau von Stufen grössten Volumens.}

Das im Vorstehenden entwickelte Kriterium bezüglich des lückenlosen Aufbaus von Stufen grössten Volumens kann durch ein Kriterium über die Begrenzung derartiger Stufen ersetzt werden.

Es seien wieder beliebige, zugleich einhellige wie wechselseitige Strahldistanzen $S(\mathfrak{a}\mathfrak{b})$ gegeben und es mögen für sie $J$ und $M$ die bisherige Bedeutung haben; ferner bedeute wieder $\frac{1}{2} \mathsf{M}$ das Maximum, das die kleinste Strahldistanz vom Zahlengitter nach einem unbestimmten Punkte zu erreichen vermag. Es hatte sich $\mathsf{M} \geq M$ herausgestellt, und es gilt nach \Go{\Here-35}{32.} in der Ungleichung $M^n J \leq 2^n$ das Zeichen $<$ oder $=$, je nachdem $\mathsf{M} > M$ oder $\mathsf{M} = M$ ist. Diese zwei Fälle nun können noch in einer anderen Weise unterschieden werden.

Es bedeute $K$ die Stufe um den Nullpunkt; die Begrenzung von $K$ ist die Fläche der Strahldistanz $\frac{1}{2} M$ vom Nullpunkte. Jeder Punkt $\mathfrak{x}$ dieser Fläche besitzt von denjenigen Gitterpunkten, von welchen die Strahldistanz nach dem Nullpunkte $M$ beträgt, eine Strahldistanz $\leq \frac{3}{2} M$, und durch eine analoge Betrachtung, wie sie in \Go{\Here-35}{32.} angestellt wurde, folgt dann, dass für jeden solchen Punkt $\mathfrak{x}$ auch eine bestimmte kleinste Grösse unter den Strahldistanzen nach $\mathfrak{x}$ von allen Gitterpunkten mit Ausschluss des Nullpunkts existirt. Diese Grösse heisse $\psi(\mathfrak{x})$; nach der Bedeutung von $M$ muss sie immer $\geq \frac{M}{2}$ sein. Aus ähnlichen Gründen, wie sie für die Function $\varphi(\mathfrak{x})$ in \Go{\Here-35}{32.} vorlagen, stellt sich auch diese Function $\psi(\mathfrak{x})$ als eine stetige Function der Coordinaten von $\mathfrak{x}$ heraus. Nun ist die Fläche der Strahldistanz $\frac{M}{2}$ vom Nullpunkte eine abgeschlossene Punktmenge und ganz enthalten in dem Würfel von der Kante $\frac{G}{ng}$ mit dem Nullpunkt als Mittelpunkt. Also existirt nach \Go{\Here-25}{22.} auf dieser Fläche mindestens ein solcher Punkt $\mathfrak{r}$, in welchem $\psi(\mathfrak{x})$ nicht kleiner ausfällt als in jedem anderen Punkte dieser Fläche, der Werth dieser Function in $\mathfrak{r}$ heisse $\frac{1}{2} \mathrm{R}$. Es ist dann jedenfalls $\mathrm{R} \geq M$. Es soll nun gezeigt werden, dass die Beziehung $\mathsf{M} = M$ mit $\mathrm{R} = M$ und die Beziehung $\mathsf{M} > M$ mit $\mathrm{R} > M$ identisch ist. Zu diesem Ende wird man darzuthun haben, dass einerseits $\mathrm{R} > M$ nothwendig $\mathsf{M} > M$ und andererseits $\mathsf{M} > M$ nothwendig $\mathrm{R} > M$ nach sich zieht. \emph{Danach wird dann für Stufen grössten} \Pg{87}\emph{Volumens nothwendig und hinreichend sein, dass bei ihnen die Punkte der Begrenzungen durchgehends mindestens zwei Stufen zugleich angehören}, eine Auffassung des lückenlosen Aufbaus solcher Stufen, die zur wirklichen Bestimmung derselben leichter hinführt als das für sie in \Go{\Here-35}{32.} entwickelte Kriterium.

Ist $\mathrm{R} > M$, so hat derjenige Punkt in der Richtung $\mathfrak{o}\mathfrak{r}$ von $\mathfrak{o}$ über $\mathfrak{r}$ hinaus, der von $\mathfrak{r}$ eine Strahldistanz $= \frac{\mathrm{R} - M}{4}$ besitzt, von $\mathfrak{o}$ eine Strahldistanz $= \frac{M}{2} + \frac{\mathrm{R} - M}{4} = \frac{\mathrm{R} + M}{4}$ und von jedem anderen Gitterpunkte eine Strahldistanz mindestens $= \frac{\mathrm{R}}{2} - \frac{\mathrm{R} - M}{4} = \frac{\mathrm{R} + M}{4}$; danach erweist sich für diesen Punkt $\mathfrak{x}$ die kleinste Strahldistanz von allen Gitterpunkten, der Werth von $\varphi(\mathfrak{x})$, $= \frac{\mathrm{R} + M}{4} > \frac{M}{2}$, und ist somit in der That auch $\mathsf{M} > M$.

Schwieriger ist der Nachweis, dass aus $\mathsf{M} > M$ nothwendig $\mathrm{R} > M$ hervorgeht. Die Annahme $\mathsf{M} > M$ besagt, dass die gegebenen Stufen die Mannigfaltigkeit der $x_1, \ldots x_n$ nicht vollständig erfüllen. Es lässt sich dann, wie jetzt zunächst gezeigt werden soll, immer auch ein solches, diese Mannigfaltigkeit ebenfalls nicht vollständig erfüllendes System von Stufen im Zahlengitter construiren, in welchem eine jede Stufe ihre Begrenzung in einer \emph{endlichen} Anzahl von Ebenen liegen hat und dabei jedesmal die gegebene Stufe um den nämlichen Gitterpunkt ganz enthält.

Es giebt offenbar Gitterpunkte mit einer Strahldistanz $= 2M$ vom Nullpunkte, und die Anzahl aller vorhandenen Gitterpunkte mit einer Strahldistanz $> M$ und $\leq 2M$ vom Nullpunkte ist endlich; denn für solche Punkte muss die Spanne vom Nullpunkte $\leq \frac{2M}{g} \leq \frac{2G}{ng}$ sein. Aus allen Strahldistanzen vom Nullpunkte nach dieser endlichen Anzahl von Gitterpunkten lässt sich dann die nach $M$ nächstgrössere Strahldistanz, die von einem Gitterpunkte nach anderen Gitterpunkten möglich ist, entnehmen. Diese Strahldistanz heisse $M(1 + \vartheta)$; es ist dann $\vartheta$ eine bestimmte \emph{positive} Grösse und zwar $\leq 1$. Es möge ferner das System $a_1, \ldots a_n$ nach Belieben einen der Gitterpunkte mit der Strahldistanz $M$ vom Nullpunkte bedeuten; die Anzahl dieser Gitterpunkte werde wieder mit $A$ bezeichnet. Allen Punkten mit Coordinaten $\frac{l_1}{2}, \cdots \frac{l_n}{2}$, wobei $l_1, \ldots l_n$ ganze Zahlen sind, dieses System jedoch von $0, \ldots 0$ und von jedem der $A$ Systeme $a_1, \ldots a_n$ verschieden ist, kommen dann Strahldistanzen $\geq \frac{M}{2}(1 + \vartheta)$ vom Nullpunkte zu.

\Pg{88}Nun werde eine positive ganze Zahl $\Omega$ so gross angenommen, dass $\frac{M}{2}\left(1 + \frac{G}{g\Omega}\right) < \frac{\mathsf{M}}{2}$ und gleichzeitig $\leq \frac{M}{2}(1 + \vartheta)$ ist. Nach \Go{\Here-18}{15.} lässt sich zu $\Omega$ in gewisser Weise ein solcher nirgends concaver Körper $Q_1$ construiren, der erstens seine Begrenzung ganz in einer endlichen Anzahl von Stützebenen liegen hat, zweitens die Stufe $K$, den Körper der Strahldistanzen $\leq \frac{M}{2}$ vom Nullpunkte, ganz enthält, drittens selbst ganz in dem Körper der Strahldistanzen $\leq \frac{M}{2}\left(1 + \frac{G}{g\Omega}\right)$ vom Nullpunkte enthalten ist. Nach der in \Go{\Here-18}{15.} zur Bildung eines solchen Körpers angegebenen Methode wird, indem $K$ den Nullpunkt als Mittelpunkt hat, auch $Q_1$ in Bezug auf den Nullpunkt zu sich selbst symmetrisch gerathen (vgl. die letzte Bemerkung in 15).

Die $A$ Punkte, welche unbestimmt mit $\frac{a_1}{2}, \cdots \frac{a_n}{2}$ bezeichnet sind, gehören der Begrenzung von $K$ an; durch jeden dieser $A$ Punkte kann deshalb mindestens eine Stützebene an $K$ construirt werden. Indem der Körper $K$ und ebenso die Menge dieser $A$ Punkte den Nullpunkt als Mittelpunkt haben, wird es auch möglich sein, Stützebenen an $K$ durch diese $A$ Punkte so zu legen, dass sie für je zwei, in Bezug auf den Nullpunkt symmetrische dieser Punkte ebenfalls symmetrisch in Bezug auf den Nullpunkt, d. h. also einander parallel werden. Verbindet man alsdann mit solchen $A$ Ebenen durch diese $A$ Punkte --- es brauchen diese Ebenen übrigens nicht durchweg verschieden zu sein --- die sämmtlichen, zur Begrenzung von $Q_1$ \emph{wesentlichen} Stützebenen an $Q_1$ (vgl. \Go{\Here-18}{15.}), so gehen alle diese Ebenen nicht durch den Nullpunkt, und giebt es in jeder Richtung vom Nullpunkte mindestens einen Punkt und immer nur eine endliche Anzahl von Punkten in allen diesen Ebenen und darunter dann jedesmal einen ganz bestimmten Punkt mit kleinster Spanne vom Nullpunkte. Die Menge aller in dieser Art bestimmten Punkte in allen möglichen Richtungen vom Nullpunkte aus besitzt dann unter den sämmtlichen in Rede stehenden Ebenen mindestens eine Stützebene durch jeden ihrer Punkte, und es stellt so diese Menge von Punkten wieder eine solche nirgends concave Fläche um den Nullpunkt vor, die vollständig in einer endlichen Anzahl ihrer Stützebenen enthalten ist. Ihrer Entstehung aus $Q_1$ und $K$ entsprechend hat diese Fläche auch wieder den Nullpunkt als Mittelpunkt. Es liegt ferner kein Punkt dieser Fläche im Innern von $K$, und kein Punkt von ihr ist ein äusserer Punkt von $Q_1$; die $A$ Punkte $\frac{a_1}{2}, \cdots \frac{a_n}{2}$ aber liegen auf dieser Fläche selbst.

\Pg{89}Der von dieser Fläche nunmehr umschlossene nirgends concave Körper (vgl. \Go{\Here-20}{17.}) werde mit $K_1$ bezeichnet. Dann ist also die Begrenzung von $K_1$ vollständig in einer endlichen Anzahl von Stützebenen an $K_1$ enthalten; es enthält der Körper $K_1$ die Stufe $K$ und ist selbst ganz in $Q_1$ enthalten; endlich liegt kein Punkt mit Coordinaten $\frac{l_1}{2}, \cdots \frac{l_n}{2}$, wenn darin $l_1, \ldots l_n$ ganze, aber nicht sämmtlich verschwindende Zahlen sind, im Innern von $K_1$. Der Körper $K_1$ ist danach wieder zu einer Stufe um den Nullpunkt geeignet; und reproducirt man um alle einzelnen Gitterpunkte den Körper $K_1$ um den Nullpunkt (s. \Go{\Here-10}{7.}), so geht ein System von Stufen im Zahlengitter hervor, das in der That die oben angegebenen Bedingungen erfüllt, nämlich jede dieser neuen Stufen hat ihre Begrenzung ganz in einer endlichen Anzahl von Stützebenen liegen und enthält immer die alte Stufe um denselben Gitterpunkt in sich. Es sei ferner $\mathfrak{p}$ ein solcher Punkt mit einer Spanne $\leq \frac{1}{2}$ vom Nullpunkte, für den die kleinste Strahldistanz von den Gitterpunkten $= \frac{\mathsf{M}}{2}$ ausfällt, ein Punkt, wie er nach dem oben Ausgeführten gewiss existirt. Da wegen der Bedingung $\frac{M}{2}\left(1 + \frac{G}{g\Omega}\right) < \frac{\mathsf{M}}{2}$ die Punkte in den neuen Stufen immer eine Strahldistanz $< \frac{\mathsf{M}}{2}$ vom Gitterpunkte der Stufe haben, wird dann ein solcher Punkt $\mathfrak{p}$ auch noch ausserhalb jeder der neuen Stufen liegen, werden diese also ebenfalls nicht \emph{jeden} Punkt in sich aufnehmen.

Auf Grund der Principien aus \Go{\Here-15}{12.} kann jetzt nachgewiesen werden, dass auf den Begrenzungen der neuen Stufen Punkte existiren, die nur einer einzigen solchen Stufe angehören. Es sollte der Punkt $\mathfrak{p}$ eine Spanne $\leq \frac{1}{2}$ vom Nullpunkte $\mathfrak{o}$ haben; $\mathfrak{p}$ liegt ausserhalb jeder der neuen Stufen; $\mathfrak{o}$ hingegen liegt im Innern einer solchen Stufe, und das Gleiche wird von allen möglichen Punkten $\mathfrak{q}$ mit einer Spanne $< \frac{g}{2G}$ von $\mathfrak{o}$ gelten, indem diese Punkte sicher eine Strahldistanz $< \frac{g}{2}$ von $\mathfrak{o}$ haben und $g \leq M$ ist (vgl. \Go{\Here-33}{30.}). Nun ist $\frac{g}{2G} \leq \frac{1}{2}$, und es werden deshalb die Strecken von $\mathfrak{p}$ nach allen hier bezeichneten Punkten $\mathfrak{q}$ ebenfalls immer in allen Punkten eine Spanne $\leq \frac{1}{2}$ von $\mathfrak{o}$ besitzen (vgl. \Go{\Here-11}{8.}). In einer jeden der neuen Stufen nun haben alle Punkte vom Gitterpunkte der Stufe eine Spanne $\leq \frac{M}{2g}(1 + \vartheta)$, d. i. $\leq \frac{G}{ng}$, indem $\vartheta \leq 1$, $M \leq \frac{G}{n}$ ist; danach werden die in Rede stehen\Pg{90}den Strecken jedenfalls nur Punkte der Begrenzungen solcher von den neuen Stufen aufnehmen können, deren Mittelpunkte eine Spanne $\leq \frac{1}{2} + \frac{G}{ng}$ von $\mathfrak{o}$ haben; das sind nur eine endliche Anzahl der neuen Stufen, und es können dann eine endliche Anzahl von Ebenen angegeben werden, welche die Begrenzungen aller \emph{dieser} Stufen vollständig aufnehmen.

Nach \Go{\Here-sub-12-II}{12. II} lässt sich dann immer ein Punkt $\mathfrak{q}$ in dem bezeichneten Spielraume so bestimmen, dass die Strecke $\mathfrak{p}\mathfrak{q}$ erstlich in keiner der hier in Betracht kommenden Ebenen ganz liegt und zweitens auch niemals zwei verschiedene von diesen Ebenen in einem und demselben Punkte trifft. Dann wird die Strecke $\mathfrak{p}\mathfrak{q}$ diese Ebenen also nur in einer endlichen Anzahl von Punkten und vereinzelt treffen, und unter diesen Punkten wird dann, wenn sie nach wachsender Spanne vom Punkte $\mathfrak{p}$ geordnet werden, ein bestimmter erster Punkt $\mathfrak{t}$ da sein, welcher der Begrenzung einer der neuen Stufen angehört. Dieser Punkt $\mathfrak{t}$ wird dann der Begrenzung nur einer einzigen der neuen Stufen angehören; denn sowie er einer solchen Stufe angehört, stellt er einen \emph{inwendigen} Punkt in einer bestimmten \emph{Wand} der Stufe vor (vgl. \Go{\Here-17}{14.} und \Go{\Here-18}{15.}), und bedeutet dann $\varepsilon$ das Minimum unter den kleinsten Spannen von $\mathfrak{t}$ nach den Ebenen der übrigen Wände der Stufe, so sind alle Punkte mit einer Spanne $< \varepsilon$ von $\mathfrak{t}$, die durch die Ebene der ersten Wand vom Punkte $\mathfrak{p}$ getrennt werden, innere Punkte der Stufe; wenn nun $\mathfrak{t}$ zwei verschiedenen der neuen Stufen angehörte, würden danach diese Stufen innere Punkte gemein haben müssen, was dem Begriffe von Stufen im Zahlengitter zuwider wäre.

Es seien $s_1, \ldots s_n$ die Coordinaten des Gitterpunkts derjenigen der neuen Stufen, welcher $\mathfrak{t}$ angehört; dann wird der Punkt, der $-s_1, \ldots -s_n$ als seine relativen Coordinaten in Bezug auf $\mathfrak{t}$ hat, auf der Begrenzung der neuen Stufe um den Nullpunkt, also von $K_1$, liegen und keiner der neuen Stufen sonst angehören; und dann wird auch die ganze Strecke von $\mathfrak{o}$ nach diesem Punkte unter den neuen Stufen einzig der Stufe $K_1$ begegnen, und da jede der neuen Stufen die entsprechende der alten enthält, also auch sicherlich mit keiner der alten Stufen ausser etwa mit $K$ Punkte gemein haben; der Punkt, in dem diese Strecke die Begrenzung von $K$ trifft, wird dann also nur der Begrenzung dieser einen unter den gegebenen Stufen angehören, und ist danach für diesen Punkt $\mathfrak{x}$ der Werth von $\psi(\mathfrak{x}) > \frac{M}{2}$, also ist hier in der That $\mathrm{R} > M$.

\setcounter{footnote}{0}\PaperStart{37}{34. Ebene Begrenzung bei den Stufen grössten Volumens}
\SecTitle{\Pg{91}34.}{Ebene Begrenzung bei den Stufen grössten Volumens.}

Es soll jetzt nachgewiesen werden, was durch die letzten Betrachtungen bereits nahegelegt ist, dass Stufen grössten Volumens immer ihre Begrenzung vollständig in einer endlichen Anzahl von Stützebenen liegen haben.

\AtKey{\Here-sub-34-I}I. Man denke sich zunächst irgend welche, einhellige und wechselseitige Strahldistanzen $S(\mathfrak{a}\mathfrak{b})$. Es bedeute wie vorhin $M$ die kleinste Strahldistanz im Zahlengitter, $A$ die Anzahl der Gitterpunkte mit der Strahldistanz $M$ vom Nullpunkte, $a_1, \ldots a_n$ nach Belieben einen dieser $A$ Punkte, ferner $K$ den Körper der Strahldistanzen $\leq \frac{M}{2}$ vom Nullpunkte, endlich $M(1 + \vartheta)$ die nach $M$ nächstgrössere Strahldistanz im Zahlengitter, sodass also $\vartheta$ eine bestimmte \emph{positive} Grösse vorstellt.

Wie in \Go{\Here-36}{33.} werde an $K$ durch jeden der $A$ Punkte $\frac{a_1}{2}, \cdots \frac{a_n}{2}$ auf der Begrenzung von $K$ je eine Stützebene construirt, und zwar wieder so, dass für je zwei von diesen Punkten, die zu einander symmetrisch in Bezug auf den Nullpunkt sind, diese Stützebenen sich ebenfalls zu einander symmetrisch in Bezug auf den Nullpunkt darstellen. Solchen $A$ Ebenen (die nicht durchweg verschieden zu sein brauchen) werde jetzt die Fläche der Strahldistanz $\frac{M}{2}(1 + \vartheta)$ vom Nullpunkt zugesellt; diese Fläche ist nirgends concav und lässt also durch jeden ihrer Punkte mindestens eine Stützebene zu, in der dann alle Punkte eine Strahldistanz $\geq \frac{M}{2}(1 + \vartheta)$ vom Nullpunkte haben. Alle Stützebenen dieser Fläche und ebenso die vorhin construirten $A$ Ebenen enthalten den Nullpunkt nicht. In jeder Richtung vom Nullpunkte aus giebt es dann immer \emph{einen} Punkt in der zuletzt genannten Fläche und niemals mehr als einen Punkt in einer einzelnen von jenen $A$ Ebenen, und danach immer einen ganz bestimmten Punkt, welcher der Vereinigung aus jener Fläche und jenen $A$ Ebenen angehört und dessen Spanne vom Nullpunkte für diesen Umstand die kleinstmögliche ist. Die Menge aller in dieser Art bestimmten Punkte in allen möglichen Richtungen vom Nullpunkte besitzt dann in den sämmtlichen Stützebenen jener Fläche und in jenen $A$ besonderen Ebenen mindestens eine Stützebene durch jeden ihrer Punkte, und es stellt so diese Punktmenge nach \Go{\Here-20}{17.} wieder eine nirgends concave \Pg{92}Fläche vor und offenbar wieder mit dem Nullpunkte als Mittelpunkt. Der von dieser Fläche umschlossene nirgends concave Körper möge $L$ heissen.

Die Punkte der Begrenzung von $L$ haben nun sämmtlich eine Strahldistanz $\geq \frac{M}{2}$ vom Nullpunkte, sodass der Körper $L$ die Stufe $K$ ganz enthält. Die $A$ Punkte $\frac{a_1}{2}, \cdots \frac{a_n}{2}$ auf der Begrenzung von $K$ gehören auch zur Begrenzung von $L$; indem ferner alle Punkte auf der Begrenzung von $L$ eine Strahldistanz $\leq \frac{M}{2}(1 + \vartheta)$ vom Nullpunkte haben, liegt kein Punkt mit Coordinaten $\frac{l_1}{2}, \cdots \frac{l_n}{2}$, worin $l_1, \ldots l_n$ ganze Zahlen sind, ausser dem Nullpunkte im Innern von $L$, und trägt auf solche Art der Körper $L$, ebenso wie $K$, den Charakter einer Stufe um den Nullpunkt und muss daher ebenfalls noch ein Volumen $\leq 1$ besitzen.

Nun kann gezeigt werden, dass das Volumen von $L$ wesentlich grösser als das von $K$ sein muss, wofern $L$ und $K$ sich nicht als identisch erweisen. Für jeden Punkt $\mathfrak{x}$ auf der Begrenzung von $L$ hat man $S(\mathfrak{o}\mathfrak{x}) \geq \frac{M}{2}$ und $\leq \frac{M}{2}(1 + \vartheta) \leq \frac{G}{n}$. Nun stellt die Begrenzung von $L$ eine \emph{abgeschlossene} Punktmenge vor (vgl. \Go{\Here-14}{11.}), und sie ist ganz in dem Würfel mit dem Nullpunkt als Mittelpunkt und von der Kante $\frac{2G}{n}$\Sic{26} enthalten; dazu ist $S(\mathfrak{o}\mathfrak{x})$ eine stetige Function der Coordinaten on\Sic{27} $\mathfrak{x}$. Also existirt nach \Go{\Here-25}{22.} auf der Begrenzung von $L$ mindestens ein solcher Punkt $\mathfrak{h}$, für welchen die Strahldistanz vom Nullpunkte nicht kleiner ausfällt als für jeden anderen Punkt auf dieser Begrenzung, und es sei dann $\frac{M}{2}(1 + \lambda)$ der Werth von $S(\mathfrak{o}\mathfrak{h})$, sodass $0 \leq \lambda \leq \vartheta$ sein wird. Es leuchtet nun ein, dass $K$ und $L$ identisch oder nicht identisch sein werden, je nachdem sich $\lambda = 0$ oder $> 0$ herausstellt.

Im letzteren Falle $\lambda > 0$ wird die Strecke $\mathfrak{o}\mathfrak{h}$ mit der Begrenzung von $K$ einen, von $\mathfrak{h}$ verschiedenen Punkt $\mathfrak{e}$ gemein haben. Für einen Augenblick mögen mit $T(\mathfrak{a}\mathfrak{b})$ diejenigen Strahldistanzen bezeichnet werden, für welche $L$ den Körper der Strahldistanzen $\leq \frac{M}{2}$ vom Nullpunkte darstellt. Für den Punkt $\mathfrak{e}$ hat man dann
\[S(\mathfrak{o}\mathfrak{e}) = \frac{M}{2}, \quad T(\mathfrak{o}\mathfrak{e}) = \frac{M}{2(1 + \lambda)},\]
und es wird, indem diese Strahldistanzen $T(\mathfrak{a}\mathfrak{b})$ einhellig sind, noch \Pg{93}der Körper $T(\mathfrak{e}\mathfrak{x}) \leq \frac{M\lambda}{2(1 + \lambda)}$ vollständig in dem Körper $T(\mathfrak{o}\mathfrak{x}) \leq \frac{M}{2}$, d. i. in $L$, enthalten sein. Nun kann durch $\mathfrak{e}$ eine Stützebene an den Körper $S(\mathfrak{o}\mathfrak{x}) \leq \frac{M}{2}$, d. i. an $K$, gelegt werden. Eine solche Ebene lässt aus dem Körper $T(\mathfrak{e}\mathfrak{x}) \leq \frac{M\lambda}{2(1 + \lambda)}$ zwei abgeschlossene, zu einander in Bezug auf $\mathfrak{e}$ symmetrische Bereiche entstehen, von denen dann jeder ein Volumen gleich dem halben Volumen dieses Körpers besitzt. Es geht letzteres aus den Betrachtungen in \Go{\Here-sub-26-I}{26. I}, \Go{\Here-sub-26-II}{II}, \Go{\Here-sub-26-III}{III} mit Benutzung des leicht zu erweisenden Umstandes hervor, dass eine, ganz in einer Ebene gelegene und dazu ganz in einem Würfel von endlicher Kante enthaltene Punktmenge immer ein Volumen gleich Null besitzt. Die durch $\mathfrak{e}$ an $K$ gelegte Stützebene trennt nun $\mathfrak{o}$ von Punkten in einem der zwei in Rede stehenden Bereiche, und dieser Bereich ist dann in seinen inneren Punkten durchweg von $K$ verschieden; dasselbe gilt dann noch von dem, zu diesem Bereiche in Bezug auf $\mathfrak{o}$ symmetrischen Bereiche, der ebenfalls ganz in $L$ enthalten und zugleich von dem ersteren Bereiche völlig verschieden sein wird. Danach enthält $L$ den Körper $K$ und dazu zwei Bereiche je vom halben Volumen des Körpers $T(\mathfrak{e}\mathfrak{x}) \leq \frac{M\lambda}{2(1 + \lambda)}$, und alle diese drei Bereiche sind in ihren inneren Punkten durchweg verschieden. Wegen \Go{\Here-sub-26-II}{26. II.} muss danach das Volumen von $L$ mindestens um den $\left(\frac{\lambda}{1 + \lambda}\right)^n$-ten Theil seiner selbst das Volumen von $K$ übersteigen.

\AtKey{\Here-sub-34-II}II. Soll nun $K$ eine Stufe von grösstem Volumen, also vom Volumen $1$, vorstellen, so kann das Volumen von $L$, da es ebenfalls noch $\leq 1$ ist, nicht grösser als das Volumen von $K$ sein, also muss dann $\lambda = 0$ und müssen also $L$ und $K$ identisch sein. Dann trägt aber, indem $\vartheta > 0$ ist, zur Begrenzung von $L$ keinen Punkt die Fläche $S(\mathfrak{o}\mathfrak{x}) = \frac{M}{2}(1 + \vartheta)$ bei, muss also diese Begrenzung, und das ist jetzt zugleich diejenige von $K$ selbst, immer vollständig aufgenommen werden von beliebigen solchen Stützebenen an $K$ durch die $A$ Punkte $\frac{a_1}{2}, \cdots \frac{a_n}{2}$, welche eine Configuration von Ebenen mit dem Nullpunkte als Mittelpunkt bilden, jedenfalls also von höchstens $A$ verschiedenen Ebenen.

Unter solchen Ebenen sollen nunmehr die für die Begrenzung von $K$ unumgänglich nothwendigen Ebenen herausgesucht werden, d. h. diejenigen, welche in jedem Falle auftreten müssen, wenn Stützebenen an $K$ durch sämmtliche Punkte der Begrenzung von $K$ gefordert werden. Es wird sich dann herausstellen, dass diese zur Begrenzung \Pg{94}von $K$ unentbehrlichen Ebenen schon für sich allein Stützebenen durch sämmtliche Punkte dieser Begrenzung darstellen.

Es mögen die Gleichungen der \emph{wesentlich verschiedenen} unter den in \Go{\Here-sub-34-I}{I}. zunächst construirt gedachten $A$ Ebenen $\xi_1 = 0$, $\xi_2 = 0, \ldots$ geschrieben werden, und zwar in solcher Form, dass die linken Seiten dieser Gleichungen für den Nullpunkt sämmtlich positiv ausfallen und ferner für je zwei, in Bezug auf den Nullpunkt symmetrische der Ebenen immer gleiche constante Terme enthalten, also dann in einander durch Verwandlung von $x_1, \ldots x_n$ in $-x_1, \ldots -x_n$ übergehen. Bewiesen ist im Vorhergehenden, dass der Körper $K$ identisch sein muss mit dem durch die Ungleichungen
\[\xi_1 \geq 0, \quad \xi_2 \geq 0, \ldots\]
definirten Bereiche. Es wird gefragt, wenn man $K$ nun auf irgend eine andere Weise durch derartige Ungleichungen in endlicher Anzahl definirt, welche von den letzten Ungleichungen müssen dabei immer wieder auftreten.

Man betrachte der Reihe nach jeden einzelnen der $A$ Punkte $\frac{a_1}{2}, \cdots \frac{a_n}{2}$ auf der Begrenzung von $K$, für welche $a_1, \ldots a_n$ lauter ganze Zahlen sind. Es sei zunächst $\mathfrak{d}$ unter diesen Punkten ein solcher, für den nur ein einziger von den Ausdrücken $\xi_1, \xi_2, \ldots$ Null ist, die übrigen also sämmtlich $> 0$ sind; der betreffende Ausdruck heisse $\Xi$. Dann ist die Ebene $\Xi = 0$ die einzige Stützebene an $K$ durch den Punkt $\mathfrak{d}$ und kann infolge dessen bei einer Bestimmung von $K$ in der angegebenen Weise niemals entbehrt werden; denn bedeutet $\varepsilon$ das Minimum unter den kleinsten Spannen von $\mathfrak{d}$ nach den von $\Xi = 0$ verschiedenen der Ebenen $\xi_1 = 0$, $\xi_2 = 0, \ldots$, so gehören noch alle Punkte mit einer Spanne $\leq \varepsilon$ von $\mathfrak{d}$ in der Ebene $\Xi = 0$ zu $K$, und die Menge dieser Punkte würde durch jede, von $\Xi = 0$ verschiedene Ebene durchschnitten werden.

Zweitens sei $\mathfrak{d}$ unter jenen $A$ Punkten ein solcher, falls unter ihnen derartige Punkte überhaupt auftreten, für den mehrere der Ausdrücke $\xi_1, \xi_2, \ldots$ Null seien; die betreffenden Ausdrücke mögen $\xi', \xi'', \ldots$ heissen. Dann wird jedesmal
\[\Upsilon = \xi' + \xi'' + \cdots\]
gleichfalls ein Ausdruck sein, der für alle Punkte von $K$ sich $\geq 0$ und für den Punkt $\mathfrak{d}$ sich $= 0$ erweist, und wird also $\Upsilon = 0$ ebenfalls eine Stützebene durch $\mathfrak{d}$ an $K$ vorstellen.

Wird nun so für jeden unter jenen $A$ Punkten $\frac{a_1}{2}, \cdots \frac{a_n}{2}$, der \Pg{95}von der zuerst genannten Art ist, der Ausdruck $\Xi$, und für jeden unter jenen Punkten, der von der zweiten Art ist, der Ausdruck $\Upsilon$ bestimmt, so stellen die sämmtlichen, dadurch in Betracht kommenden Gleichungen $\Xi = 0$ und $\Upsilon = 0$ (die durch Indices unterschieden werden mögen), wieder Stützebenen an $K$ durch alle jene $A$ Punkte dar, und zwar wird nach der Bestimmung, die am Anfange über die Ausdrücke $\xi_1, \xi_2, \ldots$ getroffen ist, die Configuration aller dieser Ebenen wieder, wie die jener $A$ Punkte, den Nullpunkt als Mittelpunkt haben. Dem oben Bewiesenen zufolge muss dann durch
\FA{34-1}\[\Xi_1 \geq 0,\ \Xi_2 \geq 0,\ \ldots;\quad \Upsilon_1 \geq 0,\ \Upsilon_2 \geq 0, \ldots \tag{1}\]
wieder der Körper $K$ dargestellt sein. Es lässt sich nun zeigen, dass der in dieser Weise definirte Bereich identisch sein muss mit dem durch
\FA{34-2}\[\Xi_1 \geq 0,\quad \Xi_2 \geq 0, \ldots \tag{2}\]
bestimmten Bereiche, womit zugleich gesagt ist, dass es Punkte $\mathfrak{d}$ von der zuerst genannten Art, also die auf Formen $\Xi$ führen, immer geben muss, indem anderenfalls unter letzterem Bereiche die Menge aller möglichen Punkte zu verstehen wäre.

Zunächst enthält sicherlich der Bereich \FR{34-2}{(2)} den Bereich \FR{34-1}{(1)}. Nun sei $\mathfrak{p}$ irgend ein \emph{nicht} zum Bereiche \FR{34-1}{(1)} gehörender Punkt. Der Nullpunkt $\mathfrak{o}$ ist ein innerer Punkt des Bereichs \FR{34-1}{(1)}, d. i. von $K$; nach \Go{\Here-sub-12-II}{12. II} wird man dann in diesem Bereiche auch einen solchen inneren Punkt $\mathfrak{q}$ finden können, dass auf der Strecke $\mathfrak{p}\mathfrak{q}$, vom Punkte $\mathfrak{p}$ abgesehen, in keinem Punkte zwei der Ausdrücke $\xi_1, \xi_2, \ldots$ gleichzeitig verschwinden. Wird dann auf dieser Strecke, die von einem äusseren Punkte des Bereichs \FR{34-1}{(1)} nach einem inneren Punkte dieses Bereichs, eines nirgends concaven Körpers, führt, derjenige Punkt $\mathfrak{r}$ aufgesucht, welcher der Begrenzung dieses Körpers angehört, so kann in $\mathfrak{r}$ keine der Gleichungen $\Upsilon = 0$ gelten, indem für $\mathfrak{r}$ alle Ausdrücke $\xi_1, \xi_2, \ldots \geq 0$ sein müssen und nicht zwei dieser Ausdrücke zugleich Null sein können. Also muss für $\mathfrak{r}$ nothwendig eine Gleichung $\Xi = 0$ gelten; für $\mathfrak{q}$ als inneren Punkt von \FR{34-1}{(1)} ist dann aber das betreffende $\Xi > 0$, und muss also für $\mathfrak{p}$ die Ungleichung $\Xi < 0$ gelten, also gehört $\mathfrak{p}$ auch nicht zum Bereiche \FR{34-2}{(2)}. Danach ist umgekehrt auch der Bereich \FR{34-2}{(2)} im Bereiche \FR{34-1}{(1)} enthalten, und sind also diese Bereiche in der That identisch.

Zur Begrenzung der Stufe $K$ von grösstem Volumen sind hiernach nothwendig und auch für sich allein schon hinreichend die Stützebenen an $K$ durch diejenigen von den $A$ Punkten $\frac{a_1}{2}, \cdots \frac{a_n}{2}$ auf der Begrenzung von $K$, durch welche nur je eine Stützebene an $K$ möglich \Pg{96}ist. Nun wurde am Schlusse von \Go{\Here-34}{31.} bemerkt, dass, wenn $a_1, \ldots a_n$ einen solchen Gitterpunkt mit der kleinstmöglichen Strahldistanz $M$ vom Nullpunkte vorstellt, durch welchen nur \emph{eine} Stützebene an den Körper der Strahldistanzen $\leq M$ vom Nullpunkte möglich ist, dann ausser diesem Punkte und dem Gitterpunkte $-a_1, \ldots -a_n$ kein weiterer Gitterpunkt auf der Begrenzung dieses Körpers Coordinaten $\equiv a_1, \ldots a_n \pmod{2}$ haben kann. Danach sind auf der Begrenzung von $K$ höchstens $2^{n+1} - 2$ Punkte $\frac{a_1}{2}, \cdots \frac{a_n}{2}$ mit ganzzahligen Werthen $a_1, \ldots a_n$ denkbar, durch welche sich nur je eine Stützebene an $K$ construiren lässt, und eine Stufe grössten Volumens hat so ihre Begrenzung immer vollständig in nicht mehr als $2^{n+1} - 2$ Ebenen liegen. Dieser Satz kann auch folgendermassen ausgesprochen werden:

{\itshape Hat ein nirgends concaver Körper mit einem Mittelpunkt in einem Punkte des Zahlengitters und ohne weitere Gitterpunkte im Inneren ein Volumen $= 2^n$, so ist die Begrenzung des Körpers immer vollständig in nicht mehr als $2^{n+1} - 2$ Stützebenen enthalten.\par}

Eine specielle Folgerung hieraus ist, dass ein Körper mit überall convexer Begrenzung und einem Mittelpunkt in einem Gitterpunkt bei einem Volumen $= 2^n$ stets noch weitere Gitterpunkte im \emph{Innern} enthalten muss.

\setcounter{footnote}{0}\PaperStart{38}{35. Aneinanderfügung der Wände in Stufen grössten Volumens}
\SecTitle{35.}{Aneinanderfügung der Wände in Stufen grössten Volumens.}

\AtKey{\Here-sub-35-I}I. Es seien Stufen im Zahlengitter vom Volumen 1 gegeben, und $K$ bedeute die Stufe um den Nullpunkt. Nach \Go{\Here-37}{34.} giebt es dann bestimmte Stützebenen an $K$ in endlicher Anzahl, welche die Begrenzung von $K$ vollständig aufnehmen, und von welchen eine jede mindestens einen Punkt $\frac{a_1}{2}, \cdots \frac{a_n}{2}$ mit ganzzahligen Werthen $a_1, \ldots a_n$ enthält, der in keiner anderen dieser Ebenen vorkommt. Die Menge aller Punkte von $K$ in \emph{einer} dieser Ebenen möge, wie in \Go{\Here-17}{14.}, eine \emph{Wand} von $K$ genannt werden. Dafür, dass $K$ thatsächlich ein Volumen $= 1$ besitzt, ist nach \Go{\Here-36}{33.} nothwendig und hinreichend, dass jeder Punkt in den Wänden von $K$ immer noch mindestens einer der mit $K$ benachbarten Stufen angehört. Der besondere Charakter, den hiernach die Wände von $K$ tragen müssen, lässt sich anschaulich beschreiben.

Es seien
\[\Xi_1 = 0,\ \Xi_2 = 0, \ldots\]
\Pg{97}die Gleichungen der Ebenen der verschiedenen Wände von $K$, und zwar mögen diese Gleichungen in solcher Form vorausgesetzt werden, dass die constanten Glieder der linken Seiten durchweg den Werth $\frac{1}{2}$ haben. Es wird $K$ dann durch
\FA{35-1}\[\Xi_1 \geq 0,\quad \Xi_2 \geq 0, \ldots \tag{1}\]
dargestellt sein, und von diesen Ungleichungen kann keine zur Bestimmung von $K$ entbehrt werden; es giebt, wenn $\Xi$ einen beliebigen der Ausdrücke $\Xi_1, \Xi_2, \ldots$ vorstellt, immer solche Punkte von $K$, für welche von diesen Ausdrücken ganz allein $\Xi$ Null ist und die übrigen alle positiv ausfallen. Dass $K$ den Nullpunkt als Mittelpunkt hat, bewirkt, dass unter diesen Ausdrücken mit einem Ausdrucke $\Xi$ immer auch der Ausdruck $-\left(\Xi - \frac{1}{2}\right) + \frac{1}{2} = -\Xi + 1$ auftritt, sodass also in $K$ ein jeder Ausdruck $\Xi$ sowohl $\geq 0$ wie $\leq 1$ sein muss.

Es durchlaufe nun $a_1, \ldots a_n$ oder $\mathfrak{a}$ die sämmtlichen Gitterpunkte, welche Mittelpunkte der mit $K$ benachbarten Stufen sind, und es werde der Punkt $\frac{\mathfrak{a} + \mathfrak{o}}{2}$ oder $\frac{a_1}{2}, \cdots \frac{a_n}{2}$ jedesmal mit $\mathfrak{d}$ bezeichnet. Die Stufe um einen Punkt $\mathfrak{a}$ ist dann jedesmal zu der Stufe $K$ um $\mathfrak{o}$ in Bezug auf $\mathfrak{d}$ symmetrisch, indem die erste Stufe in $\mathfrak{a}$, die zweite in $\mathfrak{o}$ einen Mittelpunkt hat und $\mathfrak{d}$ Mittelpunkt der Strecke $\mathfrak{o}\mathfrak{a}$ ist.

Es stelle zuerst ein Punkt $\mathfrak{d}$ sich als ein \emph{inwendiger} Punkt in einer Wand von $K$ dar, und es sei $\Xi$ der dieser Wand entsprechende unter den Ausdrücken in \FR{35-1}{(1)}; nun gilt für $K$ die Ungleichung $\Xi \geq 0$ und in der Stufe um den Punkt $\mathfrak{a}$ daher die Ungleichung $\Xi \leq 0$, und es haben diese zwei Stufen nur Punkte in der Ebene $\Xi = 0$ gemein. Die Menge der Punkte, die in dieser Ebene der Stufe um $\mathfrak{a}$ angehören, wird offenbar in Bezug auf $\mathfrak{d}$ zu der Wand von $K$ in dieser Ebene symmetrisch sein; es möge nun diejenige Punktmenge, welche der Wand von $K$ in dieser Ebene und der zu dieser Wand in Bezug auf $\mathfrak{d}$ symmetrischen Punktmenge gemeinsam ist, kurz die \emph{\Example{16}Deckung} der betreffenden Wand in Bezug auf den Punkt $\mathfrak{d}$ heissen. Die Stufe um $\mathfrak{o}$ und die Stufe um $\mathfrak{a}$ haben dann genau diese Deckung gemein, und diese Deckung hat offenbar den Punkt $\mathfrak{d}$ als Mittelpunkt und ferner auch als einen inwendigen Punkt, und es wird jeder beliebige \emph{inwendige} Punkt in ihr keiner anderen Stufe im Zahlengitter als den Stufen um $\mathfrak{o}$ und um $\mathfrak{a}$ angehören können, indem sonst der Widerspruch entstände, dass zwei verschiedene Stufen innere Punkte mit einander gemein haben müssten. Danach werden nun auch, wenn eine Wand von $K$ verschiedene Punkte $\mathfrak{d}$ als inwendige Punkte ent\Pg{98}hält, die Deckungen der Wand in Bezug auf diese einzelnen Punkte immer unter einander in ihren inwendigen Punkten durchweg verschieden sein.

Ist zweitens ein Punkt $\mathfrak{d}$ nicht ein inwendiger Punkt in einer Wand von $K$, so gehört $\mathfrak{d}$ zwei oder mehr Wänden von $K$ zugleich an, und es werden dann auch alle Punkte sonst, welche die Stufe $K$ etwa mit der Stufe um $\mathfrak{a}$ gemein hat, jeder von diesen Wänden zugleich angehören, und haben so diese zwei Stufen sicherlich keinen inwendigen Punkt in einer Wand von $K$ gemein. Inwendige Punkte in Wänden von $K$ können danach allein in den zuvor betrachteten Deckungen dieser Wände auftreten; sowie aber dieser Umstand in einer Wand von $K$ für \emph{jeden inwendigen} Punkt zutrifft, wird auch jeder Punkt des Randes der Wand von den bezüglichen Deckungen der Wand aufgenommen, indem ein solcher Randpunkt auf jeder ihn mit einem inwendigen Punkte der Wand verbindenden Strecke als Häufungsstelle von inwendigen Punkten erscheint. Danach ergiebt sich als nothwendiges und hinreichendes Kennzeichen dafür, dass die Stufe $K$ ein Volumen $= 1$ besitzt: \emph{Jede Wand von $K$ muss sich lückenlos aus ihren Deckungen in Bezug auf die ihr angehörenden inwendigen Punkte $\frac{a_1}{2}, \cdots \frac{a_n}{2}$ mit ganzzahligen $a_1, \ldots a_n$ zusammensetzen.}

\AtKey{\Here-sub-35-II}II. Aus diesem Resultate folgen in den Fällen, wo $n > 2$ ist, bemerkenswerthe Beziehungen unter den Ausdrücken $\Xi_1, \Xi_2, \ldots,$ welche die Wände von $K$ bestimmen. Diese Ausdrücke waren so angenommen, dass das constante Glied in ihnen immer $= \frac{1}{2}$ ist. Es bedeute $\Xi$ einen beliebigen dieser Ausdrücke, so ergeben die in \Go{\Here-15}{12.} und \Go{\Here-39}{36.} entwickelten Principien über lineare Ungleichungen, dass zu der Wand von $K$ in der Ebene $\Xi = 0$ unter den übrigen Wänden von $K$ solche da sind, welche mit dieser Wand gewisse Punkte gemein haben, die keiner dritten Wand von $K$ angehören. Von allen Wänden von $K$ sind dann die hiermit bezeichneten allein wesentlich zur Bestimmung des Randes der Wand in $\Xi = 0$; es seien $\Eta_1, \Eta_2, \ldots$ diejenigen von den Ausdrücken $\Xi_1, \Xi_2, \ldots,$ welche diesen Wänden hier entsprechen; die Wand von $K$ in $\Xi = 0$ wird dann vollkommen definirt sein durch die Bedingungen
\FA{35-2}\[\Xi = 0;\ \Eta_1 - \Xi \geq 0,\ \Eta_2 - \Xi > 0\Sic{28}, \ldots \tag{2}\]
Die Ausdrücke $\Eta_1 - \Xi$, $\Eta_2 - \Xi$ hier sind homogen in $x_1, \ldots x_n$, und es können nicht zwei dieser Ausdrücke Vielfache von einander sein; denn bedeutet $\Eta$ einen beliebigen der Ausdrücke $\Eta_1, \Eta_2, \ldots,$ so giebt \Pg{99}es immer Punkte von $K$, für welche $\Xi$ und $\Eta$, aber keiner sonst von den letzten Ausdrücken verschwindet. Für jeden solchen Punkt stellt die Ebene $\Eta - \Xi = 0$ dann die einzige Ebene durch den Punkt und gleichzeitig durch den Nullpunkt vor, welche die Menge aller Punkte von $K$, für die $\Xi = 0$ und $\Eta = 0$ ist, nicht durchschneidet. Man wird deshalb jedesmal, wenn man die Wand von $K$ in $\Xi = 0$ auf irgend eine Weise durch ein System von Bedingungen
\[\Xi = 0;\ \Upsilon_1 \geq 0,\ \Upsilon_2 \geq 0, \ldots\]
definirt findet, worin $\Upsilon_1$, $\Upsilon_2, \ldots$ eine endliche Anzahl von ganzen homogenen linearen Ausdrücken in $x_1, \ldots x_n$ sind, unter diesen Ausdrücken ein positives Vielfaches von jeder der Formen $\Eta_1 - \Xi$, $\Eta_2 - \Xi, \ldots$ antreffen müssen.

Nun soll gezeigt werden, dass zu jedem Ausdrucke $\Eta$ aus der Reihe $\Eta_1$, $\Eta_2, \ldots$ immer ein ganz bestimmter zweiter Ausdruck aus dieser Reihe, $\Zeta$, vorhanden ist, für welchen eine Beziehung
\FA{35-3}\[\alpha\left(\Xi - \frac{1}{2}\right) = \beta\left(\Eta - \frac{1}{2}\right) + \gamma\left(\Zeta - \frac{1}{2}\right) \tag{3}\]
besteht, worin $\alpha$, $\beta$, $\gamma$ nicht sämmtlich Null sind.

Zunächst leuchtet ein, dass zu einem gegebenen $\Eta$ jedenfalls nur \emph{ein} anderer Ausdruck $\Zeta$ jener Reihe in einer derartigen Beziehung stehen kann. Denn zunächst wird dabei $\gamma$ von Null verschieden sein müssen, indem anderenfalls wegen der Punkte, für die man $\Xi = 0$, $\Eta = 0$ hat, aus \FR{35-3}{(3)} zuerst $\alpha = \beta$, und, da $\alpha$, $\beta$, $\gamma$ nicht sämmtlich Null sein sollen, weiter $\Xi = \Eta$ folgen würde, was nicht sein kann. Desgleichen wird in einer solchen Beziehung \FR{35-3}{(3)} $\beta$ von Null verschieden sein müssen; weiter wird $\frac{\beta + \gamma - \alpha}{2\gamma} > 0$ sein müssen, da man der Bedeutung von $\Eta_1$, $\Eta_2, \ldots$ zufolge Punkte von $K$ haben wird, für die $\Xi = 0$, $\Eta = 0$, aber $\Zeta \gtrless 0$ und also $> 0$ ist, und desgleichen wird $\frac{\beta + \gamma - \alpha}{2\beta} > 0$ sein müssen; also werden ferner $\beta$ und $\gamma$ dasselbe Vorzeichen haben müssen, und setzt man dann \FR{35-3}{(3)} in die Form
\[(\Eta - \Xi) + \frac{\beta + \gamma - \alpha}{\beta}\left(\Xi - \frac{1}{2}\right) = -\frac{\gamma}{\beta}(\Zeta - \Xi),\]
so zeigt sich, dass $\frac{\beta + \gamma - \alpha}{2\beta}$ mit dem grössten Werthe identisch wird, den $\Eta$ in der Wand von $K$ in $\Xi = 0$ annimmt, und danach wird diese Grösse durch $\Xi$, $\Eta$ und den Körper $K$ vollständig bestimmt sein. Aus der letzten Formel geht dann, indem nicht zwei der Ausdrücke $\Eta_1 - \Xi$, $\Eta_2 - \Xi, \ldots$ Vielfache von einander sein können, in der That hervor, dass zu einem gegebenen $\Eta$ der Ausdruck $\Zeta$ nur \Pg{100}ein einziger sein kann. Weil der Körper $K$ den Nullpunkt als Mittelpunkt hat, müssen noch, wie oben bemerkt, $\Eta$ und $\Zeta$ in $K$ stets $\leq 1$ sein, danach wird in \FR{35-3}{(3)} noch $\frac{\beta + \gamma - \alpha}{2\beta} \leq 1$ und ferner $\frac{\beta + \gamma - \alpha}{2\gamma} \leq 1$ sein müssen, woraus schliesslich noch, weil $\beta$ und $\gamma$ dasselbe Vorzeichen haben sollen, $\frac{\alpha}{\gamma} \geq 0$ hervorgeht.

Dass nun wirklich zu jedem Ausdrucke $\Eta$ aus der Reihe $\Eta_1$, $\Eta_2, \ldots$ ein anderer Ausdruck $\Zeta$ dieser Reihe vorhanden ist, welcher zu $\Eta$ die angegebene Beziehung hat, schliesst man folgendermassen. Es durchlaufe $\mathfrak{d}$ alle vorhandenen inwendigen Punkte der Wand von $K$ in $\Xi = 0$, für welche $2\mathfrak{d} - \mathfrak{o}$ einen Gitterpunkt vorstellt. Die Werthe von $\Eta_1$, $\Eta_2, \ldots$ für $\mathfrak{d}$ mögen jedesmal $\frac{\tau_1}{2}$, $\frac{\tau_2}{2}, \cdots$ heissen; $\tau_1$, $\tau_2, \ldots$ sind immer sämmtlich $> 0$. Die Deckung der Wand von $K$ in $\Xi = 0$ in Bezug auf einen Punkt $\mathfrak{d}$ wird dann durch
\[\begin{gathered} \Xi = 0; \quad \Eta_1 - \Xi \geq 0, \quad \Eta_2 - \Xi \geq 0, \ldots, \\ -\Eta_1 + \tau_1 + \Xi - 2\tau_1\Xi \geq 0, \quad -\Eta_2 + \tau_2 + \Xi - 2\tau_2\Xi \geq 0, \ldots \end{gathered}\]
dargestellt sein. Jede Ungleichung hier ist wieder so eingerichtet, dass durch das Eintreten des Gleichheitszeichens in ihr eine Ebene durch den Nullpunkt angezeigt wird. Von diesen sämmtlichen Ebenen ist dann zur Festlegung des hier zunächst durch sie alle definirten Bereichs wieder nur jede solche wesentlich, welche Punkte dieses Bereichs enthält, die in keiner zweiten der Ebenen vorkommen. Nach \Go{\Here-sub-35-I}{I}. soll nun die Wand von $K$ in $\Xi = 0$ aus den sämmtlichen Bereichen dieser Art in Bezug auf die verschiedenen, für sie in Betracht kommenden Punkte $\mathfrak{d}$ vollständig hervorgehen. Die Anzahl dieser Bereiche ist eine endliche.

Es wird nun in der Wand von $K$ in $\Xi = 0$ ein solcher Punkt $\mathfrak{y}$ bestimmt werden können, für den $\Eta - \Xi = 0$ ist, für den aber kein anderer von den Ausdrücken $\Eta_1 - \Xi$, $\Eta_2 - \Xi, \ldots$ verschwindet und auch kein solcher von den Ausdrücken
\FA{35-4}\[-\Eta_1 + \tau_1 + \Xi - 2\tau_1\Xi,\ -\Eta_2 + \tau_2 + \Xi - 2\tau_2\Xi, \ldots \tag{4}\]
in Bezug auf die verschiedenen, hier in Betracht kommenden Punkte $\mathfrak{d}$, der nicht ein Vielfaches von $\Eta - \Xi$ ist. Indem in jener Wand überall $\Eta - \Xi \geq 0$ ist und ihre Deckungen in Bezug auf verschiedene Punkte $\mathfrak{d}$ immer unter einander in ihren inwendigen Punkten durchweg verschieden sind, wird der Punkt $\mathfrak{y}$ nur einer einzigen dieser Deckungen angehören; es heisse $\mathfrak{v}$ der dieser Deckung entsprechende Punkt $\mathfrak{d}$ und $\frac{\tau}{2}$ der Werth von $\Eta$ in $\mathfrak{v}$; zur Definition dieser Deckung ist dann \Pg{101}die Ungleichung $\Eta - \Xi \geq 0$ wesentlich, und wird daher, indem die Deckung den Punkt $\mathfrak{v}$ als Mittelpunkt hat, auch die Ungleichung $-\Eta + \tau + \Xi - 2\tau\Xi \geq 0$ wesentlich sein. Nun sind zwei Fälle denkbar. Entweder ist die linke Seite der letzten Ungleichung ein Vielfaches eines der Ausdrücke $\Eta_1 - \Xi$, $\Eta_2 - \Xi, \ldots$; der betreffende Ausdruck kann dann nicht $\Eta - \Xi$ sein, da es Punkte giebt, für die man $\Xi = 0$, $\Eta = 0$ hat, und die Grösse $\tau$ von Null verschieden ist. Also wird es in diesem Falle unter den Ausdrücken $\Eta_1$, $\Eta_2, \ldots$ einen von $\Eta$ verschiedenen Ausdruck $\Zeta$ und eine Grösse $\varkappa$ geben, so dass
\[-\Eta + \tau + \Xi - 2\tau\Xi = \varkappa(\Zeta - \Xi)\]
ist, woraus die Relation \FR{35-3}{(3)} hervorgeht, wenn man
\[\alpha : \beta : \gamma = 1 - 2\tau + \varkappa : 1 : \varkappa\]
setzt.

Tritt jedoch nicht der hier bezeichnete Fall ein, so kann in jener Deckung in Bezug auf $\mathfrak{v}$ jedenfalls ein solcher Punkt $\mathfrak{y}^*$ bestimmt werden, für den $-\Eta + \tau + \Xi - 2\tau\Xi = 0$ ist, für den aber keiner der Ausdrücke $\Eta_1 - \Xi$, $\Eta_2 - \Xi, \ldots$ verschwindet und auch kein solcher von den Ausdrücken \FR{35-4}{(4)} für die verschiedenen hier in Betracht kommenden Punkte $\mathfrak{d}$, der nicht ein Vielfaches jenes ersten Ausdrucks ist. Indem dieser Punkt $\mathfrak{y}^*$ dann einen inwendigen Punkt der Wand von $K$ in $\Xi = 0$ vorstellt, wird er noch einer weiteren von jenen Deckungen angehören, und zwar nur \emph{einer} solchen, wegen des Umstandes, dass verschiedene der Deckungen in ihren inwendigen Punkten stets verschieden sind; zur Definition \emph{dieser} Deckung ist dann die Ungleichung $-\Eta + \tau + \Xi - 2\tau\Xi \leq 0$ wesentlich. Es sei $\mathfrak{v}^*$ der dieser Deckung entsprechende Punkt $\mathfrak{d}$, so wird $-\Eta + \tau + \Xi - 2\tau\Xi$ ein \emph{negatives} Vielfaches eines der Ausdrücke \FR{35-4}{(4)} in Bezug auf $\mathfrak{v}^*$ sein müssen. Es kann dies nicht der zur Form $\Eta$ gehörige Ausdruck sein, weil es Punkte giebt, für die man $\Xi = 0$, $\Eta = 0$ hat, und alle Grössen $\tau_1$, $\tau_2, \ldots$ positiv sind. Also giebt es in diesem Falle einen von $\Eta$ verschiedenen Ausdruck $\Zeta$ in der Reihe $\Eta_1$, $\Eta_2, \ldots$ und zwei Grössen $\tau^*$ und $\varkappa^*$, so dass
\[-\Eta + \tau + \Xi - 2\tau\Xi = -\varkappa^*(-\Zeta + \tau^* + \Xi - 2\tau^*\Xi)\]
ist, woraus die Relation \FR{35-3}{(3)} hervorgeht, wenn man
\[\alpha : \beta : \gamma = 1 - 2\tau + \varkappa^* - 2\varkappa^*\tau^* : 1 : \varkappa^*\]
setzt.

\KOpening{C4}{1}{\Pg{102}Viertes Kapitel.}{Anwendungen der vorhergehenden Untersuchung.}{Viertes Kapitel. Anwendungen der vorhergehenden Untersuchung}

\setcounter{footnote}{0}\PaperStart{39}{36. Lineare Formen mit ganzzahligen Unbestimmten und mit beliebigen reellen Coefficienten}
\SecTitle{36.}{Lineare Formen mit ganzzahligen Unbestimmten und mit beliebigen reellen Coefficienten.}

Es sollen nunmehr die Sätze des letzten Kapitels Anwendungen auf specielle Probleme finden.

Zunächst sei an die Definition eines nirgends concaven Körpers mit Mittelpunkt erinnert. Es bedeute $f(x_1, \ldots x_n)$ irgend eine Function, welche folgende Bedingungen erfüllt:
\FA{36-A}\[\left\{\begin{gathered} f(x_1, \ldots x_n) > 0, \text{ wenn nicht } x_1 = 0, \ldots x_n = 0 \text{ ist,} \\ f(0, \ldots 0) = 0, \\ f(tx_1, \ldots tx_n) = tf(x_1, \ldots x_n), \text{ wenn } t > 0 \text{ ist;} \end{gathered}\right. \tag{A}\]
\FA{36-B}\[f(x_1 + y_1, \ldots x_n + y_n) \leq f(x_1, \ldots x_n) + f(y_1, \ldots y_n); \tag{B}\]
\FA{36-C}\[f(-x_1, \ldots -x_n) = f(x_1, \ldots x_n). \tag{C}\]
Stellt $\mathfrak{c}$ irgend einen Punkt vor, und versteht man unter $z_1, \ldots z_n$ die relativen Coordinaten eines variablen Punktes $\mathfrak{x}$ in Bezug auf $\mathfrak{c}$, so ist es eine Menge von allen solchen Punkten $\mathfrak{x}$, welche eine bestimmte Bedingung $f(z_1, \ldots z_n) \leq 1$ erfüllen, die als ein nirgends concaver Körper mit $\mathfrak{c}$ als Mittelpunkt bezeichnet wird.

Es seien $\xi_1, \ldots \xi_\nu$ eine endliche Anzahl von linearen Formen in $x_1, \ldots x_n$, also Ausdrücke von der Gestalt
\[\alpha_1 x_1 + \cdots + \alpha_n x_n,\]
und zwar durchweg mit lauter reellen Coefficienten; es sei $\nu > n$, und es mögen sich unter diesen Formen irgend $n$ unabhängige finden, also irgend $n$ Formen mit einer von Null verschiedenen Determinante. Dem Systeme von Gleichungen $\xi_1 = 0, \ldots \xi_\nu = 0$ wird alsdann nur durch das eine System $x_1 = 0, \ldots x_n = 0$ genügt. Es bedeute $\varphi(x_1, \ldots x_n)$ den grössten Werth, der unter den absoluten Beträgen von $\xi_1, \ldots \xi_\nu$ bei Einsetzen von festen Werthen für $x_1, \ldots x_n$ vorhanden ist. Diese Function $\varphi$ genügt offenbar den Bedingungen \FR{36-A}{(A)} \Pg{103}und \FR{36-C}{(C)} für eine Function $f$. Zugleich bedeutet dann $\varphi(x_1, \ldots x_n)$ die \emph{kleinste} Grösse, welche \emph{sämmtlichen} $\nu$ Ungleichungen
\[\operatorname{abs} \xi_h(x_1, \ldots x_n) \leq \varphi(x_1, \ldots x_n) \qquad (h = 1, \ldots \nu)\]
genügt; indem nun für jede Form $\xi_h$ immer
\[\operatorname{abs} \xi_h(x_1 + y_1, \ldots x_n + y_n) \leq \operatorname{abs} \xi_h(x_1, \ldots x_n) + \operatorname{abs} \xi_h(y_1, \ldots y_n)\]
ist, wird danach diese Function $\varphi$ auch der Bedingung \FR{36-B}{(B)} für eine Function $f$ genügen (vgl. die Betrachtung auf \Go{\Here-p-2}{S. 2}). Der Satz aus \Go{\Here-33}{30.}, auf diese Function $\varphi$ angewandt, besagt nun:

{\itshape Stellen $\xi_1, \ldots \xi_\nu$ eine endliche Anzahl von linearen Formen in $x_1, \ldots x_n$ mit beliebigen reellen Coefficienten vor, finden sich darunter irgend $n$ unabhängige Formen, und ist $J$ der Werth des $n$-fachen Integrals $\int dx_1 \ldots dx_n$, mit lauter positiven Integrationsrichtungen über den Bereich
\[-1 \leq \xi_1 \leq 1, \ldots -1 \leq \xi_\nu \leq 1\]
erstreckt, so giebt es immer mindestens ein System von ganzen Zahlen $x_1, \ldots x_n$, welche nicht sämmtlich Null sind und die Ungleichungen
\FA{36-1}\[\operatorname{abs} \xi_1 \leq \frac{2}{\sqrt[n]{J}}, \ldots \operatorname{abs} \xi_\nu \leq \frac{2}{\sqrt[n]{J}} \tag{1}\]
befriedigen.\par}

Das Ergebniss des Abschnitts \Go{\Here-18}{15.} schliesst den Satz in sich:

Ist $f$ irgend eine Function, die den Bedingungen \FR{36-A}{(A)}, \FR{36-B}{(B)}, \FR{36-C}{(C)} genügt, und wird eine positive Grösse $\delta$ beliebig angenommen, so kann man immer Functionen $\varphi$ finden, welche in der soeben erörterten Weise aus einer \emph{endlichen} Anzahl von linearen Formen entspringen (und welche ebenfalls jene Bedingungen \FR{36-A}{(A)}, \FR{36-B}{(B)}, \FR{36-C}{(C)} erfüllen), dergestalt, dass man für alle möglichen Werthsysteme von $x_1, \ldots x_n$ (vom Systeme $0, \ldots 0$ abgesehen):
\[1 \leq \frac{\varphi(x_1, \ldots x_n)}{f(x_1, \ldots x_n)} < 1 + \delta\]
hat. Dieser Satz ist deshalb besonders bemerkenswerth, weil er offenbar die Functionen $f$ vollständig charakterisirt; mit Rücksicht auf ihn liesse sich der allgemeine Satz des Abschnitts \Go{\Here-33}{30.} über die Functionen $f$ als eine Folge des soeben entwickelten specielleren Satzes über die Functionen $\varphi$ darstellen.

Von den Formenpaaren $\pm \xi_1, \ldots \pm \xi_\nu$, welche irgend eine Function $\varphi$, als das Maximum ihrer Werthe, liefern, sind umgekehrt aus dieser Function $\varphi$ nur diejenigen Paare mit Sicherheit zu erschliessen, \Pg{104}bei welchen es eintritt, dass sie für geeignete Werthe der Coordinaten gleich $\pm 1$ werden, während gleichzeitig alle \emph{anderen} von den Paaren dem absoluten Betrage nach $< 1$ ausfallen; und die durch diesen Umstand gekennzeichneten Formenpaare bestimmen schon für sich allein als das Maximum ihrer Werthe die Function $\varphi$ (vgl. namentlich \Go{\Here-22}{19.} und \Go{\Here-sub-34-II}{34. II.}). Es mögen nun alle jene $\nu$ Paare in diesem Sinne \emph{wesentlich} zur Festlegung von $\varphi$ sein. Die Sätze in \Go{\Here-35}{32.} und \Go{\Here-37}{34.} lehren dann, dass, wenn kein vom Systeme $0, \ldots 0$ verschiedenes ganzzahliges System $x_1, \ldots x_n$ existirt, für das man
\FA{36-2}\[\operatorname{abs} \xi_1 < \frac{2}{\sqrt[n]{J}}, \ldots \operatorname{abs} \xi_\nu < \frac{2}{\sqrt[n]{J}} \tag{2}\]
hat, damit insbesondere stets folgende Umstände verknüpft sind: Es muss die Anzahl $\nu \leq 2^n - 1$ sein; es muss solche ganzzahlige Systeme $x_1, \ldots x_n$ geben, für welche ein beliebiger der hier bezeichneten $\nu$ Beträge $= \frac{2}{\sqrt[n]{J}}$ und die $\nu - 1$ übrigen $< \frac{2}{\sqrt[n]{J}}$ sind; endlich muss unter den sämmtlichen, von $0, \ldots 0$ verschiedenen ganzzahligen Systemen $x_1, \ldots x_n$, welche den Ungleichungen \FR{36-1}{(1)} genügen und die sich zu Paaren mit dem Systeme $0, \ldots 0$ als Mittelpunkt ordnen, jedes von $0, \ldots 0$ verschiedene Restsystem modulo 2 bei mindestens einem Paare vertreten sein.

\setcounter{footnote}{0}\PaperStart{40}{37. Arithmetischer Satz über n lineare Formen mit n Variabeln}
\SecTitle{37.}{Arithmetischer Satz über $n$ lineare Formen mit $n$ Variabeln.}

Der einfachste Specialfall des Satzes in \Go{\Here-39}{36.} wird der sein, dass die Anzahl der dort betrachteten linearen Formen der Anzahl ihrer Variabeln gleich ist. Es seien $\xi_1, \ldots \xi_n$ $n$ lineare Formen in $x_1, \ldots x_n$ mit beliebigen reellen Coefficienten und mit einer von Null verschiedenen Determinante; dieselbe heisse $\Delta$. Der Bereich
\FA{37-1}\[-1 \leq \xi_1 \leq 1, \ldots -1 \leq \xi_n \leq 1 \tag{1}\]
hat dann nach \Go{\Here-30}{27.} in $x_1, \ldots x_n$ ein Volumen $= \frac{2^n}{\operatorname{abs} \Delta}$; und der Satz aus \Go{\Here-39}{36.} nimmt für $n$ Formen die Fassung an:

{\itshape In $n$ ganzen homogenen linearen Formen mit $n$ Variabeln, mit beliebigen reellen Coefficienten und einer von Null verschiedenen Determinante $\Delta$ kann man den Variabeln immer solche ganzzahlige Werthe, die nicht sämmtlich Null sind, geben, dass dabei alle Formen absolute Beträge $\leq \sqrt[n]{\operatorname{abs} \Delta}$ erlangen.\par}

\Pg{105}Danach wird man in $n$ linearen Formen mit einer Determinante $\pm 1$ den Variabeln immer solche ganzzahlige Werthe, die nicht sämmtlich Null sind, beilegen können, dass dabei die absoluten Beträge aller $n$ Formen $\leq 1$ werden; und diese Aussage enthält auch nicht weniger als die zuvor gemachte, denn es ergeben
\[\frac{\xi_1}{(\operatorname{abs} \Delta)^{\frac{1}{n}}}, \cdots \frac{\xi_n}{(\operatorname{abs} \Delta)^{\frac{1}{n}}},\]
wenn $\Delta$ die Determinante von $\xi_1, \ldots \xi_n$ ist, als Determinante $\frac{\Delta}{\operatorname{abs} \Delta} = \pm 1$. ---

Es seien schon $\xi_1, \ldots \xi_n$ selbst von einer Determinante $\pm 1$; es sind dann zwei Fälle denkbar: entweder giebt es auch solche, vom Systeme $0, \ldots 0$ verschiedene ganzzahlige Werthe $x_1, \ldots x_n$, wofür $\operatorname{abs} \xi_1, \ldots \operatorname{abs} \xi_n$ sämmtlich $< 1$ ausfallen, oder aber, so oft für ein von $0, \ldots 0$ verschiedenes ganzzahliges System $x_1, \ldots x_n$ die Beträge $\operatorname{abs} \xi_1, \ldots \operatorname{abs} \xi_n$ sämmtlich $\leq 1$ ausfallen, stellt sich jedesmal mindestens ein Betrag darunter $= 1$ heraus. Es ist evident, dass der zweite Fall immer eintreten muss, wenn eine lineare Substitution
\[x_h = l_{h1} y_1 + \cdots + l_{hn} y_n \qquad (h = 1, \ldots n)\]
mit ganzzahligen Coefficienten $l_{hk}$ und einer Determinante $= \pm 1$ vorhanden ist, durch deren Anwendung die Formen $\xi_1, \ldots \xi_n$, abgesehen von der Reihenfolge, Ausdrücke erlangen
\FA{37-2}\[y_1 + b_{12} y_2 + \cdots + b_{1n} y_n, \; y_2 + \cdots + b_{2n} y_n, \ldots y_n, \tag{2}\]
worin noch die Grössen $b_{hk}$ $(h < k)$ beliebig sein können; denn einem jeden von $0, \ldots 0$ verschiedenen ganzzahligen Systeme $x_1, \ldots x_n$ entspricht dann vermöge dieser Substitution ein ebensolches ganzzahliges System $y_1, \ldots y_n$; ist in letzterem Systeme dann $y_k$ die letzte, von Null verschiedene Zahl, so reducirt sich für dieses System der Werth der $k$\textsuperscript{ten} jener Formen auf $y_k$ und erlangt damit, indem $y_k$ eine ganze Zahl und von Null verschieden ist, nothwendig einen absoluten Betrag $\geq 1$. Kommt aber $n$ Formen $\xi_1, \ldots \xi_n$ mit einer Determinante $\pm 1$ nicht der soeben bezeichnete Charakter zu, so ist es immer möglich, sie durch ganzzahlige, von $0, \ldots 0$ verschiedene Werthe ihrer Variabeln sämmtlich gleichzeitig dem absoluten Betrage nach $< 1$ zu machen. Den Beweis dieses Satzes gedenke ich in Verbindung mit eingehenderen arithmetischen Untersuchungen über $n$ lineare Formen mit $n$ Variabeln, wie ich sie hier (in \Go{\Here-48}{45.}) nur für $n = 2$ durchführen werde, in einem besonderen Aufsatze zu geben, und ich beschränke mich an dieser Stelle hinsichtlich des hier berührten Grenzfalles, der \Pg{106}von grossem Interesse ist, auf wenige Bemerkungen, die allein im Späteren Anwendung finden werden.

Wenn $\xi_1, \ldots \xi_n$ eine Determinante $= \pm 1$ haben, ist das Volumen des Bereichs \FR{37-1}{(1)} gleich $2^n$, und finden sich deshalb in diesem Bereiche immer ausser dem Nullpunkte noch weitere ganzzahlige Systeme $x_1, \ldots x_n$, die sich dann zu Paaren entgegengesetzter Systeme (d. h. mit dem Nullpunkt als Mittelpunkt) ordnen. Die zuletzt aufgeworfene Frage ist nun die, unter welchen Umständen fallen gar keine von diesen Systemen in's \emph{Innere} des Parallelepipedum \FR{37-1}{(1)}, vielmehr alle auf dessen Begrenzung. Wenn solches zutrifft, hat man nach den Bemerkungen am Schlusse von \Go{\Here-39}{36.} gewiss mindestens ein Paar entgegengesetzter ganzzahliger Systeme $x_1, \ldots x_n$, wofür eine beliebig gewählte der Formen $\xi_1, \ldots \xi_n$ gleich $\pm 1$ wird und die übrigen sämmtlich Beträge $< 1$ erlangen, und müssen überhaupt auf der Begrenzung von \FR{37-1}{(1)} mindestens $2^n - 1$ verschiedene Paare entgegengesetzter ganzzahliger Systeme $x_1, \ldots x_n$ liegen; diese letzte Zahl ist, wenn $n > 1$ ist, immer $> n$.

Sollen z. B. für zwei Formen $\xi_1$, $\xi_2$ mit einer Determinante $\pm 1$ keine von $0, 0$ verschiedenen ganzzahligen Werthe der Variabeln $x_1$, $x_2$ möglich sein, für die man $\operatorname{abs} \xi_1 < 1$, $\operatorname{abs} \xi_2 < 1$ hat, so müssen mindestens \emph{drei} Paare entgegengesetzter ganzzahliger Systeme $x_1$, $x_2$ von den Beträgen $\operatorname{abs} \xi_1$, $\operatorname{abs} \xi_2$ den einen $= 1$, den anderen $\leq 1$ machen; zugleich kann es nach \Go{\Here-34}{31.} überhaupt nicht mehr als \emph{vier} Paare von Systemen $x_1$, $x_2$ mit dieser Wirkung geben.

Es gilt nun andererseits der Satz: Haben zwei Formen
\[\xi_1 = a_{11} x_1 + a_{12} x_2, \; \xi_2 = a_{21} x_1 + a_{22} x_2\]
eine von Null verschiedene Determinante, und enthält der Bereich
\FA{37-3}\[-1 < \xi_1 \leq 1\Sic{29}, \; -1 \leq \xi_2 \leq 1 \tag{3}\]
erstens kein ganzzahliges System $x_1$, $x_2$ ausser dem Systeme $0, 0$ im Inneren, und zweitens \emph{drei} oder \emph{vier} Paare entgegengesetzter ganzzahliger Systeme $x_1$, $x_2$ auf der Begrenzung, so ist die Determinante von $\xi_1$, $\xi_2$ nothwendig $\pm 1$, und tragen $\xi_1$, $\xi_2$ den bei \FR{37-2}{(2)} bezeichneten Charakter. Denn nach dem Satze am Anfange dieses Abschnitts ist wegen des ersteren Umstandes zunächst gewiss $\operatorname{abs} (a_{11} a_{22} - a_{12} a_{21}) \geq 1$. Es können ferner nicht für alle jene sechs oder acht Systeme $x_1$, $x_2$ in den vorausgesetzten Paaren immer sowohl $\xi_1$, wie $\xi_2$ von Null verschieden ausfallen, denn sonst würde man, indem die Anzahl dieser Systeme jedenfalls $> 4$ ist, unter ihnen sicher irgend zwei verschiedene Systeme $x_1'$, $x_2'$ und $x_1''$, $x_2''$ finden können, bei welchen $\xi_1$, $\xi_2$ beidemal dasselbe System von Vorzeichen lieferten, und würde dann \Pg{107}$x_1 = x_1'' - x_1'$, $x_2 = x_2'' - x_2$\Sic{30} ein von $0, 0$ verschiedenes System sein, wofür $\xi_1$, $\xi_2$ beide dem absoluten Betrage nach $< 1$ ausfielen. Also wird mindestens eine der Linien $\xi_1 = 0$ und $\xi_2 = 0$ die Begrenzung von \FR{37-3}{(3)} in ganzzahligen Systemen $x_1$, $x_2$ treffen müssen; so erweise sich etwa $\xi_1 = 1$, $\xi_2 = 0$ als ein ganzzahliges System $x_1 = l_{11}$, $x_2 = l_{21}$. Es kann dann ausser diesem und dem dazu entgegengesetzten Systeme $x_1$, $x_2$ kein weiteres ganzzahliges System $x_1$, $x_2$ geben, für das man $\xi_1 = \pm 1$, $\operatorname{abs} \xi_2 < 1$ hätte, weil sonst wieder ein von $0, 0$ verschiedenes ganzzahliges System $x_1$, $x_2$ im Inneren von \FR{37-3}{(3)} folgen würde, und danach müssen dann die noch übrigen vier oder sechs von jenen Systemen sich auf die Linien $\xi_2 = 1$ und $\xi_2 = -1$ vertheilen; es sei $x_1 = l_{12}$, $x_2 = l_{22}$ ein System unter ihnen auf der ersteren Linie. Durch die Substitution
\[x_1 = l_{11} y_1 + l_{12} y_2, \; x_2 = l_{21} y_1 + l_{22} y_2\]
transformiren sich jetzt $\xi_1$, $\xi_2$ in zwei Formen $y_1 + b_{12} y_2$, $y_2$, und dabei wird nach dem Multiplicationssatze der Determinanten
\[(a_{11} a_{22} - a_{12} a_{21}) \, (l_{11} l_{22} - l_{12} l_{21}) = 1\]
werden. Daraus folgt dann zunächst, dass $l_{11} l_{22} - l_{12} l_{21}$ von Null verschieden ist, und indem dieser Ausdruck als ganze Zahl dann einen absoluten Betrag $\geq 1$ hat und, wie oben bemerkt, auch
\[\operatorname{abs} (a_{11} a_{22} - a_{12} a_{21}) \geq 1\]
ist, weiter
\[a_{11} a_{22} - a_{12} a_{21} = \pm 1, \; l_{11} l_{22} - l_{12} l_{21} = \pm 1,\]
und gewinnen damit $\xi_1$, $\xi_2$ in der That den bei \FR{37-2}{(2)} besprochenen Charakter.

Die letzte Gleichung zeigt, dass $l_{11}$, $l_{21}$ keinen gemeinsamen Theiler haben; für $x_1 = l_{11}$, $x_2 = l_{21}$ war $\xi_1 = 1$, $\xi_2 = 0$, und es ergab sich ferner $\xi_2$ gleich $y_2 = \pm (- l_{21} x_1 + l_{11} x_2)$. Es ist nun schon ein vollständiges Kennzeichen für den Charakter, den $\xi_1$, $\xi_2$ hier tragen, dass sie eine Determinante $= \pm 1$ haben und es zwei ganze Zahlen $x_1 = l_{11}$, $x_2 = l_{21}$ ohne gemeinsamen Theiler giebt, welche $\xi_1$, $\xi_2$ abgesehen von der Ordnung gleich $\pm 1, 0$ machen. Denn existirte unter solchen Umständen noch ein von $0, 0$ verschiedenes ganzzahliges System $x_1 = l_{12}$, $x_2 = l_{22}$ im \emph{Inneren} von \FR{37-1}{(1)}, so würde, weil $l_{11}$, $l_{21}$ ohne gemeinsamen Theiler vorausgesetzt sind, $l_{11} l_{22} - l_{12} l_{21}$ jedenfalls von Null verschieden sein müssen, und eine entsprechende Anwendung des Multiplicationssatzes der Determinanten wie soeben würde dann zur Ungleichung
\[\operatorname{abs} (a_{11} a_{22} - a_{12} a_{21}) \, (l_{11} l_{22} - l_{12} l_{21}) < 1\]
\Pg{108}führen; diese aber wäre unmöglich, weil beide Factoren links absolute Beträge $\geq 1$ hätten.

Ebenso ist der für die Formen $\xi_1$, $\xi_2$ hier gefundene Charakter schon dadurch ganz bezeichnet, dass $\xi_1$, $\xi_2$ eine Determinante $= \pm 1$ haben und mindestens eine dieser Formen als Coefficienten von $x_1$, $x_2$ zwei ganze Zahlen ohne gemeinsamen Theiler hat. Denn sind etwa $a_{21}$, $a_{22}$ zwei ganze Zahlen ohne gemeinsamen Theiler, so hat man dann in $x_1 = a_{22}$, $x_2 = - a_{21}$ zwei ganze Zahlen ohne gemeinsamen Theiler, durch welche $\xi_1$, $\xi_2$ gleich $\pm 1, 0$ werden.

\setcounter{footnote}{0}\PaperStart{41}{38. Annäherung an reelle Grössen durch rationale Zahlen}
\SecTitle{38.}{Annäherung an reelle Grössen durch rationale Zahlen.}

\AtKey{\Here-sub-38-I}I. Es seien $a_1, \ldots a_{n-1}$ irgend $n - 1$ reelle Grössen und $t$ eine beliebige Grösse $\geq 1$, so giebt es nach dem Satze in \Go{\Here-40}{37.} und den weiteren Bemerkungen daselbst immer solche ganze Zahlen $x_1, \ldots x_{n-1}, x_n$, die nicht sämmtlich Null sind, und welche von den Ausdrücken
\FA{38-1}\[x_1 - a_1 x_n, \ldots x_{n-1} - a_{n-1} x_n, \; \frac{x_n}{t^n} \tag{1}\]
den $n - 1$ ersten durchweg absolute Beträge $< \frac{1}{t}$ und dem $n$\textsuperscript{ten} einen absoluten Betrag $\leq \frac{1}{t}$ verschaffen. Unter $n$ solchen Zahlen ist dann nothwendig $x_n$ von Null verschieden; denn $< \frac{1}{t}$ bedeutet nach Voraussetzung gewiss $< 1$, und würden daher für ein $x_n = 0$ die Beträge der $n - 1$ ersten Ausdrücke \FR{38-1}{(1)} nur dann sämmtlich $< \frac{1}{t}$ gerathen, wenn man dazu $x_1 = 0, \ldots x_{n-1} = 0$ hätte. Ferner können $n$ Zahlen $x_1, \ldots x_{n-1}, x_n$ der in Rede stehenden Art stets von einem für sie etwa vorhandenen gemeinsamen Theiler befreit und auch sämmtlich durch $-1$ dividirt werden, und die Quotienten werden noch dasselbe in Bezug auf die Formen \FR{38-1}{(1)} leisten. So gelangt man zum Satze:

\FA{38-A}{\itshape (A) Sind $a_1, \ldots a_{n-1}$ irgend $n - 1$ reelle Grössen und ist $t$ eine beliebige Grösse $\geq 1$, so giebt es immer mindestens ein System von ganzen Zahlen $x_1, \ldots x_{n-1}, x_n$ ohne gemeinsamen Theiler, für das man $0 < x_n \leq t^{n-1}$,
\[\operatorname{abs} \left( \frac{x_1}{x_n} - a_1 \right) < \frac{1}{x_n t}, \ldots \operatorname{abs} \left( \frac{x_{n-1}}{x_n} - a_{n-1} \right) < \frac{1}{x_n t}\]
hat.\par}

Aus diesen Ungleichungen schliesst man weiter: \Pg{109}
\[\operatorname{abs} \left( \frac{x_1}{x_n} - a_1 \right) < \frac{1}{x_n^{\frac{n}{n-1}}}, \ldots \operatorname{abs} \left( \frac{x_{n-1}}{x_n} - a_{n-1} \right) < \frac{1}{x_n^{\frac{n}{n-1}}}.\]
Die hierin liegende Annäherung kann man unter zwei Gesichtspunkten auffassen. Man hat hier zunächst den Satz: Sind $a_1, \ldots a_{n-1}$ irgend $n - 1$ reelle Grössen, so kann man immer ganze Zahlen $x_1, \ldots x_{n-1}, x_n$ ohne gemeinsamen Theiler und mit positivem $x_n$ finden, sodass die Beträge von $x_1 - a_1 x_n, \ldots x_{n-1} - a_{n-1} x_n$ sämmtlich beliebig klein und gleichzeitig kleiner als ein Ausdruck $\varrho_n x_n^{\frac{-1}{n-1}}$ werden, wobei $\varrho_n$ eine nur von $n$ abhängende Constante bedeutet. In solchem Umfange verdankt man diese Annäherung Herrn Hermite\footnote{Crelle's Journal Bd. 40, S. 266.}. Weiter hat sich ergeben: Für $\varrho_n$ ist dabei der Werth $1$ statthaft. Dieses Resultat wird eine Verschärfung in \Go{\Here-sub-38-II}{II}. erhalten durch den Nachweis, dass für $\varrho_n$ hier sogar $\frac{n-1}{n}$ gesetzt werden darf. Für $\varrho_2$ ist, wie Herr Hurwitz\footnote{Math. Annalen Bd. 39, S. 279.} aus der Theorie der \Example{45}Kettenbrüche abgeleitet hat, $\frac{1}{\sqrt{5}}$ der \emph{kleinste} zulässige Werth in der Aussage hier. Den Satz \FR{38-A}{(A)} hat Kronecker\footnote{Sitzungsberichte d. Akad. d. Wissensch. zu Berlin, 1884, S. 1073.}, jedoch nur für den Fall ganzzahliger Werthe von $t$, gegeben und mit Hülfe einer berühmten Dirichlet'schen Methode\footnote{Werke Bd. I, S. 636 (Verallgemeinerung eines Satzes aus der Lehre von den Kettenbrüchen etc.).} in folgender Art bewiesen:

Es sei $t$ eine positive \emph{ganze} Zahl, so zerfällt das Intervall $0 \leq \xi < 1$ in die $t$ Intervalle
\[0 \leq \xi < \frac{1}{t}, \; \frac{1}{t} \leq \xi < \frac{2}{t}, \ldots \frac{t-1}{t} \leq \xi < 1.\]
Ist nun $l$ irgend ein reeller Werth, so gehören zu $l$ jedesmal ganz bestimmte ganze Zahlen $l_1, \ldots l_{n-1}$, wofür die Differenzen
\FA{38-2}\[\xi_1 = l_1 - a_1 l, \ldots \xi_{n-1} = l_{n-1} - a_{n-1} l \tag{2}\]
$\geq 0$ und $< 1$ werden, und es sind im Ganzen $t^{n-1}$ Antworten auf die Frage denkbar, in welche von jenen $t$ Intervallen dabei diese einzelnen Differenzen $\xi_1, \ldots \xi_{n-1}$ der Reihe nach fallen. Werden nun für $l$ irgend $1 + t^{n-1}$ Werthe $l^{(0)}, l^{(0)} + 1, \ldots l^{(0)} + t^{n-1}$ verwandt, von denen jeder folgende um $1$ grösser als der vorangehende ist, so muss es, weil die Anzahl dieser Werthe grösser als $t^{n-1}$ ist, darunter mindestens zwei Werthe geben, für welche von den ihnen zugehörigen \Pg{110}Differenzen \FR{38-2}{(2)} immer je zwei mit demselben Index in das gleiche von jenen $t$ Intervallen fallen. Solche zwei unter diesen Werthen $l$ seien $l'$ und $l''$, und zwar sei $l' < l''$, und es seien $l_1', \ldots l_{n-1}'$; $l_1'', \ldots l_{n-1}''$ die dazu gehörigen Werthe von $l_1, \ldots l_{n-1}$, so wird man in
\[x_1 = l_1'' - l_1', \ldots x_{n-1} = l_{n-1}'' - l_{n-1}', \; x_n = l'' - l'\]
offenbar $n$ ganze Zahlen haben, welche die Ungleichungen des Satzes \FR{38-A}{(A)} erfüllen. Diese Methode liefert indess, wie bereits bemerkt, den Satz \FR{38-A}{(A)} nur für den Fall ganzzahliger Werthe von $t$.

\AtKey{\Here-sub-38-II}II. Wo das arithmetische Theorem über nirgends concave Körper mit Mittelpunkt eine Anwendung in einer speciellen Untersuchung zulässt, ist diese Anwendung gewöhnlich nicht bloss auf \emph{eine} Art möglich.

Es seien wieder $a_1, \ldots a_{n-1}$ irgend $n - 1$ reelle Grössen, und man betrachte jetzt diejenige Function $\varphi$, welche das Maximum unter den absoluten Beträgen der $2n - 2$ Formen
\FA{38-3}\[\begin{aligned}{}&x_1 - a_1 x_n + \frac{x_n}{T}, \ldots x_{n-1} - a_{n-1} x_n + \frac{x_n}{T}, \\ &x_1 - a_1 x_n - \frac{x_n}{T}, \ldots x_{n-1} - a_{n-1} x_n - \frac{x_n}{T} \end{aligned} \tag{3}\]
vorstellt; unter $T$ werde irgend eine positive Grösse verstanden. Setzt man zur Abkürzung
\[x_1 - a_1 x_n = u_1, \ldots x_{n-1} - a_{n-1} x_n = u_{n-1}, \; \frac{x_n}{T} = u_n,\]
so hat man als Körper $\varphi(x_1, \ldots x_{n-1}, x_n) \leq 1$ hier den durch
\FA{38-4}\[\operatorname{abs} u_1 + \operatorname{abs} u_n \leq 1, \ldots \operatorname{abs} u_{n-1} + \operatorname{abs} u_n < 1\Sic{31} \tag{4}\]
definirten Bereich. Dieser zerlegt sich in die $(n - 1)! \; 2^n$ \emph{Zellen} (vgl. \Go{\Here-12}{9.}) vom Ausdrucke:
\[0 \leq \vartheta_{h_1} u_{h_1} \leq \ldots \leq \vartheta_{h_{n-1}} u_{h_{n-1}} \leq \vartheta_{h_{n-1}} u_{h_{n-1}} + \vartheta_n u_n \leq 1,\]
dabei hat man für $h_1, \ldots h_{n-1}$ eine jede Permutation von $1, \ldots n - 1$ und für jede der Grössen $\vartheta_{h_1}, \ldots \vartheta_{h_{n-1}}, \vartheta_n$ entweder $1$ oder $-1$ einzuführen. Eine jede dieser Zellen hat nach \Go{\Here-31}{28.} in $x_1, \ldots x_{n-1}, x_n$ ein Volumen gleich $\frac{T}{n!}$, und so ergiebt sich das Volumen von $\varphi < 1$ gleich $\frac{2^n T}{n}$. Nach dem Satze in \Go{\Here-39}{36.} wird es nun immer ganze Zahlen $x_1, \ldots x_{n-1}, x_n$ geben, die, ohne sämmtlich Null zu sein, die Beträge aller Ausdrücke \FR{38-3}{(3)} $\leq \left( \frac{n}{T} \right)^{\frac{1}{n}}$ ausfallen lassen. Es werde $T > n$ vorausgesetzt, dann kann unter solchen Zahlen niemals $x_n = 0$ sein.

\Pg{111}Was nun das Zeichen $\leq$ in der Aussage hier anbelangt, so darf man es daselbst in den Fällen $n > 2$ durch das blosse Zeichen $<$ ersetzen, indem alsdann dem in \Go{\Here-sub-35-II}{35. II.} entwickelten Kriterium zufolge die unter den Körpern $\varphi \leq \text{const.}$ vorhandene \emph{Stufe} um den Nullpunkt (vgl. \Go{\Here-34}{31.}) sicher nicht ein Volumen $= 2^n$ hat. Denn der hier betrachtete Körper $\varphi \leq 1$ besitzt als seine \emph{wesentlichen Stützebenen} die $4n - 4$ Ebenen
\FA{38-5}\[\pm u_1 \pm u_n = 1, \ldots \pm u_{n-1} \pm u_n = 1. \tag{5}\]
Bei der Bestimmung der Wand dieses Körpers in der Ebene $u_{n-1} + u_n = 1$ beispielsweise ist dann die Ebene $u_{n-1} - u_n = 1$ wesentlich, die Ebene $- u_{n-1} + u_n = 1$ aber, wenn $n - 1 > 1$ ist, nicht wesentlich, indem diese Ebene mit jener Wand nur einen einzigen Punkt gemein hat, wie aus den Ungleichungen \FR{38-4}{(4)} einleuchtet; und unter den übrigen Gleichungen \FR{38-5}{(5)} giebt es keine, wie sie nunmehr nach \Go{\Here-sub-35-II}{35. II.} bei Eintreten des fraglichen Grenzfalles darunter vorhanden sein müsste, deren linke Seite eine lineare Combination von $u_{n-1} + u_n$ und $u_{n-1} - u_n$ mit einem von Null verschiedenen Coefficienten der zweiten Form wäre.

Im Falle $n - 1 = 1$ hingegen entspringt die hier betrachtete Function $\varphi$ aus zwei Formen $u_1$, $u_2$, ist identisch mit $\operatorname{abs} u_1 + \operatorname{abs} u_2$ und kann unter besonderen Umständen zwar $=$, aber nicht $< \left(\frac{2}{T}\right)^{\frac{1}{2}}$ für ganzzahlige, von $0, 0$ verschiedene Systeme $x_1$, $x_2$ werden. Diese Umstände sind nach \Go{\Here-40}{37.}, dass es vier ganze Zahlen $l_{11}$, $l_{21}$; $l_{12}$, $l_{22}$ giebt, welche die Bedingungen
\FA{38-6}\[l_{11} l_{22} - l_{12} l_{21} = \pm 1, \tag{6}\]
\FA{38-7}\[\left(\frac{T}{2}\right)^{\frac{1}{2}} \operatorname{abs} (l_{11} - a_1 l_{21}) = \left(\frac{T}{2}\right)^{\frac{1}{2}} \frac{l_{21}}{T} = \frac{1}{2}, \tag{7}\]
\FA{38-8}\[l_{22} \geq 0, \left(\frac{T}{2}\right)^{\frac{1}{2}} \operatorname{abs} (l_{12} - a_1 l_{22}) + \left(\frac{T}{2}\right)^{\frac{1}{2}} \frac{l_{22}}{T} = 1 \tag{8}\]
erfüllen. Sollte sich dabei
\[\left(\frac{T}{2}\right)^{\frac{1}{2}} \operatorname{abs} (l_{12} - a_1 l_{22}) = \left(\frac{T}{2}\right)^{\frac{1}{2}} \frac{l_{22}}{T}\]
herausstellen, so würde aus \FR{38-8}{(8)} $l_{22} = \left(\frac{T}{2}\right)^{\frac{1}{2}}$, mit Rücksicht auf \FR{38-7}{(7)} also $l_{22} = l_{21}$, aus \FR{38-6}{(6)} sodann $l_{21} = 1$, aus \FR{38-7}{(7)} endlich $T = 2$, $a_1 = l_{11} \mp \frac{1}{2}$ folgen. Die oben gemachte Voraussetzung $T > n$ schliesst mithin auch \Pg{112}diesen Umstand aus, erfordert also eine Ungleichheit der zwei Terme auf der linken Seite der Gleichung in \FR{38-8}{(8)}. Indem nun $T > 2$ noch $l_{22} > 0$ zur Folge hat, erhält man dann aus \FR{38-8}{(8)} mit Hülfe des Satzes, dass das geometrische Mittel zweier ungleicher, nicht negativer Grössen immer kleiner als ihr arithmetisches Mittel ist,
\FA{38-9}\[\operatorname{abs} \left(\frac{l_{12}}{l_{22}} - a_1\right) < \frac{1}{2 l_{22}^2}. \tag{9}\]

Sieht man von dem hier berührten Grenzfalle zunächst ab, so giebt es also, $T > n$ vorausgesetzt, immer $n$ ganze Zahlen $x_1, \ldots x_{n-1}, x_n$, unter welchen $x_n$ von Null verschieden ist und welche die $n - 1$ Ungleichungen
\FA{38-10}\[\operatorname{abs} (x_h - a_h x_n) + \frac{\operatorname{abs} x_n}{T} < \left(\frac{n}{T}\right)^{\frac{1}{n}} \qquad (h = 1, \ldots n - 1) \tag{10}\]
befriedigen. Es kann dabei $x_n$ positiv und es können diese Zahlen ohne gemeinsamen Theiler angenommen werden. Nun hat man, weil das geometrische Mittel von $n$ absoluten Beträgen niemals grösser als ihr arithmetisches Mittel ist\footnote{Ein Beweis dieses Hülfssatzes wird sich in \Go{\Here-sub-40-II}{40. II.} darbieten.}:
\[\left(\operatorname{abs} (x_h - a_h x_n)^{n-1} \frac{(n - 1) \operatorname{abs} x_n}{T}\right)^{\frac{1}{n}} \leq \frac{(n - 1) \operatorname{abs} (x_h - a_h x_n) + (n - 1) \frac{\operatorname{abs} x_n}{T}}{n},\]
und daraus ergiebt sich mit Benutzung von \FR{38-10}{(10)} und indem man noch beachtet, dass zufolge von \FR{38-10}{(10)} mit wachsendem $T$ die Ausdrücke $\operatorname{abs} \left(\frac{x_h}{x_n} - a_h\right)$ unter jede positive Grösse sinken, der Satz:

\FA{38-B}{\itshape (B) Sind $a_1, \ldots a_{n-1}$ irgend $n - 1$ reelle Grössen, so kann man immer ganze Zahlen $x_1, \ldots x_{n-1}, x_n$ finden, welche ohne gemeinsamen Theiler sind, unter welchen $x_n$ positiv ist, und für welche die Beträge
\[\operatorname{abs} \left(\frac{x_1}{x_n} - a_1\right), \ldots \operatorname{abs} \left(\frac{x_{n-1}}{x_n} - a_{n-1}\right)\]
sämmtlich unter einer beliebig angenommenen positiven Grösse liegen und gleichzeitig sämmtlich
\[< \frac{n - 1}{n x_n^{\frac{n}{n-1}}}\]
sind.\par}

Wie Gleichung \FR{38-9}{(9)} sehen lässt, besteht für diesen Satz kein Ausnahmefall.

\setcounter{footnote}{0}\PaperStart{42}{39. Lineare Formen mit complexen Coefficienten}
\SecTitle{\Pg{113}39.}{Lineare Formen mit complexen Coefficienten.}

Es seien $v_1, \ldots v_n$ $n$ lineare Formen mit den Variabeln $x_1, \ldots x_n$ und einer von Null verschiedenen Determinante $\Delta$. Diese Formen sollen bestehen aus $r$ Formen $\xi_1, \ldots \xi_r$ mit reellen Coefficienten und aus $s$ Paaren von Formen
\[\frac{\eta_1 + i\zeta_1}{\sqrt{2}}, \frac{\eta_1 - i\zeta_1}{\sqrt{2}}; \ldots \frac{\eta_s + i\zeta_s}{\sqrt{2}}, \frac{\eta_s - i\zeta_s}{\sqrt{2}} \qquad (i = \sqrt{-1})\]
mit conjugirt imaginären Coefficienten, sodass $r + 2s = n$ ist und $\xi_1, \ldots \eta_s, \zeta_s$ als $n$ lineare Formen mit \emph{reellen} Coefficienten (und mit demselben absoluten Betrag der Determinante wie $v_1, \ldots v_n$) erscheinen. Um nicht auf den schon in \Go{\Here-40}{37.} behandelten Fall zurückzukommen, werde angenommen, dass unter den Formen $v_1, \ldots v_n$ mindestens ein Paar mit imaginären Coefficienten wirklich da sei, also $s > 0$ ist; dagegen soll $r$ auch $= 0$ sein dürfen, so dass vielleicht keine Form mit reellen Coefficienten darunter da ist. Indem man für jede Form $v_h$ bei beliebigen Werthen $x_1, \ldots x_n$ und $y_1, \ldots y_n$ immer
\[\operatorname{abs} v_h (x_1 + y_1, \ldots x_n + y_n) \leq \operatorname{abs} v_h (x_1, \ldots x_n) + \operatorname{abs} v_h (y_1, \ldots y_n)\]
hat, erkennt man, dass das Maximum unter den absoluten Beträgen der $n$ Formen $v_h (x_1, \ldots x_n)$ $(h = 1, \ldots n)$ wieder eine den Bedingungen \FR{36-A}{(A)}, \FR{36-B}{(B)}, \FR{36-C}{(C)} in \Go{\Here-39}{36.} genügende Function $f(x_1, \ldots x_n)$ vorstellt. Der Bereich $f \leq 1$ ist für sie durch
\[\operatorname{abs} v_1 \leq 1, \ldots \operatorname{abs} v_n \leq 1,\]
d. i. durch
\FA{39-1}\[\begin{gathered} -1 \leq \xi_1 \leq 1, \ldots -1 \leq \xi_r \leq 1, \\ \frac{\eta_1^2 + \zeta_1^2}{2} \leq 1, \ldots \frac{\eta_s^2 + \zeta_s^2}{2} \leq 1 \end{gathered} \tag{1}\]
definirt und hat in $\xi_1, \ldots \eta_s, \zeta_s$ ein Volumen $= 2^r (2\pi)^s$ und in $x_1, \ldots x_n$ infolgedessen nach \Go{\Here-31}{28.} ein Volumen $= \frac{2^r (2\pi)^s}{\operatorname{abs} \Delta}$. Ferner wird die Begrenzung dieses Bereichs, wenn $s > 0$ ist, nicht von einer \emph{endlichen} Anzahl von Stützebenen vollständig aufgenommen, sodass hier ausser dem Satze in \Go{\Here-33}{30.} noch der Zusatz aus \Go{\Here-37}{34.} zur Anwendung kommen wird. Denn es sei $\eta, \zeta$ eines der Paare $\eta_1, \zeta_1, \ldots \eta_s, \zeta_s$, die dann ja mindestens in der Anzahl 1 vertreten sind. Sollte nun der Bereich \FR{39-1}{(1)} durch eine \emph{endliche} Anzahl von Ungleichungen
\[d_1 x_1 + \cdots + d_n x_n + d \geq 0\]
\Pg{114}mit reellen $d_1, \ldots d_n, d$ definirt werden können, so würde daraus, wenn statt $x_1, \ldots x_n$ als neue Variabeln die Formen $\xi_1, \ldots \eta_s, \zeta_s$ eingeführt und hernach alle von diesen neuen Variabeln bis auf $\eta, \zeta$ gleich Null gesetzt würden, eine entsprechende Definition für den Bereich
\[\frac{\eta^2 + \zeta^2}{2} \leq 1\]
in $\eta, \zeta$ hervorgehen; solches aber ist nicht möglich, weil die Begrenzung dieses Bereichs in $\eta, \zeta$ überall convex ist. Aus \Go{\Here-33}{30.} und \Go{\Here-37}{34.} entnimmt man nunmehr:

{\itshape Stellen $v_1, \ldots v_n$ $n$ lineare Formen in $x_1, \ldots x_n$ mit einer von Null verschiedenen Determinante $\Delta$ vor, und bestehen diese Formen aus $s$ Paaren mit conjugirt imaginären Coefficienten, wobei $s > 0$ ist, und, wenn $2s < n$ ist, im Uebrigen aus Formen mit reellen Coefficienten, so giebt es immer ganze Zahlen $x_1, \ldots x_n$, die nicht sämmtlich Null sind und für welche die absoluten Beträge von $v_1, \ldots v_n$ sämmtlich $< \left(\frac{2}{\pi}\right)^{\frac{s}{n}} \operatorname{abs} \Delta^{\frac{1}{n}}$ ausfallen.\par}

Es seien $b_h + ic_h$ $(h = 1, \ldots m - 1)$ irgend $m - 1$ complexe Grössen und $t$ eine beliebige reelle positive Grösse, so wird es danach z. B. immer $2m$ ganze Zahlen $y_h, z_h$ $(h = 1, \ldots m - 1, m)$ geben, die nicht sämmtlich Null sind und für welche die Beträge von
\[y_h + iz_h - (b_h + ic_h)(y_m + iz_m), (h = 1, \ldots m - 1), \frac{y_m + iz_m}{t^m}\]
sämmtlich $< \frac{2}{\sqrt{\pi}} \frac{1}{t}$ sind.

Das Analogon zum Satze \FR{38-B}{(B)} in \Go{\Here-41}{38.} erhält man durch Betrachtung des Bereichs
\[\operatorname{abs} \left(y_h + iz_h - (b_h + ic_h)(y_m + iz_m)\right) + \frac{\operatorname{abs}(y_m + iz_m)}{T} \leq 1 \qquad (h = 1, \ldots m - 1),\]
unter $T$ einen positiven Parameter verstanden. Dieser Bereich ist ein nirgends concaver Körper in $y_1, \ldots z_m$ mit dem Nullpunkt als Mittelpunkt, und zudem wird seine Begrenzung nicht von einer endlichen Anzahl von Stützebenen aufgenommen. Das Volumen dieses Bereichs in $y_1, \ldots z_m$ findet man gleich
\[\int\limits_0^1 \left(\pi (1 - x)^2\right)^{m-1} 2\pi Tx\, Tdx = \frac{\pi^m T^2}{m(2m - 1)};\]
dieselben Hülfsmittel wie in \Go{\Here-sub-38-II}{38. II} führen dann zu dem Satze:

Sind $b_h + ic_h$ $(h = 1, \ldots m - 1)$ irgend $m - 1$ complexe Grössen, \Pg{115}so ist man immer im Stande, $m$ complexe ganze Zahlen $y_h + iz_h$ $(h = 1, \ldots m - 1, m)$ zu finden, unter welchen $y_m + iz_m$ von Null verschieden ist und für welche die Beträge
\[\operatorname{abs}\left(\frac{y_h + iz_h}{y_m + iz_m} - b_h - ic_h\right) \qquad (h = 1, \ldots m - 1)\]
sämmtlich unter einer beliebig angenommenen positiven Grösse liegen und gleichzeitig sämmtlich
\[< \frac{m - 1}{m} \frac{2}{\sqrt{\pi}} \left(\frac{2m - 1}{m} \frac{4}{\pi}\right)^{\frac{1}{2m - 2}} \frac{1}{\operatorname{abs}(y_m + iz_m)^{\frac{m}{m - 1}}}\]
sind.

\setcounter{footnote}{0}\PaperStart{43}{40. Summen von Potenzen linearer Formen}
\SecTitle{40.}{Summen von Potenzen linearer Formen.}

Es seien $v_1, \ldots v_n$ $n$ lineare Formen in $x_1, \ldots x_n$ mit einer von Null verschiedenen Determinante $\Delta$, und sie sollen bestehen aus $r$ Formen mit reellen Coefficienten und aus $s$ Paaren von Formen mit conjugirt imaginären Coefficienten, so dass $r + 2s = n$ ist; dabei soll auch $r$ oder $s$ gleich Null sein dürfen. Es wird $\Delta = \pm i^s \operatorname{abs} \Delta$ sein.

\AtKey{\Here-sub-40-I}I. Nun sei $p$ eine beliebige reelle Grösse, \emph{sie braucht keine ganze Zahl zu sein;} und es werde
\[\left(\frac{(\operatorname{abs} v_1)^p + \cdots + (\operatorname{abs} v_n)^p}{n}\right)^{\frac{1}{p}} = f(x_1, \ldots x_n)\]
gesetzt, wobei unter den $p$\textsuperscript{ten} Potenzen und sodann unter der $\frac{1}{p}$\textsuperscript{ten} Potenz immer deren reelle und nicht negative Werthe verstanden werden sollen. \emph{Es stellt dann $f = 1$, solange $p \geq 1$ ist, eine nirgends concave Fläche mit dem Nullpunkt als Mittelpunkt vor,} und ist diese Fläche, wenn $p > 1$ ist, zudem überall convex.

Dass diese Function $f$ den Bedingungen \FR{36-A}{(A)} und \FR{36-C}{(C)} in \Go{\Here-39}{36.} genügt, liegt auf der Hand. Es besteht nun ferner bei beliebigen reellen Werthen $a_1, \ldots a_n$; $b_1, \ldots b_n$ für ein $p \geq 1$ immer die Ungleichung
\FA{40-1}\[f(a_1 + b_1, \ldots a_n + b_n) \leq f(a_1, \ldots a_n) + f(b_1, \ldots b_n), \tag{1}\]
und tritt darin im Falle eines $p > 1$ das Gleichheitszeichen nur dann ein, wenn entweder $b_1, \ldots b_n$ sämmtlich Null sind oder aber Beziehungen
\FA{40-2}\[a_1 = (\tau - 1)b_1, \ldots a_n = (\tau - 1)b_n, \qquad \tau - 1 \geq 0 \tag{2}\]
gelten. Denn bezeichnet man die absoluten Beträge von $v_1, \ldots v_n$ für $x_1 = a_1, \ldots x_n = a_n$ mit $\alpha_1, \ldots \alpha_n$ und für $x_1 = b_1, \ldots x_n = b_n$ \Pg{116}mit $\beta_1, \ldots \beta_n$, so fallen die entsprechenden Beträge für das System $x_1 = a_1 + b_1, \ldots x_n = a_n + b_n$ beziehlich $\leq \alpha_1 + \beta_1, \ldots \leq \alpha_n + \beta_n$ aus, und es treten hier nur dann sämmtliche $n$ Gleichheitszeichen ein und sind zweitens zu gleicher Zeit entweder $\beta_1, \ldots \beta_n$ sämmtlich Null oder haben Beziehungen
\FA{40-3}\[\alpha_1 + \beta_1 = \tau\beta_1, \ldots \alpha_n + \beta_n = \tau\beta_n, \qquad \tau \geq 1 \tag{3}\]
statt, wenn entweder $b_1, \ldots b_n$ sämmtlich Null sind oder aber die Beziehungen \FR{40-2}{(2)} statthaben. Daraus ersieht man nun, dass die soeben bei \FR{40-1}{(1)} gemachte Behauptung und damit auch die Behauptungen über die Fläche $f = 1$ vollständig erwiesen sein werden, sowie man nur zeigt, dass man für ein $p > 1$ und bei beliebigen $2n$ Grössen $\alpha_1, \ldots \alpha_n$; $\beta_1, \ldots \beta_n$, die $\geq 0$ sind, immer
\FA{40-4}\[\begin{aligned} n^{\frac{1}{p}} \psi = {} & \left(\alpha_1^p + \cdots + \alpha_n^p\right)^{\frac{1}{p}} + \left(\beta_1^p + \cdots + \beta_n^p\right)^{\frac{1}{p}} \\ & - \left((\alpha_1 + \beta_1)^p + \cdots + (\alpha_n + \beta_n)^p\right)^{\frac{1}{p}} \geq 0 \end{aligned} \tag{4}\]
hat und der hier definirte Ausdruck $\psi$ nur dann gleich $0$ ist, wenn entweder $\beta_1, \ldots \beta_n$ sämmtlich Null sind oder aber die Bedingungen bei \FR{40-3}{(3)} statthaben. Im Falle $p = 1$ ist dieser Ausdruck $\psi$ offenbar identisch $= 0$.

Es sei also jetzt $p > 1$. Es mögen $\alpha_1, \ldots \alpha_n$ festgehalten werden, und $\varepsilon$ sei irgend eine positive Grösse; die Function $\psi = \psi(\beta_1, \ldots \beta_n)$ ist dann im Bereiche
\FA{40-5}\[0 \leq \beta_1 \leq \varepsilon, \ldots 0 \leq \beta_n \leq \varepsilon \tag{5}\]
in jedem Punkte stetig. Also muss es nach \Go{\Here-25}{22.} in diesem Bereiche mindestens ein solches System $\beta_1, \ldots \beta_n$ geben, wofür die Function $\psi$ gleich der grössten unteren Grenze ihrer sämmtlichen Werthe in diesem Bereiche wird. Ein derartiges System $\beta_1, \ldots \beta_n$ muss dann durchaus so beschaffen sein, dass in ihm entweder $\beta_1, \ldots \beta_n$ sämmtlich Null oder aber die Bedingungen bei \FR{40-3}{(3)} erfüllt, also $\alpha_1 + \beta_1, \ldots \alpha_n + \beta_n$ proportional mit $\beta_1, \ldots \beta_n$ sind. Denn hat der erste Fall nicht statt, so ist von den Grössen $\beta_1, \ldots \beta_n$ mindestens eine positiv; es sind dann
\[\left(\beta_1^p + \cdots + \beta_n^p\right)^{\frac{1}{p}} = \Eta, \quad \left((\alpha_1 + \beta_1)^p + \cdots + (\alpha_n + \beta_n)^p\right)^{\frac{1}{p}} = \Zeta\]
ebenfalls $> 0$ und hat man, so oft ein $\beta_k > 0$ ist:
\[n^{\frac{1}{p}} \frac{\partial \psi}{\partial \beta_k} = \left(\frac{\beta_k}{\Eta}\right)^{p - 1} - \left(\frac{\alpha_k + \beta_k}{\Zeta}\right)^{p - 1}\]
Sind nun auch nicht $\alpha_1 + \beta_1, \ldots \alpha_n + \beta_n$ proportional mit $\beta_1, \ldots \beta_n$, so bestehen, wenn man \Pg{117}
\[\frac{\beta_h}{\Eta} = \gamma_h, \quad \frac{\alpha_h + \beta_h}{\Zeta} = \delta_h \qquad (h = 1, \ldots n)\]
setzt, jedenfalls nicht sämmtliche $n$ Gleichungen
\[\gamma_1 = \delta_1, \ldots \gamma_n = \delta_n.\]
Indem man nun
\[\left(\gamma_1^p + \cdots + \gamma_n^p\right)^{\frac{1}{p}} = 1 = \left(\delta_1^p + \cdots + \delta_n^p\right)^{\frac{1}{p}}\]
findet und, so oft ein $\beta_h = 0$ ist, immer
\[0 = \gamma_h \leq \delta_h\]
hat, muss dann also mindestens ein Index $k$ vorhanden sein, für welchen man sowohl $\beta_k > 0$ wie $\gamma_k > \delta_k$ und damit, indem $p > 1$ vorausgesetzt ist, weiter
\[\frac{\partial \psi}{\partial \beta_k} > 0\]
hat; und dann würde durch eine geeignete Verringerung der betreffenden Grösse $\beta_k$ sich ein neues System im Bereiche \FR{40-5}{(5)} mit kleinerem Werthe von $\psi$ erzielen lassen. Danach kann das Minimum von $\psi$ im Bereiche \FR{40-5}{(5)} sicher nur eintreten, wenn entweder $\beta_1, \ldots \beta_n$ sämmtlich Null oder überhaupt $\alpha_1 + \beta_1, \ldots \alpha_n + \beta_n$ mit $\beta_1, \ldots \beta_n$ proportional sind; dann aber hat $\psi$ stets den Werth Null. Nunmehr muss für jedes System $\beta_1, \ldots \beta_n$, das nicht diesen Bedingungen entspricht, immer $\psi > 0$ sein, indem sich stets ein Bereich \FR{40-5}{(5)}, der das betreffende System enthält, angeben lässt\footnote{Es convergirt $\left(\frac{\alpha_1^p + \cdots + \alpha_n^p}{n}\right)^{\frac{1}{p}}$ für ein nach Null abnehmendes positives $p$ gegen $\sqrt[n]{\alpha_1 \cdots \alpha_n}$; aus den Relationen im Texte entnimmt man mit Rücksicht darauf auch den später zu verwendenden Satz: Sind $\alpha_1, \ldots \alpha_n$; $\beta_1, \ldots \beta_n$ positive Grössen, so ist stets $\sqrt[n]{\alpha_1 \cdots \alpha_n} + \sqrt[n]{\beta_1 \cdots \beta_n} \leq \sqrt[n]{(\alpha_1 + \beta_1) \cdots (\alpha_n + \beta_n)}$ und tritt hier das Gleichheitszeichen nur ein, wenn $\alpha_1, \ldots \alpha_n$ proportional mit $\beta_1, \ldots \beta_n$ sind.}.

Bezüglich der Function $f$ im Falle $p = 1$ ergiebt ferner dieselbe Ueberlegung wie in \Go{\Here-42}{39.}, dass, wenn die Formen $v_1, \ldots v_n$ nicht sämmtlich reell sind, also $s > 0$ ist, die Fläche $f = 1$ jedenfalls nicht in einer \emph{endlichen} Anzahl ihrer Stützebenen ganz enthalten sein kann.

Wenn man weiter $p = 1$ hat und auch $s = 0$, also die Formen $v_1, \ldots v_n$ sämmtlich reell sind, dabei jedoch $n > 2$ ist, findet sich für die unter den Körpern $f \leq \text{const.}$ vorhandene Stufe um den Nullpunkt nicht das Kriterium aus \Go{\Here-sub-35-II}{35. II} erfüllt. Denn es besitzt, wenn $p = 1$, $s = 0$ ist, von diesen Körpern z. B. der Körper $f \leq \frac{1}{n}$ als für ihn wesentliche Stützebenen die $2^n$ Ebenen \Pg{118}
\FA{40-6}\[\pm v_1 \pm \cdots \pm v_n = 1; \tag{6}\]
für jedes der $n$ Zeichen $\pm$ hat hier unabhängig von den anderen sowohl $+$ wie $-$ einzutreten. Zur Bestimmung der Wand dieses Körpers etwa in der Ebene
\FA{40-7}\[v_1 + \cdots + v_{n-1} + v_n = 1 \tag{7}\]
ist dann die Ebene
\FA{40-8}\[v_1 + \cdots + v_{n-1} - v_n = 1 \tag{8}\]
wesentlich, aber, wenn $n - 1 > 1$ ist, die Ebene
\[- v_1 - \cdots - v_{n-1} + v_n = 1\]
nicht wesentlich, indem diese mit jener Wand, wie leicht zu sehen ist, nur einen einzigen Punkt gemein hat; und unter den übrigen Ebenen \FR{40-6}{(6)} findet sich keine, deren linke Seite eine lineare Combination der linken Seiten von \FR{40-7}{(7)} und \FR{40-8}{(8)} mit einem von Null verschiedenen Coefficienten des Ausdrucks in \FR{40-8}{(8)} wäre.

\AtKey{\Here-sub-40-II}II. Die hier betrachtete Function $f$ zeigt noch einen bemerkenswerthen Charakter, wenn man in ihr $p$ variabel sein lässt. Man halte ein, von $0, \ldots 0$ verschiedenes System $x_1, \ldots x_n$ fest; es sei für dasselbe $\operatorname{abs} v_h = \alpha_h$ $(h = 1, \ldots n)$; man findet dann
\FA{40-9}\[\begin{aligned} - \frac{dlf}{d\frac{1}{p}} & = - l\left(\frac{\alpha_1^p + \cdots + \alpha_n^p}{n}\right) + \frac{\alpha_1^p l\alpha_1^p + \cdots + \alpha_n^p l\alpha_n^p}{\alpha_1^p + \cdots + \alpha_n^p} \\ & = l\left(n\sigma_1^{\sigma_1} \cdots \sigma_n^{\sigma_n}\right), \end{aligned} \tag{9}\]
wenn man
\[\frac{\alpha_h^p}{\alpha_1^p + \cdots + \alpha_n^p} = \sigma_h \qquad (h = 1, \ldots n)\]
setzt; dabei wird
\FA{40-10}\[\sigma_1 \geq 0, \ldots \sigma_n \geq 0, \quad \sigma_1 + \cdots + \sigma_n = 1; \tag{10}\]
man muss hier ferner, sowie mindestens eine der Grössen $\alpha_h = 0$ ist, sich auf Werthe $p > 0$ beschränken und hat für jede Grösse $\alpha_h = 0$ immer $\sigma_h^{\sigma_h}$ in \FR{40-9}{(9)} durch $1$ zu ersetzen. Die hier auftretende Function $\sigma_1^{\sigma_1} \ldots \sigma_n^{\sigma_n}$ nun ist, wenn man für ein $\sigma_h = 0$ in ihr unter $\sigma_h^{\sigma_h}$ immer $1$ versteht, im ganzen Bereiche $0 \leq \sigma_1 \leq 1, \ldots 0 \leq \sigma_n \leq 1$ und also auch gewiss in \FR{40-10}{(10)} für jedes System $\sigma_1, \ldots \sigma_n$ stetig, und muss es deshalb nach \Go{\Here-25}{22.} in \FR{40-10}{(10)} mindestens ein System $\sigma_1, \ldots \sigma_n$ geben, wofür diese Function möglichst klein für den Bereich \FR{40-10}{(10)} ausfällt. Es kann dies nur das eine System $\sigma_1 = \cdots = \sigma_n = \frac{1}{n}$ sein, wofür diese Function $= \frac{1}{n}$ wird. Denn offenbar trifft solches für $n = 1$ zu, und ist dieser Umstand bereits bis zu einem gewissen Werthe von $n$ ausschliesslich \Pg{119}erwiesen, so erkennt man für diesen Werth $n$ zunächst, dass jedes solche System in \FR{40-10}{(10)}, für das $n - m$ von den Grössen $\sigma_1, \ldots \sigma_n$ Null sind und $n - m > 0$ ist, die Function $\sigma_1^{\sigma_1} \ldots \sigma_n^{\sigma_n} \geq \frac{1}{m}$, also $> \frac{1}{n}$ macht und somit sicher nicht das Minimum dieser Function in \FR{40-10}{(10)} ergiebt. Hat man sodann ein System in \FR{40-10}{(10)}, für das keine von den Grössen $\sigma_1, \ldots \sigma_n$ Null ist, so findet man als vollständiges Differential der betrachteten Function für dieses System
\[\sigma_1^{\sigma_1} \ldots \sigma_n^{\sigma_n} ((1 + l\sigma_1) d\sigma_1 + \cdots + (1 + l\sigma_n) d\sigma_n),\]
und wird es hiernach, sowie nicht $\sigma_1 = \cdots = \sigma_n$ ist, immer möglich sein, $d\sigma_1, \ldots d\sigma_n$ so zu wählen, dass dafür $d\sigma_1 + \cdots + d\sigma_n = 0$, das vorstehende Differential aber $< 0$ ausfällt, und auf solche Weise zu einem neuen Systeme in \FR{40-10}{(10)} mit noch kleinerem Werthe von $\sigma_1^{\sigma_1} \ldots \sigma_n^{\sigma_n}$ fortzuschreiten. Danach muss in der That für jedes System in \FR{40-10}{(10)} ausser $\sigma_1 = \cdots = \sigma_n = \frac{1}{n}$ immer $n \sigma_1^{\sigma_1} \ldots \sigma_n^{\sigma_n} > 1$ sein.

Wenn man $\alpha_1 = \cdots = \alpha_n$ hat, wird die Function $f$ von $p$ unabhängig; in jedem anderen Falle ist auch nicht $\sigma_1 = \cdots = \sigma_n$, und erhält man daher nach dem soeben Bewiesenen immer $- \frac{dlf}{d\frac{1}{p}} > 0$, nimmt also $f$ mit zunehmendem $p$ beständig zu, entweder für alle Werthe von $p$ oder, wenn von den Grössen $\alpha_1, \ldots \alpha_n$ mindestens eine gleich Null ist, doch gewiss für alle Werthe $p > 0$\footnote{Für die Werthe $p$, für welche $p$ oder $\frac{1}{p}$ eine positive ganze Zahl vorstellt, ist dieser Satz auf einem anderen Wege von Schlömilch (Zeitschrift für Math. und Physik, Bd. 3. S. 301) abgeleitet worden.}.

Sowie nun für einen Werth $p > 0$ die Ungleichung
\[\left(\frac{(\operatorname{abs} v_1)^p + \cdots + (\operatorname{abs} v_n)^p}{n}\right)^{\frac{1}{p}} \leq 1\]
besteht, wird diese Ungleichung daher umsomehr auch für alle kleineren positiven Werthe $p$ gelten. Durch diese Ungleichung wird, für ein festes $p > 0$, jedesmal ein Strahlenkörper vom Nullpunkte aus (s. \Go{\Here-27}{24.}) definirt; dieser Körper heisse $K_p$ und sein Volumen $J_p$; jeder Körper $K_p$ enthält dann jeden zweiten solchen Körper mit grösserem Werthe des $p$ in sich und weist dabei immer in denjenigen Richtungen vom Nullpunkte aus, in welchen nicht $\operatorname{abs} v_1 = \cdots = \operatorname{abs} v_n$ ist, noch innere Punkte ausserhalb des zweiten Körpers auf, sodass hiernach $J_p$ mit zunehmendem $p$ beständig abnimmt für alle Werthe $p > 0$.

Bedeutet $\alpha$ den unter den Beträgen $\operatorname{abs} v_1, \ldots \operatorname{abs} v_n$ vorkom\Pg{120}menden grössten Betrag, so hat man für ein $p > 0$ offenbar $f \geq \frac{\alpha}{n^{\frac{1}{p}}}$ und $\leq \alpha$. Danach wird aus $f$ für $p = + \infty$ die Grösse $\alpha$, d. i. die in \Go{\Here-42}{39.} untersuchte Function $f$, und der Körper $K_p$ geht dann in den Bereich
\[\operatorname{abs} v_1 \leq 1, \ldots \operatorname{abs} v_n \leq 1\]
über, von dem unmittelbar einleuchtet, dass er in jedem Körper $K_p$ mit endlichem positivem $p$ enthalten ist. Das Volumen von $K_{+\infty}$ ist aus \Go{\Here-42}{39.} zu ersehen, und man hat danach für jedes endliche $p > 0$:
\FA{40-11}\[J_p > \left(\frac{\pi}{2}\right)^s \frac{2^n}{\operatorname{abs} \Delta}. \tag{11}\]

Sind $\alpha_1, \ldots \alpha_n$ sämmtlich $> 0$, so kann man für $h = 1, \ldots n$ immer $\alpha_h^p = 1 + pl\alpha_h + \cdots$ entwickeln, hat dann
\[f = \left(1 + pl(\alpha_1 \cdots \alpha_n)^{\frac{1}{n}} + \cdots\right)^{\frac{1}{p}}\]
und ersieht daraus, dass für ein nach Null abnehmendes positives $p$ der Werth von $f$ in das geometrische Mittel $\sqrt[n]{\alpha_1 \ldots \alpha_n}$ übergeht; ist von den Grössen $\alpha_1, \ldots \alpha_n$ mindestens eine gleich Null, so ist einerseits das letztere Mittel gleich Null, und sieht man andererseits direct ein, dass für ein unendlich abnehmendes positives $p$ auch $f$ nach Null convergirt. In dem allgemeinen, soeben über $f$ abgeleiteten Satze ist nunmehr, wenn man die Werthe $p = 1$ und $p = 0$ in Anwendung bringt, speciell die Ungleichung enthalten, dass das arithmetische Mittel aus irgend $n$, nicht durchweg einander gleichen Beträgen $\geq 0$ immer grösser als deren geometrisches Mittel ist.

Es mögen die reellen unter den Formen $v_1, \ldots v_n$ mit $\xi_1, \ldots \xi_r$ bezeichnet und die imaginären Paare darunter
\[\frac{\eta_1 + i\zeta_1}{\sqrt{2}}, \frac{\eta_1 - i\zeta_1}{\sqrt{2}}, \ldots \frac{\eta_s + i\zeta_s}{\sqrt{2}}, \frac{\eta_s - i\zeta_s}{\sqrt{2}}\]
geschrieben werden, so dass $\xi_1, \ldots \eta_s, \zeta_s$ sich als $n$ reelle Formen mit demselben absoluten Betrag der Determinante wie $v_1, \ldots v_n$ darstellen; ferner werde
\[\operatorname{abs} \frac{\eta_1 + i\zeta_1}{\sqrt{2}} = \chi_1, \ldots \operatorname{abs} \frac{\eta_s + i\zeta_s}{\sqrt{2}} = \chi_s\]
gesetzt. Nach \Go{\Here-31}{28.} ist $J_p$ gleich $\frac{1}{\operatorname{abs} \Delta}$, multiplicirt in das Volumen von $K_p$ in $\xi_1, \ldots \eta_s, \zeta_s$. Letzteres Volumen, welches mit $2^n N_p$ bezeichnet werden möge, findet man \Pg{121}
\[\begin{aligned}{}&= 2^n \pi^s n^{\frac{n}{p}} \int d\xi_1 \cdots d\xi_r \chi_1 d\chi_1 \cdots \chi_s d\chi_s \\ &= \frac{2^n \pi^s n^{\frac{n}{p}}}{p^{r+s} 2^{\frac{2s}{p}}} \int (\xi_1^p)^{\frac{1}{p} - 1} d(\xi_1^p) \cdots (2\chi_1^p)^{\frac{2}{p} - 1} d(2\chi_1^p) \cdots, \end{aligned}\]
wobei die $r + s$-fachen Integrale über den Bereich
\[\begin{gathered} \xi_1 \geq 0, \ldots \xi_r \geq 0, \quad \chi_1 \geq 0, \ldots \chi_s \geq 0, \\ \xi_1^p + \cdots + \xi_r^p + 2\chi_1^p + \cdots + 2\chi_s^p \leq 1 \end{gathered}\]
zu erstrecken sind. Für das hier an zweiter Stelle geschriebene Integral besteht bekanntlich folgender Ausdruck durch $\Gamma$-Functionen
\[\frac{\Gamma\left(\frac{1}{p}\right)^r \Gamma\left(\frac{2}{p}\right)^s}{\Gamma\left(1 + \frac{n}{p}\right)},\]
und so findet man:
\[J_p \operatorname{abs} \Delta = 2^n N_p = 2^n \left(\frac{\pi}{2}\right)^s \frac{\left(\Gamma\left(1 + \frac{1}{p}\right)\right)^r 2^{-\frac{2s}{p}} \left(\Gamma\left(1 + \frac{2}{p}\right)\right)^s}{n^{-\frac{n}{p}} \Gamma\left(1 + \frac{n}{p}\right)}.\]

Dass der Werth von $N_p$ mit abnehmendem $p$ für alle Werthe $p > 0$ beständig zunimmt, kann auch leicht aus diesem Ausdrucke für $N_p$ geschlossen werden. Man hat, wenn man $\frac{1}{p} = q$ setzt:
\[\begin{aligned} \frac{d \log N_p}{dq} = r \frac{d \log \Gamma(1 + q)}{dq} &- 2s \log 2 + 2s \frac{d \log \Gamma(1 + 2q)}{d(2q)} \\ &+ n \log n - n \frac{d \log \Gamma(1 + nq)}{d(nq)}; \end{aligned}\]
mit Hülfe der Beziehungen
\[\begin{gathered} \log m = \int\limits_0^\infty \frac{e^{-qz} - e^{-mqz}}{z} dz, \frac{d \log \Gamma(1 + mq)}{d(mq)} = \int\limits_0^\infty \left(\frac{e^{-z}}{z} - \frac{e^{-(1 + mq)z}}{1 - e^{-z}}\right) dz \\ \left(\begin{gathered} m = 1, 2, n \\ q > 0 \end{gathered}\right), \end{gathered}\]
und indem $r + 2s = n$ ist, erhält man sodann
\[\frac{d \log N_p}{dq} = \int\limits_0^\infty \frac{e^{-nqz} (re^{(n-1)qz} + 2se^{(n-2)qz} - n) (e^z - 1 - z)}{z(e^z - 1)} dz,\]
und ist danach, $q > 0$ vorausgesetzt, $\frac{d \log N_p}{dq}$ immer positiv, also $N_p$ um so grösser, je grösser $q$, je kleiner also $p$ ist.

\AtKey{\Here-sub-40-III}\Pg{122}III. Nach den Ausführungen in \Go{\Here-sub-40-I}{I}. hat man nun Gelegenheit, auf die hier untersuchte Function $f$, wenn $p \geq 1$ ist, die Ergebnisse aus \Go{\Here-33}{30.}, \Go{\Here-37}{34.}, \Go{\Here-38}{35.}, \Go{\Here-40}{37.} in Anwendung zu bringen, und man gelangt so zu folgendem Satze\footnote{Diesen Satz habe ich zuerst in einem Briefe an Herrn Hermite (Comptes rendus der Pariser Akademie, 1891, I) ausgesprochen.}:

{\itshape Es sei $n > 1$, und es seien $v_1, \ldots v_n$ $n$ lineare Formen in $x_1, \ldots x_n$ mit einer von Null verschiedenen Determinante $\Delta$, und sie sollen bestehen aus $r$ Formen mit reellen Coefficienten und $s$ Paaren von Formen mit conjugirt imaginären Coefficienten, so dass $r + 2s = n$ ist, wobei eine der Zahlen $r$, $s$ auch gleich Null sein darf; ferner sei $p$ irgend eine reelle Grösse $\geq 1$ (die keine ganze Zahl zu sein braucht); dann giebt es, bis auf einen Ausnahmefall, immer solche ganze Zahlen $x_1, \ldots x_n$, die nicht sämmtlich Null sind und für welche man
\FA{40-12}\[\frac{(\operatorname{abs} v_1)^p + \cdots + (\operatorname{abs} v_n)^p}{n} < \left(\left(\frac{2}{\pi}\right)^s \frac{n^{-\frac{n}{p}} \Gamma\left(1 + \frac{n}{p}\right)}{\left(\Gamma\left(1 + \frac{1}{p}\right)\right)^r 2^{-\frac{2s}{p}} \left(\Gamma\left(1 + \frac{2}{p}\right)\right)^s} \operatorname{abs} \Delta\right)^{\frac{p}{n}} \tag{12}\]
hat.\par}

\emph{Der Ausnahmefall tritt ein, wenn $p = 1$, $s = 0$, $n = 2$ ist und dazu mindestens eine der zwei Formen $\frac{v_1 \pm v_2}{(2 \operatorname{abs} \Delta)^{\frac{1}{2}}}$ als Coefficienten von $x_1$ und $x_2$ zwei ganze Zahlen ohne gemeinsamen Theiler hat;} dann giebt es wohl ganze Zahlen $x_1$, $x_2$, die nicht beide Null sind und für welche die Summe links in \FR{40-12}{(12)} der dort rechts stehenden Grösse \emph{gleich} wird, aber keine ganzen Zahlen $x_1$, $x_2$ ausser $0$, $0$, für welche jene Summe kleiner als diese Grösse ausfällt.

Für $p = 2$ besagt dieser Satz: Man kann in einer wesentlich positiven quadratischen Form mit $n$ Variabeln und einer Determinante $D$ den Variabeln immer solche ganzzahlige Werthe, die nicht sämmtlich Null sind, beilegen, dass der Werth der Form für sie $< \gamma_n D^{\frac{1}{n}}$ ausfällt, wobei $\gamma_n$ eine gewisse, nur von $n$ abhängende Constante vorstellt. Dieses specielle Theorem, in dieser Weise ausgesprochen (mit dem Werthe $\left(\frac{4}{3}\right)^{\frac{1}{2}(n-1)}$ für $\gamma_n$, wobei im Falle $n = 2$ noch das Zeichen $<$ hier durch $\leq$ zu ersetzen ist), rührt von Herrn Hermite\footnote{Crelle's Journal Bd. 40, S. 263.} her \Pg{123}und hat die erste Anregung zu den Untersuchungen dieses Buches gegeben; die Formel \FR{40-12}{(12)} liefert als Constante $\gamma_n$ den Werth
\[\left(\frac{2^n\,\Gamma\left(1+\frac{n}{2}\right)}{\left(\Gamma\left(\frac{1}{2}\right)\right)^n}\right)^{\frac{2}{n}},\]
der bei grossem $n$ beträchtlich kleiner als $\left(\frac{4}{3}\right)^{\frac{1}{2}(n-1)}$ ist.

Nach der Ungleichung \FR{40-11}{(11)} ist die Grösse rechts in \FR{40-12}{(12)} immer
\[<\left(\left(\frac{2}{\pi}\right)^s\operatorname{abs}\Delta\right)^{\frac{p}{n}}\]

\setcounter{footnote}{0}\PaperStart{44}{41. Die kritischen Primzahlen zu einer algebraischen Zahl}
\SecTitle{41.}{Die \Example{48}kritischen Primzahlen zu einer algebraischen Zahl.}

Die Sätze der letzten Abschnitte ermöglichen es, eine fundamentale Eigenschaft der algebraischen Zahlen festzustellen, zu deren Nachweis die bisherigen Methoden nicht ausreichten.

Bekanntlich versteht man in weiterem Sinne unter einer \emph{ganzen} Zahl (einer \Example{29}ganzen algebraischen Zahl) jede solche Grösse $\theta$, für welche in der Reihe der Potenzen $\theta^0$, $\theta^1$, $\theta^2$, $\ldots$ irgend einmal eine Potenz, nach $\theta^0$, sich darstellen lässt als ganze lineare Function der vorangehenden Potenzen mit Coefficienten, die ganze Zahlen im gewöhnlichen Sinne (\emph{\Example{67}rationale} ganze Zahlen) sind. Eine rationale Zahl, die auf irgend eine Weise als ganze Zahl erscheint, ist nothwendig immer eine ganze Zahl im gewöhnlichen Sinne. Die Summe, die Differenz, das Product zweier ganzer Zahlen sind immer wieder ganze Zahlen\footnote{Zu den im Texte nun folgenden Elementen der Theorie der algebraischen Zahlen vgl.: Supplement XI von Dedekind zu den Vorlesungen über Zahlentheorie von Dirichlet (III. Aufl. Braunschweig, 1880), ferner: Kronecker, Grundzüge einer arithmetischen Theorie der algebraischen Grössen, Crelle's Journal Bd. 92.}.

Es sei $\theta$ irgend eine \emph{irrationale} ganze Zahl, und es bestehe für sie die Darstellung
\FA{41-1}\[\theta^n=a_1\theta^{n-1}+\cdots+a_n \tag{1}\]
mit rationalen ganzen Zahlen $a_1,\ldots a_n$; die Zahl $n$ ist dann jedenfalls $>1$. Wird
\[t^n-a_1t^{n-1}-\cdots-a_n=f(t)\]
\Pg{124}gesetzt, und sind $t=\theta_1,\ldots\theta_n$ die $n$ Wurzeln von $f(t)=0$, so dass also $\theta$ darunter vorkommt, so erweisen sich durch diese Gleichung offenbar $\theta_1,\ldots\theta_n$ sämmtlich als ganze Zahlen; dabei hat man
\[f(t)=(t-\theta_1)\ldots(t-\theta_n).\]
Die Theorie des grössten gemeinsamen Theilers zweier ganzer Functionen lehrt nun, dass, wenn eine Gleichung in $t$ von niedrigerem als dem $n$\textsuperscript{ten} Grade mit rationalen Coefficienten und mit $t=\theta$ als Wurzel existirt, es immer auch ein Product aus einem Theile der $n$ Factoren $t-\theta_1,\ldots t-\theta_n$, darunter $t-\theta$ enthalten, geben muss, welches als Function von $t$ mit lauter \emph{rationalen} Coefficienten erscheint. In jedem der nur in endlicher Anzahl möglichen solchen Producte nun stellen sich, wie die Entwicklung nach den Potenzen von $t$ zeigt, immer alle Coefficienten als ganze algebraische Zahlen dar, und leitet man zugleich für deren absolute Beträge sehr einfach obere Grenzen aus irgend welchen oberen Grenzen für die Beträge von $\theta_1,\ldots\theta_n$ ab. Sollen nun einmal die Coefficienten in einem dieser Producte sämmtlich rational ausfallen, so müssen sie dabei also rationale ganze Zahlen werden; indem aber zugleich obere Grenzen für ihre Beträge da sind, kommen so als Divisoren von $f(t)$ von vornherein nur eine endliche Anzahl ganzer Functionen mit rationalen Coefficienten in Frage. Man wird hiernach im Stande sein, zu entscheiden, ob bereits eine niedrigere Potenz mit positivem Exponenten von $\theta$ als die $n$\textsuperscript{te} sich als ganze lineare Function mit rationalen Coefficienten der ihr vorangehenden Potenzen von der nullten an darstellen lässt, und zugleich ist ersichtlich, dass bei der niedrigsten Potenz, für welche eine solche Darstellung besteht, die betreffenden rationalen Coefficienten jedenfalls, wie in \FR{41-1}{(1)} nach Voraussetzung, \emph{ganze} Zahlen sein werden.

Es sei bereits $\theta^n$ selbst die niedrigste Potenz, mittels deren $\theta$ sich als ganze Zahl erweist; es sind dann die rationalen Zahlen $a_1,\ldots a_n$ in \FR{41-1}{(1)} nothwendig nur \emph{eines} Systems von Werthen fähig, und weiter sind, nach der Theorie des grössten gemeinsamen Theilers zweier ganzer Functionen, für eine beliebige ganze Function von $t$ mit rationalen Coefficienten, $F(t)$, immer nur diese zwei Fälle denkbar: Entweder ist $F(t)$ theilbar durch $f(t)$, oder es ist die Bildung zweier ganzer Functionen von $t$ mit rationalen Coefficienten, $\varphi(t)$ und $\Phi(t)$, möglich, für die man
\FA{41-2}\[\varphi(t)\,F(t)-f(t)\,\Phi(t)=1 \tag{2}\]
hat. Wenn $F(\theta)=0$ ist, muss der erste Fall, wenn $F(\theta)$ von Null verschieden ist, der zweite Fall eintreten. Der zweite Fall wird danach immer eintreten, wenn der Grad von $F(t)$ kleiner als $n$ ist, bei\Pg{125}spielsweise also für die Function $f'(t) = \frac{df(t)}{dt}$, und müssen also jetzt die Grössen $\theta_1, \ldots \theta_n$ sämmtlich verschieden sein. Der erste Fall zeigt, dass jede Gleichung mit rationalen Coefficienten, die für $\theta$ gilt, immer von allen $n$ Wurzeln $\theta_1, \ldots \theta_n$ erfüllt wird. Versteht man unter $B(t)$, $B^*(t)$ beliebige solche Quotienten aus je zwei ganzen Functionen von $t$ mit lauter rationalen Coefficienten, wobei die Function im Nenner nicht durch $f(t)$ theilbar ist, so zieht danach eine Gleichung $B(\theta) = B^*(\theta)$ immer die $n$ Gleichungen $B(\theta_h) = B^*(\theta_h)$ $(h = 1, \ldots n)$ nach sich, und werden also durch den \emph{Werth} einer solchen Grösse $B(\theta)$ immer die $n$ Werthe $B(\theta_1), \ldots B(\theta_n)$ vollständig bestimmt sein, und insbesondere werden diese $n$ Werthe \emph{sämmtlich} Null oder \emph{sämmtlich} ganze Zahlen sein, wenn es $B(\theta)$ ist. Je $n$ solche zusammengehörige Werthe $B(\theta_1), \ldots B(\theta_n)$ heissen \emph{conjugirte} Zahlen und ihr Product $B(\theta_1) \cdots B(\theta_n)$ die \emph{Norm} von $B(\theta)$, in Zeichen $\operatorname{Nm} B(\theta)$. Es ist $\operatorname{Nm} B(\theta)$ dann und nur dann Null, wenn $B(\theta)$ Null ist. Man findet insbesondere
\FA{41-3}\[\operatorname{Nm} f'(\theta) = (-1)^{\frac{n(n-1)}{2}} \Pi (\theta_h - \theta_k)^2 \qquad (h < k;\ h, k = 1, \ldots n), \tag{3}\]
also von Null verschieden, und dem hier auftretenden Producte erweist sich bekanntlich das Quadrat der Determinante aus den $n$ Reihen $1, \theta_h, \ldots \theta_h^{n-1}$ für $h = 1, \ldots n$ gleich. Der Inbegriff aller Zahlen $B(\theta)$ heisst der durch $\theta$ charakterisirte \emph{\Example{31}Gattungsbereich}.

Mit Hülfe von \FR{41-1}{(1)} und des Satzes bei \FR{41-2}{(2)} kann man für jede Zahl $B(\theta)$ einen Ausdruck
\[b_1 \theta^{n-1} + \cdots + b_n\]
mit rationalen Coefficienten $b_1, \ldots b_n$ finden; für diese rationalen Coefficienten ist dann sicher jedesmal nur ein Werthsystem möglich. Hat man $n$ Ausdrücke
\FA{41-4}\[B_k(\theta) = b_{1k} \theta^{n-1} + \cdots + b_{nk} \qquad (k = 1, \ldots n) \tag{4}\]
mit rationalen Zahlen $b_{hk}$, so erweist sich das Quadrat der Determinante aus den $n$ Reihen
\[B_1(\theta_h), \ldots B_n(\theta_h) \qquad (h = 1, \ldots n),\]
welches Quadrat die \emph{\Example{17}Discriminante} von $B_1(\theta), \ldots B_n(\theta)$ genannt wird, nach dem Multiplicationssatze der Determinanten und zufolge \FR{41-3}{(3)} gleich $(-1)^{\frac{n(n-1)}{2}} \operatorname{Nm} f'(\theta)$, multiplicirt in das Quadrat der Determinante $|b_{hk}|$; es ist danach diese Discriminante dann und nur dann von Null verschieden, wenn es die Determinante $|b_{hk}|$ ist. Letzteres \Pg{126}nun vorausgesetzt, findet man aus \FR{41-4}{(4)} zuerst für $\theta^{n-1}, \ldots 1$ und damit weiter für jede Zahl $B(\theta)$ eine Darstellung in der Form
\FA{41-5}\[B(\theta) = y_1 B_1(\theta) + \cdots + y_n B_n(\theta) \tag{5}\]
mittelst rationaler Zahlen $y_1, \ldots y_n$; man sieht auch ein, dass für diese Zahlen $y_1, \ldots y_n$ hierbei jedesmal nur \emph{ein} System von Werthen möglich ist. So wird man für jede Zahl $B(\theta)$ durch Betrachtung der Producte $B_k(\theta)\, B(\theta)$ insbesondere $n$ Gleichungen
\FA{41-6}\[B_k(\theta)\, B(\theta) = l_{1k} B_1(\theta) + \cdots + l_{nk} B_n(\theta) \qquad (k = 1, \ldots n) \tag{6}\]
mit rationalen Zahlen $l_{hk}$ finden; diese ziehen dann weiter
\[B_k(\theta_h)\, B(\theta_h) = l_{1k} B_1(\theta_h) + \cdots + l_{nk} B_n(\theta_h) \qquad (h, k = 1, \ldots n)\]
nach sich, woraus man durch Hinzufügen von $-tB_k(\theta_h)$ auf beiden Seiten, unter $t$ irgend eine Grösse verstanden, noch
\[\begin{gathered} B_k(\theta_h)\, (B(\theta_h) - t) = l_{1k} B_1(\theta_h) + \cdots + l_{nk} B_n(\theta_h) - tB_k(\theta_h) \\ (h, k = 1, \ldots n) \end{gathered}\]
ableitet. Nach dem Multiplicationssatze der Determinanten entnimmt man aus den vorstehenden Gleichungen:
\[\begin{aligned}{}& \begin{vmatrix} B_1(\theta_1), & \ldots & B_n(\theta_1) \\ \dots & \dots & \dots \\ B_1(\theta_n), & \ldots & B_n(\theta_n) \end{vmatrix} (B(\theta_1) - t) \ldots (B(\theta_n) - t) \\ = {} & \begin{vmatrix} B_1(\theta_1), & \ldots & B_n(\theta_1) \\ \dots & \dots & \dots \\ B_1(\theta_n), & \ldots & B_n(\theta_n) \end{vmatrix} \begin{vmatrix} l_{11} - t, & \ldots & l_{1n} \\ \dots & \dots & \dots \\ l_{n1}, & \ldots & l_{nn} - t \end{vmatrix} \end{aligned}\]
und indem die Determinante $|B_k(\theta_h)|$ hier von Null verschieden ist,
\FA{41-7}\[(B(\theta_1) - t) \ldots (B(\theta_n) - t) = \begin{vmatrix} l_{11} - t, & \ldots & l_{1n} \\ \dots & \dots & \dots \\ l_{n1}, & \ldots & l_{nn} - t \end{vmatrix} \tag{7}\]
Danach sind nun $B(\theta_1), \ldots B(\theta_n)$ die $n$ Wurzeln der Gleichung $n$\textsuperscript{ten} Grades in $t$, welche durch Nullsetzen der Determinante rechts in \FR{41-7}{(7)} entsteht. In dieser Gleichung stellen sich alle Coefficienten als rationale Zahlen dar; sowie $B(\theta)$ eine ganze Zahl ist, erscheinen sie ferner durch die vorstehende Identität sämmtlich als ganze algebraische Zahlen und sind dann also sämmtlich ganze rationale Zahlen. Für $t = 0$ erhält man aus \FR{41-7}{(7)}:
\FA{41-8}\[\operatorname{Nm} B(\theta) = |l_{hk}|. \tag{8}\]
Danach ist jede Norm eine rationale Zahl und die Norm einer ganzen Zahl $B(\theta)$, indem sie sich von vorn herein gleichfalls als ganze Zahl \Pg{127}darstellt, immer eine ganze rationale Zahl; \emph{insbesondere wird deshalb, wenn $B(\theta)$ eine von Null verschiedene ganze Zahl ist, $\operatorname{Nm} B(\theta)$ immer einen absoluten Betrag $\geq 1$ haben.} Weiter ist dann jede Discriminante als Product aus $\operatorname{Nm} f'(\theta)$ in eine rationale Zahl gleichfalls eine rationale Zahl.

Sind $A_1(\theta), \ldots A_n(\theta)$ irgend $n$ \emph{ganze} Zahlen, so stellt
\FA{41-9}\[x_1 A_1(\theta) + \cdots + x_n A_n(\theta) \tag{9}\]
für rationale ganze Zahlen $x_1, \ldots x_n$ gleichfalls immer eine ganze Zahl vor. Man kann nun in dem durch $\theta$ charakterisirten Gattungsbereiche immer $n$ solche ganze Zahlen $A_1(\theta), \ldots A_n(\theta)$ finden, dass durch diese Form \FR{41-9}{(9)} für rationale ganze Zahlen $x_1, \ldots x_n$ \emph{alle} ganzen Zahlen dieses Bereichs ausnahmslos dargestellt werden. Denn zunächst kann man in diesem Gattungsbereiche gewiss $n$ ganze Zahlen $B_1(\theta), \ldots B_n(\theta)$ mit einer von Null verschiedenen Discriminante finden, z. B. stellen $1, \theta, \ldots \theta^{n-1}$ solche $n$ Zahlen vor. Dann ist jede Zahl $B(\theta)$ dieses Bereichs auf eine Weise durch \FR{41-5}{(5)} mittelst rationaler Werthe $y_1, \ldots y_n$ darstellbar; nennt man die grössten in diesen Werthen $y_1, \ldots y_n$ enthaltenen ganzen Zahlen $Y_1, \ldots Y_n$, so kann man jedesmal
\[B(\theta) = Y_1 B_1(\theta) + \cdots + Y_n B_n(\theta) + \Psi(\theta)\]
setzen, wobei dann $\Psi(\theta)$ durch \FR{41-5}{(5)} mittelst solcher rationaler Werthe $y_1, \ldots y_n$ dargestellt sein wird, die den Bedingungen
\FA{41-10}\[0 \leq y_1 < 1, \ldots 0 \leq y_n < 1 \tag{10}\]
genügen; zugleich wird $\Psi(\theta)$ eine ganze Zahl vorstellen, wenn $B(\theta)$ eine ganze Zahl war; es möge $\Psi(\theta)$ der Rest von $B(\theta)$ in Bezug auf den Modul $B_1(\theta), \ldots B_n(\theta)$ heissen. Die Zahl $0$ ist sicher die einzige Zahl $\Psi(\theta)$, für welche $y_1, \ldots y_n$ sämmtlich ganze Zahlen sind; besitzen ferner für eine ganze Zahl $\Psi(\theta)$ die ihr zugehörigen rationalen Werthe $y_1, \ldots y_n$ einen Generalnenner $l > 1$, so kann keine der Zahlen $\Psi(\theta), 2\Psi(\theta), \ldots (l-1)\Psi(\theta)$ in Bezug auf den Modul $B_1(\theta), \ldots B_n(\theta)$ Null als Rest ergeben und mit Rücksicht auf diesen Umstand können dann weiter auch nicht zwei dieser Zahlen denselben Rest in Bezug auf diesen Modul ergeben, giebt es dann also (die Zahl $0$ eingerechnet) sicher mindestens $l$ verschiedene ganze Zahlen $\Psi(\theta)$. Nun ist die Anzahl aller vorhandenen ganzen Zahlen $\Psi(\theta)$ endlich, denn man kann für sie leicht eine obere Grenze angeben, nämlich für jede Zahl $\Psi(\theta)$ hat man wegen \FR{41-10}{(10)}:
\[\operatorname{abs} \Psi(\theta_h) < \operatorname{abs} B_1(\theta_h) + \cdots + \operatorname{abs} B_n(\theta_h) \qquad (h = 1, \ldots n),\]
\Pg{128}und daraus entnimmt man weiter für die Beträge aller Coefficienten in der Gleichung
\[(t - \Psi(\theta_1)) \ldots (t - \Psi(\theta_n)) = 0,\]
der diese Zahl zu genügen hat, obere Grenzen. Bei einer ganzen Zahl $\Psi(\theta)$ nun müssen nach dem bei \FR{41-7}{(7)} Bemerkten die Coefficienten dieser Gleichung sämmtlich ganze rationale Zahlen sein, und dann kommen, weil obere Grenzen für ihre Beträge da sind, für sie nur eine endliche Anzahl von Werthen, für die ganzen Zahlen $\Psi(\theta)$ mithin nur die Wurzeln einer endlichen Anzahl von Gleichungen $n$\textsuperscript{ten} Grades in Frage. Indem damit dem Obigen zufolge zugleich für die Generalnenner $l$ \emph{der} Systeme $y_1, \ldots y_n$, die auf ganze Zahlen $\Psi(\theta)$ führen, eine obere Grenze entspringt, wird man nun im Stande sein, eine endliche Anzahl von Zahlen $\Psi(\theta)$ anzugeben, unter welchen alle von diesen Zahlen, die ganz sind, vorkommen müssen, und dann wird man mit Hülfe der Gleichungen \FR{41-7}{(7)} für diese Zahlen sämmtliche ganzen unter ihnen aussondern können.

Man stelle sich nun die sämmtlichen, offenbar ebenfalls nur in endlicher Anzahl vorhandenen ganzen Zahlen $B(\theta)$ vor, welche durch \FR{41-5}{(5)} mittelst solcher rationaler $y_1, \ldots y_n$ dargestellt werden, die den Bedingungen
\[0 \leq y_1 \leq 1, \ldots 0 \leq y_n \leq 1\]
genügen; es tritt darunter die Zahl $0$ und treten ferner die Zahlen $B_1(\theta), \ldots B_n(\theta)$ auf. Man schliesse die Zahl $0$ aus und vertheile im Uebrigen diese sämmtlichen Zahlen nach ihren Werthen $y_1, \ldots y_n$ in $n$ Gruppen so, dass man in die $h$\textsuperscript{te} Gruppe $(h = 1, \ldots n)$ diejenigen von diesen Zahlen aufnimmt, bei welchen $y_h$ unter den Werthen $y_1, \ldots y_n$ der letzte von Null verschiedene ist; dann ist der $h$\textsuperscript{ten} Gruppe speciell $B_h(\theta)$ zuzuweisen, enthält also jede Gruppe wirklich mindestens eine Zahl. Es sei dann in der $h$\textsuperscript{ten} Gruppe $A_h(\theta)$ irgend eine Zahl mit möglichst kleinem Werthe von $y_h$, und der betreffende Werth von $y_h$ für $A_h(\theta)$ heisse $d_h$. Dann existirt offenbar keine ganze Zahl $B(\theta)$, ausser der Null, für welche in ihrer Darstellung durch \FR{41-5}{(5)} mittelst rationaler Werthe $y_1, \ldots y_n$ diese die Ungleichungen
\FA{41-11}\[0 \leq y_n < d_n, \ldots 0 \leq y_1 < d_1 \tag{11}\]
erfüllen. Nun wird man, wenn man eine beliebige ganze Zahl $B(\theta)$ in der Form \FR{41-5}{(5)} mit rationalen Werthen $y_1, \ldots y_n$ voraussetzt, von ihr immer auf eine Weise an erster Stelle ein Multiplum $x_n A_n(\theta), \ldots$ an $n$\textsuperscript{ter} Stelle ein Multiplum $x_1 A_1(\theta)$ mit derart bestimmten rationalen ganzzahligen Factoren $x_n, \ldots x_1$ abziehen können, dass am Ende eine \Pg{129}ganze Zahl $B^*(\theta)$ resultirt, die durch \FR{41-5}{(5)} mittelst rationaler, den Bedingungen \FR{41-11}{(11)} entsprechender Werthe $y_n, \ldots y_1$ dargestellt erscheint; diese Zahl ist dann nothwendig Null, und tragen damit $A_1(\theta), \ldots A_n(\theta)$ wirklich den Charakter, dass die Form \FR{41-9}{(9)} für rationale ganze Zahlen $x_1, \ldots x_n$ \emph{alle} ganzen Zahlen $B(\theta)$ darstellt.

Es sei nun $A_1(\theta), \ldots A_n(\theta)$ irgend ein System von $n$ ganzen Zahlen des hier bezeichneten Charakters; ihre Discriminante, welche $D$ heissen möge, ist dann eine rationale und andererseits eine ganze Zahl. Bildet man für beliebige $n$ ganze Zahlen $B_1(\theta), \ldots B_n(\theta)$ im Gattungsbereich von $\theta$ die Darstellungen
\FA{41-12}\[B_k(\theta) = x_{1k} A_1(\theta) + \cdots + x_{nk} A_n(\theta) \tag{12}\]
mit rationalen ganzen Werthen $x_{hk}$, so findet man die Distriminante\Sic{32} von $B_1(\theta), \ldots B_n(\theta)$ gleich dem Product aus dem Quadrat der Determinante $|x_{hk}|$ in $D$. Indem sich nun $n$ ganze Zahlen $B_k(\theta)$ mit einer von Null verschiedenen Discriminante angeben lassen, muss danach $D$ von Null verschieden sein, und zugleich zeigt sich, dass $D$ einen Factor jeder Discriminante von $n$ ganzen Zahlen (also z. B. auch der Discriminante von $1, \theta, \ldots \theta^{n-1}$, d. i. der Zahl $((-1)^{\frac{n(n-1)}{2}} \operatorname{Nm} f'(\theta))$\Sic{33} bildet. Wenn von den Grössen $\theta_1, \ldots \theta_n$ im Ganzen $2s$ nicht reell sind, ist ferner $(-1)^s$ das Vorzeichen jeder von Null verschiedenen Discriminante, und also auch von $D$. Es ist so die rationale ganze Zahl $D$ durch $\theta$ vollkommen bestimmt als die dem absoluten Betrage nach kleinstmögliche, von Null verschiedene Discriminante, die bei $n$ ganzen Zahlen $B(\theta)$ vorkommen kann; es wird $D$ die \emph{\Example{35}Grundzahl} von $\theta$ (des durch $\theta$ charakterisirten Gattungsbereichs) genannt. --- Man erkennt noch, dass, sowie $n$ ganze Zahlen $B_1(\theta), \ldots B_n(\theta)$ als Discriminante die Zahl $D$ ergeben, in den für sie geltenden Darstellungen \FR{41-12}{(12)} die Determinante der ganzen Zahlen $x_{hk}$ stets gleich $\pm 1$ ist, und man durch Auflösung dieser Gleichungen daher immer $A_1(\theta), \ldots A_n(\theta)$ und damit weiter eine \emph{jede} ganze Zahl $B(\theta)$ auch in der Form $\sum y_h B_h(\theta)$ mittelst rationaler \emph{ganzer} Werthe $y_h$ dargestellt findet.

Bei einem tieferen Eingehen in das Wesen der ganzen algebraischen Zahlen zeigt es sich, dass die Beziehungen eines Gattungsbereichs $B(\theta)$ zu irgend einer gegebenen natürlichen Primzahl einen wesentlich verschiedenen Charakter tragen, je nachdem die Primzahl in der Grundzahl $D$ des Gattungsbereichs \Example{7}aufgeht oder nicht, so dass es deshalb berechtigt erscheint, die in $D$ enthaltenen Primzahlen als die \emph{kritischen} Primzahlen für $\theta$ zu bezeichnen. Die kritischen Primzahlen \Pg{130}für eine irrationale algebraische Zahl spielen eine in gewissem Sinne ähnliche Rolle wie die Verzweigungspunkte für eine irrationale algebraische Function einer Variablen. Von der grössten Bedeutung für die Theorie der algebraischen Zahlen ist nun der Satz:

\emph{Für jede irrationale algebraische Zahl ist mindestens eine kritische Primzahl vorhanden}, ein Satz, der sich offenbar auch so aussprechen lässt: Die Grundzahl $D$ einer irrationalen algebraischen Zahl $\theta$ ist immer verschieden von $\pm 1$. Dieser Satz kann in verschiedener Weise aus den Ergebnissen der letzten Abschnitte gefolgert werden.

\AtKey{\Here-sub-41-I}I. Es seien von den $n$ Wurzeln $\theta_1, \ldots \theta_n$ im Ganzen $r$ reell und $2s$ imaginär, sodass $r + 2s = n$ ist und eine der Zahlen $r, s$ auch gleich Null sein kann; es mögen $\theta_1, \ldots \theta_n$ in dieser Reihe so geordnet vorausgesetzt werden, dass darin zuerst die etwa vorhandenen reellen Wurzeln auftreten, dann je eine Wurzel von jedem irgend vorhandenen Paare conjugirt imaginärer Wurzeln und endlich die zweiten Wurzeln der Paare in der entsprechenden Folge, sodass also $\theta_h$ für $h = 1, \ldots r$ reell ist und ferner für $h = r + 1, \ldots r + s$ immer $\theta_h$ und $\theta_{h+s}$ conjugirt imaginär sind.

Es mögen sodann $n$ \emph{positive} Grössen $c_1, \ldots c_n$ irgendwie so gewählt werden, dass man
\[\text{für } h = r + 1, \ldots r + s \text{ immer } c_h = c_{h+s}\]
und überdies noch
\FA{41-13}\[c_1 \ldots c_n = c_1 \ldots c_r (c_{r+1} \ldots c_{r+s})^2 = 1 \tag{13}\]
hat. Man genügt diesen Bedingungen z. B. durch die Annahme $c_1 = 1, \ldots c_n = 1$, und auch nur durch diese, wenn $n = 2$, $s = 1$ ist; in jedem anderen Falle ($n$ immer $> 1$ vorausgesetzt) ist
\[r + s = \frac{n}{2} + \frac{r}{2} > 1\]
und können von den $r + s$ positiven Grössen $c_1, \ldots c_{r+s}$ immer $r + s - 1$ nach Belieben festgesetzt werden.

Nun sei $A_1(\theta), \ldots A_n(\theta)$ irgend ein System von $n$ ganzen Zahlen im Gattungsbereich von $\theta$ mit der Grundzahl $D$ von $\theta$ als Discriminante, und es werde
\[x_1 A_1(\theta_h) + \cdots + x_n A_n(\theta_h) = A(\theta_h), \quad \frac{A(\theta_h)}{c_h} = v_h \qquad (h = 1, \ldots n)\]
gesetzt. Es sind dann $v_1, \ldots v_n$ $n$ lineare Formen in $x_1, \ldots x_n$ mit einer Determinante $= \pm D^{\frac{1}{2}}$; man kann sie der Reihe nach \Pg{131}
\[\xi_1, \ldots \xi_r, \frac{\eta_1 + i\zeta_1}{\sqrt{2}}, \ldots \frac{\eta_s + i\zeta_s}{\sqrt{2}}, \frac{\eta_1 - i\zeta_1}{\sqrt{2}}, \ldots \frac{\eta_s - i\zeta_s}{\sqrt{2}}\]
schreiben, und dann sind $\xi_1, \ldots \eta_s, \zeta_s$ $n$ lineare Formen in $x_1, \ldots x_n$ mit lauter \emph{reellen} Coefficienten und einer Determinante $= \pm \operatorname{abs} D^{\frac{1}{2}}$\Sic{34}

Nach \Go{\Here-40}{37.} kann man nun immer rationale ganzzahlige Werthe für $x_1, \ldots x_n$ finden, welche nicht sämmtlich Null sind und dabei die Beträge von $\xi_1, \ldots \eta_s, \zeta_s$ sämmtlich $\leq \operatorname{abs} D^{\frac{1}{2n}}$ machen, und für solche Werthe wird man dann auch
\FA{41-14}\[\operatorname{abs} v_1 \leq \operatorname{abs} D^{\frac{1}{2n}}, \ldots \operatorname{abs} v_n \leq \operatorname{abs} D^{\frac{1}{2n}} \tag{14}\]
haben, während zugleich $A(\theta)$ für sie eine von Null verschiedene ganze Zahl und $\operatorname{Nm} A(\theta)$ deshalb dem absoluten Betrage nach mindestens gleich 1 sein wird. Nun hat man mit Rücksicht auf \FR{41-13}{(13)}
\[v_1 \ldots v_n = A(\theta_1) \ldots A(\theta_n) = \operatorname{Nm} A(\theta),\]
und wird mithin auch $v_1 \ldots v_n$ für jene Werthe einen absoluten Betrag $\geq 1$ annehmen; es muss dann von den Beträgen $\operatorname{abs} v_1, \ldots \operatorname{abs} v_n$ entweder mindestens einer $> 1$ oder sie müssen alle $= 1$ werden. Im ersteren Falle folgt aus \FR{41-14}{(14)}:
\[1 < \operatorname{abs} D.\]
Im letzteren Falle müssten $c_1, \ldots c_n$ den absoluten Beträgen der ganzen algebraischen Zahlen $A(\theta_1), \ldots A(\theta_n)$ gleich sein und damit auch selbst ganze algebraische Zahlen sein. Ein solcher Umstand aber lässt sich, wenn nicht gerade $n = 2$, $s = 1$ ist, immer durch geeignete Festsetzung von $c_1, \ldots c_n$ vermeiden, denn nach dem Obigen kann, von diesem Ausnahmefalle abgesehen, immer über einen Theil jener Grössen willkürlich verfügt werden, und nimmt man darunter beispielsweise eine $= \frac{1}{2}$, so ist sie sicher keine ganze algebraische Zahl. Also ist damit, bis auf den Fall $n = 2$, $s = 1$, erwiesen, dass immer $\operatorname{abs} D > 1$, also $D$ von $\pm 1$ verschieden ist. In diesem hier noch nicht erledigten Falle könnte leicht durch directe Aufstellung aller möglichen Grundzahlen $D$ gezeigt werden, dass darunter $-1$ nicht vorkommt\footnote{Dedekind, a. a. O. Seite 499.}; doch wird die Ungleichung $D \gtrless \pm 1$ sofort noch auf anderem Wege für alle Fälle ohne Ausnahme erhalten werden.

\AtKey{\Here-sub-41-II}\Pg{132}II. Wird zunächst $s > 0$ vorausgesetzt, so kann auf die Formen $v_1, \ldots v_n$ der Satz aus \Go{\Here-42}{39.} in Anwendung gebracht werden: \emph{Es giebt dann immer ganze Zahlen $x_1, \ldots x_n$, die nicht sämmtlich Null sind und für welche}
\[\operatorname{abs} \frac{A(\theta_1)}{c_1}, \ldots \operatorname{abs} \frac{A(\theta_n)}{c_n}\]
\emph{sämmtlich}
\FA{41-15}\[< \left(\frac{2}{\pi}\right)^{\frac{s}{n}} \operatorname{abs} D^{\frac{1}{2n}} \tag{15}\]
\emph{werden.} Diese Ungleichungen haben mit Rücksicht auf \FR{41-13}{(13)}
\[\operatorname{abs} \operatorname{Nm} A(\theta) < \left(\frac{2}{\pi}\right)^s \operatorname{abs} D^{\frac{1}{2}}\]
zur Folge, und indem gleichzeitig $\operatorname{abs} \operatorname{Nm} A(\theta)$ eine positive rationale ganze Zahl und deshalb $\geq 1$ wird, entnimmt man daraus
\[\left(\frac{\pi}{2}\right)^{2s} < \operatorname{abs} D,\]
umsomehr also, da $\frac{\pi}{2} > 1$ ist, $1 < \operatorname{abs} D$. Es ist noch bemerkenswerth, dass diese Folgerung $D \gtrless \pm 1$ aus dem Satze bei \FR{41-15}{(15)}, unter der hier gemachten Annahme $s > 0$, sogar zu entnehmen gewesen wäre, wenn dort an Stelle des Zeichens $<$ vielmehr, wie es der Satz aus \Go{\Here-33}{30.} zunächst ergiebt, das Zeichen $\leq$ figurirte.

Der Satz bei \FR{41-15}{(15)} gilt nun mit genau denselben Ausdrücken (mit dem Zeichen $<$) auch noch im Falle $s = 0$ und führt dann hier ebenso zur Ungleichung $\operatorname{abs} D > 1$. Es ist dieser Umstand dem besonderen Charakter zu danken, den hier $v_1, \ldots v_n$ zufolge ihrer Entstehung aus der algebraischen Zahl $\theta$ tragen. Nämlich wenn $s = 0$ ist, sind die Formen $v_1, \ldots v_n$ sämmtlich reell; bedeutet dann $M$ den kleinsten Werth der Function, welche durch das Maximum unter den Beträgen $\operatorname{abs} v_1, \ldots \operatorname{abs} v_n$ dargestellt wird, für rationale ganze, von $0, \ldots 0$ verschiedene Zahlen $x_1, \ldots x_n$, so ist
\FA{41-16}\[\operatorname{abs} v_1 \leq M, \ldots \operatorname{abs} v_n \leq M \tag{16}\]
ein Parallelepipedum, welches im Inneren ausser dem Nullpunkte keinen Punkt mit ganzzahligen Coordinaten, aber solche Gitterpunkte auf der Begrenzung enthält. Nun stellt eine Form $c_h v_h = A(\theta_h)$, unter $h$ jedesmal eine feste der Zahlen $1, \ldots n$ verstanden, für verschiedene ganzzahlige Systeme $x_1, \ldots x_n$ lauter verschiedene algebraische Zahlen dar, und kann also in einer Ebene $v_h = \text{const.}$ niemals \Pg{133}mehr als ein Gitterpunkt liegen; es befinden sich danach auf der Begrenzung des in Rede stehenden Parallelepipedum höchstens $2n$ Gitterpunkte. Indem wegen $n > 1$ immer $2n < 2^{n+1} - 2$ ist, vermag aus diesem Grunde dem Satze in \Go{\Here-35}{32.} zufolge das Volumen dieses Parallelepipedum nicht $= 2^n$ zu sein, sondern muss $< 2^n$ sein; diese Ungleichung läuft nun auf $M < \operatorname{abs} D^{\frac{1}{2n}}$ hinaus, und letzteres ist der Satz bei \FR{41-15}{(15)} für den Fall $s = 0$. --- Es verdient noch Folgendes bemerkt zu werden. Es seien $\varepsilon_1, \ldots \varepsilon_n$ die Werthe von $v_1, \ldots v_n$ für irgend einen Gitterpunkt auf der Begrenzung von \FR{41-16}{(16)}; diese Werthe sind dann sämmtlich von Null verschieden und wird
\[\operatorname{abs} \frac{v_1}{\varepsilon_1} \leq 1, \ldots \operatorname{abs} \frac{v_n}{\varepsilon_n} \leq 1\]
ein in \FR{41-16}{(16)} enthaltenes Parallelepipedum mit dem Nullpunkte als Mittelpunkt vorstellen, das auf seiner Begrenzung nur \emph{zwei} Gitterpunkte, nämlich den hervorgehobenen und den zu ihm in Bezug auf den Nullpunkt symmetrischen liegen hat; und lässt sich dann die Ungleichung $\operatorname{abs} D > 1$ für $s = 0$ bereits aus dem leichter zu verificirenden Umstande erschliessen, dass ein solches Parallelepipedum ein Volumen kleiner als $2^n$ haben muss.

\setcounter{footnote}{0}\PaperStart{45}{42. Untere Grenze für den absoluten Betrag einer Discriminante}
\SecTitle{42.}{Untere Grenze für den absoluten Betrag einer Discriminante.}

Es mögen $v_1, \ldots v_n$ dieselbe Bedeutung wie in \Go{\Here-44}{41.} haben; es soll jetzt auf diese Formen der Satz aus \Go{\Here-43}{40.} in Anwendung gebracht werden, der das Minimum von
\[f = \left(\frac{(\operatorname{abs} v_1)^p + \cdots + (\operatorname{abs} v_n)^p}{n}\right)^{\frac{1}{p}}\]
für rationale ganze Zahlen $x_1, \ldots x_n$, die nicht sämmtlich Null sind, betrifft, wobei für $p$ eine beliebige reelle Grösse $\geq 1$ eintreten kann.

Zunächst ist hervorzuheben, dass der in \Go{\Here-43}{40.} bemerkte Ausnahmefall hier durch die besondere Natur der in Betracht kommenden Formen $v_1, \ldots v_n$ ausgeschlossen erscheint. Jene Ausnahme für $p = 1$ würde eintreten, wenn man $n = 2$, $s = 0$ hat (die Discriminante würde dann einen positiven Werth haben und dürfte nicht das Quadrat einer rationalen Zahl sein), und wenn zugleich eine Substitution
\[x_1 = l_{11} y_1 + l_{12} y_2, \; x_2 = l_{21} y_1 + l_{22} y_2\]
mit rationalen ganzen Coefficienten $l_{hk}$ und einer Determinante $\pm 1$ \Pg{134}existirte, durch welche die zwei Formen $\frac{v_1 \pm v_2}{2^{\frac{1}{2}} D^{\frac{1}{4}}}$ in $y_1 + \beta_{12} y_2$, $y_2$ übergingen. Erlangten durch diese Substitution dann $v_1$ und $v_2$ die Ausdrücke $\alpha_{11} y_1 + \alpha_{12} y_2$, $\alpha_{21} y_1 + \alpha_{22} y_2$, so müsste also
\[\operatorname{abs} \alpha_{11} = \operatorname{abs} \alpha_{21} = 2^{-\frac{1}{2}} D^{\frac{1}{4}}, \; \alpha_{11} \alpha_{22} - \alpha_{12} \alpha_{21} = \pm D^{\frac{1}{2}},\]
mithin
\[\frac{\alpha_{22}}{\alpha_{21}} - \frac{\alpha_{12}}{\alpha_{11}} = \pm 2\]
sein. Es würden aber $\frac{\alpha_{12}}{\alpha_{11}}$ und $\frac{\alpha_{22}}{\alpha_{21}}$ als zwei conjugirte Zahlen in den Formen $t + u\sqrt{D}$ und $t - u\sqrt{D}$ mit rationalen Werthen $t$, $u$ erscheinen, und müsste also $u\sqrt{D} = \mp 1$ werden; solches aber wäre unmöglich, da $\sqrt{D}$ irrational wäre.

Der Satz aus \Go{\Here-sub-40-III}{40. III} nun mit der letzten Bemerkung, weiter der Umstand, dass man (vgl. \Go{\Here-sub-40-II}{40. II}) immer
\[\operatorname{abs} v_1 \ldots v_n \leq \left(\frac{(\operatorname{abs} v_1)^p + \cdots + (\operatorname{abs} v_n)^p}{n}\right)^{\frac{n}{p}} \qquad (p > 0)\]
hat, endlich, dass für ganze Zahlen $x_1, \ldots x_n$, die nicht sämmtlich Null sind, immer $\operatorname{abs} v_1 \ldots v_n = \operatorname{abs} \operatorname{Nm} A(\theta) \geq 1$ ist, führen zur Ungleichung
\[\operatorname{abs} D > N_p^2 \qquad (p \geq 1),\]
wobei unter $N_p$ die in dieser Weise in \Go{\Here-sub-40-II}{40. II.} bezeichnete Grösse zu verstehen ist. Wie dort gezeigt wurde, nimmt die Grösse $N_p$ mit abnehmendem $p$ continuirlich zu, und danach fällt die vorstehende Bedingung für $D$ am schärfsten bei der Annahme $p = 1$ aus. Man gelangt so zu dem Satze:

{\itshape Die Grundzahl $D$ für eine irrationale algebraische Zahl $\theta$, welche einer Gleichung mit rationalen Coefficienten vom $n$\textsuperscript{ten} Grade mit $2s$ imaginären Wurzeln, \textup{und keiner Gleichung von niedrigerem Grade mit rationalen Coefficienten,} genügt, hat immer einen absoluten Betrag
\[> \left(\left(\frac{\pi}{4}\right)^s \frac{n^n}{1 \ldotp 2 \ldots n}\right)^2\]
\par}

Letztere Grösse ist dem bekannten asymptotischen Ausdrucke für $n!$ zufolge sicher grösser als
\[\left(\frac{\pi}{4}\right)^{2s} \frac{e^{2n - \frac{1}{6n}}}{2 \pi n}\]

\Pg{135}Danach muss z. B. für $n = 2$ eine Grundzahl $D$, wenn sie negativ ($s = 1$) ist, $< -\frac{\pi^2}{4}$, als ganze Zahl also $\leq -3$, wenn sie positiv ($s = 0$) ist, $> 4$, also $\geq 5$ sein. Die Wurzeln von $\theta^2 + \theta + 1 = 0$ und $\theta^2 + \theta - 1 = 0$ besitzen als Grundzahl $-3$ beziehlich $5$. Für $n = 3$ muss $D > 20, \ldots$ oder $< -12, \ldots$ sein.

Indem die hier für den absoluten Betrag einer Grundzahl ermittelten unteren Grenzen, die von $n$ und $s$ abhängen, mit der Zahl $n$ über jede Grenze wachsen, erkennt man beiläufig: Eine gegebene Zahl $D$ kommt immer nur bei einer endlichen Anzahl von Ordnungen $n$ als Grundzahl algebraischer Zahlen in Betracht.

\setcounter{footnote}{0}\PaperStart{46}{43. Einheitswurzeln in einem Gattungsbereich algebraischer Zahlen}
\SecTitle{43.}{\Example{20}\Example{21}Einheitswurzeln in einem Gattungsbereich algebraischer Zahlen.}

Es möge noch immer an den in \Go{\Here-44}{41.} eingeführten Bezeichnungen festgehalten werden. Ist $A(\theta)$ eine beliebige von Null verschiedene ganze Zahl in dem durch $\theta$ charakterisirten Gattungsbereiche, so hat, wie schon mehrfach benutzt wurde, das Product $A(\theta_1) \cdots A(\theta_n)$ jedesmal einen absoluten Betrag $\geq 1$, und giebt es infolgedessen unter den conjugirten Zahlen $A(\theta_1), \ldots A(\theta_n)$ entweder mindestens eine mit einem absoluten Betrag $> 1$ oder haben diese Zahlen alle einen absoluten Betrag $= 1$. Es soll hier untersucht werden, an welche Umstände der letztere Fall geknüpft ist.

Es sei $A_1(\theta), \ldots A_n(\theta)$ ein System von $n$ ganzen Zahlen im Gattungsbereich von $\theta$ mit der Grundzahl von $\theta$ als Discriminante, sodass jede ganze Zahl $A(\theta)$ dieses Bereichs durch
\FA{43-1}\[x_1 A_1(\theta) + \cdots + x_n A_n(\theta) \tag{1}\]
mittelst rationaler ganzer Zahlen $x_1, \ldots x_n$ darstellbar ist. Es gehe aus dieser Form mittelst der rationalen ganzen Werthe
\[x_1 = p_1, \ldots x_n = p_n\]
eine Zahl $P(\theta)$ hervor, für welche $P(\theta_1), \ldots P(\theta_n)$ sämmtlich einen absoluten Betrag $= 1$ haben; die Zahl $-P(\theta)$, welche durch diese Form mittelst $x_1 = -p_1, \ldots x_n = -p_n$ dargestellt wird, trägt alsdann gleichfalls den hier in Frage kommenden Charakter. Es können dabei nicht $p_1, \ldots p_n$ sämmtlich gerade sein, denn sonst würde auch $\frac{1}{2} P(\theta)$ eine ganze und von Null verschiedene Zahl vorstellen, und für sie würden die $n$ conjugirten Zahlen $\frac{1}{2} P(\theta_h)$ sämmtlich absolute Beträge $< 1$ haben.

\Pg{136}Giebt es nun ausser $P(\theta)$ und $-P(\theta)$ im Gattungsbereich von $\theta$ noch eine weitere ganze Zahl $Q(\theta)$, für welche $Q(\theta_1), \ldots Q(\theta_n)$ sämmtlich einen absoluten Betrag $= 1$ haben, so können, wenn $Q(\theta)$ durch \FR{43-1}{(1)} mittelst der rationalen ganzen Werthe $x_1 = q_1, \ldots x_n = q_n$ dargestellt wird, nicht alle $n$ Congruenzen
\[q_1 \equiv p_1, \ldots q_n \equiv p_n \pmod{2}\]
auf einmal bestehen. Denn sonst würde offenbar $\frac{Q(\theta) - P(\theta)}{2}$ ebenfalls durch \FR{43-1}{(1)} mittelst rationaler \emph{ganzer} Zahlen $x_1, \ldots x_n$ dargestellt sein, erwiese sich diese Zahl also als ganze Zahl; sie wäre ferner von Null verschieden; und man würde schliesslich, indem jeder Quotient $\frac{P(\theta_h)}{Q(\theta_h)}$ einen absoluten Betrag $= 1$ hätte, aber von $-1$ verschieden, also jedenfalls nicht reell und dabei $\leq 0$ wäre, für jeden Werth $h = 1, \ldots n$ die Ungleichung
\[\operatorname{abs} \frac{Q(\theta_h) - P(\theta_h)}{2} < \frac{1}{2} \operatorname{abs} Q(\theta_h) + \frac{1}{2} \operatorname{abs} P(\theta_h),\]
also
\[\operatorname{abs} \frac{Q(\theta_h) = P(\theta_h)}{2}\Sic{35} < 1\]
haben. Dieser letzte Umstand aber würde dem Obigen zufolge den zwei zuvor genannten widersprechen.

Aus dieser Betrachtung ist nun ersichtlich, dass ganze Zahlen $A(\theta)$, für welche $A(\theta_1), \ldots A(\theta_n)$ sämmtlich einen absoluten Betrag $= 1$ haben, höchstens in der Anzahl $2^{n+1} - 2$ möglich sind (vgl. auch \Go{\Here-34}{31.}). Da nun dieser Charakter, sowie er einer Zahl $A(\theta)$ zukommt, offenbar auch allen ihren Potenzen $(A(\theta))^0, A(\theta), (A(\theta))^2, \ldots$ eigenthümlich ist, können dann in einer solchen Reihe von Potenzen auch niemals mehr als $2^{n+1} - 2$ verschiedene Zahlen auftreten, und entnimmt man daraus weiter, dass für eine Zahl $A(\theta)$ von jenem Charakter immer eine Gleichung $(A(\theta))^m = 1$ mit einer Zahl $m$ aus der Reihe $1, \ldots 2^{n+1} - 2$ als Exponenten bestehen, somit $A(\theta)$ immer eine Wurzel der Einheit sein muss. Besteht umgekehrt für eine Zahl $A(\theta)$ eine solche Gleichung, so müssen alle $n$ Werthe $A(\theta_1), \ldots A(\theta_n)$ diese Gleichung befriedigen, und haben sie dann in der That sämmtlich absolute Beträge $= 1$.

Kommt unter den Wurzeln $\theta_1, \ldots \theta_n$ mindestens ein reeller Werth vor, ist also $r > 0$, so ist von je $n$ conjugirten Zahlen $A(\theta_h)$ auch immer mindestens eine reell, und giebt es dann ausser $1$ und $-1$ gewiss keine Zahl $A(\theta)$, welche eine Einheitswurzel wäre.

\setcounter{footnote}{0}\PaperStart{47}{44. Theorem von Dirichlet über die complexen Einheiten}
\SecTitle{\Pg{137}44.}{Theorem von Dirichlet über die complexen Einheiten.}

Es sei $\theta$ eine irrationale ganze Zahl, sie genüge einer algebraischen Gleichung mit rationalen Coefficienten vom $n$\textsuperscript{ten} Grade, und keiner solchen Gleichung von niedrigerem Grade; $n$ ist dabei sicher $> 1$; es seien $\theta_1, \ldots \theta_n$ die sämmtlichen Wurzeln jener Gleichung, und es seien von ihnen $r$ reell und $2s$ imaginär. Eine \emph{Einheit} im Gattungsbereiche von $\theta$ wird jede ganze Zahl $A(\theta)$ daselbst genannt, für welche $\operatorname{Nm} A(\theta)$, d. i. das Product $A(\theta_1) \cdots A(\theta_n)$, gleich $\pm 1$ ist.

Wenn $n = 2$ ist und $\theta_1, \theta_2$ beide imaginär sind, haben conjugirte Zahlen $A(\theta_1)$, $A(\theta_2)$ immer gleichen absoluten Betrag und müssen also, wenn ihr Product $= \pm 1$ sein soll, beide einen absoluten Betrag $= 1$ haben. In diesem Falle, der durch $r + s = 1$, $(r = 0, s = 1)$ charakterisirt ist, sind dann nach \Go{\Here-46}{43.} die Einheiten $A(\theta)$ nothwendig Einheitswurzeln und höchstens in der Anzahl sechs vorhanden. In allen anderen Fällen aber existiren im Gattungsbereiche von $\theta$ immer unendlich viele Einheiten. Diese Thatsache und den Zusammenhang der verschiedenen in einem Gattungsbereiche vorhandenen Einheiten hat Dirichlet aufgedeckt; die Hülfsmittel, deren er sich dabei bediente, sind von bewundernswürdiger Einfachheit. Wie die in \Go{\Here-41}{38.} mitgetheilte Betrachtung von Kronecker besonders auffällig zeigt, sind ein Theil derjenigen Eigenschaften linearer Formen, welche das arithmetische Theorem über die nirgends concaven Körper mit Mittelpunkt in sich schliesst, bereits durch die einfache Bemerkung zugänglich, dass, wenn eine Anzahl von Werthsystemen in eine kleinere Anzahl von Bereichen fallen, mindestens zwei Systeme darunter in denselben Bereich zu liegen kommen müssen, und dieser so auf der Hand liegende Umstand erscheint bei Dirichlet als die eigentliche Quelle seiner Sätze über die complexen Einheiten. Wie interessant es nun auch ist, dass eine anscheinend triviale Wahrnehmung solch tiefe Folgerungen zulässt, so glaube ich doch, dass das Zustandekommen der Dirichlet'schen Sätze anschaulicher wird, wenn man das allgemeine hier entwickelte Theorem über die nirgends concaven Körper voraussetzen darf.

\AtKey{\Here-sub-44-I}I. Unter einer \emph{\Example{62}Ordnung} im Gattungsbereiche von $\theta$ versteht man die Menge der durch eine Form
\FA{44-1}\[x_1 B_1(\theta) + \cdots + x_n B_n(\theta) = B(\theta) \tag{1}\]
\Pg{138}mittelst rationaler ganzer Werthe $x_1, \ldots x_n$ darstellbaren Zahlen, wenn dabei die Coefficienten $B_1(\theta), \ldots B_n(\theta)$ $n$ ganze Zahlen des Gattungsbereichs mit einer von Null verschiedenen Discriminante sind, und wenn zweitens in dieser Menge von Zahlen mit irgend zwei Zahlen immer auch deren Product und drittens insbesondere die Zahl 1 auftritt; die an zweiter Stelle genannte Bedingung läuft offenbar darauf hinaus, dass die $n^2$ Producte $B_h(\theta) B_k(\theta)$ $(h, k = 1, \ldots n)$ sich sämmtlich unter den Zahlen der Ordnung finden sollen. Die Zahlen $B_1(\theta), \ldots B_n(\theta)$ mögen dabei eine \emph{\Example{11}Basis} der Ordnung heissen. Nach den Entwickelungen in \Go{\Here-44}{41.} ist die Menge aus \emph{allen} ganzen Zahlen im Gattungsbereich von $\theta$ eine Ordnung; ferner geben die Potenzen $1, \theta, \ldots \theta^{n-1}$ ($\theta$ als ganze Zahl vorausgesetzt) immer schon eine Basis für eine Ordnung ab.

Es werde nun irgend eine Ordnung vorausgesetzt, mit einer Basis $B_1(\theta), \ldots B_n(\theta)$, und es sei $\Delta$ die Discriminante dieser $n$ Zahlen. Ist $B(\theta)$ eine beliebige Zahl der Ordnung, so giebt es dann insbesondere regelmässig $n^2$ rationale \emph{ganze} Zahlen $l_{hk}$ zu den Beziehungen
\[B_k(\theta) B(\theta) = l_{1k} B_1(\theta) + \cdots + l_{nk} B_n(\theta) \qquad (k = 1, \ldots n).\]
Die Determinante dieser Zahlen, $|l_{hk}|$, erweist sich nach \Go{\Here-44}{41.} \FR{41-8}{(8)} gleich $\operatorname{Nm} B(\theta)$. Durch Auflösung dieser Beziehungen nach den rechts eingehenden Grössen $B_h(\theta)$ findet man danach immer $B_h(\theta) \operatorname{Nm} B(\theta)$ gleich dem Product aus $B(\theta)$ in eine Zahl der Ordnung, und somit stellt jeder der $n$ Quotienten $\frac{\operatorname{Nm} B(\theta)}{B(\theta)} B_h(\theta)$ und alsdann weiter, wenn man unter $B^*(\theta)$ ebenfalls eine beliebige Zahl der Ordnung versteht, immer auch $\frac{\operatorname{Nm} B(\theta)}{B(\theta)} B^*(\theta)$ eine Zahl der Ordnung vor. Dabei kann, weil es sich um eine Ordnung handelt, für $B^*(\theta)$ insbesondere $1$ (wie auch $-1$) genommen werden. Ist jetzt $B(\theta)$ eine in der Ordnung vorkommende Einheit, und nimmt man $B^*(\theta) = \pm 1 = \operatorname{Nm} B(\theta)$, so erweist sich auf diese Weise stets der reciproke Werth von $B(\theta)$ gleichfalls als eine Zahl der Ordnung, also als ganze Zahl, und wird nun offenbar wieder eine Einheit; und daraus folgt dann weiter, dass auch jedes Product aus Potenzen von Einheiten in der Ordnung, wobei die Exponenten beliebige rationale ganze Zahlen sein können, immer wieder eine Einheit in der Ordnung vorstellt.

Die $n$ Gleichungen
\[x_1 B_1(\theta_k) + \cdots + x_n B_n(\theta_k) = B(\theta_k) \qquad (k = 1, \ldots n)\]
besitzen in Bezug auf $x_1, \ldots x_n$ die von Null verschiedene Determinante $\Delta^{\frac{1}{2}}$; die Auflösung dieser Gleichungen laute: \Pg{139}
\FA{44-2}\[x_h = \psi_{h1} B(\theta_1) + \cdots + \psi_{hn} B(\theta_n) \qquad (h = 1, \ldots n). \tag{2}\]
Die Zahlen $\psi_{hk}$ dabei hängen allein von der Basis $B_1(\theta), \ldots B_n(\theta)$ ab. Man entnimmt aus diesen Ausdrücken obere Grenzen für die Beträge von $x_1, \ldots x_n$, sowie obere Grenzen für die Beträge von $B(\theta_1), \ldots B(\theta_n)$ gegeben sind, und findet sich durch einen solchen Umstand, wenn $B(\theta)$ eine Zahl der Ordnung sein soll, deshalb diese Zahl schon unter eine \emph{endliche} Anzahl von Zahlen der Ordnung verwiesen.

Die Wurzeln $\theta_1, \ldots \theta_n$ mögen in dieser Reihe so geordnet erscheinen, dass darin zuerst alle reellen Wurzeln, weiter je eine Wurzel aus jedem Paare imaginärer Wurzeln und schliesslich die zweiten Wurzeln der Paare in entsprechender Folge auftreten. Für jede Zahl $B(\theta)$ des Gattungsbereichs von $\theta$ werden dann immer die Beziehungen $\operatorname{abs} B(\theta_k) = \operatorname{abs} B(\theta_{k+s})$ $(k = r + 1, \ldots r + s)$ statthaben. Ist $B(\theta)$ von Null verschieden, so mögen die reellen Werthe von
\[\log \operatorname{abs} B(\theta_1), \ldots \log \operatorname{abs} B(\theta_{r+s})\]
die \emph{Functionen $w_1, \ldots w_{r+s}$ von} $B(\theta)$ genannt werden. Für eine von Null verschiedene \emph{ganze} Zahl $B(\theta)$ ist $\operatorname{Nm} B(\theta)$ regelmässig eine von Null verschiedene rationale ganze Zahl und hat also einen absoluten Betrag $\geq 1$, und fällt danach der Ausdruck
\[f_{r+s} = w_1 + \cdots + w_r + 2w_{r+1} + \cdots + 2w_{r+s}\]
immer entweder $> 0$ aus oder $= 0$, wenn insbesondere $B(\theta)$ eine Einheit vorstellt.

Von dem Falle $n = 2$, $r = 0$ soll jetzt abgesehen werden. In jedem anderen Falle ($n > 1$ vorausgesetzt) ist $r + s = \frac{n}{2} + \frac{r}{2} > 1$, und lässt sich gewiss eine solche lineare Form in $w_1, \ldots w_{r+s}$:
\[f^* = g_1 w_1 + \cdots + g_{r+s} w_{r+s}\]
aufstellen, die nicht bloss ein Product aus $f_{r+s}$ in eine Constante ist. \emph{Man kann dann in der betrachteten Ordnung \FR{44-1}{(1)} immer eine Einheit finden, für deren Functionen $w_1, \ldots w_{r+s}$ der Ausdruck $f^*$ nicht verschwindet.}

Wenn $c_1, \ldots c_{r+s}$ irgend welche positive Grössen vorstellen, für die man
\FA{44-3}\[c_1 \ldots c_r (c_{r+1} \ldots c_{r+s})^2 = 1 \tag{3}\]
hat, so giebt es nach den Ueberlegungen aus \Go{\Here-sub-41-II}{41. II.} in der Ordnung \FR{44-1}{(1)} immer mindestens eine von Null verschiedene ganze Zahl $B(\theta)$, für welche \Pg{140}
\[\frac{\operatorname{abs} B(\theta_1)}{c_1}, \ldots \frac{\operatorname{abs} B(\theta_{r+s})}{c_{r+s}}\]
sämmtlich $< \left(\frac{2}{\pi}\right)^{\frac{s}{n}} \operatorname{abs} \Delta^{\frac{1}{2n}}$ sind; letztere Grösse möge als Exponentialgrösse $e^F$ geschrieben werden. Die Bemerkungen bei \FR{44-2}{(2)} zeigen, dass diesen Bedingungen immer nur eine endliche Anzahl von Zahlen der Ordnung genügen können und wie diese sich alle ermitteln lassen; ihre Normen werden immer absolute Beträge $< e^{nF}$ haben.

Es sei nun $\gamma_1, \ldots \gamma_{r+s}$ ein beliebiges solches System von reellen Werthen, wofür
\FA{44-4}\[\gamma_1 + \cdots + \gamma_r + 2\gamma_{r+1} + \cdots + 2\gamma_{r+s} = 0, \tag{4}\]
aber
\[g_1 \gamma_1 + \cdots + g_{r+s} \gamma_{r+s} = \alpha\]
von Null verschieden ausfällt. Der Bedingung \FR{44-3}{(3)} geschieht dann durch
\[c_1 = e^{\gamma_1 u}, \ldots c_{r+s} = e^{\gamma_{r+s} u}\]
Genüge, unter $u$ einen willkürlichen reellen Parameter verstanden. Man wird also bei jedem Werthe von $u$ in der Ordnung \FR{44-1}{(1)} immer mindestens eine von Null verschiedene Zahl $B(\theta)$ finden können, deren Norm einen absoluten Betrag $< e^{nF}$ hat und für deren Functionen $w_1, \ldots w_{r+s}$ die Ungleichungen bestehen:
\FA{44-5}\[w_1 - \gamma_1 u < F, \ldots w_{r+s} - \gamma_{r+s} u < F. \tag{5}\]
Zugleich wird für diese Zahl als ganze Zahl nach dem oben Bemerkten immer $f_{r+s} \geq 0$, wegen \FR{44-4}{(4)} also auch
\[\begin{gathered} (w_1 - \gamma_1 u) + \cdots + (w_r - \gamma_r u) \\ + 2(w_{r+1} - \gamma_{r+1} u) + \cdots + 2(w_{r+s} - \gamma_{r+s} u) \geq 0 \end{gathered}\]
sein, und hieraus gewinnt man mit Hülfe von \FR{44-5}{(5)}:
\FA{44-6}\[\begin{aligned} w_h - \gamma_h u &> -(n - 1)F \text{ für } h = 1, \ldots r; \\ &> -\left(\frac{n}{2} - 1\right)F \text{ für } h = r + 1, \ldots r + s. \end{aligned} \tag{6}\]
Aus \FR{44-5}{(5)} und \FR{44-6}{(6)} erschliesst man nun sofort je eine Grösse $\beta'$ und $\beta''$, die kleiner, beziehlich grösser als
\[g_1(w_1 - \gamma_1 u) + \cdots + g_{r+s}(w_{r+s} - \gamma_{r+s} u)\]
ist, und man findet die Function $f^*$ für die betreffende Zahl $B(\theta)$ alsdann $> \alpha u + \beta'$ und $< \alpha u + \beta''$\Sic{36}

Bringt man nun für $u$, mit irgend einem Werthe $u_0$ beginnend, \Pg{141}eine Reihe von Werthen in Anwendung, die eine arithmetische Progression mit der Differenz $\frac{\beta'' - \beta'}{\alpha}$ $\Big($oder auch der Differenz $-\frac{\beta'' - \beta'}{\alpha}\Big)$ bilden, so wird man für $B(\theta)$ in der hier erörterten Weise nach einander Zahlen $M_0(\theta)$, $M_1(\theta)$, $M_2(\theta)$, $\ldots$ erlangen, die sämmtlich von Null verschieden sind, deren Normen sämmtlich absolute Beträge $< e^{nF}$ haben und die zudem offenbar so beschaffen sein werden, dass die Function $f^*$ für jede folgende Zahl grösser (beziehlich kleiner) als für die vorhergehende Zahl ausfällt. Jede dieser Zahlen $M_k(\theta)$ wird dabei durch die Form \FR{44-1}{(1)} mittelst bestimmter rationaler ganzer Werthe $x_1, \ldots x_n$ dargestellt sein. In dieser Reihe von Zahlen $M_k(\theta)$ $(k = 0, 1, 2, \ldots)$ wird man dann, spätestens wenn der Index $k$ die Summe der $n$\textsuperscript{ten} Potenzen aller positiven rationalen ganzen Zahlen $< e^{nF}$ erreicht, eine Zahl $M_k(\theta)$ antreffen müssen, für welche erstens die positive rationale ganze Zahl $\operatorname{abs} \operatorname{Nm} M_k(\theta)$ und zweitens noch die Reste der $n$ zu $M_k(\theta)$ gehörigen Werthe $x_1, \ldots x_n$ nach dieser Zahl $\operatorname{abs} \operatorname{Nm} M_k(\theta)$ als Modul genau die nämlichen Grössen vorstellen, wie schon für irgend eine frühere Zahl der Reihe, $M_h(\theta)$. Für den Quotienten $\frac{M_k(\theta)}{M_h(\theta)} = Q(\theta)$ wird dann erstens $\operatorname{Nm} Q(\theta) = \pm 1$ sein, wird zweitens die Function $f^* > 0$ ausfallen, und endlich wird
\[\frac{M_k(\theta) - M_h(\theta)}{\operatorname{Nm} M_h(\theta)} = M^*(\theta)\]
gleichfalls noch durch \FR{44-1}{(1)} mittelst rationaler ganzer Zahlen $x_1, \ldots x_n$ darstellbar, also eine Zahl der Ordnung sein. Nach dem am Anfang Bemerkten wird dann auch $\frac{\operatorname{Nm} M_h(\theta)}{M_h(\theta)} M^*(\theta)$ eine Zahl der Ordnung sein, und da überdies in einer Ordnung immer die Zahl 1 vorkommt, erweist sich schliesslich auch
\[1 + \frac{\operatorname{Nm} M_h(\theta)}{M_h(\theta)} M^*(\theta) = \frac{M_k(\theta)}{M_h(\theta)} = Q(\theta)\]
als eine Zahl der Ordnung, vor Allem also auch als ganze Zahl. In $Q(\theta)$ hat man nun nach Allem diesem eine solche Einheit gewonnen, wie sie als existirend nachgewiesen werden sollte.

\AtKey{\Here-sub-44-II}II. Es sei nun, $r + s > 1$ vorausgesetzt, $f_1$ eine beliebige solche lineare Form in $w_1, \ldots w_{r+s}$, welche nicht ein Product aus $f_{r+s}$ in eine Constante ist, und $Q_1(\theta)$ eine Einheit in der Ordnung \FR{44-1}{(1)}, für deren Functionen $w_1, \ldots w_{r+s}$ die Form $f_1 > 0$ ausfällt. Ist noch $r + s > 2$, so kann man dann zu dieser ersten Einheit nach folgendem Principe successive weitere Einheiten hinzufügen, immer bis man ein \Pg{142}System von $r + s - 1$ Einheiten $Q_1(\theta), \ldots Q_{r+s-1}(\theta)$ erlangt: Nachdem man für ein $h - 1 < r + s - 1$ die Bedeutung der Einheiten $Q_1(\theta), \ldots Q_{h-1}(\theta)$ bereits festgelegt hat, kann man noch eine lineare Form $f_h$ in $w_1, \ldots w_{r+s}$ so annehmen, dass sie für die diesen $h - 1$ Einheiten zugehörigen Systeme $w_1, \ldots w_{r+s}$ verschwindet und dabei doch nicht ein Product aus $f_{r+s}$ in eine Constante ist, und dann wähle man die Einheit $Q_h(\theta)$ in der Ordnung so, dass für sie $f_h > 0$ ausfällt.

Zwischen den $r + s$ Formen $f_1, \ldots f_{r+s-1}, f_{r+s}$, die man in solcher Art einführt, kann dann keine Beziehung
\[\delta_1 f_1 + \cdots + \delta_{r+s-1} f_{r+s-1} + \delta_{r+s} f_{r+s} = 0\]
mit Constanten $\delta_h$, die nicht sämmtlich Null sind, bestehen; denn es könnte dabei nicht $\delta_{r+s}$ allein von Null verschieden sein, und wäre ein früherer Coefficient $\delta_h$ der erste von Null verschiedene, so würde die Betrachtung der Einheit $Q_h(\theta)$, für welche $f_{h+1}, \ldots f_{r+s}$ Null sind, aber $f_h$ nicht verschwindet, zu einem Widerspruche führen. Es können infolgedessen umgekehrt $w_1, \ldots w_{r+s}$ durch $f_1, \ldots f_{r+s}$ ausgedrückt werden.

Nun wird man in den folgenden Werthen für die Variabeln $w_k$:
\FA{44-7}\[w_k = \varphi_1 \log \operatorname{abs} Q_1(\theta_k) + \cdots + \varphi_{r+s-1} \log \operatorname{abs} Q_{r+s-1}(\theta_k) \qquad (k = 1, \ldots r + s) \tag{7}\]
bei beliebigen Werthen von $\varphi_1, \ldots \varphi_{r+s-1}$ immer eine Lösung der Gleichung $f_{r+s} = 0$ haben, und es entsteht ferner durch Einsetzen dieser Ausdrücke für die Grössen $w_k$:
\[f_h = \varepsilon_{hh} \varphi_h + \cdots + \varepsilon_{h, r+s-1} \varphi_{r+s-1} \qquad (h = 1, \ldots r + s - 1)\]
mit Coefficienten $\varepsilon_{hk}$, unter welchen sich immer $\varepsilon_{hh} > 0$ ergiebt; es können danach $\varphi_{r+s-1}, \ldots \varphi_1$ successive und immer nur auf \emph{eine} Art so angenommen werden, dass durch die Ausdrücke \FR{44-7}{(7)} die Formen $f_{r+s-1}, \ldots f_1$ beliebig vorgeschriebene Werthe erhalten, und stellen so die Ausdrücke \FR{44-7}{(7)} jede mögliche Lösung von $f_{r+s} = 0$ und jede nur auf eine Weise dar. Danach gehören nun auch zu jeder Einheit in der Ordnung ganz bestimmte Werthe $\varphi_1, \ldots \varphi_{r+s-1}$, mit welchen die Ausdrücke \FR{44-7}{(7)} den Functionen $w_1, \ldots w_{r+s}$ der betreffenden Einheit gleich werden.

Dabei können nur für eine endliche Anzahl von Einheiten --- und zu diesen werden die Zahl 1 und die Einheiten $Q_1(\theta), \ldots Q_{r+s-1}(\theta)$ gehören --- sich die sämmtlichen Ungleichungen
\FA{44-8}\[0 \leq \varphi_1 \leq 1, \ldots 0 \leq \varphi_{r+s-1} \leq 1 \tag{8}\]
herausstellen. Denn sowie für eine Einheit $Q(\theta)$ diese Ungleichungen bestehen, entnimmt man aus \FR{44-7}{(7)}: \Pg{143}
\[\log \operatorname{abs} Q(\theta_k) \leq \log \operatorname{abs} Q_1(\theta_k) + \cdots + \log \operatorname{abs} Q_{r+s-1}(\theta_k) \qquad (k = 1, \ldots r + s)\]
und daraus weiter obere Grenzen für sämmtliche Beträge $\operatorname{abs} Q(\theta_k)$, ein Umstand, durch den, wie bei \FR{44-2}{(2)} ausgeführt wurde, die Zahl $Q(\theta)$ bereits unter eine nur endliche Anzahl von Zahlen der Ordnung verwiesen wird; aus diesen sind dann leicht durch Bildung der Normen (nach \Go{\Here-44}{41.} \FR{41-8}{(8)}) die Einheiten herauszufinden. Insbesondere werden so in der Ordnung auch nur eine endliche Anzahl von solchen Einheiten $O(\theta)$ vorhanden sein, für welche $\varphi_1, \ldots \varphi_{r+s-1}$ sämmtlich gleich Null ausfallen, oder, was auf das Nämliche hinausläuft, von solchen ganzen Zahlen, für welche $w_1, \ldots w_{r+s}$ sämmtlich Null sind. Da nun mit einer ganzen Zahl $O(\theta)$ dieser Art immer auch alle ihre Potenzen $(O(\theta))^0$, $O(\theta)$, $(O(\theta))^2$, $\ldots$ eben diesen Charakter tragen, können dann in einer solchen Reihe von Potenzen jedesmal auch nur eine endliche Anzahl verschiedener Zahlen auftreten, d. h. die ganzen Zahlen $O(\theta)$, für welche $w_1, \ldots w_{r+s}$ sämmtlich Null sind, müssen Einheitswurzeln vorstellen (vgl. \Go{\Here-46}{43.}); umgekehrt leuchtet ein: wenn für eine Zahl $O(\theta)$ eine Gleichung $(O(\theta))^m = 1$ mit positivem rationalem ganzem Exponenten $m$ besteht, genügen $O(\theta_1), \ldots O(\theta_{r+s})$ sämmtlich dieser Gleichung und sind somit die Functionen $w_1, \ldots w_{r+s}$ für $O(\theta)$ immer sämmtlich Null.

Man denke sich nun die endliche Anzahl von Systemen $\varphi_1, \ldots \varphi_{r+s-1}$ im Bereiche \FR{44-8}{(8)} aufgesucht, welche Einheiten der Ordnung entsprechen, sehe von dem Systeme $0, \ldots 0$ darunter ab, und vertheile die übrigen dieser Systeme in $r + s - 1$ Gruppen so, dass die $h$\textsuperscript{te} Gruppe jedesmal diejenigen Systeme zugewiesen erhalte, in welchen $\varphi_h$ von den Werthen $\varphi_1, \ldots \varphi_{r+s-1}$ der letzte von Null verschiedene ist. Insbesondere ist dabei immer das System, zu welchem $Q_h(\theta)$ Veranlassung giebt, in die $h$\textsuperscript{te} Gruppe aufzunehmen, so dass also jede Gruppe wirklich mindestens ein System aufweisen wird. Man wähle dann in der $h$\textsuperscript{ten} Gruppe ein solches System aus, worin $\varphi_h$ möglichst klein ist; es sei $\Phi_h$ der dabei eintretende Werth von $\varphi_h$ und es sei $P_h(\theta)$ irgend eine Einheit in der Ordnung, welche auf das betreffende System $\varphi_1, \ldots \varphi_{r+s-1}$ führt. Es giebt dann kein System $\varphi_1, \ldots \varphi_{r+s-1}$ ausser dem Systeme $0, \ldots 0$, für welches man
\FA{44-9}\[0 \leq \varphi_{r+s-1} < \Phi_{r+s-1}, \ldots 0 \leq \varphi_1 < \Phi_1 \tag{9}\]
hat und welches dabei zu Einheiten in der Ordnung gehörte.

Liegt nun eine beliebige Einheit $Q(\theta)$ der Ordnung vor, und betrachtet man die Darstellung \FR{44-7}{(7)} für die Functionen $w_1, \ldots w_{r+s}$ dieser Einheit, so wird man nach einander rationale ganze Zahlen \Pg{144}$m_{r+s-1}, \ldots m_1$ und offenbar nur auf eine Weise so bestimmen können, dass in der zu \FR{44-7}{(7)} analogen Darstellung für die Grössen
\[\begin{gathered} w_k^{(0)} = \log \operatorname{abs} Q(\theta_k) - m_{r+s-1} \log \operatorname{abs} P_{r+s-1}(\theta_k) - \cdots - m_1 \log \operatorname{abs} P_1(\theta_k) \\ (k = 1, \ldots r + s) \end{gathered}\]
Werthe $\varphi_{r+s-1}, \ldots \varphi_1$ auftreten, welche die Bedingungen \FR{44-9}{(9)} erfüllen. Die hier geschriebenen Grössen stellen dann aber die Functionen $w_1, \ldots w_{r+s}$ für
\[\frac{Q(\theta)}{(P_{r+s-1}(\theta))^{m_{r+s-1}} \ldots (P_1(\theta))^{m_1}}\]
vor, und wird letzterer Ausdruck ebenfalls eine Einheit in der Ordnung sein; also kann das System der Grössen $w_1^{(0)}, \ldots w_{r+1}^{(0)}\Sic{37}$ nur $0, \ldots 0$ sein, und dann ist weiter nach dem oben Ausgeführten die letztere Einheit eine Einheitswurzel. Man ist damit zu folgendem Satze gelangt\footnote{Dirichlet, Monatsberichte der Berliner Akademie 1846 (auch Werke Bd. I. S. 642). Vgl. dazu die Entwickelung dieses Satzes bei Dedekind, Suppl. XI zu den Vorlesungen über Zahlentheorie von Dirichlet. --- Vereinfachungen der Theorie der complexen Einheiten hat auch Kronecker in zwei Aufsätzen, Comptes rendus der Pariser Akademie 1883, I und 1884, I zu geben gesucht.}:

{\itshape Genügt $\theta$ einer algebraischen Gleichung mit rationalen Coefficienten von einem Grade $n > 1$ mit $r$ reellen und $2s$ imaginären Wurzeln, und keiner Gleichung mit rationalen Coefficienten von niedrigerem Grade, so kann man, wenn $r + s - 1 > 0$ ist, in einer beliebigen Ordnung des durch $\theta$ charakterisirten Gattungsbereichs immer $r + s - 1$ Einheiten $P_1(\theta), \ldots P_{r+s-1}(\theta)$ finden von solcher Art, dass durch
\[O(\theta) (P_1(\theta))^{m_1} \ldots (P_{r+s-1}(\theta))^{m_{r+s-1}},\]
wenn $O(\theta)$ alle in der Ordnung vorhandenen Einheitswurzeln und jeder der Exponenten $m_1, \ldots m_{r+s-1}$ alle möglichen rationalen ganzen Zahlen durchläuft, jede Einheit der Ordnung (und zwar jede nur auf eine Weise) dargestellt wird; ist aber $r + s - 1 = 0$, d. i. $n = 2$, $s = 1$, so giebt es im Gattungsbereiche von $\theta$ keine Einheit ausser Einheitswurzeln.\par}

Z. B. hat man $r + s - 1 = 1$, wenn $n = 2$, $r = 2$, $s = 0$ oder $n = 3$, $r = 1$, $s = 1$ oder $n = 4$, $r = 0$, $s = 2$ ist; als Einheits\Pg{145}wurzeln $O(\theta)$ treten in den beiden ersten Fällen, wo $r > 0$ ist, sicher nur $\pm 1$, in dem dritten Falle eventuell noch dritte, vierte, fünfte, achte Einheitswurzeln auf. In diesen drei Fällen kann man immer eine Einheit $P(\theta)$ von solcher Art finden, dass alle Einheiten der betrachteten Ordnung in der Form $O(\theta)\,(P(\theta))^m$ für alle rationalen ganzen Zahlen $m$ geliefert werden. Der absolute Betrag einer in dieser Form dargestellten Einheit ist dann $(\operatorname{abs} P(\theta))^m$, so dass unter allen diesen Einheiten die Einheiten $O(\theta)P(\theta)$ und $O(\theta)\frac{1}{P(\theta)}$ den grössten Betrag $< 1$ beziehlich den kleinsten Betrag $> 1$ haben werden, und man sieht leicht, dass von den letzteren Einheiten, unter welchen sich $P(\theta)$ selbst findet, auch eine jede die Stelle von $P(\theta)$ hier übernehmen kann. --- Die in Rede stehenden Fälle haben z. B. statt, wenn $\theta$ durch $\theta^2 = D$, $\theta^3 = \pm D$, $\theta^4 = -D$ definirt ist und $D$ eine beliebige positive rationale ganze Zahl, dabei aber im ersten Falle nicht das Quadrat, im zweiten nicht der Kubus einer rationalen Zahl ist. Die Aufsuchung der Einheiten in der Ordnung mit der Basis $1, \theta, \ldots \theta^{n-1}$ läuft unter diesen Umständen auf die Lösung der Diophantischen Gleichungen
\[\begin{gathered} x^2 - Dy^2 = \pm 1,\; x^3 + Dy^3 + D^2z^3 - 3Dxyz = \pm 1, \\ \left.\begin{aligned} (x^2 - Dz^2 + 2Dyt)^2 \\ + D(2xz - y^2 + Dt^2)^2 \end{aligned}\right\} = 1 \end{gathered}\]
hinaus.

\AtKey{\Here-sub-44-III}III. Es werde unter $B(\theta)$ wieder die in $x_1, \ldots x_n$ lineare Form \FR{44-1}{(1)} verstanden, und man greife in der durch $B(\theta)$ bestimmten Ordnung irgend eine von Null verschiedene Zahl $Z(\theta)$ heraus. Der durch
\FA{44-10}\[\operatorname{abs} B(\theta_1) \leq \operatorname{abs} Z(\theta_1), \ldots \operatorname{abs} B(\theta_{r+s}) \leq \operatorname{abs} Z(\theta_{r+s}) \tag{10}\]
definirte Körper in $x_1, \ldots x_n$ enthält dann jedesmal nur eine endliche Anzahl von Gitterpunkten, d. h. von ganzzahligen Systemen $x_1, \ldots x_n$. Findet man noch ausser dem Nullpunkte Gitterpunkte im \emph{Inneren} dieses Körpers, so sei $Z'(\theta)$ der Werth von $B(\theta)$ für irgend einen solchen Gitterpunkt darunter; es enthält dann der in entsprechender Weise aus $Z'(\theta)$ abgeleitete Körper, wie durch \FR{44-10}{(10)} aus $Z(\theta)$ ein gewisser Körper abgeleitet ist, jedenfalls weniger ganzzahlige Systeme $x_1, \ldots x_n$ als der erstere Körper. Es leuchtet daraus sofort ein, wie man von der Zahl $Z(\theta)$ aus durch eine endliche Anzahl von Operationen zu mindestens einer von Null verschiedenen ganzen Zahl $M(\theta)$ in der Ordnung wird gelangen können von solcher Art, dass den Bedingungen
\[\operatorname{abs} B(\theta_1) < \operatorname{abs} M(\theta_1), \ldots \operatorname{abs} B(\theta_{r+s}) < \operatorname{abs} M(\theta_{r+s})\]
\Pg{146}durch keine von Null verschiedene Zahl $B(\theta)$ der Ordnung mehr genügt wird. Die Zahlen $M(\theta)$ von dieser Natur mögen die \emph{niedrigsten} Zahlen der Ordnung heissen. Nach dem Satze bei \FR{44-3}{(3)} ist für jede dieser Zahlen die Function $f_{r+s} = \log \operatorname{abs} \operatorname{Nm} M(\theta)$ immer $< nF$.

Ist $M(\theta)$ eine niedrigste Zahl der Ordnung und $Q(\theta)$ eine Einheit der Ordnung, so ist auch $Q(\theta)M(\theta)$ immer eine niedrigste Zahl der Ordnung.

Denn gäbe es eine von Null verschiedene Zahl $B(\theta)$ der Ordnung, für welche die Functionen $w_1, \ldots w_{r+s}$ sämmtlich kleiner ausfielen als für $Q(\theta)M(\theta)$, so würde auch $\frac{B(\theta)}{Q(\theta)}$ eine von Null verschiedene Zahl der Ordnung sein, und würden für sie diese Functionen sämmtlich kleiner als für $M(\theta)$ ausfallen. Wie die Einheiten $P_1(\theta), \ldots P_{r+s-1}(\theta)$ oben bestimmt wurden, sind für $P_h(\theta)$ immer die Formen $f_{h+1}, \ldots f_{r+s}$ Null und hat $f_h$ einen Werth $F_h = \varepsilon_{hh}\Phi_h > 0$; man wird danach zu einer gegebenen, von Null verschiedenen Zahl $M(\theta)$ immer und nur auf eine Weise rationale ganze Zahlen $m_{r+s-1}, \ldots m_1$ so bestimmen können, dass die Functionen $f_{r+s-1}, \ldots f_1$ für die Zahl
\[\frac{M(\theta)}{(P_{r+s-1}(\theta))^{m_{r+s-1}} \ldots (P_1(\theta))^{m_1}}\]
die Bedingungen erfüllen:
\[0 \leq f_{r+s-1} < F_{r+s-1}, \ldots 0 \leq f_1 < F\Sic{38}\]
Die Ermittlung aller vorhandenen niedrigsten Zahlen kommt so auf die Aufsuchung derjenigen unter ihnen heraus, welche die vorstehenden Bedingungen befriedigen. Indem nun zu diesen Bedingungen für eine niedrigste Zahl noch die Bedingung $0 \leq f_{r+s} < nF$ hinzutritt und durch $f_1, \ldots f_{r+s}$ umgekehrt $w_1, \ldots w_{r+s}$ ausgedrückt werden können, gewinnen für diese besonderen niedrigsten Zahlen $M(\theta)$ alle Beträge $\operatorname{abs} M(\theta_1), \ldots \operatorname{abs} M(\theta_{r+s})$ obere Grenzen, und sind danach diese Zahlen überhaupt nur in endlicher Anzahl vorhanden und lassen sie sich leicht ausfindig machen.

So gelingt die Aufstellung aller möglichen niedrigsten Zahlen, so wie die Einheiten der Ordnung bekannt sind. Man wird nun aber umgekehrt gerade die praktische Bestimmung der Einheiten auf die Betrachtung der niedrigsten Zahlen gründen. Indessen will ich hierauf an dieser Stelle nicht weiter eingehen, und ich begnüge mich im nächsten Abschnitte zu zeigen, dass in solcher Art in der That die Methode von Lagrange zur Auflösung der sogenannten Pell’schen Gleichung, welche die Einheiten im Falle $r = 2$, $s = 0$ liefert, vor\Pg{147}geht, und ich füge hinzu, dass namentlich die beiden anderen Fälle, in welchen $r + s - 1$ den Werth 1 hat, eine sehr ähnliche Behandlung gestatten.

\setcounter{footnote}{0}\PaperStart{48}{45. Arithmetische Theorie eines Linienpaars; Theorie der Kettenbrüche und der reellen quadratischen Irrationalzahlen}
\SecTitle{45.}{Arithmetische Theorie eines Linienpaars; Theorie der Kettenbrüche und der reellen quadratischen Irrationalzahlen.}

Es sollen in diesem Abschnitte Benennungen Verwendung finden, wie sie in der Geometrie der Ebene, für den Fall $n = 2$, üblich sind.

\AtKey{\Here-sub-45-I}I. (\emph{Problemstellung.}) Es seien $x$, $y$ Parallelcoordinaten in der Ebene, $\mathfrak{o}$ ihr Nullpunkt, $\xi = 0$, $\eta = 0$ die Gleichungen zweier \emph{verschiedener} gerader Linien durch $\mathfrak{o}$, es sei
\[\xi = \alpha x + \beta y, \quad \eta = \gamma x + \delta y,\]
und der Einfachheit wegen werde $\alpha\delta - \beta\gamma = 1$ vorausgesetzt.

$\lambda$ und $\mu$ sollen positive Parameter bedeuten. Ein Parallelogramm
\[-\lambda \leq \xi \leq \lambda, \quad -\mu \leq \eta \leq \mu\]
möge kurz ein $\{\lambda, \mu\}$, die Punkte darin, für welche $\xi = \lambda$ oder $\xi = -\lambda$ ist, die $\xi$-Seiten, die Punkte, für welche $\eta = \mu$ oder $\eta = -\mu$ ist, die $\eta$-Seiten von $\{\lambda, \mu\}$ heissen. Ist $\lambda \leq \lambda_1$, $\mu \leq \mu_1$, so ist immer $\{\lambda, \mu\}$ in $\{\lambda_1, \mu_1\}$ enthalten.

Die Punkte mit ganzzahligen Coordinaten $x$, $y$ sollen wieder Gitterpunkte genannt und unter einem \emph{Paare} von Gitterpunkten sollen irgend zwei, von $\mathfrak{o}$ verschiedene und zu einander in Bezug auf $\mathfrak{o}$ symmetrische Gitterpunkte verstanden werden.

\emph{Ein $\{\lambda, \mu\}$ enthält immer nur eine endliche Anzahl von Gitterpunkten}, immer den Nullpunkt und zwar als Mittelpunkt, und andere Gitterpunkte deshalb gewiss nur in Paaren.

Ein $\{\lambda, \mu\}$, das keine Paare von Gitterpunkten im \emph{Inneren} enthält, (keine, für die $\operatorname{abs} \xi < \lambda$, $\operatorname{abs} \eta < \mu$ ist), soll ein \emph{freies} $\{\lambda, \mu\}$ heissen. Es sollen hier diejenigen freien $\{\lambda, \mu\}$ untersucht werden, welche diesen Charakter (im Inneren ausser dem Nullpunkte keinen Gitterpunkt zu enthalten) bei noch so kleiner Vergrösserung von $\lambda$ und desgleichen bei noch so kleiner Vergrösserung von $\mu$ verlieren, und die deshalb kurz \emph{äusserste} (freie) $\{\lambda, \mu\}$ heissen mögen. Wenn auch die Existenz mindestens eines äussersten $\{\lambda, \mu\}$ erst zu erweisen ist, so leuchtet doch bereits ein:

Ein \emph{äusserstes} $\{\lambda, \mu\}$ bedeutet ein $\{\lambda, \mu\}$, das im Inneren keine Paare von Gitterpunkten enthält, aber mindestens ein Paar auf den $\xi$-Seiten von den Ecken abgesehen und mindestens ein Paar auf den $\eta$-Seiten ausserhalb der Ecken.

\Pg{148}Danach kann insbesondere ein äusserstes $\{\lambda, \mu\}$ niemals ein anderes äusserstes $\{\lambda, \mu\}$ enthalten; liegen zwei verschiedene äusserste $\{\lambda, \mu\}$ vor, so kann also weder $\lambda$ noch $\mu$ bei beiden übereinstimmen, noch auch das eine Mal sowohl $\lambda$ wie $\mu$ kleiner als das andere Mal sein; man erkennt vielmehr:

\FA{45-A}(A) Von zwei verschiedenen äussersten $\{\lambda, \mu\}$ muss immer das eine einen grösseren Werth von $\lambda$, das andere einen grösseren Werth von $\mu$ darbieten.

Im Folgenden wird fast durchweg eine vollständige Symmetrie in Bezug auf $\xi$ und $\eta$ vorhanden sein; der Kürze wegen soll aber nicht jede auszusprechende Eigenschaft unter Vertauschung von $\xi$ und $\eta$ und der ihnen zugeordneten Bezeichnungen wiederholt werden.

\AtKey{\Here-sub-45-II}II. (\emph{Grundlagen der Untersuchung.}) Die Linie $\xi = 0$ geht nur dann noch durch andere Gitterpunkte als $\mathfrak{o}$, wenn $\alpha$ und $\beta$ in rationalem Verhältnisse stehen. Dann sei $m$ derjenige positive Factor, für den $m\alpha$, $m\beta$ ganze Zahlen ohne gemeinsamen Theiler sind; der Gitterpunkt $x = -m\beta$, $y = m\alpha$ wird dasjenige Paar auf $\xi = 0$ anzeigen, für welches $\operatorname{abs} \eta$ am kleinsten ausfällt, offenbar gleich
\[m(\alpha\delta - \beta\gamma) = m;\]
und es kann danach ein $\{\lambda, \mu\}$ gewiss nur in dem Falle ein freies sein, wenn $\mu \leq m$ ist. Stehen $\alpha$ und $\beta$ nicht in rationalem Verhältnisse, so werde $m = \infty$ gesetzt.

Stehen $\gamma$ und $\delta$ in rationalem Verhältnisse, so sei $l$ derjenige positive Factor, für den $l\gamma$, $l\delta$ ganze Zahlen ohne gemeinsamen Theiler sind, anderenfalls sei $l = \infty$. Sind $l$ und $m$ beide endlich, so sind $m\alpha$, $m\beta$, $l\gamma$, $l\delta$ sämmtlich ganze Zahlen und ist dann auch $lm(\alpha\delta - \beta\gamma) = lm$ eine ganze Zahl. In allen Fällen ist also $lm > 1$\Sic{39}.

\FA{45-B}{\itshape (B) In einem freien $\{\lambda, \mu\}$ ist immer $\lambda \leq l$, $\mu \leq m$.\par}

Ein $\{\lambda, \mu\}$ hat in $x$, $y$ den Inhalt $4\lambda\mu$. Die Grundlage für die folgende Untersuchung nun bilden die Ergebnisse aus \Go{\Here-40}{37.}, deren wichtigstes sich so aussprechen lässt:

\FA{45-C}{\itshape (C) Für ein freies $\{\lambda, \mu\}$ ist immer $\lambda\mu \leq 1$.\par}

Es wurde in \Go{\Here-40}{37.} weiter gefragt, wann sich für ein freies $\{\lambda, \mu\}$ insbesondere $\lambda\mu = 1$ herausstellt. Es zeigte sich, dass $\left\{l, \frac{1}{l}\right\}$ und $\left\{\frac{1}{m}, m\right\}$ --- bei endlichem $l$, beziehlich endlichem $m$, von diesen Parallelogrammen soll nur unter diesen stillschweigenden Voraussetzungen gehandelt werden --- freie $\{\lambda, \mu\}$ vorstellen, und dass man für jedes andere freie $\{\lambda, \mu\}$ immer $\lambda\mu < 1$ hat. --- Nach \FR{45-B}{(B)} und infolge \Pg{149}der Existenz dieser zwei \Example{26}freien Parallelogramme wird in jedem äussersten $\{\lambda, \mu\}$ ferner $\lambda \geq \frac{1}{m}$, $\mu \geq \frac{1}{l}$ sein.

Wenn $lm = 1$ ist, hat man in $\left\{l, \frac{1}{l}\right\}$ und $\left\{\frac{1}{m}, m\right\}$ nur \emph{ein} Parallelogramm; dieses enthält dann zwei Paare von Gitterpunkten in den Mitten der Seiten und zwei Paare in den Ecken, im Ganzen also \emph{vier} Paare, und ist zufolge \FR{45-A}{(A)} und \FR{45-B}{(B)} dann das einzig existirende äusserste $\{\lambda, \mu\}$.

Ist $l$ endlich und $lm > 1$, so enthält $\left\{l, \frac{1}{l}\right\}$ nach den Auseinandersetzungen in \Go{\Here-40}{37.} ein Paar Gitterpunkte in den Mitten der $\xi$-Seiten, im Ganzen also drei Gitterpunkte auf der Linie $\eta = 0$ (für $\xi = -l, 0, l$), sodann zwei Gitterpunkte auf der Seite $\eta = \frac{1}{l}$, einen für einen Werth $\xi = -l^*$, der $> -l$ und $< 0$ ist und den anderen dann für $\xi = l - l^*$, endlich die zu diesen in Bezug auf $\mathfrak{o}$ symmetrischen Gitterpunkte, im Ganzen ausser $\mathfrak{o}$ \emph{drei} Paare, keinen Punkt darunter in einer Ecke. Nach der hier auseinandergesetzten Beschaffenheit ist $\left\{l, \frac{1}{l}\right\}$ immer ein äusserstes $\{\lambda, \mu\}$. --- Entsprechendes gilt von $\left\{\frac{1}{m}, m\right\}$\Sic{40}

Ein freies $\{\lambda, \mu\}$ endlich, in welchem $\lambda\mu < 1$ ist, enthält nach \Go{\Here-40}{37.} niemals mehr als zwei Paare von Gitterpunkten. Danach wird nun ein jedes äusserste $\{\lambda, \mu\}$, für das man $\lambda < l$, $\mu < m$ hat und für welches dann durchaus $\lambda\mu < 1$ sein muss, genau \emph{zwei} Paare von Gitterpunkten enthalten, auf jeder Seite je einen Gitterpunkt und zwar niemals in einer Ecke, noch in der Mitte der Seite. Theilt man dann ein solches $\{\lambda, \mu\}$ durch die Linien $\xi = 0$ und $\eta = 0$ in vier Quadranten, so liegt also keiner jener vier Gitterpunkte auf der Grenze zweier dieser Quadranten, und \emph{es können} auch \emph{niemals zwei der vier Gitterpunkte in denselben Quadranten fallen}, also gleiche Vorzeichen sowohl von $\xi$ wie von $\eta$ ergeben, denn wären $x = p$, $y = q$; $x = r$, $y = s$ zwei Punkte unter ihnen in demselben Quadranten, so würde $x = r - p$, $y = s - q$ sich als ein Gitterpunkt im \emph{Inneren} von $\{\lambda, \mu\}$ erweisen, dabei aber von $\mathfrak{o}$ verschieden sein.

\AtKey{\Here-sub-45-III}III. (\emph{Die Existenz mindestens eines äussersten} $\{\lambda, \mu\}$) Es sei $\mu$ irgend ein positiver Werth $< m$, und es enthalte ein $\{\lambda, \mu\}$ mit diesem Werthe $\mu$ \emph{abgesehen von den $\xi$-Seiten} noch irgend welche Gitterpunkte ausser $\mathfrak{o}$, also mit Beträgen $\operatorname{abs} \xi$, die $< \lambda$ sind, wie dies nach \Go{\Here-sub-45-II}{II}. sicher bei einem Werthe $\lambda \geq \frac{1}{\mu}$ immer der Fall sein wird. Die betreffenden Gitterpunkte werden dabei jedesmal in endlicher An\Pg{150}zahl vorhanden und wird wegen $\mu < m$ für sie durchweg $\operatorname{abs} \xi > 0$ sein. Es sei $\lambda'$ der kleinste bei ihnen vorkommende Werth von $\operatorname{abs} \xi$; dann ist $\{\lambda', \mu\}$ in $\{\lambda, \mu\}$ enthalten und hat mindestens ein Paar von Gitterpunkten auf seinen $\xi$-Seiten, aber kein Paar ausserhalb derselben liegen, ist somit ein specielles \emph{freies} Parallelogramm. Diese Herleitung von $\{\lambda', \mu\}$ aus $\{\lambda, \mu\}$ möge das \emph{\Example{38}Senken} der $\xi$-Seiten heissen.

Enthält ein \emph{freies} $\{\lambda, \mu\}$ \emph{kein} Paar Gitterpunkte, für das $\operatorname{abs} \xi < \lambda$ ist, so hat man nach \Go{\Here-sub-45-II}{II}. gewiss $\mu < \frac{1}{\lambda}$ und ist also $\{\lambda, \mu\}$ in $\left\{\lambda, \frac{1}{\lambda}\right\}$ enthalten; letzteres Parallelogramm aber enthält nach \Go{\Here-sub-45-II}{II}. sicher von $\mathfrak{o}$ verschiedene Gitterpunkte auch noch ausserhalb seiner $\xi$-Seiten, und für alle diese Gitterpunkte in ihm ist dann nothwendig $\operatorname{abs} \eta > \mu$ und es sei $\mu_1$ der kleinste bei diesen Punkten anzutreffende Werth von $\operatorname{abs} \eta$. Dann ist $\{\lambda, \mu\}$ also in $\{\lambda, \mu_1\}$ enthalten, und letzteres Parallelogramm ebenfalls noch frei, aber mit Gitterpunkten auf seinen $\eta$-Seiten, und ausserhalb der Ecken, versehen. Dieser Uebergang von $\{\lambda, \mu\}$ zu $\{\lambda, \mu_1\}$ heisse das \emph{Heben} der $\eta$-Seiten.

Entsprechend mögen die Operationen des Senkens der $\eta$-Seiten und des Hebens der $\xi$-Seiten definirt werden.

Ist jetzt $\lambda$ ein beliebiger positiver Werth $< l$, so kann man mit $\left\{\lambda, \frac{1}{\lambda}\right\}$ das Senken der $\eta$-Seiten vornehmen, es entstehe $\{\lambda, \mu\}$; dieses stellt sich dann als ein freies Parallelogramm dar und enthält ausser in $\mathfrak{o}$ noch Gitterpunkte auf den $\eta$-Seiten. Enthält es diese Gitterpunkte \emph{ausschliesslich} in Ecken, so entsteht weiter aus $\{\lambda, \mu\}$ durch Heben der $\eta$-Seiten ein $\{\lambda, \mu_1\}$, das offenbar ein äusserstes sein wird. Enthält aber $\{\lambda, \mu\}$ auch Gitterpunkte, für die $\operatorname{abs} \xi < \lambda$, $\operatorname{abs} \eta = \mu$ ist, so ist jedes $\{\lambda_0, \mu_0\}$, wofür $\lambda_0 \geq \lambda$, $\mu_0 > \mu$ ist, sicher kein freies Parallelogramm; dann entsteht aus $\{\lambda, \mu\}$ durch Heben der $\xi$-Seiten ein $\{\lambda_1, \mu\}$, das sich als ein äusserstes darstellt, und kann es der eben gemachten Bemerkung zufolge kein äusserstes $\{\lambda_0, \mu_0\}$ geben, wofür $\lambda_1 > \lambda_0 \geq \lambda$ wäre, indem für ein solches dann nach \FR{45-A}{(A)} $\mu_0 > \mu$ sein müsste. Beachtet man noch das Parallelogramm $\left\{l, \frac{1}{l}\right\}$, so ist nun bewiesen:

\FA{45-D}{\itshape (D) Ist $\lambda$ irgend ein positiver Werth $\leq l$, so giebt es immer ein bestimmtes äusserstes $\{\lambda_1, \mu_1\}$, worin $\lambda_1 \geq \lambda$ und dabei möglichst klein ist.\par}

Ist $lm > 1$, so kann man $\lambda$ gleichzeitig $> \frac{1}{m}$ und $\leq l$ annehmen, \Pg{151}und giebt es dann also noch mindestens ein von $\left\{\frac{1}{m}, m\right\}$ verschiedenes \Example{10}äusserstes Parallelogramm.

\AtKey{\Here-sub-45-IV}IV. (\emph{Die \Example{44}Kette der äussersten Parallelogramme.}) Es möge $lm > 1$ vorausgesetzt werden. Ist dann $\{\lambda, \mu\}$ ein solches \emph{äusserstes} Parallelogramm, worin $\lambda > \frac{1}{m}$ (also $\mu < m$ nach \FR{45-A}{(A)}) ist, so entsteht daraus durch Senken der $\xi$-Seiten ein $\{\lambda', \mu\}$, das ausser in $\mathfrak{o}$ nur in Ecken Gitterpunkte enthält, und ist alsdann ein jedes $\{\lambda^0, \mu_0\}$, worin $\lambda^0 > \lambda'$, $\mu_0 > \mu$ ist, gewiss kein freies Parallelogramm. Aus $\{\lambda', \mu\}$ entsteht dann weiter durch Heben der $\eta$-Seiten ein $\{\lambda', \mu_1\}$, das wieder ein äusserstes ist, und giebt es kein äusserstes $\{\lambda^0, \mu_0\}$, worin $\lambda > \lambda^0 > \lambda'$ (oder $\mu < \mu_0 < \mu_1$) wäre. Denn hätte man dabei $\mu_0 \leq \mu$ (oder bei der anderen Annahme $\lambda^0 \leq \lambda'$), so wäre $\{\lambda^0, \mu_0\}$ in $\{\lambda, \mu\}$ (oder aber in $\{\lambda', \mu_1\}$) enthalten im Widerspruche mit \FR{45-A}{(A)}, und anderenfalls wäre $\{\lambda^0, \mu_0\}$ nicht einmal ein freies Parallelogramm. Damit ist nun gezeigt:

\FA{45-E}{\itshape (E) Zu jedem äussersten $\{\lambda, \mu\}$, worin $\lambda > \frac{1}{m}$ ist, giebt es ein bestimmtes anderes äusserstes $\{\lambda', \mu_1\}$, worin $\lambda' < \lambda$ und dabei möglichst gross ist.\par}

So wird im Falle eines endlichen $l$ zu $\{\lambda, \mu\} = \left\{l, \frac{1}{l}\right\}$, wenn $l'$ den kleinsten Werth unter den in \Go{\Here-sub-45-II}{II}. erwähnten Grössen $l^*$, $l - l^*$ bedeutet, $\lambda' = l'$ gehören und somit jedenfalls $l' \geq \frac{1}{m}$ sein. Entweder ist nun $l^* = l - l^* = \frac{1}{2} l = l'$; in diesem Falle enthält $\left\{l', \frac{1}{l}\right\}$ in allen vier Ecken Gitterpunkte, und kann daraus durch Heben der $\eta$-Seiten nach den Bemerkungen in \Go{\Here-sub-45-II}{II}. nur $\left\{\frac{1}{m}, m\right\}$ hervorgehen, ist dann also $l' = \frac{1}{m}$, $lm = 2$. Oder es ist $l' < \frac{1}{2} l$ und um so mehr dann $lm > 2$. --- Indem aus einem freien $\{\lambda, \mu\}$, welches Gitterpunkte in Ecken und nur in solchen enthält, durch Heben der $\xi$-Seiten immer ein äusserstes Parallelogramm entsteht, leuchtet nach diesen Umständen ein, dass ein derartiges freies $\{\lambda, \mu\}$, wenn $lm > 2$ ist, immer nur in \emph{zwei} Ecken Gitterpunkte enthalten kann, während im Falle $lm = 2$ das Parallelogramm $\left\{\frac{1}{2} l, \frac{1}{2} m\right\}$ das einzige mit Gitterpunkten in Ecken und zwar in allen \emph{vier} Ecken sein wird.

\FA{45-F}{\itshape (F) Sind $w$ und $W$ irgend zwei positive Werthe und ist $w \leq W$, so kann es nur eine endliche Anzahl von äussersten $\{\lambda, \mu\}$ geben, für welche $w \leq \lambda \leq W$ ist.\par}

\Pg{152}Denn indem man für ein äusserstes $\{\lambda, \mu\}$ immer $\mu \leq \frac{1}{\lambda}$ hat, müssen die fraglichen Parallelogramme sämmtlich in $\left\{W, \frac{1}{w}\right\}$ enthalten sein, und kann danach der Parameter $\lambda$ für sie nur Werthe von $\operatorname{abs} \xi$ für Paare von Gitterpunkten in letzterem Parallelogramm erlangen; in diesem aber liegen nur eine endliche Anzahl von Gitterpunkten.

Nach diesen Sätzen ist nun einleuchtend, dass man alle vorhandenen äussersten $\{\lambda, \mu\}$ in bestimmter Weise nach abnehmendem $\lambda$ (wachsendem $\mu$) ordnen kann, und dass dann zwei beliebig gegebene äusserste $\{\lambda, \mu\}$ in dieser Reihe, von welcher als der \emph{Kette} der äussersten $\{\lambda, \mu\}$ gesprochen werden soll, immer entweder benachbart oder doch nur durch eine \emph{endliche} Anzahl von Gliedern getrennt sein werden. Diese Kette weist ein bestimmtes erstes Glied in $\left\{l, \frac{1}{l}\right\}$ auf, wenn $l$ endlich ist, ein bestimmtes letztes in $\left\{\frac{1}{m}, m\right\}$, wenn $m$ endlich ist, sie hat kein erstes Glied, wenn $l = \infty$, kein letztes, wenn $m = \infty$ ist, und für $l = \infty$, $m = \infty$ ist sie nach beiden Enden unbegrenzt. Von zwei in der Kette benachbarten Parallelogrammen möge das mit grösserem $\lambda$ als das vorangehende, das mit kleinerem $\lambda$ als das folgende bezeichnet werden.

\AtKey{\Here-sub-45-V}V. (\emph{Analytischer Charakter der Kettenglieder und der Kette.}) Die Fälle $lm = 1$ und $lm = 2$ sind durch bisherige Bemerkungen bereits im Wesentlichen erledigt, und es werde von nun an $lm > 2$ vorausgesetzt.

Ist $l$ endlich, so befindet sich in $\left\{l, \frac{1}{l}\right\}$ ein bestimmter Gitterpunkt $x = p$, $y = q$ in der Mitte der Seite $\xi = l$ und auf der Seite $\eta = \frac{1}{l}$ ein bestimmter Gitterpunkt $x = r$, $y = s$, für den $\operatorname{abs} \xi = l' > 0$ und $< \frac{1}{2} l$ ist. Durch die Substitution $x = pX + rY$, $y = qX + sY$, es soll dafür auch kurz „durch $\begin{pmatrix} p, & r \\ q, & s \end{pmatrix}$“ gesagt werden, erhält man dann
\[\xi = lX + \iota l' Y, \; \eta = \frac{1}{l} Y \quad \left(\iota = \pm 1, \; 0 < l' < \frac{1}{2} l\right)\]
und findet dabei offenbar $ps - qr = 1$.

Ebenso entnimmt man, wenn $m$ endlich ist, aus $\left\{\frac{1}{m}, m\right\}$ eine bestimmte ganzzahlige Substitution $\begin{pmatrix} p, & r \\ q, & s \end{pmatrix}$ mit der Determinante 1, welche \Pg{153}
\[\xi = \frac{1}{m} X, \quad \eta = -\iota m' X + m Y \qquad \left(\iota = \pm 1,\ 0 < m' < \frac{1}{2} m\right)\]
hervorbringt.

Ein äusserstes $\{\lambda, \mu\}$, welches weder erstes noch letztes Glied der Kette ist, enthält einen bestimmten Gitterpunkt $x = p$, $y = q$ auf der Seite $\xi = \lambda$ und einen bestimmten Gitterpunkt $x = r$, $y = s$ auf der Seite $\eta = \mu$. Indem diese Punkte nicht in den Mitten der Seiten liegen, ist für den ersteren $\eta$, für den letzteren $\xi$ von Null verschieden; man setze für diesen $\xi = \iota\lambda'$ ($\iota = \pm 1$, $\lambda' > 0$), so wird für jenen, indem $p$, $q$ und $\iota r$, $\iota s$ nicht in demselben der durch die Linien $\xi = 0$, $\eta = 0$ gebildeten vier Quadranten von $\{\lambda, \mu\}$ liegen, $\eta = -\iota\mu'$ ($\mu' > 0$) sein müssen. Indem ferner die Punkte nicht in Ecken liegen, hat man $\lambda' < \lambda$, $\mu' < \mu$. Nun ergiebt sich
\[\begin{vmatrix} \alpha, & \beta \\ \gamma, & \delta \end{vmatrix} \begin{vmatrix} p, & r \\ q, & s \end{vmatrix} = \begin{vmatrix} \lambda, & \iota\lambda' \\ -\iota\mu', & \mu \end{vmatrix},\ ps - qr = \lambda\mu + \lambda'\mu'.\]
Danach ist zunächst $ps - qr$ positiv. Aus $\lambda'\mu' < \lambda\mu$ und $\lambda\mu < 1$ (vgl. \Go{\Here-sub-45-II}{II}) folgt sodann
\[ps - qr < 2\lambda\mu < 2\]
und daraus, indem $ps - qr$ eine positive ganze Zahl vorstellt, $ps - qr = 1$, und nebenbei noch $\lambda\mu > \frac{1}{2}$. Es ist so in bestimmter Weise jedem äussersten Parallelogramm je eine ganzzahlige Substitution mit der Determinante 1 zugeordnet. Es besteht nun der wichtige Satz:

\FA{45-G}{\itshape (G) Erlangen $\xi$, $\eta$ durch eine ganzzahlige Substitution $\begin{pmatrix} p, & r \\ q, & s \end{pmatrix}$ mit der Determinante 1 Ausdrücke
\[\xi = \lambda X + \iota\lambda' Y, \quad \eta = -\iota\mu' X + \mu Y,\]
in welchen $\iota = \pm 1$, $\lambda > 0$ und ferner entweder $\mu' = 0$, $0 < \frac{\lambda'}{\lambda} < \frac{1}{2}$ oder $0 < \frac{\lambda'}{\lambda} < 1$, $0 < \frac{\mu'}{\mu} < 1$ oder $\lambda' = 0$, $0 < \frac{\mu'}{\mu} < \frac{1}{2}$ ist, so \textup{ist zunächst wegen $1 = \lambda\mu \left(1 + \frac{\lambda'\mu'}{\lambda\mu}\right)$ auch $\mu > 0$ und} ist sodann immer $\{\lambda, \mu\}$ ein äusserstes Parallelogramm und $\begin{pmatrix} p, & r \\ q, & s \end{pmatrix}$ die dazu gehörige Substitution.\par}

Man sieht sofort, dass und wie $x = p$, $y = q$ und $x = r$, $y = s$ auf den Seiten dieses $\{\lambda, \mu\}$ liegen, und braucht bloss noch gezeigt zu werden, dass kein Gitterpunkt ausser $\mathfrak{o}$ in's \emph{Innere} dieses $\{\lambda, \mu\}$ fällt. Nun entsprechen vermöge der vorausgesetzten Substitution den \Pg{154}von 0, 0 verschiedenen ganzzahligen Systemen $x$, $y$ ebensolche Systeme $X$, $Y$, und dass man für letztere niemals gleichzeitig
\[\operatorname{abs}(\lambda X + \iota\lambda' Y) < \lambda, \quad \operatorname{abs}(-\iota\mu' X + \mu Y) < \mu\]
haben kann, folgt zunächst, wenn $\mu' = 0$ oder $\lambda' = 0$ oder $X = 0$ oder $Y = 0$ ist, allein aus dem Umstande, dass eine von Null verschiedene ganze Zahl immer einen absoluten Betrag $\geq 1$ hat, und wenn alle diese Grössen von Null verschieden sind, unter weiterer Berücksichtigung des Umstandes, dass dann entweder $\frac{\iota\lambda' Y}{\lambda X}$ oder aber $\frac{-\iota\mu' X}{\mu Y}$ positiv ist.

Die in diesen Substitutionen auftretenden Zahlenpaare $r$, $s$ für sich sind vollständig durch ihre Eigenschaften charakterisirt, dass für sie erstens $\eta > 0$ ist und es zweitens zu einem solchen Zahlenpaare $r$, $s$ niemals ein, von 0, 0, von $r$, $s$ und $-r$, $-s$ verschiedenes Zahlenpaar $x$, $y$ giebt, für das sowohl $\operatorname{abs} \xi$, wie $\operatorname{abs} \eta$ nicht grösser ausfielen als für $r$, $s$. Denn kommen irgend zwei Zahlen $r$, $s$ diese Eigenschaften zu, so hat man, wenn für sie $\xi = 0$ ausfällt, indem der zweiten Eigenschaft wegen $r$, $s$ sicher ohne gemeinsamen Theiler sind, in ihnen offenbar die Werthe $r$, $s$ aus der letzten Substitution der Kette; und anderenfalls sei für diese Zahlen $\xi = \iota\lambda'$ ($\iota = \pm 1$, $\lambda' > 0$) und $\eta = \mu$, so bedeutet die zweite Eigenschaft, dass $\{\lambda', \mu\}$ ausser in $\mathfrak{o}$ nur in den Ecken $r$, $s$ und $-r$, $-s$ Gitterpunkte enthält, und entsteht daraus dann durch Heben der $\xi$-Seiten ein äusserstes $\{\lambda, \mu\}$, in dessen Substitution $r$, $s$ als die zweite Verticalreihe eingehen.

Die Uebertragung der Sätze aus \Go{\Here-sub-45-II}{II}. auf solche Parallelogramme, welche die Linien $\xi = 0$ und $\eta = 0$ zu \emph{Diagonalen} haben, führt mittelst der in \Go{\Here-sub-38-II}{38. II.} bezeichneten Schlüsse dazu, dass man immer ganze Zahlen $r$, $s$ ohne gemeinsamen Theiler finden kann, für welche $\eta > 0$, $\operatorname{abs} \xi\eta \leq \frac{1}{2}$ ist (und zwar so, dass noch $\operatorname{abs} \xi$ unter einer beliebig gegebenen positiven Grösse liegt). Ein Zahlenpaar $r$, $s$ solcher Art nun trägt regelmässig auch den zuletzt besprochenen Charakter. Es ist das evident, wenn man $\xi = 0$ für diese Zahlen $x = r$, $y = s$ hat; anderenfalls sei für sie $\xi = \iota\lambda'$ ($\iota = \pm 1$, $\lambda' > 0$), $\eta = \mu$, so kann $\{\lambda', \mu\}$ ausser in $\mathfrak{o}$ und in seinen zwei Ecken $r$, $s$ und $-r$, $-s$ wegen der Voraussetzung $lm > 2$ nicht \emph{bloss} noch in seinen zwei anderen Ecken Gitterpunkte enthalten, und enthielte $\{\lambda'\ \mu\}$\Sic{41} sonst wo ein Paar Gitterpunkte $p$, $q$; $-p$, $-q$, so wäre dies, da $r$, $s$ ohne gemeinsamen Theiler vorausgesetzt sind, sicher nicht auf der Diagonale durch $r$, $s$ und $-r$, $-s$ der Fall, und fände sich deshalb der Inhalt \Pg{155}$\pm 2(ps - qr)$ des Parallelogramms mit $r$, $s$; $-r$, $-s$; $p$, $q$; $-p$, $-q$ als Ecken von Null verschieden, also mindestens $= 2$, andererseits aber wäre dieser Inhalt kleiner als der Inhalt von $\{\lambda', \mu\}$, also $< 4\lambda'\mu$, während doch $4\lambda'\mu \leq 2$ sein sollte. ---

Nun seien $\begin{pmatrix} p, & r \\ q, & s \end{pmatrix}$, $\begin{pmatrix} p', & r' \\ q', & s' \end{pmatrix}$ zwei Substitutionen zu irgend zwei \emph{aufeinander folgenden} Gliedern der Kette, und durch die erste erhalte man:
\[\xi = \lambda X + \iota\lambda' Y, \quad \eta = -\iota\mu' X + \mu Y,\]
so ist, weil $\{\lambda, \mu\}$ nicht das letzte Glied der Kette vorstellt, gewiss $\lambda' > 0$. Auf $\{\lambda, \mu\}$ folgt dann in der Kette ein $\{\lambda', \mu_1\}$, und zwar so, dass der Punkt $p'$, $q'$ mit $r$, $s$ oder mit $-r$, $-s$ identisch ist; da man $\xi > 0$ für $p'$, $q'$ haben muss, so wird danach $p' = \iota r$, $q' = \iota s$ sein, und die zweite Substitution deshalb für $\xi$, $\eta$ Ausdrücke
\[\xi = \lambda' X' - \iota\lambda'' Y', \quad \eta = \iota\mu X' + \mu_1 Y'\]
hervorbringen. Es geht so zunächst das aus den Grössen $\iota\lambda'$ und $-\iota\mu'$ abgeleitete Vorzeichen $\iota$ in der Kette von Glied zu Glied in den entgegengesetzten Werth über. Die Transformation der zuerst hingeschriebenen Ausdrücke für $\xi$, $\eta$ in diese anderen geschieht nun durch
\[\begin{aligned}{}&\begin{pmatrix} \lambda, & \iota\lambda' \\ -\iota\mu', & \mu \end{pmatrix}^{-1} \begin{pmatrix} \lambda', & -\iota\lambda'' \\ \iota\mu, & \mu_1 \end{pmatrix} = \begin{pmatrix} p, & r \\ q, & s \end{pmatrix}^{-1} \begin{pmatrix} p', & r' \\ q', & s' \end{pmatrix} \\ &= \begin{pmatrix} s, & -r \\ -q, & p \end{pmatrix} \begin{pmatrix} \iota r, & r' \\ \iota s, & s' \end{pmatrix} = \begin{pmatrix} 0, & -\iota \\ \iota, & -qr' + ps' \end{pmatrix}; \end{aligned}\]
man setze die ganze Zahl $-qr' + ps' = g'$. Aus
\[\begin{pmatrix} \lambda', & -\iota\lambda'' \\ \iota\mu, & \mu_1 \end{pmatrix} = \begin{pmatrix} \lambda, & \iota\lambda' \\ -\iota\mu', & \mu \end{pmatrix} \begin{pmatrix} 0, & -\iota \\ \iota, & g' \end{pmatrix}\]
folgt sodann $\lambda'' = \lambda - \lambda' g'$, $\mu_1 = \mu' + \mu g'$, und die Bedingung $0 \leq \lambda'' < \lambda'$ zeigt, dass $g'$ sich vollkommen bestimmt als die \emph{grösste in $\frac{\lambda}{\lambda'}$ enthaltene ganze Zahl}. Man merke noch die Beziehung
\FA{45-H}\[\frac{\lambda'}{\lambda} = \frac{1}{g' + \frac{\lambda''}{\lambda'}} \tag{H}\]
an. War $\{\lambda, \mu\}$ erstes Glied der Kette, so folgt aus $\lambda' < \frac{1}{2}\lambda$ und, wenn $\{\lambda', \mu_1\}$ letztes Glied der Kette wird, aus $\lambda'' = 0$, $\lambda' < \lambda$, dass dann $g' \geq 2$ sein muss, endlich, wenn die ganze Kette nur aus $\{\lambda, \mu\}$ und $\{\lambda', \mu_1\}$ besteht, aus $\lambda'' = 0$, $\lambda' < \frac{1}{2}\lambda$ (der Voraussetzung $lm > 2$ entsprechend) noch $g' \geq 3$. Der Fortgang in der Kette von irgend \Pg{156}einem Gliede aus nach dem $\xi$-\emph{Ende} hin, das soll heissen, nach dem Ende der Kette hin, wo $\lambda$ abnimmt, hängt so von der Gleichung $\xi = 0$ und von der zu dem Gliede gehörigen Substitution $\begin{pmatrix} p, & r \\ q, & s \end{pmatrix}$ ab, weiter aber kommen $\xi$, $\eta$ dabei nicht in Betracht.

Zu bemerken ist noch, dass, wenn sich $\xi$, $\eta$ oder $\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}$ durch $\begin{pmatrix} p, & r \\ q, & s \end{pmatrix}$ in $\begin{pmatrix} \lambda, & \iota\lambda' \\ -\iota\mu', & \mu \end{pmatrix}$ transformirt, $\begin{pmatrix} \alpha, & -\beta \\ -\gamma, & \delta \end{pmatrix}$ durch $\begin{pmatrix} p, & -r \\ -q, & s \end{pmatrix}$ in $\begin{pmatrix} \lambda, & -\iota\lambda' \\ \iota\mu', & \mu \end{pmatrix}$ übergeht; es geschieht danach in der zu den Formen $\xi^* = \alpha x - \beta y$, $\eta^* = -\gamma x + \delta y$ gehörigen Kette der Fortgang durch genau dieselbe Reihe von ganzen Zahlen $g'$, aber mit den entgegengesetzten Werthen von $\iota$ wie in der Kette zu $\xi$, $\eta$.

\AtKey{\Here-sub-45-VI}\RunIn{VI. (Der Hauptsatz über Ketten.)} Wenn die zu $\xi$, $\eta$ gehörige Kette ein bestimmtes \emph{letztes} Glied hat, so ergeben die Zahlen $r$, $s$ aus der letzten Substitution $\xi = \iota\lambda' = 0$, und ist dann durch das $\xi$-Ende der Kette die Linie $\xi = 0$ vollkommen bestimmt. Nun verlaufe diese Kette \emph{unbegrenzt} nach dem $\xi$-Ende hin, es sollen also $\alpha$ und $\beta$ nicht in rationalem Verhältnisse zu einander stehen. Dann gilt der folgende Satz (welcher weiterhin eine nicht unbedeutende Vereinfachung der bisherigen Darstellung der Theorie der Kettenbrüche ermöglichen wird):

(J) \emph{Ist $\zeta = 0$ die Gleichung irgend einer von $\xi = 0$ und $\eta = 0$ verschiedenen geraden Linie durch den Nullpunkt} --- die Determinante von $\xi$ und $\zeta$ sei wieder gleich 1 ---, \emph{so kann man in den zu $\xi$, $\eta$ und zu $\xi$, $\zeta$ gehörigen Ketten immer irgend zwei Glieder finden, welchen dieselbe Substitution entspricht.} Indem der Fortgang von diesen Gliedern nach dem $\xi$-Ende hin für jede Kette nur von der betreffenden Substitution und von $\xi$ abhängt, stimmen dann von zwei solchen Gliedern an die Ketten in ihren aufeinanderfolgenden Substitutionen nach dem $\xi$-Ende hin vollständig überein.

Man wird nämlich $\zeta = \eta + \sigma\xi$ mit irgend einer von Null verschiedenen Constante $\sigma$ haben. Es sei $\bar{\varrho}$ irgend eine positive Constante, so wird durch die drei Linien $\eta = 0$, $\zeta = 0$, $\xi = \bar{\varrho}$ ein Dreieck mit einer Ecke in $\mathfrak{o}$ bestimmt, und, je nachdem $\sigma > 0$ oder $< 0$ ist, wird man entweder in diesem Dreiecke $\eta \leq 0$, $\zeta \geq 0$ und in dem dazu in Bezug auf $\mathfrak{o}$ symmetrischen Dreiecke $\eta \geq 0$, $\zeta \leq 0$ oder das Umgekehrte haben. Diese Dreiecke enthalten nun ausser $\mathfrak{o}$ sicher nur eine endliche Anzahl von Gitterpunkten; es werde dann, wenn über\Pg{157}haupt solche Punkte darin anzutreffen sind, $\varrho$ gleich dem \emph{kleinsten} bei diesen Punkten vorkommenden Werthe von $\operatorname{abs} \xi$ gesetzt, anderenfalls aber setze man $\varrho = \bar{\varrho}$. Dann sind bei jedem von $\mathfrak{o}$ verschiedenen Gitterpunkte, für welchen $\operatorname{abs} \xi < \varrho$ ist, nothwendig immer sowohl $\eta$ wie $\zeta$ von Null verschieden und beide von \emph{gleichem} Vorzeichen.

Nun nimmt in der zu $\xi$, $\eta$ gehörigen Kette von äussersten $\{\lambda, \mu\}$ nach dem $\xi$-Ende hin der Parameter $\lambda$ beständig ab und sinkt, während diese Kette unbegrenzt verläuft, dem Satze \FR{45-F}{(F)} zufolge, von welchem Gliede man auch ausgeht, unter eine gegebene positive Grösse immer schon nach einer endlichen Anzahl von Gliedern. Man wird daher unter den Substitutionen dieser Kette nach \FR{45-F}{(F)} immer leicht eine solche, $\begin{pmatrix} p, & r \\ q, & s \end{pmatrix}$, ermitteln können, welche Ausdrücke
\[\xi = \lambda X + \iota\lambda' Y, \quad \eta = -\iota\mu' X + \mu Y\]
hervorbringt, wobei $\lambda + \lambda' < \varrho$ ist. Schreibt man alsdann den durch diese Substitution aus $\zeta$ hervorgehenden Ausdruck
\[\zeta = -\iota\nu' X + \nu Y,\]
so hat man für $X = -\iota$, $Y = 0$; $X = \iota$, $Y = 1$:
\[\xi = -\iota\lambda, \; \eta = \mu', \; \zeta = \nu'; \quad \xi = \iota(\lambda + \lambda'), \; \eta = \mu - \mu', \; \zeta = \nu - \nu';\]
danach ist wegen $\lambda < \varrho$ zunächst $\mu'$ von Null verschieden, $\{\lambda, \mu\}$ also gewiss nicht erstes Glied der zu $\xi$, $\eta$ gehörigen Kette. Indem dann $\mu' > 0$ und $\mu - \mu' > 0$ ist, folgt wegen $\lambda + \lambda' < \varrho$ weiter $\nu' > 0$ und $\nu - \nu' > 0$, und damit erweist sich nach dem Satze \FR{45-G}{(G)} endlich $\begin{pmatrix} p, & r \\ q, & s \end{pmatrix}$ auch als Substitution der zu $\xi$, $\zeta$ gehörigen Kette.

Zufolge der über $\xi$ hier gemachten Voraussetzung ($m = \infty$) ist sicher $\alpha$ von Null verschieden, und man wird nun z. B., wenn $\eta$ nicht selbst $= \frac{y}{\alpha}$, also $\gamma = 0$ ist, $\zeta = \eta - \frac{\gamma}{\alpha}\xi = \frac{y}{\alpha}$ nehmen können. Der letzte Satz ergiebt dann, indem man noch die Ungleichung $\lambda'\nu < 1$ (vgl. \Go{\Here-sub-45-II}{II}.) hinzunimmt, dass in den Substitutionen $\begin{pmatrix} p, & r \\ q, & s \end{pmatrix}$ der zu $\xi$, $\eta$ gehörigen Kette nach dem $\xi$-Ende hin von einem geeignet gewählten Gliede an $\frac{s}{\alpha}$ immer $> 0$ ist und beständig zunimmt und ferner $\frac{s}{\alpha}(\alpha r + \beta s)$, absolut genommen, beständig $< 1$, also $\frac{r}{s} + \frac{\beta}{\alpha}$, absolut genommen, $< \frac{1}{s^2}$ ist. Danach bestimmt sich durch den Verlauf der Kette nach dem $\xi$-Ende hin das Verhältniss $\frac{\beta}{\alpha}$, also die Linie $\xi = 0$, mit immer grösserer Genauigkeit.

\Pg{158}Geht man von solchen Ausdrücken für $\xi$, $\eta$ aus, wie sie einem Kettengliede selbst entsprechen, $\xi = \lambda X + \iota\lambda' Y$, $\eta = -\iota\mu' X + \mu Y$, so wird eine Substitution aus der Kette einfach $\begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix}$, und ergiebt das letzte Resultat, dass durch die ganzen Zahlen $g'$, $g''$, $\ldots$, welche von da an den Fortgang in der Kette nach dem $\xi$-Ende hin vermitteln, das Verhältniss $\frac{\lambda'}{\lambda}$ vollkommen bestimmt ist. Ist nun $\Xi$, $\Eta$ irgend ein anderes System von zwei Formen mit der Determinante $1$, und soll in der zu $\Xi$, $\Eta$ gehörigen Kette der Fortgang von irgend einem Gliede an nach dem $\Xi$-Ende durch genau dieselbe Reihe von Zahlen $g'$, $g''$, $\ldots$ vermittelt werden, wie in der Kette zu $\xi$, $\eta$ der Fortgang von irgend einem Gliede an nach dem $\xi$-Ende, so wird danach eine ganzzahlige Substitution von der Determinante $1$ existiren müssen, welche $\Xi$ etwa in einen Ausdruck $\tau(\lambda X \pm \iota\lambda' Y)$ überführt, während gleichzeitig $\xi$ sich durch eine zweite solche Substitution in $\lambda X + \iota\lambda' Y$ überführen lässt, und folgt daraus dann immer eine ganzzahlige Substitution von der Determinante $\pm 1$, welche $\Xi = 0$ in $\xi = 0$ transformirt. Umgekehrt, giebt es eine Substitution von letzterer Art, so seien, falls ihre Determinante $-1$ ist, $\Xi^*$, $-\Eta^*$ die Formen, in die $\Xi$, $\Eta$ durch $\begin{pmatrix} 1, & 0 \\ 0, & -1 \end{pmatrix}$ übergehen; man erlangt dann, nöthigenfalls noch durch Zusammensetzung mit $\begin{pmatrix} -1, & 0 \\ 0, & -1 \end{pmatrix}$, immer auch eine ganzzahlige Substitution von der Determinante $1$, welche $\Xi$ oder $\Xi^*$ in $\tau\xi$ transformirt, sodass dabei $\tau > 0$ ist. Durch dieselbe Substitution gehe $\Eta$ beziehlich $\Eta^*$ in $\frac{1}{\tau}\zeta = \frac{1}{\tau}(\eta + \sigma\xi)$ über; die Substitutionen der zu $\Xi$, $\Eta$ oder zu $\Xi^*$, $\Eta^*$ gehörigen Kette sind alsdann die Producte aus dieser Substitution in die Substitutionen der zu $\xi$, $\zeta$ gehörigen Kette, und nun geht mit Rücksicht auf den Satz (J) und noch auf die letzte Bemerkung in \Go{\Here-sub-45-V}{V}. hervor, dass in den zu $\Xi$, $\Eta$ und zu $\xi$, $\eta$ gehörigen Ketten immer sich Glieder bezeichnen lassen, von welchen an in beiden Ketten der Fortgang nach dem $\Xi$\nobreakdash-, beziehlich $\xi$-Ende durch dieselbe Reihe $g'$, $g''$, $\ldots$ erfolgt.

Der Fortgang in einer Kette von einem Gliede zu den vorangehenden wird ähnlich durch eine zweite Reihe von positiven ganzen Zahlen $g_1$, $g_2$, $\ldots$ vermittelt; es leuchtet nun ein, dass dann und nur dann für zwei Ketten, zu zwei Linienpaaren $\Xi = 0$, $\Eta = 0$ und $\xi = 0$, $\eta = 0$ gehörig, die ganzen Reihen $\ldots$ $g_2$, $g_1$, $g'$, $g''$, $\ldots$, von geeigneten Stellen betrachtet, identisch sein werden, wenn mindestens eine ganzzahlige Substitution von der Determinante $\pm 1$ existirt, \Pg{159}welche gleichzeitig $\Xi = 0$ in $\xi = 0$ und $\Eta = 0$ in $\eta = 0$ transformirt.

\AtKey{\Here-sub-45-VII}\RunIn{VII. (Die \Example{58}normalen Kettenbruchentwickelungen.)} Es werde unter $\theta$ zunächst nur eine reelle Grösse von solcher Art verstanden, dass der Ueberschuss von $\theta$ über die grösste in $\theta$ enthaltene ganze Zahl, welche $g$ heissen möge, $> 0$ und $< \frac{1}{2}$ ist, und man betrachte die zu den Formen $\xi = x - \theta y$, $\eta = y$ gehörige Kette. Man hat für sie $l = 1$, $m > 2$, und gehört zu ihrem ersten Gliede $\left\{l, \frac{1}{l}\right\}$ als Substitution offenbar
\[\begin{pmatrix} 1, & g \\ 0, & 1 \end{pmatrix} = \begin{pmatrix} 0, & 1 \\ -1, & 0 \end{pmatrix} \begin{pmatrix} 0, & -1 \\ 1, & g \end{pmatrix},\]
es gehen $\xi$, $\eta$ hierdurch in $X - (\theta - g)Y$, $Y$ über und erhält man $\theta = g + \frac{l'}{l}$; die Substitution zum $(k + 1)$\textsuperscript{ten} Gliede wird sich in der Form
\[\begin{aligned} \begin{pmatrix} p^{(k)}, & r^{(k)} \\ q^{(k)}, & s^{(k)} \end{pmatrix} &= \begin{pmatrix} 0, & 1 \\ -1, & 0 \end{pmatrix} \begin{pmatrix} 0, & -1 \\ 1, & g \end{pmatrix} \begin{pmatrix} 0, & 1 \\ -1, & g' \end{pmatrix} \cdots \times \begin{pmatrix} 0, & -(-1)^k \\ (-1)^k, & g^{(k)} \end{pmatrix} \\ &= \begin{pmatrix} p^{(k-1)}, & r^{(k-1)} \\ q^{(k-1)}, & s^{(k-1)} \end{pmatrix} \begin{pmatrix} 0, & -(-1)^k \\ (-1)^k, & g^{(k)} \end{pmatrix} \end{aligned}\]
darstellen; dabei bedeuten dann $g'$, $\ldots$ $g^{(k)}$ positive ganze Zahlen, und wird speciell $g' \geq 2$ sein. Die wiederholte Anwendung von \FR{45-H}{(H)} führt jedesmal zu einer Relation
\[\begin{array}{lll} \theta = g + \frac{1}{g'} + & & \\ & \ddots & \\ & & + \frac{1}{g^{(k)} + \frac{l^{(k+1)}}{l^{(k)}}} \end{array} \qquad \left( \begin{array}{l} 0 \leq \frac{l^{(k+1)}}{l^{(k)}} \\ 1 < g^{(k)} + \frac{l^{(k+1)}}{l^{(k)}} < g^{(k)} + 1 \end{array} \right)\]

Entweder ist nun $\theta$ \emph{rational} ($m$ endlich), dann hat man für irgend einen Werth $k = h$ einmal $l^{(k+1)} = 0$ und dabei zuletzt jedenfalls $g^{(h)} > 2$\Sic{42}, und man gelangt zu einer endlichen Entwicklung
\[\begin{array}{lll} \theta = g + \frac{1}{g'} + & & \\ & \ddots & \\ & & + \frac{1}{g^{(h)}} \end{array}\]
Es soll für einen solchen Kettenbruch bequemer $(g, g', \ldots g^{(h)})$ geschrieben werden. Oder $\theta$ ist \emph{irrational}, dann wird ein unendlicher Kettenbruch $(g, g', \ldots)$ zu betrachten sein. Die einzelnen Brüche \Pg{160}$(g)$, $(g, g')$, $\ldots$, soweit sie jedesmal zu bilden sind, heissen erster, zweiter, $\ldots$ \emph{\Example{54}Näherungsbruch} dieser Entwicklungen.

Ein Schluss von $k - 1$ auf $k$, durch die Relation
\[(g, g', \ldots g^{(k)}) = g + \frac{1}{(g', \ldots g^{(k)})}\]
vermittelt, führt dazu, dass man
\[(g, g', \ldots g^{(k)}) = \frac{r^{(k)}}{s^{(k)}}\]
hat, wobei $r^{(k)}$. $s^{(k)}$\Sic{43} das in der Formel
\[\begin{pmatrix} -q^{(k)}, & \mp s^{(k)} \\ \pm p^{(k)}, & r^{(k)} \end{pmatrix} = \begin{pmatrix} 0, & \mp 1 \\ \pm 1, & g \end{pmatrix} \times \begin{pmatrix} 0, & \pm 1 \\ \mp 1, & g' \end{pmatrix} \cdots \begin{pmatrix} 0, & \mp(-1)^k \\ \pm(-1)^k, & g^{(k)} \end{pmatrix}\]
liegende Bildungsgesetz befolgen; es ist darin von den doppelten Vorzeichen durchweg das obere oder durchweg das untere zu gebrauchen, welches ist gleichgültig. Danach sind nun die in der $(k + 1)$\textsuperscript{ten} Substitution der obigen Kette $r^{(k)}$, $s^{(k)}$ genannten Zahlen (welche theilerfremd sind und von denen $s^{(k)} > 0$ ist), identisch mit Zähler und Nenner des aus $\theta$ abgeleiteten Bruches $(g, g', \ldots g^{(k)})$; man hat sodann für die Zahlen $p^{(k)}$, $q^{(k)}$ in jener Substitution $p^{(k)} = (-1)^k r^{(k-1)}$, $q^{(k)} = (-1)^k s^{(k-1)}$; es entspricht ferner der absolute Betrag von $\frac{r^{(k)}}{s^{(k)}} - \theta$ derjenigen Grösse für diese Substitution, welche nach den oben gebrauchten Bezeichnungen $\frac{\lambda'}{\mu}$ zu schreiben wäre, und sinkt nun zufolge \Go{\Here-sub-45-VI}{VI}. der Betrag dieser Differenz mit wachsendem $k$ unter jede positive Grösse, convergiren mithin auch im Falle, dass $\theta$ irrational ist, die Brüche $\frac{r^{(k)}}{s^{(k)}}$ gegen den Werth von $\theta$.

Ein \emph{normaler} Kettenbruch soll jeder Kettenbruch $(g, g', g'', \ldots)$ heissen, in welchem $g$ eine beliebige ganze Zahl, $g'$, $g''$, $\ldots$ (die sogenannten \emph{\Example{82}Theilnenner}) positive ganze Zahlen sind und, wenn eine letzte unter ihnen da ist, diese $\geq 2$ ist. Aus dem Umstande, dass ein Quotient zweier positiver Grössen mit wachsendem Nenner abnimmt, mit abnehmenden zunimmt\Sic{44}, erkennt man, das die Näherungsbrüche\Sic{45} $\frac{r^{(k)}}{s^{(k)}}$ eines normalen Kettenbruchs immer folgende Grössenanordnung
\[\frac{r^{(0)}}{s^{(0)}} < \frac{r''}{s''} < \frac{r^{(4)}}{s^{(4)}} < \cdots < \frac{r^{(3)}}{s^{(3)}} < \frac{r'}{s'}\]
zeigen, und dass sie jedenfalls vom $(k + 3)$\textsuperscript{ten} an, und wenn der $(k + 2)$\textsuperscript{te} der letzte (weil dann $g^{(k+1)} > 2$\Sic{46}) ist, gewiss schon von diesem an, \Pg{161}stets zwischen $(g, g', \ldots g^{(k-1)}, g^{(k)})$ und $(g, g', \ldots g^{(k-1)}, g^{(k)} + 1)$, die Grenzen ausgeschlossen, liegen; es ist daraus ersichtlich, dass jede reelle Grösse gewiss nur auf eine Weise sei es nun in einen endlichen normalen Kettenbruch oder in einen unendlichen solchen, dessen Näherungsbrüche gegen die betreffende Grösse convergiren, entwickelt werden kann.

Die Grösse $-\theta$, wenn $\theta$ den eingangs angegebenen Charakter trägt, stellt eine beliebige solche reelle Grösse dar, für welche der Ueberschuss über die grösste in ihr enthaltene ganze Zahl (die hier $-g-1$ sein wird) $> \frac{1}{2}$ ist. Infolge der Identität
\[-\frac{1}{\theta'} = -1 + \frac{1}{1 + \frac{1}{\theta' - 1}}\]
hat man dann für $-\theta$ den normalen Kettenbruch
\[-\theta = -g - 1 + \frac{1}{1 + \frac{1}{g' - 1 + \frac{1}{g'' + \frac{1}{g''' + \ddots}}}}\]
bei welchem immer der $(k + 1)$\textsuperscript{te} Näherungsbruch, von $k + 1 = 2$ an, denselben Nenner und entgegengesetzten Zähler hat wie der $k$\textsuperscript{te} Näherungsbruch des normalen Kettenbruchs für $\theta$. ---

Die Entwicklung einer beliebigen reellen Grösse $\theta$ in einen normalen Kettenbruch bedeutet hiernach dasselbe, wie die Bildung der zu $x - \theta y$, $y$ gehörigen Kette, und man hat nun insbesondere den Satz:

{\itshape (K) Ist $\theta$ eine beliebige reelle Grösse, jedoch weder eine ganze Zahl noch auch die Hälfte einer ganzen Zahl, so sind Zähler und Nenner in den Näherungsbrüchen des normalen Kettenbruchs, in welchen $\theta$ sich verwandeln lässt (vom ersten Näherungsbruche abgesehen, falls der Ueberschuss von $\theta$ über die nächst kleinere ganze Zahl $> \frac{1}{2}$ ist), solche Zahlen $r, s$, dass $s > 0$ ist und es keine, von $0, 0$, von $r, s$ und von $-r, -s$ verschiedenen ganzen Zahlen $x, y$ giebt, für welche $\operatorname{abs}(x - \theta y) \leq \operatorname{abs}(r - \theta s)$ und $0 \leq y \leq s$ wäre, und sie sind zugleich die einzigen Zahlenpaare $r, s$ von diesem Charakter.\par}

Diese schon von Lagrange\footnote{Additions aux éléments d'Algèbre d'Euler, Werke Bd. VII, S. 56.} abgeleitete, aber, wie mir scheint, noch nicht genug gewürdigte Eigenschaft der Näherungsbrüche eines \Pg{162}normalen Kettenbruchs fasst den Begriff einer solchen Entwicklung \emph{unabhängig von dem damit verbundenen Algorithmus}; und diese Aufgabe ist gewiss zuerst zu erledigen, bevor man eine Verallgemeinerung\footnote{Ueber einige bisherige Versuche in dieser Richtung, die jedoch gerade den Algorithmus in den Kettenbrüchen als den Kernpunkt behandeln, s. Bachmann, Vorlesungen über die Natur der Irrationalzahlen, X. Vorl. --- Eine geometrische Versinnlichung der normalen Kettenbrüche, welche mit der im Text gegebenen verwandt ist, aber das wahre Wesen der Näherungsbrüche weniger trifft, hat Herr Poincaré im Journal de l'École Polytechnique, Cah. 47, 1880 und in den Compt. rend. 1884, II angedeutet.} der Ergebnisse der Theorie der Kettenbrüche mit Aussicht auf Erfolg wird unternehmen können.

Indem aus einer Form $X - \Theta Y$ durch eine Substitution $\begin{pmatrix} s, & -r \\ -q, & p \end{pmatrix}$ sich $(q\Theta + s)\left(x - \frac{p\Theta + r}{q\Theta + s} y\right)$ herausstellt, ersieht man aus den Entwicklungen in \Go{\Here-sub-45-VI}{VI}:

{\itshape (L) Die normalen Kettenbrüche für irgend zwei irrationale Grössen $\theta$ und $\Theta$ weisen dann und nur dann von irgend welchen Theilnennern an genau den nämlichen Fortgang von Theilnennern auf, wenn zwischen $\theta$ und $\Theta$ eine Beziehung
\[\theta = \frac{p\Theta + r}{q\Theta + s}\]
mit ganzen Zuhlen\Sic{47} $p, q, r, s$ und mit einer Determinante $ps - qr = \pm 1$ möglich ist.\par}

Es ist im Vorstehenden bisher noch nicht dargethan, dass auch jeder normale Kettenbruch immer eine bestimmte Grösse repräsentirt. Von einem endlichen solchen Kettenbruche ist dies selbstverständlich. Es besteht nun bei einem beliebigen normalen Kettenbruche zwischen den Zählern und Nennern zweier aufeinanderfolgender Näherungsbrüche, z. B. des $k$\textsuperscript{ten} und des $(k + 1)$\textsuperscript{ten}, nach ihrem oben angegebenen Bildungsgesetze immer die Beziehung
\[(-1)^k (r^{(k-1)} s^{(k)} - s^{(k-1)} r^{(k)}) = 1,\]
und erweist sich dadurch die Differenz zwischen $\frac{r^{(k)}}{s^{(k)}}$ und $\frac{r^{(k-1)}}{s^{(k-1)}}$ immer als ein aliquoter Theil von 1. Indem nun, nach der oben bereits festgestellten Anordnung der Näherungsbrüche nach der Grösse, diese Differenz mit wachsendem $k$ jedenfalls beständig abnimmt, muss sie nach der hier für sie gefundenen Beschaffenheit nothwendig nach \emph{Null} convergiren; ebenfalls aus jener Anordnung zeigt sich sodann, \Pg{163}dass die Näherungsbrüche selbst mit wachsendem Index immer gegen eine bestimmte Grösse convergiren.

Ist nun $\begin{pmatrix} \lambda, & \iota\lambda' \\ -\iota\mu', & \mu \end{pmatrix}$ ein Glied aus irgend einer Kette, doch weder erstes noch letztes Glied, so liefern die ganzen Zahlen $\ldots g_2, g_1, g', g'', \ldots,$ welche den Fortgang in der Kette von diesem Gliede aus vermitteln, zwei normale Kettenbruchentwicklungen
\[\frac{\lambda'}{\lambda} = \frac{1}{g' + \frac{1}{g'' + \ddots}}, \quad \frac{\mu'}{\mu} = \frac{1}{g_1 + \frac{1}{g_2 + \ddots}}\]
Indem andererseits nach dem Satze \FR{45-G}{(G)} immer ein Glied einer Kette construirt werden kann, für welches $\frac{\lambda'}{\lambda}, \frac{\mu'}{\mu}$ beliebigen Werthen $> 0$ und $< 1$ gleich werden, geht aus dem letzten Ergebnisse hervor, dass die Reihe der positiven ganzen Zahlen $\ldots g_2, g_1, g', g'', \ldots$ für eine Kette in der That keiner weiteren Beschränkung unterliegt, als dass sie weder mit einer Zahl $= 1$ anfängt noch mit einer Zahl $= 1$ schliesst.

Der Begriff der Kette wäre nun im Grunde identisch mit der Zusammenfassung zweier normaler Kettenbrüche\footnote{Diese Zusammenfassung zweier Kettenbrüche findet sich bereits in den Untersuchungen von Herrn Markoff „Sur les formes quadratiques binaires indéfinies“, Math. Ann. Bd. 15, S. 381.}; diese Zusammenfassung aber wird nützlich besonders durch den Satz (J).

\AtKey{\Here-sub-45-VIII}\RunIn{VIII. (Periodische Ketten.)} Es seien wieder $\xi, \eta$ zwei lineare Formen mit einer Determinante $= 1$, und die Glieder der zu $\xi, \eta$ gehörigen Kette mögen durch die aus ihnen abgeleiteten Substitutionen repräsentirt werden; aus jeder Substitution entsteht die ihr nach dem $\xi$-Ende hin folgende durch Zusammensetzung mit einer Substitution $\begin{pmatrix} 0, & -\iota \\ \iota, & g' \end{pmatrix}$, welche allein von dem \emph{Verhältniss} der Coefficienten in dem durch die erste hervorgebrachten Ausdruck für $\xi$ abhängt. Es soll deshalb die zu $\xi, \eta$ gehörige Kette \emph{periodisch} auf dem $\xi$-Ende heissen, wenn es in ihr irgend zwei Substitutionen giebt, durch welche $\xi$ bis auf einen Factor in denselben Ausdruck übergeht. Ist dann $K$ die vom $\xi$-Ende entferntere, $K' = KO$ die andere von derartigen zwei Substitutionen, so gestaltet sich immer der Fortgang in der Kette von $K'$ aus genau so wie von $K$ aus. Danach muss dann jedenfalls die Kette nach dem $\xi$-Ende hin unbegrenzt sein, müssen also die Coefficienten $\alpha$ und $\beta$ aus $\xi$ in irrationalem Verhältnisse stehen.

\Pg{164}Es gehe $\xi$ durch $K$ in $\Xi$ und durch $KO$ in $\omega\Xi$ über, so wird dabei $0 < \omega < 1$ sein, und wird $\xi = \alpha x + \beta y$ durch $KOK^{-1}$, welche Substitution mit $\begin{pmatrix} p, & r \\ q, & s \end{pmatrix}$ bezeichnet werden möge, in $\omega(\alpha X + \beta Y)$ übergehen. Daraus folgt dann
\FA{45-1}\[\begin{gathered} (p - \omega)\alpha + q\beta = 0, \; r\alpha + (s - \omega)\beta = 0, \\ \begin{vmatrix} p - \omega, & q \\ r, & s - \omega \end{vmatrix} = 1 - (p + s)\omega + \omega^2 = 0, \; \frac{\beta}{\alpha} = \frac{-r}{s - \omega}; \end{gathered} \tag{1}\]
wegen $0 < \omega < 1$ ist hier der Nenner $s - \omega$ gewiss von Null verschieden, und wird $\frac{\beta}{\alpha}$, ebenso wie $\omega$, die Wurzel einer quadratischen Gleichung mit ganzzahligen Coefficienten sein müssen, und zwar nach dem zuvor Bemerkten einer Gleichung dieser Art mit reellen und irrationalen Wurzeln.

Die zu $\xi, \eta$ gehörige Kette soll \emph{\Example{87}vollkommen periodisch} heissen, wenn es in ihr irgend zwei Substitutionen $K$ und $KO$ giebt, durch welche sowohl $\xi$ wie $\eta$ in je zwei, nur bis auf Factoren verschiedene Ausdrücke übergehen. Gehen $\xi$ und $\eta$ durch $K$ in $\Xi$ und $\Eta$ und geht $\xi$ durch $KO$ in $\omega\Xi$ über, so wird, weil die Substitutionen gleiche Determinante haben, $\eta$ durch $KO$ in $\frac{1}{\omega}\Eta$ übergehen müssen. Die Kette muss dann nach beiden Enden unbegrenzt sein und die Reihe der ihr zugehörigen Zahlen $\ldots g_2, g_1, g', g'', \ldots$ in periodischer Wiederholung nach beiden Seiten derjenigen endlichen Folge dieser Zahlen bestehen, welche den Uebergang von $K$ zu $KO$ vermitteln. Für $\gamma$ und $\delta$, die Coefficienten von $\eta$, folgen dann die Gleichungen
\FA{45-2}\[\left(p - \frac{1}{\omega}\right)\gamma + q\delta = 0, \quad r\gamma + \left(s - \frac{1}{\omega}\right)\delta = 0, \tag{2}\]
und indem die obige Gleichung für $\omega$ als zweite Wurzel $\frac{1}{\omega}$ besitzt, werden nun $\frac{\beta}{\alpha}$ und $\frac{\delta}{\gamma}$ conjugirte Wurzeln einer quadratischen Gleichung mit ganzzahligen Coefficienten, und zwar einer mit reellen irrationalen Wurzeln, sein müssen.

\AtKey{\Here-sub-45-IX}\RunIn{IX. (Theorie der indefiniten binären quadratischen Formen.)} Die soeben gefundenen Bedingungen für periodische Ketten kennzeichnen diese Ketten auch vollständig.

Denn es sei
\[a\theta^2 + 2b\theta + c = 0\]
eine beliebige quadratische Gleichung mit ganzzahligen Coefficienten $a, b, c$ und mit reellen irrationalen Wurzeln. Es muss dazu die \Pg{165}\emph{Discriminante} $b^2 - ac = D$ positiv sein und darf nicht das Quadrat einer rationalen Zahl sein; $a$ und $c$ sind dann jedenfalls von Null verschieden. Unter $\sqrt{D}$ werde etwa der positive Werth dieser Wurzel verstanden. Es mögen $a$, $b$, $c$ als ganze Zahlen ohne gemeinsamen Theiler vorausgesetzt werden, und es sei $\varepsilon$ der grösste gemeinsame Theiler von $a$, $2b$, $c$, es ist dann $\varepsilon = 1$ oder $= 2$, letzteres, wenn $a$, $c$ gerade sind, was dann weiter $b \equiv 1 \pmod{2}$, $D = b^2 - ac \equiv 1 \pmod{4}$ mit sich bringt.

{\itshape \textup{Man setze nun}
\[\begin{aligned} \xi &= x - \left(\frac{-b + \sqrt{D}}{a}\right) y = - \frac{-b + \sqrt{D}}{a} \left(- \left(\frac{-b - \sqrt{D}}{c}\right) x + y\right), \\ \frac{2\sqrt{D}}{b + \sqrt{D}} \eta &= - \left(\frac{-b + \sqrt{D}}{c}\right) x + y = - \frac{-b + \sqrt{D}}{c} \left(x - \left(\frac{-b - \sqrt{D}}{a}\right) y\right), \end{aligned}\]
\textup{dabei erlangen $\xi$, $\eta$ die Determinante 1.} Die zu solchen zwei Formen $\xi$, $\eta$ gehörige Kette ist dann immer vollkommen periodisch.\par}

Man hat identisch
\[ax^2 + 2bxy + cy^2 = 2\sqrt{D}\xi\eta,\]
und die binäre quadratische Form hier links, welche mit $f$ bezeichnet werden möge, kann, wie ihr Ausdruck durch $\xi$, $\eta$ zeigt, für reelle $x$, $y$ ebensowohl $> 0$ wie $< 0$ ausfallen, weshalb sie \emph{indefinit} genannt wird; sie gilt als einer zweiten Form
\[F = AX^2 + 2BXY + CY^2\]
\emph{äquivalent}, wenn es eine ganzzahlige Substitution $\begin{pmatrix} p, & r \\ q, & s \end{pmatrix}$ mit der Determinante 1 giebt, durch welche $f$ in $F$ übergeht; dann hat man
\[\begin{vmatrix} p, & q \\ r, & s \end{vmatrix} \begin{vmatrix} a, & b \\ b, & c \end{vmatrix} \begin{vmatrix} p, & r \\ q, & s \end{vmatrix} \Big| =\Sic{48} \begin{vmatrix} A, & B \\ B, & C \end{vmatrix}, \begin{vmatrix} s, & -q \\ -r, & p \end{vmatrix} \begin{vmatrix} A, & B \\ B, & C \end{vmatrix} \begin{vmatrix} s, & -r \\ -q, & p \end{vmatrix} = \begin{vmatrix} a, & b \\ b, & c \end{vmatrix},\]
und man ersieht durch Entwicklung der ersten Beziehungen, dass dann $A$, $B$, $C$ ganze Zahlen und $B^2 - AC = D$, also $A$ und $C$ von Null verschieden, ferner $A$, $2B$, $C$ durch $\varepsilon$ theilbar sein müssen, und aus den letzten, dass $A$, $B$, $C$ keinen gemeinsamen Theiler und $A$, $2B$, $C$ keinen grösseren Theiler als $\varepsilon$ haben können. Setzt man sodann
\[\Xi = X - \left(\frac{-B + \sqrt{D}}{A}\right) Y, \frac{2\sqrt{D}}{B + \sqrt{D}} \Eta = - \left(\frac{-B + \sqrt{D}}{C}\right) X + Y,\]
so folgt aus $f = F$ zunächst $\xi\eta = \Xi\Eta$; man wird nun $\Xi$, $\Eta$ auch als \Pg{166}Formen in $x$, $y$ und weiter in $\xi$, $\eta$ ausdrücken können; macht man letzteren Ansatz, so muss man infolge von $\Xi\Eta = \xi\eta$ entweder
\FA{45-3}\[\Xi = \tau\xi, \Eta = \frac{1}{\tau}\eta \tag{3}\]
oder $\Xi = \tau\eta$, $\Eta = \frac{1}{\tau}\xi$ mit irgend einem Coefficienten $\tau$ haben; letztere Ausdrücke aber sind dann dadurch ausgeschlossen, dass $\Xi$, $\Eta$ auch in $\xi$, $\eta$ die Determinante 1 besitzen.

Weil nun sowohl in $\xi$, wie in $\eta$ die Coefficienten in irrationalem Verhältniss stehen, ist die zu $\xi$, $\eta$ gehörige Kette jedenfalls nach beiden Enden unbegrenzt. Für jede Substitution $\begin{pmatrix} p, & r \\ q, & s \end{pmatrix}$ dieser Kette ist $ps - qr = 1$, und hat man nach \Go{\Here-sub-45-V}{V}. erstens $\lambda > 0$, zweitens $0 < \frac{\lambda'}{\lambda} < 1$, $0 < \frac{\mu'}{\mu} < 1$, d. h. ist erstens
\[p - \left(\frac{-b + \sqrt{D}}{a}\right) q > 0,\]
und sind zweitens, wenn man mit Hülfe der Substitution in der soeben erörterten Weise $\Xi$, $\Eta$; $F$ bildet, $\frac{-B + \sqrt{D}}{A}$ und $\frac{-B + \sqrt{D}}{C}$ beide dem absoluten Betrage nach $< 1$ und von entgegengesetzten Vorzeichen. Es werde nun eine jede indefinite Form $F$, deren Coefficienten $A$, $B$, $C$ und Discriminante $D$ diese letzten Bedingungen erfüllen, \emph{reducirt} genannt\footnote{Es ist dies der von Gauss (Disqu. arith. art. 183) aufgestellte Begriff einer reducirten indefiniten Form von nichtquadratischer Determinante. Dirichlet (Abhandl. d. Berliner Akad. Jahrg. 1854) hat die von Gauss gegebene Theorie dieser Formen kürzer entwickelt, wirklich durchsichtig aber scheint mir diese Theorie erst vermöge der hier gefundenen einfachen geometrischen Bedeutung der Gaussischen reducirten Formen zu werden. Eine arithmetische Theorie der indefiniten binären quadratischen Formen lässt sich noch auf mannigfache andere Arten entwickeln; man kann sie z. B., mit Rücksicht auf den Satz in \Go{\Here-43}{40.}, auf die Betrachtung aller Bereiche $\operatorname{abs}\left(\frac{\xi}{\lambda}\right)^N + \operatorname{abs}\left(\frac{\eta}{\mu}\right)^N \leq 1$ gründen, welche den Nullpunkt als einzigen Gitterpunkt im Inneren enthalten, indem man für $N$ irgend einen festen reellen Werth $\geq 1$ in Anwendung bringt. Für $N = 2$ würde man so auf die Methode von Herrn Hermite (Crelle's Journal Bd. 41, S. 191) verfallen, welche auch die Anregung zu den Entwicklungen im Texte gegeben hat, die dem Falle $N = \infty$ entsprechen. Zu bemerkenswerthen Folgerungen kommt man endlich noch bei der Annahme $N = 1$.}. Man sieht dann zunächst: \emph{es giebt zu der Form $f$ immer äquivalente reducirte Formen.}

Ist ferner $F$ irgend eine der Form $f$ äquivalente Form\Sic{49} und $\begin{pmatrix} p, & r \\ q, & s \end{pmatrix}$ \Pg{167}irgend eine ganzzahlige Substitution mit der Determinante 1, durch welche $f$ in $F$ übergeht, so ist $\begin{pmatrix} -p, & -r \\ -q, & -s \end{pmatrix}$ immer eine Substitution von derselben Wirkung; und indem man immer die Wahl zwischen zwei in diesem Sinne \emph{entgegengesetzten} Substitutionen hat, möge angenommen werden, dass
\[p - \left(\frac{-b + \sqrt{D}}{a}\right) q > 0\]
sei. \emph{Dann ist} nach dem Satze \FR{45-G}{(G)} auch \emph{immer $\begin{pmatrix} p, & r \\ q, & s \end{pmatrix}$ eine Substitution der zu $\xi$, $\eta$ gehörigen Kette.}

Vergleicht man
\[2\sqrt{D}\xi\eta = F \text{ mit } \xi = \lambda X + \iota\lambda' Y, \eta = -\iota\mu' X + \mu Y\]
und beachtet die Ungleichung $\lambda\mu < 1$, so erhält man
\[B = \sqrt{D}(\lambda\mu - \lambda'\mu') > 0 \text{ und } < \sqrt{D}\]
und findet ferner $-A$ und $C$ von dem gleichen Vorzeichen $\iota$; sodann besagen $\frac{\lambda'}{\lambda} < 1$, $\frac{\mu'}{\mu} < 1$ mit Rücksicht auf
\[-AC = (\sqrt{D} + B)(\sqrt{D} - B)\]
dasselbe wie
\[\sqrt{D} - B < \operatorname{abs} A < \sqrt{D} + B \text{ oder } \sqrt{D} - B < \operatorname{abs} C < \sqrt{D} + B.\]
Durch diese Ungleichungen sind $B$, $A$, $C$, wenn sie ganze Zahlen sein sollen, von vorn herein unter eine endliche Anzahl von Systemen verwiesen. Es gehören somit zu einer gegebenen positiven ganzzahligen und nichtquadratischen Discriminante $D$ immer nur eine \emph{endliche Anzahl verschiedener reducirter Formen} mit ganzzahligen Coefficienten und damit dann auch nur eine endliche Anzahl verschiedener \emph{Klassen} von ganzzahligen Formen, wenn man äquivalente Formen als zu derselben Klasse, nicht äquivalente als zu verschiedenen Klassen gehörig betrachtet.

Man transformire nun $f$ durch die einander folgenden Substitutionen der zu $\xi$, $\eta$ gehörigen Kette, mit irgend einer dieser Substitutionen anfangend; jedesmal geht $f$ in eine reducirte Form über; andererseits ist die Anzahl der dabei in Frage kommenden reducirten Formen endlich. Bei gehöriger Fortsetzung der Operation wird es daher einmal eintreten müssen, dass man eine bereits zuvor aus $f$ gewonnene Form ein zweites Mal aus $f$ erhält; es mögen so $K$ und $K'$ zwei Substitutionen der Kette, $K$ die vom $\xi$-Ende entferntere, sein, \Pg{168}welche $f$ in eine und dieselbe reducirte Form überführen. Dann gehen nach Gleichung \FR{45-3}{(3)} sowohl $\xi$ wie $\eta$ durch $K$ und $K'$ in je zwei nur bis auf Factoren verschiedene Ausdrücke über, und ist somit in der That die zu $\xi$, $\eta$ gehörige Kette vollkommen periodisch.

Indem mit jedem Gliede in der Kette das Vorzeichen $\iota$ von $-A$ und $C$ in den entgegengesetzten Werth übergeht, werden $K$ und $K'$ in der Kette jedenfalls durch eine ungerade Anzahl von Gliedern getrennt sein; es darf verausgesetzt\Sic{50} werden, dass von diesen Substitutionen zwischen $K$ und $K'$ keine $f$ in $F$ überführt; es werde $K' = KO$ gesetzt, und es gehe $\xi$ durch $KO$ in das $\omega$-fache des Ausdrucks über, in den $\xi$ durch $K$ übergeht. Die Grössen $\frac{\iota\lambda'}{\lambda}$ und $\frac{-\iota\mu'}{\mu}$, die bei jedem Gliede $\begin{pmatrix} \lambda, & \iota\lambda' \\ -\iota\mu', & \mu \end{pmatrix}$ in der Kette für den Fortgang von da aus nach dem $\xi$-Ende beziehlich dem $\eta$-Ende bestimmend sind, hängen hier einzig von der reducirten Form ab, in die $f$ durch die dem Gliede entsprechende Substitution übergeht; danach leuchtet nun ein, dass die Reihe von reducirten Formen, in welche $f$ durch die gesammte Reihe der Substitutionen der Kette übergeht, sich nach beiden Enden hin als eine fortgesetzte Wiederholung der \emph{endlichen Folge} derjenigen von diesen Formen darstellen wird, in welche $f$ durch $K$ und die auf $K$ bis zu $K'$ ausschliesslich folgenden Substitutionen übergeführt wird; diese endliche Folge von Formen wird deshalb die zu $f$ gehörige \emph{Periode} von reducirten Formen genannt. Indem die Substitutionen der Kette und die ihnen entgegengesetzten Substitutionen zusammen genau alle möglichen Substitutionen vorstellen, durch welche überhaupt $f$ in reducirte Formen übergeht, leuchtet der bislang schwierigste Satz der Theorie der indefiniten Formen, dass zwei reducirte Formen, die nicht in \emph{einer} Periode auftreten, niemals äquivalent sind, hier von selbst ein. Um zu entscheiden, ob zwei gegebene Formen äquivalent sind, hat man nach diesem Satze nur nöthig, für eine von ihnen die ganze Periode der ihr äquivalenten reducirten Formen, für die andere \emph{eine} solche Form aufzusuchen und sodann nachzusehen, ob diese sich in jener Periode findet.

Insbesondere werden nun ausser $K$ genau die Substitutionen der Kette $f$ in $F$ überführen, welche bei einer Zählung aller Substitutionen der Kette von $K$ aus nach beiden Enden, wobei der Index 1 den $K$ benachbarten Substitutionen zu ertheilen ist, Indices gleich ganzzahligen Vielfachen desjenigen von $K'$ erlangen. Nun geschieht der Uebergang in der Kette von $K$ zu $K' = KO$ in der Weise, dass sich $K$ nacheinander mit gewissen Substitutionen $\begin{pmatrix} 0, & -\iota \\ \iota, & g' \end{pmatrix}, \ldots$ zusammensetzt; \Pg{169}die $-1$\textsuperscript{ten} Potenzen dieser Substitutionen in umgekehrter Folge vermitteln dann den Uebergang von $K'$ zu $K$. Der weitere Fortgang nach dem $\xi$-Ende hin von $K'$ aus vollzieht sich dann genau so wie von $K$ aus, und andererseits vermitteln den Fortgang von $K$ aus nach dem $\eta$-Ende hin successive genau dieselben Substitutionen, die den Fortgang von $K'$ nach dem $\eta$-Ende hin, also zunächst nach $K$ hin, vermittelt haben. Danach leuchtet nun ein, dass alle Substitutionen, welche $f$ in $F$ überführen, genau sein werden: 1) die Substitutionen
\[\ldots KO^{-1}O^{-1},\ KO^{-1},\ K,\ K' = KO,\ K'O = KOO, \ldots,\]
d. i. $KO^h$ für jeden ganzzahligen Exponenten $h$, und 2) die aus diesen ersten durch Multiplication aller Coefficienten mit $-1$ entstehenden Substitutionen; diese mögen durch $-KO^h$ angedeutet werden. Aus den sämmtlichen hier aufgezählten Substitutionen gehen dann durch Zusammensetzung mit $K^{-1}$, also in den Formen $KO^hK^{-1} = (KOK^{-1})^h$ und $-(KOK^{-1})^h$, die sämmtlichen ganzzahligen Substitutionen mit der Determinante 1 hervor, welche $f$ \emph{in sich selbst} überführen; $\xi$, $\eta$ transformiren sich durch die letzteren Substitutionen offenbar in $\omega^h\xi$, $\frac{1}{\omega^h}\eta$, beziehlich $-\omega^h\xi$, $-\frac{1}{\omega^h}\eta$.

Ist nun $\begin{pmatrix} p, & r \\ q, & s \end{pmatrix}$ irgend eine ganzzahlige Substitution mit der Determinante 1, durch welche $f$ in sich selbst und $\xi$, $\eta$ etwa in $\varpi\xi$, $\frac{1}{\varpi}\eta$ übergehen, so hat man nach \Go{\Here-sub-45-VIII}{VIII}. \FR{45-1}{(1)} und \FR{45-2}{(2)}:
\FA{45-4}\[\begin{aligned} (p - \varpi) - q\left(\frac{-b + \sqrt{D}}{a}\right) &= 0, & -r\left(\frac{-b - \sqrt{D}}{c}\right) + (s - \varpi) &= 0, \\ \left(p - \frac{1}{\varpi}\right) - q\left(\frac{-b - \sqrt{D}}{a}\right) &= 0, & -r\left(\frac{-b + \sqrt{D}}{c}\right) + \left(s - \frac{1}{\varpi}\right) &= 0, \end{aligned} \tag{4}\]
also:
\FA{45-5}\[\frac{1}{2}\left(\frac{1}{\varpi} + \varpi\right) = p + \frac{qb}{a} = \frac{rb}{c} + s,\ \frac{1}{2}\left(\frac{1}{\varpi} - \varpi\right) = \frac{q\sqrt{D}}{a} = \frac{-r\sqrt{D}}{c}, \tag{5}\]
und wenn man die zwei Werthe hier gleich $\frac{t}{\varepsilon}$, $\frac{u\sqrt{D}}{\varepsilon}$ setzt:
\[\begin{gathered} \varpi = \frac{t - \sqrt{D}u}{\varepsilon},\quad \frac{1}{\varpi} = \frac{t + \sqrt{D}u}{\varepsilon},\quad t^2 - Du^2 = \varepsilon^2, \\ q = \frac{au}{\varepsilon},\ r = -\frac{cu}{\varepsilon},\ p = \frac{t - bu}{\varepsilon},\ s = \frac{t + bu}{\varepsilon},\ p - s = \frac{-2bu}{\varepsilon}. \end{gathered}\]
Die Ausdrücke für $q$, $r$, $p - s$ hier zeigen, indem $\frac{a}{\varepsilon}$, $\frac{2b}{\varepsilon}$, $\frac{c}{\varepsilon}$ ganze Zahlen ohne gemeinsamen Theiler sind, dass $u$ eine ganze Zahl wird, \Pg{170}und die Relation $t^2 - Du^2 = \varepsilon^2$ sodann, dass auch $t$ eine ganze Zahl wird. Umgekehrt, sind $t$, $u$ irgend zwei, der letzten Gleichung genügende ganze Zahlen, so sind die durch die vorstehenden Ausdrücke definirten $p$, $q$, $r$, $s$ jedenfalls auch ganze Zahlen; für $\varepsilon = 2$ leuchtet dieses unter Beachtung des Umstandes ein, dass modulo 2 dann $a \equiv 0$, $c \equiv 0$, weiter $(t - bu)(t + bu) = -acu^2 + \varepsilon^2 \equiv 0$ und wegen $t - bu \equiv t + bu$ schliesslich auch diese zwei Ausdrücke $\equiv 0$ sind; es ist dann ferner die Determinante von $\begin{pmatrix} p, & r \\ q, & s \end{pmatrix}$ gleich 1, und bestehen, wenn man $\varpi = \frac{t - \sqrt{D}u}{\varepsilon}$ einführt, umgekehrt die Gleichungen \FR{45-4}{(4)}, gehen also durch diese Substitution $\xi$, $\eta$ in $\varpi\xi$, $\frac{1}{\varpi}\eta$ und damit $f$ immer in sich selbst über. Nach dem vorhin Bemerkten muss sich dabei jedesmal $\varpi = \pm\omega^h$ mit irgend einer ganzen Zahl $h$ herausstellen. Es wird nun diejenige Lösung von $t^2 - Du^2 = \varepsilon^2$ auf $\varpi = \omega$, also auf die Substitution $KOK^{-1}$ führen, in welcher $\varpi > 0$ und $< 1$ und für diese Umstände $\varpi$ möglichst gross ist. Nach \FR{45-5}{(5)} ist $\varpi > 0$ mit $t > 0$ und $\varpi < 1$ alsdann mit $u > 0$ gleichbedeutend, und bei positivem $t$ und $u$ fällt, je kleiner $u$ ist, um so kleiner auch $t$ und $\frac{1}{\varpi}$ aus. Danach ist der Werth $\varpi = \omega$ dadurch charakterisirt, dass in ihm für $t$ und $u$ die zwei kleinsten positiven Zahlen $T$, $U$ einzutreten haben, für welche $T^2 - DU^2 = \varepsilon^2$ ist; und zugleich hat sich ergeben, dass alle möglichen ganzzahligen Lösungen $t$, $u$ von $t^2 - Du^2 = \varepsilon^2$ dann durch
\[\frac{t - \sqrt{D}u}{\varepsilon} = \pm\left(\frac{T - \sqrt{D}U}{\varepsilon}\right)^h,\ \frac{t + \sqrt{D}u}{\varepsilon} = \pm\left(\frac{T + \sqrt{D}U}{\varepsilon}\right)^h\]
geliefert werden; für $\pm$ ist dabei ein beliebiges, aber in beiden Formeln dasselbe Vorzeichen und für $h$ eine jede rationale ganze Zahl zu nehmen.

\AtKey{\Here-sub-45-X}\RunIn{X. (Die reellen quadratischen Irrationalzahlen.)} Es sollen $\xi$, $\eta$ dieselbe Bedeutung wie soeben haben, nur soll $\sqrt{D}$ jetzt einen beliebigen Werth dieser Wurzel vorstellen. Ist $\zeta$ irgend eine Form, für welche die Determinante von $\xi$ und $\zeta$ gleich 1 ist, so lassen sich nach dem Satze (J) in den zu $\xi$, $\zeta$ und zu $\xi$, $\eta$ gehörigen Ketten immer zwei übereinstimmende Substitutionen finden, und von solchen an kommen dann diese zwei Ketten nach ihrem $\xi$-Ende hin vollständig in allen Substitutionen überein; danach erweist sich die zu $\xi$, $\zeta$ gehörige Kette immer, wie es die zu $\xi$, $\eta$ gehörige ist, als periodisch auf dem $\xi$-Ende. Speciell kann $\zeta = y$ genommen werden.

\Pg{171}Ein unendlicher normaler Kettenbruch für eine Grösse $\theta$ wird periodisch genannt, wenn in ihm von irgend einem Theilnenner an die ganze weitere Reihe der Theilnenner als beständige Wiederholung einer und derselben endlichen Folge von ganzen Zahlen sich darstellt. Besitzt diese Folge eine ungerade Anzahl von Gliedern, so entsteht, wenn man sie zweimal hinter einander nimmt, eine sich in gleichem Sinne wiederholende Folge von einer geraden Anzahl von Gliedern; eine solche aber besagt genau soviel, wie dass die zu $\xi = x - \theta y$, $\zeta = y$ gehörige Kette periodisch auf dem $\xi$-Ende ist. Aus dem soeben Bewiesenen und aus \Go{\Here-sub-45-VIII}{VIII}. entnimmt man nun:

{\itshape Für einen reellen irrationalen Werth $\theta$ erweist sich der ihm gleiche normale Kettenbruch dann und nur dann als periodisch, wenn $\theta$ eine Wurzel einer Gleichung mit ganzzahligen Coefficienten vom zweiten Grade ist\footnote{Lagrange, 1770 (Werke Bd. II. S. 606). --- Eine vereinfachte Ableitung dieses Satzes hat Herr Hermite (Bulletin des Sciences Math., t. IX, 1885, S. 11) angegeben.}.\par}

Indem die Entwicklung von $\frac{-b + \sqrt{D}}{a}$ in einen normalen Kettenbruch, wie hier gezeigt ist, schliesslich auf Glieder der zu $\xi$, $\eta$ gehörigen Kette führt, hat man darin zugleich ein praktisches Verfahren, um zu einer gegebenen Form $f$ eine äquivalente reducirte Form zu finden.

\KOpening{C5}{1}{\Pg{172}Fünftes Kapitel.}{Eine weitere \Example{6}analytisch-arithmetische Ungleichung.}{Fünftes Kapitel. Eine weitere analytisch-arithmetische Ungleichung}

\setcounter{footnote}{0}\PaperStart{49}{46. Reduction des Zahlengitters in Bezug auf gegebene Richtungen}
\SecTitle{46.}{\Example{69}Reduction des Zahlengitters in Bezug auf gegebene Richtungen.}

In diesem Kapitel soll das in \Go{\Here-33}{30.} aufgestellte arithmetische Theorem über die nirgends concaven Körper mit Mittelpunkt eine wesentliche Verallgemeinerung finden. Es sind dazu mehrere Hülfsbetrachtungen vorauszuschicken.

Eine jede Richtung wird nach \Go{\Here-6}{3.} durch einen Punkt des Bereichs $\mathfrak{W}$ in der Spanne Eins vom Nullpunkte $\mathfrak{o}$ repräsentirt; haben die $n$ Coordinaten dieses Punktes sämmtlich rationale Werthe, so soll die Richtung eine \emph{rationale} heissen. Von jedem Punkte des Zahlengitters aus liegen in den rationalen Richtungen und nur in diesen die übrigen Punkte des Zahlengitters.

Es bedeute $\mathfrak{o}_h$ für $h = 1, \ldots n$ jedesmal den Punkt, für welchen $x_h = 1$ ist und die übrigen Coordinaten gleich Null sind. Dass ein Punkt $\mathfrak{x}$ die Coordinaten $x_1, \ldots x_n$ besitzt, werde durch die Formel
\FA{46-1}\[\mathfrak{x} - \mathfrak{o} = x_1(\mathfrak{o}_1 - \mathfrak{o}) + \cdots + x_n(\mathfrak{o}_n - \mathfrak{o}) \tag{1}\]
angedeutet; man wird alsdann, wenn $\mathfrak{p}$, $\mathfrak{p}_1, \ldots \mathfrak{p}_m$ irgend $m + 1$ Punkte, $p_1, \ldots p_n$ die Coordinaten von $\mathfrak{p}$ und $p_1^{(k)}, \ldots p_n^{(k)}$ diejenigen von $\mathfrak{p}_k$ $(k = 1, \ldots m)$ sind, unter einer Formel
\FA{46-2}\[v_1(\mathfrak{p}_1 - \mathfrak{p}) + \cdots + v_m(\mathfrak{p}_m - \mathfrak{p}) = 0 \tag{2}\]
mit beliebigen Grössen $v_1, \ldots v_m$ das System der $n$ Gleichungen
\[v_1(p_h^{(1)} - p_h) + \cdots + v_m(p_h^{(m)} - p_h) = 0 \qquad (h = 1, \ldots n)\]
zu verstehen haben. Sind $\mathfrak{a}$ und $\mathfrak{b}$ feste Punkte und durchlaufen $\mathfrak{c}$ und $\mathfrak{d}$ zwei Punktmengen so, dass fortwährend $\mathfrak{d} - \mathfrak{b} = \mathfrak{c} - \mathfrak{a}$ ist, so soll gesagt werden, die Menge der Punkte $\mathfrak{d}$ gehe aus der Menge der Punkte $\mathfrak{c}$ durch \emph{Translation} von $\mathfrak{a}$ nach $\mathfrak{b}$ (oder durch Addition von $\mathfrak{b} - \mathfrak{a}$) hervor.

Die Menge aller Punkte $\mathfrak{x}$, für welche eine Formel
\[\mathfrak{x} = (1 - v_1 - \cdots - v_m)\,\mathfrak{p} + v_1\mathfrak{p}_1 + \cdots + v_m\mathfrak{p}_m\]
\Pg{173}mit irgend welchen Grössen $v_1, \ldots v_m$ besteht, soll die durch $\mathfrak{p}, \mathfrak{p}_1, \ldots \mathfrak{p}_m$ gelegte \emph{Mannigfaltigkeit} heissen. Die durch $\mathfrak{o}, \mathfrak{o}_1, \ldots \mathfrak{o}_n$ gelegte Mannigfaltigkeit ist die \emph{aller} Punkte $x_1, \ldots x_n$. Es seien $\mathfrak{p}_1, \ldots \mathfrak{p}_m$ sämmtlich von $\mathfrak{p}$ verschieden; die Möglichkeit einer Beziehung \FR{46-2}{(2)} mit Werthen $v_1, \ldots v_m$, die nicht sämmtlich Null sind, bedeutet dann eine Eigenschaft lediglich der Richtungen von $\mathfrak{p}$ nach $\mathfrak{p}_1, \ldots \mathfrak{p}_m$; existirt eine solche Beziehung, so heissen diese Richtungen \emph{abhängig}, anderenfalls \emph{unabhängig}. Nach der Bedeutung von \FR{46-1}{(1)} sind die Richtungen $\mathfrak{o}\mathfrak{o}_1, \ldots \mathfrak{o}\mathfrak{o}_n$ selbstverständlich unabhängig; ferner sind mit Rücksicht auf \FR{46-1}{(1)} unter den Richtungen in einer durch $m + 1$ Punkte gelegten Mannigfaltigkeit mehr als $m$ Richtungen immer abhängig, desgleichen in jedem Falle mehr als $n$ Richtungen. Hat man $m \leq n$, so genügt der Formel \FR{46-2}{(2)}, in Anbetracht von \FR{46-1}{(1)}, dann und nur dann das System $v_1 = 0, \ldots v_m = 0$ ausschliesslich, wenn \emph{nicht jede} aus der Matrix
\[\| p_h^{(k)} - p_h \| \qquad (h = 1, \ldots n; \; k = 1, \ldots m)\]
zu bildende $m$-reihige Determinante Null ist. In solchem Falle sind also die Richtungen $\mathfrak{p}\mathfrak{p}_1, \ldots \mathfrak{p}\mathfrak{p}_m$ unabhängig und soll die Mannigfaltigkeit durch $\mathfrak{p}, \mathfrak{p}_1, \ldots \mathfrak{p}_m$ alsdann von der $m$\textsuperscript{ten} \emph{Ordnung} heissen.

Nun seien $\mathfrak{p}_1, \ldots \mathfrak{p}_n$ irgend $n$ Gitterpunkte in $n$ unabhängigen Richtungen von $\mathfrak{o}$ aus; es gehört dann zu jedem Punkte $\mathfrak{x}$ eine bestimmte Auflösung $v_1, \ldots v_n$ der Formel
\[\mathfrak{x} - \mathfrak{o} = v_1(\mathfrak{p}_1 - \mathfrak{o}) + \cdots + v_n(\mathfrak{p}_n - \mathfrak{o}),\]
d. i. des Systems der $n$ Gleichungen
\FA{46-3}\[x_h = p_h^{(1)}v_1 + \cdots + p_h^{(n)}v_n \qquad (h = 1, \ldots n). \tag{3}\]
Es werde mit $\mathfrak{E}_k$ für $k = 1, \ldots n$ die durch $\mathfrak{o}, \mathfrak{p}_1, \ldots \mathfrak{p}_k$ gelegte Mannigfaltigkeit bezeichnet; $\mathfrak{E}_n$ wird dabei die Mannigfaltigkeit aller Punkte; ferner erscheint $\mathfrak{E}_m$ für $m = 1, \ldots n - 1$ immer durch $v_{m+1} = 0, \ldots v_n = 0$ definirt und hängen für die Punkte daselbst $v_1, \ldots v_m$ allein von $\mathfrak{p}_1, \ldots \mathfrak{p}_m$ ab; es werde noch unter $\mathfrak{E}_0$ der Punkt $\mathfrak{o}$ verstanden, für welchen man $v_1 = 0, \ldots v_n = 0$ hat.

Nun möge von irgend zwei verschiedenen Punkten immer derjenige als \emph{niedriger} bezeichnet werden, bei welchem von den $n$ Bestimmungsstücken $v_n, \ldots v_1$ das erste, in dem die Punkte nicht übereinstimmen, den kleineren Werth hat. Im Bereiche
\FA{46-4}\[0 \leq v_1, \ldots 0 \leq v_n \tag{4}\]
ist dann $\mathfrak{o}$ niedriger als jeder andere Punkt, sind die Punkte in $\mathfrak{E}_1$ niedriger als die ausserhalb $\mathfrak{E}_1$, die in $\mathfrak{E}_2$ niedriger als die ausserhalb $\mathfrak{E}_2$, u. s. f. Das Parallelepipedum
\[0 < v_1 \leq 1, \ldots 0 < v_n \leq 1\Sic{51}\]
\Pg{174}nun enthält gewiss nur eine endliche Anzahl von Gitterpunkten, darunter $\mathfrak{o}$, ferner den Punkt $\mathfrak{p}_1$, welcher von $\mathfrak{o}$ verschieden ist, in $\mathfrak{E}_1$, weiter $\mathfrak{p}_2$ ausserhalb $\mathfrak{E}_1$ in $\mathfrak{E}_2$, u. s. f.; es wird deshalb in diesem Parallelepipedum einen ganz bestimmten niedrigsten, von $\mathfrak{o}$ verschiedenen Gitterpunkt $\mathfrak{r}_1$ und zwar in $\mathfrak{E}_1$, einen ganz bestimmten niedrigsten Gitterpunkt $\mathfrak{r}_2$ ausserhalb $\mathfrak{E}_1$, und zwar in $\mathfrak{E}_2$, u. s. f. geben. Für diese Gitterpunkte gelten dann Formeln
\FA{46-5}\[\begin{gathered} \mathfrak{r}_1 - \mathfrak{o} = \beta_1^{(1)}(\mathfrak{p}_1 - \mathfrak{o}), \ldots \mathfrak{r}_n - \mathfrak{o} = \beta_1^{(n)}(\mathfrak{p}_1 - \mathfrak{o}) + \cdots + \beta_n^{(n)}(\mathfrak{p}_n - \mathfrak{o}), \\ 0 < \beta_1^{(1)}, \ldots 0 < \beta_n^{(n)}, \end{gathered} \tag{5}\]
und zugleich sind die $\beta_h^{(h)}$ sämmtlich $< 1$\Sic{52} und giebt es keinen Gitterpunkt ausser $\mathfrak{o}$, für den
\[0 \leq v_n < \beta_n^{(n)}, \ldots 0 \leq v_1 < \beta_1^{(1)}\]
wäre.

Ist nun $\mathfrak{x}$ ein beliebiger Gitterpunkt, so geht aus ihm durch Addition von $- y_h(\mathfrak{r}_h - \mathfrak{o}) - \cdots - y_1(\mathfrak{r}_1 - \mathfrak{o})$, wenn darin $y_h, \ldots y_1$ ganze Zahlen sind und $h$ einen der Werthe $n, \ldots 1$ bedeutet, immer wieder ein Gitterpunkt hervor, und wird man diese $h$ ganzen Zahlen offenbar immer und nur auf eine Weise so wählen können, dass für diesen resultirenden Gitterpunkt, der dann $\mathfrak{x}^{(h)}$ heissen möge, sich
\[0 \leq v_h < \beta_h^{(h)}, \ldots 0 \leq v_1 < \beta_1^{(1)}\]
ergiebt. Wendet man dies zunächst auf einen der Punkte $\mathfrak{x} = \mathfrak{r}_k (k > 1)$ an, indem man dabei $h < k$ annimmt, so folgt aus der Bedeutung von $\mathfrak{r}_k$, dass immer
\FA{46-6}\[0 \leq \beta_h^{(k)} < \beta_h^{(h)}, \qquad k > h \tag{6}\]
sein muss; und setzt man $\mathfrak{x}$ als einen beliebigen Gitterpunkt in $\mathfrak{E}_h$ voraus, so muss sich für $\mathfrak{x}^{(h)}$ immer der Punkt $\mathfrak{o}$ herausstellen, und findet man so einen jeden Gitterpunkt $\mathfrak{x}$ in $\mathfrak{E}_h$ durch
\[\mathfrak{x} - \mathfrak{o} = y_1(\mathfrak{r}_1 - \mathfrak{o}) + \cdots + y_h(\mathfrak{r}_h - \mathfrak{o})\]
mittelst bestimmter ganzer Zahlen $y_1, \ldots y_h$ dargestellt. Addirt man andererseits zu einem Punkte $\mathfrak{r}_k$ $(k = 1, \ldots n)$ einen beliebigen solchen Ausdruck $\mathfrak{x} - \mathfrak{o}$, worin $h$ eine Zahl der Reihe $n, \ldots 1$, ferner $y_h, \ldots y_1$ ganze Zahlen und $y_h \gtrless 0$ sein mögen, so kommt man, wenn $y_h > 0$ ist, offenbar jedesmal auf einen Punkt, gegen den $\mathfrak{r}_k$ niedriger ist, ferner, wenn $h = k$, $y_k = - 1$ ist, auf einen Punkt in $\mathfrak{E}_{k-1}$, endlich in jedem anderen Falle, wo $y_h < 0$, also $\leq - 1$ ist, mit Rücksicht auf \FR{46-5}{(5)} und \FR{46-6}{(6)} immer auf einen Punkt ausserhalb des Bereichs \FR{46-4}{(4)}. Man sieht daraus, dass durch die Beziehungen \FR{46-5}{(5)} und \FR{46-6}{(6)} und durch den Umstand, dass man in der Form
\FA{46-7}\[\mathfrak{x} - \mathfrak{o} = y_1(\mathfrak{r}_1 - \mathfrak{o}) + \cdots + y_n(\mathfrak{r}_n - \mathfrak{o}) \tag{7}\]
\Pg{175}mittelst ganzer Zahlen $y_1, \ldots y_n$ einen jeden Gitterpunkt erhält, $\mathfrak{r}_1, \ldots \mathfrak{r}_n$ vollständig charakterisirt sind, nämlich sich dadurch immer $\mathfrak{r}_k$ als der niedrigste Gitterpunkt in \FR{46-4}{(4)} ausserhalb $\mathfrak{E}_{k-1}$ erweist. Es hängen danach diese Punkte offenbar auch nur von den \emph{Richtungen} $\mathfrak{o}\mathfrak{p}_1, \ldots \mathfrak{o}\mathfrak{p}_n$ ab.

Zwischen den Coordinaten $x_1, \ldots x_n$ eines beliebigen Punktes $\mathfrak{x}$ und den Werthen $y_1, \ldots y_n$, welche für diesen Punkt die Formel \FR{46-7}{(7)} erfüllen, folgen nun aus \FR{46-1}{(1)} und \FR{46-7}{(7)} die Beziehungen
\[\begin{gathered} x_h = a_h^{(1)}y_1 + \cdots + a_h^{(n)}y_n, \quad y_k = b_k^{(1)}x_1 + \cdots + b_k^{(n)}x_n \\ (h, k = 1, \ldots n), \end{gathered}\]
wenn $a_1^{(k)}, \ldots a_n^{(k)}$ die Coordinaten $x_1, \ldots x_n$ für $\mathfrak{r}_k$ und $b_1^{(h)}, \ldots b_n^{(h)}$ die Bestimmungsstücke $y_1, \ldots y_n$ für $\mathfrak{o}_h$ vorstellen. Alle diese Coefficienten sind dann ganze Zahlen und aus $| a_h^{(k)} | \, | b_h^{(k)} | = 1$ entnimmt man deshalb $| a_h^{(k)} | = \pm 1$. Die Einführung dieser Variabeln $y_1, \ldots y_n$ an Stelle von $x_1, \ldots x_n$, wobei die ganzzahligen Systeme $x_1, \ldots x_n$ in die ganzzahligen Systeme $y_1, \ldots y_n$ übergehen, soll die \emph{Reduction} des Zahlengitters in Bezug auf die Richtungen $\mathfrak{o}\mathfrak{p}_1, \ldots \mathfrak{o}\mathfrak{p}_n$ heissen. Der Nutzen dieser Reduction beruht in der einfacheren Darstellung, die man dadurch für die Mannigfaltigkeiten $\mathfrak{E}_m$ erzielt; es erscheint dabei immer $\mathfrak{E}_m$ (für $m = 0, 1, \ldots n - 1$) durch $y_{m+1} = 0, \ldots y_n = 0$ definirt.

Aus \FR{46-5}{(5)} und den verschiedenen Ausdrücken für $\mathfrak{x} - \mathfrak{o}$ entnimmt man noch
\[v_1 = \beta_1^{(1)}y_1 + \cdots + \beta_1^{(n)}y_n, \ldots v_n = \beta_n^{(n)}y_n;\]
die Auflösung dieser Gleichungen laute
\[y_1 = q_1^{(1)}v_1 + \cdots + q_1^{(n)}v_n, \ldots y_n = q_n^{(n)}v_n \qquad (q_h^{(k)} = 0, \; h > k);\]
darin stellen dann $q_1^{(k)}, \ldots q_n^{(k)}$ die Werthe $y_1, \ldots y_n$ für $\mathfrak{p}_k$ vor und sind also sämmtlich ganze Zahlen; man hat nun immer $\beta_h^{(h)}q_h^{(h)} = 1$, und sind deshalb zufolge \FR{46-5}{(5)} die Zahlen $q_h^{(h)}$ sämmtlich $> 0$, und ferner findet man, wenn $h < k$ ist, immer $\beta_h^{(k)}q_h^{(h)} \ldots q_k^{(k)}$ als ganze Zahl; weiter ergiebt sich
\FA{46-8}\[| b_h^{(k)} | \, | p_h^{(k)} | = | q_h^{(k)} |, \quad | a_h^{(k)} | \, | q_h^{(k)} | = | p_h^{(k)} |, \tag{8}\]
ist also $q_1^{(1)} \ldots q_n^{(n)} = \pm | p_h^{(k)} |$. Mit Rücksicht auf \FR{46-5}{(5)} und \FR{46-6}{(6)} kommen nach diesen Umständen nun, sowie einmal der Werth der Determinante $| p_h^{(k)} |$ gegeben ist, für die Coefficienten $\beta_h^{(k)}$ in \FR{46-5}{(5)} bereits nur eine endliche Anzahl von Systemen in Frage.

Aus \FR{46-8}{(8)} entnimmt man noch, dass für ein $m < n$ die Zahl $q_1^{(1)} \ldots q_m^{(m)}$ immer durch den grössten Theiler aller aus den $m$ \Pg{176}ersten Verticalreihen von $| p_h^{(k)} |$ zu bildenden $m$-reihigen Unterdeterminanten aufgeht, andererseits selbst ein Theiler jeder dieser Unterdeterminanten ist, somit deren grössten gemeinsamen Theiler darstellt.

\setcounter{footnote}{0}\PaperStart{50}{47. Kleinstes System von Strahldistanzen im Zahlengitter}
\SecTitle{47.}{\Example{46}Kleinstes System von Strahldistanzen im Zahlengitter.}

\AtKey{\Here-sub-47-I}I. Es mögen zuvörderst beliebige Strahldistanzen $S(\mathfrak{a}\mathfrak{b})$ vorausgesetzt werden, und es soll nur angenommen werden, was bei einhelligen Strahldistanzen immer zutrifft, dass eine \emph{positive} untere Grenze $g$ für alle Distanzcoefficienten $\frac{S(\mathfrak{a}\mathfrak{b})}{E(\mathfrak{a}\mathfrak{b})}$ existire. Es bedeute ferner $\frac{G}{n}$ den grössten unter den Strahldistanzen
\[S(\mathfrak{o}\mathfrak{o}_1), \ldots S(\mathfrak{o}\mathfrak{o}_n); \quad S(\mathfrak{o}_1\mathfrak{o}), \ldots S(\mathfrak{o}_n\mathfrak{o})\]
vorkommenden Werth. Die Richtungen $\mathfrak{o}\mathfrak{o}_1, \ldots \mathfrak{o}\mathfrak{o}_n$ sind unabhängig, und giebt es also gewiss $n$ Gitterpunkte in $n$ unabhängigen Richtungen von $\mathfrak{o}$ aus mit Strahldistanzen $\leq \frac{G}{n}$ von $\mathfrak{o}$. Für Punkte in derartigen Strahldistanzen von $\mathfrak{o}$ nun sind die Spannen von $\mathfrak{o}$ immer $\leq \frac{G}{ng}$, und in solchen Spannen, umsomehr also in jenen Strahldistanzen von $\mathfrak{o}$, befinden sich gewiss nur eine endliche Anzahl von Gitterpunkten. Es sei $(G_1)$ die endliche Menge aus allen vorhandenen, von $\mathfrak{o}$ verschiedenen Gitterpunkten mit Strahldistanzen $\leq \frac{G}{n}$ von $\mathfrak{o}$; insbesondere werden zu $(G_1)$ also die Punkte $\mathfrak{o}_1, \ldots \mathfrak{o}_n$ gehören.

Die kleinste Grösse, die unter den Strahldistanzen von $\mathfrak{o}$ nach den einzelnen Punkten in $(G_1)$ vorkommt, ist dann zugleich die kleinste Strahldistanz, in der überhaupt von $\mathfrak{o}$ aus ein anderer Gitterpunkt zu finden ist. Diese Strahldistanz werde jetzt mit $M_1$ bezeichnet. Es sei sodann $(M_1)$ die Menge aller der Punkte aus $(G_1)$, welche die Strahldistanz $M_1$ von $\mathfrak{o}$ darbieten, es sei $\mathfrak{p}_1$ ein beliebiger erster Punkt daraus, sodann, wenn $(M_1)$ noch mindestens einen Punkt ausserhalb der durch $\mathfrak{o}$ und $\mathfrak{p}_1$ gelegten geraden Linie enthält, $\mathfrak{p}_2$ ein beliebiger solcher Punkt aus $(M_1)$, weiter, wenn $(M_1)$ noch mindestens einen Punkt ausserhalb der durch $\mathfrak{o}, \mathfrak{p}_1, \mathfrak{p}_2$ gelegten Mannigfaltigkeit enthält, $\mathfrak{p}_3$ ein beliebiger solcher Punkt aus $(M_1)$ u. s. f. Man wird, wenn die durch $\mathfrak{o}$ und $(M_1)$ gelegte Mannigfaltigkeit von der $\nu_1$\textsuperscript{ten} Ordnung ist, in dieser Art irgend $\nu_1$ Gitterpunkte $\mathfrak{p}_1, \ldots \mathfrak{p}_{\nu_1}$ in $(M_1)$ in $\nu_1$ unabhängigen Richtungen von $\mathfrak{o}$ aus finden können und dann wird die durch $\mathfrak{o}$ und $\mathfrak{p}_1, \ldots \mathfrak{p}_{\nu_1}$ gelegte Mannigfaltigkeit mit der durch $\mathfrak{o}$ \Pg{177}und $(M_1)$ gelegten identisch sein; diese Mannigfaltigkeit möge $\mathfrak{o}(M_1)$ heissen.

Ist dann $\nu_1 < n$, so wird $\mathfrak{o}(M_1)$ jedenfalls nicht die $n$ Punkte $\mathfrak{o}_1, \ldots \mathfrak{o}_n$ sämmtlich aufnehmen, und giebt es also in der Menge $(G_1)$ noch Gitterpunkte ausserhalb der Mannigfaltigkeit $\mathfrak{o}(M_1)$. Die Menge dieser Gitterpunkte aus $(G_1)$ heisse $(G_2)$. Es sei sodann $M_2$ die kleinste Strahldistanz von $\mathfrak{o}$ nach den Punkten in $(G_2)$; es wird auch $M_2$ noch $\leq \frac{G}{n}$ sein, und zugleich wird $M_2$ überhaupt die kleinstmögliche Strahldistanz von $\mathfrak{o}$ nach allen Gitterpunkten ausserhalb der Mannigfaltigkeit $\mathfrak{o}(M_1)$ vorstellen. Sodann sei $(M_2)$ die Menge aller Punkte aus $(G_2)$, welche die Strahldistanz $M_2$ von $\mathfrak{o}$ darbieten, es sei $\mathfrak{p}_{\nu_1+1}$ ein beliebiger erster Punkt aus $(M_2)$, weiter, wenn $(M_2)$ noch mindestens einen Punkt ausserhalb der durch $\mathfrak{o}, \mathfrak{p}_1, \ldots \mathfrak{p}_{\nu_1}, \mathfrak{p}_{\nu_1+1}$ gelegten Mannigfaltigkeit enthält, $\mathfrak{p}_{\nu_1+2}$ ein solcher Punkt aus $(M_2)$ u. s. f. Man wird in dieser Art eine gewisse Anzahl $\nu_2$ von Gitterpunkten $\mathfrak{p}_{\nu_1+1}, \ldots \mathfrak{p}_{\nu_1+\nu_2}$ aus $(M_2)$ aussuchen können, so dass die Richtungen von $\mathfrak{o}$ nach $\mathfrak{p}_1, \ldots \mathfrak{p}_{\nu_1+\nu_2}$ sämmtlich unabhängig sind und schliesslich die durch $\mathfrak{o}, \mathfrak{p}_1, \ldots \mathfrak{p}_{\nu_1+\nu_2}$ gelegte Mannigfaltigkeit auch die ganze Menge $(M_2)$ aufnimmt; diese Mannigfaltigkeit heisse dann $\mathfrak{o}(M_1, M_2)$.

Es ist klar, wie man fortzufahren hat, falls auch $\nu_1 + \nu_2$ noch $< n$ ist. Man wird so immer auf eine gewisse Anzahl $\lambda$ von gewissen positiven Grössen $M_1, \ldots M_\lambda$ geführt werden, von denen jede folgende grösser als die vorhergehende ist und alle $< \frac{G}{n}$\Sic{53} sein werden; man wird dabei bestimmte Anzahlen $\nu_1, \ldots \nu_\lambda$ erlangen, so dass schliesslich
\[\nu_1 + \cdots + \nu_\lambda = n\]
ist, wird auf bestimmte $\lambda$ Mannigfaltigkeiten $\mathfrak{o}(M_1), \ldots \mathfrak{o}(M_1, \ldots M_\lambda)$ von der $\nu_1$\textsuperscript{ten}, $\ldots$ der $\nu_1 + \cdots + \nu_\lambda$\textsuperscript{ten} Ordnung kommen, von denen jede folgende die vorhergehende enthält und die letzte die Mannigfaltigkeit aller Punkte ist; und dabei wird dann $M_1$ die kleinste Strahldistanz von $\mathfrak{o}$ nach allen von $\mathfrak{o}$ verschiedenen Gitterpunkten zusammengenommen und $M_\varkappa$ $(\varkappa > 1)$ immer die kleinste Strahldistanz von $\mathfrak{o}$ nach allen Gitterpunkten ausserhalb $\mathfrak{o}(M_1, \ldots M_{\varkappa-1})$ zusammengenommen bedeuten. Endlich wird es dabei, auf eine oder mehrere Arten, möglich sein, $n$ Gitterpunkte $\mathfrak{p}_1, \ldots \mathfrak{p}_n$ in $n$ unabhängigen Richtungen von $\mathfrak{o}$ aus zu wählen, so dass von den $n$ Strahldistanzen
\[S(\mathfrak{o}\mathfrak{p}_1) = S_1, \ldots S(\mathfrak{o}\mathfrak{p}_n) = S_n\]
die $\nu_1$ ersten gleich $M_1$, die $\nu_2$ folgenden gleich $M_2$, $\ldots$, die $\nu_\lambda$ letzten gleich $M_\lambda$ sind.

\Pg{178}Stellen jetzt $\mathfrak{q}_1, \ldots \mathfrak{q}_n$ beliebige $n$ Gitterpunkte in $n$ unabhängigen Richtungen von $\mathfrak{o}$ aus vor, und ist $\mathfrak{q}_{h_1}, \ldots \mathfrak{q}_{h_n}$ eine solche Anordnung derselben, bei der man $S(\mathfrak{o}\mathfrak{q}_{h_1}) \leq \cdots \leq S(\mathfrak{o}\mathfrak{q}_{h_n})$ hat, so sind die Differenzen $S(\mathfrak{o}\mathfrak{q}_1) - S(\mathfrak{o}\mathfrak{q}_{h_1}), \ldots S(\mathfrak{o}\mathfrak{q}_n) - S(\mathfrak{o}\mathfrak{q}_{h_n})$ entweder sämmtlich Null, oder aber es ist die erste von Null verschiedene unter ihnen gewiss $> 0$. Nun sind zuvörderst $\mathfrak{q}_{h_1}, \ldots \mathfrak{q}_{h_n}$ sämmtlich von $\mathfrak{o}$ verschieden, es können weiter, wenn $\nu_1 < n$ ist, nicht die $\nu_1 + 1$ ersten von ihnen sämmtlich in $\mathfrak{o}(M_1)$ liegen, wenn $\nu_1 + \nu_2 < n$ ist, nicht die $\nu_1 + \nu_2 + 1$ ersten von ihnen sämmtlich in $\mathfrak{o}(M_1, M_2)$, $\ldots$; und sind danach die $n$ Grössen $S(\mathfrak{o}\mathfrak{q}_{h_1}), \ldots S(\mathfrak{o}\mathfrak{q}_{h_n})$ sämmtlich $\geq M_1$, spätestens von der $\nu_1 + 1$\textsuperscript{ten} an sämmtlich $\geq M_2$, spätestens von der $\nu_1 + \nu_2 + 1$\textsuperscript{ten} an sämmtlich $\geq M_3$, $\ldots$, und hat man somit für jeden Werth $k = 1, \ldots n$ immer $S(\mathfrak{o}\mathfrak{q}_{h_k}) \geq S(\mathfrak{o}\mathfrak{p}_k)$. Um so mehr sind dann die Differenzen
\[S(\mathfrak{o}\mathfrak{q}_1) - S_1, \ldots S(\mathfrak{o}\mathfrak{q}_n) - S_n\]
entweder sämmtlich Null oder aber ist die erste von Null verschiedene unter ihnen gewiss $> 0$. Nach dieser Eigenschaft verdienen die Grössen $S_1, \ldots S_n$ die Bezeichnung als \emph{kleinstes System von} unabhängig gerichteten \emph{Strahldistanzen im Zahlengitter.}

Man setze $\nu_1 = \mu_1, \ldots \nu_1 + \cdots + \nu_\varkappa = \mu_\varkappa$, und es werde noch unter $\mu_0$ die Zahl $0$ verstanden. Nach \Go{\Here-49}{46.} kann man immer an Stelle von $x_1, \ldots x_n$ durch eine lineare Substitution mit ganzzahligen Coefficienten und mit einer Determinante $\pm 1$ solche Variabeln $y_1, \ldots y_n$ einführen, in denen eine jede Mannigfaltigkeit $\mathfrak{o}(M_1, \ldots M_{\varkappa-1})$ $(\varkappa = 1, \ldots \lambda)$ --- für $\varkappa = 1$ hat man hierunter den Punkt $\mathfrak{o}$ zu verstehen --- durch
\[y_{\mu_{\varkappa-1}+1} = 0, \ldots y_n = 0\]
definirt erscheint. Dabei ist noch zu bemerken: stimmen zwei Gitterpunkte in den Resten ihrer Coordinaten $x_1, \ldots x_n$ in Bezug auf eine ganze Zahl $p$ als Modul überein, so überträgt sich diese Eigenschaft jedesmal auch auf die ihnen zugehörigen Werthe $y_1, \ldots y_n$.

\AtKey{\Here-sub-47-II}II. Von jetzt an sollen die Strahldistanzen $S(\mathfrak{a}\mathfrak{b})$ sowohl \emph{einhellig} wie \emph{wechselseitig} vorausgesetzt werden. Mit jedem Punkte $\mathfrak{a}$ hat dann der zu ihm in Bezug auf $\mathfrak{o}$ symmetrische Punkt $2\mathfrak{o} - \mathfrak{a}$ dieselbe Strahldistanz von $\mathfrak{o}$. Ist ferner $p$ irgend eine ganze Zahl $\geq 2$ und ergeben die Coordinaten von zwei Gitterpunkten $\mathfrak{a}$ und $\mathfrak{b}$ dasselbe System von Resten in Bezug auf $p$, so ist auch
\[\frac{\mathfrak{b} - \mathfrak{a}}{p} + \mathfrak{o} = \frac{\mathfrak{b} + (2\mathfrak{o} - \mathfrak{a}) + (p - 2)\mathfrak{o}}{p}\]
ein Gitterpunkt und die Strahldistanz von $\mathfrak{o}$ für ihn $\leq \frac{S(\mathfrak{o}\mathfrak{b}) + S(\mathfrak{o}\mathfrak{a})}{p}$. Wenn nun $p > 2$ und $S(\mathfrak{o}\mathfrak{a}) \leq M_\varkappa$ sowie $S(\mathfrak{o}\mathfrak{b}) \leq M_\varkappa$ ist, wobei $\varkappa$ eine \Pg{179}der Zahlen $1, \ldots \lambda$ sein soll, muss dann dieser letztere Gitterpunkt nothwendig in $\mathfrak{o}(M_1, \ldots M_{\varkappa-1})$ liegen, und müssen somit $\mathfrak{b}$ und $\mathfrak{a}$ in den Werthen von $y_{\mu_{\varkappa-1}+1}, \ldots y_n$ vollständig übereinstimmen. Nimmt man z. B. $p = 3$, so bieten danach die Werthe von $y_{\mu_{\varkappa-1}+1}, \ldots y_n$ bei allen Gitterpunkten $\mathfrak{a}$, für die man $S(\mathfrak{o}\mathfrak{a}) \leq M_\varkappa$ hat, gewiss nicht mehr als $3^n$ verschiedene Systeme dar.

Ist $n = 2$ und nimmt man für $S(\mathfrak{o}\mathfrak{x}) \leq 1$ z. B. den Bereich
\[-1 \leq x_1 \leq 1, \quad -1 \leq tx_2 \leq 1,\]
wobei $t$ eine Grösse $> 1$ sein möge, so hat man $S_1 = 1$, $S_2 = t$ und $\mathfrak{p}_1$ unter den zwei Punkten $x_1 = \pm 1$, $x_2 = 0$ und $\mathfrak{p}_2$ unter allen Punkten, für die $-t \leq x_1 \leq t$, $x_2 = \pm 1$ ist, zu wählen. Man sieht daraus, dass im Allgemeinen für die Anzahl der verschiedenen Arten, auf welche man $n$ Gitterpunkte in $n$ unabhängigen Richtungen von $\mathfrak{o}$ aus mit möglichst kleinen Strahldistanzen von $\mathfrak{o}$ wählen kann, nicht eine bloss von $n$ abhängende obere Grenze angegeben werden kann. Dies wird jedoch möglich, sowie die Aichfläche der Strahldistanzen, die Fläche $S(\mathfrak{o}\mathfrak{x}) = 1$, überall convex oder doch wenigstens \emph{in allen rationalen Richtungen convex} ist; unter letzterem Ausdrucke soll verstanden werden, dass keine Strecke $\mathfrak{a}\mathfrak{b}$ mit rationaler Richtung $\mathfrak{a}\mathfrak{b}$ dieser Fläche ganz angehört; diese Eigenschaft überträgt sich dann offenbar auf jede Fläche constanter Strahldistanz. Trifft nun diese Eigenschaft zu, und ist $\mathfrak{a}$ ein Punkt aus der Menge $(M_\varkappa)$, also für ihn jedenfalls $y_{\mu_{\varkappa-1}+1}, \ldots y_n$ nicht sämmtlich Null, und $\mathfrak{b}$ ein von $\mathfrak{a}$ und von $2\mathfrak{o} - \mathfrak{a}$ verschiedener Gitterpunkt, für den man $S(\mathfrak{o}\mathfrak{b}) \leq M_\varkappa$ hat, so können niemals $\mathfrak{a}$ und $\mathfrak{b}$ in den Resten ihrer Coordinaten modulo 2 übereinstimmen. Denn es stimmt dann $\mathfrak{b}$ gewiss nicht sowohl mit $\mathfrak{a}$ wie mit $2\mathfrak{o} - \mathfrak{a}$ in den Werthen $y_{\mu_{\varkappa-1}+1}, \ldots y_n$ überein; es seien diese Werthe etwa für $\mathfrak{b}$ und $\mathfrak{a}$ verschieden; dann liegt der Punkt $\frac{\mathfrak{b} + (2\mathfrak{o} - \mathfrak{a})}{2}$ gewiss nicht in $\mathfrak{o}(M_1, \ldots M_{\varkappa-1})$ und kann nun nicht ein Gitterpunkt sein, denn er müsste als ein Punkt der Strecke von $2\mathfrak{o} - \mathfrak{a}$ nach $\mathfrak{b}$, indem diese Punkte dem Körper $S(\mathfrak{o}\mathfrak{x}) \leq M_\varkappa$ angehören und diese Strecke eine rationale Richtung hat, eine Strahldistanz $< M_\varkappa$ von $\mathfrak{o}$ besitzen, was dann der Bedeutung von $M_\varkappa$ entgegen wäre. Beachtet man noch, dass für $\mathfrak{b}$ hier insbesondere der Punkt $\mathfrak{o}$ eintreten kann, so kommen danach für einen jeden Punkt $\mathfrak{p}_k$ sicher nicht mehr als $2^{n+1} - 2$ Gitterpunkte, für die Auswahl der $n$ Punkte $\mathfrak{p}_1, \ldots \mathfrak{p}_n$ also gewiss nicht mehr als $(2^{n+1} - 2)^n$ Möglichkeiten in Betracht.

\setcounter{footnote}{0}\PaperStart{51}{48. Eine Anwendung auf die endlichen Gruppen ganzzahliger linearer Substitutionen}
\SecTitle{\Pg{180}48.}{Eine Anwendung auf die endlichen Gruppen ganzzahliger linearer Substitutionen.}

Es möge eine einfache Anwendung des letzten Ergebnisses eingeschaltet werden. Es seien $B_1, \ldots B_w$ eine \emph{endliche} Anzahl verschiedener Operationen von folgender Art: $B_\gamma$ (für $\gamma = 1, \ldots w$) soll darin bestehen, dass man die $n$ Variabeln $x_1, \ldots x_n$ durch bestimmte $n$ Ausdrücke
\FA{48-1}\[b^{(\gamma)}_{h1} x_1 + \cdots + b^{(\gamma)}_{hn} x_n \qquad (h = 1, \ldots n) \tag{1}\]
mit lauter \emph{ganzzahligen} Coefficienten $b^{(\gamma)}_{hk}$ ersetzt. Jede dieser homogenen linearen ganzzahligen Substitutionen $B_\gamma$ soll ferner \emph{\Example{84}umkehrbar} sein, d. h. die Determinante in ihr, $| b^{(\gamma)}_{hk} |$, soll jedesmal von Null verschieden sein. Zu jedem Punkte $a_1, \ldots a_n$ oder $\mathfrak{a}$ giebt es dann immer einen bestimmten Punkt $x_1, \ldots x_n$, für welchen die vorstehenden $n$ Ausdrücke \FR{48-1}{(1)} gleich $a_1, \ldots a_n$ werden; dieser Punkt werde mit $\mathfrak{a}^{(\gamma)}$ bezeichnet. Für $n$ Punkte $\mathfrak{a}_1, \ldots \mathfrak{a}_n$, die in $n$ unabhängigen Richtungen von $\mathfrak{o}$ aus liegen, werden $\mathfrak{a}^{(\gamma)}_1, \ldots \mathfrak{a}^{(\gamma)}_n$ immer ein System von $n$ Punkten mit eben derselben Eigenschaft vorstellen, und wird dieses neue System, indem aus ihm umgekehrt die Substitution $B_\gamma$ ganz zu ersehen ist, für die verschiedenen Werthe $\gamma = 1, \ldots w$ nothwendig immer verschieden ausfallen. Endlich sollen jene $w$ Operationen eine \emph{Gruppe} bilden, d. h. wird nach einer ersten dieser Substitutionen, $B_\gamma$, von Neuem eine dieser Substitutionen, $B_\delta$, ausgeführt, so soll die resultirende Operation, welche man durch $B_\gamma B_\delta$ andeutet, immer wieder auf eine der $w$ Substitutionen hinauslaufen. Für die Anzahl $w$, die \emph{Ordnung} einer solchen endlichen Gruppe, lässt sich dann, wie jetzt gezeigt werden soll, eine nur von der Variabelnzahl $n$ abhängende obere Grenze angeben.

Zunächst sieht man, dass die Determinante jeder Substitution $B_\gamma$ gleich $\pm 1$ sein muss. Denn die $w$ Producte $B_\gamma B_1, \ldots B_\gamma B_w$, die je zu einem und demselben Index $\gamma$ gehören, sind immer durchweg verschieden und müssen daher, von der Reihenfolge abgesehen, genau die Substitutionen $B_1, \ldots B_w$ ergeben. Betrachtet man nun unter den zweiten Factoren dieser Producte einmal einen solchen mit möglichst grossem und dann einen solchen mit möglichst kleinem absoluten Betrag der Determinante, so ergiebt sich, dass der absolute Betrag der Determinante von $B_\gamma$ weder $> 1$, noch $< 1$ sein kann, also viel\Pg{181}mehr $= 1$ sein muss. Für einen \emph{Gitterpunkt} $\mathfrak{a}$ erscheinen nunmehr auch alle Punkte $\mathfrak{a}^{(\gamma)}$ als Gitterpunkte.

Nun denke man sich irgend welche einhellige und wechselseitige Strahldistanzen $T(\mathfrak{a}\mathfrak{b})$ mit einer in allen rationalen Richtungen convexen Aichfläche; z. B. giebt es bereits solche Flächen als Begrenzungen von Parallelepipeda. Die Eigenschaften, die dadurch dem Körper $T(\mathfrak{o}\mathfrak{x}) \leq 1$ zukommen, werden dann auch jedem der Körper $T(\mathfrak{o}\mathfrak{x}^{(\gamma)}) \leq 1$ $(\gamma = 1, \ldots w)$ zu Theil. Man schreibe $T(\mathfrak{o}\mathfrak{x}^{(\gamma)}) = T_\gamma(\mathfrak{o}\mathfrak{x})$. Indem die $w$ Producte $B_\gamma B_1, \ldots B_\gamma B_w$ immer, abgesehen von der Reihenfolge, mit $B_1, \ldots B_w$ zusammenfallen, werden bei jedem Index $\gamma$ die $w$ Werthe $T_1(\mathfrak{o}\mathfrak{x}^{(\gamma)}), \ldots T_w(\mathfrak{o}\mathfrak{x}^{(\gamma)})$, abgesehen von der Reihenfolge, mit den Werthen $T_1(\mathfrak{o}\mathfrak{x}), \ldots T_w(\mathfrak{o}\mathfrak{x})$ identisch sein. Der durch das gleichzeitige Bestehen der $w$ Gleichungen
\[T_1(\mathfrak{o}\mathfrak{x}) < 1\Sic{54}, \ldots T_w(\mathfrak{o}\mathfrak{x}) \leq 1\]
definirte Bereich von Punkten, der $K$ heisse, hat daher die Eigenschaft, dass mit irgend einem Punkte $\mathfrak{x}$ ihm jedesmal alle $w$ Punkte $\mathfrak{x}^{(1)}, \ldots \mathfrak{x}^{(w)}$ angehören. Nun hat $K$ wie jeder der Körper $T_\gamma(\mathfrak{o}\mathfrak{x}) \leq 1$ zunächst $\mathfrak{o}$ als Mittelpunkt und auch inneren Punkt; weiter liegt jeder Punkt der Begrenzung von $K$ auf mindestens einer der Flächen $T_\gamma(\mathfrak{o}\mathfrak{x}) = 1$, und ist eine Stützebene durch ihn an diese Fläche dann jedesmal auch eine Stützebene an $K$; endlich kann auch die Begrenzung von $K$ keine Strecke von rationaler Richtung enthalten, denn von beliebigen $2w + 1$ Punkten einer solchen Strecke müssten gewiss irgend drei sich auf einer und derselben Fläche $T_\gamma(\mathfrak{o}\mathfrak{x}) = 1$ befinden. Danach ist die Begrenzung von $K$ wieder eine in allen rationalen Richtungen convexe Fläche mit $\mathfrak{o}$ als Mittelpunkt. Bezeichnet man nun mit $S(\mathfrak{a}\mathfrak{b})$ die Strahldistanzen, für welche $K$ den Aichkörper vorstellt, so lässt sich ein System von $n$ Gitterpunkten in $n$ unabhängigen Richtungen von $\mathfrak{o}$ aus und mit möglichst kleinen Strahldistanzen $S(\mathfrak{o}\mathfrak{x})$ nach \Go{\Here-50}{47.} gewiss auf nicht mehr als $(2^{n+1} - 2)^n$ Arten angeben. Es besteht nun hier die Eigenschaft $S(\mathfrak{o}\mathfrak{x}^{(\gamma)}) = S(\mathfrak{o}\mathfrak{x})$ $(\gamma = 1, \ldots w)$; ist $\mathfrak{p}_1, \ldots \mathfrak{p}_n$ ein erstes System von $n$ Gitterpunkten jener Art, so stellen daher $\mathfrak{p}_1^{(\gamma)}, \ldots \mathfrak{p}_n^{(\gamma)}$ für $\gamma = 1, \ldots w$ jedesmal ein eben solches System vor, und da je $w$ in dieser Weise zusammengehörige Systeme von $n$ Punkten immer durchweg verschieden sind, muss nun nothwendig
\[w < (2^{n+1} - 2)^n\Sic{55}\]
sein; so ergiebt sich:

{\itshape Die Ordnung einer endlichen Gruppe von ganzzahligen homogenen linearen umkehrbaren Substitutionen mit $n$ Variabeln ist immer $\leq (2^{n+1} - 2)^n$.\par}

\setcounter{footnote}{0}\PaperStart{52}{49. Von den positiven quadratischen Formen und ihren ganzzahligen Transformationen in sich}
\SecTitle{\Pg{182}49.}{Von den positiven quadratischen Formen und ihren ganzzahligen Transformationen in sich.}

\AtKey{\Here-sub-49-I}I. Eine quadratische Form mit $n$ Variabeln $x_1, \ldots x_n$ und reellen Coefficienten, $f = \sum a_{hk} x_h x_k$ $(h, k = 1, \ldots n)$, wobei immer $a_{kh} = a_{hk}$ vorausgesetzt wird, heisst \emph{positiv}, wenn sie für jedes System von reellen Werthen der Variabeln ausser dem Systeme $0, \ldots 0$ immer positiv ausfällt. Es werde, wenn $m$ eine der Zahlen $1, \ldots n$ bedeutet und $h_1, \ldots h_m$; $k_1, \ldots k_m$ je $m$ verschiedene Zahlen der Reihe $1, \ldots n$ sind, die Determinante aus den $m^2$ Elementen $a_{hk}$ $(h = h_1, \ldots h_m; k = k_1, \ldots k_m)$, $h$ als den Index der Horizontal\nobreakdash-, $k$ als den der Verticalreihen aufgefasst, mit $D\begin{pmatrix} h_1, & \ldots & h_m \\ k_1, & \ldots & k_m \end{pmatrix}$ bezeichnet. \emph{Dafür, dass $f$ eine positive Form vorstellt, ist,} wie man weiss, \emph{nothwendig und hinreichend, dass die $n$ Determinanten}
\[D\begin{pmatrix} 1 \\ 1 \end{pmatrix} = D_1, \quad D\begin{pmatrix} 1, & 2 \\ 1, & 2 \end{pmatrix} = D_2, \quad \ldots \quad D\begin{pmatrix} 1, & \ldots & n \\ 1, & \ldots & n \end{pmatrix} = D_n\]
\emph{sämmtlich positive Werthe haben.}

In der That, zunächst muss $D_1 = a_{11}$ als der Werth von $f$ für das System $x_1 = 1, x_2 = 0, \ldots x_n = 0$ sich $> 0$ erweisen; es lassen sich dann $d_1, \alpha_{12}, \ldots \alpha_{1n}$ auf eine Weise so bestimmen, dass, wenn man $f = d_1(x_1 + \alpha_{12}x_2 + \cdots + \alpha_{1n}x_n)^2 + f^{(1)}$ setzt, die Form $f^{(1)}$ nicht mehr $x_1$, also nur noch $x_2, \ldots x_n$, enthält; denn dabei ergiebt sich $d_1 = D_1 \gtrless 0$. Nun werde angenommen, man habe für einen gewissen Werth $h$, der $< n$ ist, bereits erwiesen, dass der in Rede stehende Charakter von $f$ einerseits die Ungleichungen $D_1 > 0, \ldots D_h > 0$ erfordert, andererseits dadurch eine bestimmte Darstellung
\[f = d_1(x_1 + \alpha_{12}x_2 + \cdots + \alpha_{1n}x_n)^2 + \cdots + d_h(x_h + \cdots + \alpha_{hn}x_n)^2 + f^{(h)}\]
mit sich bringt, worin $f^{(h)}$ nur noch $x_{h+1}, \ldots x_n$ enthält, und
\[d_1 = \frac{D_1}{D_0}, \ldots d_h = \frac{D_h}{D_{h-1}}\]
ist (unter $D_0$ die Grösse 1 verstanden). Es sei dann $d_{h+1}$ der Coefficient von $x_{h+1}^2$ in $f^{(h)}$; führt man $x_{h+1} = 1$ und, falls auch $h + 1$ noch $< n$ ist, weiter $x_{h+2} = 0, \ldots x_n = 0$ ein und setzt ausserdem nach einander die Gleichungen $\frac{1}{2}\frac{\partial f}{\partial x_1} = 0, \ldots \frac{1}{2}\frac{\partial f}{\partial x_h} = 0$ voraus, so stellt sich dabei offenbar $f = d_{h+1}$ heraus. Danach muss, wenn $f$ positiv sein soll, weiter $d_{h+1} > 0$ sein. Bei den soeben getroffenen Fest\Pg{183}setzungen ergiebt sich ferner $\frac{1}{2}\frac{\partial f}{\partial x_{h+1}} = d_{h+1}$; zieht man jetzt die Ausdrücke
\FA{49-1}\[\frac{1}{2}\frac{\partial f}{\partial x_m} = a_{m1}x_1 + \cdots + a_{mn}x_n \qquad (m = 1, \ldots n) \tag{1}\]
heran, so führt die Berechnung von $x_{h+1}$ mit Hülfe der $h + 1$ ersten dieser Gleichungen bei jenen Festsetzungen zu $D_h d_{h+1} = D_{h+1}$. So geht $D_{h+1} > 0$ hervor und daraus weiter entweder, wenn auch $h + 1$ noch $< n$ ist, eine der angenommenen analoge Darstellung von $f$ mit Bezug auf den Werth $h + 1$, oder, wenn $h + 1 = n$ ist, das gesuchte Endresultat, dass die Ungleichungen $D_1 > 0, \ldots D_n > 0$ einerseits sämmtlich nothwendig sind, damit $f$ positiv sei, und andererseits dafür auch hinreichend sind, indem sie in einer gewissen Identität
\FA{49-2}\[\begin{gathered} \sum a_{hk}x_h x_k = \xi_1^2 + \cdots + \xi_n^2, \\ \xi_h = \sqrt{d_h}\,(x_h + \alpha_{h,h+1}x_{h+1} + \cdots + \alpha_{hn}x_n), \quad d_h = \frac{D_h}{D_{h-1}} \\ (h = 1, \ldots n) \end{gathered} \tag{2}\]
unmittelbar eine Darstellung von $f$ als Summe der Quadrate von $n$ \emph{reellen} unabhängigen linearen Formen an die Hand geben.

Ist $h < k$ und setzt man in der Darstellung \FR{49-2}{(2)} von $f$ alle ausser $x_1, \ldots x_h$; $x_k$ noch vielleicht vorhandenen Variabeln gleich Null, ferner $x_k = 1$, und alsdann nach einander $\frac{1}{2}\frac{\partial f}{\partial x_1} = 0, \ldots \frac{1}{2}\frac{\partial f}{\partial x_h} = 0$, so ergiebt dieses letzte System von Gleichungen insbesondere
\[x_h + \alpha_{hk}x_k = 0,\]
während man dabei mit Hülfe der $h$ ersten unter den Ausdrücken \FR{49-1}{(1)}
\[D\begin{pmatrix} 1, & \ldots & h-1, & h \\ 1, & \ldots & h-1, & h \end{pmatrix} x_h = - D\begin{pmatrix} 1, & \ldots & h-1, & h \\ 1, & \ldots & h-1, & k \end{pmatrix} x_k\]
gewinnt, also wird
\FA{49-3}\[\alpha_{hk} = \frac{D\begin{pmatrix} 1, & \ldots & h-1, & h \\ 1, & \ldots & h-1, & k \end{pmatrix}}{D_h} \qquad (h < k). \tag{3}\]

Unter der \emph{Determinante der Form $f$} versteht man $D_n$, die Determinante der $n$ linearen Formen $\frac{1}{2}\frac{\partial f}{\partial x_1}, \ldots \frac{1}{2}\frac{\partial f}{\partial x_n}$. Aus \FR{49-2}{(2)} folgt $a_{hh} \geq d_h$ $(h = 1, \ldots n)$; indem nun $D_n = d_1 \ldots d_n$ ist, entnimmt man daraus
\FA{49-4}\[a_{11} \ldots a_{nn} \geq D_n. \tag{4}\]

Ein \emph{System von $n$ linearen Formen} mit $n$ Variabeln kann, ohne dass man die Variabeln darin zu benennen braucht, hinreichend \Pg{184}durch seine \emph{Matrix}, d. i. sein quadratisches Coefficientensystem angegeben werden; dabei sollen immer die einzelnen Horizontalreihen aus den Coefficienten der einzelnen Formen bestehen und die Verticalreihen den einzelnen Variabeln entsprechen. Unter der Matrix einer \emph{quadratischen Form} $f(x_1, \ldots x_n)$ verstehe man das quadratische Coefficientensystem der $n$ linearen Formen $\frac{1}{2}\frac{\partial f}{\partial x_1}, \ldots \frac{1}{2}\frac{\partial f}{\partial x_n}$ Eine\Sic{56} \emph{lineare Substitution}, die darin besteht, dass man $n$ schon eingeführte Variabeln gleich gewissen linearen Formen von $n$ neuen Variabeln setzt, werde durch die Matrix dieser $n$ Formen angezeigt. Wird nach einer ersten Substitution in diesem Sinne, $A$, von Neuem eine solche Substitution, $B$, angewandt, so ist das Resultat gleichbedeutend mit einer einzigen linearen Substitution, die man alsdann mit $AB$ bezeichnet. Ferner bedeute $O$ die sogenannte \emph{identische} Substitution (für $n$ Variabeln), die darin besteht, dass alle Variabeln ungeändert bleiben; und man verstehe, wenn die Determinante einer Substitution $A$ von Null verschieden ist, unter $A^{-1}$ jedesmal diejenige Substitution $U$, für welche $AU = O$ gilt.

Ein quadratisches System von $n^2$ Grössen kann so insbesondere als Symbol für eine lineare Substitution gelten; unter dem Product aus zwei solchen Systemen $A$ und $B$ versteht man dann das Coefficientensystem eben zur Substitution $AB$. Endlich werde noch, wenn $A$ ein quadratisches Grössensystem vorstellt, das daraus durch Vertauschung der Horizontal- mit den Verticalreihen hervorgehende System mit $A$ bezeichnet\Sic{57}. Dabei gilt dann die Regel $\overline{(AB)} = \bar{B}\bar{A}$.

Es stelle $A$ die Matrix von $n$ \emph{unabhängigen} reellen linearen Formen $\xi_1, \ldots \xi_n$ vor; die Determinante von $A$ ist dann von Null verschieden, und $f = \xi_1^2 + \cdots + \xi_n^2$ ist eine positive quadratische Form. Die Matrix der so definirten Form $f$ findet sich $= \bar{A}A$, und ist die Determinante dieser Form $f$ danach gleich dem Quadrat der Determinante von $A$. Wendet man auf die Variabeln in $\xi_1, \ldots \xi_n$ irgend eine lineare Substitution $B$ an, so geht die Matrix $A$ in $AB$, die Form $f$ also in die quadratische Form $\overline{(AB)}\,AB = \bar{B}\bar{A}AB = \bar{B}fB$ über; die Determinante dieser neuen Form erweist sich dadurch gleich der Determinante von $f$, multiplicirt in das Quadrat der Determinante von $B$. Soll $BfB = f$\Sic{58} werden, so muss also jedenfalls die Determinante von $B$ gleich $+ 1$\Sic{59} sein.

\AtKey{\Here-sub-49-II}II. Es sei $f$ eine positive quadratische Form mit den $n$ Variabeln $x_1, \ldots x_n$. Indem man für $f$ die Darstellung \FR{49-2}{(2)} hat, stellt $f < 1$\Sic{60} einen besonderen überall convexen Körper mit $\mathfrak{o}$ als Mittelpunkt vor; dieser Körper wird als \emph{Ellipsoid} bezeichnet. Man nehme diesen \Pg{185}Bereich $f \leq 1$ als Aichkörper von Strahldistanzen $S(\mathfrak{a}\mathfrak{b})$, und es sei $\mathfrak{p}_1, \ldots \mathfrak{p}_n$ ein System von $n$ Gitterpunkten in $n$ unabhängigen Richtungen von $\mathfrak{o}$ aus und mit den für diesen Umstand kleinstmöglichen Strahldistanzen $\mathrm{S}_1, \ldots S_n$ von $\mathfrak{o}$. Nach \Go{\Here-50}{47.} giebt es hier gewiss nicht mehr als $(2^{n+1} - 2)^n$ verschiedene solche Systeme $\mathfrak{p}_1, \ldots \mathfrak{p}_n$. Es seien $p_1^{(k)}, \ldots p_n^{(k)}$ die Coordinaten von $\mathfrak{p}_k$ $(k = 1, \ldots n)$, und es sei $P$ das quadratische System aus den Grössen $p_h^{(k)}$, $h$ als den Index der Horizontalreihen genommen. Ist dann $B$ irgend eine Substitution mit ganzzahligen Coefficienten, durch welche $f$ in sich selbst übergeht, so werden die $n$ Verticalreihen des Systems $BP = Q$ ebenfalls nach einander die Coordinaten von $n$ solchen Gitterpunkten $\mathfrak{q}_1, \ldots \mathfrak{q}_n$ ergeben, die in $n$ unabhängigen Richtungen von $\mathfrak{o}$ aus liegen und für welche man $S(\mathfrak{o}\mathfrak{q}_1) = S_1, \ldots S(\mathfrak{o}\mathfrak{q}_n) = S_n$ hat. Ueberdies fällt dieses System $BP$ für verschiedene Substitutionen $B$ immer verschieden aus. Daraus entspringt der Satz:

{\itshape Eine positive quadratische Form mit $n$ Variabeln besitzt gewiss nicht mehr als $(2^{n+1} - 2)^n$ ganzzahlige Transformationen in sich.\par}

Die ganzzahligen Transformationen einer positiven quadratischen Form $f$ in sich bilden nun jedesmal eine \emph{Gruppe} von endlicher Ordnung. Hat man andererseits irgend eine endliche Gruppe von ganzzahligen umkehrbaren Substitutionen für $n$ Variabeln, $B_1, \ldots B_w$, so nehme man zunächst eine positive quadratische Form $\varphi$ mit $n$ Variabeln beliebig an; sind dann $\varphi_1, \ldots \varphi_w$ diejenigen Formen, in welche $\varphi$ durch $B_1, \ldots B_w$ übergeht, so stellt $\varphi_1 + \cdots + \varphi_w = f$ ebenfalls eine positive quadratische Form vor, und es geht diese Form $f$ durch jede der Substitutionen $B_\gamma$ in sich selbst über, indem immer
\[B_1 B_\gamma, \ldots B_w B_\gamma,\]
abgesehen von der Reihenfolge, mit $B_1, \ldots B_w$ übereinstimmen. Also ist die vorgelegte Gruppe ganz enthalten in der Gruppe derjenigen ganzzahligen Substitutionen, durch welche die Form $f$ in sich selbst übergeht. Die Aufgabe, alle endlichen Gruppen ganzzahliger Substitutionen zu bestimmen, wird danach naturgemäss in der Theorie der positiven quadratischen Formen ihre Erledigung finden.

\AtKey{\Here-sub-49-III}III. Stellt $B$ irgend ein quadratisches System von $n^2$ Elementen vor und $t$ eine Constante, so bedeute $tB$ dasjenige System, welches aus $B$ durch Multiplication aller Elemente mit $t$ hervorgeht. Sind $B = \| b_{hk} \|$ und $C = \| c_{hk} \|$ $(h, k = 1, \ldots n)$ zwei quadratische Systeme von $n^2$ Grössen, so verstehe man unter $B + C$ das quadratische System aus den $n^2$ Grössen $b_{hk} + c_{hk}$ $(h, k = 1, \ldots n)$. Findet man \Pg{186}unter den Potenzen $B, B^2, \ldots$ einer Substitution $B$ die identische Substitution $O$, und zwar zum ersten Male in $B^m$, so heisst $B$ von der \emph{Ordnung} $m$. Endlich mögen, wenn es sich um Substitutionen mit ganzzahligen Coefficienten handelt, zwei Substitutionen $B = \| b_{hk} \|$ und $C = \| c_{hk} \|$ $(h, k = 1, \ldots n)$ \emph{congruent} in Bezug auf eine ganze Zahl $q$ heissen, wenn alle $n^2$ Congruenzen $b_{hk} \equiv c_{hk} \pmod{q}$ $(h, k = 1, \ldots n)$ statthaben.

In Crelles Journal Bd. 100, S. 449 und Bd. 101, S. 196 habe ich den folgenden Satz aufgestellt, der für die Theorie der endlichen Gruppen ganzzahliger Substitutionen von der grössten Bedeutung ist:

{\itshape Eine ganzzahlige und von der identischen verschiedene Substitution von endlicher Ordnung erweist sich in Bezug auf jede Zahl $l \geq 3$ schon immer als nicht congruent der identischen Substitution.\par}

Dieser Satz lässt sich nach einer Bemerkung, die ich Herrn Franklin verdanke, einfacher als in den erwähnten Aufsätzen folgendermassen beweisen:

Es sei $B$ irgend eine ganzzahlige Substitution, die verschieden von $O$ ist, aber entweder in Bezug auf die Zahl 4 oder in Bezug auf eine ungerade Primzahl $p$ der Substitution $O$ congruent erscheint; (jede Zahl $\geq 3$, die nicht durch 4 aufgeht, enthält wenigstens eine ungerade Primzahl als Factor). Man verstehe unter $q$ in dem ersteren Falle die Primzahl 2, in dem anderen die Primzahl $p$. Nach Voraussetzung sind in $B - O$ gewiss nicht alle Coefficienten Null; es sei $q^\mu$ die höchste in ihnen allen aufgehende Potenz von $q$; man soll nun $\mu \geq 2$ im Falle $q = 2$ und $\mu \geq 1$ im Falle $q = p$ haben. Man setze $B = O + q^\mu \Psi$, dann sind in $\Psi$ die Coefficienten noch sämmtlich ganze Zahlen, aber nicht mehr durchweg durch $q$ theilbar. Aus dieser Gleichung leitet man mit Rücksicht auf die Bedingung, der $\mu$ zu genügen hat, für eine jede zu $q$ relativ prime positive ganze Zahl $t$:
\[\begin{gathered} B^t \equiv O + tq^\mu \Psi \pmod{q^{\mu+1}}, \\ B^{tq} \equiv O + tq^{\mu+1} \Psi \pmod{q^{\mu+2}}, \ldots B^{tq^\tau} \equiv O + tq^{\mu+\tau} \Psi \pmod{q^{\mu+\tau+1}} \end{gathered}\]
her, und danach fällt niemals eine Potenz von $B$ mit positivem Exponenten gleich $O$ aus, somit kann $B$ nicht von endlicher Ordnung sein.

Diesem Satze zufolge können in einer endlichen Gruppe von ganzzahligen umkehrbaren Substitutionen niemals zwei verschiedene Substitutionen $B$ und $C$ in Bezug auf 4 oder in Bezug auf eine ungerade Primzahl $p$ congruent sein. Denn mit $B$ und $C$ würde in der Gruppe auch die Substitution $B^{-1}C$ auftreten, diese würde also eben\Pg{187}falls von endlicher Ordnung sein; sie fiele nun $\equiv O \pmod{4 \text{ oder } p}$ aus und wäre doch von $O$ verschieden. In einer Gruppe von dem bezeichneten Charakter werden mithin in Bezug auf eine irgendwie angenommene ganze Zahl $l \geq 3$ die verschiedenen Substitutionen schon immer durchweg verschiedene Reste lassen. Dabei kommen ferner nur solche Reste in Betracht, deren Determinante $\equiv \pm 1 \pmod{l}$ ist. Für $l = 3$ z. B. entnimmt man hieraus, dass die Ordnung einer endlichen Gruppe von ganzzahligen umkehrbaren linearen Substitutionen gewiss stets $< 3^{n^2}$ ist. Es ermöglicht der gefundene Satz aber noch eine viel tiefere Folgerung (vgl. Crelles Journ. Bd. 101, S. 198), nämlich dass in der Ordnung einer solchen endlichen Gruppe eine beliebige Primzahl $q$ jedesmal höchstens in der Potenz mit dem Exponenten
\[\left[\frac{n}{q - 1}\right] + \left[\frac{n}{q(q - 1)}\right] + \left[\frac{n}{q^2(q - 1)}\right] + \cdots\]
enthalten ist, und zwar tritt diese Potenz von $q$ immer in gewissen dieser Ordnungszahlen wirklich auf. Die Klammer $[\ ]$ hier dient als Functionszeichen für die grösste in dem von ihr umschlossenen Argument enthaltene ganze Zahl, und ist die Summe hier soweit fortzusetzen, als die Glieder darin nicht Null werden. Insbesondere ergiebt dieses Theorem, dass in den fraglichen Ordnungen überhaupt nur solche Primzahlen, die $\leq n + 1$ sind, auftreten können, und ferner, dass jede dieser Ordnungen in der Zahl $(2n)!$ aufgeht.

\setcounter{footnote}{0}\PaperStart{53}{50. Oekonomie der kleinsten Strahldistanzen}
\SecTitle{50.}{\Example{60}Oekonomie der kleinsten Strahldistanzen.}

Wir nehmen jetzt die in \Go{\Here-50}{47.} unterbrochene Untersuchung mit den dort eingeführten Begriffen und Bezeichnungen wieder auf.

\AtKey{\Here-sub-50-I}I. Es seien irgend welche einhellige und wechselseitige Strahldistanzen $S(\mathfrak{a}\mathfrak{b})$ gegeben, und es sei $\mathfrak{p}_1, \ldots \mathfrak{p}_n$ ein System von $n$ Gitterpunkten in $n$ \emph{unabhängigen} Richtungen von $\mathfrak{o}$ aus und mit den für diesen Umstand \emph{kleinstmöglichen} Strahldistanzen $S_1, \ldots S_n$ von $\mathfrak{o}$; es seien $p_1^{(k)}, \ldots p_n^{(k)}$ die Coordinaten von $\mathfrak{p}_k$ $(k = 1, \ldots n)$, und es bedeute $P$ die Substitution
\FA{50-1}\[x_h = p_h^{(1)} v_1 + \cdots + p_h^{(n)} v_n \qquad (h = 1, \ldots n). \tag{1}\]
Die Determinante von $P$ stellt eine von Null verschiedene ganze Zahl vor, ihr absoluter Betrag werde mit $N$ bezeichnet; es giebt diese Grösse $N$ dann zugleich das Volumen des durch
\FA{50-2}\[0 \leq v_1 \leq 1, \ldots 0 \leq v_n \leq 1 \tag{2}\]
\Pg{188}definirten Parallelepipedum an. Für den Punkt $x_1, \ldots x_n$ oder $\mathfrak{x}$ vermitteln die in \FR{50-1}{(1)} eingehenden Werthe $v_1, \ldots v_n$ die Formel
\FA{50-3}\[\mathfrak{x} - \mathfrak{o} = v_1(\mathfrak{p}_1 - \mathfrak{o}) + \cdots + v_n(\mathfrak{p}_n - \mathfrak{o}). \tag{3}\]
Der zu $\mathfrak{p}_k$ in Bezug auf $\mathfrak{o}$ symmetrische Punkt wird danach z. B. gleich $\mathfrak{o} - (\mathfrak{p}_k - \mathfrak{o}) = 2\mathfrak{o} - \mathfrak{p}_k$ zu setzen sein.

Das \emph{Zahlengitter in} $v_1, \ldots v_n$, d. h. die Menge aller Punkte mit ganzzahligen Werthen von $v_1, \ldots v_n$, findet sich ganz dem Zahlengitter in $x_1, \ldots x_n$ einverleibt und ist sogar mit diesem identisch, wenn man im Besonderen $N = 1$ hat. Nun erhält man durch die Translationen des Bereichs
\FA{50-4}\[0 \leq v_1 < 1, \ldots 0 \leq v_n < 1 \tag{4}\]
von $\mathfrak{o}$ nach allen Punkten des Zahlengitters in $v_1, \ldots v_n$ offenbar die ganze Mannigfaltigkeit der Punkte $\mathfrak{x}$ überdeckt und findet dabei jeden Punkt $\mathfrak{x}$ auf eine Weise erzeugt. Man schliesst aus diesem Umstande, wenn man jetzt zur Berechnung des Volumens des Parallelepipedum \FR{50-2}{(2)} den Satz aus \Go{\Here-sub-25-III}{25. III} in Anwendung bringt, dass die Anzahl der im Bereiche \FR{50-4}{(4)} vorhandenen verschiedenen Gitterpunkte genau dem letzteren Volumen gleich wird, also $N$ beträgt. Aus den bezüglichen $N$ Gitterpunkten geht dann durch Addition von
\[v_1(\mathfrak{p}_1 - \mathfrak{o}) + \cdots + v_n(\mathfrak{p}_n - \mathfrak{o})\]
für alle ganzen Zahlen $v_1, \ldots v_n$ genau das vollständige Zahlengitter in $x_1, \ldots x_n$ hervor.

\AtKey{\Here-sub-50-II}II. Aus \FR{50-3}{(3)} erhält man mit Rücksicht auf die Eigenschaften \emph{einhelliger} und \emph{wechselseitiger} Strahldistanzen:
\FA{50-5}\[S(\mathfrak{o}\mathfrak{x}) \leq S_1 \operatorname{abs} v_1 + \cdots + S_n \operatorname{abs} v_n. \tag{5}\]

Nun bedeute $\mathfrak{N}$ den Bereich derjenigen Punkte $\mathfrak{x}$, für welche man
\FA{50-6}\[\operatorname{abs} v_1 + \cdots + \operatorname{abs} v_n \leq 1 \tag{6}\]
hat. Dieser Bereich ist ein besonderer nirgends concaver Körper mit $\mathfrak{o}$ als Mittelpunkt; er zerlegt sich in die $2^n$ \emph{Zellen} (vgl. 9), welche je eine Ecke in $\mathfrak{o}$, eine in $\mathfrak{p}_1$ \emph{oder} $2\mathfrak{o} - \mathfrak{p}_1, \ldots$ eine in $\mathfrak{p}_n$ \emph{oder} $2\mathfrak{o} - \mathfrak{p}_n$ besitzen, und diese $2^n$ Zellen erscheinen mit Hülfe der $n$ Ebenen $v_k = 0$ durchweg in ihren inneren Punkten getrennt; nun hat jede von ihnen ein Volumen $= \frac{1}{n!} N$, und ergiebt sich das Volumen von $\mathfrak{N}$ dadurch $= \frac{2^n N}{n!}$.

Es sei jetzt $\mathfrak{x}$ irgend ein Punkt im \emph{Inneren} von $\mathfrak{N}$ und dabei in der Mannigfaltigkeit $\mathfrak{o}(M_1, \ldots M_\varkappa)$, aber nicht bereits in der Mannigfaltigkeit $\mathfrak{o}(M_1, \ldots M_{\varkappa-1})$ gelegen, wobei $\varkappa$ irgend einen der Werthe $1, \ldots \lambda$ bedeuten kann (s. \Go{\Here-sub-47-I}{47. I}); es soll also die letzte \Pg{189}von Null verschiedene unter den Grössen $v_1, \ldots v_n$ für $\mathfrak{x}$ einen Index aus der Reihe $\mu_{\varkappa-1} + 1, \ldots \mu_\varkappa$ haben; dann folgt aus \FR{50-5}{(5)}:
\[S(\mathfrak{o}\mathfrak{x}) < M_\varkappa.\]
Der Bedeutung der Grössen $M_\varkappa$ zufolge kann danach ein solcher Punkt $\mathfrak{x}$ niemals ein Gitterpunkt sein, \emph{es enthält somit $\mathfrak{N}$ im Inneren ausser $\mathfrak{o}$ keinen Gitterpunkt.} Nunmehr lässt sich auf $\mathfrak{N}$ der Satz aus \Go{\Here-33}{30.} in Anwendung bringen, das Volumen von $\mathfrak{N}$ muss $\leq 2^n$ sein, \emph{man hat} also
\FA{50-7}\[\frac{2^n N}{n!} \leq 2^n, \quad N \leq n!. \tag{7}\]
Als positive ganze Zahl ist $N$ danach nur einer \emph{endlichen} Anzahl von Werthen fähig, und in dieser Ungleichung kann man nicht unpassend eine gewisse \emph{Oekonomie der kleinsten Strahldistanzen} erblicken.

Dieser Eigenschaft der Zahlen $p_h^{(k)}$ lassen sich einige andere, die jedoch nicht von ebensolcher Tragweite sind, an die Seite stellen. Es sei $m < n$, und man greife unter den Punkten $\mathfrak{p}_1, \ldots \mathfrak{p}_n$ irgend $m$ heraus, $\mathfrak{p}_{k_1}, \ldots \mathfrak{p}_{k_m}$ $(k_1 < \cdots < k_m)$. Die durch $\mathfrak{o}$ und diese $m$ Punkte gelegte Mannigfaltigkeit heisse $\mathfrak{E}$. Führt man nunmehr in Bezug auf irgend $n$ unabhängige rationale Richtungen, von denen die $m$ ersten die Richtungen von $\mathfrak{o}$ nach $\mathfrak{p}_{k_1}, \ldots \mathfrak{p}_{k_m}$ seien, die \emph{Reduction} des Zahlengitters im Sinne von \Go{\Here-49}{46.} aus und nennt die dabei neu einzuführenden Coordinaten $y_1, \ldots y_n$, so erscheint $\mathfrak{E}$ durch $y_{m+1} = 0, \ldots y_n = 0$ definirt, und ist jeder Punkt in $\mathfrak{E}$ bereits durch seine Werthe $y_1, \ldots y_m$ bestimmt, die dabei keiner Beschränkung unterliegen. Die verschiedenen in $\mathfrak{E}$ vorhandenen Gitterpunkte entsprechen dann genau den sämmtlichen ganzzahligen Werthsystemen von $y_1, \ldots y_m$, also sozusagen dem Zahlengitter in der Mannigfaltigkeit der Systeme $y_1, \ldots y_m$. Dabei erweist sich die Determinante aus den Coordinaten $y_1, \ldots y_m$ für die $m$ Punkte $\mathfrak{p}_{k_1}, \ldots \mathfrak{p}_{k_m}$ (nach der letzten Bemerkung in \Go{\Here-49}{46.}) gleich dem grössten gemeinsamen Theiler aller aus der Matrix
\[\| p_h^{(k)} \| \qquad (k = k_1, \ldots k_m; \; h = 1, \ldots n)\]
zu bildenden $m$-reihigen Determinanten; dieser (positive) Theiler heisse $N(k_1, \ldots k_m)$. Sodann erkennt man, dass die Punkte $\mathfrak{p}_{k_1}, \ldots \mathfrak{p}_{k_m}$ unter den verschiedenen in $\mathfrak{E}$ möglichen Systemen von $m$ Gitterpunkten in $m$ unabhängigen Richtungen von $\mathfrak{o}$ aus sich nothwendig als ein System mit möglichst kleinen Strahldistanzen von $\mathfrak{o}$ erweisen, weil beliebige $m$ unabhängige Richtungen in $\mathfrak{E}$ zusammen mit den $n - m$ nicht in $\mathfrak{E}$ enthaltenen der Richtungen $\mathfrak{o}\mathfrak{p}_1, \ldots \mathfrak{o}\mathfrak{p}_n$ jedesmal $n$ unabhängige Richtungen vorstellen. Man kann nunmehr den in der \Pg{190}Ungleichung \FR{50-7}{(7)} enthaltenen Satz auf dieses Gitter der ganzzahligen Systeme $y_1, \ldots y_m$ in $\mathfrak{E}$ in Anwendung bringen, und kommt dadurch zu der Folgerung, dass $N(k_1, \ldots k_m) \leq m!$ sein muss. Für $m = 1$ besagt diese Ungleichung, dass die Coordinaten eines jeden Punktes $\mathfrak{p}_k$ immer $n$ Zahlen ohne gemeinsamen Theiler sind.

\AtKey{\Here-sub-50-III}III. Es giebt nun eine bestimmte \emph{ganzzahlige} Substitution $Q$ \emph{mit einer Determinante} $\pm 1$ für $x_1, \ldots x_n$:
\[x_h = q_h^{(1)} y_1 + \cdots + q_h^{(n)} y_n \qquad (h = 1, \ldots n)\]
von der Wirkung, dass die Gleichungen für $P^{-1}Q = C^{-1}$ einmal die besondere Gestalt erhalten:
\[v_1 = \gamma_1^{(1)} y_1 + \cdots + \gamma_1^{(n)} y_n, \ldots v_n = \gamma_n^{(n)} y_n,\]
die durch $\gamma_h^{(k)} = 0$ $(h > k)$ charakterisirt ist, und dass ausserdem darin die Beziehungen statthaben:
\FA{50-8}\[0 < \gamma_h^{(h)}, \quad 0 \leq \gamma_h^{(k)} < \gamma_h^{(h)} \qquad (h < k). \tag{8}\]
Die Einführung dieser Substitution eben wurde in \Go{\Here-49}{46.} als die \emph{Reduction des Zahlengitters} in Bezug auf die Richtungen $\mathfrak{o}\mathfrak{p}_1, \ldots \mathfrak{o}\mathfrak{p}_n$ bezeichnet (an Stelle der Buchstaben $a$, $\beta$, $q$ dort wird hier $q$, $\gamma$, $c$ verwandt). Die Werthe $y_1, \ldots y_n$, die zu einem bestimmten Punkte $\mathfrak{p}_k$ gehören, erscheinen dann als die Coefficienten von $v_k$ in der umgekehrten Substitution $C = Q^{-1}P$:
\FA{50-9}\[y_1 = c_1^{(1)} v_1 + \cdots + c_1^{(n)} v_n, \ldots y_n = c_n^{(n)} v_n; \tag{9}\]
diese Werthe sind durchweg ganze Zahlen. Nun findet man die Determinante von $C$ gleich $N = c_1^{(1)} \ldots c_n^{(n)}$. Danach und mit Rücksicht auf \FR{50-8}{(8)} müssen jetzt alle Producte $N\gamma_h^{(k)}$ ganze Zahlen $\geq 0$ und $\leq N$ vorstellen, und \emph{so kommen} schon allein infolge der Ungleichung $N \leq n!$ (wobei der Umstand, dass $\mathfrak{N}$ im Inneren ausser $\mathfrak{o}$ keinen Gitterpunkt enthält, im Allgemeinen nur erst zu einem Theile berücksichtigt ist), für $C = Q^{-1}P$ \emph{von vornherein nur eine endliche Anzahl verschiedener ganzzahliger Substitutionen in Frage.}

Man schreibe nun $S(\mathfrak{o}\mathfrak{x}) = f(y_1, \ldots y_n) = \varphi(v_1, \ldots v_n)$. Werden für $y_1, \ldots y_n$ ganze Zahlen eingesetzt und \emph{ist unter ihnen $y_h$ von Null verschieden,} so folgt aus der Bedeutung der Coordinaten $y_1, \ldots y_n$ in Bezug auf die Mannigfaltigkeiten $\mathfrak{o}(M_1, \ldots M_\varkappa)$ (s. \Go{\Here-sub-47-I}{47. I}) jedesmal:
\FA{50-10}\[f(y_1, \ldots y_n) \geq S_h. \tag{10}\]
Für den Punkt $\mathfrak{p}_h$ speciell hat man $y_h = c_h^{(h)} > 0$ und $S(\mathfrak{o}\mathfrak{p}_h) = S_h$. Berücksichtigt man noch die Ungleichungen $S_1 < \cdots \leq S_n$\Sic{61}, so zeigt sich:

Es stellt $S_h$ immer das \emph{Minimum} vor unter \emph{allen} Werthen von \Pg{191}$f(y_1, \ldots y_n)$ \emph{für solche ganze Zahlen $y_1, \ldots y_n$, wobei in der Reihe $y_h, y_{h+1}, \ldots y_n$ mindestens eine von Null verschieden ist.}

Durch diesen Umstand ist nun das System der Grössen $S_1, \ldots S_n$ auch vollständig charakterisirt. Denn hat man irgend $n$ Gitterpunkte in $n$ unabhängigen Richtungen von $\mathfrak{o}$ aus, so ist die Determinante aus ihren Coordinaten von Null verschieden; es können daher gewiss nicht bei \emph{mehr} als $h - 1$ von den Punkten \emph{alle} $n - h + 1$ Coordinaten $y_h, y_{h+1}, \ldots y_n$ gleich Null sein, und weisen nun immer \emph{mindestens} $n - h + 1$ von ihnen Strahldistanzen $\geq S_h$ von $\mathfrak{o}$ auf.

Ist von den Grössen $v_h, v_{h+1}, \ldots v_n$ für einen Punkt mindestens eine von Null verschieden, so gilt das Nämliche bezüglich der Werthe $y_h, y_{h+1}, \ldots y_n$ des Punktes. Also findet man in \FR{50-10}{(10)} insbesondere die Ungleichungen enthalten:
\FA{50-11}\[\varphi(v_1, \ldots v_n) \geq S_h \tag{11}\]
für jedes solche System von ganzen Zahlen $v_1, \ldots v_n$, wobei in der Reihe $v_h, v_{h+1}, \ldots v_n$ mindestens eine Zahl von Null verschieden ist. $S_h$ selbst kommt hierbei einfacher zum Vorschein, nämlich direct als der Werth von $\varphi(v_1, \ldots v_n)$, wenn man $v_h = 1$ und die übrigen der Argumente $v_1, \ldots v_n$ sämmtlich $= 0$ setzt.

Der Bereich $\mathfrak{N}$ hier erscheint als ein besonderer Fall des in \Go{\Here-43}{40.} behandelten Körpers; aus den Betrachtungen dort auf \Go{\Here-p-117}{S. 117--118} ist noch zu ersehen, dass in der Ungleichung $N \leq n!$ hier, wenn $n \geq 3$ ist, niemals das Gleichheitszeichen eintritt.

Im Falle $n = 2$ stellt sich $\mathfrak{N}$ als ein Parallelogramm dar mit $\mathfrak{o}$ als einzigem Gitterpunkt im Inneren und vier Gitterpunkten in den Ecken. Alsdann hat man $N = 1$ oder $= 2$. Im ersteren Falle wird $C$ die identische Substitution. Wenn aber $N = 2$ ist, kann zunächst (mit Rücksicht noch auf $N(1) = N(2) = 1$) die Substitution $C^{-1}$ nur lauten:
\[v_1 = y_1 + \frac{1}{2} y_2, \quad v_2 = \frac{1}{2} y_2;\]
dann erweisen sich also auch die Punkte $v_1 = \pm \frac{1}{2}$, $v_2 = \pm \frac{1}{2}$, die Mittelpunkte der Seiten von $\mathfrak{N}$, als Gitterpunkte. Für diese müssen nun die Strahldistanzen von $\mathfrak{o}$ einerseits (nach \FR{50-5}{(5)}) $\leq \frac{1}{2} S_1 + \frac{1}{2} S_2$, andererseits, da die Punkte nicht auf der Linie $y_2 = 0$ liegen, $\geq S_2$ sein; also hat man hier erstens $S_1 = S_2$, und gehören zweitens auch die Mitten der Seiten von $\mathfrak{N}$ wie deren Ecken zur \emph{Begrenzung} des Bereichs $S(\mathfrak{o}\mathfrak{x}) \leq S_1$. Nunmehr vermag dieser letztere nirgends concave \Pg{192}Bereich nur mit $\mathfrak{N}$ identisch zu sein. Wenn $N = 2$ gilt, kann demnach $\frac{S(\mathfrak{o}\mathfrak{x})}{S_1} = \frac{f(y_1, y_2)}{S_1}$ nur die eine Bedeutung des Maximums unter den Beträgen von $y_1$ und $y_1 + y_2$ haben. Alsdann aber wird es angänglich sein, an Stelle von $\mathfrak{p}_1$ und $\mathfrak{p}_2$ irgend zwei, nicht in Bezug auf $\mathfrak{o}$ zu einander symmetrische unter den Ecken und Mitten der Seiten von $\mathfrak{N}$ einzuführen, und werden dabei nur nicht beide Punkte in Ecken angenommen, so kommt man auch hier zu einer Determinante vom Werthe 1 für $N$.

\AtKey{\Here-sub-50-IV}IV. Es bedeute $J$ das Volumen des Aichkörpers der Strahldistanzen $S(\mathfrak{a}\mathfrak{b})$, der hier zugleich durch $\varphi(v_1, \ldots v_n) \leq 1$ definirt erscheint. Für einen Punkt $\mathfrak{p}_h$ $(h = 1, \ldots n)$ ist jedesmal von den Werthen $v_1, \ldots v_n$ allein $v_h$ von Null verschieden und zwar $= 1$ und hat man $S(\mathfrak{o}\mathfrak{p}_h) = S_h$, danach liegt $\mathfrak{p}_h$ immer auf der Begrenzung des Körpers $\varphi\left(\frac{v_1}{S_1}, \ldots \frac{v_n}{S_n}\right) \leq 1$. Das Volumen (in $x_1, \ldots x_n$) dieses letzten Körpers ist nun $S_1 \ldots S_n J$, und mit den $n$ Punkten $\mathfrak{p}_1, \ldots \mathfrak{p}_n$ wird dieser Körper, indem er nirgends concav ist und $\mathfrak{o}$ als \emph{Mittelpunkt} hat, sogleich den ganzen Bereich $\mathfrak{N}$ enthalten. Danach muss $\frac{2^n N}{n!} \leq S_1 \ldots S_n J$ sein. Es soll nun in den nächsten Abschnitten gezeigt werden, \emph{dass bei einhelligen und wechselseitigen $S(\mathfrak{a}\mathfrak{b})$ für das System der $n$ Grössen $S_1, \ldots S_n$ immer die Ungleichung}
\FA{50-12}\[S_1 \ldots S_n J \leq 2^n \tag{12}\]
\emph{besteht.} Die Ungleichung $N \leq n!$ erscheint dann als eine einfache Consequenz hieraus.

Fasst man die vorhandenen gleichen unter den Grössen $S_1, \ldots S_n$ zu Potenzen zusammen, so kann man die Ungleichung \FR{50-12}{(12)} auch schreiben:
\[M_1^{\nu_1} \cdots M_\lambda^{\nu_\lambda} J \leq 2^n.\]
Man sieht, dass sie die in \Go{\Here-33}{30.} bewiesene Ungleichung $M_1^n J \leq 2^n$ sogleich nach sich ziehen würde, andererseits mit dieser zusammenfällt, wenn man $\lambda = 1$ hat. Für diesen Fall wäre sie also bereits durch die Betrachtungen dort erledigt. In \Go{\Here-35}{32.} wurde sodann für das Eintreten des Gleichheitszeichens in $M_1^n J < 2^n$\Sic{62} als charakteristisch gefunden, dass die kleinste Strahldistanz vom Zahlengitter nach einem variablen Punkte als Maximum den Werth $\frac{1}{2} M_1$ erlangt. Nun beträgt insbesondere die kleinste Strahldistanz vom Zahlengitter nach \Pg{193}dem Mittelpunkt der Strecke $\mathfrak{o}\mathfrak{p}_n$ jedesmal $\frac{1}{2} S_n = \frac{1}{2} M_\lambda$. Das Bestehen der Gleichung $M_1^n J = 2^n$ erforderte also vor Allem, dass $S_1 = \cdots = S_n$, d. h. $\lambda = 1$ sei; dies speciell würde nun auch aus dem Bestehen der Ungleichung \FR{50-12}{(12)} sofort zu schliessen sein.

Es soll im Nachstehenden die Ungleichung \FR{50-12}{(12)} zuvörderst für $n = 2$ erwiesen werden. Man kann alsdann, wie aus der letzten Bemerkung in \Go{\Here-sub-50-III}{III}. klar wird, die Gitterpunkte $\mathfrak{p}_1$, $\mathfrak{p}_2$ mit den Strahldistanzen $S_1$, $S_2$ von $\mathfrak{o}$ immer in solcher Weise wählen, dass
\[\mathfrak{o} + v_1(\mathfrak{p}_1 - \mathfrak{o}) + v_2(\mathfrak{p}_2 - \mathfrak{o})\]
einen \emph{jeden} Gitterpunkt mittelst \emph{ganzer} Zahlen $v_1$, $v_2$ ergiebt, d. h. \emph{dass die Determinante aus den Coordinaten von $\mathfrak{p}_1$ und $\mathfrak{p}_2$ sich $= \pm 1$ herausstellt}. Man setze nun $S(\mathfrak{o}\mathfrak{x}) = \varphi(v_1, v_2)$, so hat man in $\varphi(1, 0)$ die Grösse $S_1$, in $\varphi(0, 1)$ die Grösse $S_2$, und sind unter den Ungleichungen \FR{50-11}{(11)} speciell die folgenden enthalten:
\[\varphi(0, 1) \geq \varphi(1, 0), \quad \varphi(-1, 1) \geq \varphi(0, 1), \quad \varphi(1, 1) \geq \varphi(0, 1).\]
Da man anstatt $\mathfrak{p}_1$ hier ebenso gut den Punkt $2\mathfrak{o} - \mathfrak{p}_1$ einführen könnte, was der Ersetzung von $v_1$ durch $-v_1$ gleich käme, so ist es keine Beschränkung, wenn noch $\varphi(1, 1) \geq \varphi(-1, 1)$ angenommen wird.

Nach den Eigenschaften der $S(\mathfrak{a}\mathfrak{b})$ gelten für die Function $\varphi(v_1, v_2)$ die Beziehungen:
\[\begin{gathered} \varphi(-v_1, -v_2) = \varphi(v_1, v_2), \quad \varphi(y\beta_1, y\beta_2) = y\varphi(\beta_1, \beta_2), \\ \varphi(y\beta_1 - z\gamma_1, y\beta_2 - z\gamma_2) \geq y\varphi(\beta_1, \beta_2) - z\varphi(\gamma_1, \gamma_2), \end{gathered}\]
wenn $y > 0$ und $z > 0$ ist. Versteht man nun unter $t_1$, $t_2$ \emph{positive} Grössen, so folgt hieraus
\[\begin{gathered} \varphi(\pm t_1, 0) = t_1\varphi(1, 0), \quad \varphi(0, \pm t_2) = t_2\varphi(0, 1), \\ \varphi(\mp t_1, -t_2) = \varphi(\pm t_1, t_2), \end{gathered}\]
und hat man ferner die folgenden Relationen bei dem jedesmal davor bemerkten Grössenverhältniss von $t_1$ und $t_2$:
\[\begin{array}{lll} t_1 > t_2, & \varphi(\pm t_1, t_2) & \geq t_1\varphi(\pm 1, 1) - (t_1 - t_2)\varphi(0, 1) \geq t_2\varphi(\pm 1, 1); \\ t_1 = t_2, & \varphi(\pm t_1, t_2) & = t_2\varphi(\pm 1, 1); \\ t_1 < t_2, & \varphi(\pm t_1, t_2) & \left\} \begin{array}{l} \geq t_2\varphi(\pm 1, 1) - (t_2 - t_1)\varphi(1, 0) \geq t_1\varphi(\pm 1, 1), \\ \geq t_2\varphi(0, 1) - t_1\varphi(1, 0) \geq (t_2 - t_1)\varphi(0, 1). \end{array} \right. \end{array}\]
Danach erweist sich nun für \emph{ganze} Zahlen $v_1$, $v_2$ der Werth $\varphi(v_1, v_2)$ \emph{erstens} immer $\geq \varphi(1, 0)$, sowie nur $v_1$, $v_2$ nicht beide $= 0$ sind, \emph{zweitens} stets $\geq \varphi(0, 1)$, sowie $v_2 \gtrless 0$ ist, \emph{drittens} stets $\geq \varphi(-1, 1)$, wenn sowohl $v_2 \gtrless 0$ wie $v_1 \gtrless 0$ ist.

\Pg{194}Auf diese Weise haben die Ungleichungen
\FA{50-13}\[\varphi(1, 1) \geq \varphi(-1, 1) \geq \varphi(0, 1) \geq \varphi(1, 0) \tag{13}\]
allein schon zur Folge, dass sich $\varphi(1, 0) = S_1$, $\varphi(0, 1) = S_2$ herausstellt, und ausserdem, dass auch noch $\varphi(-1, 1) = S_3$ eine für die Function $S(\mathfrak{o}\mathfrak{x})$ von vorn herein feste Grösse in Bezug auf das Zahlengitter bedeutet. Diese Werthe $S_1$, $S_2$, $S_3$ sind durch folgenden Umstand charakterisirt: Betrachtet man irgend drei von $\mathfrak{o}$ verschiedene Gitterpunkte, von welchen auch keine zwei auf \emph{einer} geraden Linie mit $\mathfrak{o}$ liegen, so erweisen sich für sie die Strahldistanzen von $\mathfrak{o}$, der Grösse nach geordnet, immer $\geq S_1$, $\geq S_2$, $\geq S_3$, und kann insbesondere der Fall eintreten, dass hier alle drei Gleichheitszeichen auf einmal gelten.

Man fasse jetzt den Bereich $\varphi(v_1, v_2) \leq S_2$ in's Auge; er hat $\mathfrak{o}$ als Mittelpunkt und enthält ausser $\mathfrak{o}$ im \emph{Inneren} Gitterpunkte nur, wenn $S_1 < S_2$ ist, und dann bloss noch auf der Linie $v_2 = 0$. Nun hat man in diesem Bereiche \emph{entweder} durchweg $-1 \leq v_2 \leq 1$. In diesem Falle hat der Bereich auf der Linie $v_2 = 1$ nur Punkte der \emph{Begrenzung} liegen und nimmt von dieser Linie entweder eine ganze Strecke auf oder überhaupt nur den einen Punkt $v_1 = 0$, $v_2 = 1$; ist $S(\mathfrak{o}\mathfrak{x}) \leq 1$ überall convex, so kann sicher nur letzteres zutreffend sein. \emph{Oder} aber der Bereich $\varphi(v_1, v_2) \leq S_2$ enthält auch solche Punkte, für die $v_2 > 1$ ist, wird also von der Linie $v_2 = 1$ \emph{durchschnitten} und hat mit ihr eine Strecke gemein, auf der nur für die beiden Endpunkte $\varphi(v_1, v_2) = S_2$ ist. Diese Strecke hat dann nothwendig $v_1 = 0$, $v_2 = 1$ als einen Endpunkt und, falls $\varphi(-1, 1) = S_2$ ist, $v_1 = -1$, $v_2 = 1$ als anderen Endpunkt, enthält aber sonst sicherlich keinen Gitterpunkt; in diesem Falle ist also gewiss $\varphi(1, 1) > S_2$. Von dem ganzen Gebiete $v_2 \geq 2$ kann sodann hier, wie der Anblick der oben entwickelten Relationen lehrt, zum Bereiche $\varphi(v_1, v_2) \leq S_2$ höchstens nur der eine Punkt $v_1 = -1$, $v_2 = 2$ gehören, und zwar würde dieser Umstand $\varphi(-1, 2) = \varphi(-1, 1) = \varphi(0, 1) = \varphi(1, 0)$ (insonders also $S_2 = S_1$) erfordern, worin man den am Schlusse von \Go{\Here-sub-50-III}{III}. untersuchten speciellen Fall erkennt.

Diese Ausführungen lassen nebenbei Folgendes erkennen: Ist $S(\mathfrak{o}\mathfrak{x}) \leq 1$ \emph{überall convex}, so kann in \FR{50-13}{(13)} nicht das zweite und erste Gleichheitszeichen auf einmal eintreten; und sämmtliche ganzzahlige Substitutionen mit einer Determinante $\pm 1$, welche $\varphi(v_1, v_2)$ in eine Function überführen, die wieder die analogen Bedingungen zu \FR{50-13}{(13)} erfüllt, sind dann: $\begin{vmatrix} 1 & 0 \\ 0 & 1 \end{vmatrix}$, $\begin{vmatrix} -1 & 0 \\ 0 & -1 \end{vmatrix}$, dazu, wenn das erste \Pg{195}Gleichheitszeichen in \FR{50-13}{(13)} gilt, $\begin{vmatrix} 1 & 0 \\ 0 & -1 \end{vmatrix}$, $\begin{vmatrix} -1 & 0 \\ 0 & 1 \end{vmatrix}$, ferner, wenn das dritte Gleichheitszeichen in \FR{50-13}{(13)} gilt, $\begin{vmatrix} 0 & 1 \\ 1 & 0 \end{vmatrix}$, $\begin{vmatrix} 0 & -1 \\ -1 & 0 \end{vmatrix}$, dazu, wenn das erste \emph{und} dritte Gleichheitszeichen in \FR{50-13}{(13)} gelten, noch $\begin{vmatrix} 0 & -1 \\ 1 & 0 \end{vmatrix}$, $\begin{vmatrix} 0 & 1 \\ -1 & 0 \end{vmatrix}$, weiter, wenn das zweite Gleichheitszeichen in \FR{50-13}{(13)} gilt, $\begin{vmatrix} 1 & 1 \\ 0 & -1 \end{vmatrix}$, $\begin{vmatrix} -1 & -1 \\ 0 & 1 \end{vmatrix}$, dazu endlich, wenn das zweite \emph{und} dritte Gleichheitszeichen in \FR{50-13}{(13)} gelten, noch $\begin{vmatrix} 1 & 1 \\ -1 & 0 \end{vmatrix}$, $\begin{vmatrix} -1 & -1 \\ 1 & 0 \end{vmatrix}$, $\begin{vmatrix} 0 & -1 \\ 1 & 1 \end{vmatrix}$, $\begin{vmatrix} 0 & 1 \\ -1 & -1 \end{vmatrix}$, $\begin{vmatrix} -1 & 0 \\ 1 & 1 \end{vmatrix}$, $\begin{vmatrix} 1 & 0 \\ -1 & -1 \end{vmatrix}$\Sic{63}

Die Ungleichung $S_1^2 J \leq 4$ ergab sich mit Hülfe des Umstandes, dass der Bereich $\varphi(v_1, v_2) \leq S_1$ im Inneren ausser $\mathfrak{o}$ keinen Gitterpunkt enthält (s. \Go{\Here-33}{30.}). Es sei nun $S_1 < S_2$, und man betrachte den Bereich $\varphi\left(\frac{v_1}{S_1}, \frac{u_2}{S_2}\Sic{64}\right) \leq 1$. Dieser deckt sich einerseits auf der Linie $v_2 = 0$ mit $\varphi(v_1, v_2) \leq S_1$, geht andererseits aus $\varphi(v_1, v_2) \leq S_2$ hervor, indem man für einen jeden Punkt $v_1 = \beta_1$, $v_2 = \beta_2$ des letzteren Bereichs immer den Punkt $v_1 = \frac{S_1}{S_2}\beta_1$, $v_2 = \beta_2$ nimmt, wobei nun der Factor $\frac{S_1}{S_2} < 1$ ist. Hiernach und mit Rücksicht auf die oben gemachten Bemerkungen wird nun der Bereich $\varphi\left(\frac{v_1}{S_1}, \frac{v_2}{S_2}\right) \leq 1$ ebenfalls im \emph{Inneren} ausser $\mathfrak{o}$ keinen Gitterpunkt enthalten, und daraus folgt nun durch denselben allgemeinen Satz: $S_1 S_2 J \leq 4$, die Ungleichung \FR{50-12}{(12)} für $n = 2$.

Man erkennt ferner, dass, wenn $S_1 < S_2$ ist und der Bereich $\varphi\left(\frac{v_1}{S_1}, \frac{v_2}{S_2}\right) \leq 1$ von $v_2 = 1$ \emph{durchschnitten} wird, auf der Begrenzung dieses Bereichs nur vier Gitterpunkte, nämlich $v_1, v_2 = \pm 1, 0;$ $0, \pm 1$, liegen; dann ergiebt sich nach \Go{\Here-35}{32.} sogar $S_1 S_2 J < 4$. Gilt dagegen in diesem Bereiche \emph{überall} $-1 \leq v_2 \leq 1$, so sei $v_1 + \tau v_2 = 1$ eine solche gerade Linie durch $v_1 = 1$, $v_2 = 0$, wie sie stets vorhanden sein muss, welche diesen Bereich nicht durchschneidet. Dann ist $\varphi\left(\frac{v_1}{S_1}, \frac{v_2}{S_2}\right) \leq 1$ ganz enthalten in dem Parallelogramm $-1 \leq v_2 \leq 1$, $-1 \leq v_1 + \tau v_2 \leq 1$, und wird in $S_1 S_2 J \leq 4$ das Gleichheitszeichen nur eintreten, wenn jener Bereich sich mit diesem Parallelogramm \Pg{196}deckt, also $\varphi(v_1, v_2)$ identisch ist mit dem Maximum unter den Beträgen von $S_1 v_1 + \tau S_2 v_2$ und $S_2 v_2$.

Eine binäre quadratische Form $W = w_{11} x_1^2 + 2 w_{12} x_1 x_2 + w_{22} x_2^2$ trägt den Charakter einer \emph{positiven} Form (s. 49), wenn
\[w_{11} w_{22} - w_{12}^2 = D > 0\]
und $w_{11} > 0$ ist. Nimmt man für $S(\mathfrak{o}\mathfrak{x})$ die Quadratwurzel aus einer solchen Form $W$, so folgt aus den letzten Sätzen, dass es möglich ist, die Form $W$ durch eine ganzzahlige Substitution mit einer Determinante $\pm 1$ in eine Form $F = a_{11} y_1^2 + 2 a_{12} y_1 y_2 + a_{22} y_2^2$ zu transformiren, welche die Bedingungen
\[a_{11} + 2 a_{12} + a_{22} \geq a_{11} - 2 a_{12} + a_{22} \geq a_{22} \geq a_{11}\]
erfüllt\footnote{Lagrange, 1773 (Werke Bd. III. S. 698).}. Dabei hat man dann $a_{11} = S_1^2$, $a_{22} = S_2^2$, $a_{11} - 2 a_{12} + a_{22} = S_3^2$, und erscheint also diese sogenannte \emph{reducirte} Form $F$ eindeutig bestimmt; ihre ganzzahligen Transformationen in sich sind jedesmal aus der Zusammenstellung oben sogleich ersichtlich. Man hat hier $S_1 S_2 J < 4$, und diese Ungleichung bedeutet $a_{11} a_{22} < \left(\frac{4}{\pi}\right)^2 D$. Genauer findet man $a_{11} a_{22} < \frac{4}{3} D$\Sic{65} mit Hülfe der Identität:
\[\frac{4}{3}(a_{11} a_{22} - a_{12}^2) = a_{11} a_{22} + \frac{1}{3}(a_{11} + 2 a_{12})(a_{11} - 2 a_{12}) + \frac{1}{3} a_{11}(a_{22} - a_{11}).\]

\setcounter{footnote}{0}\PaperStart{54}{51. Arithmetisches über Ellipsoide. Endlichkeit von Klassenanzahlen bei positiven quadratischen Formen}
\SecTitle{51.}{Arithmetisches über Ellipsoide. Endlichkeit von Klassenanzahlen bei positiven quadratischen Formen.}

Es sei $W = \sum w_{hk} x_h x_k$ $(h, k = 1, \ldots n)$ eine \emph{positive} quadratische Form mit den $n$ Variabeln $x_1, \ldots x_n$ und einer Determinante, welche $D$ heisse. Man nehme das \emph{Ellipsoid} $W \leq 1$ als Aichkörper von Strahldistanzen an. Das Volumen $J$ dieses Körpers ist nach 40:
\[J = \frac{\left(\Gamma\left(\frac{1}{2}\right)\right)^n}{\Gamma\left(1 + \frac{n}{2}\right)} \cdot \frac{1}{\sqrt{D}}.\]

\AtKey{\Here-sub-51-I}I. Es seien $\mathfrak{p}_1, \ldots \mathfrak{p}_n$ $n$ Gitterpunkte in $n$ unabhängigen Richtungen von $\mathfrak{o}$ aus und mit den für diesen Umstand kleinstmöglichen Strahldistanzen $S_1, \ldots S_n$ von $\mathfrak{o}$. Die Coordinaten von $\mathfrak{p}_k$ $(k = 1, \ldots n)$ mögen $p_1^{(k)}, \ldots p_n^{(k)}$ heissen, und es bedeute $P$ die Substitution:
\[x_h = p_h^{(1)} v_1 + \cdots + p_h^{(n)} v_n \qquad (h = 1, \ldots n).\]
\Pg{197}Nach \Go{\Here-50}{47.} besteht für die Anzahl der \emph{verschiedenen} Substitutionen, welche hier für $P$ vorkommen können, eine nur von $n$ abhängende obere Grenze.

Man kann nun zu $P$ (und dies zunächst noch auf unendlich viele Arten) eine ganzzahlige Substitution $Q$ \emph{mit einer Determinante $\pm 1$}:
\[x_h = q_h^{(1)} y_1 + \cdots + q_h^{(n)} y_n \qquad (h = 1, \ldots n)\]
bestimmen, so dass die Gleichungen für $P^{-1}Q = C^{-1}$ von der besonderen Form werden:
\[v_1 = \gamma_1^{(1)} y_1 + \cdots + \gamma_1^{(n)} y_n, \ldots v_n = \gamma_n^{(n)} y_n,\]
wobei also in dem Ausdrucke von $v_k$, wenn $k > 1$ ist, immer die Variabeln $y_1, \ldots y_{k-1}$ fehlen.

Es gehe $W$ durch die gewählte Substitution $Q$ in die Form $F$ der Variabeln $y_1, \ldots y_n$ über, so ist die Determinante von $F$ ebenfalls $D$. Nach \Go{\Here-53}{50.} \FR{50-10}{(10)} stellt sich alsdann $S_h^2$ (für $h = 1, \ldots n$) immer dar als das \emph{Minimum} unter \emph{allen} Werthen von $F$ für solche ganzzahlige Systeme $y_1, \ldots y_n$, wobei mindestens eine der Zahlen $y_h, y_{h+1}, \ldots y_n$ von Null verschieden ist. Insbesondere hat man
\FA{51-1}\[S_1^2 \leq \cdots \leq S_n^2, \tag{1}\]
und findet man immer $F \geq S_k^2$, wenn für $y_1, \ldots y_n$ ganze Zahlen eintreten und \emph{die letzte von Null verschiedene} darunter $y_k$ ist.

Man nehme jetzt für $F$ die in \Go{\Here-sub-49-I}{49. I} gelehrte Darstellung
\[F = \eta_1^2 + \cdots + \eta_n^2\]
an, wobei $\eta_1, \ldots \eta_n$ lineare Formen sind und immer $\eta_h$ nur $y_h, y_{h+1}, \ldots y_n$ enthält, und man bilde die Form
\[F^* = \frac{\eta_1^2}{S_1^2} + \cdots + \frac{\eta_n^2}{S_n^2}.\]
Aus dieser werde sodann umgekehrt durch $Q^{-1}$ eine Form $W^*$ der Variabeln $x_1, \ldots x_n$ hergeleitet. Das Volumen des Ellipsoids $W^* \leq 1$ findet sich dabei gleich $S_1 \ldots S_n J$.

Stellt nun $x_1, \ldots x_n$ irgend einen von $\mathfrak{o}$ verschiedenen Gitterpunkt vor, so sind auch die vermittelst $Q$ dazu gehörigen Werthe $y_1, \ldots y_n$ immer ganze Zahlen und nicht durchweg gleich Null. Man finde unter ihnen etwa $y_k$ als die letzte von Null verschiedene Zahl, so sind, wenn $k < n$ ist, auch die Grössen $\eta_{k+1}, \ldots \eta_n$ für den Punkt sämmtlich Null, und hat man für ihn daher: $F = \eta_1^2 + \cdots + \eta_k^2 \geq S_k^2$, und sodann bei Berücksichtigung von \FR{51-1}{(1)}:
\[W^* = F^* = \frac{\eta_1^2}{S_1^2} + \cdots + \frac{\eta_k^2}{S_k^2} > \frac{\eta_1^2 + \cdots + \eta_k^2}{S_k^2}\Sic{66} \geq 1.\]
\Pg{198}\emph{Danach enthält nun das Ellipsoid $W^* \leq 1$ keinen Gitterpunkt ausser $\mathfrak{o}$ im Inneren}; nach \Go{\Here-43}{40.} muss daher das Volumen dieses Ellipsoids $< 2^n$ sein. So gelangt man hier zur Ungleichung:
\FA{51-2}\[S_1 \ldots S_n J < 2^n. \tag{2}\]

\AtKey{\Here-sub-51-II}II. Durch die Substitution $P$ gehe die Form $W$ in $\Phi = \sum a_{hk} v_h v_k$ über. Dabei wird nun $a_{hh} = S_h^2$ ($h = 1, \ldots n$), also findet sich
\FA{51-3}\[0 < a_{11} \leq \cdots \leq a_{nn}, \tag{3}\]
und \FR{51-2}{(2)} geht in
\FA{51-4}\[a_{11} \ldots a_{nn} < \left( \frac{2^n \Gamma\left(1 + \frac{n}{2}\right)}{\left(\Gamma\left(\frac{1}{2}\right)\right)^n} \right)^2 D \tag{4}\]
über. Sodann gilt nach \Go{\Here-53}{50.} \FR{50-11}{(11)} insonders immer $\Phi \geq a_{kk}$, wenn für $v_1, \ldots v_n$ ganze Zahlen eintreten und darunter $v_k$ die \emph{letzte} von Null verschiedene ist. Nimmt man nun $v_k = 1$, $v_h = \mp 1$ ($h < k$) und die übrigen der Argumente $v_1, \ldots v_n$, falls $n > 2$ ist, gleich $0$, so ergiebt sich daraus $a_{hh} \mp 2a_{hk} + a_{kk} \geq a_{kk}$, also
\FA{51-5}\[- a_{hh} \leq 2a_{hk} \leq a_{hh} \qquad (h < k). \tag{5}\]

Es sei $N$ der absolute Betrag der Determinante von $P$, so wird die Determinante der Form $\Phi$ gleich $DN^2$ sein; nach \Go{\Here-52}{49.} \FR{49-4}{(4)} hat man dann:
\FA{51-6}\[a_{11} \ldots a_{nn} \geq DN^2. \tag{6}\]
Diese Ungleichung und die Ungleichung \FR{51-4}{(4)} verbunden führen zu
\FA{51-7}\[N < \frac{2^n \Gamma\left(1 + \frac{n}{2}\right)}{\left(\Gamma\left(\frac{1}{2}\right)\right)^n}. \tag{7}\]
Die Zahl $N$ ist danach bei jeder Variabelnzahl $n$ immer nur einer endlichen Anzahl von Werthen fähig, wie dies allgemeiner bereits in \Go{\Here-53}{50.} dargethan wurde.

Man kann nun nach \Go{\Here-sub-50-III}{50. III.} zur Substitution $P$ die obige Substitution $Q$ mit einer Determinante $\pm 1$ insbesondere, und \emph{dies jetzt nur auf eine Weise}, noch so wählen, dass die Coefficienten in $P^{-1}Q = C^{-1}$ zugleich die weiteren Bedingungen erfüllen:
\[0 < \gamma_h^{(h)}, \quad 0 \leq \gamma_h^{(k)} < \gamma_h^{(h)}, \quad h < k \qquad (h, k = 1, \ldots n).\]
In dieser Weise werde $C^{-1}$ fortan vorausgesetzt. Indem $C = Q^{-1}P$ lauter ganzzahlige Coefficienten hat und unter diesen die Werthe $\frac{1}{\gamma_h^{(h)}}$ vorkommen und $N$ die Determinante von $C$ ist, werden dann die Grössen $\gamma_h^{(h)}$ gewiss sämmtlich $\leq 1$ und weiter alle Producte $N\gamma_h^{(k)}$ \Pg{199}ganze Zahlen $\geq 0$ und $\leq N$ sein. Mit Rücksicht auf diese Umstände entnimmt man aus der Ungleichung \FR{51-7}{(7)}, dass jetzt für $C^{-1}$ bei jedem Werthe $n$ von vorn herein nur eine \emph{endliche} Anzahl verschiedener Substitutionen in Frage kommen.

\AtKey{\Here-sub-51-III}III. Unter einer \emph{Klasse} von positiven quadratischen Formen verstehe man die Gesammtheit aller Formen, welche aus \emph{einer} solchen Form durch alle möglichen ganzzahligen Substitutionen mit einer Determinante $\pm 1$ hervorgehen; als Ausgangsform kann dabei jede beliebige der Klasse in gleicher Weise dienen. Die Formen $W$ und $F$ oben gehören so zu \emph{einer} Klasse.

Eine Form $W$ heisse \emph{ganzzahlig}, wenn alle ihre Coefficienten $w_{hk}$ ganze Zahlen sind. Ist die Form $W$ oben ganzzahlig, so gilt dasselbe von der Form $\Phi = \bar{P}WP$. Als \emph{positive} ganze Zahlen müssen dann $a_{11}, \ldots a_{nn}$ sämmtlich $\geq 1$ sein, und mit Rücksicht hierauf entnimmt man schon allein aus den Ungleichungen \FR{51-4}{(4)} und \FR{51-5}{(5)}, dass, sowie nur der Werth von $D$ gegeben ist, für die Grössen $a_{hk}$ jedesmal nur eine \emph{endliche} Anzahl verschiedener ganzzahliger Systeme in Frage kommen. Es ist also einerseits die Anzahl der \emph{verschiedenen Formen $\Phi$}, auf welche alle überhaupt existirenden ganzzahligen Formen $W$ mit einer gegebenen Determinante $D$ führen, eine \emph{endliche}; da nun andererseits aus diesen Formen $\Phi$ wieder durch eine nur \emph{endliche} Anzahl von \emph{Substitutionen} $C^{-1}$ sich Formen $F$ aus allen den Klassen $W$ ergeben, so entspringt der Satz:

{\itshape Zu jeder positiven Zahl $D$ giebt es immer nur eine endliche Anzahl von Klassen ganzzahliger positiver quadratischer Formen mit $n$ Variabeln von der Determinante $D$.\par}

Diesen Satz hat für eine beliebige Variabelnzahl $n$ zuerst Herr Hermite in seinen an Jacobi gerichteten Briefen\footnote{Crelle's Journal Bd. 40, S. 261--315.} bewiesen, und zwar durch Aufstellung gewisser Ungleichungen in Bezug auf positive quadratische Formen, welche in der Art, wie die Coefficienten der Formen in ihnen eingehen, den hier entwickelten Relationen ähnlich, hinsichtlich der in ihnen auftretenden numerischen Constanten aber weniger scharf sind.

\setcounter{footnote}{0}\PaperStart{55}{52. Berechnung eines Volumens durch successive Integrationen}
\SecTitle{52.}{Berechnung eines Volumens durch successive Integrationen.}

Wie der Beweis der Ungleichung $M^n J \leq 2^n$ in \Go{\Here-33}{30.} auf's engste mit den Betrachtungen zusammenhing, aus welchen heraus der Begriff \Pg{200}des Volumens überhaupt entstand, so beruht der allgemeine Nachweis der Ungleichung $M_1^{\nu_1} \ldots M_\lambda^{\nu_\lambda} J \leq 2^n$ hauptsächlich auf einer besonderen Art, das Volumen $J$ auszudrücken, worüber hier zunächst die erforderlichen Hülfssätze entwickelt werden sollen.

Die Mannigfaltigkeit aller Punkte $x_1, \ldots x_n$ werde mit $\mathfrak{X}$ bezeichnet. Eine gegebene Punktmenge $\mathfrak{P}$ charakterisirt sich als ein \emph{nirgends concaver Körper} in $\mathfrak{X}$ bereits durch die folgenden zwei Eigenschaften:

{\itshape 1\textsuperscript{0} dass eine gerade Linie mit der Menge regelmässig sei es keinen Punkt, sei es einen Punkt, sei es eine Strecke von Punkten gemein hat,\par}

2\textsuperscript{0} \emph{dass in der Menge irgend $n + 1$, nicht zusammen in einer Ebene gelegene Punkte existiren.} Denn mit solchen $n + 1$ Punkten wird die Menge auf Grund von 1\textsuperscript{0} immer sogleich die ganze \emph{Zelle} (s. \Go{\Here-12}{9.}), welche sich durch die Punkte als Ecken bestimmt, enthalten und also jedenfalls ein \emph{Inneres} besitzen (s. 11). Ist dann $\mathfrak{c}$ irgend ein innerer Punkt von $\mathfrak{P}$, und erwägt man die Eigenschaft 1\textsuperscript{0} zunächst allein für die durch $\mathfrak{c}$ gehenden geraden Linien, so erkennt man genau die Existenz von bestimmten Strahldistanzen $S(\mathfrak{a}\mathfrak{b})$, bei welchen $\mathfrak{P}$ sich als der Körper $S(\mathfrak{c}\mathfrak{x}) \leq 1$ darstellt (s. 7). In 1\textsuperscript{0} steckt aber weiter die Eigenschaft: 3\textsuperscript{0} \emph{dass, sowie zwei Punkte zu $\mathfrak{P}$ gehören, auch ein jeder Punkt der sie verbindenden Strecke zu $\mathfrak{P}$ gehört}, und dadurch erweisen sich dann (s. 8) die hier eingeführten $S(\mathfrak{a}\mathfrak{b})$ als \emph{einhellig} und damit $\mathfrak{P}$ als ein nirgends concaver Körper (s. 17).

Kommt einer Punktmenge $\mathfrak{P}$ die Eigenschaft 1\textsuperscript{0} zu, ohne dass für sie auch 2\textsuperscript{0} besteht, so nehme man vor Allem einen ersten Punkt in ihr an, $\mathfrak{p}$. Es kann die Menge bloss aus diesem einen Punkte bestehen. Andernfalls wird man in $\mathfrak{P}$ eine bestimmte \emph{äusserste} Anzahl $m$ von Punkten in \emph{unabhängigen} Richtungen von $\mathfrak{p}$ aus wählen können, wobei jetzt nothwendig $m < n$ geräth; es seien $\mathfrak{p}_1, \ldots \mathfrak{p}_m$ solche Punkte, so befindet sich die Menge $\mathfrak{P}$ ganz in der durch $\mathfrak{p}, \mathfrak{p}_1, \ldots \mathfrak{p}_m$ gelegten Mannigfaltigkeit (s. \Go{\Here-49}{46.}) und hat also gegenwärtig \emph{kein Inneres} in $\mathfrak{X}$. Man bilde die Matrix aus den relativen Coordinaten der Punkte $\mathfrak{p}_1, \ldots \mathfrak{p}_m$ in Bezug auf $\mathfrak{p}$; unter den $m$-reihigen Determinanten dieser Matrix sei z. B. die auf die Coordinaten $x_1, \ldots x_m$ bezügliche von Null verschieden, so lässt sich die soeben bezeichnete Mannigfaltigkeit durch bestimmte $n - m$ Gleichungen
\[x_{m+1} = a_{m+1} + a_{m+1}^{(1)} x_1 + \cdots + a_{m+1}^{(m)} x_m, \ldots x_n = a_n + a_n^{(1)} x_1 + \cdots + a_n^{(m)} x_m\]
charakterisiren, und wird in ihr also jeder Punkt bereits durch seine \Pg{201}Coordinaten $x_1, \ldots x_m$ angegeben, deren Variabilität dabei eine unbeschränkte ist. Und nun erscheinen die Systeme $x_1, \ldots x_m$, die zu den Punkten aus $\mathfrak{P}$ gehören, mit Rücksicht auf 1\textsuperscript{0} und 2\textsuperscript{0} als ein nirgends concaver Körper in der Mannigfaltigkeit aller Systeme $x_1, \ldots x_m$.

Geht man auf die Resultate aus \Go{\Here-9}{6.} und \Go{\Here-14}{11.} zurück, so leuchtet jetzt ein, dass die Eigenschaft 1\textsuperscript{0}, für sich allein genommen, ausser dem Umstande 3\textsuperscript{0} noch weiter zur Folge hat, 4\textsuperscript{0} \emph{dass die gegebene Menge eine abgeschlossene Punktmenge ist}, und 5\textsuperscript{0} dass für die Spannen der Punkte in ihr vom Punkte $\mathfrak{o}$ eine obere Grenze besteht, oder, was dasselbe besagt, \emph{dass für die Werthe der Coordinaten $x_1, \ldots x_n$ in ihr untere wie obere Grenzen bestehen.} Andererseits erhellt sogleich, dass 5\textsuperscript{0}, 4\textsuperscript{0} und 3\textsuperscript{0} umgekehrt vollkommen die Eigenschaft 1\textsuperscript{0} zur Folge haben, sodass 1\textsuperscript{0} ganz mit dem \emph{Inbegriff von 3\textsuperscript{0}, 4\textsuperscript{0} und 5\textsuperscript{0}} gleichbedeutend ist.

\AtKey{\Here-sub-52-I}I. Es sei $f(x_1, \ldots x_n)$ irgend eine Function, welche die folgenden Bedingungen erfüllt:
\FA{52-I}\[\begin{gathered} f(x_1, \ldots x_n) > 0, \text{ wenn nicht } x_1 = 0, \ldots x_n = 0 \text{ ist; } f(0, \ldots 0) = 0; \\ f(tx_1, \ldots tx_n) = tf(x_1, \ldots x_n), \text{ wenn } t > 0 \text{ ist;} \end{gathered} \tag{I}\]
\FA{52-II}\[f(x_1 + y_1, \ldots x_n + y_n) \leq f(x_1, \ldots x_n) + f(y_1, \ldots y_n). \tag{II}\]
Dabei wird $f(x_1, \ldots x_n)$ immer eine \emph{stetige} Function von $x_1, \ldots x_n$ (s. 4), und existirt infolge dieses Umstandes stets ein solcher \emph{positiver} Factor $g$, der den $n$ Ungleichungen
\FA{52-1}\[g \operatorname{abs} x_h \leq f(x_1, \ldots x_n) \qquad (h = 1, \ldots n) \tag{1}\]
für \emph{jedes} mögliche Werthsystem $x_1, \ldots x_n$ gerecht wird (s. \Go{\Here-9}{6.} und \Go{\Here-27}{24.}). Der durch $f(x_1, \ldots x_n) \leq 1$ definirte Bereich stellt nun \emph{den allgemeinsten nirgends concaven Körper} mit $\mathfrak{o}$ im Inneren vor; dieser Bereich werde mit $\mathfrak{K}$ und seine Begrenzung mit $\mathfrak{F}$ bezeichnet, und ferner führe man diejenigen Strahldistanzen $S(\mathfrak{a}\mathfrak{b})$ ein, für welche $\mathfrak{K}$ den Aichkörper bildet.

Es sei jetzt $m$ irgend eine Zahl $< n$, und man theile für einen jeden Punkt $\mathfrak{x}$ die Coordinaten $x_1, \ldots x_n$ in die zwei Gruppen: $x_1, \ldots x_m$ und $x_{m+1}, \ldots x_n$, welche die \emph{erste}, beziehlich \emph{zweite Projection} von $\mathfrak{x}$ heissen und mit $\mathfrak{x}'$ und $\mathfrak{x}''$ bezeichnet werden mögen; für den Punkt $\mathfrak{x}$ selbst schreibe man dann auch $\mathfrak{x}', \mathfrak{x}''$. Man verstehe sodann unter $\mathfrak{X}'$ und $\mathfrak{X}''$ die Mannigfaltigkeit aller Werthsysteme von $x_1, \ldots x_m$, beziehlich aller Werthsysteme von $x_{m+1}, \ldots x_n$, und definire die Begriffe \emph{Würfel, Spanne, Richtung, gerade Linie, Strecke, Translation, Dilatation, Mittelpunkt, abgeschlossene Menge, Inneres, Aeusseres, Begrenzung, nirgends concaver Körper, Volumen} „in $\mathfrak{X}'$“ beziehlich „in $\mathfrak{X}''$“, \Pg{202}indem man einfach in der früheren Fassung der analogen Begriffe für die Mannigfaltigkeit $\mathfrak{X}$ an Stelle von $x_1, \ldots x_n$ \emph{bloss} $x_1, \ldots x_m$ oder \emph{bloss} $x_{m+1}, \ldots x_n$ setzt.

Dann wird z. B., wenn $a_1, \ldots a_n$ oder $\mathfrak{a}$ und $b_1, \ldots b_n$ oder $\mathfrak{b}$ zwei Punkte bedeuten, unter der \emph{Spanne} von $\mathfrak{a}'$ nach $\mathfrak{b}'$ \emph{in} $\mathfrak{X}'$ das Maximum unter den Beträgen von $b_1 - a_1, \ldots b_m - a_m$, unter der \emph{Spanne} von $\mathfrak{a}''$ nach $\mathfrak{b}''$ \emph{in} $\mathfrak{X}''$ das Maximum unter den Beträgen von $b_{m+1} - a_{m+1}, \ldots b_n - a_n$ zu verstehen sein; diese Spannen mögen mit $E'(\mathfrak{a}'\mathfrak{b}')$ und $E''(\mathfrak{a}''\mathfrak{b}'')$ bezeichnet werden; die Spanne $E(\mathfrak{a}\mathfrak{b})$ in $\mathfrak{X}$ ist dann das Maximum unter diesen zwei Spannen.

Bedeutet $\mathfrak{C}'$ eine Menge von ersten Projectionen $\mathfrak{c}'$ und $\mathfrak{C}''$ eine Menge von zweiten Projectionen $\mathfrak{c}''$, so verstehe man unter $\mathfrak{C}', \mathfrak{C}''$ die Menge aller möglichen Punkte $\mathfrak{c}', \mathfrak{c}''$ hierzu. In diesem Sinne wird man z. B. $\mathfrak{X} = \mathfrak{X}', \mathfrak{X}''$ schreiben können. Endlich möge eine homogene \emph{lineare Gleichung} mit gleicher Coefficientensumme auf jeder Seite \emph{zwischen} mehreren \emph{Systemen} $\mathfrak{x}'$ (\emph{oder Systemen} $\mathfrak{x}''$) soviel bedeuten wie nach \Go{\Here-49}{46.} \FR{46-2}{(2)} die Gleichung mit denselben Coefficienten zwischen den zugehörigen Punkten $\mathfrak{x}', \mathfrak{o}''$ (oder den Punkten $\mathfrak{o}', \mathfrak{x}''$). Im Hinblick hierauf wird man, wenn $\mathfrak{a}', \mathfrak{b}', \mathfrak{C}'$ die Bedeutung wie vorhin haben, unter $\mathfrak{C}' + \mathfrak{b}' - \mathfrak{a}'$ die Menge aller Systeme $\mathfrak{c}' + \mathfrak{b}' - \mathfrak{a}'$ begreifen können.

Man schreibe nun $f(x_1, \ldots x_n) = S(\mathfrak{o}\mathfrak{x}) = \varphi(\mathfrak{x}', \mathfrak{x}'')$. Hält man das System $\mathfrak{x}'' = \mathfrak{c}''$ (oder $x_{m+1} = c_{m+1}, \ldots x_n = c_n$) fest, so bildet $\varphi(\mathfrak{x}', \mathfrak{c}'')$ eine stetige Function der noch variabeln Coordinaten $x_1, \ldots x_m$. Ist dann $\mathfrak{c}'$ irgend eine bestimmte erste Projection, so kann man $\varphi(\mathfrak{x}', \mathfrak{c}'') \leq \varphi(\mathfrak{c}', \mathfrak{c}'')$ nach \FR{52-1}{(1)} gewiss nur haben, wenn $x_1, \ldots x_m$ sämmtlich Beträge $\leq \frac{\varphi(\mathfrak{c}', \mathfrak{c}'')}{g}$ aufweisen. Durch diese Bedingung wird ein Würfel in $\mathfrak{X}'$ definirt, und in diesem Würfel hat $\varphi(\mathfrak{x}', \mathfrak{c}'')$ als stetige Function nach \Go{\Here-25}{22.} ein bestimmtes Minimum. Dieses Minimum stellt dann überhaupt den \emph{kleinsten} Werth von $\varphi(\mathfrak{x}', \mathfrak{c}'')$ bei \emph{beliebig variablem} $\mathfrak{x}'$ vor und werde mit $f''(c_{m+1}, \ldots c_n)$ oder $S''(\mathfrak{o}''\mathfrak{c}'')$ oder auch $\psi(\mathfrak{c}'')$ bezeichnet.

Aus \FR{52-I}{(I)} entnimmt man für diese Function sofort die entsprechenden Bedingungen:
\[\begin{gathered} f''(x_{m+1}, \ldots x_n) > 0, \text{ wenn nicht } x_{m+1} = 0, \ldots x_n = 0 \text{ ist; } f''(0, \ldots 0) = 0; \\ f''(tx_{m+1}, \ldots tx_n) = tf''(x_{m+1}, \ldots x_n), \text{ wenn } t > 0 \text{ ist.} \end{gathered}\]
Sind sodann $x_{m+1}, \ldots x_n$ und $y_{m+1}, \ldots y_n$ irgend welche zweiten Projectionen, so kann man zu ihnen immer solche ersten Projectionen $x_1, \ldots x_m$; $y_1, \ldots y_m$ finden, dass \Pg{203}
\[f(x_1, \ldots x_n) = f''(x_{m+1}, \ldots x_n), \; f(y_1, \ldots y_n) = f''(y_{m+1}, \ldots y_n)\]
wird, und da man nun nach der Bedeutung von $f''$ bei beliebigen Werthen von $x_1 + y_1, \ldots x_n + y_n$ stets
\[f''(x_{m+1} + y_{m+1}, \ldots x_n + y_n) \leq f(x_1 + y_1, \ldots x_n + y_n)\]
hat, so folgt aus \FR{52-II}{(II)} die Beziehung:
\[f''(x_{m+1} + y_{m+1}, \ldots x_n + y_n) \leq f''(x_{m+1}, \ldots x_n) + f''(y_{m+1}, \ldots y_n).\]
Danach erweist sich der Bereich $f''(x_{m+1}, \ldots x_n) \leq 1$ seinerseits in $\mathfrak{X}''$ als ein nirgends concaver Körper, und noch mit dem Systeme $\mathfrak{o}''$ d. i. $x_{m+1} = 0, \ldots x_n = 0$ im Inneren. Dieser Bereich werde mit $\mathfrak{K}''$ bezeichnet.

Zu einer Projection $\mathfrak{c}''$ nun giebt es dann und nur dann in der Punktmenge $\mathfrak{X}', \mathfrak{c}''$ einen Punkt aus $\mathfrak{K}$, wenn ein System $\mathfrak{x}'$ existirt, wofür $\varphi(\mathfrak{x}', \mathfrak{c}'') \leq 1$ ausfällt, also wenn man $\psi(\mathfrak{c}'') \leq 1$ hat. Danach \emph{besteht} $\mathfrak{K}''$ genau \emph{aus den sämmtlichen} verschiedenen \emph{Projectionen $\mathfrak{x}''$, welche bei den Punkten von $\mathfrak{K}$ auftreten.}

Bedeutet nun $\mathfrak{c}''$ irgend ein System aus $\mathfrak{K}''$, so werde die Menge derjenigen Systeme $\mathfrak{x}'$ dazu, für welche $\mathfrak{x}', \mathfrak{c}''$ ein Punkt aus $\mathfrak{K}$ ist, jedesmal mit $\mathfrak{K}'(\mathfrak{c}'')$ bezeichnet; die Menge der betreffenden Punkte aus $\mathfrak{K}$ selbst wird dann einer oben getroffenen Festsetzung gemäss durch $\mathfrak{K}'(\mathfrak{c}''), \mathfrak{c}''$ auszudrücken sein. Erwägt man die Eigenschaft 1\textsuperscript{0} des Körpers $\mathfrak{K}$ speciell für die in der Mannigfaltigkeit $\mathfrak{X}', \mathfrak{c}''$ gelegenen geraden Linien, so tritt genau die zu 1\textsuperscript{0} entsprechende Eigenschaft für den Bereich $\mathfrak{K}'(\mathfrak{c}'')$ in Bezug auf die geraden Linien der Mannigfaltigkeit $\mathfrak{X}'$ zu Tage; und also wird $\mathfrak{K}'(\mathfrak{c}'')$ jedesmal dann einen nirgends concaven Körper in $\mathfrak{X}'$ vorstellen, wenn dieser Bereich in $\mathfrak{X}'$ ein \emph{Inneres} hat. Letzteres aber wird regelmässig der Fall sein, sowie $\mathfrak{c}''$ ein System im \emph{Inneren} von $\mathfrak{K}''$ ist, also dafür $\psi(\mathfrak{c}'') < 1$ gilt; denn alsdann hat man zu $\mathfrak{c}''$ sicher ein System $\mathfrak{c}'$, wofür $\varphi(\mathfrak{c}', \mathfrak{c}'') = \psi(\mathfrak{c}'')$ und hier also $< 1$ ist und damit $\mathfrak{c}', \mathfrak{c}''$ ein innerer Punkt von $\mathfrak{K}$ wird, und dieser Umstand nun begreift offenbar in sich, dass das System $\mathfrak{c}'$ als ein inneres von $\mathfrak{K}'(\mathfrak{c}'')$ in $\mathfrak{X}'$ auftritt. Wenn indess $\mathfrak{c}''$ zur \emph{Begrenzung} von $\mathfrak{K}''$ gehört, also dafür $\psi(\mathfrak{c}'') = 1$ ist, so kann ebensogut der Bereich $\mathfrak{K}'(\mathfrak{c}'')$ in $\mathfrak{X}'$ ohne Inneres sein.

Ueber die Punkte der \emph{Begrenzung} von $\mathfrak{K}$, also der Fläche $\mathfrak{F}$, lässt sich noch Folgendes bemerken. Ist zunächst $\mathfrak{c}''$ ein \emph{inneres} System von $\mathfrak{K}''$, so hat man dazu gewiss Systeme $\mathfrak{c}'$, wofür $\varphi(\mathfrak{c}', \mathfrak{c}'') < 1$ ausfällt; dann stellt, wie soeben erwähnt, jedesmal $\mathfrak{c}', \mathfrak{c}''$ einen inneren Punkt aus $\mathfrak{K}$ und $\mathfrak{c}'$ ein inneres System aus $\mathfrak{K}'(\mathfrak{c}'')$ vor. Hat man zu demselben $\mathfrak{c}''$ andererseits ein System $\mathfrak{f}'$, so dass $\varphi(\mathfrak{f}', \mathfrak{c}'') = 1$ ist, also $\mathfrak{f}', \mathfrak{c}''$ einen Punkt aus $\mathfrak{F}$ ausmacht, so nehme man ein beliebiges \Pg{204}System $\mathfrak{c}'$ hinzu, wofür $\varphi(\mathfrak{c}', \mathfrak{c}'') < 1$ ist; dann erweist sich der Punkt $\mathfrak{f}', \mathfrak{c}''$ als zur \emph{Begrenzung} von $\mathfrak{K}$ gehörig schon im Verlauf der geraden Linie durch $\mathfrak{c}', \mathfrak{c}''$ und $\mathfrak{f}', \mathfrak{c}''$, und dieser Umstand nun lässt unmittelbar auch $\mathfrak{f}'$ als zur Begrenzung von $\mathfrak{K}'(\mathfrak{c}'')$ in $\mathfrak{X}'$ gehörig erkennen. Also entspringen im Falle $\psi(\mathfrak{c}'') < 1$ die Punkte, die in $\mathfrak{K}'(\mathfrak{c}''), \mathfrak{c}''$ der Fläche $\mathfrak{F}$ angehören, genau aus der Begrenzung von $\mathfrak{K}'(\mathfrak{c}'')$ in $\mathfrak{X}'$. --- Ist zweitens $\mathfrak{f}''$ ein System der \emph{Begrenzung} von $\mathfrak{K}''$ und $\mathfrak{f}'$ dann irgend ein System aus $\mathfrak{K}'(\mathfrak{f}'')$, so folgt aus
\[1 \geq \varphi(\mathfrak{f}', \mathfrak{f}'') > \psi(\mathfrak{f}'')\Sic{67} = 1\]
immer $\varphi(\mathfrak{f}', \mathfrak{f}'') = 1$ und gehört also $\mathfrak{f}', \mathfrak{f}''$ stets zu $\mathfrak{F}$. In diesem Falle $\psi(\mathfrak{f}'') = 1$ gehört also $\mathfrak{K}'(\mathfrak{f}''), \mathfrak{f}''$ mit jedem Punkte zu $\mathfrak{F}$.

\AtKey{\Here-sub-52-II}II. Es werde in der Mannigfaltigkeit $\mathfrak{X}$ irgend ein \emph{Netz} $\mathfrak{N}$ von Würfeln mit einer Kante $\delta$ angenommen (s. \Go{\Here-26}{23.}); es sei $q_1, \ldots q_n$ der Mittelpunkt eines dieser Würfel, so stellt $q_1 + l_1\delta, \ldots q_n + l_n\delta$ für die verschiedenen ganzzahligen Systeme $l_1, \ldots l_n$ die Mittelpunkte der sämmtlichen Würfel des Netzes dar.

Es bedeute nun $A$ die \emph{mit $\delta^n$ multiplicirte Anzahl} aller derjenigen Würfel aus $\mathfrak{N}$, in welchen \emph{jeder} Punkt ein \emph{innerer} Punkt von $\mathfrak{K}$ ist; solche Würfel braucht es in $\mathfrak{N}$ nicht durchaus zu geben, dann würde man $A = 0$ zu setzen haben; es bedeute ferner $\mathfrak{A}$ den \emph{Bereich} der eben bezeichneten Würfel, falls solche Würfel überhaupt da sind, und hernach $\mathfrak{A}_0$ den Bereich aller übrigen Würfel aus $\mathfrak{N}$; hat man indess $A = 0$, so soll unter $\mathfrak{A}_0$ die ganze Mannigfaltigkeit $\mathfrak{X}$ verstanden werden. Weiter sei $\mathfrak{U}$ der Bereich aller derjenigen Würfel aus $\mathfrak{N}$, welche überhaupt \emph{mindestens einen} Punkt von $\mathfrak{K}$ enthalten, und $U$ die Anzahl dieser Würfel, multiplicirt mit $\delta^n$, endlich $\mathfrak{U}_0$ der Bereich aller nicht in $\mathfrak{U}$ gerechneten Würfel aus $\mathfrak{N}$. Variirt man das Netz $\mathfrak{N}$ so, dass $\delta$ nach Null abnimmt, (der Punkt $q_1, \ldots q_n$ kann dabei festgehalten werden oder auch sich beliebig verändern), so convergiren, wie in \Go{\Here-28}{25.} gezeigt wurde, $A$ und $U$ beide nach einem und demselben bestimmten positiven Grenzwerthe $J$, dem \emph{Volumen} von $\mathfrak{K}$.

In analoger Weise kommt nach \Go{\Here-29}{26.} ein bestimmtes Volumen auch jeder Punktmenge zu, welche gebildet ist durch Zusammenfassen aller verschiedenen Punkte aus einer \emph{endlichen Anzahl} gegebener \emph{nirgends concaver Körper}, wobei die einzelnen Körper sich auch beliebig überdecken können. Eine Punktmenge von dieser Entstehungsweise erweist sich stets als \emph{abgeschlossen} (s. \Go{\Here-14}{11.}), und erscheint in ihr jeder Punkt der \emph{Begrenzung} immer zugleich als \emph{Häufungsstelle} von \emph{inneren} Punkten. Wenn dann von zwei solchen Punkt\Pg{205}mengen die erste die zweite enthält, \emph{ohne jedoch mit ihr identisch zu sein}, so giebt es in der ersten gewiss irgend einen Punkt, der ein äusserer für die zweite ist, und sodann, mit Rücksicht auf die eben gemachte Bemerkung, gewiss auch einen \emph{inneren} Punkt, der ein \emph{äusserer} für die zweite ist; es existirt damit weiter auch irgend ein Würfel, der ganz zur ersten Menge, aber mit keinem Punkte im Inneren zur zweiten gehört, und erweist sich nun das Volumen der ersten Menge mindestens um das Volumen dieses Würfels \emph{wesentlich grösser} als das Volumen der zweiten Menge.

So ist oben $A$ das Volumen von $\mathfrak{A}$, (wofern ein Bereich $\mathfrak{A}$ überhaupt in Betracht kommt), und immer $J > A$, ferner $U$ das Volumen von $\mathfrak{U}$ und immer $U > J$. Es mag noch bemerkt werden: $\mathfrak{A}$ liegt ganz im Inneren, $\mathfrak{U}_0$ ganz im Aeusseren von $\mathfrak{K}$; jeder Würfel aus $\mathfrak{A}_0$ enthält mindestens einen Punkt des Aeusseren \emph{oder} der Begrenzung, jeder Würfel aus $\mathfrak{U}$ mindestens einen Punkt des Inneren \emph{oder} der Begrenzung von $\mathfrak{K}$; endlich haben einerseits $\mathfrak{A}$ und $\mathfrak{A}_0$, andererseits $\mathfrak{U}_0$ und $\mathfrak{U}$ ihre Begrenzung mit einander gemein. Weder $\mathfrak{A}$ noch $\mathfrak{U}_0$ enthält einen Punkt aus $\mathfrak{F}$; aber jeder Punkt der Begrenzung von $\mathfrak{A}$ und desgleichen von $\mathfrak{U}_0$ besitzt stets von wenigstens einem Punkte in $\mathfrak{F}$ eine Spanne $\leq \delta$, wenn man bedenkt, dass eine Strecke von einem inneren nach einem äusseren Punkte von $\mathfrak{K}$ immer durch einen Punkt von $\mathfrak{F}$ führt.

Betrachtet man jetzt irgend einen Würfel aus $\mathfrak{N}$, sein Mittelpunkt sei $q_1 + l_1\delta, \ldots q_n + l_n\delta$, so kommen die sämmtlichen Punkte $\mathfrak{x}', \mathfrak{x}''$ dieses Würfels zu Stande, indem einerseits $\mathfrak{x}'$ einen gewissen Würfel mit der Kante $\delta$ in $\mathfrak{X}'$ und andererseits $\mathfrak{x}''$, unabhängig von $\mathfrak{x}'$, einen gewissen Würfel mit der Kante $\delta$ in $\mathfrak{X}''$ (nämlich den mit $q_{m+1} + l_{m+1}\delta, \ldots q_n + l_n\delta$ als Mittelpunkt) erfüllt. Aus allen bezüglichen Würfeln für $\mathfrak{X}'$ und für $\mathfrak{X}''$ entspringen dann ganz bestimmte Würfelnetze $\mathfrak{N}'$ und $\mathfrak{N}''$ für diese zwei Mannigfaltigkeiten $\mathfrak{X}'$ und $\mathfrak{X}''$.

Nun mögen zuvörderst in Bezug auf das Netz $\mathfrak{N}''$ die Zeichen $\mathfrak{A}''$ und $\mathfrak{U}''$ das Entsprechende für den Bereich $\mathfrak{K}''$ bedeuten, wie $\mathfrak{A}$ und $\mathfrak{U}$ für den Körper $\mathfrak{K}$ in Bezug auf das Netz $\mathfrak{N}$; des Weiteren verstehe man unter $A''$ und $U''$ die Anzahlen der in die Bereiche $\mathfrak{A}''$ und $\mathfrak{U}''$ aufzunehmenden Würfel aus $\mathfrak{N}''$, multiplicirt mit $\delta^{n-m}$. Endlich denke man sich noch von $\mathfrak{d}''$ alle diejenigen Mittelpunkte von Würfeln aus $\mathfrak{N}''$ (also Systeme $\mathfrak{x}''$ der Form $q_{m+1} + l_{m+1}\delta, \ldots q_n + l_n\delta$ mit ganzen Zahlen $l_{m+1}, \ldots l_n$) durchlaufen, welche im \emph{Inneren} von $\mathfrak{K}''$ anzutreffen sind; und es sei $j''$ die Anzahl der verschiedenen solchen Systeme $\mathfrak{d}''$. Dabei gilt jedenfalls $A'' \leq j''\delta^{n-m} < U''\Sic{68}$. Nach der in \Go{\Here-sub-52-I}{I}. dargelegten Beschaffenheit von $\mathfrak{K}''$ convergiren nun, wenn man $\delta$ \Pg{206}nach Null abnehmen lässt, $A''$ und $U''$ und damit auch $j''\delta^{n-m}$ alle drei nach einem bestimmten positiven Grenzwerthe $J''$, dem Volumen von $\mathfrak{K}''$ in $\mathfrak{X}''$.

Analog findet man, wenn $\mathfrak{c}''$ irgend ein System aus $\mathfrak{K}''$ vorstellt, dass der Bereich $\mathfrak{K}'(\mathfrak{c}'')$ jedesmal ein bestimmtes Volumen in $\mathfrak{X}'$ besitzt. Es möge für diesen Bereich $\mathfrak{K}'(\mathfrak{c}'')$ in Bezug auf das Netz $\mathfrak{N}'$ den Zeichen $A'(\mathfrak{c}'')$, $\mathfrak{A}'(\mathfrak{c}'')$, $\mathfrak{A}_0'(\mathfrak{c}'')$; $U'(\mathfrak{c}'')$, $\mathfrak{U}'(\mathfrak{c}'')$, $\mathfrak{U}_0'(\mathfrak{c}'')$ die entsprechende Bedeutung beigelegt werden, wie sie für den Körper $\mathfrak{K}$ in Bezug auf das Netz $\mathfrak{N}$ den Zeichen $A$, $\mathfrak{A}$, $\mathfrak{A}_0$; $U$, $\mathfrak{U}$, $\mathfrak{U}_0$ zukam; insbesondere werden also $A'(\mathfrak{c}'')$ und $U'(\mathfrak{c}'')$ hier die mit $\delta^m$ multiplicirten Anzahlen der in $\mathfrak{A}'(\mathfrak{c}'')$, beziehlich $\mathfrak{U}'(\mathfrak{c}'')$ eingehenden Würfel aus $\mathfrak{N}'$ vorzustellen haben. Gehört $\mathfrak{c}''$ zum \emph{Inneren} von $\mathfrak{K}''$, oder gehört es zur Begrenzung von $\mathfrak{K}''$, hat aber dabei $\mathfrak{K}'(\mathfrak{c}'')$ in $\mathfrak{X}'$ ein Inneres, so convergiren, wenn man $\delta$ nach Null abnehmen lässt, $A'(\mathfrak{c}'')$ und $U'(\mathfrak{c}'')$ jedesmal nach einem bestimmten \emph{positiven} Grenzwerthe $J'(\mathfrak{c}'')$, und für diesen gilt in Bezug auf die einzelnen Netze $\mathfrak{N}''$\Sic{69} immer $A'(\mathfrak{c}'') < J'(\mathfrak{c}'') < U'(\mathfrak{c}'')$. Gehört aber $\mathfrak{c}''$ zur Begrenzung von $\mathfrak{K}''$ und hat dabei $\mathfrak{K}'(\mathfrak{c}'')$ in $\mathfrak{X}'$ kein Inneres, so folgt einerseits für jedes Netz $\mathfrak{N}''$ immer $A'(\mathfrak{c}'') = 0$, und convergirt andererseits $U'(\mathfrak{c}'')$ nach Null, wenn $\delta$ nach Null abnimmt, und ist daher in diesem Falle dem Bereich $\mathfrak{K}'(\mathfrak{c}'')$ in $\mathfrak{X}'$ ein Volumen $J'(\mathfrak{c}'') = 0$ zuzuschreiben; dabei gilt in Bezug auf die einzelnen Netze $\mathfrak{N}''$ stets $J'(\mathfrak{c}'') < U'(\mathfrak{c}'')$.

So oft nun $\mathfrak{c}', \mathfrak{c}''$ Mittelpunkt eines der in den \emph{Bereich} $\mathfrak{A}$ eingehenden Würfel von $\mathfrak{N}$ ist, erweist sich $\mathfrak{c}''$ gewiss als eines der oben allgemein mit $\mathfrak{d}''$ bezeichneten Systeme und dazu $\mathfrak{c}'$ dann als Mittelpunkt eines von denjenigen Würfeln aus $\mathfrak{N}'$, die den zugehörigen Bereich $\mathfrak{A}'(\mathfrak{c}'')$ ergeben. Greift man andererseits irgend eines von den obigen Systemen $\mathfrak{d}''$ heraus, und wählt dazu $\mathfrak{c}'$ als Mittelpunkt eines von denjenigen Würfeln aus $\mathfrak{N}'$, die den zugehörigen Bereich $\mathfrak{U}'(\mathfrak{d}'')$ ergeben, so ist $\mathfrak{c}', \mathfrak{d}''$ gewiss jedesmal Mittelpunkt eines solchen Würfels aus $\mathfrak{N}$, der zum \emph{Bereich} $\mathfrak{U}$ zu rechnen ist. Danach hat man nun:
\FA{52-2}\[A \leq \delta^{n-m} \sum A'(\mathfrak{d}''), \quad \delta^{n-m} \sum U'(\mathfrak{d}'') \leq U, \tag{2}\]
während zugleich
\FA{52-3}\[\delta^{n-m} \sum A'(\mathfrak{d}'') \leq \delta^{n-m} \sum J'(\mathfrak{d}'') \leq \delta^{n-m} \sum U'(\mathfrak{d}'') \tag{3}\]
sein wird; die Summen hier sind über alle jene $j''$ Systeme $\mathfrak{d}''$ von der Form $q_{m+1} + l_{m+1}\delta, \ldots q_n + l_n\delta$ mit ganzzahligen Werthen $l_{m+1}, \ldots l_n$ zu erstrecken, welche im \emph{Inneren} von $\mathfrak{K}''$ liegen, und sie könnten, was nicht unwichtig ist, ebensogut auch über sämmtliche \Pg{207}in $\mathfrak{K}''$, d. h. im Inneren \emph{oder} auf der Begrenzung von $\mathfrak{K}''$ anzutreffenden Systeme dieser Art ausgedehnt werden. Diesen Ungleichungen zufolge nun wird, wenn man $\delta$ nach Null abnehmen lässt, mit $A$ und $U$ gleichzeitig auch der Ausdruck $\delta^{n-m} \sum J'(\mathfrak{d}'')$, (der nur vom Netze $\mathfrak{N}''$ abhängig erscheint), nach dem Volumen $J$ von $\mathfrak{K}$ convergiren. Man pflegt dieses Resultat so auszusprechen:

{\itshape Das Integral $\int dx_1 \ldots dx_n$ über $\mathfrak{K}$ kann berechnet werden, indem man zuerst in Bezug auf $x_1, \ldots x_m$ und dann in Bezug auf $x_{m+1}, \ldots x_n$ integrirt.\par}

\AtKey{\Here-sub-52-III}III. Stellt $\mathfrak{p}$ einen einzelnen Punkt vor, und ist andererseits $\mathfrak{q}$ beliebig variabel in einer abgeschlossenen Punktmenge $\mathfrak{Q}$, so hat man nach dem Satze aus \Go{\Here-25}{22.} in der Grössenmenge der Spannen $E(\mathfrak{p}\mathfrak{q})$ immer ein bestimmtes \emph{Minimum}; und dieser Umstand gilt, indem zufolge der Relation $E(\mathfrak{p}\mathfrak{q}) \geq E(\mathfrak{o}\mathfrak{q}) - E(\mathfrak{o}\mathfrak{p})$ mit $E(\mathfrak{o}\mathfrak{q})$ auch $E(\mathfrak{p}\mathfrak{q})$ über jede Grenze wächst, selbst in dem Falle noch, dass \emph{keine obere Grenze} für die Spannen $E(\mathfrak{o}\mathfrak{q})$ in $\mathfrak{Q}$ vorhanden ist. Dieses Minimum von $E(\mathfrak{p}\mathfrak{q})$ in $\mathfrak{Q}$ werde mit $E(\mathfrak{p}\mathfrak{Q})$ bezeichnet (in \Go{\Here-15}{12.} ist von derselben Bezeichnungsweise für besondere Mengen $\mathfrak{Q}$ in etwas anderem Sinne Gebrauch gemacht worden). Diese Grösse $E(\mathfrak{p}\mathfrak{Q})$ erscheint des Weiteren, indem sie für zwei verschiedene Punkte $\mathfrak{p}$ offenbar um nicht mehr als deren wechselseitige Spanne differiren kann, als eine \emph{stetige} Function der Coordinaten von $\mathfrak{p}$ und besitzt deshalb nach \Go{\Here-25}{22.} wieder ein bestimmtes \emph{Minimum} in jeder abgeschlossenen Menge $\mathfrak{P}$ von Punkten $\mathfrak{p}$, in welcher eine obere Grenze für die Spannen $E(\mathfrak{c}\mathfrak{p})$ besteht. So wird man namentlich, wenn $\mathfrak{P}$ und $\mathfrak{Q}$ zwei abgeschlossene Punktmengen sind, \emph{die keinen Punkt gemein haben und dabei wenigstens in einer von ihnen die Spannen von $\mathfrak{o}$ nicht über jede Grenze hinausgehen}, regelmässig ein ganz bestimmtes \emph{positives Minimum} für die Spannen von den Punkten in $\mathfrak{P}$ nach den Punkten in $\mathfrak{Q}$ anzugeben in der Lage sein.

Es sei nun $\mathfrak{c}''$ irgend ein bestimmtes System aus $\mathfrak{K}''$; wird eine positive Grösse $\iota$ beliebig gegeben, so kann man die Kante $\delta$ des Netzes $\mathfrak{N}$ jedenfalls so klein annehmen, dass man $A'(\mathfrak{c}'') > J'(\mathfrak{c}'') - \iota$ und $U'(\mathfrak{c}'') < J'(\mathfrak{c}'') + \iota$ hat. --- Es enthält nun zuvörderst die Punktmenge $\mathfrak{U}_0'(\mathfrak{c}''), \mathfrak{c}''$ niemals einen Punkt aus $\mathfrak{F}$, und existirt also ein bestimmtes \emph{positives} Minimum der Spannen von dieser Menge nach $\mathfrak{F}$; es sei $\varepsilon$ eine nicht grössere positive Grösse als dieses Minimum. Ist dann $\mathfrak{x}''$ irgend ein System aus $\mathfrak{K}''$, das gleichzeitig dem Bereiche $E''(\mathfrak{c}''\mathfrak{x}'') < \varepsilon$ angehört, so liegt doch in jedem Würfel, der zu $\mathfrak{U}'(\mathfrak{x}'')$ beiträgt, mindestens ein System $\mathfrak{x}'$ aus $\mathfrak{K}'(\mathfrak{x}'')$, und dann erscheint \Pg{208}$\mathfrak{x}', \mathfrak{x}''$ dazu als ein Punkt aus $\mathfrak{K}$ mit einer Spanne $< \varepsilon$ vom Punkte $\mathfrak{x}', \mathfrak{c}''$; es kann somit der letztere Punkt niemals zu $\mathfrak{U}_0'(\mathfrak{c}''), \mathfrak{c}''$ gehören, und bildet also $\mathfrak{x}'$ ein inneres System von $\mathfrak{U}'(\mathfrak{c}'')$. Auf diese Weise gehört jeder Würfel aus $\mathfrak{U}'(\mathfrak{x}'')$ gewiss auch zu $\mathfrak{U}'(\mathfrak{c}'')$, und hat man demnach $U'(\mathfrak{c}'') \geq U'(\mathfrak{x}'')$. Daraus entnimmt man endlich:
\FA{52-4}\[J'(\mathfrak{x}'') - J'(\mathfrak{c}'') < \iota, \tag{4}\]
solange $\mathfrak{x}''$ in $\mathfrak{K}''$ liegt und $E''(\mathfrak{c}''\mathfrak{x}'') < \varepsilon$ ist.

Es sei jetzt $\mathfrak{c}''$ insbesondere ein \emph{inneres} System von $\mathfrak{K}''$, so enthält (nach einer der letzten Bemerkungen in \Go{\Here-sub-52-I}{I}.) zweitens auch die Punktmenge $\mathfrak{A}'(\mathfrak{c}''), \mathfrak{c}''$ niemals einen Punkt aus $\mathfrak{F}$; man hat dann wieder ein bestimmtes \emph{positives} Minimum der Spannen von dieser Menge nach $\mathfrak{F}$; und es bedeute jetzt $\varepsilon$ eine nicht grössere positive Grösse als dieses neue Minimum. Ist dann $\mathfrak{x}''$ irgend ein System aus dem Bereiche $E''(\mathfrak{c}''\mathfrak{x}'') < \varepsilon$, und versteht man unter $\mathfrak{c}$\Sic{70} ein beliebiges System aus $\mathfrak{A}'(\mathfrak{c}'')$, so hat jedesmal der Punkt $\mathfrak{c}', \mathfrak{c}''$ vom Punkte $\mathfrak{c}', \mathfrak{x}''$ eine Spanne $< \varepsilon$, und muss also der letztere Punkt gleichfalls ein innerer von $\mathfrak{K}$ sein; damit ist zunächst $\mathfrak{x}''$ jedenfalls ein System aus $\mathfrak{K}''$, und enthält nun $\mathfrak{A}'(\mathfrak{x}'')$ dabei jedes System aus $\mathfrak{A}'(\mathfrak{c}'')$, also wird $A'(\mathfrak{x}'') \geq A'(\mathfrak{c}'')$ sein. Daraus entnimmt man endlich:
\FA{52-5}\[J'(\mathfrak{x}'') - J'(\mathfrak{c}'') > - \iota, \tag{5}\]
solange $E''(\mathfrak{c}''\mathfrak{x}'') < \varepsilon$ ist.

In einer gewissen Hinsicht lässt sich dieses Resultat selbst auf Systeme $\mathfrak{c}''$ der Begrenzung von $\mathfrak{K}''$ ausdehnen. Nämlich es seien $\mathfrak{c}''$ und $\mathfrak{b}''$ irgend zwei Systeme aus $\mathfrak{K}''$, (die also jetzt ebensogut der Begrenzung wie dem Inneren von $\mathfrak{K}''$ angehören dürfen), so findet man jedes bestimmte dritte System der Strecke $\mathfrak{b}''\mathfrak{c}''$ in $\mathfrak{X}''$ durch
\[\mathfrak{t}'' = t\mathfrak{b}'' + (1 - t)\mathfrak{c}''\]
mit einem Werthe $t > 0$ und $< 1$ dargestellt. Hält man nun ein System $\mathfrak{b}'$ aus $\mathfrak{K}'(\mathfrak{b}'')$ fest und lässt dagegen $\mathfrak{c}'$ sich beliebig in der Menge $\mathfrak{K}'(\mathfrak{c}'')$ bewegen, so muss dabei, nach der Natur des Körpers $\mathfrak{K}$, in der Menge $\mathfrak{K}'(\mathfrak{t}'')$ fortwährend das durch $\mathfrak{t}' = t\mathfrak{b}' + (1 - t)\mathfrak{c}'$ dargestellte System auftreten, und danach hat man für jeden Werth $t > 0$ und $< 1$ sicher:
\FA{52-6}\[J'(\mathfrak{t}'') \geq (1 - t)^m J'(\mathfrak{c}''). \tag{6}\]

Die Beziehungen \FR{52-4}{(4)}, \FR{52-5}{(5)}, \FR{52-6}{(6)} nun ergeben, dass \emph{die Grösse $J'(\mathfrak{x}'')$ eine stetige Function der Variabeln $x_{m+1}, \ldots x_n$ aus $\mathfrak{x}''$ vorstellt im ganzen Inneren von $\mathfrak{K}''$ und ferner auf jeder beliebigen Strecke in $\mathfrak{K}''$}, mag dabei die Strecke auch auf der Begrenzung von $\mathfrak{K}''$ auslaufen oder selbst ganz auf ihr liegen.

\AtKey{\Here-sub-52-IV}\Pg{209}IV. Es mögen zum Schluss noch einige Bemerkungen eine Stelle finden, die erst \emph{nach} dem Beweise der Ungleichung $S_1 \ldots S_n J \leq 2^n$ bei der weiteren Frage, wann in dieser das Gleichheitszeichen eintritt, zur Verwendung kommen werden.

Es seien $\mathfrak{b}''$ und $\mathfrak{c}''$ irgend zwei Systeme aus $\mathfrak{K}''$, und zudem $J'(\mathfrak{c}'') > 0$; dann stellen die Systeme $x_1, \ldots x_m, t$ zu allen denjenigen Punkten $\mathfrak{x}$ aus $\mathfrak{K}$, für welche $\mathfrak{x}''$ von der Form $\mathfrak{t}'' = t\mathfrak{b}'' + (1 - t)\mathfrak{c}''$ und $0 \leq t \leq 1$ ausfällt, (nach $1^0$ und $2^0$) einen nirgends concaven Körper in der Mannigfaltigkeit aller möglichen Systeme $x_1, \ldots x_m, t$ vor. Es gilt dann nicht bloss \FR{52-6}{(6)}, sondern nach einem von Herrn Brunn herrührenden Satze, für den ein Beweis in \Go{\Here-60}{57.} nachgetragen werden wird, sogar immer die weiter reichende Ungleichung:
\FA{52-7}\[\sqrt[m]{J'(\mathfrak{t}'')} > t\Sic{71}\sqrt[m]{J'(\mathfrak{b}'')} + (1 - t)\sqrt[m]{J'(\mathfrak{c}'')}. \tag{7}\]

Hat man noch $J'(\mathfrak{b}'') = J'(\mathfrak{c}'')$, so geht diese Ungleichung in $J'(\mathfrak{t}'') \geq J'(\mathfrak{c}'')$ über. Wenn man dann selbst nur für \emph{einen} Werth $t$, der $> 0$ und $< 1$ ist, das Eintreten des Gleichheitszeichens hier fordert, so ist dazu, wie ebenfalls in \Go{\Here-60}{57.} gezeigt werden wird, bereits nothwendig (und weiter dann auch hinreichend), dass die Bereiche $\mathfrak{K}'(\mathfrak{t}'')$, welche zu den verschiedenen Systemen $\mathfrak{t}''$ der Strecke $\mathfrak{b}''\mathfrak{c}''$ gehören, sämmtlich durch \emph{Translationen} in $\mathfrak{X}'$ des einen Bereichs $\mathfrak{K}'(\mathfrak{c}'')$ erhalten werden können.

Auf Grund dieses letzten Zusatzes lässt sich zunächst entscheiden, \emph{unter welchen Umständen die Grösse $J'(\mathfrak{x}'')$} für die Systeme $\mathfrak{x}''$ \emph{in $\mathfrak{K}''$} durchweg \emph{constant, $= J'(\mathfrak{o}'')$, ist.} Nämlich dann muss ein \emph{jeder} Bereich $\mathfrak{K}'(\mathfrak{x}'')$ durch eine \emph{Translation} aus $\mathfrak{K}'(\mathfrak{o}'')$ gewonnen werden können. Nun seien $\mathfrak{b}''$ und $\mathfrak{c}''$ irgend zwei Systeme aus $\mathfrak{K}''$, und die zugehörigen Bereiche $\mathfrak{K}'(\mathfrak{b}'')$ und $\mathfrak{K}'(\mathfrak{c}'')$ mögen aus $\mathfrak{K}'(\mathfrak{o}'')$ durch die Translationen in $\mathfrak{X}'$ von $\mathfrak{o}'$ nach einem gewissen Systeme $\mathfrak{b}'$, beziehlich $\mathfrak{c}'$ abzuleiten sein, sodass also jene zwei Bereiche in $\mathfrak{X}'$ identisch sind mit den Mengen $\mathfrak{K}'(\mathfrak{o}'') + \mathfrak{b}' - \mathfrak{o}'$ beziehlich $\mathfrak{K}'(\mathfrak{o}'') + \mathfrak{c}' - \mathfrak{o}'$. Stellt dann $\mathfrak{t}'' = t\mathfrak{b}'' + (1 - t)\mathfrak{c}''$ $(0 < t < 1)$ ein drittes System der Strecke $\mathfrak{b}''\mathfrak{c}''$ vor, so ergiebt sich jetzt aus der Natur eines nirgends concaven Körpers, dass in $\mathfrak{K}'(\mathfrak{t}'')$ jedesmal die durch
\[\mathfrak{K}'(\mathfrak{o}'') + t(\mathfrak{b}' - \mathfrak{o}') + (1 - t)(\mathfrak{c}' - \mathfrak{o}')\]
dargestellte Menge ganz enthalten sein muss. Soll nun auch der Bereich $\mathfrak{K}'(\mathfrak{t}'')$ durch eine Translation aus $\mathfrak{K}'(\mathfrak{o}'')$ abzuleiten sein, so kann als diese Translation \emph{einzig die von $\mathfrak{o}'$ nach $t\mathfrak{b}' + (1 - t)\mathfrak{c}'$} in Betracht kommen. Denn unterwirft man eine vorgelegte Menge in $\mathfrak{X}'$, die so beschaffen ist, dass in ihr die Spannen von $\mathfrak{o}'$ nicht über eine bestimmte Grenze hinausgehen, irgend einer \emph{wirklichen} \Pg{210}Translation in $\mathfrak{X}'$ (d. h. nicht bloss der von $\mathfrak{o}'$ nach $\mathfrak{o}'$), so erfährt dabei für wenigstens eine der $m$ Coordinaten $x_1, \ldots x_m$ sowohl deren untere, wie deren obere Grenze in der Menge eine wirkliche und zwar jedesmal dieselbe Aenderung; es erfährt damit entweder die betreffende untere Grenze eine Zunahme oder die betreffende obere Grenze eine Abnahme; in jedem Falle würde dann die Menge nach der Translation gewisse ihrer ursprünglichen Systeme \emph{nicht mehr} enthalten.

Da $x_{m+1} = 0, \ldots x_n = 0$ oder $\mathfrak{o}''$ ein inneres System von $\mathfrak{K}''$ ist, hat man in $\mathfrak{K}''$ für jeden Index $k = m + 1, \ldots n$ solche Systeme $\mathfrak{x}''$, wobei von den Werthen $x_{m+1}, \ldots x_n$ allein $x_k$ von Null verschieden ist; man habe ein derartiges System $\mathfrak{x}''$ z. B. mit $x_k = \xi_k$, so ermittle man daraus $\mathfrak{a}_k'$ in der Weise, dass die Translation, durch welche $\mathfrak{K}'(\mathfrak{o}'')$ in $\mathfrak{K}'(\mathfrak{x}'')$ übergeht, sich als die von $\mathfrak{o}'$ nach $\mathfrak{o}' + \xi_k(\mathfrak{a}_k' - \mathfrak{o}')$ darstellt; und es seien dann $a_1^{(k)}, \ldots a_m^{(k)}$ die Werthe $x_1, \ldots x_m$ für $\mathfrak{a}_k'$. Berücksichtigt man nun den davor festgestellten Umstand, so wird man sogleich den Schlusssatz des folgenden Theorems als richtig erkennen, dessen erste Behauptung unmittelbar einleuchtet:

Man stelle sich eine Substitution
\FA{52-8}\[\begin{aligned} x_1 &= y_1 + a_1^{(m+1)} x_{m+1} + \cdots + a_1^{(n)} x_n, \\ \dots & \dots \\ x_m &= y_m + a_m^{(m+1)} x_{m+1} + \cdots + a_m^{(n)} x_n \end{aligned} \tag{8}\]
vor mit beliebigen Coefficienten $a_h^{(k)}$ $(h = 1, \ldots m;\ k = m + 1, \ldots n)$, und nehme einen nirgends concaven Körper $\mathfrak{K}''$ in $\mathfrak{X}''$ und einen nirgends concaven Körper $\mathfrak{K}'(\mathfrak{o}'')$ in $\mathfrak{X}'$ beliebig an; man lasse $x_{m+1}, \ldots x_n$ alle Systeme aus $\mathfrak{K}''$ und $y_1, \ldots y_m$ unabhängig davon alle Systeme $x_1, \ldots x_m$ aus $\mathfrak{K}'(\mathfrak{o}'')$ durchlaufen; dabei beschreibt dann $x_1, \ldots x_n$ jedesmal einen solchen nirgends concaven Körper $\mathfrak{K}$ in $\mathfrak{X}$, für welchen $J'(\mathfrak{x}'')$ in $\mathfrak{K}''$ durchweg constant ist, \emph{und jeder nirgends concave Körper $\mathfrak{K}$, für welchen $J'(\mathfrak{x}'')$ in $\mathfrak{K}''$ constant ist, kann nach diesem Verfahren} und immer nur durch eine Annahme über $\mathfrak{K}''$, $\mathfrak{K}'(\mathfrak{o}'')$ und die $a_h^{(k)}$ \emph{erhalten werden.}

Es sei wieder $\mathfrak{K}$ ein \emph{beliebiger} nirgends concaver Körper, aber jetzt \emph{mit $\mathfrak{o}$ als Mittelpunkt;} dann hat auch $\mathfrak{K}''$ in $\mathfrak{o}''$ und $\mathfrak{K}'(\mathfrak{o}'')$ in $\mathfrak{o}'$ einen Mittelpunkt, und ordnet man weiter die von $\mathfrak{o}''$ verschiedenen Systeme $\mathfrak{x}''$ aus $\mathfrak{K}''$ zu Paaren $\mathfrak{b}''$, $\mathfrak{c}''$ mit $\mathfrak{o}''$ als Mittelpunkt der Strecke $\mathfrak{b}''\mathfrak{c}''$, so gestalten sich immer die zwei zusammengehörigen Punktmengen $\mathfrak{K}'(\mathfrak{b}'')$, $\mathfrak{b}''$ und $\mathfrak{K}'(\mathfrak{c}'')$, $\mathfrak{c}''$ zu einander in Bezug auf $\mathfrak{o}$ symmetrisch, sodass dabei stets $J'(\mathfrak{b}'') = J'(\mathfrak{c}'')$ entsteht. Aus der Ungleichung \FR{52-7}{(7)} geht dann jedesmal $J'(\mathfrak{o}'') \geq J'(\mathfrak{c}'')$ hervor. Also \Pg{211}erweist sich bei einem Körper $\mathfrak{K}$ \emph{mit $\mathfrak{o}$ als Mittelpunkt} $J'(\mathfrak{o}'')$ immer als das \emph{Maximum unter allen Werthen} $J'(\mathfrak{x}'')$ in $\mathfrak{K}''$\Sic{72}

Sodann findet man den in \FR{52-3}{(3)} betrachteten Ausdruck $\delta^{n-m} \sum J'(\mathfrak{d}'')$, in welchem die Summe $j''$ Glieder enthält, $< j'' \delta^{n-m} J'(\mathfrak{o}'')$\Sic{73}. Nun convergirt, wenn man $\delta$ nach Null abnehmen lässt, jener Ausdruck aus \FR{52-3}{(3)} nach der Grenze $J$ und andererseits $j'' \delta^{n-m}$ nach $J''$, dem Volumen von $\mathfrak{K}''$ in $\mathfrak{X}''$; dadurch entsteht schliesslich für einen Körper $\mathfrak{K}$ \emph{mit Mittelpunkt in $\mathfrak{o}$} die Ungleichung:
\FA{52-9}\[J \leq J'(\mathfrak{o}'') J'' \tag{9}\]

Man kann noch hinzufügen, dass das Gleichheitszeichen hier nur eintritt, wenn $J'(\mathfrak{x}'')$ in $\mathfrak{K}''$ durchaus constant $[= J'(\mathfrak{o}'')]$ ist, also $\mathfrak{K}$ den bei \FR{52-8}{(8)} bezeichneten besonderen Charakter darbietet. Denn giebt es in $\mathfrak{K}''$ ein System $\mathfrak{c}''$, wofür $J'(\mathfrak{c}'') < J'(\mathfrak{o}'')$ ausfällt, und versteht man unter $v'$ irgend eine positive Grösse $< J'(\mathfrak{o}'') - J'(\mathfrak{c}'')$, so kann man (s. \FR{52-4}{(4)}) immer einen ganzen in $\mathfrak{K}''$ gelegenen Würfel anweisen, für dessen Systeme $\mathfrak{x}''$ man noch durchweg $J'(\mathfrak{x}'') \leq J'(\mathfrak{o}'') - v'$ hat, und ist dann $v''$ das Volumen dieses Würfels in $\mathfrak{X}''$, so geht durch die Betrachtung in \Go{\Here-sub-52-II}{II}. sogar $J'(\mathfrak{o}'') J'' \geq J + v'v''$ hervor.

\setcounter{footnote}{0}\PaperStart{56}{53. Beweis der neuen analytisch-arithmetischen Ungleichung}
\SecTitle{53.}{Beweis der neuen analytisch-arithmetischen Ungleichung.}

Nunmehr soll endlich die in \Go{\Here-53}{50.} \FR{50-12}{(12)} behauptete Ungleichung
\FA{53-1}\[S_1 \ldots S_n J \leq 2^n \tag{1}\]
allgemein bewiesen werden. Es sei also jetzt $n$ eine beliebige Anzahl, (nur $> 1$), und man denke sich in der Mannigfaltigkeit der $n$ Coordinaten $x_1, \ldots x_n$ beliebige einhellige und wechselseitige Strahldistanzen $S(\mathfrak{a}\mathfrak{b})$ gegeben.

Man ermittle vor Allem ein solches System von $n$ Gitterpunkten $\mathfrak{p}_1, \ldots \mathfrak{p}_n$ in $n$ unabhängigen Richtungen von $\mathfrak{o}$ aus, wofür die Strahldistanzen $S(\mathfrak{o}\mathfrak{p}_1), \ldots S(\mathfrak{o}\mathfrak{p}_n)$ der Reihe nach möglichst klein sind; die Werthe dieser Strahldistanzen bilden dann eben die Grössen $S_1, \ldots S_n$. Jetzt erwäge man Folgendes: Sind $y_1, \ldots y_n$ irgend $n$ ganze homogene lineare Ausdrücke in $x_1, \ldots x_n$ \emph{mit ganzzahligen Coefficienten und mit einer Determinante $\pm 1$,} so erscheint einmal das Zahlengitter in $y_1, \ldots y_n$ immer als genau dieselbe Punktmenge wie das Zahlengitter in $x_1, \ldots x_n$, und besitzt ferner jeder Körper, dem ein bestimmtes Volumen in $x_1, \ldots x_n$ zukommt, immer genau dasselbe Volumen in $y_1, \ldots y_n$ (vgl. 28); es behalten also alle Grössen aus der Ungleichung \FR{53-1}{(1)} für $y_1, \ldots y_n$ \emph{die} Bedeutung bei, die sie für \Pg{212}$x_1, \ldots x_n$ haben, und würde es daher genügen, das in \FR{53-1}{(1)} liegende Theorem für die Variabeln $y_1, \ldots y_n$ zu beweisen. Diese neuen Variabeln kann man nun in besonderer Beziehung zu den Punkten $\mathfrak{p}_1, \ldots \mathfrak{p}_n$ einführen, etwa so, dass damit die \emph{Reduction} des Zahlengitters in Bezug auf die Richtungen $\mathfrak{o}\mathfrak{p}_1, \ldots \mathfrak{o}\mathfrak{p}_n$ im Sinne von \Go{\Here-49}{46.} geleistet wird. Der Einfachheit wegen möge jetzt vorausgesetzt werden, \emph{dass $x_1, \ldots x_n$ selbst schon diejenigen Coordinaten sind, mit welchen die eben genannte Reduction verknüpft ist.} Insbesondere wird man alsdann für den Punkt $\mathfrak{p}_h$, bei den Indices $h = 1, \ldots n - 1$, immer $x_{h+1} = 0, \ldots x_n = 0$ haben; und durch diesen begleitenden Umstand ist auch die Bedeutung der hier gemachten Voraussetzung für das Folgende wesentlich erschöpft.

\AtKey{\Here-sub-53-I}I. Von den Grössen $S_1, \ldots S_n$ seien, wie schon in \Go{\Here-50}{47.} angenommen wurde, die $\nu_1$ ersten, $\ldots$ die $\nu_\lambda$ letzten unter einander gleich; man setze $\mu_0 = 0$, $\mu_1 = \nu_1$, $\mu_2 = \nu_1 + \nu_2$, $\ldots$ endlich $\mu_\lambda = \nu_1 + \cdots + \nu_\lambda = n$, sodann
\[S_1 = \cdots = S_{\mu_1} = M_1, \ldots \quad S_{\mu_{\lambda-1}+1} = \cdots = S_{\mu_\lambda} = M_\lambda;\]
dabei geräth, wofern man $\lambda > 1$ hat, $M_1 < \cdots < M_\lambda$. Es bedeutet nun $M_1$ überhaupt die kleinste Strahldistanz von $\mathfrak{o}$ nach \emph{allen anderen} Gitterpunkten, weiter, wenn $\lambda > 1$ ist, für $\varkappa = 1, \ldots \lambda - 1$ die Grösse $M_{\varkappa+1}$ immer die kleinste Strahldistanz von $\mathfrak{o}$ nach allen Gitterpunkten \emph{ausserhalb der durch $\mathfrak{o}$, $\mathfrak{p}_1, \ldots \mathfrak{p}_{\mu_\varkappa}$ gelegten Mannigfaltigkeit;} und infolge unserer Voraussetzung über die Coordinaten $x_1, \ldots x_n$ erscheint dabei letztere Mannigfaltigkeit einfach durch die Gleichungen $x_{\mu_\varkappa+1} = 0, \ldots x_n = 0$ definirt.

Stellen $\mathfrak{a}$ und $\mathfrak{b}$ Punkte vor und $\mathfrak{C}$ eine Punktmenge, so kann diejenige Punktmenge, die aus $\mathfrak{C}$ durch die \emph{Translation} von $\mathfrak{a}$ nach $\mathfrak{b}$ hervorgeht, der in \Go{\Here-49}{46.} eingeführten Symbolik entsprechend mit $\mathfrak{C} + \mathfrak{b} - \mathfrak{a}$ bezeichnet werden. Ist $\mathfrak{a}$ ein Punkt, und bedeuten $\mathfrak{B}$ und $\mathfrak{C}$ zwei Punktmengen und $\mathfrak{b}$ und $\mathfrak{c}$ Punkte, die variabel in diesen Mengen sind, so soll unter $\mathfrak{C} + \mathfrak{B} - \mathfrak{a}$ die \emph{Vereinigung} aus allen bezüglichen Punktmengen $\mathfrak{C} + \mathfrak{b} - \mathfrak{a}$ verstanden werden, d. h. die Menge aller verschiedenen Punkte, welche auf mindestens eine Weise in der Form $\mathfrak{c} + \mathfrak{b} - \mathfrak{a}$ darzustellen sind.

Wenn $\mathfrak{a}$ einen Punkt bedeutet und für eine Punktmenge ein Zeichen mit Hinzufügen von $(\mathfrak{a})$ gebraucht wird, z. B. $\mathfrak{C}(\mathfrak{a})$, so soll diejenige Menge, die aus dieser ersten durch die Translation von $\mathfrak{a}$ nach einem neuen Punkte $\mathfrak{b}$ hervorgeht, einfach durch $\mathfrak{C}(\mathfrak{b})$ bezeichnet werden; und wenn $\mathfrak{B}$ eine \emph{Menge} von Punkten $\mathfrak{b}$ vorstellt, so soll dann unter $\mathfrak{C}(\mathfrak{B})$ die \emph{Vereinigung aus allen Körpern} $\mathfrak{C}(\mathfrak{b})$ (also \Pg{213}die Menge $\mathfrak{C}(\mathfrak{a}) + \mathfrak{B} - \mathfrak{a}$ nach der vorigen Festsetzung) verstanden werden.

Es bedeute $G$ für die gegebenen Strahldistanzen $S(\mathfrak{a}\mathfrak{b})$ die in \Go{\Here-6}{3.} (\Go{\Here-p-4}{Seite 4}) eingeführte Grösse, wobei nach \Go{\Here-50}{47.} die Grössen $M_1, \ldots M_\lambda$ sich alle $\leq \frac{G}{n}$ erweisen; und es sei $g$, wie in \Go{\Here-9}{6.}, eine \emph{positive untere} Grenze aller Distanzcoefficienten $\frac{S(\mathfrak{a}\mathfrak{b})}{E(\mathfrak{a}\mathfrak{b})}$. Weiter werde für $\varkappa = 1, \ldots \lambda$ der Körper $S(\mathfrak{o}\mathfrak{x}) \leq \frac{1}{2} M_\varkappa$ jedesmal mit $\mathfrak{P}_\varkappa(\mathfrak{o})$ bezeichnet.

Man verstehe unter $\mathfrak{G}$ das \emph{gesammte Zahlengitter}, unter $\mathfrak{g}$ einen einzelnen Gitterpunkt. $\mathfrak{P}_\varkappa(\mathfrak{G})$ wird dann die Vereinigung aus allen Körpern $\mathfrak{P}_\varkappa(\mathfrak{g})$ zu bedeuten haben, d. i. den Gesammtbereich aller solchen Punkte $\mathfrak{x}$, welchen die Eigenschaft zukommt, von mindestens einem Gitterpunkte eine Strahldistanz $\leq \frac{1}{2} M_\varkappa$ zu besitzen.

\AtKey{\Here-sub-53-II}II. Es sei jetzt $\Omega$ irgend eine positive und \emph{ungerade} ganze Zahl, und man lasse $\mathfrak{h}$ nur alle diejenigen Gitterpunkte durchlaufen, welche vom Nullpunkte $\mathfrak{o}$ eine Spanne $\leq \frac{\Omega}{2}$, also vielmehr $\leq \frac{\Omega - 1}{2}$, besitzen; es sind dies diejenigen Punkte, bei welchen jede der Coordinaten $x_1, \ldots x_n$ einer der $\Omega$ Zahlen $0, \pm 1, \ldots \pm \frac{\Omega - 1}{2}$ gleich ist; die Anzahl dieser Gitterpunkte beträgt $\Omega^n$, ihre gesammte Menge werde mit $\mathfrak{H}$ bezeichnet. \emph{Die folgende Untersuchung nun basirt auf einer Betrachtung der Bereiche $\mathfrak{P}_1(\mathfrak{H}), \ldots \mathfrak{P}_\lambda(\mathfrak{H})$.} Unter $\mathfrak{P}_\varkappa(\mathfrak{H})$ ist nach den Festsetzungen in \Go{\Here-sub-53-I}{I}. jedesmal die Vereinigung aus den ingesammt $\Omega^n$ Körpern $\mathfrak{P}_\varkappa(\mathfrak{h})$ in Bezug auf die $\Omega^n$ einzelnen Punkte $\mathfrak{h}$ zu verstehen, und $\mathfrak{P}_\varkappa(\mathfrak{h})$ andererseits bedeutet jedesmal den Körper $S(\mathfrak{h}\mathfrak{x}) \leq \frac{1}{2} M_\varkappa$; ebenso wie einem einzelnen solchen Körper wird nach \Go{\Here-29}{26.} auch dem ganzen Bereiche $\mathfrak{P}_\varkappa(\mathfrak{H})$ regelmässig ein bestimmtes Volumen zukommen.

Hat man $\lambda > 1$, so ist für $\varkappa = 1, \ldots \lambda - 1$ immer $\mathfrak{P}_\varkappa(\mathfrak{H})$ ganz im Inneren von $\mathfrak{P}_{\varkappa+1}(\mathfrak{H})$ enthalten; in allen Fällen ist also $\mathfrak{P}_\lambda(\mathfrak{H})$ der umfassendste hier in Betracht kommende Bereich. Das Volumen von $\mathfrak{P}_\lambda(\mathfrak{H})$ heisse $\Pi_\lambda$. Indem $M_\lambda \leq \frac{G}{n}$ ist und eine Strahldistanz $\leq \frac{G}{2n}$ von einem Punkte immer auf eine Spanne $\leq \frac{G}{2ng}$ von ihm schliessen lässt, wird $\mathfrak{P}_\lambda(\mathfrak{H})$ ganz in dem Körper der Spannen
\[\leq \frac{\Omega - 1}{2} + \frac{G}{2ng}\]
\Pg{214}vom Nullpunkte enthalten sein, und danach hat man gewiss
\FA{53-2}\[\Pi_\lambda \leq \left(\Omega - 1 + \frac{G}{ng}\right)^n. \tag{2}\]

Zweitens leuchtet ein: Da $M_1$ überhaupt die kleinste Strahldistanz im Zahlengitter ist, so sind zwei Körper $\mathfrak{P}_1(\mathfrak{h})$ für verschiedene Gitterpunkte $\mathfrak{h}$ immer in ihren inneren Punkten durchweg verschieden. Jeder solche Körper nun besitzt ein Volumen $= \left(\frac{M_1}{2}\right)^n J$, unter $J$ das Volumen des Körpers $S(\mathfrak{o}\mathfrak{x}) \leq 1$ verstanden; danach ergiebt sich das Volumen von $\mathfrak{P}_1(\mathfrak{H})$ gleich $\Omega^n \left(\frac{M_1}{2}\right)^n J$. Im Falle $\lambda = 1$ reicht diese Bemerkung in Verbindung mit \FR{53-2}{(2)} schon völlig aus, um die Ungleichung \FR{53-1}{(1)} zu erschliessen; wofern aber $\lambda > 1$ ist, muss man, um dieses Ziel zu gewinnen, noch die verschiedenen Bereiche $\mathfrak{P}_1(\mathfrak{H}), \ldots \mathfrak{P}_\lambda(\mathfrak{H})$ untereinander in Zusammenhang bringen.

\AtKey{\Here-sub-53-III}III. Es werde jetzt $\lambda > 1$ vorausgesetzt; es habe $\varkappa$ einen der Werthe $1, \ldots \lambda - 1$, und es soll $\mathfrak{P}_\varkappa(\mathfrak{H})$ mit $\mathfrak{P}_{\varkappa+1}(\mathfrak{H})$ verglichen werden.

Man setze $\mu_\varkappa = m$ und bezeichne, wie in \Go{\Here-55}{52.}, für einen Punkt $x_1, \ldots x_n$ oder $\mathfrak{x}$ das System $x_1, \ldots x_m$ mit $\mathfrak{x}'$, das System $x_{m+1}, \ldots x_n$ mit $\mathfrak{x}''$, und schreibe für $\mathfrak{x}$ selbst dann auch $\mathfrak{x}', \mathfrak{x}''$. Es bedeute $\mathfrak{X}$, $\mathfrak{X}'$, $\mathfrak{X}''$ die Mannigfaltigkeit aller Punkte $\mathfrak{x}$, aller Systeme $\mathfrak{x}'$, aller Systeme $\mathfrak{x}''$, und man verwende wieder die sämmtlichen Begriffe und Abkürzungen, die für eine solche Zerlegung $\mathfrak{X} = \mathfrak{X}', \mathfrak{X}''$ am Anfange von \Go{\Here-55}{52.} erklärt worden sind. Z. B. wird man dann die Mannigfaltigkeit aller Punkte, für welche $x_{m+1} = 0, \ldots x_n = 0$ gilt, durch $\mathfrak{X}', \mathfrak{o}''$ ausdrücken können. Endlich treffe man noch folgende Festsetzung: Stellt $\mathfrak{a}', \mathfrak{x}''$ einen Punkt vor und gebraucht man für eine Menge in $\mathfrak{X}'$ ein Zeichen mit Dahintersetzen von $(\mathfrak{a}', \mathfrak{x}'')$, wie z. B. $\mathfrak{C}'(\mathfrak{a}', \mathfrak{x}'')$, so soll diejenige Menge in $\mathfrak{X}'$, die aus dieser ersten durch die Translation in $\mathfrak{X}'$ von $\mathfrak{a}'$ nach einem neuen Systeme $\mathfrak{b}'$ hervorgeht, durch das Zeichen $\mathfrak{C}'(\mathfrak{b}', \mathfrak{x}'')$ angezeigt werden; und stellt $\mathfrak{B}'$ eine Menge von Systemen $\mathfrak{b}'$ in $\mathfrak{X}'$ vor, so soll unter $\mathfrak{C}'(\mathfrak{B}', \mathfrak{x}'')$ die Vereinigung aus allen den Bereichen $\mathfrak{C}'(\mathfrak{b}', \mathfrak{x}'')$ zu den einzelnen Systemen $\mathfrak{b}'$ verstanden werden.

$M_{\varkappa+1}$ nun bedeutet die kleinste Strahldistanz von $\mathfrak{o}$ nach allen Gitterpunkten ausserhalb der Mannigfaltigkeit $\mathfrak{X}', \mathfrak{o}''$, d. h. überhaupt den kleinsten, für $S(\mathfrak{a}\mathfrak{b})$ möglichen Werth, wenn $\mathfrak{a}$ und $\mathfrak{b}$ nur zwei \emph{Gitterpunkte} und mit \emph{verschiedenen} Systemen $\mathfrak{a}''$ und $\mathfrak{b}''$ sein sollen.

Jetzt bemerke man, dass die $\Omega^n$ Punkte $\mathfrak{h} = \mathfrak{h}', \mathfrak{h}''$ aus $\mathfrak{H}$ genau entstehen, indem $\mathfrak{h}'$ eine bestimmte Menge $\mathfrak{H}'$ von $\Omega^m$ Systemen in $\mathfrak{X}'$ \Pg{215}und $\mathfrak{h}''$ dazu, völlig unabhängig von $\mathfrak{h}'$, eine bestimmte Menge $\mathfrak{H}''$ von $\Omega^{n-m}$ Systemen in $\mathfrak{X}''$ durchläuft. Die gesammte Menge $\mathfrak{H}$ theilt sich so in $\Omega^{n-m}$ Gruppen vom allgemeinen Ausdrucke $\mathfrak{H}', \mathfrak{h}''$, die den $\Omega^{n-m}$ einzelnen Systemen $\mathfrak{h}''$ aus $\mathfrak{H}''$ zugeordnet sind. Aus der soeben angegebenen Bedeutung von $M_{\varkappa+1}$ erhellt dann, dass die zugehörigen Bereiche $\mathfrak{P}_{\varkappa+1}(\mathfrak{H}', \mathfrak{h}'')$ für diese verschiedenen Gruppen unter einander in ihren inneren Punkten \emph{durchweg verschieden} sein werden. Indem man $M_\varkappa < M_{\varkappa+1}$ hat, trifft die gleiche Bemerkung um so mehr für die verschiedenen Bereiche $\mathfrak{P}_\varkappa(\mathfrak{H}', \mathfrak{h}'')$ zu. Es entsteht überdies jedesmal $\mathfrak{P}_{\varkappa+1}(\mathfrak{H}', \mathfrak{h}'')$ aus $\mathfrak{P}_{\varkappa+1}(\mathfrak{H}', \mathfrak{o}'')$ und andererseits $\mathfrak{P}_\varkappa(\mathfrak{H}', \mathfrak{h}'')$ aus $\mathfrak{P}_\varkappa(\mathfrak{H}', \mathfrak{o}'')$ durch die Translation von $\mathfrak{o}', \mathfrak{o}''$ nach $\mathfrak{o}', \mathfrak{h}''$, sodass das Volumen der Bereiche dieser Art für jedes $\mathfrak{h}''$ immer das gleiche ist wie für $\mathfrak{h}'' = \mathfrak{o}''$. Das Volumen von $\mathfrak{P}_\lambda(\mathfrak{H})$ wurde schon oben mit $\Pi_\lambda$ bezeichnet; für $\varkappa = 1, \ldots \lambda - 1$ setze man das Volumen von $\mathfrak{P}_\varkappa(\mathfrak{H})$ gleich $\Omega^{n-\mu_\varkappa} \Pi_\varkappa$; dabei wird nach \Go{\Here-sub-53-II}{II}.:
\FA{53-3}\[\Pi_1 = \Omega^{\nu_1} M_1^{\nu_1 + \cdots + \nu_\lambda} \frac{J}{2^n} \tag{3}\]
sein. Alsdann erweist sich dem soeben Ausgeführten zufolge das Volumen von $\mathfrak{P}_\varkappa(\mathfrak{H}', \mathfrak{o}'')$ gleich $\Pi_\varkappa$ und das Volumen von $\mathfrak{P}_{\varkappa+1}(\mathfrak{H}', \mathfrak{o}'')$ gleich $\frac{\Pi_{\varkappa+1}}{\Omega^{\nu_{\varkappa+1}}}$; und wird es sich weiter um einen Vergleich der beiden Bereiche $\mathfrak{P}_\varkappa(\mathfrak{H}', \mathfrak{o}'')$ und $\mathfrak{P}_{\varkappa+1}(\mathfrak{H}', \mathfrak{o}'')$ handeln. Die Menge $\mathfrak{H}', \mathfrak{o}''$ hierin besteht bloss noch aus denjenigen Gitterpunkten von $\mathfrak{H}$, die in der Mannigfaltigkeit $\mathfrak{X}', \mathfrak{o}''$ liegen.

\AtKey{\Here-sub-53-IV}IV. Man setze $\frac{M_{\varkappa+1}}{M_\varkappa} = q$, wobei $q > 1$ sein wird; man erhält $\mathfrak{P}_{\varkappa+1}(\mathfrak{o})$ aus $\mathfrak{P}_\varkappa(\mathfrak{o})$, indem man einen jeden Punkt $\mathfrak{x}', \mathfrak{x}''$ aus $\mathfrak{P}_\varkappa(\mathfrak{o})$ immer durch den Punkt $\mathfrak{y}', \mathfrak{y}''$ ersetzt, für welchen
\FA{53-4}\[\mathfrak{y}' - \mathfrak{o}' = q(\mathfrak{x}' - \mathfrak{o}'), \quad \mathfrak{y}'' - \mathfrak{o}'' = q(\mathfrak{x}'' - \mathfrak{o}'') \tag{4}\]
ist. Diese Operation nun kann man auch in zwei aufeinander folgenden Processen leisten, und hierauf beruhen wesentlich die weiteren Schlüsse: Anstatt $\mathfrak{x}', \mathfrak{x}''$ unmittelbar in $\mathfrak{y}', \mathfrak{y}''$ gemäss \FR{53-4}{(4)} überzuführen, kann man zuvörderst nur die Veränderung $\mathfrak{x}', \mathfrak{x}''$ in $\mathfrak{y}', \mathfrak{x}''$ und an zweiter Stelle sodann die Veränderung $\mathfrak{y}', \mathfrak{x}''$ in $\mathfrak{y}', \mathfrak{y}''$ vornehmen. Der Bereich, in welchen $\mathfrak{P}_\varkappa(\mathfrak{o})$ durch den ersten Process allein übergeht, heisse $\mathfrak{Q}_\varkappa(\mathfrak{o})$; er wird wieder ein nirgends concaver Körper sein. Das Volumen von $\mathfrak{Q}_\varkappa(\mathfrak{H}', \mathfrak{o}'')$ werde sodann $X_\varkappa$ genannt. In \Go{\Here-55}{52.} ist für das Volumen eines einzelnen nirgends concaven Körpers eine besondere Darstellung mit Rücksicht auf eine Zerlegung $\mathfrak{X} = \mathfrak{X}', \mathfrak{X}''$, \Pg{216}wie sie hier in Rede steht, gelehrt worden; diese Darstellung lässt sich jetzt auch auf die Bereiche $\mathfrak{P}_\varkappa(\mathfrak{H}', \mathfrak{o}'')$ und $\mathfrak{Q}_\varkappa(\mathfrak{H}', \mathfrak{o}'')$ ausdehnen, und auf Grund derselben wird sich dann das Volumen des zweiten Bereichs hier als das \emph{grössere} herausstellen. Andererseits besteht zwischen den Volumina von $\mathfrak{Q}_\varkappa(\mathfrak{H}', \mathfrak{o}'')$ und von $\mathfrak{P}_{\varkappa+1}(\mathfrak{H}', \mathfrak{o}'')$ eine einfache \emph{Gleichung}, wie hernach gezeigt werden wird.

Für ein beliebiges System $\mathfrak{x}''$ bedeute $S''(\mathfrak{o}''\mathfrak{x}'')$ immer das \emph{Minimum} unter allen Werthen, welche $S(\mathfrak{o}\mathfrak{x})$ für die Punkte $\mathfrak{x}$ in der Menge $\mathfrak{X}', \mathfrak{x}''$ besitzt; der durch $S''(\mathfrak{o}''\mathfrak{x}'') \leq \frac{1}{2} M_\varkappa$ definirte Bereich in $\mathfrak{X}''$ heisse sodann $\mathfrak{P}_\varkappa''$. Genau in diesem Bereiche $\mathfrak{P}_\varkappa''$ bewegt sich $\mathfrak{x}''$ für die Punkte $\mathfrak{x}$ in $\mathfrak{P}_\varkappa(\mathfrak{o})$ und desgleichen für die Punkte $\mathfrak{x}$ in $\mathfrak{Q}_\varkappa(\mathfrak{o})$, und genau dieselben Systeme $\mathfrak{x}''$ hat man in jedem Körper $\mathfrak{P}_\varkappa(\mathfrak{h}', \mathfrak{o}'')$ oder $\mathfrak{Q}_\varkappa(\mathfrak{h}', \mathfrak{o}'')$ und damit weiter auch in den Gesammtbereichen $\mathfrak{P}_\varkappa(\mathfrak{H}', \mathfrak{o}'')$ und $\mathfrak{Q}_\varkappa(\mathfrak{H}', \mathfrak{o}'')$. Für ein System $\mathfrak{x}''$ aus $\mathfrak{P}_\varkappa''$ sodann verstehe man unter $\mathfrak{P}_\varkappa'(\mathfrak{o}', \mathfrak{x}'')$ und $\mathfrak{Q}_\varkappa'(\mathfrak{o}', \mathfrak{x}'')$ immer die Mengen derjenigen Systeme $\mathfrak{x}'$, für welche man eben $\mathfrak{x}', \mathfrak{x}''$ als Punkt aus $\mathfrak{P}_\varkappa(\mathfrak{o})$, beziehlich aus $\mathfrak{Q}_\varkappa(\mathfrak{o})$ findet; dabei entsteht gemäss \FR{53-4}{(4)} jedesmal in $\mathfrak{X}'$ die Menge $\mathfrak{Q}_\varkappa'(\mathfrak{o}', \mathfrak{x}'')$ durch Dilatation der Menge $\mathfrak{P}_\varkappa'(\mathfrak{o}', \mathfrak{x}'')$ \emph{vom Systeme $\mathfrak{o}'$ aus} im Verhältniss $q : 1$. Einer in \Go{\Here-sub-53-III}{III}. getroffenen Festsetzung zufolge wird man sodann unter $\mathfrak{P}_\varkappa'(\mathfrak{H}', \mathfrak{x}'')$ und $\mathfrak{Q}_\varkappa'(\mathfrak{H}', \mathfrak{x}'')$ beziehlich die Mengen aller der Systeme $\mathfrak{x}'$ zu begreifen haben, für welche $\mathfrak{x}', \mathfrak{x}''$ einen Punkt aus $\mathfrak{P}_\varkappa(\mathfrak{H}', \mathfrak{o}'')$ oder aus $\mathfrak{Q}_\varkappa(\mathfrak{H}', \mathfrak{o}'')$ abgiebt. Ebenso wie dem Bereiche $\mathfrak{P}_\varkappa'(\mathfrak{o}', \mathfrak{x}'')$, kommen auch diesen Mengen $\mathfrak{P}_\varkappa'(\mathfrak{H}', \mathfrak{x}'')$ und $\mathfrak{Q}_\varkappa'(\mathfrak{H}', \mathfrak{x}'')$ jedesmal bestimmte Volumina in $\mathfrak{X}'$ zu; man bezeichne diese letzteren Volumina mit $\Pi_\varkappa'(\mathfrak{x}'')$ und $X_\varkappa'(\mathfrak{x}'')$.

Wenn das Volumen von $\mathfrak{P}_\varkappa'(\mathfrak{o}', \mathfrak{x}'')$ in $\mathfrak{X}'$ Null ist, ein Fall, der nach \Go{\Here-55}{52.} sich nur für Systeme $\mathfrak{x}''$ auf der Begrenzung von $\mathfrak{P}_\varkappa''$ ereignen kann, wird jedesmal auch $\Pi_\varkappa'(\mathfrak{x}'') = 0$ und $X_\varkappa'(\mathfrak{x}'') = 0$ sein.

Nun habe der Bereich $\mathfrak{P}_\varkappa'(\mathfrak{o}', \mathfrak{x}'')$ ein von Null verschiedenes Volumen in $\mathfrak{X}'$; er besitzt dann ein Inneres in $\mathfrak{X}'$ und stellt sich als ein nirgends concaver Körper in $\mathfrak{X}'$ dar. Es sei $\mathfrak{a}'$ ein beliebig herausgegriffenes \emph{inneres} System dieses Bereichs; demselben entspricht gemäss \FR{53-4}{(4)} in $\mathfrak{Q}_\varkappa'(\mathfrak{o}', \mathfrak{x}'')$ dasjenige System $\mathfrak{b}'$, für welches
\[\mathfrak{b}' - \mathfrak{o}' = q(\mathfrak{a}' - \mathfrak{o}')\]
ist. Die Relation $\mathfrak{y}' - \mathfrak{o}' = q(\mathfrak{x}' - \mathfrak{o}')$ kann nun durch
\[\mathfrak{y}' - \mathfrak{b}' = (\mathfrak{y}' - (\mathfrak{b}' - \mathfrak{a}')) - \mathfrak{a}' = q(\mathfrak{x}' - \mathfrak{a}')\]
ersetzt werden; und daraus erkennt man, dass durch Dilatation des Bereichs $\mathfrak{P}_\varkappa'(\mathfrak{o}', \mathfrak{x}'')$ \emph{vom Systeme $\mathfrak{a}'$ aus} im Verhältnisse $q : 1$ der Bereich $\mathfrak{Q}_\varkappa'(\mathfrak{o}', \mathfrak{x}'') - (\mathfrak{b}' - \mathfrak{a}')$ entsteht. Entsprechend wird dann \Pg{217}durch Dilatation irgend eines Bereichs $\mathfrak{P}_{\varkappa}'(\mathfrak{h}', \mathfrak{x}'')$ von $\mathfrak{a}' + \mathfrak{h}' - \mathfrak{o}'$ aus im Verhältnisse $q : 1$ jedesmal der Bereich $\mathfrak{Q}_{\varkappa}'(\mathfrak{h}', \mathfrak{x}'') - (\mathfrak{b}' - \mathfrak{a}')$ dazu hervorgehen; dabei ist nun $\mathfrak{a}' + \mathfrak{h}' - \mathfrak{o}'$ ein \emph{inneres} System von $\mathfrak{P}_{\varkappa}'(\mathfrak{h}', \mathfrak{x}'')$, dieser Bereich ein nirgends concaver Körper in $\mathfrak{X}'$ und endlich $q > 1$; diese Umstände zusammengenommen bewirken offenbar, dass der erstere Bereich, $\mathfrak{P}_{\varkappa}'(\mathfrak{h}', \mathfrak{x}'')$, jedesmal ganz in das Innere des an zweiter Stelle genannten wird fallen müssen; damit wird weiter auch $\mathfrak{P}_{\varkappa}'(\mathfrak{H}', \mathfrak{x}'')$ \emph{ganz im Inneren von $\mathfrak{Q}_{\varkappa}'(\mathfrak{H}', \mathfrak{x}'') - (\mathfrak{b}' - \mathfrak{a}')$ enthalten} und also von \emph{kleinerem} Volumen in $\mathfrak{X}'$ als dieser letztere Bereich sein. Aus diesem letzteren aber geht schliesslich $\mathfrak{Q}_{\varkappa}'(\mathfrak{H}', \mathfrak{x}'')$ einfach durch die Translation von $\mathfrak{a}'$ nach $\mathfrak{b}'$ hervor, und dabei bleibt das Volumen in $\mathfrak{X}'$ ungeändert; somit hat sich hier nichts anderes herausgestellt als:
\FA{53-5}\[\Pi_{\varkappa}'(\mathfrak{x}'') < X_{\varkappa}'(\mathfrak{x}''). \tag{5}\]

Nun lassen sich die Ueberlegungen, welche zu \Go{\Here-55}{52.} \FR{52-2}{(2)} für den Körper $\mathfrak{K}$ dort geführt haben, ohne Weiteres auch auf die Bereiche $\mathfrak{P}_{\varkappa}(\mathfrak{H}', \mathfrak{o}'')$ und $\mathfrak{Q}_{\varkappa}(\mathfrak{H}', \mathfrak{o}'')$ hier anwenden und liefern alsdann folgendes Resultat: Man nehme ein Würfelnetz in $\mathfrak{X}''$, seine Kante heisse $\delta$, und bilde dafür die zwei Summen
\[\sum \Pi_{\varkappa}'(\mathfrak{x}'') \delta^{n-m} \quad \text{und} \quad \sum X_{\varkappa}'(\mathfrak{x}'') \delta^{n-m}\]
in der Weise, dass man für $\mathfrak{x}''$ hier nach einander \emph{alle im Inneren} des Bereichs $\mathfrak{P}_{\varkappa}''$ anzutreffenden Mittelpunkte von Würfeln des Netzes setzt; die Volumina von $\mathfrak{P}_{\varkappa}(\mathfrak{H}', \mathfrak{o}'')$ und $\mathfrak{Q}_{\varkappa}(\mathfrak{H}', \mathfrak{o}'')$ erscheinen dann als die Grenzwerthe der so gebildeten Summen für ein nach Null convergirendes $\delta$. Bei dieser Erzeugungsweise der Volumina $\Pi_{\varkappa}$ und $X_{\varkappa}$ entnimmt man nun aus \FR{53-5}{(5)} sofort:
\FA{53-6}\[\Pi_{\varkappa} \leq X_{\varkappa} \qquad (\varkappa = 1, \ldots \lambda - 1). \tag{6}\]

Auch die Betrachtungen aus \Go{\Here-sub-52-III}{52. III.} lassen sich auf die Bereiche $\mathfrak{P}_{\varkappa}(\mathfrak{H}', \mathfrak{o}'')$ und $\mathfrak{Q}_{\varkappa}(\mathfrak{H}', \mathfrak{o}'')$ hier übertragen, und man erkennt dadurch $\Pi_{\varkappa}'(\mathfrak{x}'')$ und $X_{\varkappa}'(\mathfrak{x}'')$ als \emph{stetige} Functionen der Coordinaten $x_{m+1}, \ldots x_n$ von $\mathfrak{x}''$ insbesondere überall im Inneren von $\mathfrak{P}_{\varkappa}''$. Eine ähnliche Ueberlegung wie am Schlusse von \Go{\Here-55}{52.} zeigt dann, dass auf Grund des Resultats \FR{53-5}{(5)} auch in der Ungleichung \FR{53-6}{(6)} immer das Zeichen $<$ gelten wird; doch ist dieser Umstand unwesentlich für das Weitere.

Den Körper $\mathfrak{P}_{\varkappa+1}(\mathfrak{o})$ endlich erhält man beschrieben von $\mathfrak{y}'$, $\mathfrak{y}''$, \emph{während $\mathfrak{y}'$, $\mathfrak{x}''$ sich in $\mathfrak{Q}_{\varkappa}(\mathfrak{o})$ bewegt und} dabei fortwährend $\mathfrak{y}'' - \mathfrak{o}'' = q(\mathfrak{x}'' - \mathfrak{o}'')$ \emph{gilt}. Ein beliebiger Körper $\mathfrak{Q}_{\varkappa}(\mathfrak{h}', \mathfrak{o}'')$ findet sich dann durch $\mathfrak{y}' + \mathfrak{h}' - \mathfrak{o}'$, $\mathfrak{x}''$ unter denselben Umständen erzeugt, und gleichzeitig beschreibt der Punkt $\mathfrak{y}' + \mathfrak{h}' - \mathfrak{o}'$, $\mathfrak{y}''$ den Körper \Pg{218}$\mathfrak{P}_{\varkappa+1}(\mathfrak{h}', \mathfrak{o}'')$. Zwischen zwei dergestalt durch $\mathfrak{y}'' - \mathfrak{o}'' = q(\mathfrak{x}'' - \mathfrak{o}'')$ verbundenen Körpern besteht nun einfach dieser Zusammenhang, dass für einen Punkt aus dem ersten Körper, wenn die Coordinaten des Punktes $a_1, \ldots a_m, a_{m+1}, \ldots a_n$ lauten, im zweiten immer der Punkt mit den Coordinaten $a_1, \ldots a_m, qa_{m+1}, \ldots qa_n$ eintritt. Bei solchem Ausspruche nun kommt das System $\mathfrak{h}'$ gar nicht in Betracht, und wird daher mit genau denselben Worten auch der Zusammenhang der ganzen Bereiche $\mathfrak{Q}_{\varkappa}(\mathfrak{H}', \mathfrak{o}'')$ und $\mathfrak{P}_{\varkappa+1}(\mathfrak{H}', \mathfrak{o}'')$ zu schildern sein. Danach wird nun das Volumen von $\mathfrak{P}_{\varkappa+1}(\mathfrak{H}', \mathfrak{o}'')$ einfach das $q^{n-m}$-fache des Volumens von $\mathfrak{Q}_{\varkappa}(\mathfrak{H}', \mathfrak{o}'')$ betragen (s. \Go{\Here-31}{28.}), hat man also:
\FA{53-7}\[\Pi_{\varkappa+1} = \Omega^{\nu_{\varkappa+1}} \frac{M_{\varkappa+1}^{\nu_{\varkappa+1} + \cdots + \nu_{\lambda}}}{M_{\varkappa}^{\nu_{\varkappa+1} + \cdots + \nu_{\lambda}}} X_{\varkappa} \qquad (\varkappa = 1, \ldots \lambda - 1). \tag{7}\]

\AtKey{\Here-sub-53-V}V. Multiplicirt man jetzt die Gleichung \FR{53-3}{(3)} mit den in \FR{53-7}{(7)} für $\varkappa = 1, \ldots \lambda - 1$ enthaltenen Gleichungen, so ergiebt sich:
\FA{53-8}\[\Pi_{\lambda} = \Omega^n \frac{X_{\lambda-1}}{\Pi_{\lambda-1}} \ldots \frac{X_1}{\Pi_1} M_1^{\nu_1} \ldots M_{\lambda}^{\nu_{\lambda}} \frac{J}{2^n}. \tag{8}\]
Die Benutzung der Ungleichungen \FR{53-6}{(6)} und \FR{53-2}{(2)} führt dann zu:
\[M_1^{\nu_1} \ldots M_{\lambda}^{\nu_{\lambda}} J \leq \left(1 - \frac{1}{\Omega} + \frac{G}{ng\Omega}\right)^n 2^n.\]
Indem nun hierin $\Omega$ beliebig gross genommen werden kann, geht daraus in der That
\[M_1^{\nu_1} \ldots M_{\lambda}^{\nu_{\lambda}} J \leq 2^n\]
hervor. Man ist damit zu folgendem Satze gelangt, der eine wesentliche Verallgemeinerung des in \Go{\Here-33}{30.} gefundenen Theorems darstellt:

{\itshape Es sei $f(x_1, \ldots x_n)$ irgend eine Function von $x_1, \ldots x_n$, welche folgende Bedingungen erfüllt:
\[\begin{array}{l} \left\{\begin{array}{l} \qquad\qquad\qquad f(0, \ldots 0) = 0, \\ f(x_1, \ldots x_n) > 0, \textup{ wenn nicht } x_1 = 0, \ldots x_n = 0 \textup{ ist}, \\ f(tx_1, \ldots tx_n) = tf(x_1, \ldots x_n), \textup{ wenn } t > 0 \textup{ ist}, \end{array}\right. \\ f(x_1 + y_1, \ldots x_n + y_n) \leq f(x_1, \ldots x_n) + f(y_1, \ldots y_n), \\ \qquad\qquad f(-x_1, \ldots -x_n) = f(x_1, \ldots x_n); \end{array}\]
dabei besitzt das $n$-fache Integral $\int dx_1 \ldots dx_n$, \textup{mit lauter positiven Integrationsrichtungen} über den Bereich $f(x_1, \ldots x_n) \leq 1$ erstreckt, immer einen bestimmten positiven Werth $J$. Alsdann existirt immer mindestens ein System von $n^2$ ganzen Zahlen $p_h^{(k)}$ $(h, k = 1, \ldots n)$, wofür die Determinante
\[\left| p_h^{(k)} \right| \qquad (h, k = 1, \ldots n)\]
\Pg{219}von Null verschieden ist und die Ungleichung
\FA{53-9}\[f(p_1^{(1)}, \ldots p_n^{(1)}) \ldots f(p_1^{(n)}, \ldots p_n^{(n)}) \leq \frac{2^n}{J} \tag{9}\]
erfüllt ist. \textup{Der Betrag der Determinante $\left| p_h^{(k)} \right|$ fällt dabei immer $\leq n!$ aus (vgl. die Bemerkung oben bei \Go{\Here-53}{50.} \FR{50-12}{(12)}).}\par}

\setcounter{footnote}{0}\PaperStart{57}{54. Weitere Hülfssätze über Volumina}
\SecTitle{54.}{Weitere Hülfssätze über Volumina.}

Nun mag, bevor Anwendungen des letzten Ergebnisses zur Sprache kommen, sogleich noch die Frage nach dem Eintreten des Gleichheitszeichens in der eben bewiesenen Ungleichung \Go{\Here-56}{53.} \FR{53-9}{(9)} erörtert werden. Um die Natur dieses ausgezeichneten Falles einzusehen, bedarf man einiger weiterer Hülfssätze über Volumina; dieselben sollen hier vorweggenommen werden.

\AtKey{\Here-sub-54-I}I. Es sei $\mathfrak{Q}(\mathfrak{o})$ ein beliebiger nirgends concaver Körper mit $\mathfrak{o}$ im Inneren, $t$ eine positive Grösse $< 1$, und $\mathfrak{P}(\mathfrak{o})$ derjenige Körper, der aus $\mathfrak{Q}(\mathfrak{o})$ durch die Dilatation von $\mathfrak{o}$ aus im Verhältnisse $t : 1$ entsteht. Sodann sei $\mathfrak{D}$ eine Punktmenge bestehend aus einer \emph{endlichen} Anzahl von Punkten. Unter $\mathfrak{P}(\mathfrak{D})$ und $\mathfrak{Q}(\mathfrak{D})$ wird man nach \Go{\Here-sub-53-I}{53. I.} die Vereinigungen aus den sämmtlichen Körpern $\mathfrak{P}(\mathfrak{o}) + \mathfrak{d} - \mathfrak{o}$ oder $\mathfrak{Q}(\mathfrak{o}) + \mathfrak{d} - \mathfrak{o}$ in Bezug auf die einzelnen Punkte $\mathfrak{d}$ aus $\mathfrak{D}$ begreifen. Die Volumina dieser Bereiche $\mathfrak{P}(\mathfrak{D})$ und $\mathfrak{Q}(\mathfrak{D})$ mögen $\Pi$ und $X$ heissen. Da $t < 1$ angenommen ist, befindet sich für jeden Punkt $\mathfrak{d}$ der Körper $\mathfrak{P}(\mathfrak{d})$ immer ganz im Inneren des Körpers $\mathfrak{Q}(\mathfrak{d})$, und liegt somit auch $\mathfrak{P}(\mathfrak{D})$ ganz im Inneren von $\mathfrak{Q}(\mathfrak{D})$; man hat infolgedessen zunächst
\FA{54-1}\[\Pi < X. \tag{1}\]
Dieses Theorem bildete in \Go{\Here-56}{53.} \FR{53-5}{(5)} den Kernpunkt für die Schlüsse des letzten Abschnitts. Zweitens lässt sich nun, $t < 1$ vorausgesetzt, immer folgende \emph{Ungleichung} nachweisen:
\FA{54-2}\[\Pi \geq t^n X. \tag{2}\]

Man führe die Strahldistanzen $S(\mathfrak{a}\mathfrak{b})$ ein, für welche $\mathfrak{Q}(\mathfrak{o})$ den Aichkörper darstellt. Besteht $\mathfrak{D}$ aus einem einzigen Punkte, so hat man gewiss $\Pi = t^n X$. Nun sei die Anzahl der Punkte in $\mathfrak{D}$ grösser als 1; dann kann es vorkommen, dass die einzelnen Körper, die zur Bildung von $\mathfrak{P}(\mathfrak{D})$, beziehlich von $\mathfrak{Q}(\mathfrak{D})$ beitragen, sich in Partieen von nicht verschwindendem Volumen übereinanderlagern, und wird jetzt dieser Umstand bei der Berechnung der Grössen $\Pi$ und $X$ in Betracht zu ziehen sein.

\Pg{220}Es sei $\mathfrak{d}$ ein einzelner Punkt aus $\mathfrak{D}$. Den Punkten $\mathfrak{y}$ im \emph{Inneren} von $\mathfrak{Q}(\mathfrak{d})$ entsprechen dann vermöge der Beziehung
\FA{54-3}\[\mathfrak{x} - \mathfrak{d} = t(\mathfrak{y} - \mathfrak{d}) \tag{3}\]
die Punkte $\mathfrak{x}$ im \emph{Inneren} von $\mathfrak{P}(\mathfrak{d})$; dabei gilt jedesmal
\[S(\mathfrak{d}\mathfrak{y}) < 1, \; S(\mathfrak{d}\mathfrak{x}) < t \quad \text{und} \quad S(\mathfrak{x}\mathfrak{y}) < 1 - t.\]
Nun sei $\mathfrak{e}$ ein zweiter, von $\mathfrak{d}$ verschiedener Punkt aus $\mathfrak{D}$. Gilt für einen Punkt $\mathfrak{y}$, wie man ihn soeben betrachtete, gleichzeitig $S(\mathfrak{e}\mathfrak{y}) > 1$, so findet man für den vermöge \FR{54-3}{(3)} dazugehörigen Punkt $\mathfrak{x}$ jedesmal $S(\mathfrak{e}\mathfrak{x}) \geq S(\mathfrak{e}\mathfrak{y}) - S(\mathfrak{x}\mathfrak{y}) > 1 - (1 - t)$, also $S(\mathfrak{e}\mathfrak{x}) > t$; hat man hingegen für $\mathfrak{x}$ die Ungleichung $S(\mathfrak{e}\mathfrak{x}) < t$, so folgt für den Punkt $\mathfrak{y}$ dazu jedesmal $S(\mathfrak{e}\mathfrak{y}) \leq S(\mathfrak{e}\mathfrak{x}) + S(\mathfrak{x}\mathfrak{y}) < t + (1 - t)$, also $S(\mathfrak{e}\mathfrak{y}) < 1$.

Nun verstehe man unter $\mathfrak{E}_{\mathfrak{d}}$ irgend eine Eintheilung derjenigen Punkte, die in $\mathfrak{D}$ noch ausser dem Punkte $\mathfrak{d}$ da sind, in eine erste, zweite, dritte Gruppe, wobei jedoch zuzulassen ist, dass man einer oder zweien von diesen Gruppen überhaupt keinen Punkt zuweist; der ersten Gruppe seien $\pi - 1$, der zweiten $\chi - \pi$ Punkte zugewiesen, sodass jedenfalls $1 \leq \pi < \chi$\Sic{74} ist. Die Eintheilung $\mathfrak{E}_{\mathfrak{d}}$ sei von solcher Art, dass es Punktepaare $\mathfrak{x}$ und $\mathfrak{y}$ giebt, die durch \FR{54-3}{(3)} zusammenhängen und dabei alle folgenden Bedingungen erfüllen, zunächst: $S(\mathfrak{d}\mathfrak{x}) < t$, ferner: $S(\mathfrak{e}\mathfrak{x}) < t$ für jeden Punkt $\mathfrak{e}$ der ersten Gruppe, weiter: $S(\mathfrak{e}\mathfrak{x}) > t$ und $S(\mathfrak{e}\mathfrak{y}) < 1$ für jeden Punkt $\mathfrak{e}$ der zweiten Gruppe, endlich: $S(\mathfrak{e}\mathfrak{y}) > 1$ für jeden Punkt $\mathfrak{e}$ der dritten Gruppe; alsdann verstehe man unter $\mathfrak{Q}\{\mathfrak{E}_{\mathfrak{d}}\}$ die Menge aus allen bezüglichen Punkten $\mathfrak{y}$ mitsammt der Begrenzung dieser Menge, und unter $\mathfrak{P}\{\mathfrak{E}_{\mathfrak{d}}\}$ den Bereich, der aus diesem Bereich $\mathfrak{Q}\{\mathfrak{E}_{\mathfrak{d}}\}$ durch Dilatation von $\mathfrak{d}$ aus im Verhältnisse $t : 1$ entspringt. Das ganze Innere von $\mathfrak{Q}\{\mathfrak{E}_{\mathfrak{d}}\}$ liegt dann ausser in $\mathfrak{Q}(\mathfrak{d})$ noch in $\chi - 1$ weiteren Körpern $\mathfrak{Q}(\mathfrak{e})$ und das ganze Innere von $\mathfrak{P}\{\mathfrak{E}_{\mathfrak{d}}\}$ ausser in $\mathfrak{P}(\mathfrak{d})$ noch in $\pi - 1$ weiteren Körpern $\mathfrak{P}(\mathfrak{e})$. Der Körper $\mathfrak{Q}(\mathfrak{d})$ aber erscheint genau aus den einzelnen, in Bezug auf $\mathfrak{d}$ möglichen solchen Bereichen $\mathfrak{Q}\{\mathfrak{E}_{\mathfrak{d}}\}$ zusammengesetzt, wobei diese Bereiche unter einander in ihren inneren Punkten durchweg verschieden sind, und analog entspringt $\mathfrak{P}(\mathfrak{d})$ aus den sämmtlichen möglichen Bereichen $\mathfrak{P}\{\mathfrak{E}_{\mathfrak{d}}\}$.

Auf Grund von \Go{\Here-sub-26-I}{26. I.} kommt nun auch jedem Bereiche $\mathfrak{Q}\{\mathfrak{E}_{\mathfrak{d}}\}$ stets ein bestimmtes Volumen zu, man bezeichne dasselbe mit $X\{\mathfrak{E}_{\mathfrak{d}}\}$; das Volumen des zugehörigen Bereichs $\mathfrak{P}\{\mathfrak{E}_{\mathfrak{d}}\}$ ist dann jedesmal $t^n X\{\mathfrak{E}_{\mathfrak{d}}\}$. Nunmehr werden nach \Go{\Here-sub-26-II}{26. II.}, \Go{\Here-sub-26-III}{III}. die Volumina von $\mathfrak{P}$ und von $\mathfrak{Q}$ durch $\sum \sum \frac{t^n}{\pi} X\{\mathfrak{E}_{\mathfrak{d}}\}$ und $\sum \sum \frac{1}{\chi} X\{\mathfrak{E}_{\mathfrak{d}}\}$ dargestellt sein, wobei die Summen erstens über alle Punkte $\mathfrak{d}$ aus $\mathfrak{D}$ und \Pg{221}zweitens für jeden dieser Punkte über alle ihm entsprechenden Eintheilungen $\mathfrak{E}_{\mathfrak{d}}$ zu erstrecken sind. Da man nun bei jeder Eintheilung $\mathfrak{E}_{\mathfrak{d}}$ immer $\pi \leq \chi$ hat, geht daraus in der That $\Pi > t^n X$\Sic{75} hervor.

\AtKey{\Here-sub-54-II}II. Es bedeute wieder $\mathfrak{G}$ das gesammte Zahlengitter. Es seien $\mathfrak{P}(\mathfrak{o})$ und ${\cdot}\mathfrak{P}(\mathfrak{o})$ zwei nirgends concave Körper mit $\mathfrak{o}$ im Inneren; es sei ${\cdot}\mathfrak{P}(\mathfrak{o})$ ganz in $\mathfrak{P}(\mathfrak{o})$ enthalten, und andererseits gebe es einen Punkt $\mathfrak{j}$, sodass der Körper ${\cdot}\mathfrak{P}(\mathfrak{j})$ mit dem ganzen Bereiche $\mathfrak{P}(\mathfrak{G})$ höchstens nur Punkte der Begrenzung gemein hat. Ferner stelle $\mathfrak{H}$ irgend eine endliche Menge von \emph{Gitterpunkten} vor.

Leitet man jetzt einen neuen Körper $\mathfrak{Q}(\mathfrak{o})$ her durch Dilatation des Körpers $\mathfrak{P}(\mathfrak{o})$ von $\mathfrak{o}$ aus in einem Verhältnisse $1 + \vartheta : 1$, wobei $0 < \vartheta \leq 1$ sei, und sind $\Pi$, ${\cdot}\Pi$, $X$ die Volumina von $\mathfrak{P}(\mathfrak{H})$, ${\cdot}\mathfrak{P}(\mathfrak{H})$, $\mathfrak{Q}(\mathfrak{H})$, so gilt die \emph{Ungleichung:}
\FA{54-4}\[X \geq \Pi + \vartheta^n {\cdot}\Pi. \tag{4}\]

Man nehme einerseits $\mathfrak{P}(\mathfrak{o})$, andererseits ${\cdot}\mathfrak{P}(\mathfrak{o})$ als Aichkörper von Strahldistanzen an; für die ersteren Strahldistanzen wende man die Bezeichnung $S(\mathfrak{a}\mathfrak{b})$, für die letzteren die Bezeichnung ${\cdot}S(\mathfrak{a}\mathfrak{b})$ an. Da ${\cdot}\mathfrak{P}(\mathfrak{o})$ ganz in $\mathfrak{P}(\mathfrak{o})$ enthalten ist, gilt auf der Begrenzung von $\mathfrak{P}(\mathfrak{o})$, also wenn $S(\mathfrak{o}\mathfrak{x}) = 1$ ist, immer ${\cdot}S(\mathfrak{o}\mathfrak{x}) \geq 1$, und danach wird auch für beliebige Punkte $\mathfrak{a}$ und $\mathfrak{b}$ stets ${\cdot}S(\mathfrak{a}\mathfrak{b}) > S(\mathfrak{a}\mathfrak{b})\Sic{76}$ sein.

Nun sollte ferner $\mathfrak{P}(\mathfrak{G})$ keinen inneren Punkt von ${\cdot}\mathfrak{P}(\mathfrak{j})$ in sich schliessen. Danach wird für jeden Punkt $\mathfrak{x}$ aus $\mathfrak{P}(\mathfrak{G})$ immer ${\cdot}S(\mathfrak{j}\mathfrak{x}) \geq 1$ sein. Man wird in dem abgeschlossenen Bereiche $\mathfrak{P}(\mathfrak{G})$ mindestens einen Punkt $\mathfrak{l}$ finden können, für welchen ${\cdot}S(\mathfrak{j}\mathfrak{l})$ möglichst klein ausfällt; von der Strecke $\mathfrak{j}\mathfrak{l}$ gehören dann alle Punkte ausser $\mathfrak{l}$ \emph{nicht} zu $\mathfrak{P}(\mathfrak{G})$, und liegt also $\mathfrak{l}$ jedenfalls auf der Begrenzung von $\mathfrak{P}(\mathfrak{G})$. Natürlich fällt dabei auch ${\cdot}S(\mathfrak{j}\mathfrak{l}) > 1\Sic{77}$ aus. Indem $\vartheta \leq 1$ vorausgesetzt ist, wird die Strecke $\mathfrak{j}\mathfrak{l}$ einen bestimmten Punkt $\mathfrak{k}$ aufweisen, für den sich ${\cdot}S(\mathfrak{k}\mathfrak{l}) = \vartheta$, ${\cdot}S(\mathfrak{j}\mathfrak{k}) = {\cdot}S(\mathfrak{j}\mathfrak{l}) - \vartheta$ erweist. Der Körper ${\cdot}S(\mathfrak{k}\mathfrak{x}) < \vartheta\Sic{78}$ werde nun mit ${\cdot}\mathfrak{Q}(\mathfrak{k})$ bezeichnet; für die Punkte $\mathfrak{x}$ im Inneren dieses Körpers wird dann ${\cdot}S(\mathfrak{j}\mathfrak{x}) \leq {\cdot}S(\mathfrak{j}\mathfrak{k}) + {\cdot}S(\mathfrak{k}\mathfrak{x}) < {\cdot}S(\mathfrak{j}\mathfrak{l})$ sein, sodass dieses Innere ebenfalls, wie das von ${\cdot}\mathfrak{P}(\mathfrak{j})$, nirgends in $\mathfrak{P}(\mathfrak{G})$ eintritt.

Indem $\mathfrak{l}$ der Begrenzung von $\mathfrak{P}(\mathfrak{G})$ angehört, hat man wenigstens einen Gitterpunkt $\mathfrak{g}$, für welchen $S(\mathfrak{g}\mathfrak{l}) = 1$ ist. Man bestimme nun einen Punkt $\mathfrak{f}$ durch die Bedingung $\mathfrak{g} - \mathfrak{f} = \mathfrak{l} - \mathfrak{k}$, so kann man zeigen, dass der Körper $\mathfrak{Q}(\mathfrak{f})$, d. i. $S(\mathfrak{f}\mathfrak{x}) \leq 1 + \vartheta$, sowohl den Körper $\mathfrak{P}(\mathfrak{g})$ wie den Körper ${\cdot}\mathfrak{Q}(\mathfrak{k})$ in sich aufnimmt. Denn man erhält $S(\mathfrak{f}\mathfrak{g}) = S(\mathfrak{k}\mathfrak{l}) < {\cdot}S(\mathfrak{k}\mathfrak{l})\Sic{79} = \vartheta$ und andererseits $S(\mathfrak{f}\mathfrak{k}) = S(\mathfrak{g}\mathfrak{l}) = 1$; für einen Punkt $\mathfrak{x}$ in $\mathfrak{P}(\mathfrak{g})$ nun gilt $S(\mathfrak{g}\mathfrak{x}) < 1\Sic{80}$ und infolgedessen dann auch $S(\mathfrak{f}\mathfrak{x}) \leq S(\mathfrak{f}\mathfrak{g}) + S(\mathfrak{g}\mathfrak{x}) \leq \vartheta + 1$; für einen Punkt $\mathfrak{x}$ in ${\cdot}\mathfrak{Q}(\mathfrak{k})$ \Pg{222}gilt ${\cdot}S(\mathfrak{k}\mathfrak{x}) < \vartheta\Sic{81}$, um so mehr dann $S(\mathfrak{k}\mathfrak{x}) \leq \vartheta$ und endlich wieder $S(\mathfrak{f}\mathfrak{x}) \leq S(\mathfrak{f}\mathfrak{k}) + S(\mathfrak{k}\mathfrak{x}) \leq 1 + \vartheta$.

Wie die Bereiche ${\cdot}\mathfrak{Q}(\mathfrak{k})$ und $\mathfrak{P}(\mathfrak{G})$, so sind nun auch für jeden Punkt $\mathfrak{h}$ die zwei Bereiche ${\cdot}\mathfrak{Q}(\mathfrak{k}) + \mathfrak{h} - \mathfrak{o} = {\cdot}\mathfrak{Q}(\mathfrak{h}) + \mathfrak{k} - \mathfrak{o}$ und $\mathfrak{P}(\mathfrak{G}) + \mathfrak{h} - \mathfrak{o}$ immer in ihren inneren Punkten verschieden. Nach der Natur des Zahlengitters aber wird der letztere Bereich jedesmal wieder $\mathfrak{P}(\mathfrak{G})$ selbst, sowie $\mathfrak{h}$ einen \emph{Gitterpunkt} vorstellt; und so enthält auch der Gesammtbereich ${\cdot}\mathfrak{Q}(\mathfrak{H}) + \mathfrak{k} - \mathfrak{o}$ keinen inneren Punkt von $\mathfrak{P}(\mathfrak{G})$ und daher auch nicht von $\mathfrak{P}(\mathfrak{H}) + \mathfrak{g} - \mathfrak{o}$, welch letzterer Bereich einen Theil von $\mathfrak{P}(\mathfrak{G})$ ausmacht, weil $\mathfrak{g}$ hier einen Gitterpunkt bedeutet. Wie ferner der Körper $\mathfrak{Q}(\mathfrak{f})$ sowohl $\mathfrak{P}(\mathfrak{g})$ wie ${\cdot}\mathfrak{Q}(\mathfrak{k})$ in sich aufnahm, so wird für jeden Punkt $\mathfrak{h}$ immer $\mathfrak{Q}(\mathfrak{h}) + \mathfrak{f} - \mathfrak{o}$ sowohl $\mathfrak{P}(\mathfrak{h}) + \mathfrak{g} - \mathfrak{o}$ wie ${\cdot}\mathfrak{Q}(\mathfrak{h}) + \mathfrak{k} - \mathfrak{o}$ in sich aufnehmen, und wird damit weiter $\mathfrak{Q}(\mathfrak{H}) + \mathfrak{f} - \mathfrak{o}$ die beiden soeben genannten, in ihren inneren Punkten verschiedenen Bereiche $\mathfrak{P}(\mathfrak{H}) + \mathfrak{g} - \mathfrak{o}$ und ${\cdot}\mathfrak{Q}(\mathfrak{H}) + \mathfrak{k} - \mathfrak{o}$ ganz in sich schliessen. Die Volumina dieser drei letzten Bereiche sind dieselben wie die von $\mathfrak{Q}(\mathfrak{H})$, $\mathfrak{P}(\mathfrak{H})$, ${\cdot}\mathfrak{Q}(\mathfrak{H})$, und das Volumen von ${\cdot}\mathfrak{Q}(\mathfrak{H})$ erweist sich nach \FR{54-2}{(2)} als $\geq \vartheta^n {\cdot}\Pi$; so erlangt man in der That (durch den Satz \Go{\Here-sub-26-II}{26. II.}) die zu beweisende Ungleichung \FR{54-4}{(4)}.

Es kam hier für den Punkt $\mathfrak{j}$ eigentlich nicht der Umstand zur Anwendung, dass ${\cdot}\mathfrak{P}(\mathfrak{j})$, d. i. ${\cdot}S(\mathfrak{j}\mathfrak{x}) \leq 1$, sondern nur der, dass ${\cdot}\mathfrak{Q}(\mathfrak{j})$, d. i. ${\cdot}S(\mathfrak{j}\mathfrak{x}) < \vartheta\Sic{82}$, keinen inneren Punkt mit $\mathfrak{P}(\mathfrak{G})$ gemein hat.

\AtKey{\Here-sub-54-III}III. \emph{Der Würfel} $E(\mathfrak{o}\mathfrak{x}) < \frac{1}{2}\Sic{83}$, d. i. der Körper der Spannen $< \frac{1}{2}$ von $\mathfrak{o}$, \emph{werde mit $\mathfrak{V}$ oder auch mit $\mathfrak{V}(\mathfrak{o})$ bezeichnet.} Es diene wieder $\mathfrak{g}$ als Zeichen für einen beliebigen Gitterpunkt. Die einzelnen Körper $\mathfrak{V}(\mathfrak{g})$ sind in ihren inneren Punkten durchweg verschieden, und ihre Vereinigung $\mathfrak{V}(\mathfrak{G})$ deckt sich mit der ganzen Mannigfaltigkeit $\mathfrak{X}$.

Es sei $\mathfrak{P}(\mathfrak{o})$ ein beliebiger nirgends concaver Körper mit $\mathfrak{o}$ im Inneren; unter $\mathfrak{P}$ verstehe man dann die Menge aller der Punkte, die zu gleicher Zeit innere von $\mathfrak{V}$ \emph{und} von $\mathfrak{P}(\mathfrak{G})$ sind, mitsammt der Begrenzung dieser Menge. Wie dem Körper $\mathfrak{P}(\mathfrak{o})$ kommt auch dieser Menge $\mathfrak{P}$ jedesmal ein bestimmtes Volumen zu.

Nämlich es sei $B$ die Kante eines solchen Würfels mit $\mathfrak{o}$ als Mittelpunkt, der $\mathfrak{P}(\mathfrak{o})$ ganz enthält; in einem Körper $\mathfrak{P}(\mathfrak{g})$ gilt dann für jeden Punkt $\mathfrak{x}$ stets
\[E(\mathfrak{o}\mathfrak{g}) \leq E(\mathfrak{o}\mathfrak{x}) + E(\mathfrak{x}\mathfrak{g}), \quad E(\mathfrak{x}\mathfrak{g}) = E(\mathfrak{g}\mathfrak{x}) \leq \frac{1}{2} B,\]
und können daher in einem solchen Körper innere Punkte von $\mathfrak{V}$ \Pg{223}sicherlich nur vorkommen, falls $E(\mathfrak{o}\mathfrak{g}) < \frac{1}{2} + \frac{1}{2} B$ ist. Dieser Bedingung genügen insgesammt nur eine \emph{endliche} Anzahl von Gitterpunkten; und danach kann man auch nur auf eine endliche Anzahl von Arten ein solches System $\mathfrak{G}_0$ von Gitterpunkten aufstellen, bei dem man Punkte $\mathfrak{x}$ im Inneren von $\mathfrak{V}$ hat, die einerseits in Bezug auf jeden Punkt $\mathfrak{g}$ aus $\mathfrak{G}_0$ stets im \emph{Inneren} von $\mathfrak{P}(\mathfrak{g})$, andererseits in Bezug auf jeden anderen Gitterpunkt $\mathfrak{g}$ stets im \emph{Aeusseren} von $\mathfrak{P}(\mathfrak{g})$ sich befinden. Bei jedem vorhandenen derartigen Systeme $\mathfrak{G}_0$ verstehe man unter $\mathfrak{P}\{\mathfrak{G}_0\}$ immer die Menge aus \emph{allen} Punkten $\mathfrak{x}$ von der soeben angegebenen Natur mitsammt der Begrenzung dieser Menge; jedem Bereiche $\mathfrak{P}\{\mathfrak{G}_0\}$ kommt dann nach \Go{\Here-sub-26-I}{26. I.} immer ein bestimmtes Volumen zu. Nun erscheint $\mathfrak{P}$ als die Vereinigung aus allen vorhandenen solchen Bereichen $\mathfrak{P}\{\mathfrak{G}_0\}$, und sind diese, wofern überhaupt mehr als nur ein System $\mathfrak{G}_0$ in Betracht kommt, unter einander in ihren inneren Punkten durchweg verschieden. Infolgedessen ergiebt die Summe ihrer Volumina das Volumen von $\mathfrak{P}$; dasselbe werde mit $P$ bezeichnet.

Nun stelle $\mathfrak{H}$ eine endliche Menge von Gitterpunkten vor, es sei $\omega$ die Anzahl dieser Gitterpunkte und $\Pi$ das Volumen von $\mathfrak{P}(\mathfrak{H})$; alsdann gilt die \emph{Ungleichung:}
\FA{54-5}\[\Pi > \omega P\Sic{84}. \tag{5}\]

Nämlich $\mathfrak{P}(\mathfrak{G})$ besteht genau aus allen Bereichen $\mathfrak{P} + \mathfrak{g} - \mathfrak{o}$, und sind diese wie die Bereiche $\mathfrak{V}(\mathfrak{g})$, in denen sie liegen, in ihren inneren Punkten durchweg verschieden; jeder Bereich $\mathfrak{P} + \mathfrak{g} - \mathfrak{o}$ wieder besteht aus den Bereichen $\mathfrak{P}\{\mathfrak{G}_0\} + \mathfrak{g} - \mathfrak{o}$ in Bezug auf die einzelnen vorhandenen Systeme $\mathfrak{G}_0$; und so setzt sich $\mathfrak{P}(\mathfrak{G})$ zusammen aus den Bereichen $\mathfrak{P}\{\mathfrak{G}_0\} + \mathfrak{g} - \mathfrak{o}$, einerseits in Bezug auf sämmtliche Systeme $\mathfrak{G}_0$, andererseits in Bezug auf sämmtliche Gitterpunkte $\mathfrak{g}$, und dabei sind alle diese Bereiche in ihren inneren Punkten durchweg verschieden. Nun werde in jeder Menge $\mathfrak{G}_0$ \emph{ein} Gitterpunkt nach Belieben ausgezeichnet, den man jedesmal $\mathfrak{g}_0$ nenne; alsdann gehört $\mathfrak{P}\{\mathfrak{G}_0\}$ insbesondere ganz zu $\mathfrak{P}(\mathfrak{g}_0)$, und wird entsprechend für einen beliebigen Punkt $\mathfrak{h}$ immer $\mathfrak{P}(\mathfrak{h})$ den Bereich $\mathfrak{P}\{\mathfrak{G}_0\} + \mathfrak{h} - \mathfrak{g}_0$ in sich schliessen. So enthält $\mathfrak{P}(\mathfrak{H})$ bei jedem Systeme $\mathfrak{G}_0$ von den Bereichen $\mathfrak{P}\{\mathfrak{G}_0\} + \mathfrak{g} - \mathfrak{o}$ mindestens $\omega$, und daraus geht in der That $\Pi \geq \omega P$ hervor.

Es sei endlich $\Omega$ irgend eine positive \emph{ungerade} ganze Zahl, und es bedeute jetzt $\mathfrak{H}$ specieller die Menge derjenigen Gitterpunkte, welche eine Spanne $\leq \frac{\Omega - 1}{2}$ von $\mathfrak{o}$ besitzen; die Anzahl dieser Gitter\Pg{224}punkte beträgt $\Omega^n$. Die Spanne von $\mathfrak{o}$ erweist sich dann im Inneren von $\mathfrak{P}(\mathfrak{H})$ durchweg $< \frac{\Omega - 1}{2} + \frac{1}{2} B$, andererseits fällt sie in einem Bereiche $\mathfrak{P} + \mathfrak{g} - \mathfrak{o}$ jedesmal $\geq E(\mathfrak{o}\mathfrak{g}) - \frac{1}{2}$ aus; danach muss nun $\mathfrak{P}(\mathfrak{H})$ ganz aufgenommen werden von denjenigen Bereichen $\mathfrak{P} + \mathfrak{g} - \mathfrak{o}$, für welche der Gitterpunkt $\mathfrak{g}$ die Bedingung
\[E(\mathfrak{o}\mathfrak{g}) - \frac{1}{2} < \frac{\Omega - 1}{2} + \frac{1}{2} B\]
befriedigt. Die Anzahl der Gitterpunkte, die dieser Ungleichung genügen, ist sicher $< (\Omega + 1 + B)^n$, und danach hat man bei der hier vorausgesetzten Natur von $\mathfrak{H}$ noch die Ungleichung:
\FA{54-6}\[\Pi < (\Omega + 1 + B)^n P. \tag{6}\]
Andererseits lautet \FR{54-5}{(5)} hier $\Omega^n P \leq \Pi$. Aus beiden Ungleichungen zusammen entnimmt man das Resultat, \emph{dass} bei der speciellen Bedeutung, welche dem Volumen $\Pi$ gegenwärtig zukommt, \emph{mit unbegrenzt wachsender Zahl $\Omega$ der Quotient $\frac{\Pi}{\Omega^n}$ nach der Grösse $P$ convergirt.}

\setcounter{footnote}{0}\PaperStart{58}{55. Die extremen Aichkörper}
\SecTitle{55.}{Die extremen Aichkörper.}

Es bedeute wieder $\mathfrak{G}$ das gesammte Zahlengitter, $\mathfrak{g}$ einen beliebigen Punkt daraus. Unter einem \emph{\Example{71}Restbereich} werde allgemein ein solcher nirgends concaver Körper $\mathfrak{R}$ mit $\mathfrak{o}$ als Mittelpunkt verstanden, für welchen die einzelnen Körper $\mathfrak{R} + \mathfrak{g} - \mathfrak{o}$ in ihren inneren Punkten durchweg verschieden gerathen und vereinigt die ganze Mannigfaltigkeit $\mathfrak{X}$ überdecken. Die Natur dieser Restbereiche wurde in \Go{\Here-35}{32.}--35. untersucht. Der einfachste Restbereich in $\mathfrak{X}$ ist der Würfel $E(\mathfrak{o}\mathfrak{x}) < \frac{1}{2}\Sic{85}$, der wieder mit $\mathfrak{V}$ bezeichnet werden möge.

In \Go{\Here-56}{53.} ist für beliebige einhellige und wechselseitige Strahldistanzen $S(\mathfrak{a}\mathfrak{b})$ die Ungleichung
\FA{55-1}\[M_1^{\nu_1} \ldots M_\lambda^{\nu_\lambda} J \leq 2^n \tag{1}\]
festgestellt worden. Man verstehe unter $\mathfrak{o}(M_1, \ldots M_\varkappa)$ (für $\varkappa = 1, \ldots \lambda$) wie in \Go{\Here-50}{47.} die durch sämmtliche Gitterpunkte $\mathfrak{g}$ mit der Eigenschaft $S(\mathfrak{o}\mathfrak{g}) \leq M_\varkappa$ gelegte Mannigfaltigkeit. Es bedeutet (nach \Go{\Here-56}{53.} und \Go{\Here-sub-47-I}{47. I.}) keine eigentliche Beschränkung, wenn die Coordinaten $x_1, \ldots x_n$ in solcher Zugehörigkeit zum Körper $S(\mathfrak{o}\mathfrak{x}) \leq 1$ vorausgesetzt werden, dass für $\varkappa = 1, \ldots \lambda - 1$ jedesmal $\mathfrak{o}(M_1, \ldots M_\varkappa)$ einfach durch \Pg{225}$x_{\mu_\varkappa+1} = 0, \ldots x_n = 0$ definirt erscheint; bei diesem Verhalten möge der Körper $S(\mathfrak{o}\mathfrak{x}) \leq 1$ kurz für $x_1, \ldots x_n$ \emph{\Example{19}eingerichtet} heissen.

Es soll $S(\mathfrak{o}\mathfrak{x}) \leq 1$ als ein \emph{\Example{23}extremer Aichkörper} bezeichnet werden, wenn in der Ungleichung \FR{55-1}{(1)} das Gleichheitszeichen statthat. Im Folgenden soll das Wesen der extremen Aichkörper ergründet werden. Hat man $\lambda = 1$, so ist das Eintreten des Gleichheitszeichens in \FR{55-1}{(1)} nach \Go{\Here-sub-32-I}{32. I.} und \Go{\Here-sub-50-IV}{50. IV.} gleichbedeutend damit, dass in der Schaar der Körper $S(\mathfrak{o}\mathfrak{x}) \leq \text{const.}$ sich einmal ein Restbereich findet; derselbe entspricht dann dem Werthe $\text{const.} = \frac{1}{2} M = \frac{1}{\sqrt[n]{J}}$. Jetzt setze man $\lambda > 1$ und dazu $\nu_1, \ldots \nu_\lambda$ (mit der Summe $n$) irgendwie gegeben voraus, so wird als charakteristisch für die bezüglichen extremen Aichkörper gefunden werden, dass sie in gewisser Weise aus den Restbereichen in Mannigfaltigkeiten $\nu_1$\textsuperscript{ter}, $\ldots$ $\nu_\lambda$\textsuperscript{ter} Ordnung entspringen.

Wie in \Go{\Here-56}{53.} werde unter $\Omega$ irgend eine positive ungerade Zahl, unter $\mathfrak{H}$ die Menge der $\Omega^n$ Gitterpunkte mit einer Spanne $\leq \frac{\Omega - 1}{2}$ von $\mathfrak{o}$ verstanden. $\mathfrak{P}_\varkappa(\mathfrak{o})$ für $\varkappa = 1, \ldots \lambda$ bedeutete jedesmal den Körper $S(\mathfrak{o}\mathfrak{x}) \leq \frac{1}{2} M_\varkappa$. Es sei $S(\mathfrak{o}\mathfrak{x}) \leq 1$ für $x_1, \ldots x_n$ \emph{eingerichtet}; wenn $\varkappa$ einen der Werthe $1, \ldots \lambda - 1$ hat, werde dann unter der \emph{zu $\varkappa$ gehörenden} Zerlegung $\mathfrak{x} = \mathfrak{x}', \mathfrak{x}''$ die Auflösung von $x_1, \ldots x_n$ in die zwei Gruppen $x_1, \ldots x_{\mu_\varkappa}$ und $x_{\mu_\varkappa+1}, \ldots x_n$ verstanden, wie sie oben bei der Vergleichung der Volumina von $\mathfrak{P}_\varkappa(\mathfrak{H})$ und $\mathfrak{P}_{\varkappa+1}(\mathfrak{H})$ gebraucht wurde. Die Bereiche $\mathfrak{X}$, $\mathfrak{V}$, $\mathfrak{G}$, $\mathfrak{H}$ sind dabei jedesmal alle vier so geartet, dass in ihnen $\mathfrak{x}'$ und $\mathfrak{x}''$ vollkommen unabhängig von einander laufen, und zieht so jene allgemeine Zerlegung eines Punktes für diese Bereiche gewisse Darstellungen: $\mathfrak{X}'$, $\mathfrak{X}''$; $\mathfrak{V}'$, $\mathfrak{V}''$; $\mathfrak{G}'$, $\mathfrak{G}''$; $\mathfrak{H}'$, $\mathfrak{H}''$ nach sich. Wo es die Deutlichkeit erfordert, soll den letzteren Zeichen wie auch schon den Zeichen für einzelne Systeme $\mathfrak{x}'$ oder $\mathfrak{x}''$ die Zahl $\varkappa$, auf die sie sich beziehen, als unterer Index beigefügt werden. So wird z. B. $\mathfrak{G}_\varkappa'$ (oder $\mathfrak{G}'$) die Bedeutung der Menge aller ganzzahligen Systeme $x_1, \ldots x_{\mu_\varkappa}$, sozusagen des Zahlengitters „in $\mathfrak{X}_\varkappa'$“ haben; $\mathfrak{V}_\varkappa'$ wird den entsprechenden Bereich für $\mathfrak{X}_\varkappa'$ vorstellen wie $\mathfrak{V}$ für $\mathfrak{X}$, insbesondere also ein Restbereich in $\mathfrak{X}_\varkappa'$ sein; endlich wird $\mathfrak{H}_\varkappa'$ insgesammt $\Omega^{\mu_\varkappa}$ einzelne Systeme $\mathfrak{g}_\varkappa'$ aus $\mathfrak{G}_\varkappa'$ umfassen.

Ersetzt man im Körper $\mathfrak{P}_\varkappa(\mathfrak{o})$ $(\varkappa = 1, \ldots \lambda - 1)$ einen jeden Punkt $\mathfrak{x} = \mathfrak{x}_\varkappa', \mathfrak{x}_\varkappa''$ durch $\mathfrak{y}_\varkappa', \mathfrak{x}_\varkappa''$, so dass dabei $\mathfrak{y}_\varkappa' - \mathfrak{o}_\varkappa' = \frac{M_{\varkappa+1}}{M_\varkappa} (\mathfrak{x}_\varkappa' - \mathfrak{o}_\varkappa')$ ist, so entsteht der oben $\mathfrak{Q}_\varkappa(\mathfrak{o})$ genannte Körper. Des Weiteren \Pg{226}wurden die Volumina von $\mathfrak{P}_\varkappa(\mathfrak{H}_\varkappa', \mathfrak{o}_\varkappa'')$ und $\mathfrak{Q}_\varkappa(\mathfrak{H}_\varkappa', \mathfrak{o}_\varkappa'')$ für $\varkappa = 1, \ldots \lambda - 1$ mit $\Pi_\varkappa$ und $X_\varkappa$ und noch das Volumen von $\mathfrak{P}_\lambda(\mathfrak{H})$ mit $\Pi_\lambda$ bezeichnet. Die Ungleichung \FR{55-1}{(1)} entstand nunmehr aus der \emph{Gleichung} \Go{\Here-56}{53.} \FR{53-8}{(8)} und den $\lambda$ \emph{Ungleichungen:}
\[\Pi_\varkappa \leq X_\varkappa \quad (\varkappa = 1, \ldots \lambda - 1), \quad \Pi_\lambda \leq \left(\Omega - 1 + \frac{G}{ng}\right)^n\]

\AtKey{\Here-sub-55-I}I. Zu den hier definirten Grössen soll jetzt noch eine neue Grösse, $X_\lambda$, hinzukommen. Jeder Punkt $\mathfrak{x}$ ist (vgl. \Go{\Here-53}{50.} \FR{50-3}{(3)}) in der Form
\[\mathfrak{o} + v_1(\mathfrak{p}_1 - \mathfrak{o}) + \cdots + v_n(\mathfrak{p}_n - \mathfrak{o})\]
mittelst bestimmter Werthe $v_1, \ldots v_n$ darstellbar. Das Zahlengitter in $v_1, \ldots v_n$ erscheint dabei ganz dem Gitter $\mathfrak{G}$ einverleibt. Indem nun durch $-\frac{1}{2} \leq v_h \leq \frac{1}{2}$ $(h = 1, \ldots n)$ ein Restbereich in $v_1, \ldots v_n$ definirt wird, erkennt man hieraus, dass jeder Punkt $\mathfrak{x}$ über wenigstens einen Gitterpunkt verfügt, von dem die Strahldistanz nach $\mathfrak{x}$ sich $\leq \frac{1}{2} S(\mathfrak{o}\mathfrak{p}_1) + \cdots + \frac{1}{2} S(\mathfrak{o}\mathfrak{p}_n) \leq \frac{n}{2} M_\lambda$ erweist. Sodann besitzt jeder Punkt $\mathfrak{x}$ auch eine bestimmte kleinste Strahldistanz vom ganzen Gitter $\mathfrak{G}$ mit eben dieser oberen Grenze; diese Strahldistanz werde mit $\varphi_\lambda(\mathfrak{x})$ bezeichnet. Für die Punkte auf der Begrenzung des Bereichs
\[\mathfrak{P}_\lambda(\mathfrak{G}'_{\lambda-1}, \mathfrak{o}''_{\lambda-1})\]
hat man offenbar $\varphi_\lambda(\mathfrak{x}) = \frac{1}{2} M_\lambda$. Diese Function $\varphi_\lambda(\mathfrak{x})$ nimmt nun alle für sie überhaupt möglichen Werthe bereits in einem beliebigen Restbereiche, z. B. in $\mathfrak{V}$, an; sie ist zudem eine stetige Function der Coordinaten von $\mathfrak{x}$ (vgl. \Go{\Here-sub-32-I}{32. I.}), und so besitzt sie in $\mathfrak{V}$ (und damit zugleich für die ganze Mannigfaltigkeit $\mathfrak{X}$) ein bestimmtes \emph{Maximum}, das jetzt $\frac{1}{2} N_\lambda$ heissen möge; man erkennt die Ungleichungen $M_\lambda \leq N_\lambda \leq n M_\lambda$. Es werde nun der Körper $S(\mathfrak{o}\mathfrak{x}) \leq \frac{1}{2} N_\lambda$ mit $\mathfrak{Q}_\lambda(\mathfrak{o})$ bezeichnet, und unter $X_\lambda$ verstehe man das Volumen von $\mathfrak{Q}_\lambda(\mathfrak{H})$.

Da man $M_\lambda \leq N_\lambda$ hat, enthält $\mathfrak{Q}_\lambda(\mathfrak{H})$ den Bereich $\mathfrak{P}_\lambda(\mathfrak{H})$ ganz in sich, und folgt daher
\[\Pi_\lambda \leq X_\lambda.\]
Andererseits wird, indem $N_\lambda \leq n M_\lambda \leq G$ ist, $\mathfrak{Q}_\lambda(\mathfrak{H})$ ganz in dem Körper der Spannen $\leq \frac{\Omega - 1}{2} + \frac{G}{2g}$ von $\mathfrak{o}$ liegen, und ergiebt sich daraus
\[X_\lambda \leq \left(\Omega - 1 + \frac{G}{g}\right)^n\]

\Pg{227}Man kann sich nun die Ungleichung \FR{55-1}{(1)} auch gewonnen denken aus dieser letzten Ungleichung, der Beziehung
\FA{55-2}\[\frac{X_\lambda}{\Omega^n} = \frac{X_\lambda}{\Pi_\lambda} \cdots \frac{X_1}{\Pi_1} M_1^{\nu_1} \ldots M_\lambda^{\nu_\lambda} \frac{J}{2^n} \tag{2}\]
und den $\lambda$ Ungleichungen $\Pi_\varkappa \leq X_\varkappa$ für $\varkappa = 1, \ldots \lambda$. Hierin sind die $2\lambda$ Grössen $\Pi_\varkappa$ und $X_\varkappa$ wesentlich von der Zahl $\Omega$ abhängig.

\emph{Die Bedeutung von $N_\lambda$ besteht nun darin, dass der Bereich $\mathfrak{Q}_\lambda(\mathfrak{G})$ die ganze Mannigfaltigkeit $\mathfrak{X}$ erfüllt,} also sich mit $\mathfrak{V} + \mathfrak{G} - \mathfrak{o}$ deckt. Dem letzten Satze in \Go{\Here-57}{54.} zufolge wird daher, wenn man die Zahl $\Omega$ unbegrenzt wachsen lässt, der Quotient $\frac{X_\lambda}{\Omega^n}$, d. i. die linke Seite von \FR{55-2}{(2)}, nach dem Volumen von $\mathfrak{V}$, also nach $1$, convergiren. Wie verhalten sich nun die $\lambda$ von $\Omega$ abhängigen Quotienten auf der rechten Seite in \FR{55-2}{(2)} bei diesem Grenzübergang?

Man verstehe unter $\mathfrak{P}_\lambda$ die Menge aller in's Innere von $\mathfrak{V}$ fallenden Punkte aus $\mathfrak{P}_\lambda(\mathfrak{G})$ mitsammt der Begrenzung dieser Menge. Nach \Go{\Here-sub-54-III}{54. III.} kommt dann dieser Menge $\mathfrak{P}_\lambda$ ein bestimmtes Volumen zu, das $P_\lambda$ heisse, und erscheint diese Grösse $P_\lambda$ zugleich als der Grenzwerth von $\frac{\Pi_\lambda}{\Omega^n}$ für eine unbegrenzt wachsende Zahl $\Omega$. Entsprechend verstehe man unter $\mathfrak{Q}_\lambda$ den ganzen Bereich $\mathfrak{V}$ und schreibe für dessen Volumen, also $1$ auch $Q_\lambda$. Der Quotient $\frac{X_\lambda}{\Pi_\lambda}$ convergirt dann in der Grenze für $\Omega = \infty$ nach $\frac{Q_\lambda}{P_\lambda}$, und aus $\Pi_\lambda \leq X_\lambda$ erhält man dabei:
\[P_\lambda \leq Q_\lambda.\]

Jetzt habe $\varkappa$ einen der Werthe $1, \ldots \lambda - 1$, und man mache von der zu diesem Werthe $\varkappa$ gehörenden Zerlegung $\mathfrak{x} = \mathfrak{x}', \mathfrak{x}''$ mit allen daran anschliessenden Bezeichnungen wie $\mathfrak{X}'$, $\mathfrak{G}'$, $\mathfrak{V}'$ u. s. w. Gebrauch. Wie schon bemerkt wurde, stellen $\mathfrak{G}'$, $\mathfrak{V}'$ die entsprechenden Mengen in Bezug auf $\mathfrak{X}'$ vor wie $\mathfrak{G}$, $\mathfrak{V}$ in Bezug auf $\mathfrak{X}$. Die Menge aller Systeme $\mathfrak{x}''$ aus dem Körper $\mathfrak{P}_\varkappa(\mathfrak{o})$ werde wie in \Go{\Here-56}{53.} mit $\mathfrak{P}_\varkappa''$ bezeichnet. Verwendet man $\mathfrak{f} = \mathfrak{f}', \mathfrak{f}''$ zur Bezeichnung eines beliebigen Punktes in $\mathfrak{P}_\varkappa(\mathfrak{o})$, so besteht irgend ein Körper $\mathfrak{P}_\varkappa(\mathfrak{x}', \mathfrak{o}'')$ immer genau aus den Punkten $\mathfrak{x}' + \mathfrak{f}' - \mathfrak{o}', \mathfrak{f}''$, und kommt dadurch der gesammte Bereich $\mathfrak{P}_\varkappa(\mathfrak{X}', \mathfrak{o}'')$ einfach auf $\mathfrak{X}', \mathfrak{P}_\varkappa''$ hinaus. Der Uebergang von $\mathfrak{P}_\varkappa(\mathfrak{o})$ zu $\mathfrak{Q}_\varkappa(\mathfrak{o})$ sodann vollzieht sich wieder durch eine Veränderung bloss der Systeme $\mathfrak{f}'$ bei den Punkten $\mathfrak{f}', \mathfrak{f}''$. --- Man verstehe nun unter $\mathfrak{P}_\varkappa$, beziehlich $\mathfrak{Q}_\varkappa$ die Menge aller in's Innere von $\mathfrak{V}', \mathfrak{P}_\varkappa''$ fallenden Punkte aus $\mathfrak{P}_\varkappa(\mathfrak{G}', \mathfrak{o}'')$, beziehlich aus $\mathfrak{Q}_\varkappa(\mathfrak{G}', \mathfrak{o}'')$, \Pg{228}jedesmal mitsammt der dazu gehörigen Begrenzung. Durch ganz ähnliche Ueberlegungen, wie sie in \Go{\Here-sub-54-III}{54. III.} angestellt sind, erkennt man einmal, dass diesen Bereichen $\mathfrak{P}_\varkappa$ und $\mathfrak{Q}_\varkappa$ bestimmte Volumina zukommen, welche $P_\varkappa$ und $Q_\varkappa$ heissen mögen, und sodann, dass eben nach diesen Grössen $P_\varkappa$ und $Q_\varkappa$ die Quotienten
\[\frac{\Pi_\varkappa}{\Omega^{\mu_\varkappa}} \quad \text{und} \quad \frac{X_\varkappa}{\Omega^{\mu_\varkappa}}\]
bei unbegrenzt wachsendem $\Omega$ convergiren. Das Verhältniss $\frac{X_\varkappa}{\Pi_\varkappa}$ convergirt mithin für $\Omega = \infty$ nach $\frac{Q_\varkappa}{P_\varkappa}$, und aus $\Pi_\varkappa \leq X_\varkappa$ geht dabei
\[P_\varkappa \leq Q_\varkappa \qquad (\varkappa = 1, \ldots \lambda - 1)\]
hervor.

Von der Gleichung \FR{55-2}{(2)} kommt man so, indem man die Zahl $\Omega$ unbegrenzt wachsen lässt, zur Beziehung
\[1 = \frac{Q_\lambda}{P_\lambda} \cdots \frac{Q_1}{P_1} M_1^{\nu_1} \cdots M_\lambda^{\nu_\lambda} \frac{J}{2^n}.\]
Die hier auftretenden Grössen sind nun durchweg von $\Omega$ unabhängig, und ergiebt sich zunächst die Folgerung:

{\itshape Das Gleichheitszeichen in \FR{55-1}{(1)} tritt dann und nur dann ein, wenn in jeder einzelnen der $\lambda$ Ungleichungen $P_\varkappa \leq Q_\varkappa$ für $\varkappa = 1, \ldots \lambda$ das Gleichheitszeichen statthat.\par}

\AtKey{\Here-sub-55-II}II. Nun prägt sich für jeden Index $\varkappa$ der Unterschied zwischen dem Falle $P_\varkappa < Q_\varkappa$ und dem Falle $P_\varkappa = Q_\varkappa$ immer schon am Bereiche $\mathfrak{P}_\varkappa(\mathfrak{o})$ allein in gewisser Weise aus.

Es habe $\varkappa$ zunächst einen der Werthe $1, \ldots \lambda - 1$, und man benutze die zu diesem $\varkappa$ gehörende Zerlegung $\mathfrak{x} = \mathfrak{x}', \mathfrak{x}''$. Jedem Punkte $\mathfrak{x}', \mathfrak{x}''$ kommt dann eine bestimmte kleinste Strahldistanz von der Menge $\mathfrak{X}', \mathfrak{o}''$ zu; sie stimmt jedesmal überein mit der kleinsten Strahldistanz von $\mathfrak{o}$ nach der Menge $\mathfrak{X}', \mathfrak{x}''$, und diese Strahldistanz wurde in \Go{\Here-sub-53-IV}{53. IV.} mit $S''(\mathfrak{o}''\mathfrak{x}'')$ bezeichnet. Die in $\mathfrak{X}', \mathfrak{o}''$ gelegenen Punkte des Gitters $\mathfrak{G}$ setzen sich genau zur Menge $\mathfrak{G}', \mathfrak{o}''$ zusammen; und es kommt weiter einem jeden Punkte $\mathfrak{x}$ eine bestimmte kleinste Strahldistanz von dieser neuen Menge $\mathfrak{G}', \mathfrak{o}''$ (d. i. also hier $\mathfrak{G}_\varkappa', \mathfrak{o}_\varkappa''$) zu; diese neue Strahldistanz werde mit $\varphi_\varkappa(\mathfrak{x})$ bezeichnet. Dabei muss selbstverständlich jedesmal $S''(\mathfrak{o}''\mathfrak{x}'') \leq \varphi_\varkappa(\mathfrak{x})$ gerathen. Ferner hat man für beliebige zwei Punkte $\mathfrak{a}$ und $\mathfrak{b}$ nothwendig immer:
\FA{55-3}\[\varphi_\varkappa(\mathfrak{b}) \leq \varphi_\varkappa(\mathfrak{a}) + S(\mathfrak{a}\mathfrak{b}). \tag{3}\]

Diese Function $\varphi_\varkappa(\mathfrak{x})$ nun hat in den Punkten der Begrenzung \Pg{229}des Bereichs $\mathfrak{P}_\varkappa(\mathfrak{G}', \mathfrak{o}'')$ offenbar immer den Werth $\frac{1}{2} M_\varkappa$, im Inneren dieses Bereichs ist sie jedenfalls stets $\leq \frac{1}{2} M_\varkappa$, ausserhalb desselben stets $> \frac{1}{2} M_\varkappa$. Ferner nimmt sie alle Werthe, die sie in dem ganzen Bereiche $\mathfrak{X}'$, $\mathfrak{P}_\varkappa''$ besitzt, bereits in $\mathfrak{V}'$, $\mathfrak{P}_\varkappa''$ an; nun erweist sie sich durch die Regel \FR{55-3}{(3)} als eine stetige Function der Coordinaten von $\mathfrak{x}$, und besitzt daher in dem \emph{abgeschlossenen} Bereiche $\mathfrak{V}'$, $\mathfrak{P}_\varkappa''$ ein bestimmtes Maximum, das $\frac{1}{2} N_\varkappa$ heissen möge. Diese Grösse bedeutet jetzt zugleich das Maximum von $\varphi_\varkappa(\mathfrak{x})$ in dem ganzen Bereiche $\mathfrak{X}'$, $\mathfrak{P}_\varkappa''$, und es leuchtet ein: \emph{Man hat $N_\varkappa > M_\varkappa$ oder $N_\varkappa = M_\varkappa$}, das erste, wenn $\mathfrak{P}_\varkappa(\mathfrak{G}', \mathfrak{o}'')$ \emph{nicht} den ganzen Bereich $\mathfrak{X}'$, $\mathfrak{P}_\varkappa''$ ausfüllt, das zweite, wenn $\mathfrak{P}_\varkappa(\mathfrak{G}', \mathfrak{o}'')$ sich mit $\mathfrak{X}'$, $\mathfrak{P}_\varkappa''$ deckt.

Da $\mathfrak{X}'$, $\mathfrak{P}_\varkappa''$ mit dem als $\mathfrak{P}_\varkappa(\mathfrak{X}', \mathfrak{o}'')$ definirten Bereiche zusammenfällt, kann man zu jedem Punkte aus $\mathfrak{X}'$, $\mathfrak{P}_\varkappa''$ immer wenigstens einen solchen Punkt in der Menge $\mathfrak{X}'$, $\mathfrak{o}''$ angeben, von dem der erste nur eine Strahldistanz $\leq \frac{1}{2} M_\varkappa$ besitzt. Der Bereich $\mathfrak{X}'$, $\mathfrak{o}''$ sodann ist der Inbegriff aller Punkte vom Ausdruck
\[\mathfrak{o} + v_1(\mathfrak{p}_1 - \mathfrak{o}) + \cdots + v_{\mu_\varkappa}(\mathfrak{p}_{\mu_\varkappa} - \mathfrak{o})\]
(s. \Go{\Here-53}{50.} \FR{50-3}{(3)}); nun stellt für ganzzahlige Werthe $v_1, \ldots v_{\mu_\varkappa}$ dieser Ausdruck jedesmal einen Gitterpunkt, also einen Punkt aus $\mathfrak{G}'$, $\mathfrak{o}''$ dar, es befindet sich deshalb jeder Punkt aus $\mathfrak{X}'$, $\mathfrak{o}''$ von wenigstens einem Punkte aus $\mathfrak{G}'$, $\mathfrak{o}''$ in einer Strahldistanz, die $\leq \frac{\mu_\varkappa}{2} M_\varkappa$ ist. Es geht aus diesen Umständen noch $N_\varkappa \leq (\mu_\varkappa + 1) M_\varkappa$ hervor; doch wird diese obere Grenze für $N_\varkappa$ im Folgenden nicht gebraucht werden.

Man kann jetzt nachweisen, dass die Bedingung $Q_\varkappa = P_\varkappa$ vollkommen gleichwerthig ist mit $N_\varkappa = M_\varkappa$, welch letztere Gleichung bedeutet, dass $\mathfrak{P}_\varkappa(\mathfrak{G}_\varkappa', \mathfrak{o}_\varkappa'')$ für sich schon den ganzen Bereich $\mathfrak{P}_\varkappa(\mathfrak{X}_\varkappa', \mathfrak{o}_\varkappa'')$ einnimmt.

Man verstehe für ein System $\mathfrak{x}''$ aus $\mathfrak{P}_\varkappa''$ unter $\mathfrak{P}_\varkappa'(\mathfrak{o}', \mathfrak{x}'')$ und $\mathfrak{Q}_\varkappa'(\mathfrak{o}', \mathfrak{x}'')$ immer den Inbegriff aller derjenigen Systeme $\mathfrak{x}'$, für welche $\mathfrak{x}'$, $\mathfrak{x}''$ einen Punkt aus $\mathfrak{P}_\varkappa(\mathfrak{o})$, beziehlich aus $\mathfrak{Q}_\varkappa(\mathfrak{o})$ vorstellt; sodann mögen $\Pi_\varkappa'(\mathfrak{x}'')$ und $X_\varkappa'(\mathfrak{x}'')$ die Volumina von $\mathfrak{P}_\varkappa'(\mathfrak{H}', \mathfrak{x}'')$ und $\mathfrak{Q}_\varkappa'(\mathfrak{H}', \mathfrak{x}'')$ in $\mathfrak{X}'$ sein. Nach \Go{\Here-sub-53-IV}{53. IV.} lässt sich immer $\mathfrak{Q}_\varkappa'(\mathfrak{o}', \mathfrak{x}'')$ durch Translationen in Bereiche überführen, die $\mathfrak{P}_\varkappa'(\mathfrak{o}', \mathfrak{x}'')$ ganz in sich schliessen; wenn also $\mathfrak{P}_\varkappa'(\mathfrak{G}', \mathfrak{x}'')$ die ganze Mannigfaltigkeit $\mathfrak{X}'$ überdeckt, wird dies gewiss auch der zugehörige Bereich $\mathfrak{Q}_\varkappa'(\mathfrak{G}', \mathfrak{x}'')$ thun müssen. Daraus folgt weiter, dass, wenn $\mathfrak{P}_\varkappa(\mathfrak{G}', \mathfrak{o}'')$ den Bereich $\mathfrak{X}'$, $\mathfrak{P}_\varkappa''$ ganz erfüllt, dasselbe von $\mathfrak{Q}_\varkappa(\mathfrak{G}', \mathfrak{o}'')$ gelten muss; in diesem \Pg{230}Falle kommen dann also $\mathfrak{Q}_\varkappa$ und $\mathfrak{P}_\varkappa$ beide auf den \emph{ganzen} Bereich $\mathfrak{V}'$, $\mathfrak{P}_\varkappa''$ hinaus und stimmen somit auch unter einander überein. So ergiebt sich erstens: \emph{hat man $N_\varkappa = M_\varkappa$, so gilt auch $Q_\varkappa = P_\varkappa$.}

Jetzt sei zweitens $N_\varkappa > M_\varkappa$, so lässt sich zeigen, dass in diesem Falle nothwendig $Q_\varkappa > P_\varkappa$ gilt. Nämlich es sei dann $\mathfrak{l}$ irgend ein solcher Punkt in $\mathfrak{X}'$, $\mathfrak{P}_\varkappa''$, für den $\varphi_\varkappa(\mathfrak{l})$ möglichst gross ausfällt, also einerseits: $S''(\mathfrak{o}''\mathfrak{l}'') \leq \frac{1}{2} M_\varkappa$ und dazu: $\varphi_\varkappa(\mathfrak{l}) = \frac{1}{2} N_\varkappa$. Man setze $t_\varkappa = \frac{N_\varkappa - M_\varkappa}{2 M_\varkappa}$, falls letztere Grösse sich $\leq 1$ ergiebt, und sonst $t_\varkappa = 1$, in jedem Falle hat man dabei $t_\varkappa > 0$ und $\leq 1$; und man führe noch $\mathfrak{j}'' = t_\varkappa \mathfrak{o}'' + (1 - t_\varkappa)\mathfrak{l}''$ ein. Alsdann existirt in $\mathfrak{X}'$, $\mathfrak{j}''$ gewiss irgend ein Punkt $\mathfrak{j} = \mathfrak{j}', \mathfrak{j}''$, für den $S(\mathfrak{j}\mathfrak{l}) \leq \frac{t_\varkappa}{2} M_\varkappa$ ist; daraus folgt vermöge \FR{55-3}{(3)}: $\varphi_\varkappa(\mathfrak{j}) \geq \varphi_\varkappa(\mathfrak{l}) - S(\mathfrak{j}\mathfrak{l}) \geq \frac{1}{2} N_\varkappa - \frac{t_\varkappa}{2} M_\varkappa \geq \frac{1 + t_\varkappa}{2} M_\varkappa$, und werden hiernach einmal der Körper $S(\mathfrak{j}\mathfrak{x}) \leq \frac{t_\varkappa}{2} M_\varkappa$, den man mit $\mathfrak{P}_\varkappa(\mathfrak{j})$\Sic{86} bezeichne, und dann der Bereich $\mathfrak{P}_\varkappa(\mathfrak{G}', \mathfrak{o}'')$ sicher mit einander keinen inneren Punkt gemein haben. Gleichzeitig aber hat man in $\mathfrak{X}'$, $\mathfrak{j}''$ den Punkt $\mathfrak{e} = \mathfrak{o} + \frac{1 - t_\varkappa}{t_\varkappa}(\mathfrak{l} - \mathfrak{j})$, d. h. es stellt sich hierbei $\mathfrak{e}'' = \mathfrak{j}''$ heraus, und für diesen Punkt erhält man $S(\mathfrak{o}\mathfrak{e}) \leq \frac{1 - t_\varkappa}{2} M_\varkappa$, sodass also andererseits der Körper ${}^{\bullet}\mathfrak{P}_\varkappa(\mathfrak{e})$, d. i. $S(\mathfrak{e}\mathfrak{x}) \leq \frac{t_\varkappa}{2} M_\varkappa$, noch ganz im Körper $\mathfrak{P}_\varkappa(\mathfrak{o})$ liegen wird.

Nun denke man sich für einen Augenblick $\mathfrak{x}''$ allein auf \emph{das Innere von} $\mathfrak{P}_\varkappa''$ in $\mathfrak{X}''$ verwiesen. Setzt man dann $\mathfrak{y}'' - \mathfrak{e}'' = t_\varkappa(\mathfrak{x}'' - \mathfrak{o}'')$, so haben die damit definirten Systeme $\mathfrak{y}''$ die entsprechende Bedeutung für ${}^{\bullet}\mathfrak{P}_\varkappa(\mathfrak{e})$ wie jene Systeme $\mathfrak{x}''$ für $\mathfrak{P}_\varkappa(\mathfrak{o})$. Für ein solches System $\mathfrak{y}''$ bezeichne man mit ${}^{\bullet}\mathfrak{P}_\varkappa'(\mathfrak{e}', \mathfrak{y}'')$ jedesmal die Menge derjenigen Systeme $\mathfrak{x}'$, für welche $\mathfrak{x}'$, $\mathfrak{y}''$ ein Punkt aus ${}^{\bullet}\mathfrak{P}_\varkappa(\mathfrak{e})$ wird. Indem man den Satz \Go{\Here-57}{54.} \FR{54-2}{(2)} von der Mannigfaltigkeit $\mathfrak{X}$ auf $\mathfrak{X}'$ überträgt, findet man das Volumen von ${}^{\bullet}\mathfrak{P}_\varkappa'(\mathfrak{H}', \mathfrak{y}'')$ in $\mathfrak{X}'$ jedesmal gewiss $\geq t_\varkappa^{\mu_\varkappa} \Pi_\varkappa'(\mathfrak{x}'')$.

Andererseits gehören die Systeme $\mathfrak{y}''$ selbst zum Inneren von $\mathfrak{P}_\varkappa''$, und es mögen die übrigen Systeme $\mathfrak{x}''$, die \emph{nicht} zugleich Systeme $\mathfrak{y}''$ sind, mit $\mathfrak{z}''$ bezeichnet werden. Bei jedem Systeme $\mathfrak{y}''$ bilden $\mathfrak{P}_\varkappa'(\mathfrak{o}', \mathfrak{y}'')$ und ${}^{\bullet}\mathfrak{P}_\varkappa'(\mathfrak{e}', \mathfrak{y}'')$ einerseits, $\mathfrak{P}_\varkappa'(\mathfrak{G}', \mathfrak{y}'')$ und ${}^{\bullet}\mathfrak{P}_\varkappa'(\mathfrak{j}', \mathfrak{y}'')$ andererseits offenbar analoge Configurationen in $\mathfrak{X}'$, wie wir sie in \Go{\Here-sub-54-II}{54. II.} für die Körper $\mathfrak{P}(\mathfrak{o})$ und ${}^{\bullet}\mathfrak{P}(\mathfrak{o})$, $\mathfrak{P}(\mathfrak{G})$ und ${}^{\bullet}\mathfrak{P}(\mathfrak{j})$ in $\mathfrak{X}$ als Forderung stellten. Man setze $\vartheta_\varkappa = \frac{M_{\varkappa+1} - M_\varkappa}{M_\varkappa}$, falls letztere Grösse \Pg{231}$\leq 1$ ist, und sonst $\vartheta_\varkappa = 1$, dabei hat man in jedem Falle $\vartheta_\varkappa > 0$ und $\leq 1$, und geht nun immer $\mathfrak{Q}_\varkappa'(\mathfrak{o}', \mathfrak{y}'')$ aus $\mathfrak{P}_\varkappa'(\mathfrak{o}', \mathfrak{y}'')$ durch eine Dilatation in einem Verhältnisse $\geq 1 + \vartheta_\varkappa : 1$ hervor. Ueberträgt man jetzt auch die Sätze \Go{\Here-57}{54.} \FR{54-4}{(4)} und \Go{\Here-57}{54.} \FR{54-1}{(1)} von der Mannigfaltigkeit $\mathfrak{X}$ auf $\mathfrak{X}'$, so findet man noch unter Berücksichtigung des vorherigen Resultats:
\FA{55-4}\[X_\varkappa'(\mathfrak{y}'') \geq \Pi_\varkappa'(\mathfrak{y}'') + \vartheta_\varkappa^{\mu_\varkappa} t_\varkappa^{\mu_\varkappa} \Pi_\varkappa'(\mathfrak{x}''), \tag{4}\]
wobei immer $\mathfrak{x}''$ mit $\mathfrak{y}''$ durch $\mathfrak{y}'' - \mathfrak{e}'' = t_\varkappa(\mathfrak{x}'' - \mathfrak{o}'')$ verbunden zu denken ist; für ein jedes System $\mathfrak{z}''$ aber gilt (s. \Go{\Here-56}{53.} \FR{53-5}{(5)}) wenigstens
\FA{55-5}\[X_\varkappa'(\mathfrak{z}'') \geq \Pi_\varkappa'(\mathfrak{z}''). \tag{5}\]

Nun nehme man in $\mathfrak{X}''$ irgend ein Würfelnetz an, seine Kante heisse $t_\varkappa \delta$, und man wende \FR{55-4}{(4)} und \FR{55-5}{(5)} auf alle diejenigen Systeme $\mathfrak{y}''$ und $\mathfrak{z}''$ an, welche als Mittelpunkte von Würfeln dieses Netzes auftreten; alsdann bilden die Systeme $\mathfrak{x}''$, welche mit \emph{diesen} Systemen $\mathfrak{y}''$ in \FR{55-4}{(4)} verbunden sind, genau die sämmtlichen im Inneren von $\mathfrak{P}_\varkappa''$ gelegenen Mittelpunkte von Würfeln eines gewissen Netzes in $\mathfrak{X}''$ mit der \emph{Kante $\delta$}. Addirt man nun alle so gefundenen Ungleichungen \FR{55-4}{(4)} und \FR{55-5}{(5)}, multiplicirt das Ergebniss mit $(t_\varkappa \delta)^{n - \mu_\varkappa}$ und lässt $\delta$ nach Null abnehmen, so entsteht nach \Go{\Here-sub-52-II}{52. II.}:
\[X_\varkappa \geq \Pi_\varkappa + t_\varkappa^n \vartheta_\varkappa^{\mu_\varkappa} \Pi_\varkappa,\]
und daraus geht nach dem Resultate des Abschnitts I.:
\[\frac{Q_\varkappa}{P_\varkappa} \geq 1 + t_\varkappa^n \vartheta_\varkappa^{\mu_\varkappa} > 1\]
hervor.

Endlich betrachte man den Fall $\varkappa = \lambda$. Gilt die Beziehung $N_\lambda = M_\lambda$, so erfüllt $\mathfrak{P}_\lambda(\mathfrak{G})$ die Mannigfaltigkeit $\mathfrak{X}$ ganz, und hat man daher $P_\lambda = 1$ und somit auch $Q_\lambda = P_\lambda$. --- Ist aber $N_\lambda > M_\lambda$, so bestimme man irgend einen Punkt $\mathfrak{l}$, für den die kleinste Strahldistanz von $\mathfrak{G}$, also $\varphi_\lambda(\mathfrak{l})$, $= \frac{1}{2} N_\lambda$ wird. Man setze $\vartheta_\lambda = \frac{N_\lambda - M_\lambda}{M_\lambda}$, wenn letztere Grösse $\leq 1$ ist, und anderenfalls $\vartheta_\lambda = 1$; in jedem Falle wird dabei $\vartheta_\lambda > 0$ und $\leq 1$. Alsdann haben einerseits der Körper $S(\mathfrak{l}\mathfrak{x}) \leq \frac{\vartheta_\lambda}{2} M_\lambda$ und der Bereich $\mathfrak{P}_\lambda(\mathfrak{G})$ keinen inneren Punkt gemein, andererseits entsteht $\mathfrak{Q}_\lambda(\mathfrak{o})$ aus $\mathfrak{P}_\lambda(\mathfrak{o})$ durch eine Dilatation in einem Verhältnisse $\geq 1 + \vartheta_\lambda : 1$. Die Anwendung des Satzes in \Go{\Here-sub-54-II}{54. II.} (noch unter Berücksichtigung der dort am Schlusse gemachten Be\Pg{232}merkung) führt nunmehr zu $X_\lambda \geq \Pi_\lambda + \vartheta_\lambda^n \Pi_\lambda$, und daraus geht dann $\frac{Q_\lambda}{P_\lambda} \geq 1 + \vartheta_\lambda^n > 1$ hervor.

{\itshape Es hat sich somit für das Eintreten des Gleichheitszeichens in \FR{55-1}{(1)} als nothwendig und hinreichend ergeben, dass die $\lambda$ Gleichungen $N_1 = M_1, \ldots N_\lambda = M_\lambda$ bestehen. \textup{Die Weiterentwickelung dieser Bedingungen führt nun sogleich zu einfachen Endergebnissen.}\par}

\AtKey{\Here-sub-55-III}III. Man definire $\lambda$ Körper $\mathfrak{R}_1(\mathfrak{o}), \ldots \mathfrak{R}_\lambda(\mathfrak{o})$ in folgender Weise: Es bedeute zuvörderst $\mathfrak{R}_1(\mathfrak{o})$ den Körper $S(\mathfrak{o}\mathfrak{x}) \leq \frac{1}{2} M_1$; und aus $\mathfrak{R}_\varkappa(\mathfrak{o})$ für $\varkappa = 1, \ldots \lambda - 1$ werde jedesmal $\mathfrak{R}_{\varkappa+1}(\mathfrak{o})$ gewonnen, indem man jeden Punkt $\mathfrak{x}_\varkappa'$, $\mathfrak{x}_\varkappa''$ des ersteren Bereichs abändert in $\mathfrak{x}_\varkappa'$, $\mathfrak{y}_\varkappa''$ so, dass dabei $\mathfrak{y}_\varkappa'' - \mathfrak{o}_\varkappa'' = \frac{M_{\varkappa+1}}{M_\varkappa}(\mathfrak{x}_\varkappa'' - \mathfrak{o}_\varkappa'')$ genommen wird, also in derselben Weise, wie aus $\mathfrak{Q}_\varkappa(\mathfrak{o})$ der Körper $\mathfrak{P}_{\varkappa+1}(\mathfrak{o})$ abzuleiten sein würde. Am Ende wird dann $\mathfrak{R}_\lambda(\mathfrak{o})$ einfach diesen Charakter tragen: Während $x_1, \ldotp \quad x_n$ im Körper $S(\mathfrak{o}\mathfrak{x}) \leq 1$ verläuft, wird vom Punkte mit den Coordinaten $\frac{S_1}{2} x_1, \ldots \frac{S_n}{2} x_n$ der Bereich $\mathfrak{R}_\lambda(\mathfrak{o})$ beschrieben.

Nun ist zuerst $\mathfrak{R}_1(\mathfrak{o})$ identisch mit $\mathfrak{P}_1(\mathfrak{o})$, also $\mathfrak{R}_1(\mathfrak{G}_1', \mathfrak{o}_1'')$ mit $\mathfrak{P}_1(\mathfrak{G}_1', \mathfrak{o}_1'')$, und dabei sind die einzelnen Körper $\mathfrak{R}_1(\mathfrak{g}_1', \mathfrak{o}_1'')$ in ihren inneren Punkten durchweg verschieden. Gilt jetzt $N_1 = M_1$, so erfüllt, nach den Wahrnehmungen in \Go{\Here-sub-55-II}{II}., $\mathfrak{P}_1(\mathfrak{G}_1', \mathfrak{o}_1'')$ den ganzen Bereich $\mathfrak{X}_1'$, $\mathfrak{P}_1''$ und deckt sich $\mathfrak{Q}_1(\mathfrak{G}_1', \mathfrak{o}_1'')$ mit $\mathfrak{P}_1(\mathfrak{G}_1', \mathfrak{o}_1'')$, d. i. $\mathfrak{R}_1(\mathfrak{G}_1', \mathfrak{o}_1'')$, und hierdurch weiter $\mathfrak{P}_2(\mathfrak{G}_1', \mathfrak{o}_1'')$ mit $\mathfrak{R}_2(\mathfrak{G}_1', \mathfrak{o}_1'')$, $\mathfrak{P}_2(\mathfrak{G}_2', \mathfrak{o}_2'')$ mit $\mathfrak{R}_2(\mathfrak{G}_2', \mathfrak{o}_2'')$, und dabei sind, wie aus der Entstehung dieses letzten Bereichs hier einleuchtet, die einzelnen Körper $\mathfrak{R}_2(\mathfrak{g}_2', \mathfrak{o}_2'')$ in ihren inneren Punkten durchweg verschieden. Nimmt man die Beziehung $N_2 = M_2$ an, so erfüllt nach dem Obigen $\mathfrak{P}_2(\mathfrak{G}_2', \mathfrak{o}_2'')$ den ganzen Bereich $\mathfrak{X}_2'$, $\mathfrak{P}_2''$ und deckt sich $\mathfrak{Q}_2(\mathfrak{G}_2', \mathfrak{o}_2'')$ mit $\mathfrak{P}_2(\mathfrak{G}_2', \mathfrak{o}_2'')$; hat man dazu noch $N_1 = M_1$, so wird sich also $\mathfrak{Q}_2(\mathfrak{G}_2', \mathfrak{o}_2'')$ auch mit $\mathfrak{R}_2(\mathfrak{G}_2', \mathfrak{o}_2'')$ decken, dadurch dann weiter $\mathfrak{P}_3(\mathfrak{G}_2', \mathfrak{o}_2'')$ mit $\mathfrak{R}_3(\mathfrak{G}_2', \mathfrak{o}_2'')$ u. s. f. Durch die gehörige Fortsetzung dieser Schlüsse gelangt man endlich zur Einsicht, \emph{dass, wenn sämmtliche $\lambda$ Gleichungen}
\[N_1 = M_1, \ldots N_\lambda = M_\lambda\]
\emph{statthaben, jedenfalls $\mathfrak{R}_\lambda(\mathfrak{o})$ ein Restbereich in $\mathfrak{X}$ sein wird}, freilich noch von specieller Art, die nun genauer ergründet werden soll.

\Pg{233}Es sei zu dem Zwecke $\varkappa$ eine nach Belieben herausgegriffene der Zahlen $1, \ldots \lambda - 1$; es wird nur noch von der zu diesem Werthe $\varkappa$ gehörenden Zerlegung $\mathfrak{x} = \mathfrak{x}', \mathfrak{x}''$ die Rede sein, und man schreibe zur Abkürzung $\mu_\varkappa = m$. Es bedeute $\mathfrak{K}$ den Körper $S(\mathfrak{o}\mathfrak{x}) \leq 1$, $J$ sein Volumen, $\mathfrak{K}''$ die Menge der Systeme $\mathfrak{x}''$ im Körper $\mathfrak{K}$, endlich $J''$ das Volumen von $\mathfrak{K}''$ in $\mathfrak{X}''$. Die in $\mathfrak{R}_\varkappa(\mathfrak{o})$ auftretenden Systeme $\mathfrak{x}''$, deren Inbegriff der Bereich $\mathfrak{P}_\varkappa''$ ist, erhält man aus der Formel
\[\mathfrak{x}'' - \mathfrak{o}'' = \frac{1}{2} M_\varkappa(\mathfrak{c}'' - \mathfrak{o}''),\]
während $\mathfrak{c}''$ sich in $\mathfrak{K}''$ bewegt; man verstehe für ein System $\mathfrak{c}''$ aus $\mathfrak{K}''$ unter $\mathfrak{K}'(\mathfrak{c}'')$ die Menge derjenigen Systeme $\mathfrak{x}'$, bei welchen $\mathfrak{x}', \mathfrak{c}''$ als ein Punkt aus $\mathfrak{K}$ erscheint, unter $J'(\mathfrak{c}'')$ das Volumen von $\mathfrak{K}'(\mathfrak{c}'')$ in $\mathfrak{X}'$, und noch für das zu $\mathfrak{c}''$ hier gehörige System $\mathfrak{x}''$ unter $\mathfrak{R}_\varkappa'(\mathfrak{o}', \mathfrak{x}'')$ die Menge derjenigen Systeme $\mathfrak{x}'$, bei welchen $\mathfrak{x}', \mathfrak{x}''$ sich als ein Punkt aus $\mathfrak{R}_\varkappa(\mathfrak{o})$ erweist; das Volumen von $\mathfrak{R}_\varkappa'(\mathfrak{o}', \mathfrak{x}'')$ in $\mathfrak{X}'$ wird dann jedesmal durch $\frac{1}{2^m} M_1^{\nu_1} \ldots M_\varkappa^{\nu_\varkappa} J'(\mathfrak{c}'')$ dargestellt sein.

Nun setze man zuvörderst die Gleichungen
\FA{55-6}\[N_1 = M_1, \ldots N_\varkappa = M_\varkappa \tag{6}\]
voraus. Die Folge dieser $\varkappa$ Gleichungen ist nach dem oben Dargelegten, dass die einzelnen Körper $\mathfrak{R}_\varkappa(\mathfrak{g}', \mathfrak{o}'')$ unter einander in ihren inneren Punkten durchweg verschieden sind und insgesammt den ganzen Bereich $\mathfrak{X}', \mathfrak{P}_\varkappa''$ ausfüllen. Diese Umstände wieder sind genau gleichbedeutend damit, dass für jedes System $\mathfrak{x}''$ im Inneren von $\mathfrak{P}_\varkappa''$ die Menge $\mathfrak{R}_\varkappa'(\mathfrak{o}', \mathfrak{x}'')$ sich als ein Restbereich in $\mathfrak{X}'$ darstellt. Nun kommt einem Restbereiche in den ihm zugehörenden Variabeln immer ein Volumen $= 1$ zu. Also findet man einerseits $J'(\mathfrak{c}'')$ constant $= J'(\mathfrak{o}'')$ im \emph{Inneren} von $\mathfrak{K}''$ und damit nach \Go{\Here-sub-52-III}{52. III.} überhaupt constant im \emph{ganzen} Bereiche $\mathfrak{K}''$, und hat man andererseits
\FA{55-7}\[M_1^{\nu_1} \ldots M_\varkappa^{\nu_\varkappa} J'(\mathfrak{o}'') = 2^m. \tag{7}\]

Das Wesen der ersteren Bedingung ist in \Go{\Here-sub-52-IV}{52. IV.} vollkommen klargestellt; freilich ist für den dort bei \FR{55-7}{(7)} herangezogenen Hülfssatz noch der Beweis nachzutragen, was in den zwei nächsten Abschnitten geschehen wird. Wenn $J'(\mathfrak{c}'')$ in $\mathfrak{K}''$ constant ist, so giebt es nach den dortigen Ausführungen immer eine bestimmte Substitution
\[\begin{array}{ccccccccc} x_1 & = & y_1 & + & a_1^{(m+1)} x_{m+1} & + & \cdots & + & a_1^{(n)} x_n, \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ x_m & = & y_m & + & a_m^{(m+1)} x_{m+1} & + & \cdots & + & a_m^{(n)} x_n \end{array}\]
mit \emph{der} Wirkung, dass in $\mathfrak{K}$ die Variabeln $y_1, \ldots y_m$ und $x_{m+1}, \ldots x_n$ \Pg{234}vollkommen unabhängig von einander verlaufen, nämlich, dass dann $\mathfrak{K}$ hervorgeht, indem man für $x_{m+1}, \ldots x_n$ alle Systeme $\mathfrak{x}''$ aus $\mathfrak{K}''$ und bei jedem einzigen dieser Systeme $x_{m+1}, \ldots x_n$ immer für $y_1, \ldots y_m$ alle Systeme $\mathfrak{x}'$ aus $\mathfrak{K}'(\mathfrak{o}'')$ nimmt. Die Constanz von $J'(\mathfrak{c}'')$ führt noch zur Gleichung $J = J'(\mathfrak{o}'') J''$.

Die Beziehung \FR{55-7}{(7)} sodann besagt offenbar nichts Anderes, als dass $\mathfrak{K}'(\mathfrak{o}'')$ ein \emph{extremer Aichkörper in} $\mathfrak{X}'$ ist. Man bemerke auch noch, dass dieser Körper hier \emph{für die Coordinaten $x_1, \ldots x_m$ eingerichtet} erscheint.

Die Gleichungen \FR{55-6}{(6)} bringen noch weitere Umstände mit sich. Wie schon in \Go{\Here-sub-55-II}{II}. bemerkt wurde, gilt beständig $S''(\mathfrak{o}'', \mathfrak{x}'') \leq \varphi_\varkappa(\mathfrak{x})$. Nun kommt hier der Bereich $\mathfrak{X}', \mathfrak{P}_\varkappa''$, d. i. $S''(\mathfrak{o}'', \mathfrak{x}'') \leq \frac{1}{2} M_\varkappa$, hinaus auf den durch $\mathfrak{P}_\varkappa(\mathfrak{G}', \mathfrak{o}'')$ angezeigten Bereich. Wenn für einen Punkt $\mathfrak{u}$ die Gleichung $S''(\mathfrak{o}''\mathfrak{u}'') = \frac{1}{2} M_\varkappa$ gilt, wird man daher stets auch $\varphi_\varkappa(\mathfrak{u}) = \frac{1}{2} M_\varkappa$ haben. Andererseits sei $\mathfrak{x}$ irgend ein Punkt ausserhalb $\mathfrak{P}_\varkappa(\mathfrak{G}', \mathfrak{o}'')$, so gilt für ihn hier nicht bloss $\varphi_\varkappa(\mathfrak{x}) > \frac{1}{2} M_\varkappa$, sondern auch jedesmal $S''(\mathfrak{o}'', \mathfrak{x}'') > \frac{1}{2} M_\varkappa$; alsdann hat man auf der Strecke $\mathfrak{o}''\mathfrak{x}''$ in $\mathfrak{X}''$ immer ein bestimmtes System $\mathfrak{u}''$, wofür $S''(\mathfrak{o}''\mathfrak{u}'') = \frac{1}{2} M_\varkappa$, $S''(\mathfrak{u}''\mathfrak{x}'') = S''(\mathfrak{o}''\mathfrak{x}'') - \frac{1}{2} M_\varkappa$ ist, und kann man dazu einen Punkt $\mathfrak{u}$, in $\mathfrak{X}', \mathfrak{u}''$ gelegen, annehmen derart, dass für ihn $S(\mathfrak{u}\mathfrak{x}) = S''(\mathfrak{u}''\mathfrak{x}'')$ ausfällt; nun wird nach dem zuvor Bemerkten $\varphi_\varkappa(\mathfrak{u}) = \frac{1}{2} M_\varkappa$ sein, und entnimmt man hieraus und aus $\varphi_\varkappa(\mathfrak{x}) \leq \varphi_\varkappa(\mathfrak{u}) + S(\mathfrak{u}\mathfrak{x})$ noch $\varphi_\varkappa(\mathfrak{x}) \leq S''(\mathfrak{o}''\mathfrak{x}'')$. Also wird jetzt ausserhalb des Bereichs $\mathfrak{P}_\varkappa(\mathfrak{G}', \mathfrak{o}'')$, d. i. wenn $\varphi_\varkappa(\mathfrak{x}) > \frac{1}{2} M_\varkappa$ erscheint, stets $\varphi_\varkappa(\mathfrak{x}) = S''(\mathfrak{o}''\mathfrak{x}'')$ gelten.

Man schreibe wie in \Go{\Here-50}{47.}
\[M_1 = S_1 = \cdots = S_{\mu_1}, \ldots M_\lambda = S_{\mu_{\lambda-1}+1} = \cdots = S_{\mu_\lambda},\]
und es sei $\mathfrak{p}_1, \ldots \mathfrak{p}_n$ ein System von $n$ Gitterpunkten in $n$ unabhängigen Richtungen von $\mathfrak{o}$ aus mit den Strahldistanzen
\[S(\mathfrak{o}\mathfrak{p}_1) = S_1, \ldots S(\mathfrak{o}\mathfrak{p}_n) = S_n.\]
Dann bedeutet, wie aus \Go{\Here-50}{47.} einleuchtet, $\mathfrak{X}', \mathfrak{o}''$ hier eben die durch $\mathfrak{o}, \mathfrak{p}_1, \ldots \mathfrak{p}_m$ gelegte Mannigfaltigkeit, und können nach einander die Werthe $\varphi_\varkappa(\mathfrak{p}_{m+1}), \ldots \varphi_\varkappa(\mathfrak{p}_n)$ auch nicht kleiner als beziehlich
\[S(\mathfrak{o}\mathfrak{p}_{m+1}), \ldots S(\mathfrak{o}\mathfrak{p}_n)\]
\Pg{235}ausfallen, und sie werden also einfach mit den letzteren Grössen übereinstimmen; daraus schliesst man jetzt
\[S''(\mathfrak{o}''\mathfrak{p}''_{m+1}) = S_{m+1}, \ldots S''(\mathfrak{o}''\mathfrak{p}_n'') = S_n.\]
Dabei erweisen sich $\mathfrak{p}''_{m+1}, \ldots \mathfrak{p}_n''$ in $\mathfrak{X}''$ als solche $n - m$ Systeme aus dem Gitter $\mathfrak{G}''$, die in $n - m$ unabhängigen Richtungen von $\mathfrak{o}''$ aus liegen. Sind andererseits $\mathfrak{q}''_{m+1}, \ldots \mathfrak{q}_n''$ irgend welche $n - m$ Systeme dieser Art aus $\mathfrak{G}''$, so kann man dazu stets in den Mannigfaltigkeiten $\mathfrak{X}', \mathfrak{q}''_{m+1}, \ldots \mathfrak{X}', \mathfrak{q}_n''$ solche Gitterpunkte $\mathfrak{q}_{m+1}, \ldots \mathfrak{q}_n$ wählen, für welche die Strahldistanzen $\varphi_\varkappa(\mathfrak{q}_{m+1}), \ldots \varphi_\varkappa(\mathfrak{q}_n)$ eben durch $S(\mathfrak{o}\mathfrak{q}_{m+1}), \ldots S(\mathfrak{o}\mathfrak{q}_n)$ geliefert werden; da nun dabei $\mathfrak{p}_1, \ldots \mathfrak{p}_m, \mathfrak{q}_{m+1}, \ldots \mathfrak{q}_n$ gewiss sich in $n$ unabhängigen Richtungen von $\mathfrak{o}$ aus befinden, so stellen sich dadurch immer $S''(\mathfrak{o}''\mathfrak{q}''_{m+1}), \ldots S''(\mathfrak{o}''\mathfrak{q}_n'')$, der Grösse nach geordnet, $\geq S_{m+1}, \ldots \geq S_n$ heraus. Danach findet man nun für die Strahldistanzen $S''(\mathfrak{a}''\mathfrak{b}'')$ in $\mathfrak{X}''$ als \emph{das kleinste System von unabhängig gerichteten Strahldistanzen im Gitter} $\mathfrak{G}''$ eben die Grössen $S_{m+1}, \ldots S_n$. Man bemerkt auch noch, dass der Körper $S''(\mathfrak{o}''\mathfrak{x}'') \leq 1$, d. i. $\mathfrak{K}''$, hier \emph{für die Coordinaten $x_{m+1}, \ldots x_n$ eingerichtet} erscheint.

Durch die Gleichungen \FR{55-7}{(7)} und $J = J'(\mathfrak{o}'')J''$ kommt die Ungleichung \FR{55-1}{(1)} auf
\[M_{\varkappa+1}^{\nu_{\varkappa+1}} \ldots M_\lambda^{\nu_\lambda} J'' < 2^{n-m}\Sic{87}\]
hinaus, und erweist sich nach der eben gewonnenen Auslegung von $M_{\varkappa+1}, \ldots M_\lambda$ nun für das Eintreten des Gleichheitszeichens in \FR{55-1}{(1)} noch genau als erforderlich, dass $\mathfrak{K}''$ ein \emph{extremer Aichkörper in} $\mathfrak{X}''$ sei. Indem aber bei den Körpern $\mathfrak{K}'(\mathfrak{o}'')$ und $\mathfrak{K}''$ an Stelle der Zahl $\lambda$ die kleineren Zahlen $\varkappa$ und $\lambda - \varkappa$ treten, kann man mit Rücksicht auf die am Eingange dieses ganzen Abschnitts dargelegte Natur des Falles $\lambda = 1$ sogleich folgendes Theorem hinstellen:

{\itshape Man nehme irgend welche positive Zahlen $\nu_1, \ldots \nu_\lambda$ mit der Summe $n$ an und setze $\mu_0 = 0, \mu_1 = \nu_1, \ldots \mu_\lambda = \nu_1 + \cdots + \nu_\lambda = n$; man führe sodann irgend eine Substitution
\FA{55-8}\[\begin{gathered} x_h = \frac{2y_h}{M_\varkappa} + a_h^{(\mu_\varkappa+1)} y_{\mu_\varkappa+1} + \cdots + a_h^{(n)} y_n \\ (h = \mu_{\varkappa-1} + 1, \ldots \mu_\varkappa;\ \varkappa = 1, \ldots \lambda - 1), \\ x_h = \frac{2y_h}{M_\lambda} \qquad (h = \mu_{\lambda-1} + 1, \ldots \mu_\lambda) \end{gathered} \tag{8}\]
ein, wobei $0 < M_1 < \cdots < M_\lambda$ sei, im Uebrigen aber die Grössen $M_\varkappa$ und $a_h^{(k)}$ beliebig gewählt sein dürfen, und lasse für $\varkappa = 1, \ldots \lambda$ \Pg{236}immer $y_{\mu_{\varkappa-1}+1}, \ldots y_{\mu_\varkappa}$ irgend einen beliebig festgesetzten Restbereich $\mathfrak{R}^{(\varkappa)}$ in der Mannigfaltigkeit dieser Variabeln beschreiben. Dadurch entsteht in $x_1, \ldots x_n$ jedesmal ein extremer Aichkörper $\mathfrak{K}$, der zugleich für die speciellen Variabeln $x_1, \ldots x_n$ eingerichtet erscheint; und jeder extreme und zugleich für $x_1, \ldots x_n$ eingerichtete Aichkörper kann in dieser Weise, und immer nur durch eine Annahme über $\lambda$ und die $\nu_\varkappa, M_\varkappa, a_h^{(k)}, \mathfrak{R}^{(\varkappa)}$, erhalten werden.\par}

Durch dieses Theorem ist die Bestimmung sämmtlicher \emph{extremen Aichkörper} zurückgeführt auf die Bestimmung der \emph{Restbereiche} in den Mannigfaltigkeiten von $n$ und von weniger Variabeln.

Der hier mit $\mathfrak{R}^{(\varkappa)}$ bezeichnete Restbereich besitzt in seiner Mannigfaltigkeit, die eine solche von $\nu_\varkappa$ Variabeln vorstellt, gewiss \emph{nicht mehr} als $2^{\nu_\varkappa+1} - 2$ wesentliche Stützebenen (vgl. \Go{\Here-sub-34-II}{34. II.}). Indem man nun in die Gleichungen dieser Ebenen die Variabeln $x_1, \ldots x_n$ durch \FR{55-8}{(8)} einführt und nach einander jeden Werth $\varkappa = 1, \ldots \lambda$ heranzieht, bekommt man genau \emph{die sämmtlichen wesentlichen Stützebenen} des extremen Aichkörpers $\mathfrak{K}$, und deren Anzahl erweist sich so $\leq (2^{\nu_1+1} - 2) + \cdots + (2^{\nu_\lambda+1} - 2)$; letzteres Aggregat ist noch für ein $\lambda > 1$ stets $< 2^{n+1} - 2$. Des Weiteren bemerkt man, dass, wenn $\lambda > 1$ ist, nothwendig in gewissen der hier bezeichneten Ebenen \emph{rationale} Richtungen auftreten, indem die Gleichungen der Ebenen nicht alle Variabeln $x_1, \ldots x_n$ wirklich enthalten.

Andererseits besitzt ein Bereich $\mathfrak{R}^{(\varkappa)}$ doch \emph{mindestens} $2\nu_\varkappa$ Stützebenen. Soll nun der Körper $\mathfrak{K}$ insbesondere ein \emph{Parallelepipedum} werden, also selber \emph{nur} $2n$ wesentliche Stützebenen haben, so muss dann jeder Bereich $\mathfrak{R}^{(\varkappa)}$ für sich ein Parallelepipedum sein. --- Beachtet man für die Fälle $\lambda > 1$ die hier unmittelbar zuvor gemachte Bemerkung und für $\lambda = 1$ die Ausführung in \Go{\Here-sub-41-II}{41. II.}, so erkennt man namentlich: \emph{Ein Parallelepipedum, auf dessen Begrenzung keine rationalen Richtungen vorkommen, kann niemals einen extremen Aichkörper abgeben.}

\setcounter{footnote}{0}\PaperStart{59}{56. Eine Hülfsbetrachtung über Ovale}
\SecTitle{56.}{Eine Hülfsbetrachtung über \Example{63}Ovale.}

Es kamen vorhin die bei \Go{\Here-55}{52.} \FR{52-7}{(7)} ausgesprochenen, aber dort ohne Beweis gelassenen Hülfssätze zur Verwendung, und bedarf es zur vollständigen Sicherstellung der letzten Ergebnisse nunmehr der Begründung jener Hülfssätze. Wir beginnen mit einer genaueren Betrachtung der bezüglichen im Falle $n = 2$ obwaltenden Umstände.

\AtKey{\Here-sub-56-I}\Pg{237}I. Zunächst sei im Hinblick auf das Spätere an den Beweis einer bekannten Eigenschaft der stetigen Functionen erinnert. Es sei $y(x)$ in einem Intervalle $a_0 \leq x \leq a_1$ durchweg eine stetige Function von $x$, und es sei $y(a_0) = b_0$, $y(a_1) = b_1$ und $b_0 < b_1$. Nun bedeute $b$ irgend einen gegebenen Werth $\geq b_0$ und $\leq b_1$, und es sei $a$ sodann die \emph{grösste untere} Grenze (s. \Go{\Here-23}{20.}) aller derjenigen Werthe $x$ im Intervalle $a_0 \leq x \leq a_1$, bei welchen man $y(x) - b > 0$ hat. Es kann alsdann nicht $y(a) - b > 0$ gerathen, denn dazu müsste doch jedenfalls $a > a_0$ sein, und würde sich durch die Stetigkeit von $y(x)$ an der Stelle $x = a$ nach den \emph{kleineren} Werthen $x$ hin ein Widerspruch gegen den Begriff einer unteren Grenze herausstellen. Es kann auch nicht $y(a) - b < 0$ ausfallen, denn dazu müsste doch $a < a_1$ sein, und würde durch die Stetigkeit von $y(x)$ an der Stelle $x = a$ nach den \emph{grösseren} Werthen $x$ hin ein Widerspruch gegen die Natur einer \emph{grössten} unteren Grenze zu Tage treten. Also gilt dann nothwendig $y(a) = b$.

Wenn $y(x)$ im Intervalle $a_0 \leq x \leq a_1$ insbesondere eine mit $x$ beständig wachsende Function vorstellt, kann es zu jedem Werthe $y$, der $\geq b_0$ und $\leq b_1$ ist, auch nur \emph{einen} Werth $x$ geben, für den $y(x) = y$ wird. Dieser Werth werde dann durch $x(y)$ bezeichnet; er stellt natürlich umgekehrt eine mit $y$ beständig wachsende Function im Intervalle $b_0 \leq y \leq b_1$ vor, und man erkennt auch diese Function wieder als eine \emph{stetige}; denn einer beliebig gegebenen Aenderung der Variabeln $x$ von einem Werthe $a$ an entspricht jedesmal eine bestimmte Aenderung der Function $y(x)$ von $y(a) = b$ an in gleichem Sinne, und dann gehört zu jeder kleineren Aenderung der Variabeln $y$ von $b$ an in diesem Sinne gewiss immer eine kleinere Aenderung von $x(y)$ als jene vorgegebene.

\AtKey{\Here-sub-56-II}II. Es sind in diesem Buche für gewisse Begriffe in Bezug auf Mannigfaltigkeiten von $n$ Variabeln die Benennungen „nirgends concaver Körper“ und „Volumen“ eingeführt worden; diese Ausdrücke sind gewählt, damit man sich im Falle eines allgemeinen $n$ stets die im Falle $n = 3$ mögliche geometrische Versinnlichung jener Begriffe gegenwärtig halte; sie passen jedoch nicht, wenn ausdrücklich von $n = 2$ die Rede ist, und es mögen deshalb für diesen Fall, auf den jetzt speciell eingegangen wird, an ihrer Statt die Worte \emph{Oval}\footnote{Zahlreiche sehr interessante Eigenschaften der nirgends concaven Gebilde in zwei und drei Dimensionen hat Herr Brunn aufgedeckt in den Abhandlungen: \emph{Ueber Ovale und Eiflächen}, Inaugural-Dissertation, München 1887; \emph{Ueber} \emph{Curven ohne Wendepunkte}, Habilitationsschrift, München 1889; \emph{Referat über eine Arbeit: Exacte Grundlagen für eine Theorie der Ovale}, Sitzungsber. d. math.-physik. Classe der bayer. Akad. d. Wiss. 1894. Bd. XXIV. S. 93--111. (S. auch unten den Schluss von \Go{\Here-60}{57.}).} und \emph{Inhalt} gebraucht werden.

\Pg{238}Man denke sich nunmehr eine Mannigfaltigkeit von zwei Variabeln $x$, $y$. Ein \emph{Oval} in $x$, $y$ ist dann (gemäss \Go{\Here-55}{52.}) zu definiren als eine solche Menge von Punkten $x$, $y$, die 1\textsuperscript{0} mit einer geraden Linie regelmässig sei es keinen Punkt, sei es einen Punkt, sei es eine Strecke von Punkten gemein hat, und die 2\textsuperscript{0} nicht selbst bloss eine Strecke oder gar einen einzelnen Punkt vorstellt. Die Eigenschaft 1\textsuperscript{0} für eine Punktmenge ist nach \Go{\Here-55}{52.} mit der Gesammtheit der folgenden Umstände gleichbedeutend: 3\textsuperscript{0} dass, sowie zwei Punkte zur Menge gehören, auch jeder Punkt der dieselben verbindenden Strecke zu ihr gehört, 4\textsuperscript{0} dass die Menge eine abgeschlossene ist, und endlich 5\textsuperscript{0} dass für die Werthe der Coordinaten $x$, $y$ in ihr sowohl untere wie obere Grenzen bestehen.

Es sei $\mathfrak{A}$ ein solches Oval in $x$, $y$ und $J(\mathfrak{A})$ sein Inhalt in $x$, $y$. Sodann seien $\xi$ und $v$ zwei lineare Formen in $x$, $y$ mit einer Determinante $= 1$. Infolge von 4\textsuperscript{0} und 5\textsuperscript{0} besitzt $\xi$ in $\mathfrak{A}$ ein bestimmtes \emph{Minimum} $\alpha_0$ und ein bestimmtes \emph{Maximum} $\alpha_1$. Es besitzt weiter $v$ auf der Geraden $\xi = \alpha_0$ in $\mathfrak{A}$ ein bestimmtes \emph{Maximum}, das $\Phi(\alpha_0)$ heisse, und auf der Geraden $\xi = \alpha_1$ in $\mathfrak{A}$ ein bestimmtes \emph{Maximum}, das $\Phi(\alpha_1)$ heisse. Die Punkte der Strecke von $\xi = \alpha_0$, $v = \Phi(\alpha_0)$ nach $\xi = \alpha_1$, $v = \Phi(\alpha_1)$ sind dann durch
\FA{56-1}\[\xi = \gamma = (1 - \tau)\alpha_0 + \tau\alpha_1, \quad v = F(\gamma) = (1 - \tau)\Phi(\alpha_0) + \tau\Phi(\alpha_1) \tag{1}\]
für die Werthe $\tau \geq 0$ und $\leq 1$ dargestellt. Nunmehr hat man überhaupt auf jeder Geraden $\xi = \gamma$, bei welcher der Parameter $\gamma \geq \alpha_0$ und $\leq \alpha_1$ ist, in $\mathfrak{A}$ immer ein bestimmtes \emph{Maximum} von $v$, das jedesmal mit $\Phi(\gamma)$ bezeichnet werde. Natürlich muss dabei stets
\FA{56-2}\[\Phi(\gamma) \geq F(\gamma) \tag{2}\]
gelten. Insbesondere entnimmt man hieraus, dass das Minimum unter den zwei Werthen $\Phi(\alpha_0)$, $\Phi(\alpha_1)$ eine \emph{untere} Grenze für sämmtliche Werthe $\Phi(\gamma)$ bildet.

Die Menge der durch $\alpha_0 \leq \xi \leq \alpha_1$, $v = \Phi(\xi)$ definirten Punkte heisse das \emph{$\xi$-\Example{95}Profil} von $\mathfrak{A}$; diese Menge hängt offenbar von der Form $v$ \emph{nicht} ab. Hat man $\alpha_0 \leq \gamma_0 < \gamma < \gamma_1 \leq \alpha_1$, so muss, indem die Strecke von $\xi = \gamma_0$, $v = \Phi(\gamma_0)$ nach $\xi = \gamma_1$, $v = \Phi(\gamma_1)$ ganz zu $\mathfrak{A}$ gehört, nach der Bedeutung von $\Phi(\gamma)$ jedesmal
\FA{56-3}\[\Phi(\gamma) \geq \frac{\gamma_1 - \gamma}{\gamma_1 - \gamma_0} \Phi(\gamma_0) + \frac{\gamma - \gamma_0}{\gamma_1 - \gamma_0} \Phi(\gamma_1) \tag{3}\]
sein. Die Beziehung \FR{56-2}{(2)} ist hierunter als besonderer Fall enthalten. \Pg{239}Es fragt sich jetzt, inwieweit dieses Gesetz \FR{56-3}{(3)} das Wesen der Function $\Phi(\xi)$ bereits erschöpft. Bezeichnet man für einen Augenblick einen Quotienten $\frac{\Phi(\xi_1) - \Phi(\xi_0)}{\xi_1 - \xi_0}$ allgemein durch $(\xi_0, \xi_1)$, wobei stets $\xi_0 < \xi_1$ genommen werde, so kann die Ungleichung \FR{56-3}{(3)} auf die beiden Formen $(\gamma_0, \gamma) \geq (\gamma_0, \gamma_1)$ und $(\gamma_0, \gamma_1) \geq (\gamma, \gamma_1)$ gebracht werden, die mit ihr vollkommen gleichbedeutend sind. Man ersieht daraus, dass die Function $(\xi_0, \xi_1)$, sowohl wenn das eine wie wenn das andere Argument \emph{grösser} wird, \emph{niemals zunimmt}. Insbesondere ist so \FR{56-2}{(2)} gleichbedeutend mit $(\alpha_0, \gamma) \geq (\alpha_0, \alpha_1)$ und $(\alpha_0, \alpha_1) \geq (\gamma, \alpha_1)$.

Nun denke man sich $\alpha_0 < \xi_0 < \gamma < \xi_1 < \alpha_1$, so gilt
\[(\alpha_0, \gamma) \geq (\alpha_0, \xi_1), \quad (\xi_0, \alpha_1) \geq (\gamma, \alpha_1).\]
Daraus geht hervor, dass, sowie auch nur von \emph{einem} Werthe $\gamma > \alpha_0$ und $< \alpha_1$ feststeht, dass für ihn in \FR{56-2}{(2)} das Zeichen $=$ gilt, nothwendig im \emph{ganzen} Intervalle $\alpha_0 \leq \xi \leq \alpha_1$ sich $\Phi(\xi) = F(\xi)$ herausstellt. Weiter erschliesst man aus jenen Beziehungen eine \emph{obere} Grenze für die sämmtlichen Werthe von $\Phi(\xi)$. Aus
\[(\alpha_0, \gamma) \geq (\xi_0, \gamma) \geq (\gamma, \alpha_1) \quad \text{und} \quad (\alpha_0, \gamma) \geq (\gamma, \xi_1) \geq (\gamma, \alpha_1)\]
entnimmt man sodann die Stetigkeit von $\Phi(\xi)$ an der Stelle $\xi = \gamma$, welche eine völlig beliebige im \emph{Inneren} von $\alpha_0 \leq \xi \leq \alpha_1$ vorstellt. Endlich leuchtet ein, dass, wenn man $(\xi_0, \xi_1) > 0$, also $\Phi(\xi_0) < \Phi(\xi_1)$ hat, die Function $\Phi(\xi)$ im Bereiche $\alpha_0 < \xi \leq \xi_0$ von der zweiten zur ersten Grenze hin und, wofern $(\xi_0, \xi_1) < 0$, also $\Phi(\xi_0) > \Phi(\xi_1)$ ist, $\Phi(\xi)$ im Bereiche $\xi_1 \leq \xi < \alpha_1$ von der ersten zur zweiten Grenze hin beständig abnimmt. Danach erscheint im Bereiche $\alpha_0 < \xi < \alpha_1$ nun $\Phi(\xi)$ entweder als eine niemals abnehmende oder als eine niemals zunehmende Function, oder aber drittens: man kann darin zwei Argumente $\gamma_0$, $\gamma_1$ finden so, dass $\Phi(\xi)$ sowohl in $\gamma_0 \geq \xi > \alpha_0$ wie in $\gamma_1 \leq \xi < \alpha_1$ von der ersten zur zweiten Grenze beständig abnimmt. Da sich nun bereits eine untere wie eine obere Grenze für die Werthe von $\Phi(\xi)$ ergeben haben, ist in jedem dieser Fälle klar, dass bei Annäherung des Arguments $\xi$ im Bereiche $\alpha_0 < \xi < \alpha_1$ an die eine oder die andere Grenze jedesmal $\Phi(\xi)$ nach einer bestimmten Grösse convergirt, die mit $\Phi(\alpha_0 + 0)$, beziehlich $\Phi(\alpha_1 - 0)$ bezeichnet werden möge. Aus \FR{56-2}{(2)} folgt sodann $\Phi(\alpha_0 + 0) \geq \Phi(\alpha_0)$, $\Phi(\alpha_1 - 0) \geq \Phi(\alpha_1)$.

Zieht man von Neuem die Eigenschaft 4\textsuperscript{0} heran, dass ein Oval immer eine abgeschlossene Punktmenge vorstellt, so müssen jetzt auch die Punkte $\xi = \alpha_0$, $v = \Phi(\alpha_0 + 0)$ und $\xi = \alpha_1$, $v = \Phi(\alpha_1 - 0)$ zu $\mathfrak{A}$ gehören, und kann daher nach der Bedeutung von $\Phi(\alpha_0)$ und $\Phi(\alpha_1)$ nur $\Phi(\alpha_0 + 0) = \Phi(\alpha_0)$, $\Phi(\alpha_1 - 0) = \Phi(\alpha_1)$ sein. Damit erweist \Pg{240}sich die Function $\Phi(\xi)$ im Intervalle $\alpha_0 \leq \xi \leq \alpha_1$ auch an den \emph{Grenzen} als stetig und ist also durchweg darin stetig.

Andererseits leuchtet ein: Hat man irgend eine Function $\Phi(\xi)$ in einem Intervalle $\alpha_0 \leq \xi \leq \alpha_1$ definirt, welche für je drei Werthe $\gamma_0$, $\gamma$, $\gamma_1$ darin, wobei $\gamma_0 < \gamma < \gamma_1$ ist, stets dem Gesetze \FR{56-3}{(3)} gehorcht, und für welche ausserdem $\Phi(\alpha_0 + 0)$ nicht $> \Phi(\alpha_0)$ und $\Phi(\alpha_1 - 0)$ nicht $> \Phi(\alpha_1)$ ist, so erscheint diese Function in ihrem Intervalle durchweg als stetig; und setzt man dann
\[\frac{\alpha_1 - \xi}{\alpha_1 - \alpha_0} \Phi(\alpha_0) + \frac{\xi - \alpha_0}{\alpha_1 - \alpha_0} \Phi(\alpha_1) = F(\xi),\]
so hat man entweder durchgängig $\Phi(\xi) = F(\xi)$, oder aber schon die durch $\alpha_0 \leq \xi \leq \alpha_1$; $F(\xi) \leq v \leq \Phi(\xi)$ definirte Punktmenge ist ein Oval (gemäss 5\textsuperscript{0}, 4\textsuperscript{0}, 3\textsuperscript{0}, 2\textsuperscript{0}). Die Menge der durch $\alpha_0 \leq \xi \leq \alpha_1$, $v = \Phi(\xi)$ definirten Punkte bildet im ersteren Falle eine Strecke und erscheint im letzteren als das $\xi$-Profil dieses Ovals.

Des Weiteren wird $v$ auf jeder Geraden $\xi = \gamma$, wobei $\gamma \geq \alpha_0$ und $\leq \alpha_1$ ist, in $\mathfrak{A}$ immer ein bestimmtes \emph{Minimum} besitzen, das mit $\varphi(\gamma)$ bezeichnet werde. Die Menge der durch $\alpha_0 \leq \xi \leq \alpha_1$, $v = \varphi(\xi)$ gegebenen Punkte wäre dann das $(-\xi)$-Profil von $\mathfrak{A}$; und das Oval $\mathfrak{A}$ selbst ist durch sein $\xi$- und sein $(-\xi)$-Profil vollkommen festgelegt, nämlich als \emph{die} Punktmenge, in der $\alpha_0 \leq \xi \leq \alpha_1$, $\varphi(\xi) \leq v \leq \Phi(\xi)$ gilt. Man kann nun in \FR{56-3}{(3)} das Zeichen $\Phi$ mit $-\varphi$ vertauschen und erhält insbesondere der Relation \FR{56-2}{(2)} entsprechend:
\FA{56-4}\[-\varphi(\gamma) \geq -(1 - \tau)\varphi(\alpha_0) - \tau\varphi(\alpha_1) \tag{4}\]
für $\gamma = (1 - \tau)\alpha_0 + \tau\alpha_1$ und $\tau \geq 0$ und $\leq 1$.

Mit $\Phi(\xi)$ und $\varphi(\xi)$ ist auch $\Phi(\xi) - \varphi(\xi)$, welche Differenz mit $\bar{\varphi}(\xi)$ bezeichnet werde, im ganzen Intervalle $\alpha_0 \leq \xi \leq \alpha_1$ eine \emph{stetige} Function von $\xi$. Durch Addition von \FR{56-2}{(2)} und \FR{56-4}{(4)} erhält man
\FA{56-5}\[\bar{\varphi}(\gamma) \geq (1 - \tau)\bar{\varphi}(\alpha_0) + \tau\bar{\varphi}(\alpha_1) \tag{5}\]
für $\gamma = (1 - \tau)\alpha_0 + \tau\alpha_1$ und $0 \leq \tau \leq 1$, und gilt in \FR{56-5}{(5)} wieder entweder \emph{durchweg das Zeichen $=$} oder aber \emph{das Zeichen $>$} bei \emph{allen} Werthen $\gamma > \alpha_0$ und $< \alpha_1$. Mit Rücksicht auf 2\textsuperscript{0} muss nun für jeden Werth $\gamma$, der $> \alpha_0$ und $< \alpha_1$ ist, stets $\bar{\varphi}(\gamma) > 0$ sein, während $\bar{\varphi}(\alpha_0)$ und andererseits $\bar{\varphi}(\alpha_1)$ auch gleich Null sein kann.

Endlich lässt sich noch dem Satze in \Go{\Here-sub-52-II}{52. II.} hier der folgende Ausdruck geben:
\FA{56-6}\[J(\mathfrak{A}) = \int\limits_{\alpha_0}^{\alpha_1} \bar{\varphi}(\xi) d\xi. \tag{6}\]

\AtKey{\Here-sub-56-III}\Pg{241}III. Es sei jetzt $\mathfrak{B}$ ein zweites Oval in $x, y$ und $\mathfrak{J}(\mathfrak{B})$ sein Inhalt in $x, y$; es sei $\beta_0$ das Minimum, $\beta_1$ das Maximum von $\xi$ in $\mathfrak{B}$, und endlich seien $\Psi(\xi)$, $\bar{\psi}(\xi)$ die entsprechenden Functionen für $\mathfrak{B}$ wie $\Phi(\xi)$, $\bar{\varphi}(\xi)$ für $\mathfrak{A}$. Es sollen die Ovale $\mathfrak{B}$ und $\mathfrak{A}$ \emph{\Example{2}ähnlich gestreckt im \Example{50}Liniensysteme} $\xi = \text{const.}$ heissen, wenn
\FA{56-7}\[\bar{\psi}(\beta_0 + \tau(\beta_1 - \beta_0)) : \bar{\varphi}(\alpha_0 + \tau(\alpha_1 - \alpha_0)) = \beta_1 - \beta_0 : \alpha_1 - \alpha_0 \tag{7}\]
gilt im ganzen Intervalle $0 \leq \tau \leq 1$. Hat man dabei noch $\beta_1 - \beta_0 = \alpha_1 - \alpha_0$, so soll man für „ähnlich gestreckt“ hier auch \emph{gleich gestreckt} sagen dürfen. Offenbar spielt bei diesen Beziehungen allein $\xi$, nicht auch der Ausdruck von $v$ eine Rolle. Aus dem Satze \FR{56-6}{(6)} erschliesst man, wenn die Beziehungen \FR{56-7}{(7)} gelten: $\mathfrak{J}(\mathfrak{B}) : \mathfrak{J}(\mathfrak{A}) = (\beta_1 - \beta_0)^2 : (\alpha_1 - \alpha_0)^2$, sodass alsdann das Verhältniss $\beta_1 - \beta_0 : \alpha_1 - \alpha_0$ auch nicht von den Coefficienten der speciellen Form $\xi$, sondern von den Bereichen $\mathfrak{B}$ und $\mathfrak{A}$ an sich abhängt. Fordert man, dass $\mathfrak{B}$ aus $\mathfrak{A}$ durch eine \emph{Dilatation oder Translation} abzuleiten sei, so kann es sich, wenn $\mathfrak{J}(\mathfrak{B}) \gtrless \mathfrak{J}(\mathfrak{A})$ ist, gewiss nur um eine Dilatation im Verhältnisse
\[\sqrt{\mathfrak{J}(\mathfrak{B})} : \sqrt{\mathfrak{J}(\mathfrak{A})}\]
und, wenn $\mathfrak{J}(\mathfrak{B}) = \mathfrak{J}(\mathfrak{A})$ ist, nur um eine Translation handeln, und wird zu jenem Ende nothwendig und hinreichend sein, einmal dass $\mathfrak{B}$ und $\mathfrak{A}$ ähnlich gestreckt im Liniensysteme $\xi = \text{const.}$ sind, und dazu noch, dass man im Intervalle $0 \leq \tau \leq 1$ beständig
\[\frac{\Psi(\beta_0 + \tau(\beta_1 - \beta_0)) - \Psi(\beta_0)}{\beta_1 - \beta_0} = \frac{\Phi(\alpha_0 + \tau(\alpha_1 - \alpha_0)) - \Phi(\alpha_0)}{\alpha_1 - \alpha_0}\]
hat. Nun gilt folgendes Theorem:

{\itshape Sind die Ovale $\mathfrak{B}$ und $\mathfrak{A}$ ähnlich gestreckt im Liniensysteme $\xi = \text{const.}$, ist es aber nicht möglich, $\mathfrak{B}$ aus $\mathfrak{A}$ durch eine Dilatation oder Translation herzuleiten, so kann immer eine Größe $c$ bestimmt werden, sodass im Liniensysteme $\zeta = v - c\xi = \text{const.}$ die beiden Ovale nicht ähnlich gestreckt sind.\par}

Es genügt offenbar, wenn man diesen Satz anstatt für $\mathfrak{B}$ selbst für irgend ein aus $\mathfrak{B}$ durch Dilatation oder Translation abgeleitetes Oval beweist, und es wird deshalb gestattet sein, einfach die Annahmen $\beta_0 = \alpha_0$, $\Psi(\beta_1) = \Phi(\alpha_0)$\Sic{88} und $\beta_1 = \alpha_1$ zu machen. Dann würden also $\mathfrak{B}$ und $\mathfrak{A}$ insonders als \emph{gleichgestreckt} im Liniensysteme $\xi = \text{const.}$ zu denken sein, was noch $\mathfrak{J}(\mathfrak{B}) = \mathfrak{J}(\mathfrak{A})$ mit sich bringt, und die Function $\Psi(\xi) - \Phi(\xi)$ ist nun $= 0$ für $\xi = \alpha_0$, stetig im ganzen Intervalle $\alpha_0 \leq \xi \leq \alpha_1$, aber nach Voraussetzung darin \emph{nicht constant} $= 0$ Man\Sic{89} unterscheide jetzt zwei Fälle:

\Pg{242}\emph{Erstens} sei auch $\Psi(\alpha_1) - \Phi(\alpha_1) = 0$. Alsdann kann man doch irgend einen Werth $\gamma > \alpha_0$ und $< \alpha_1$ finden, für den $\Phi(\gamma) - \Psi(\gamma)$ von Null verschieden ausfällt. Es sei dabei etwa $\Psi(\gamma) > \Phi(\gamma)$; dann bedeute $\tilde{\alpha}_0$ die kleinste obere Grenze aller Werthe $\xi$ im Bereiche $\alpha_0 \leq \xi \leq \gamma$, für welche $\Psi(\xi) - \Phi(\xi) \leq 0$ ist, und $\tilde{\alpha}_1$ die grösste untere Grenze aller Werthe $\xi$ im Bereiche $\gamma \leq \xi \leq \alpha_1$, für welche
\[\Psi(\xi) - \Phi(\xi) \leq 0\]
ist. Nun hat man $\tilde{\alpha}_0 < \gamma < \tilde{\alpha}_1$, und findet sich (vgl. die Betrachtung in \Go{\Here-sub-56-I}{I}.) nothwendig $\Psi(\tilde{\alpha}_0) - \Phi(\tilde{\alpha}_0) = 0$, $\Psi(\tilde{\alpha}_1) - \Phi(\tilde{\alpha}_1) = 0$ und im Bereiche $\tilde{\alpha}_0 < \xi < \tilde{\alpha}_1$ durchweg $\Psi(\xi) > \Phi(\xi)$.

Man kann alsdann die Grösse $c = \frac{\Phi(\tilde{\alpha}_1) - \Phi(\tilde{\alpha}_0)}{\tilde{\alpha}_1 - \tilde{\alpha}_0}$ nehmen. Zuvörderst haben dann $\zeta = v - c\xi$ und $-\xi$ die Determinante 1. Man schreibe $\Phi(\tilde{\alpha}_0) - c\tilde{\alpha}_0 = \varkappa$, so ergiebt sich auf Grund der Regel \FR{56-3}{(3)} $\Phi(\gamma) - c\gamma \geq \varkappa$. Es bedeute weiter $\lambda$ das \emph{Maximum} von $\zeta$ in $\mathfrak{A}$, wobei also sicher $\lambda \geq \varkappa$ ausfällt, und, wenn man $\lambda > \varkappa$ hat, so sei $\xi = \tilde{\alpha}$, $v = \lambda + c\tilde{\alpha}$ ein solcher Punkt aus $\mathfrak{A}$, in dem dieses Maximum von $\zeta$ eintritt. Schreibt man wieder für einen Quotienten
\[\frac{\Phi(\xi_1) - \Phi(\xi_0)}{\xi_1 - \xi_0} (\xi_0 < \xi_1)\]
kurz $(\xi_0, \xi_1)$, so schliesst man, wenn $\alpha_0 \leq \xi \leq \tilde{\alpha}_0$ ist, aus $(\xi, \tilde{\alpha}) \geq\Sic{90} (\tilde{\alpha}_0, \tilde{\alpha}_1)$ und, wenn $\tilde{\alpha}_1 \leq \xi \leq \alpha_1$ ist, aus $(\tilde{\alpha}_0, \tilde{\alpha}_1) \geq (\tilde{\alpha}_0, \xi)$ jedesmal $\Phi(\xi) - c\xi \leq \varkappa$. Berücksichtigt man die Bedeutung von $\Phi(\xi)$, so muss daher im Falle $\lambda > \varkappa$ für den Punkt $\xi = \tilde{\alpha}$, $\zeta = \lambda$ sich nothwendig $\tilde{\alpha}_0 < \tilde{\alpha} < \tilde{\alpha}_1$ und $v = \lambda + c\tilde{\alpha} = \Phi(\tilde{\alpha})$ herausstellen.

Endlich bedeute $\mu$ das Maximum von $\zeta$ im Ovale $\mathfrak{B}$, so entnimmt man, wenn $\lambda > \varkappa$ ist, aus $\Psi(\tilde{\alpha}) - c\tilde{\alpha} > \Phi(\tilde{\alpha}) - c\tilde{\alpha}$ und, wenn $\lambda = \varkappa$ ist, schon aus $\Psi(\gamma) - c\gamma > \Phi(\gamma) - c\gamma$ jedesmal $\mu > \lambda$. Man findet ferner, genau wie bei der Function $\Phi(\xi)$, auch für $\Psi(\xi)$, so lange $\alpha_0 \leq \xi \leq \tilde{\alpha}_0$ oder $\tilde{\alpha}_1 \leq \xi \leq \alpha_1$ gilt, immer $\Psi(\xi) - c\xi \leq \varkappa$; nach der Bedeutung von $\Psi(\xi)$ wird man daher solche Werthe $\zeta$, die $> \varkappa$ sind, im Ovale $\mathfrak{B}$ gewiss nur bei Punkten treffen können, deren $\xi$ im Bereiche $\tilde{\alpha}_0 < \xi < \tilde{\alpha}_1$ liegt.

Nun beträgt auf der Strecke, welche die Linie $\zeta = \varkappa = \lambda - (\lambda - \varkappa)$ mit $\mathfrak{A}$ gemein hat, die Differenz aus dem Maximum und dem Minimum von $-\xi$ sicher \emph{mindestens} $\tilde{\alpha}_1 - \tilde{\alpha}_0$, da doch die zwei Punkte mit $\xi = \tilde{\alpha}_0$ und $\xi = \tilde{\alpha}_1$ dieser Strecke angehören. Dagegen wird die Differenz aus dem Maximum und dem Minimum von $-\xi$ im Oval $\mathfrak{B}$ auf der Linie $\zeta = \mu - (\lambda - \varkappa)$, da letztere Constante $> \varkappa$ ist, gewiss \Pg{243}\emph{kleiner} als $\tilde{\alpha}_1 - \tilde{\alpha}_0$ ausfallen. Also sind hier in der That $\mathfrak{B}$ und $\mathfrak{A}$ im Liniensysteme $\zeta = \text{const.}$ \emph{nicht} gleich gestreckt.

\emph{Zweitens} sei $\Psi(\alpha_1) - \Phi(\alpha_1)$ von Null verschieden und etwa $> 0$. Dann bezeichne man mit $\tilde{\alpha}_0$ die kleinste obere Grenze aller derjenigen Werthe $\xi$ im Intervalle $\alpha_0 \leq \xi \leq \alpha_1$, für welche
\[\Psi(\xi) - \Phi(\xi) \leq 0\]
ist; dabei erhält man nothwendig $\Psi(\tilde{\alpha}_0) - \Phi(\tilde{\alpha}_0) = 0$ und für jeden Werth $\xi > \tilde{\alpha}_0$ und $\leq \alpha_1$ stets $\Psi(\xi) > \Phi(\xi)$. Hier kann man nun die Grösse $c = \frac{\Phi(\alpha_1) - \Phi(\alpha_0)}{\tilde{\alpha}_1 - \tilde{\alpha}_0}\Sic{91}$ nehmen. Denn schreibt man $v - c\xi = \zeta$, $\Phi(\tilde{\alpha}_0) - c\tilde{\alpha}_0 = \varkappa$ und bezeichnet wieder das Maximum von $\zeta$ in $\mathfrak{A}$ mit $\lambda$, in $\mathfrak{B}$ mit $\mu$, so erkennt man durch ähnliche Ueberlegungen wie vorhin, daß $\varkappa \leq \lambda < \mu$ ist und daß in $\mathfrak{B}$, solange man $\alpha_0 \leq \xi \leq \tilde{\alpha}_0$ hat, immer $v \leq \varkappa$\Sic{92} gilt. Alsdann erscheint die Differenz aus dem Maximum und dem Minimum von $-\xi$ auf der Linie $\zeta = \varkappa = \lambda - (\lambda - \varkappa)$ in $\mathfrak{A}$ gewiss $\geq \alpha_1 - \tilde{\alpha}_0$, die entsprechende Differenz auf der Linie $\zeta = \mu - (\lambda - \varkappa) = \varkappa + (\mu - \lambda)$ in $\mathfrak{B}$ aber gewiss $< \alpha_1 - \tilde{\alpha}_0$, und sind danach in der That $\mathfrak{B}$ und $\mathfrak{A}$ \emph{nicht} gleichgestreckt im Liniensysteme $\zeta = \text{const.}$

Man kann dem soeben bewiesenen Theoreme auch folgenden Ausdruck verleihen:

{\itshape Erweisen sich zwei Ovale in jedem möglichen Systeme paralleler Linien als ähnlich gestreckt, so lässt sich immer das eine aus dem anderen einfach durch eine Dilatation oder Translation herleiten.\par}

\setcounter{footnote}{0}\PaperStart{60}{57. Ungleichung zwischen den Volumina dreier Parallelschnitte eines nirgends concaven Körpers}
\SecTitle{57.}{Ungleichung zwischen den Volumina dreier Parallelschnitte eines nirgends concaven Körpers.}

Man betrachte wieder eine Mannigfaltigkeit von $n$ Variabeln $x_1, \ldots x_n$. Es seien in ihr $x = 0$ und $x = 1$ die Gleichungen irgend zweier \emph{paralleler} Ebenen (s. \Go{\Here-11}{(8)})\Sic{93}, wobei also $x$ irgend einen ganzen linearen, nicht nothwendig homogenen Ausdruck in $x_1, \ldots x_n$ vorstellt; es sei ferner $t$ beliebig variabel im Intervall der Werthe $\geq 0$ und $\leq 1$. Sodann sei $\mathfrak{C}$ eine ganz in der Ebene $x = 1$ gelegene Punktmenge, welche die Eigenschaft hat, mit einer beliebigen geraden Linie in $x = 1$ regelmäßig sei es keinen Punkt, sei es einen Punkt, sei es eine Strecke von Punkten gemein zu haben (s. \Go{\Here-55}{52.} 1\textsuperscript{0}), und welche dabei \emph{inwendige} Punkte besitzt (s. \Go{\Here-14}{11.}). Man verwende $\mathfrak{z}$ zur Bezeichnung \Pg{244}eines beliebigen Punktes aus $\mathfrak{C}$, und endlich sei $c_h^0$ das \emph{Minimum}, $c_h^1$ das \emph{Maximum} von $x_h$ in $\mathfrak{C}$ (vgl. \Go{\Here-55}{52.} 5\textsuperscript{0} und 4\textsuperscript{0}).

Des Weiteren sei jetzt $\mathfrak{b}$ ein \emph{einzelner} in der Ebene $x = 0$ gelegener Punkt. Die Vereinigung aus allen Strecken $\mathfrak{b}\mathfrak{z}$ von $\mathfrak{b}$ nach den einzelnen Punkten $\mathfrak{z}$ aus $\mathfrak{C}$ stellt dann einen speciellen nirgends concaven Körper vor; dieser Körper werde der \emph{Kegel} mit $\mathfrak{b}$ als \emph{Spitze} und $\mathfrak{C}$ als \emph{Grundfläche} genannt und durch $\mathfrak{b}\mathfrak{C}$ bezeichnet. Die Punkte dieses Kegels in einer Ebene $x = t$ sind in der Form $(1 - t)\mathfrak{b} + t\mathfrak{z} = t\mathfrak{z} + \text{const.}$ dargestellt.

An zweiter Stelle sei $\mathfrak{B}$ eine in der Ebene $x = 0$ liegende solche \emph{Punktmenge}, welche aus $\mathfrak{C}$ gewonnen werden kann, sei es durch eine \emph{Dilatation} in einem Verhältnisse $q : 1$, wobei $q < 1$ ist, sei es durch eine \emph{Translation}; in letzterem Falle schreibe man 1 für die Grösse $q$. Es sei $b_h^0$ das Minimum, $b_h^1$ das Maximum von $x_h$ in $\mathfrak{B}$, so hat man dann in jedem Falle:
\FA{57-1}\[b_1^1 - b_1^0 : c_1^1 - c_1^0 = \cdots = b_n^1 - b_n^0 : c_n^1 - c_n^0 = q : 1. \tag{1}\]

Es kann sich jetzt, falls $q < 1$ ist, hier nur um die Dilatation von \emph{dem} Punkte $\mathfrak{a}$ aus handeln, dessen Coordinaten sich durch
\[b_h^0 - a_h = q(c_h^0 - a_h)\]
bestimmen. Dieser Punkt $\mathfrak{a}$ liegt in der Ebene $q(1 - x) + x = 0$, es ist für ihn also $x < 0$. Alsdann soll die Menge aller der Punkte des Kegels $\mathfrak{a}\mathfrak{C}$, für welche $x \geq 0$ ist, der \emph{Kegelstumpf} mit $\mathfrak{B}$ und $\mathfrak{C}$ als \emph{Grundflächen} heissen und durch $\mathfrak{B}\mathfrak{C}$ bezeichnet werden. Diese Menge stellt wieder einen nirgends concaven Körper vor; es gehören ihr in der Ebene $x = 0$ genau die Punkte aus $\mathfrak{B}$ an, diese sind durch $\mathfrak{y} = \mathfrak{a} + q(\mathfrak{z} - \mathfrak{a}) = q\mathfrak{z} + \text{const.}$, und weiter sind dann die Punkte des Kegelstumpfs $\mathfrak{B}\mathfrak{C}$ in einer beliebigen Ebene $x = t$ jedesmal durch $(1 - t)\mathfrak{y} + t\mathfrak{z}$ dargestellt, wobei $\mathfrak{y}$ und $\mathfrak{z}$ wie soeben erwähnt zusammenhängen, also in der Form
\[(1 - t)(\mathfrak{a} + q(\mathfrak{z} - \mathfrak{a})) + t\mathfrak{z} = ((1 - t)q + t)\mathfrak{z} + \text{const.}\]

Im Falle einer Translation ($q = 1$) andererseits kann es sich hier nur um diejenige Translation handeln, die von $\mathfrak{o}$ aus auf den Punkt $\mathfrak{d}$ mit den Coordinaten $b_1^0 - c_1^0, \ldots b_n^0 - c_n^0$ führt, sodass also die Punkte von $\mathfrak{B}$ dabei in der Gestalt $\mathfrak{y} = \mathfrak{z} + (\mathfrak{d} - \mathfrak{o})$ erscheinen. Dann bildet wieder die Vereinigung aus allen Strecken $\mathfrak{y}\mathfrak{z}$, wo $\mathfrak{y}$ aus $\mathfrak{B}$ und $\mathfrak{z}$ aus $\mathfrak{C}$ wie hier angegeben zusammenhängen, einen nirgends concaven Körper, der gleichfalls $\mathfrak{B}\mathfrak{C}$ geschrieben und als der \emph{Cylinder} mit $\mathfrak{B}$ und $\mathfrak{C}$ als \emph{Grundflächen} bezeichnet werden möge. Die Punkte dieses Cylinders in einer Ebene $x = t$ sind durch \Pg{245}
\[(1-t)\mathfrak{y}+t\mathfrak{z}=\mathfrak{z}+(1-t)(\mathfrak{d}-\mathfrak{o})=\mathfrak{z}+\text{const.}\]
dargestellt.

Es bedeute nun $\mathfrak{L}$ den Kegel $\mathfrak{b}\mathfrak{C}$ oder den Kegelstumpf oder Cylinder $\mathfrak{B}\mathfrak{C}$. Es möge in $x$ etwa die Variable $x_n$ einen von Null verschiedenen Coefficienten haben, so sind die Punkte in einer einzelnen Ebene $x=t$ stets schon durch ihre $n-1$ Coordinaten $x_1,\ldots x_{n-1}$ bestimmt. Es bedeute $\mathfrak{L}'(t)$ die Menge dieser Systeme $x_1,\ldots x_{n-1}$ für die Punkte aus $\mathfrak{L}$ in der Ebene $x=t$, so stellt $\mathfrak{L}'(t)$ immer einen nirgends concaven Körper in $x_1,\ldots x_{n-1}$ vor, mit der einen Ausnahme, dass im Falle des Kegels $\mathfrak{L}'(0)$ bloss in dem einzigen System $x_1,\ldots x_{n-1}$ für die Spitze des Kegels besteht. Es sei sodann $L'(t)$ das Volumen von $\mathfrak{L}'(t)$ in $x_1,\ldots x_{n-1}$, so hat man im Falle des Kegels: $L'(0)=0$, $L'(t)=t^{n-1}L'(1)$, im Falle des Kegelstumpfs: $L'(0)=q^{n-1}L'(1)$, $L'(t)=((1-t)q+t)^{n-1}L'(1)$, im Falle des Cylinders: $L'(0)=L'(1)$, $L'(t)=L'(1)$, und damit in allen diesen Fällen stets:
\FA{57-2}\[\sqrt[n-1]{L'(t)}=(1-t)\sqrt[n-1]{L'(0)}+t\sqrt[n-1]{L'(1)}. \tag{2}\]

Es sei jetzt $\mathfrak{K}$ ein zweiter nirgends concaver Körper, der $\mathfrak{L}$ in sich schliesst, ohne aber mit $\mathfrak{L}$ identisch zu sein, und der gleichfalls noch ganz im Bereiche der Ebenen $0\leq x\leq 1$ liegt. Da die Punkte aus $\mathfrak{K}$ in den Ebenen $x=0$ und $x=1$ als Häufungsstellen der übrigen Punkte aus $\mathfrak{K}$ erscheinen, für welche man $0<x<1$ hat, so wird nach diesen Voraussetzungen gewiss ein Punkt $\mathfrak{k}$ in $\mathfrak{K}$ zu finden sein, der nicht zu $\mathfrak{L}$ gehört und auch nicht in $x=0$ oder $x=1$ liegt. In derselben Ebene $x=\text{const.}$ mit $\mathfrak{k}$ sei dann $\mathfrak{l}$ ein Punkt aus $\mathfrak{L}$ derart, dass die Strecke $\mathfrak{k}\mathfrak{l}$ ausser $\mathfrak{l}$ sonst keinen Punkt aus $\mathfrak{L}$ aufweist; man kann dann $\mathfrak{l}$ auf \emph{eine} Weise in der oben erörterten Form $(1-t)\mathfrak{y}+t\mathfrak{z}$ darstellen, wo $\mathfrak{y}$ und $\mathfrak{z}$ einander zugeordnete Punkte aus $\mathfrak{B}$ und $\mathfrak{C}$ sind (im Falle des Kegels ist hierbei für $\mathfrak{B}$ wie für $\mathfrak{y}$ die Spitze $\mathfrak{b}$ des Kegels einzuführen), und dann erkennt man leicht, dass auf den Strecken $\mathfrak{y}\mathfrak{k}$ und $\mathfrak{k}\mathfrak{z}$ einzig die beiden Punkte $\mathfrak{y}$ und $\mathfrak{z}$ zu $\mathfrak{L}$ gehören. Danach weist nun der Körper $\mathfrak{K}$ in jeder einzigen Ebene $x=t$, bei der $t>0$ und $<1$ ist, noch andere Punkte als $\mathfrak{L}$ auf. Giebt man jetzt dem Zeichen $K'(t)$ die entsprechende Bedeutung für $\mathfrak{K}$, wie sie $L'(t)$ für $\mathfrak{L}$ hatte, und wendet in der Mannigfaltigkeit der Variabeln $x_1,\ldots x_{n-1}$ den Satz an, dass, wenn ein nirgends concaver Körper einen anderen solchen Körper enthält, der erste stets ein wesentlich grösseres Volumen besitzt (s. \Go{\Here-sub-52-II}{52. II.}), so stellt sich für jeden Werth $t>0$ und $<1$ sicherlich: \Pg{246}
\FA{57-3}\[K'(t)>L'(t) \tag{3}\]
heraus.

Nach allen diesen Vorbereitungen soll jetzt die in der letzten Untersuchung hinsichtlich der Begründung der Sätze in \Go{\Here-sub-52-IV}{52. IV} noch gebliebene Lücke vollständig ausgefüllt werden.

\AtKey{\Here-sub-57-I}I. Es sei $\mathfrak{K}$ ein beliebiger nirgends concaver Körper in $x_1,\ldots x_n$. Es sei $b$ das Minimum, $c$ das Maximum von $x_n$ in $\mathfrak{K}$, so nimmt $x_n$ in $\mathfrak{K}$ jeden Werth $\geq b$ und $\leq c$ an. Man verstehe nun, wenn $t$ einen Werth $\geq 0$ und $\leq 1$ vorstellt, immer unter $\mathfrak{T}$ die Menge aller Punkte aus $\mathfrak{K}$ in der Ebene $x_n=(1-t)b+tc$, unter $\mathfrak{T}'$ die Menge der Systeme $x_1,\ldots x_{n-1}$ für diese Punkte; der Menge $\mathfrak{T}'$ kommt dann nach \Go{\Here-sub-52-II}{52. II.} jedesmal ein bestimmtes Volumen in $x_1,\ldots x_{n-1}$ zu, das $T'$ heisse. Endlich bezeichne man $\mathfrak{T}$, $\mathfrak{T}'$, $T'$ für $t=0$ mit $\mathfrak{B}$, $\mathfrak{B}'$, $B'$ und für $t=1$ mit $\mathfrak{C}$, $\mathfrak{C}'$, $C'$.

Für ein $t>0$ und $<1$ besitzt $\mathfrak{T}'$ gewiss immer ein Inneres und stellt einen nirgends concaven Körper in $x_1,\ldots x_{n-1}$ vor, und hat man $T'>0$; dagegen kann $B'$ und kann $C'$ unter Umständen auch $=0$ sein. Aus dem allgemeinen Resultate in \Go{\Here-55}{52.} \FR{52-4}{(4)} entnehme man noch die specielle Bemerkung, dass die Function $T'$ im Bereiche $0<t<1$ bei Annäherung des $t$ an $0$ sicherlich \emph{nicht} einer Grenze $>B'$ und bei Annäherung des $t$ an $1$ sicherlich \emph{nicht} einer Grenze $>C'$ zustreben kann.

Es soll nun gezeigt werden, daß immer die folgende \emph{Ungleichung} statthat:
\FA{57-4}\[\sqrt[n-1]{T'}\geq(1-t)\sqrt[n-1]{B'}+t\sqrt[n-1]{C'}. \tag{4}\]
Für $t=0$ und $t=1$ ist dieselbe offenbar mit dem Zeichen $=$ erfüllt.

Man stelle sich zunächst einen Augenblick auf den Standpunkt, das hierin liegende Theorem sei bereits allgemein erwiesen. Sind $b^*$ und $c^*$ zwei Werthe derart, dass $b\leq b^*<c^*\leq c$ gilt, so liefert die Menge $\mathfrak{K}^*$ derjenigen Punkte aus $\mathfrak{K}$, für welche man $b^*\leq x_n\leq c^*$ hat, jedesmal wieder einen nirgends concaven Körper. Stellt man nun für einen jeden dieser Körper $\mathfrak{K}^*$ (unter ihnen tritt als der umfassendste $\mathfrak{K}$ selbst auf), immer alle Ungleichungen nach Art von \FR{57-4}{(4)} auf, und nimmt man dazu noch die soeben gemachte Bemerkung über das Verhalten von $T'$ an $t=0$ und $t=1$, so besagen alle diese Umstände zusammengenommen, mit Rücksicht auf die Ausführungen in \Go{\Here-sub-56-II}{56. II.}, genau die folgende Thatsache:

{\itshape Die Menge der durch
\[0\leq u\leq\sqrt[n-1]{T'},\quad 0\leq t\leq 1\]
definirten Systeme $t$, $u$ bildet ein Oval in $t$, $u$.\par}

\Pg{247}Das $t$-Profil dieses Ovals besteht dann aus den Systemen
\[u=\sqrt[n-1]{T'},\quad 0\leq t\leq 1.\]
Die Bemerkung bei \Go{\Here-59}{56.} \FR{56-5}{(5)} lehrt jetzt, dass in der Ungleichung \FR{57-4}{(4)} für den Körper $\mathfrak{K}$ entweder \emph{durchweg} das Zeichen $=$ gelten wird oder aber das Zeichen $>$ für \emph{jeden} Werth $t$, der $>0$ und $<1$ ist.

Ferner ist dann nach \Go{\Here-sub-56-II}{56. II.} die Function $T'$ eine stetige von $x_n$ im ganzen Intervalle $b\leq x_n\leq c$, und nach \Go{\Here-sub-52-II}{52. II.} findet man das Volumen von $\mathfrak{K}$ in $x_1,\ldots x_n$ gleich
\FA{57-5}\[\int\limits_b^c T'\,dx_n. \tag{5}\]

Es werde $B'\leq C'$ vorausgesetzt. Hat man zuvörderst sowohl $B'=0$ wie $C'=0$, so ist die Ungleichung \FR{57-4}{(4)} evident, und zwar mit dem Zeichen $>$ für jeden Werth $t>0$ und $<1$.

Jetzt sei $B'=0$, aber $C'>0$. Man greife aus $\mathfrak{B}$ irgend einen Punkt $\mathfrak{b}$ heraus, so muss nach der Natur eines nirgends concaven Körpers $\mathfrak{K}$ sogleich den ganzen Kegel $\mathfrak{b}\mathfrak{C}$ in sich schliessen. Aus \FR{57-2}{(2)} und \FR{57-3}{(3)} entnimmt man dann, dass sicher immer $T'\geq t^{n-1}C'$ ist, worauf \FR{57-4}{(4)} hier hinauskommt, und auch noch, dass hier stets das Zeichen $=$ gilt, falls $\mathfrak{K}$ mit diesem Kegel sich deckt, wobei dann also insbesondere $\mathfrak{B}$ aus einem einzelnen Punkte bestehen würde; dagegen sieht man, dass hier für jeden Werth $t>0$ und $<1$ immer das \emph{Zeichen} $>$ statthat, \emph{wenn $\mathfrak{K}$ nicht eben einen Kegel mit der Spitze in $x_n=b$ und der Grundfläche in $x_n=c$ vorstellt.}

Nunmehr sei $C'\geq B'>0$. Es soll alsdann ausser der Ungleichung \FR{57-4}{(4)} noch Folgendes bewiesen werden.

\FA{57-6}(6) Damit in \FR{57-4}{(4)} bei einem Werthe $t>0$ und $<1$ das Gleichheitszeichen eintreten kann, ist vor Allem erforderlich, dass der Bereich $\mathfrak{B}$ aus dem Bereiche $\mathfrak{C}$ durch Dilatation oder Translation herzuleiten ist (oder, was auf dasselbe hinauskommt, dass $\mathfrak{B}'$ aus $\mathfrak{C}'$ durch Dilatation oder Translation in der Mannigfaltigkeit $x_1,\ldots x_{n-1}$ herzuleiten ist).

Aus diesem ersten Umstande sind sogleich die vollständigen Bedingungen für das Eintreten des fraglichen Grenzfalles zu entnehmen. Geht nämlich $\mathfrak{B}$ aus $\mathfrak{C}$ durch Dilatation oder Translation hervor, so muss $\mathfrak{K}$ als nirgends concaver Körper mit $\mathfrak{B}$ und $\mathfrak{C}$ sogleich den ganzen Kegelstumpf bez. Cylinder $\mathfrak{B}\mathfrak{C}$ in sich schliessen. Aus \FR{57-2}{(2)} und \FR{57-3}{(3)} erhellt dann, dass, wenn $\mathfrak{K}$ sich mit diesem Bereiche $\mathfrak{B}\mathfrak{C}$ deckt, in \FR{57-4}{(4)} für alle Werthe $t\geq 0$ und $\leq 1$ stets das Gleichheits\Pg{248}zeichen gilt, dass hingegen, wenn $\mathfrak{K}$ nicht eben einen Kegelstumpf bez. Cylinder mit den Grundflächen in $x_n=b$ und $x_n=c$ vorstellt, für jeden Werth $t>0$ und $<1$ in \FR{57-4}{(4)} stets das Zeichen $>$ statthat. --- Aus diesen allgemeineren Sätzen gehen, wenn man $C'=B'$ annimmt und $m$ für $n-1$ schreibt, sogleich die Sätze bei \Go{\Here-55}{52.} \FR{52-7}{(7)} hervor, deren Nachweis wir uns zur Aufgabe gestellt hatten.

\AtKey{\Here-sub-57-II}II. Es sollen nunmehr der Satz \FR{57-4}{(4)} und der Zusatz \FR{57-6}{(6)} unter der Annahme $C'\geq B'>0$ allgemein bewiesen werden. Für $n=2$ ist die Ungleichung \FR{57-4}{(4)} bereits mit \Go{\Here-59}{56.} \FR{56-5}{(5)} festgestellt, während durch \FR{57-6}{(6)} für diesen Fall noch gar keine Bedingung ausgesprochen wird; denn $\mathfrak{B}$ und $\mathfrak{C}$ bedeuten dann parallele Strecken, und versteht es sich immer, dass zwei solche durch Dilatation oder Translation auseinander herzuleiten sind. Wir können daher jetzt $n\geq 3$ voraussetzen und uns beim Beweise jener Sätze eines Schlusses von $n-1$ auf $n$ bedienen. Es darf also angenommen werden, dass alle in \Go{\Here-sub-57-I}{I}. zur Sprache gebrachten Beziehungen für convexe Körper in Mannigfaltigkeiten von $n-1$ Variabeln bereits feststehen.

Wie der Körper $\mathfrak{K}$ mit Bezug auf die Variable $x_n$ in die Bereiche $\mathfrak{T}$ aufgelöst wurde, sollen die Mengen $\mathfrak{T}'$ weiter mit Bezug auf $x_{n-1}$ in Theilmengen aufgelöst werden.

Da $B'>0$ sein soll, stellt $\mathfrak{B}'$ einen nirgends concaven Körper in $x_1,\ldots x_{n-1}$ vor. Es sei $\beta(0)$ das Minimum, $\beta(1)$ das Maximum von $x_{n-1}$ in $\mathfrak{B}'$, und für jeden Werth $\eta\geq\beta(0)$ und $\leq\beta(1)$ verstehe man unter $\mathfrak{B}(\eta)$ immer die Menge der Punkte aus $\mathfrak{B}$, für welche $x_{n-1}=\eta$ ist, unter $\mathfrak{B}'(\eta)$ die Menge der Systeme $x_1,\ldots x_{n-2}$, $x_{n-1}$ für diese Punkte, ferner unter $\mathfrak{B}''(\eta)$ die Menge der Systeme $x_1,\ldots x_{n-2}$ für sie. Einer solchen Menge $\mathfrak{B}''(\eta)$ kommt jedesmal ein bestimmtes Volumen in $x_1,\ldots x_{n-2}$ zu, das $B''(\eta)$ heisse. Diese Function $B''(\eta)$ ist dann im ganzen Intervalle $\beta(0)\leq\eta\leq\beta(1)$ stetig, ferner im Inneren dieses Intervalls stets $>0$, und wird man gemäss \FR{57-5}{(5)} für das Volumen von $\mathfrak{B}'$ in $x_1,\ldots x_{n-1}$ die Gleichung $B'=\int\limits_{\beta(0)}^{\beta(1)}B''(\eta)\,d\eta$ haben. Setzt man allgemein, wenn $\eta$ im Intervalle $\beta(0)\leq\eta\leq\beta(1)$ liegt, $\int\limits_{\beta(0)}^{\eta}B''(x_{n-1})\,dx_{n-1}=\sigma_\eta\cdot B'$, so wird also $\sigma_\eta$ eine stetige und beständig wachsende Function von $\eta$ sein, deren Werthe sich von $0$ bis $1$ bewegen, während $\eta$ jenes Intervall durchläuft. Umgekehrt giebt es dann nach \Go{\Here-sub-56-I}{56. I} zu jedem Werthe $\sigma\geq 0$ und $\leq 1$ immer einen völlig bestimmten Werth $\eta\geq\beta(0)$ und $\leq\beta(1)$, mit dem als oberer Grenze das letzte Integral $=\sigma\cdot B'$ \Pg{249}ausfällt. Dieser Werth $\eta$ werde dann durch $\eta(\sigma)$ bezeichnet; er stellt seinerseits eine stetige und beständig wachsende Function von $\sigma$ vor, die von $\beta(0)$ bis $\beta(1)$ läuft, während $\sigma$ sich durch das Intervall $0 \leq \sigma \leq 1$ bewegt. Dabei hat für jede Stelle $\sigma > 0$ und $< 1$ der Differentialquotient $\frac{d\eta(\sigma)}{d\sigma}$ stets einen bestimmten endlichen positiven Werth, nämlich er folgt aus:
\FA{57-7}\[B''(\eta(\sigma)) \frac{d\eta(\sigma)}{d\sigma} = B'. \tag{7}\]

Weiter möge in Bezug auf den Bereich $\mathfrak{C}$ den Zeichen $\gamma(0)$, $\gamma(1)$, $\zeta$; $\mathfrak{C}(\zeta)$, $\mathfrak{C}'(\zeta)$, $\mathfrak{C}''(\zeta)$, $C''(\zeta)$; $\sigma_\zeta$, $\zeta(\sigma)$ die entsprechende Bedeutung beigelegt werden, wie sie $\beta(0)$, $\beta(1)$, $\eta$; $\mathfrak{B}(\eta)$, $\mathfrak{B}'(\eta)$, $\mathfrak{B}''(\eta)$, $B''(\eta)$; $\sigma_\eta$, $\eta(\sigma)$ in Bezug auf den Bereich $\mathfrak{B}$ besitzen. Dabei wird auch $\zeta(\sigma)$ eine stetige und beständig wachsende Function von $\sigma$ im Intervalle $0 \leq \sigma \leq 1$, ferner $C''(\zeta)$ eine stetige Function von $\zeta$ im Intervalle $\gamma(0) \leq \zeta \leq \gamma(1)$, und hat man für jede Stelle $\sigma > 0$ und $< 1$ stets $C''(\zeta(\sigma)) > 0$ und
\FA{57-8}\[C''(\zeta(\sigma)) \frac{d\zeta(\sigma)}{d\sigma} = C'. \tag{8}\]

Wir wollen uns jetzt unter $t$ irgend einen bestimmten Werth $> 0$ und $< 1$ denken. Betrachten wir für einen Werth $\sigma \geq 0$ und $\leq 1$ die $\mathfrak{E}_\sigma$, welche als Gleichung
\[x_{n-1} - \eta(\sigma) : x_{n-1} - \zeta(\sigma) = x_n - b : x_n - c\]
hat, so ist für die Punkte in dieser Ebene stets $x_{n-1}$ durch $x_n$ bestimmt. Es schneidet diese Ebene $\mathfrak{E}_\sigma$ aus $\mathfrak{B}$ und $\mathfrak{C}$ beziehlich die Bereiche $\mathfrak{B}(\eta(\sigma))$ und $\mathfrak{C}(\zeta(\sigma))$ heraus, ferner aus dem zu $t$ gehörigen Bereiche $\mathfrak{T}$ diejenigen Punkte dieses Bereichs, für welche man
\FA{57-9}\[x_{n-1} = \vartheta = (1 - t)\,\eta(\sigma) + t\zeta(\sigma) = \vartheta(\sigma) \tag{9}\]
hat. Die Menge dieser Punkte aus $\mathfrak{T}$ werde mit $\mathfrak{T}(\vartheta)$, die Menge der Systeme $x_1, \ldots x_{n-2}$ in ihnen mit $\mathfrak{T}''(\vartheta)$, das Volumen von $\mathfrak{T}''(\vartheta)$ in $x_1, \ldots x_{n-2}$ mit $T''(\vartheta)$ bezeichnet. Mit $\eta(\sigma)$ und $\zeta(\sigma)$ ist auch die durch \FR{57-9}{(9)} definirte Function $\vartheta(\sigma)$ eine stetige und beständig wachsende Function von $\sigma$ für $0 \leq \sigma \leq 1$; umgekehrt gehört dann zu jedem Werthe $\vartheta$, welcher
\[\geq \vartheta(0) = (1 - t)\,\beta(0) + t\gamma(0) \quad \text{und} \quad \leq \vartheta(1) = (1 - t)\,\beta(1) + t\gamma(1)\]
ist, ein bestimmter Werth $\sigma \geq 0$ und $\leq 1$, für den $\vartheta(\sigma) = \vartheta$ ausfällt. Ferner ist für alle Werthe $\sigma > 0$ und $< 1$ der Differentialquotient:
\FA{57-10}\[\frac{d\vartheta(\sigma)}{d\sigma} = (1 - t) \frac{d\eta(\sigma)}{d\sigma} + t \frac{d\zeta(\sigma)}{d\sigma} \tag{10}\]
mit Rücksicht auf \FR{57-7}{(7)} und \FR{57-8}{(8)} eine stetige und stets positive Function von $\sigma$. \Pg{250}In $\mathfrak{T}'$ nimmt auf\Sic{94} $x_{n-1}$ sicherlich alle Werthe $\geq \vartheta(0)$ und $\leq \vartheta(1)$ an, und hat man daher jedenfalls:
\FA{57-11}\[T' \geq \int\limits_{\vartheta(0)}^{\vartheta(1)} T''(\vartheta)\, d\vartheta. \tag{11}\]

Es bedeute $\overline{\mathfrak{K}_\sigma}$ die Menge der Systeme $x_1, \ldots x_{n-2}, x_n$ für die Punkte aus $\mathfrak{K}$ in der Ebene $\mathfrak{E}_\sigma$. Für einen Werth $\sigma > 0$ und $< 1$ durchschneidet die Ebene $\mathfrak{E}_\sigma$ sicher den Körper $\mathfrak{K}$, besitzt daher $\overline{\mathfrak{K}_\sigma}$ stets ein Inneres und ist somit ein nirgends concaver Körper in $x_1, \ldots x_{n-2}, x_n$. Nehmen wir jetzt an, der in der Ungleichung \FR{57-4}{(4)} liegende Satz über nirgends concave Körper sei bereits für Mannigfaltigkeiten von $n - 1$ Variabeln bewiesen, so führt die Betrachtung der Schnitte von $\overline{\mathfrak{K}_\sigma}$ mit $x_n = b$, $x_n = c$ und $x_n = (1 - t)b + tc$ zu:
\FA{57-12}\[\sqrt[n-2]{T''(\vartheta(\sigma))} \geq (1 - t) \sqrt[n-2]{B''\eta(\sigma))\Sic{95}} + t \sqrt[n-2]{C''(\zeta(\sigma))} \tag{12}\]
für $0 < \sigma < 1$.

Nun gilt, wenn $V$, $W$, $v$, $w$ vier positive Größen sind, stets die Ungleichung:
\FA{57-13}\[f = \sqrt[n-1]{(V + W)^{n-2}(v + w)} - \sqrt[n-1]{V^{n-2}v} - \sqrt[n-1]{W^{n-2}w} \geq 0. \tag{13}\]
In der That, hat man $V : W = v : w = q : 1$, so folgt:
\[f = \sqrt[n-1]{W^{n-2}w}\,((q + 1) - q - 1) = 0.\]
Ist aber $\frac{V}{v} \gtrless \frac{W}{w}$, so werde etwa $\frac{V}{v} > \frac{W}{w}$ angenommen Dann\Sic{96} ist auch $\frac{V + W}{v + w} > \frac{W}{w}$, und findet man:
\[\frac{\partial f}{\partial w} = \left(\frac{V + W}{v + w}\right)^{\frac{n-2}{n-1}} - \left(\frac{W}{w}\right)^{\frac{n-2}{n-1}}\Sic{97} > 0\]
wegen $n > 2$. Man kann nun $w$ continuirlich abnehmen lassen bis zum Werthe $\frac{W}{V}\,v$ hin; dabei wird hiernach auch $f$ beständig abnehmen, und da es zuletzt $= 0$ wird, muß es anfänglich $> 0$ gewesen sein.

Bringt man die Ungleichung \FR{57-13}{(13)} auf
\FA{57-14}\[\begin{aligned} V &= (1 - t) \sqrt[n-2]{B''(\eta(\sigma))}, & W &= t \sqrt[n-2]{C''(\zeta(\sigma))}, \\ v &= (1 - t) \frac{d\eta(\sigma)}{d\sigma}, & w &= t \frac{d\zeta(\sigma)}{d\sigma} \end{aligned} \tag{14}\]
in Anwendung und beachtet noch die Ungleichung \FR{57-12}{(12)} sowie die Beziehung \FR{57-10}{(10)}, so geht
\FA{57-15}\[\sqrt[n-1]{T''(\vartheta(\sigma)) \frac{d\vartheta(\sigma)}{d\sigma}} \geq (1 - t) \sqrt[n-1]{B''(\eta(\sigma)) \frac{d\eta(\sigma)}{d\sigma}} + t \sqrt[n-1]{C''(\zeta(\sigma)) \frac{d\zeta(\sigma)}{d\sigma}} \tag{15}\]
\Pg{251}hervor, d. i. wegen \FR{57-7}{(7)} und \FR{57-8}{(8)}:
\FA{57-16}\[T''(\vartheta(\sigma)) \frac{d\vartheta(\sigma)}{d\sigma} \geq \left((1 - t) \sqrt[n-1]{B'} + t \sqrt[n-1]{C'}\right)^{n-1} \tag{16}\]
für $0 < \sigma < 1$. Nun seien $\sigma_0$ und $\sigma_1$ irgend zwei Werthe so, daß $0 < \sigma_0 < \sigma_1 < 1$ ist, so hat man nach der bei \FR{57-10}{(10)} bemerkten Natur von $\frac{d\vartheta(\sigma)}{d\sigma}$ jedenfalls:
\[\int\limits_{\vartheta(\sigma_0)}^{\vartheta(\sigma_1)} T''(\vartheta)\, d\vartheta = \int\limits_{\sigma_0}^{\sigma_1} T''(\vartheta(\sigma)) \frac{d\vartheta(\sigma)}{d\sigma}\, d\sigma.\]
Das Integral auf der linken Seite ist nach \FR{57-11}{(11)} gewiss $< T'$, und so führt die Anwendung der Ungleichung \FR{57-16}{(16)} im Integral rechts zu:
\[T' > \left((1 - t) \sqrt[n-1]{B'} + t \sqrt[n-1]{C'}\right)^{n-1} (\sigma_1 - \sigma_0).\]
Indem $\sigma_0$ an $0$, $\sigma_1$ an $1$ beliebig genähert werden kann, geht hieraus in der That die zu beweisende Ungleichung \FR{57-4}{(4)} hervor.

\AtKey{\Here-sub-57-III}III. Es erübrigt noch, den Zusatz \FR{57-6}{(6)} zur Ungleichung \FR{57-4}{(4)} allgemein für $C' \geq B' > 0$ und $n \geq 3$ sicher zu stellen. Nehmen wir also an, es habe in der eben bewiesenen Ungleichung \FR{57-4}{(4)}, wo $t$ irgend ein Werth $> 0$ und $< 1$ ist, das Gleichheitszeichen statt.

In der Ungleichung \FR{57-13}{(13)} für vier positive Größen $V$, $W$, $v$, $w$ tritt, wie aus dem oben dafür gegebenen Beweise ersichtlich ist, der Grenzfall $f = 0$ nur ein, wenn $V : W = v : w$ ist. Hat man einen Werth $\sigma > 0$ und $< 1$, für welchen \emph{nicht}
\FA{57-17}\[\sqrt[n-2]{B''(\eta(\sigma))} : \sqrt[n-2]{C''(\zeta(\sigma))} = \sqrt[n-1]{B'} : \sqrt[n-1]{C'} \tag{17}\]
ist, so wird wegen \FR{57-7}{(7)} und \FR{57-8}{(8)} für diesen Werth $\sigma$ bei den Ausdrücken \FR{57-14}{(14)} auch \emph{nicht} $V : W = v : w$ gelten, also vielmehr $f > 0$ sich ergeben, und wird daher auch gewiss in \FR{57-15}{(15)} und \FR{57-16}{(16)} das Zeichen $>$ statthaben. Desgleichen wird, wenn für einen Werth $\sigma > 0$ und $< 1$ die Differenz aus der linken und der rechten Seite von \FR{57-12}{(12)} sich $> 0$ erweist, für diesen Werth $\sigma$ auch in \FR{57-15}{(15)} und \FR{57-16}{(16)} nicht das Zeichen $=$ statthaben. Fällt nun für irgend ein bestimmtes $\sigma = \varrho > 0$ und $< 1$ die Differenz aus der linken und der rechten Seite von \FR{57-16}{(16)} positiv aus und ist dann $\delta$ eine kleinere positive Größe als diese Differenz, so wird man wegen der Stetigkeit der Functionen $T''(\vartheta(\sigma))$ und $\frac{d\vartheta(\sigma)}{d\sigma}$ im Bereiche $0 < \sigma < 1$ ein ganzes in diesem Bereich enthaltenes Intervall $\varrho_0 \leq \sigma \leq \varrho_1$ bestimmen können, in welchem jene Differenz noch durchweg $> \delta$ ist, und dann erweist sich $T'$ mindestens um $\delta(\varrho_1 - \varrho_0)$ größer als $\left((1 - t) \sqrt[n-1]{B'} + t \sqrt[n-1]{C'}\right)^{n-1}$, könnte also in \FR{57-4}{(4)} nicht das \Pg{252}Gleichheitszeichen statthaben. Nun ist aber Letzteres angenommen, also erfordert jene Annahme zunächst, daß für $0 < \sigma < 1$ stets die Beziehung \FR{57-17}{(17)} und ferner stets
\FA{57-18}\[\sqrt[n-2]{T''(\vartheta(\sigma))} = (1 - t) \sqrt[n-2]{B''(\eta(\sigma))} + t \sqrt[n-2]{C''(\zeta(\sigma))} \tag{18}\]
gilt.

Nun handelt es sich darum, diese Ergebnisse zu verarbeiten. Aus \FR{57-17}{(17)} in Verbindung mit \FR{57-7}{(7)} und \FR{57-8}{(8)} folgt:
\[\frac{1}{\sqrt[n-1]{B'}} \frac{d\eta(\sigma)}{d\sigma} = \frac{1}{\sqrt[n-1]{C'}} \frac{d\zeta(\sigma)}{d\sigma}\]
für $0 < \sigma < 1$. Daraus entnimmt man sofort, wenn $0 < \sigma_0 < \sigma < 1$ ist,
\[\frac{\eta(\sigma) - \eta(\sigma_0)}{\sqrt[n-1]{B'}} = \frac{\zeta(\sigma) - \zeta(\sigma_0)}{\sqrt[n-1]{C'}}\]
Wegen der Stetigkeit der Functionen $\eta(\sigma)$ und $\zeta(\sigma)$ im ganzen Bereich $0 \leq \sigma \leq 1$ ergiebt sich hieraus, wenn man $\sigma_0$ nach Null abnehmen läßt:
\FA{57-19}\[\frac{\eta(\sigma) - \beta(0)}{\sqrt[n-1]{B'}} = \frac{\zeta(\sigma) - \gamma(0)}{\sqrt[n-1]{C'}} \tag{19}\]
und weiter, wenn man $\sigma$ nach $1$ convergiren läßt, noch:
\FA{57-20}\[\frac{\beta(1) - \beta(0)}{\sqrt[n-1]{B'}} = \frac{\gamma(1) - \gamma(0)}{\sqrt[n-1]{C'}}. \tag{20}\]

Jetzt ziehen wir die Gleichung \FR{57-18}{(18)} in Betracht. Es bedeute $h$ einen der Indices $1, \ldots n - 2$ und man verstehe unter $\mathfrak{O}_h(\mathfrak{B})$ die Menge aller im Bereiche $\mathfrak{B}$ vorkommenden Systeme $x_h$, $x_{n-1}$, welche Menge nach \Go{\Here-sub-56-II}{56. II} und \Go{\Here-sub-52-I}{52. I} ein Oval in $x_h$, $x_{n-1}$ vorstellt. Es ist $\beta(0)$ der kleinste, $\beta(1)$ der größte Werth von $x_{n-1}$ in $\mathfrak{B}$, und man bezeichne für einen Werth $x_{n-1} = \eta(\sigma) \geq \beta(0)$ und $\leq \beta(1)$ mit $\eta_h(\sigma)$ den kleinsten Werth, mit $\Eta_h(\sigma)$ den größten Werth von $x_h$ auf der Geraden $x_{n-1} = \eta(\sigma)$ in $\mathfrak{O}_h(\mathfrak{B})$; dabei sind $\eta_h(\sigma)$ und $\Eta_h(\sigma)$ stetige Functionen des Werthes von $\eta(\sigma)$ und also auch der Größe $\sigma$. Es stellt dann jedesmal $\eta_h(\sigma)$ das Minimum, $\Eta_h(\sigma)$ das Maximum von $x_h$ im Bereiche $\mathfrak{B}''(\eta(\sigma))$ vor. Die entsprechende Bedeutung wie $\mathfrak{O}_h(\mathfrak{B})$, $\eta_h(\sigma)$, $\Eta_h(\sigma)$ für $\mathfrak{B}$ mögen $\mathfrak{O}_h(\mathfrak{C})$, $\zeta_h(\sigma)$, $\Zeta_h(\sigma)$ für $\mathfrak{C}$ haben.

Nun nehme man an, der Satz \FR{57-6}{(6)} sei bereits erwiesen für nirgends concave Körper in Mannigfaltigkeiten von $n - 1$ Variabeln; dann wird wegen \FR{57-18}{(18)} dieser Satz bei jedem der Körper $\overline{\mathfrak{K}_\sigma}$ für $0 < \sigma < 1$ zur Geltung kommen. Also wird jedesmal $\mathfrak{B}''(\eta(\sigma))$ aus $\mathfrak{C}''(\zeta(\sigma))$ durch eine Dilatation oder Translation in $x_1, \ldots x_{n-2}$ herzuleiten sein. Es \Pg{253}handelt sich um eine Dilatation im Verhältnisse $\sqrt[n-2]{B''(\eta(\sigma))} : \sqrt[n-2]{C''(\zeta(\sigma))}$, falls dieses Verhältniss von 1 verschieden ist, um eine Translation, falls es gleich 1 ist. Dieses Verhältniss stimmt aber hier nach \FR{57-17}{(17)} mit $\sqrt[n-1]{B'} : \sqrt[n-1]{C'}$ überein. Nach den am Anfang dieses Abschnitts 57 gemachten Bemerkungen läßt sich nun diese Dilatation oder Translation vermöge der $n - 2$ Größen $\frac{\zeta_h(\sigma)}{\sqrt[n-1]{C'}} - \frac{\eta_h(\sigma)}{\sqrt[n-1]{B'}}$ darstellen und giebt ihrerseits auch die Werthe dieser Größen völlig an die Hand. Man kann ferner diese Dilatation oder Translation genau wie durch die $\eta_h(\sigma)$ und $\zeta_h(\sigma)$ auch durch die Maxima $\Eta_h(\sigma)$ und $\Zeta_h(\sigma)$ der $x_h$ in $\mathfrak{B}''(\eta(\sigma))$ und $\mathfrak{C}''(\zeta(\sigma))$ ausdrücken, und gilt infolgedessen nach \FR{57-1}{(1)}
\[\frac{\zeta_h(\sigma)}{\sqrt[n-1]{C'}} - \frac{\eta_h(\sigma)}{\sqrt[n-1]{B'}} = \frac{\Zeta_h(\sigma)}{\sqrt[n-1]{C'}} - \frac{\Eta_h(\sigma)}{\sqrt[n-1]{B'}}\]
oder
\FA{57-21}\[\frac{\Zeta_h(\sigma) - \zeta_h(\sigma)}{\sqrt[n-1]{C'}} = \frac{\Eta_h(\sigma) - \eta_h(\sigma)}{\sqrt[n-1]{B'}} \tag{21}\]
für $h = 1, \ldots n - 2$ und $0 < \sigma < 1$. Indem die hier vorkommenden Functionen im ganzen Bereiche stetig sind, bleibt diese Beziehung auch noch für $\sigma = 0$ und $\sigma = 1$ gültig. Diese Gleichung \FR{57-21}{(21)} für $0 \leq \sigma \leq 1$ nun besagt, wenn man dazu die Gleichungen \FR{57-19}{(19)} und \FR{57-20}{(20)} beachtet und sich der in \Go{\Here-sub-56-III}{56. III} eingeführten Ausdrücke erinnert, genau Folgendes: Die Ovale $\mathfrak{O}_h(\mathfrak{B})$ und $\mathfrak{O}_h(\mathfrak{C})$ sind ähnlich gestreckt im Liniensysteme $x_{n-1} = \text{const.}$

Dieses Resultat ist nun sogleich einer wesentlichen Ausdehnung fähig. Es sei $h$ ein bestimmter der Indices $1, \ldots n - 2$ und $e$ irgend eine Constante. Wir führen statt $x_h$, $x_{n-1}$ als neue Variable $x_h^* = - x_{n-1}$ $x_{n-1}^* = x_h - e x_{n-1}$ ein, während die übrigen der Variabeln ungeändert bleiben sollen. Es sind dann die Volumina von $\mathfrak{B}'$, $\mathfrak{C}'$, $\mathfrak{T}'$ in $x_1, \ldots x_{h-1}, x_h^*, x_{h+1}, \ldots x_{n-2}, x_{n-1}^*$ wieder $B'$, $C'$, $T'$, und andererseits sind auch die Mengen der Systeme $x_h^*$, $x_{n-1}^*$ in $\mathfrak{B}$ und $\mathfrak{C}$ wieder genau durch die Ovale $\mathfrak{O}_h(\mathfrak{B})$ und $\mathfrak{O}_h(\mathfrak{C})$, in den Coordinaten $x_h^*$, $x_{n-1}^*$ aufgefasst, gegeben. Das letzte Ergebniss gestattet daher, wenn in der Ungleichung \FR{57-4}{(4)} das Gleichheitszeichen gilt, sogleich den weiteren Schluß: Die Ovale $\mathfrak{O}_h(\mathfrak{B})$ und $\mathfrak{O}_h(\mathfrak{C})$ sind auch ähnlich gestreckt in einem jeden Liniensysteme $x_h - e x_{n-1} = \text{const.}$ Nunmehr ergiebt der Hülfssatz aus \Go{\Here-sub-56-III}{56. III}, daß überhaupt immer das Oval $\mathfrak{O}_h(\mathfrak{B})$ aus dem Ovale $\mathfrak{O}_h(\mathfrak{C})$ durch Dilatation oder Translation hervorgeht. In Anbetracht von \FR{57-19}{(19)} muß danach immer \Pg{254}
\FA{57-22}\[\frac{\zeta_h(\sigma) - \zeta_h(0)}{\sqrt[n-1]{C'}} = \frac{\eta_h(\sigma) - \eta_h(0)}{\sqrt[n-1]{B'}} \tag{22}\]
für $0 \leq \sigma \leq 1$ gelten.

Diese Beziehung, d. h. daß $\frac{\zeta_h(\sigma)}{\sqrt[n-1]{C'}} - \frac{\eta_h(\sigma)}{\sqrt[n-1]{B'}}$ von $\sigma$ unabhängig ist, und dazu die Gleichung \FR{57-19}{(19)}, d. h. daß $\frac{\zeta(\sigma)}{\sqrt[n-1]{C'}} - \frac{\eta(\sigma)}{\sqrt[n-1]{B'}}$ von $\sigma$ unabhängig ist, nun zeigen, daß diejenige Dilatation oder Translation in $x_1, \ldots x_{n-2}, x_{n-1}$, durch welche für ein $\sigma > 0$ und $< 1$ der Bereich $\mathfrak{B}'(\eta(\sigma))$ aus dem Bereiche $\mathfrak{C}'(\zeta(\sigma))$ hervorgeht, für alle diese Werthe $\sigma$ stets ein und die nämliche Dilatation oder Translation wird. Indem noch die Systeme $x_1, \ldots x_{n-1}$ aus $\mathfrak{B}'$, für welche $x_{n-1} = \beta(0)$ bez. $= \beta(1)$ ist, aus der Gesammtmenge $\mathfrak{B}'(\eta(\sigma))$, $0 < \sigma < 1$, als deren nicht ihr selbst angehörige Häufungsstellen folgen und das Entsprechende in Bezug auf $\mathfrak{C}'$ gilt, zeigt sich, dass durch eben jene Dilatation oder Translation überhaupt der ganze Bereich $\mathfrak{B}'$ aus dem ganzen Bereiche $\mathfrak{C}'$ hervorgeht, womit der Satz \FR{57-6}{(6)} bewiesen ist.

Mit diesen Resultaten sind nach den am Schlusse von \Go{\Here-sub-57-I}{I}. gemachten Bemerkungen zugleich die Beweise der Sätze in \Go{\Here-sub-52-IV}{52. IV} erledigt.

Das Verdienst, die wichtige Ungleichung \FR{57-4}{(4)} zuerst aufgestellt zu haben, kommt Herrn Brunn zu (s. dessen Aufsatz: Ueber Ovale und Eiflächen, S. 23, Art. 5). Die Ausführungen bei Herrn Brunn beziehen sich vornehmlich auf den Fall $n = 3$ und sind mehr geometrisch gehalten, während hier eine rein analytische Darstellung gegeben ist. Als Hauptgedanke des Beweises erscheint hier die Ermöglichung eines Schlusses von $n - 1$ auf $n$ durch Einführung der als obere Grenzen von Integralen definirten inversen Functionen $\eta(\sigma)$ und $\zeta(\sigma)$. Das Zusatztheorem \FR{57-6}{(6)}, welches hier für die Folgerungen in \Go{\Here-sub-52-IV}{52. IV} und für spätere Anwendungen im sechsten Kapitel besonders in Betracht kommt, hat für $n = 3$ Herr Brunn ebenfalls ausgesprochen. Auf eine Äußerung von mir über die Nothwendigkeit einer strengeren Begründung jenes Zusatzes, als sie durch die Bemerkungen am angeführten Orte (S. 24--25, Art. 9 und 10) geliefert war, ist Herr Brunn sodann in dem Aufsatze: Referat über eine Arbeit „Exacte Grundlagen für eine Theorie der Ovale“ auf den fraglichen Grenzfall zurückgekommen. Die bezüglichen hier angewandten Überlegungen scheinen mir jedoch das Ziel einfacher erreichen zu lassen.

\clearpage\endgroup
\begingroup\EnterEnglish
\bookmark[dest=\DestPrefix en-1,level=0]{English: AI translation}
\setcounter{footnote}{0}\setcounter{footnote}{0}\PaperStart{1}{Notice on Geometrie der Zahlen}
\FrontTitle{\Pg{IV}Notice on Geometrie der Zahlen.}

{\centering (Mitteilungen von B. G. Teubner, 1893, p. 7.)\par}

This work contains a new kind of application of the analysis of the infinite to number theory or, better put, forms a new bond between these two fields. For a class of multiple integrals it develops some inequalities that are of fundamental importance for questions about solving equations approximately by means of rational numbers and for problems connected with such questions.

This work owes its chief impetus to Mr. Hermite’s letters to Jacobi “sur différents objets de la théorie des nombres” in vol. 40 of Crelle’s Journal. Mr. Hermite states there the theorem that in a positive \Example{65}quadratic form one can always substitute integers for the variables, not all zero, in such a way that the value of the form does not exceed a bound expressed by nothing other than the determinant of the form, and he shows this theorem to be a powerful aid to number theory in questions of the kind just described.

Dirichlet’s paper “Über die \Example{68}Reduction der positiven quadratischen Formen mit drei unbestimmten ganzen Zahlen,” also published in vol. 40 of Crelle’s Journal, suggested to me a geometric interpretation of the property of the ellipsoid corresponding to that theorem of Mr. Hermite’s, and the first thing I found was a new and more fruitful proof of that theorem, which I set out in vol. 107 of Crelle’s Journal. I later noticed that the property of the ellipsoid in question rests solely on the fact that the ellipsoid is a \Example{55}nowhere concave surface with a center, and this drew my attention to an arithmetic principle of particular fruitfulness; the many uses of this principle rest on the variety of individual shapes that a nowhere concave surface with a center can take.

This principle, with some additions, is developed in the third chapter of the work announced here. The first chapter establishes the properties of nowhere concave surfaces in detail. In the second, to make clear the ground on which these \Pg{V}investigations are built, and also to bring out their elementary character more clearly, I have set out, with their proofs, some familiar theorems from the theory of functions that will be used here. The fourth through seventh chapters contain applications of the principle in question to the approximate solution of equations by rational numbers and by integers, to the theory of \Example{5}algebraic numbers, to the theory of quadratic forms, and so on; and the eighth chapter, finally, contains a separate investigation that is less closely connected with that principle.

I have called this work \emph{Geometrie der Zahlen} because it was by seeing things in space that I was led to the methods that yield arithmetic theorems in it. Yet the exposition is analytic throughout, as it had to be simply because from the outset I consider a \Example{52}\Example{61}manifold of arbitrary order.

\setcounter{footnote}{0}\PaperStart{2}{Announcement}
\FrontTitle{\Pg{VI}Announcement.}

{\centering (Inside front cover of the first installment of this work.)\par}

The investigations reported in this book touch on fundamental questions of mathematical science. They offer some general and very fruitful principles for approximating arbitrary quantities by means of the sequence of integers. I came to my theorems by seeing things in space (for their background, see Mittheilungen von B. G. Teubner, 1893, p. 7 (cf. \Go{\Here-p-IV}{pp. IV and V} of this work)). But since it seemed impracticable to keep to a manifold of three dimensions, I have made the exposition here purely analytic; only I take pains to use expressions that are apt to call up geometric pictures. The proofs of the theorems reveal the closest connection between the part of number theory discussed here and the foundations of the analysis of the infinite. To put this connection in its proper light, a good deal that is known is developed here from the ground up as well. Reading the book therefore requires little prior knowledge, though of course it does require a certain amount of mathematical training.

Much of the material concerns areas now at the forefront of mathematical interest. Now, since the book is not expected to be complete for several months yet, I have decided, in response to several requests made to me, to publish now a part that was printed some time ago. This installment already develops most of the general theorems. The final installment will bring various applications of them as well; it is to appear in the course of the summer. It will not run to more than 10 sheets. Something of its contents can be gathered from my papers in the Bulletin des sciences mathématiques, January 1893, and in the Annales de l'ecole \Example{57}normale superieure, February 1896. I am much indebted to the esteemed publishing house for accommodating me in so many ways, both during the printing and now in issuing the work in parts.

\setcounter{footnote}{0}\PaperStart{3}{Dedication}
\DedicTitle{\Pg{IX}TO MR.\\ CHARLES HERMITE\\ ON HIS SEVENTIETH BIRTHDAY\\ WITH THE DEEPEST ADMIRATION\\ DEDICATED\\ BY\\ THE AUTHOR.}

\KOpening{C1}{1}{\Pg{1}Chapter One.}{On nowhere concave surfaces.}{Chapter One. On nowhere concave surfaces}

\setcounter{footnote}{0}\PaperStart{4}{1. A functional inequality}
\SecTitle{1.}{A \Example{28}functional inequality.}

Let $n$ be any number, and let the $n$ symbols $x_1, \ldots x_n$ each be free to take any real value, independently of the others. A single system of values of these symbols is called a \emph{point}, and the values themselves are called the \emph{coordinates} of the point.

Consider a function of two points --- let it be denoted by $S(\mathfrak{a}\mathfrak{b})$ when the first point is called $\mathfrak{a}$ and the second $\mathfrak{b}$ --- of the following kind: For an arbitrary point $\mathfrak{a}$ and an arbitrary point $\mathfrak{b}$, $S(\mathfrak{a}\mathfrak{b})$ is always to have a definite value; this value is always to be positive when $\mathfrak{b}$ is distinct from $\mathfrak{a}$, and always zero when $\mathfrak{b}$ is identical with $\mathfrak{a}$. Furthermore, this function is to satisfy the following functional \emph{equation}:

{\itshape If four points $\mathfrak{a}, \mathfrak{b}, \mathfrak{c}, \mathfrak{d}$ with coordinates $a_1, \ldots a_n$; $b_1, \ldots b_n$; $c_1, \ldots c_n$; $d_1, \ldots d_n$, with $\mathfrak{a}$ and $\mathfrak{b}$ distinct, are related by
\[d_1 - c_1 = t(b_1 - a_1), \ldots d_n - c_n = t(b_n - a_n)\]
with $t$ positive, then we are always to have
\[S(\mathfrak{c}\mathfrak{d}) = tS(\mathfrak{a}\mathfrak{b}).\]
\par}

Let $S(\mathfrak{a}\mathfrak{b})$ be called the \emph{\Example{75}radial distance from $\mathfrak{a}$ to $\mathfrak{b}$} (or of the point $\mathfrak{b}$ from $\mathfrak{a}$); and by radial distances in general we will understand the values of any function $S(\mathfrak{a}\mathfrak{b})$ with the properties just given.

This chapter is to clarify the nature of those radial distances that also satisfy the following functional \emph{inequality}:

{\itshape For any three distinct points $\mathfrak{a}, \mathfrak{b}, \mathfrak{c}$ we are always to have
\[S(\mathfrak{a}\mathfrak{c}) \leq S(\mathfrak{a}\mathfrak{b}) + S(\mathfrak{b}\mathfrak{c}).\]
\par}

\Pg{2}Radial distances that meet this requirement are called \emph{\Example{22}concordant}.

By \emph{\Example{90}reversible} radial distances we mean those for which $S(\mathfrak{b}\mathfrak{a})$ and $S(\mathfrak{a}\mathfrak{b})$ are always equal. The following investigation does not assume throughout that the radial distances are reversible.

\setcounter{footnote}{0}\PaperStart{5}{2. Distance coefficients}
\SecTitle{2.}{\Example{18}Distance coefficients.}

The simplest example of radial distances will serve us well.

If $a_1, \ldots a_n$ and $b_1, \ldots b_n$ are the coordinates of two points $\mathfrak{a}$ and $\mathfrak{b}$, then the differences $b_1 - a_1, \ldots b_n - a_n$ are called the \emph{\Example{70}relative coordinates} of $\mathfrak{b}$ with respect to $\mathfrak{a}$.

By a \emph{cube} we will understand here \emph{solely and exclusively} a \Example{14}region of points $x_1, \ldots x_n$ such as the inequalities
\[- t \leq x_1 - a_1 \leq t, \cdots - t \leq x_n - a_n \leq t\]
define for arbitrary values of $a_1, \ldots a_n$ and a positive value of $t$. The point with coordinates $a_1, \ldots a_n$ is then called the \emph{center} of the cube, and the quantity $2t$ its \emph{edge}.

The greatest of the absolute values of the $n$ relative coordinates of a point $\mathfrak{b}$ with respect to a point $\mathfrak{a}$ is called the \emph{\Example{74}span} from $\mathfrak{a}$ to $\mathfrak{b}$ (or of the point $\mathfrak{b}$ from $\mathfrak{a}$) and is denoted by $E(\mathfrak{a}\mathfrak{b})$. This function $E(\mathfrak{a}\mathfrak{b})$ obviously satisfies the functional \emph{equation} in \Go{\Here-4}{1.}, and furthermore we always have $E(\mathfrak{b}\mathfrak{a}) = E(\mathfrak{a}\mathfrak{b})$; but it also satisfies the functional \emph{inequality} in \Go{\Here-4}{1.} For if $a_1, \ldots a_n$ and $b_1, \ldots b_n$ are the coordinates of $\mathfrak{a}$ and $\mathfrak{b}$, then $E(\mathfrak{a}\mathfrak{b})$ denotes the \emph{smallest} quantity that satisfies all $n$ inequalities
\[\operatorname{abs}(b_h - a_h) \leq E(\mathfrak{a}\mathfrak{b}) \qquad (h = 1, \ldots n);\]
placing \emph{abs} in front of a quantity denotes its absolute value. Now if $\mathfrak{c}$ with coordinates $c_1, \ldots c_n$ is a third point, we always have
\[\operatorname{abs}(c_h - a_h) \leq \operatorname{abs}(b_h - a_h) + \operatorname{abs}(c_h - b_h) \qquad (h = 1, \ldots n),\]
and from this we get first
\[\operatorname{abs}(c_h - a_h) \leq E(\mathfrak{a}\mathfrak{b}) + E(\mathfrak{b}\mathfrak{c}) \qquad (h = 1, \ldots n)\]
and then
\[E(\mathfrak{a}\mathfrak{c}) \leq E(\mathfrak{a}\mathfrak{b}) + E(\mathfrak{b}\mathfrak{c}).\]

\Pg{3}If $\mathfrak{a}$ and $\mathfrak{b}$ are two \emph{distinct} points, then by the \emph{direction} from $\mathfrak{a}$ to $\mathfrak{b}$ (or the direction $\mathfrak{a}\mathfrak{b}$) we mean the system of $n$ quantities that results when each of the $n$ relative coordinates of $\mathfrak{b}$ with respect to $\mathfrak{a}$ is divided by $E(\mathfrak{a}\mathfrak{b})$; we will also say that $\mathfrak{b}$ lies in that direction from $\mathfrak{a}$. If two points $\mathfrak{b}$ and $\mathfrak{c}$ lie in one and the same direction from a point $\mathfrak{a}$, with the span $E(\mathfrak{a}\mathfrak{b})$ smaller than the span $E(\mathfrak{a}\mathfrak{c})$, we will say that in that direction from $\mathfrak{a}$, $\mathfrak{b}$ lies \emph{before} $\mathfrak{c}$, and $\mathfrak{c}$ \emph{beyond $\mathfrak{b}$.}

Since spans are a particular kind of radial distance, the essential condition for radial distances can also be put this way:

For any two distinct points $\mathfrak{a}$ and $\mathfrak{b}$ that give one and the same direction $\mathfrak{a}\mathfrak{b}$, the quotient
\[\frac{S(\mathfrak{a}\mathfrak{b})}{E(\mathfrak{a}\mathfrak{b})}\]
of the radial distance by the span from $\mathfrak{a}$ to $\mathfrak{b}$ is always to have one and the same value, invariably a positive one. This value, constant for a given direction, is called the \emph{distance coefficient} of the direction; we then have the rule: \emph{A radial distance $S(\mathfrak{a}\mathfrak{b})$, when $\mathfrak{a}$ and $\mathfrak{b}$ are distinct, is equal to the span $E(\mathfrak{a}\mathfrak{b})$ multiplied by the distance coefficient of the direction $\mathfrak{a}\mathfrak{b}$.}

\setcounter{footnote}{0}\PaperStart{6}{3. Upper bound for concordant distance coefficients}
\SecTitle{3.}{\Example{86}Upper bound for concordant distance coefficients.}

Let $\mathfrak{o}$ denote the \emph{\Example{59}origin}, the point with coordinates $x_1 = 0, \ldots x_n = 0$. In each direction from $\mathfrak{o}$ there lies a definite point to which the span from $\mathfrak{o}$ is \emph{one}. By the definition of a direction in \Go{\Here-5}{2.}, this point represents the direction itself; the radial distance from $\mathfrak{o}$ to this point then gives the distance coefficient of the direction directly.

Let $\mathfrak{W}$ denote the region of all points to which the span from $\mathfrak{o}$ is one. These are the points that satisfy the inequalities
\[- 1 \leq x_1 \leq 1, \ldots - 1 \leq x_n \leq 1\]
in such a way that at least one of the $2n$ equality signs in them holds.

For concordant radial distances there is a simple upper bound on all the distance coefficients.

\Pg{4}Let $\mathfrak{o}_1, \ldots \mathfrak{o}_n$ stand for the $n$ particular points in $\mathfrak{W}$ at which one coordinate in each case, namely either $x_1, \ldots$ or $x_n$, is equal to $1$ and the remaining $n - 1$ coordinates are all zero; and, taking $S(\mathfrak{a}\mathfrak{b})$ to be any concordant radial distances, let $\frac{G}{n}$ be the maximum of the $2n$ quantities:
\[S(\mathfrak{o}\mathfrak{o}_1), \ldots S(\mathfrak{o}\mathfrak{o}_n); \quad S(\mathfrak{o}_1\mathfrak{o}), \ldots S(\mathfrak{o}_n\mathfrak{o}).\]
Then the following theorem holds:

{\centering \emph{Every distance coefficient is $\leq G$.}\par}

For let $w_1, \ldots w_n$, or $\mathfrak{w}$, be any point of the region $\mathfrak{W}$, so that in any case $\operatorname{abs} w_1 \leq 1, \ldots \operatorname{abs} w_n \leq 1$, and then, for $h = 1, \ldots n - 1$, let $\mathfrak{w}_h$ denote in each case the point whose coordinates $x_1, \ldots x_h$ agree with those of $\mathfrak{w}$ and whose remaining coordinates are all zero. By repeatedly using the property of concordant radial distances we have:
\[S(\mathfrak{o}\mathfrak{w}) \leq S(\mathfrak{o}\mathfrak{w}_1) + S(\mathfrak{w}_1\mathfrak{w}_2) + \cdots + S(\mathfrak{w}_{n-1}\mathfrak{w}).\]
On the right there are $n$ radial distances; in the $h$\textsuperscript{th} $(h = 1, \ldots n)$, the second point has, among its $n$ relative coordinates with respect to the first point, the $h$\textsuperscript{th} equal to $w_h$ and the rest all zero. The two points are thus identical or distinct according as $w_h = 0$ or $\gtrless 0$, and in the latter case the direction from the first to the second point is $\mathfrak{o}\mathfrak{o}_h$ for positive $w_h$ and $\mathfrak{o}_h\mathfrak{o}$ for negative $w_h$. By the rule at the end of \Go{\Here-5}{2.}, since $\operatorname{abs} w_h \leq 1$, the $h$\textsuperscript{th} of these radial distances is thus $\leq \frac{G}{n}$, and the sum on the right is therefore $\leq G$.

\setcounter{footnote}{0}\PaperStart{7}{4. Continuity of concordant radial distances}
\SecTitle{4.}{Continuity of concordant radial distances.}

{\itshape Concordant radial distances $S(\mathfrak{a}\mathfrak{b})$ form a continuous function of the coordinates of the point $\mathfrak{b}$ as well as of those of the point $\mathfrak{a}$.\par}

For let $S(\mathfrak{a}\mathfrak{b})$ and $S(\mathfrak{a}\mathfrak{c})$ be any two radial distances with the same first point but with two \emph{distinct} second points, and suppose, say, that $S(\mathfrak{a}\mathfrak{c}) \geq S(\mathfrak{a}\mathfrak{b})$. By the property of concordant radial distances the difference $S(\mathfrak{a}\mathfrak{c}) - S(\mathfrak{a}\mathfrak{b})$ is then $\leq S(\mathfrak{b}\mathfrak{c})$. But by the theorem in \Go{\Here-6}{3.} and the rule at the end of \Go{\Here-5}{2.}, the radial distance $S(\mathfrak{b}\mathfrak{c})$ is $\leq GE(\mathfrak{b}\mathfrak{c})$. Since, moreover, the spans satisfy $E(\mathfrak{c}\mathfrak{b}) = E(\mathfrak{b}\mathfrak{c})$, it follows that in either case the absolute value of the difference \Pg{5}$S(\mathfrak{a}\mathfrak{c}) - S(\mathfrak{a}\mathfrak{b})$ will be less than an arbitrarily chosen positive quantity $\sigma$ as long as the absolute values of the relative coordinates of $\mathfrak{c}$ with respect to $\mathfrak{b}$ are all less than $\varepsilon = \frac{\sigma}{G}$, and this is just what it means for $S(\mathfrak{a}\mathfrak{b})$ to be continuous as a function of the coordinates of $\mathfrak{b}$. The continuity of $S(\mathfrak{a}\mathfrak{b})$ as a function of the coordinates of $\mathfrak{a}$ then follows from the simple observation that a function $S^*(\mathfrak{a}\mathfrak{b})$ related to the function $S(\mathfrak{a}\mathfrak{b})$ by the \Example{27}functional equation $S^*(\mathfrak{a}\mathfrak{b}) = S(\mathfrak{b}\mathfrak{a})$ also gives concordant radial distances.

\setcounter{footnote}{0}\PaperStart{8}{5. On sets of points with infinitely many points}
\SecTitle{5.}{On sets of points with infinitely many points.}

An infinite sequence of points
\[\mathfrak{p}_0, \; \mathfrak{p}_1, \; \mathfrak{p}_2, \ldots\]
with the property that for every positive quantity $\varepsilon$ there is an \Example{40}index $l$ such that the spans from $\mathfrak{p}_l$ to all the subsequent points
\[\mathfrak{p}_{l+1}, \; \mathfrak{p}_{l+2}, \; \ldots\]
are $< \varepsilon$ converges to a definite \emph{limiting point}. For the assumption says that, when a suitable index $l$ is taken for $\varepsilon$, the values of each of the $n$ coordinates at $\mathfrak{p}_{l+1}, \mathfrak{p}_{l+2}, \ldots$ differ by less than $\varepsilon$ from its value at $\mathfrak{p}_l$, and so each of the $n$ coordinates, taken separately, converges to a definite limit in the given sequence of points.

By a \emph{\Example{64}set of points} we mean a union, well defined in some way, of points that are all distinct. A \emph{\Example{36}point of accumulation} of a set of points is any point $\mathfrak{p}$, whether it belongs to the set or not, with the property that, however small a positive quantity $\varepsilon$ is chosen, the set of points contains at least one point distinct from $\mathfrak{p}$ with a span $< \varepsilon$ from $\mathfrak{p}$.

A set of points with a finite number of points always admits just one ordering by the principle that, of two points, the one that comes first is always the one in which a smaller quantity first appears in the sequence of coordinates $x_1, \ldots x_n$. That is, a point $a_1, \ldots a_n$ is listed before all other points $b_1, \ldots b_n$ for which the first nonzero one of the differences $b_1 - a_1, \ldots b_n - a_n$ is positive.

{\itshape A set of points that contains infinitely many points in a given cube with a finite edge has at least \Pg{6}one point of accumulation in the cube. \textup{(A theorem of Weierstrass.)}\par}

For the proof we will use an unending sequence of increasing positive integers
\[\Omega_0 = 1, \; \Omega_1, \; \Omega_2, \; \ldots,\]
which must begin with 1 and in which each succeeding number must be a multiple of the one before it, as, for example, in the sequence of all powers of 2 from the zeroth on.

Let $P$ be the set of points, and let infinitely many of its points lie in the cube with $\mathfrak{p}_0$ as its center and edge $2t$. Divide the interval from $-t$ to $t$, of width $2t$, into $\Omega_1$ adjoining intervals, each of width $\frac{2t}{\Omega_1}$, and take each of these intervals to include both its endpoints. If each of the $n$ relative coordinates of an undetermined point $\mathfrak{x}$ with respect to the point $\mathfrak{p}_0$ is restricted to a single one of these $\Omega_1$ intervals, the region defined for $\mathfrak{x}$ is then a cube with edge $\frac{2t}{\Omega_1}$, in which all points therefore have a span $\leq \frac{t}{\Omega_1}$ from the center. Since there are $\Omega_1$ intervals to choose from, there are $\Omega_1^n$ such cubes with edge $\frac{2t}{\Omega_1}$ in all, and together they make up exactly the initial cube, though they also have points in common. Now since the given set of points $P$ was assumed to have infinitely many of its points in this first cube, it must also contain infinitely many points in one or more of the \Example{15}limited number of new cubes whose union makes up the first one. Let us determine all the new cubes for which this happens and select one cube from among them by a definite rule, for example by ordering the centers of the cubes as above by the values of their coordinates, taking the numbering of the coordinates into account, and then choosing the cube whose center comes first in this order. Let $\mathfrak{p}_1$ be the center of the selected cube with edge $\frac{2t}{\Omega_1}$.

Now just as $\mathfrak{p}_1$ was found from $\mathfrak{p}_0$ and the quantity $2t$ for the given set of points $P$, using the ratio $\Omega_1 : 1$, so by the same procedure a definite point $\mathfrak{p}_2$ \Pg{7}can be found from $\mathfrak{p}_1$ and $\frac{2t}{\Omega_1}$ using the ratio $\Omega_2 : \Omega_1$, and so on. A definite rule thus defines an unending sequence of points:
\[\mathfrak{p}_0, \; \mathfrak{p}_1, \; \mathfrak{p}_2, \; \ldots.\]
For every index $l$ in question, the spans from $\mathfrak{p}_l$ to $\mathfrak{p}_{l+1}, \mathfrak{p}_{l+2} \ldots$ are then always $< \frac{t}{\Omega_l}$. As the numbers $\Omega_0, \Omega_1, \Omega_2, \ldots$ keep increasing, this makes the sequence $\mathfrak{p}_0, \mathfrak{p}_1, \mathfrak{p}_2, \ldots$ converge to a definite limiting point $\mathfrak{p}$. The span from $\mathfrak{p}$ to $\mathfrak{p}_l$ is then always $\leq \frac{t}{\Omega_l}$, since obviously it cannot be any definite quantity $> \frac{t}{\Omega_l}$; and since this holds for $l = 0$ as well, $\mathfrak{p}$ is a point in the initial cube. By the way each point $\mathfrak{p}_l$ is determined, the set of points $P$ contains infinitely many points, including points distinct from $\mathfrak{p}$, with a span $\leq \frac{t}{\Omega_l}$ from $\mathfrak{p}_l$, and by what we have just seen their span from $\mathfrak{p}$ is then certainly $\leq \frac{2t}{\Omega_l}$. Since $\frac{2t}{\Omega_l}$ becomes smaller than any positive quantity $\varepsilon$ as the index $l$ increases, this shows that $\mathfrak{p}$ is a point of accumulation of the set of points $P$.

\setcounter{footnote}{0}\PaperStart{9}{6. Lower bound for concordant distance coefficients}
\SecTitle{6.}{Lower bound for concordant distance coefficients.}

The region of points at a span of one from the origin, $\mathfrak{W}$, divides at once into $2n$ regions, each of which is defined by one equation and $2n - 2$ inequalities. The expression that covers all these $2n$ regions is
\[x_h = \vartheta_h, \quad -1 \leq x_{h_1} \leq 1, \quad \ldots -1 \leq x_{h_{n-1}} \leq 1,\]
where $h$ denotes one of the numbers $1, \ldots n$, $h_1, \ldots h_{n-1}$ the remaining numbers, and $\vartheta_h$ either $1$ or $-1$.

We now divide these regions further. Let $\Omega$ denote an arbitrary positive integer. Divide the interval from $-1$ to $1$ into $\Omega$ adjoining intervals each of width $\frac{2}{\Omega}$, and let each of the symbols $w_{h_1}, \ldots w_{h_{n-1}}$, independently of the others, run through all the midpoints of these $\Omega$ intervals, that is, the quantities
\[-1 + \frac{1}{\Omega}, \quad -1 + \frac{3}{\Omega}, \ldots 1 - \frac{3}{\Omega}, \quad 1 - \frac{1}{\Omega};\]
further, let $\vartheta_{h_1}, \ldots \vartheta_{h_{n-1}}$ each be chosen afresh as either $1$ or $-1$. Then the resulting $2n(2\Omega)^{n-1}$ regions in all, given \Pg{8}by
\[x_h = \vartheta_h, \quad 0 \leq \vartheta_{h_1}(x_{h_1} - w_{h_1}) \leq \frac{1}{\Omega}, \; \ldots \; 0 \leq \vartheta_{h_{n-1}}(x_{h_{n-1}} - w_{h_{n-1}}) \leq \frac{1}{\Omega},\]
together make up exactly the region $\mathfrak{W}$. Each of the subregions constructed here is such that the span from any point in it to any other never exceeds $\frac{1}{\Omega}$. Moreover, each of these regions contains one of the $2n\Omega^{n-1}$ points
\[x_h = \vartheta_h, \quad x_{h_1} = w_{h_1}, \; \ldots \; x_{h_{n-1}} = w_{h_{n-1}};\]
so any point $\mathfrak{x}$ in $\mathfrak{W}$ has a span $\leq \frac{1}{\Omega}$ from at least one of these particular points, which are finite in number, and then by \Go{\Here-7}{4.} the radial distance $S(\mathfrak{o}\mathfrak{x})$ from the origin $\mathfrak{o}$ to $\mathfrak{x}$ certainly will not fall short of the radial distance from $\mathfrak{o}$ to this particular point by more than $\frac{G}{\Omega}$. This argument concerns concordant radial distances.

Now let us find, among these particular points, which are finite in number, those to which the radial distance from $\mathfrak{o}$ is smallest; call these points $(\mathfrak{p}_\Omega)$ and let $S(\mathfrak{o}\mathfrak{p}_\Omega)$ be their radial distance from $\mathfrak{o}$. Then for any point $\mathfrak{x}$ in $\mathfrak{W}$ we have:
\[S(\mathfrak{o}\mathfrak{x})\Sic{2} \geq S(\mathfrak{o}\mathfrak{p}_\Omega) - \frac{G}{\Omega}.\]

Now consider the infinite sequence of groups of points
\[(\mathfrak{p}_1), \; (\mathfrak{p}_2), \; (\mathfrak{p}_3), \; \ldots\]
for all positive integers $\Omega$. There are only two possibilities. Either only a finite number of distinct points occur in these groups, in which case at least one of these points must recur infinitely often, and let $\mathfrak{p}$ be such a point. Or else these groups define a set of points with infinitely many points. Then by \Go{\Here-8}{5.}, since all these points belong to a cube with a finite edge, there must be at least \emph{one} point of accumulation of these points, and let $\mathfrak{p}$ now denote such a point. In both cases $\mathfrak{p}$ then has the property that, whatever integer $\Omega$ and positive quantity $\varepsilon$ may be chosen, even if the groups are considered only from the $\Omega$\textsuperscript{th} onward, they still contain at least one point at a span $< \varepsilon$ from $\mathfrak{p}$. Since the span from $\mathfrak{o}$ to this point will be one, because it belongs to $\mathfrak{W}$, it follows that for $\mathfrak{p}$ we have $1 - \varepsilon < E(\mathfrak{o}\mathfrak{p}) < 1 + \varepsilon$; and further, for every point $\mathfrak{x}$ in $\mathfrak{W}$, we must have:
\[S(\mathfrak{o}\mathfrak{x}) > S(\mathfrak{o}\mathfrak{p}) - G\left(\frac{1}{\Omega} + \varepsilon\right).\]
\Pg{9}Now $E(\mathfrak{o}\mathfrak{p})$ and $S(\mathfrak{o}\mathfrak{p})$ denote definite values. If the first were different from one, $\varepsilon$ could be chosen so small that a contradiction would arise here; so $\mathfrak{p}$ also belongs to $\mathfrak{W}$ and is therefore certainly distinct from $\mathfrak{o}$. If, further, for some particular point $\mathfrak{x}$ in $\mathfrak{W}$ we had $S(\mathfrak{o}\mathfrak{p}) > S(\mathfrak{o}\mathfrak{x})$, then $\Omega$ could be chosen so large and $\varepsilon$ so small that a contradiction would arise in the second of these relations. So for every point $\mathfrak{x}$ in $\mathfrak{W}$ we must have:
\[S(\mathfrak{o}\mathfrak{x}) \geq S(\mathfrak{o}\mathfrak{p}).\]

Now since $\mathfrak{p}$ is distinct from $\mathfrak{o}$, by the very first stipulation in \Go{\Here-4}{1.} $S(\mathfrak{o}\mathfrak{p})$ must be nonzero and positive, and so there is certainly a strictly positive quantity $g$ such that the radial distances $S(\mathfrak{o}\mathfrak{x})$ for all points $\mathfrak{x}$ in $\mathfrak{W}$, that is, the distance coefficients, are all $\geq g$. (Cf. \Go{\Here-32}{29.})

The theorem in \Go{\Here-6}{3.} and this result now lead to the following inequalities, which we will use often:
\[g E(\mathfrak{a}\mathfrak{b}) \leq S(\mathfrak{a}\mathfrak{b}) \leq G E(\mathfrak{a}\mathfrak{b}),\]
or:
\[\frac{1}{G} S(\mathfrak{a}\mathfrak{b}) \leq E(\mathfrak{a}\mathfrak{b}) \leq \frac{1}{g} S(\mathfrak{a}\mathfrak{b}).\]

\setcounter{footnote}{0}\PaperStart{10}{7. The gauge surface and the gauge body of radial distances}
\SecTitle{7.}{The \Example{3}gauge surface and the \Example{4}gauge body of radial distances.}

Let $S(\mathfrak{a}\mathfrak{b})$ again denote arbitrary radial distances. There is then a single point $\mathfrak{x}$ in each direction from the origin $\mathfrak{o}$ for which $S(\mathfrak{o}\mathfrak{x}) = 1$. This point is determined by the requirement that for it $E(\mathfrak{o}\mathfrak{x})$, the span from the origin, must be equal to the reciprocal of the distance coefficient of that direction. Conversely, this makes it possible to infer the corresponding distance coefficient from the position of this point alone, so all the points of this kind in all possible directions from the origin determine all possible distance coefficients and with them all possible values of $S(\mathfrak{a}\mathfrak{b})$. The set of these points $\mathfrak{x}$ for which $S(\mathfrak{o}\mathfrak{x}) = 1$ is called the \emph{gauge \Example{24}surface} of the radial distances $S(\mathfrak{a}\mathfrak{b})$. The region $\mathfrak{W}$ is one particular gauge surface of this kind.

Further, the set of points $\mathfrak{x}$ for which $S(\mathfrak{o}\mathfrak{x}) \leq 1$ is called the \emph{gauge body} of the radial distances $S(\mathfrak{a}\mathfrak{b})$. The gauge surface and the gauge body determine each other, since in each direction from the origin the gauge body contains a single point \Pg{10}of the gauge surface and all points with a span from $\mathfrak{o}$ no greater than that of this one point; in addition, the gauge body contains the origin itself.

Conversely, for every set of points with the property that it contains a single point in each direction from the origin, but does not contain the origin itself, there are uniquely determined radial distances $S(\mathfrak{a}\mathfrak{b})$ with that set of points as their gauge surface.

We will say that a set of points $Q$ \emph{reproduces} about a point $\mathfrak{b}$, in a ratio $t : 1$, a second set of points $P$ about a point $\mathfrak{a}$ (where $t$ is understood to be positive) if the systems of values of the relative coordinates with respect to $\mathfrak{a}$ for the points of $P$, multiplied by $t$, give exactly the systems of values of the relative coordinates with respect to $\mathfrak{b}$ for the points of $Q$. If $\mathfrak{b}$ and $\mathfrak{a}$ are identical, we also say that $Q$ is derived from $P$ by a \emph{dilatation} of the set of points $P$ from $\mathfrak{a}$ in the ratio $t : 1$.

The set of points $\mathfrak{x}$ that satisfy one of the relations
\[S(\mathfrak{a}\mathfrak{x}) = t (\leq t) \text{ or } S(\mathfrak{x}\mathfrak{a}) = t (\leq t),\]
with $\mathfrak{a}$ understood to be a fixed point and $t$ a positive quantity, is called the \emph{surface} (the \emph{body}) of the radial distance $t$ (of the radial distances $\leq t$) \emph{from} the point $\mathfrak{a}$ or \emph{to} the point $\mathfrak{a}$, respectively.

{\itshape The surface of the radial distance $t$ (the body of the radial distances $\leq t$) from a point $\mathfrak{a}$ reproduces about $\mathfrak{a}$, in the ratio $t : 1$, the gauge surface (the gauge body) of the radial distances about the origin.\par}

If a point $\mathfrak{a}$ is held fixed, then to every point $\mathfrak{x}$ there corresponds a definite point $\mathfrak{x}^*$ that has the same relative coordinates with respect to $\mathfrak{a}$ as $\mathfrak{a}$ has with respect to $\mathfrak{x}$. Then $S(\mathfrak{x}^*\mathfrak{a}) = S(\mathfrak{a}\mathfrak{x})$. The relation between $\mathfrak{x}$ and $\mathfrak{x}^*$ is mutual; $\mathfrak{x}^*$ is called the point \emph{symmetric} to $\mathfrak{x}$ with respect to $\mathfrak{a}$. The point $\mathfrak{x}^*$ is distinct from $\mathfrak{a}$ if $\mathfrak{x}$ is, and then the direction $\mathfrak{a}\mathfrak{x}^*$ depends only on the direction $\mathfrak{a}\mathfrak{x}$; two such directions are called \emph{opposite}. Finally, two sets of points are said to be symmetric to each other with respect to $\mathfrak{a}$ if one consists exactly of the points symmetric to the points of the other with respect to $\mathfrak{a}$.

{\itshape The surface of the radial distance $t$ (the body of the radial distances $\leq t$) to a point $\mathfrak{a}$ is symmetric to the surface \Pg{11}of the radial distance $t$ (the body of the radial distances $\leq t$) from the point $\mathfrak{a}$, with respect to $\mathfrak{a}$.\par}

A set of points that is symmetric to itself with respect to a point $\mathfrak{a}$ is said to have the point $\mathfrak{a}$ as its \emph{center}.

For $S(\mathfrak{a}\mathfrak{b})$ and $S(\mathfrak{b}\mathfrak{a})$ always to be equal for arbitrary points $\mathfrak{a}$ and $\mathfrak{b}$ is obviously equivalent to requiring that any two opposite directions always have the same distance coefficient. This will be the case if and only if the gauge surface of the radial distances is symmetric to itself with respect to the origin, that is, has the origin as its center.

\setcounter{footnote}{0}\PaperStart{11}{8. The gauge body of concordant radial distances}
\SecTitle{8.}{The gauge body of concordant radial distances.}

From now on in this chapter we will speak only of concordant radial distances. By \Go{\Here-10}{7.}, arbitrary radial distances are always fully determined by their gauge surface alone. It is clear then that the gauge surface of concordant radial distances must have special properties.

\AtKey{\Here-sub-8-I}I. If $\mathfrak{a}$ and $\mathfrak{b}$, with coordinates $a_1, \ldots a_n$ and $b_1, \ldots b_n$, are two distinct points, then the region of points with coordinates of the form
\[(1 - t)a_1 + tb_1, \ldots (1 - t)a_n + tb_n\]
is called the \emph{straight line} through $\mathfrak{a}$ and $\mathfrak{b}$, and the region of those points of this straight line for which $1 - t \geq 0$ and $t \geq 0$ both hold is called the \emph{segment} joining $\mathfrak{a}$ and $\mathfrak{b}$ (also the segment $\mathfrak{a}\mathfrak{b}$ or the segment from $\mathfrak{a}$ to $\mathfrak{b}$).

We will use formulas here of the form
\[\alpha\mathfrak{a} + \cdots = \cdots + \varkappa\mathfrak{k},\]
in which $\mathfrak{a}, \ldots \mathfrak{k}$ are symbols for points and $\alpha, \ldots \varkappa$ are quantities such that their sum on each \Example{96}side of the equation has the same value; a formula of this kind is always to stand for the system of $n$ equations that we get from it by replacing all the symbols for the points, once by the first, $\ldots$, once by the $n$\textsuperscript{th} coordinate of each point.

The properties of radial distances $S(\mathfrak{a}\mathfrak{b})$ are then, in brief, as follows: We are to have $S(\mathfrak{a}\mathfrak{b}) = 0$ if $\mathfrak{b} - \mathfrak{a} = 0$, $S(\mathfrak{a}\mathfrak{b}) > 0$ if $\mathfrak{b} - \mathfrak{a}$ is not $= 0$, and further $S(\mathfrak{c}\mathfrak{d}) = tS(\mathfrak{a}\mathfrak{b})$ if $\mathfrak{d} - \mathfrak{c} = t(\mathfrak{b} - \mathfrak{a})$ with $t > 0$.

\Pg{12}For concordant radial distances the gauge body now has the following character:

{\itshape If any two points belong to the gauge body, the same is true of every point of the segment joining them.\par}

For let $\mathfrak{y}$ and $\mathfrak{z}$ be any two distinct points in the gauge body and $\mathfrak{w} = (1 - t)\mathfrak{y} + t\mathfrak{z}$ any point of the segment joining them, so that $t$ is $\geq 0$ and $\leq 1$; further, let $\mathfrak{v}$ be the point for which $\mathfrak{v} - \mathfrak{o} = (1 - t)(\mathfrak{y} - \mathfrak{o})$, so that we also have $\mathfrak{w} - \mathfrak{v} = t(\mathfrak{z} - \mathfrak{o})$. Then by the property of concordant radial distances we have
\[S(\mathfrak{o}\mathfrak{w}) \leq S(\mathfrak{o}\mathfrak{v}) + S(\mathfrak{v}\mathfrak{w}),\]
and by the property of radial distances in general we have
\[S(\mathfrak{o}\mathfrak{v}) = (1 - t)S(\mathfrak{o}\mathfrak{y}), \quad S(\mathfrak{v}\mathfrak{w}) = tS(\mathfrak{o}\mathfrak{z}).\]
Now by the assumption about $\mathfrak{y}$ and $\mathfrak{z}$ we have
\[S(\mathfrak{o}\mathfrak{y}) \leq 1, \quad S(\mathfrak{o}\mathfrak{z}) \leq 1,\]
and so it also follows that $S(\mathfrak{o}\mathfrak{w}) \leq (1 - t) + t = 1$. --- If $S(\mathfrak{o}\mathfrak{y}) < 1$, $S(\mathfrak{o}\mathfrak{z}) < 1$, so that neither $\mathfrak{y}$ nor $\mathfrak{z}$ lies on the gauge surface, then this also holds for every single point of the segment joining $\mathfrak{y}$ and $\mathfrak{z}$.

Conversely, if the gauge body of radial distances $S(\mathfrak{a}\mathfrak{b})$ has the property that for any two points $\mathfrak{y}$ and $\mathfrak{z}$ that belong to it but not to the gauge surface, every single point of the segment joining $\mathfrak{y}$ and $\mathfrak{z}$ always belongs to the gauge body, then the radial distances are concordant.

For if for any three particular points $\mathfrak{a}$, $\mathfrak{b}$, $\mathfrak{c}$ we ever had
\[S(\mathfrak{a}\mathfrak{c}) > S(\mathfrak{a}\mathfrak{b}) + S(\mathfrak{b}\mathfrak{c}),\]
then, since the properties of radial distances are to hold, $\mathfrak{a}$ and $\mathfrak{c}$ would certainly have to be distinct from $\mathfrak{b}$, and the directions $\mathfrak{a}\mathfrak{b}$ and $\mathfrak{b}\mathfrak{c}$ would also have to be different. We could choose a positive quantity $\tau$ such that
\[S(\mathfrak{a}\mathfrak{c}) > \tau > S(\mathfrak{a}\mathfrak{b}) + S(\mathfrak{b}\mathfrak{c}),\]
and if $\mathfrak{v}$ and $\mathfrak{w}$ were the points for which we had
\[\mathfrak{v} - \mathfrak{o} = \frac{1}{\tau}(\mathfrak{b} - \mathfrak{a}), \quad \mathfrak{w} - \mathfrak{v} = \frac{1}{\tau}(\mathfrak{c} - \mathfrak{b}),\]
then $\mathfrak{v}$ would be distinct from $\mathfrak{o}$ and $\mathfrak{w}$, and by the property of radial distances we would have
\[S(\mathfrak{o}\mathfrak{w}) > 1\Sic{3}, \quad S(\mathfrak{o}\mathfrak{v}) + S(\mathfrak{v}\mathfrak{w}) < 1.\]
\Pg{13}At the same time $t = \frac{S(\mathfrak{v}\mathfrak{w})}{S(\mathfrak{o}\mathfrak{v}) + S(\mathfrak{v}\mathfrak{w})}$ would be $> 0$ and $< 1$, and for the points $\mathfrak{y}$ and $\mathfrak{z}$ satisfying the formulas
\[\mathfrak{y} - \mathfrak{o} = \frac{\mathfrak{v} - \mathfrak{o}}{1 - t}, \quad \mathfrak{z} - \mathfrak{o} = \frac{\mathfrak{w} - \mathfrak{v}}{t}\]
we would find
\[S(\mathfrak{o}\mathfrak{y}) = S(\mathfrak{o}\mathfrak{v}) + S(\mathfrak{v}\mathfrak{w}), \quad S(\mathfrak{o}\mathfrak{z}) = S(\mathfrak{o}\mathfrak{v}) + S(\mathfrak{v}\mathfrak{w});\]
these points would be distinct because they would lie in the different directions $\mathfrak{a}\mathfrak{b}$ and $\mathfrak{b}\mathfrak{c}$ from $\mathfrak{o}$, and they would belong to the gauge body and not to the gauge surface; but $\mathfrak{w}$ would be a point of the segment joining them and would not belong to the gauge body. So there would be a contradiction.

\AtKey{\Here-sub-8-II}II. By a \emph{plane} we mean a region of points $x_1, \ldots x_n$ satisfying an equation
\[\beta_0 + \beta_1 x_1 + \cdots + \beta_n x_n = 0\]
in which $\beta_0, \beta_1, \ldots \beta_n$ are arbitrary quantities, the last $n$ of them not all zero. Two planes are called \emph{parallel} if they have equations of this kind with the same quantities $\beta_1, \ldots \beta_n$. To say that a plane \emph{separates} two points is to say that a linear polynomial in $x_1, \ldots x_n$ that vanishes on the plane is positive for the coordinates of one point and negative for those of the other. If a plane separates no two points of a given set of points, we say the plane \emph{does not cut through} the set of points; if, in addition, the plane contains at least one point of the set itself, it is called a \emph{\Example{80}supporting plane} of the set of points.

We will now develop the theorem found above far enough to reach the following result (in \Go{\Here-19}{16.}):

{\itshape The gauge surface of concordant radial distances has at least one supporting plane through each of its points.\par}

We may note already that no such plane will cut through the gauge body either. For if any two opposite directions are chosen that do not belong to the plane, that is, that lead out of it from points in the plane, and $\mathfrak{a}$ and $\mathfrak{b}$ are the points of the gauge surface in these directions from $\mathfrak{o}$, then at least one of these points does not belong to the plane, and let $\mathfrak{a}$ be such a point. Since the plane must not separate $\mathfrak{a}$ and $\mathfrak{b}$, it can contain, of the segment $\mathfrak{a}\mathfrak{b}$, at most the one point $\mathfrak{b}$, and since $\mathfrak{o}$ lies on this segment but is distinct from $\mathfrak{b}$, the plane will therefore not contain $\mathfrak{o}$ either, nor \Pg{14}separate $\mathfrak{o}$ and $\mathfrak{a}$. For it not to cut through the gauge surface is then the same as for it not to separate any point of the gauge surface from $\mathfrak{o}$. Since the gauge body is made up of the segments from $\mathfrak{o}$ to the points of the gauge surface, the plane will then not separate any point of the gauge body from $\mathfrak{o}$ either, and so it will also be a supporting plane of the gauge body. Finally, the only points of the gauge body it can contain are certainly those that also belong to the gauge surface, that is, \emph{for all points $\mathfrak{x}$ of a supporting plane of the gauge surface we will have $S(\mathfrak{o}\mathfrak{x}) \geq 1$.}

\setcounter{footnote}{0}\PaperStart{12}{9. The simplest regions defined by planes}
\SecTitle{9.}{The simplest regions defined by planes.}

\AtKey{\Here-sub-9-I}I. Let a plane be given and let $\mathfrak{a}$, with coordinates $a_1, \ldots a_n$, be a point not belonging to the plane. The equation of the plane can then be put, in one and only one way, in the form
\FA{9-1}\[\alpha - \alpha_1(x_1 - a_1) - \cdots - \alpha_n(x_n - a_n) = 0 \tag{1}\]
with $\alpha > 0$ and
\[\operatorname{abs} \alpha_1 + \cdots + \operatorname{abs} \alpha_n = 1.\]
Let this form be called the \emph{\Example{37}principal form} of the equation of the plane for the point $\mathfrak{a}$. \emph{In this form}, then, \emph{$\alpha$ denotes the smallest possible span from $\mathfrak{a}$ to a point of the plane.} For as long as $\operatorname{abs}(x_1 - a_1), \ldots \operatorname{abs}(x_n - a_n)$ are all $< \alpha$, the left side of \FR{9-1}{(1)} is always positive; but it is zero if, for each nonzero coefficient $\alpha_h$ $(h = 1, \ldots n)$, we take $x_h - a_h = \pm \alpha$ with the sign of $\alpha_h$, and if, for each coefficient that happens to vanish, we choose $x_h$ in any way that satisfies the condition $\operatorname{abs}(x_h - a_h) \leq \alpha$.

If $n$ directions are such that a first point and $n$ further points in these directions from the first point cannot all lie in one and the same plane, the directions are called $n$ \emph{\Example{85}independent directions}.

Let $\mathfrak{a}, \mathfrak{a}_1, \ldots \mathfrak{a}_n$ be any $n + 1$ points that do not all lie in any one plane. Any $n$ of them then always determine a single plane to which they all belong and to which the remaining point does not belong. For the points to have this character they must be distinct, and the directions from $\mathfrak{a}$ to $\mathfrak{a}_1, \ldots \mathfrak{a}_n$ must be $n$ independent directions. Let $a_1, \ldots a_n$; $a^{(k)}_1, \ldots a^{(k)}_n$ $(k = 1, \ldots n)$ be the coordinates of $\mathfrak{a}$ and $\mathfrak{a}_k$ $(k = 1, \ldots n)$. The assumption about the points is then equivalent to the determinant
\Pg{15}\[\begin{vmatrix} a_1^{(1)} - a_1, & \ldots & a_1^{(n)} - a_1 \\ \dots & \dots & \dots \\ \dots & \dots & \dots \\ \dots & \dots & \dots \\ a_n^{(1)} - a_n, & \ldots & a_n^{(n)} - a_n \end{vmatrix}\]
being nonzero. Thus for each point $\mathfrak{x}$, or system of coordinates $x_1, \ldots x_n$, the $n$ equations
\FA{9-2}\[x_h - a_h = y_1(a_h^{(1)} - a_h) + \cdots + y_n(a_h^{(n)} - a_h) \qquad (h = 1, \ldots n) \tag{2}\]
always determine unique values $y_1, \ldots y_n$. By the convention in \Go{\Here-11}{8.} this system of $n$ equations is to be represented by the single formula:
\[\mathfrak{x} - \mathfrak{a} = y_1(\mathfrak{a}_1 - \mathfrak{a}) + \cdots + y_n(\mathfrak{a}_n - \mathfrak{a}).\]

Let \FR{9-1}{(1)} now be the equation of the plane containing the points $\mathfrak{a}_1, \ldots \mathfrak{a}_n$, in its principal form for the point $\mathfrak{a}$. If the expressions \FR{9-2}{(2)} for the relative coordinates of an arbitrary point $\mathfrak{x}$ with respect to $\mathfrak{a}$ are substituted into this equation, its left side, since it vanishes for $\mathfrak{a}_1, \ldots \mathfrak{a}_n$, becomes $(1 - y_1 - \cdots - y_n)\alpha$, and since $\alpha$ is nonzero, the condition for the points $\mathfrak{x}$ in this plane itself takes the form:
\FA{9-3}\[1 - y_1 - \cdots - y_n = 0. \tag{3}\]

\AtKey{\Here-sub-9-II}II. From this and from \FR{9-2}{(2)} it is obvious that for the points of this plane itself the values $y_1, \ldots y_n$ do not depend on which point outside this plane is chosen as $\mathfrak{a}$. The region of those points in this plane that satisfy not only \FR{9-3}{(3)} but also the inequalities
\FA{9-4}\[y_1 \geq 0, \ldots y_n \geq 0 \tag{4}\]
will therefore depend on $\mathfrak{a}_1, \ldots \mathfrak{a}_n$ alone; here these may be any $n$ points through which only one plane can pass. A region formed in this way is called a \emph{\Example{25}surface cell} and the $n$ points $\mathfrak{a}_1, \ldots \mathfrak{a}_n$ on which it is based its \emph{vertices}; in particular, such a region thus lies entirely in a single plane.

By means of the equations
\FA{9-5}\[y_1 = z_1, \quad y_2 = z_2 - z_1, \ldots y_n = z_n - z_{n-1}, \tag{5}\]
whose determinant is 1, conditions \FR{9-3}{(3)} and \FR{9-4}{(4)} for such a region become:
\FA{9-6}\[0 \leq z_1 \leq \cdots \leq z_{n-1} \leq 1, \quad z_n = 1; \tag{6}\]
\Pg{16}here $z_1, \ldots z_n$, just as $y_1, \ldots y_n$ did, are homogeneous linear polynomials in $x_1 - a_1, \ldots x_n - a_n$ with a nonvanishing determinant. Conversely, if $a_1, \ldots a_n$ are any $n$ constants, and $z_1, \ldots z_n$ are expressions of the kind just described in $x_1 - a_1, \ldots x_n - a_n$, then by \FR{9-5}{(5)} these expressions lead to equations like \FR{9-2}{(2)} and hence to a definite set of $n$ points
\[a_1^{(k)}, \ldots a_n^{(k)} \qquad (k = 1, \ldots n)\]
through which only one plane passes, and the inequalities \FR{9-6}{(6)} are then seen to describe exactly the surface cell with these points as vertices.

The region of those points of the surface cell defined by \FR{9-3}{(3)} and \FR{9-4}{(4)} for which $y_h = 0$ also holds, where $h$ denotes any fixed one of the numbers $1, \ldots n$, is called the $h$\textsuperscript{th} \emph{\Example{66}rim piece} of this surface cell. For these points, as follows from \FR{9-2}{(2)}, the values $y_1, \ldots y_n$ do not change if $\mathfrak{a}$ and $\mathfrak{a}_h$ are altered in any way, provided that $\mathfrak{a}, \mathfrak{a}_1, \ldots \mathfrak{a}_n$ do not come to lie together in a plane. This region of points therefore depends only on the $n - 1$ points $\mathfrak{a}_k$ ($k = 1, \ldots n$ except for $h$).

Finally, the region of the points that satisfy the inequalities
\FA{9-7}\[\begin{gathered} y_1 \geq 0, \ldots y_n \geq 0, \\ 1 \geq y_1 + \cdots + y_n\end{gathered} \tag{7}\]
or, what amounts to the same thing, the inequalities
\FA{9-8}\[0 \leq z_1 \leq \cdots \leq z_{n-1} \leq z_n \leq 1 \tag{8}\]
is called simply a \emph{\Example{98}cell}, the point $\mathfrak{a}$ its \emph{apex}, and the surface cell defined by \FR{9-3}{(3)} and \FR{9-4}{(4)} (or by \FR{9-6}{(6)}) its \emph{base}. Obviously such a cell consists of the apex, which is not a point of the plane of the base, and, in each direction from the apex to a point of the base, all the points whose span from the apex is no greater than that of the point of the base. If $\mathfrak{a}$ is held fixed and $\mathfrak{a}_1, \ldots \mathfrak{a}_n$ are changed, but in such a way that they remain distinct from $\mathfrak{a}$ and the directions from $\mathfrak{a}$ to them stay the same, then the totality of directions from $\mathfrak{a}$ to the surface cell with $\mathfrak{a}_1, \ldots \mathfrak{a}_n$ as vertices also remains unchanged.

If we set $1 - y_1 - \cdots - y_n = y$, the formula following equation \FR{9-2}{(2)} can be written:
\[\mathfrak{x} = y\mathfrak{a} + y_1\mathfrak{a}_1 + \cdots + y_n\mathfrak{a}_n.\]
Now the $n + 1$ points $\mathfrak{a}, \mathfrak{a}_1, \ldots \mathfrak{a}_n$ enter this formula in the same way, so that in the cell, too, none of these points is \Pg{17}distinguished in itself. When the cell is viewed this way, these $n + 1$ points are called its vertices. From the last formula and the inequalities \FR{9-7}{(7)} we can see that the points $\mathfrak{x}$ of the cell with vertices $\mathfrak{a}, \mathfrak{a}_1, \ldots \mathfrak{a}_n$, or of the surface cell with vertices $\mathfrak{a}_1, \ldots \mathfrak{a}_n$, or of the $h$\textsuperscript{th} rim piece of this surface cell, have the following property in their respective cases: any plane that does not cut through the set of points
\[\mathfrak{a}, \mathfrak{a}_1, \ldots \mathfrak{a}_n \text{ or } \mathfrak{a}_1, \ldots \mathfrak{a}_n \text{ or } \mathfrak{a}_1, \ldots \mathfrak{a}_{h-1}, \mathfrak{a}_{h+1} \ldots \mathfrak{a}_n\]
also does not cut through the corresponding set of points when $\mathfrak{x}$ is added.

On the other hand, every point $\mathfrak{x}$ that has this property with respect to the planes $y = 0, y_1 = 0, \ldots y_n = 0$, or with respect to all the planes $y = \text{const.}, y_1 = 0, \ldots y_n = 0$, or with respect to all the planes $y = \text{const.}, y_h = \text{const.}, y_1 = 0, \ldots y_{h-1} = 0, y_{h+1} = 0, \ldots y_n = 0$, is a point in the first or second or third of those regions, respectively. It also follows from the preceding remark that the $n + 1$ or $n$ or $n - 1$ points used to derive these regions, and contained in them, are distinguished in such a way that they are uniquely determined by the regions. For example, the surface cell with vertices $\mathfrak{a}_1, \ldots \mathfrak{a}_n$ cannot also be a surface cell with a different system of vertices $\mathfrak{b}_1, \ldots \mathfrak{b}_n$. For if, say, $\mathfrak{a}_h$ did not occur among these latter points, then, since by \FR{9-3}{(3)} and \FR{9-4}{(4)} the equation $y_h = 1$ holds in this surface cell for only \emph{one} point, namely $\mathfrak{a}_h$, the values of $y_h$ at the points $\mathfrak{b}_1, \ldots \mathfrak{b}_n$ would all have to be $< 1$, and then we could specify a plane $y_h = \text{const.}$ that did not cut through the set of points $\mathfrak{b}_1, \ldots \mathfrak{b}_n$ but separated $\mathfrak{a}_h$ from them; hence $\mathfrak{a}_h$ would not belong to the surface cell with vertices $\mathfrak{b}_1, \ldots \mathfrak{b}_n$.

\setcounter{footnote}{0}\PaperStart{13}{10. Cells in the gauge body}
\SecTitle{10.}{Cells in the gauge body.}

The theorem proved in \Go{\Here-sub-8-I}{8. I.} admits the following generalization:

{\itshape Every point of a cell whose apex is at the origin and whose $n$ base vertices are on the gauge surface belongs to the gauge body.\par}

For let $\mathfrak{a}_1, \ldots \mathfrak{a}_n$ be the points on the gauge surface in any $n$ independent directions from $\mathfrak{o}$, so that for them we have:
\[S(\mathfrak{o}\mathfrak{a}_1) = 1, \ldots S(\mathfrak{o}\mathfrak{a}_n) = 1.\]
Then by \Go{\Here-12}{9.} to every point $\mathfrak{x}$ there corresponds a single system of values $y_1, \ldots y_n$ that satisfies \Pg{18}the formula
\[\mathfrak{x} - \mathfrak{o} = y_1(\mathfrak{a}_1 - \mathfrak{o}) + \cdots + y_n(\mathfrak{a}_n - \mathfrak{o}),\]
which combines the $n$ equations. For the points $\mathfrak{o}, \mathfrak{a}_1, \ldots \mathfrak{a}_n$, these systems of values $y_1, \ldots y_n$ can obviously be none other than:
\[0, 0, \ldots 0; \quad 1, 0, \ldots 0; \ldots 0, 0, \ldots 1.\]

The cell with $\mathfrak{o}$ as its apex and $\mathfrak{a}_1, \ldots \mathfrak{a}_n$ as its base vertices is now the region of points $\mathfrak{x}$ for which we have
\[y_1 \geq 0, \ldots y_n \geq 0, \quad y_1 + \cdots + y_n \leq 1.\]
Let $\mathfrak{x}$ be any point of this cell, and for $h = 1, \ldots n - 1$ let $\mathfrak{x}_h$ denote in each case the point for which the first $h$ of the corresponding values $y_1, \ldots y_n$ are the same as for $\mathfrak{x}$, and the rest of these values are all zero. Then by the property of concordant radial distances we have:
\[S(\mathfrak{o}\mathfrak{x}) \leq S(\mathfrak{o}\mathfrak{x}_1) + S(\mathfrak{x}_1\mathfrak{x}_2) + \cdots + S(\mathfrak{x}_{n-1}\mathfrak{x}).\]
Now in the $h$\textsuperscript{th} of the expressions on the right ($h = 1, \ldots n$), the relative coordinates of the second point with respect to the first are equal to the relative coordinates of $\mathfrak{a}_h$ with respect to $\mathfrak{o}$ multiplied by $y_h$; and so, since we are to have $y_h \geq 0$, this expression is $= y_h S(\mathfrak{o}\mathfrak{a}_h) = y_h$. Thus the whole sum on the right is $= y_1 + \cdots + y_n$, which by the last condition written above for the points of the cell is $\leq 1$, and so we have $S(\mathfrak{o}\mathfrak{x}) \leq 1$.

\setcounter{footnote}{0}\PaperStart{14}{11. The gauge surface as the boundary of the gauge body}
\SecTitle{11.}{The gauge surface as the \Example{12}boundary of the gauge body.}

What is meant by a point of accumulation of a set of points was explained in \Go{\Here-8}{5.} A set of points that contains all its own points of accumulation is called \emph{\Example{1}closed}.

With respect to a set of points $P$ given in any way, a given point $\mathfrak{a}$ can be of three kinds\footnote{C. Jordan, Remarques sur les intégrales définies, Journ. de Math., 4. série, tome 8, 1892, p. 72.}. Let $P_1$ denote the set of all points (if there are any) that do not belong to $P$. Next let $P'$ denote the set of all points (if there are any) that are points of accumulation of $P$, and $P_1'$ the set of all points of accumulation of $P_1$ (if there are any). We must allow here for one or two of the sets $P_1, P', P_1'$ having no point at all, which will not disturb \Pg{19}us in what follows; then any given point $\mathfrak{a}$ is simply to be counted as not belonging to the set in question.

Either $\mathfrak{a}$ belongs to the set $P$ but not to the set $P_1'$. Then by the definition of a point of accumulation there is a positive quantity $\varepsilon$ for $\mathfrak{a}$ such that no point with a span $< \varepsilon$ from $\mathfrak{a}$ belongs to $P_1$, so every such point is a point of $P$. In this case $\mathfrak{a}$ is called an \emph{\Example{42}interior} point of $P$ (or a point \emph{in the interior} of $P$). At the same time, every point with a span $< \varepsilon$ from $\mathfrak{a}$ will then be an interior point of $P$.

Or $\mathfrak{a}$ belongs to $P_1$, but not to $P'$. Then there is a positive quantity $\varepsilon$ such that no point with a span $< \varepsilon$ from $\mathfrak{a}$ belongs to $P$, so every such point belongs to $P_1$. In this case $\mathfrak{a}$ is called an \emph{\Example{8}exterior} point of $P$. At the same time, every point with a span $< \varepsilon$ from $\mathfrak{a}$ will then be an exterior point of $P$.

Or finally, $\mathfrak{a}$ belongs to one of the sets $P$, $P_1$ and is at the same time a point of accumulation of the other set. The set of all points $\mathfrak{a}$ of this kind is called the \emph{boundary} of $P$.

It will be shown later (in \Go{\Here-23}{20.}) that, unless $P$ is the set of all possible points, there are always points on the boundary of $P$. But it is already clear that \emph{the boundary of a set of points $P$}, if it exists and has points of accumulation, contains all its own points of accumulation and hence \emph{is always a closed set of points}. For if $\mathfrak{a}$ is an interior or an exterior point of $P$, then, as noted, there is a positive quantity $\varepsilon$ such that the points with a span $< \varepsilon$ from $\mathfrak{a}$ are either all interior or all exterior points of $P$, and in any case are not points on the boundary of $P$. Thus an interior or an exterior point of $P$ can never be a point of accumulation of the boundary of $P$ either, so only points on the boundary itself can be such points of accumulation.

When $P$ is a closed set of points, as it will be in most cases we consider, so that all points of $P'$ are also points of $P$ itself, every single point that does not belong to $P$ is an exterior point of $P$, and the boundary of $P$ consists exactly of those points of $P$ that are points of accumulation of the exterior points of $P$.

The gauge body of concordant radial distances is a closed set of points, and its boundary is exactly the gauge surface. For the gauge body is the region of those points $\mathfrak{x}$ for which $S(\mathfrak{o}\mathfrak{x}) \leq 1$. But by \Go{\Here-7}{4.} the function $S(\mathfrak{o}\mathfrak{x})$ has the property \Pg{20}here that, if $\mathfrak{a}$ denotes any point and $\sigma$ a positive quantity, $\operatorname{abs}(S(\mathfrak{o}\mathfrak{x}) - S(\mathfrak{o}\mathfrak{a})) < \sigma$ remains true as long as the span satisfies $E(\mathfrak{a}\mathfrak{x}) < \frac{\sigma}{G}$. Thus, to begin with, \emph{every} point $\mathfrak{a}$ for which $S(\mathfrak{o}\mathfrak{a}) > 1$ will be an exterior point of the gauge body, never a point on its boundary; so the gauge body is a closed set of points. Further, every point $\mathfrak{a}$ for which $S(\mathfrak{o}\mathfrak{a}) < 1$ will be an interior point of the gauge body. The boundary of the gauge body can now consist only of points of the gauge surface; but every point $\mathfrak{a}$ of the gauge surface belongs to this boundary, since the points in the direction $\mathfrak{o}\mathfrak{a}$ from $\mathfrak{o}$ beyond $\mathfrak{a}$ then do not belong to the gauge body.

The union of a limited number of closed sets of points, and likewise the set of points common to a limited number of closed sets of points, are again closed sets of points; for every point of accumulation of the union is also a point of accumulation of at least one of the \Example{81}subsets, and every point of accumulation of the common set is a point of accumulation of each of the sets that contain it. Since the set of points for which a linear polynomial in $x_1, \ldots x_n$ is $\geq 0$ is obviously closed, it follows that every cell, every surface cell, and every segment is a closed set of points.

If a set of points lies entirely in a plane, as a surface cell does, for example, the boundary of the set also lies entirely in the plane, and there is not a single interior point of the set. Then every point $\mathfrak{a}$ of the set for which there is a positive quantity $\varepsilon$ such that, at least in the plane in which the set lies, every point with a span $< \varepsilon$ from $\mathfrak{a}$ belongs to the set is called an \emph{\Example{43}internal} point of the set; and by the \emph{rim} of the set of points we mean all the points of its boundary that are not internal points of the set.

\setcounter{footnote}{0}\PaperStart{15}{12. A lemma on the boundary of a union of cells}
\SecTitle{12.}{A \Example{39}lemma on the boundary of a union of cells.}

To investigate the gauge surface of concordant radial distances further, we now need a lemma on the boundary of regions that arise as the union of a finite number of cells.

\AtKey{\Here-sub-12-I}I. First, for a single cell $\mathfrak{C}$ and for each point $\mathfrak{x}$ we can give a positive quantity $E(\mathfrak{x}\mathfrak{C})$ of which the following \Pg{21}can be said: In every direction from $\mathfrak{x}$, either the points at a span $< E(\mathfrak{x}\mathfrak{C})$ and $> 0$ from $\mathfrak{x}$ \emph{all} belong to $\mathfrak{C}$, or none of these points belongs to $\mathfrak{C}$.

To see this, let $\mathfrak{a}, \mathfrak{a}_1, \ldots \mathfrak{a}_n$ be the $n + 1$ vertices of the cell $\mathfrak{C}$, and $\alpha, \alpha_1, \ldots \alpha_n$ the smallest spans from these individual points to the plane through the remaining points in each case; further, let $y, y_1, \ldots y_n$ be the values uniquely determined by the point $\mathfrak{x}$ that satisfy the formula
\[\mathfrak{x} = y\mathfrak{a} + y_1\mathfrak{a}_1 + \cdots + y_n\mathfrak{a}_n\]
and have sum $1$. Then the absolute values of $y\alpha, y_1\alpha_1, \ldots y_n\alpha_n$ are the smallest spans from $\mathfrak{x}$ to the planes just named, and each of these quantities itself is in every case $\geq 0$ or $< 0$ according as the corresponding plane does not or does separate $\mathfrak{x}$ from the vertex of $\mathfrak{C}$ not on the plane. We can determine $E(\mathfrak{x}\mathfrak{C})$ in the following way, using the fact that the smallest spans from two points to one and the same plane can never differ by more than the span between the two points.

If $\mathfrak{x}$ does not belong to the cell $\mathfrak{C}$, at least one of the quantities $y\alpha, y_1\alpha_1, \ldots y_n\alpha_n$ is negative. In this case we can take as $E(\mathfrak{x}\mathfrak{C})$ the greatest of the absolute values of the negative quantities among them. For every point with a span $< E(\mathfrak{x}\mathfrak{C})$ from $\mathfrak{x}$ at least one of these quantities is still negative; here $\mathfrak{x}$ is an exterior point of $\mathfrak{C}$.

If $y\alpha, y_1\alpha_1, \ldots y_n\alpha_n$ are all positive for $\mathfrak{x}$, we can take the minimum of these quantities for $E(\mathfrak{x}\mathfrak{C})$, and for every point at a span $\leq E(\mathfrak{x}\mathfrak{C})$ from $\mathfrak{x}$ the corresponding quantities will still all be $\geq 0$; here $\mathfrak{x}$ is an interior point of $\mathfrak{C}$.

Since $y, y_1, \ldots y_n$ have sum $1$ and so cannot all be zero, the only case left is that some of the quantities $y\alpha, y_1\alpha_1, \ldots y_n\alpha_n$ are zero for $\mathfrak{x}$ and the rest are positive. In this case, in every direction from $\mathfrak{x}$ to an interior point of $\mathfrak{C}$, all points with a span from $\mathfrak{x}$ no greater than that of the interior point will likewise be interior points of $\mathfrak{C}$, and all points in the opposite direction from $\mathfrak{x}$ will in each case be exterior points of $\mathfrak{C}$. Then $\mathfrak{x}$ belongs to the boundary of $\mathfrak{C}$, and for $E(\mathfrak{x}\mathfrak{C})$ we can take the least of the nonzero quantities $y\alpha, y_1\alpha_1, \ldots y_n\alpha_n$. The whole boundary of $\mathfrak{C}$ is thus made up of the $n + 1$ surface cells with $n$ of the points $\mathfrak{a}, \mathfrak{a}_1, \ldots \mathfrak{a}_n$ as vertices in each case; these may be called \Pg{22}the \emph{walls}, or one of them the \emph{base} and the others the \emph{\Example{73}side walls} of the cell.

\AtKey{\Here-sub-12-II}II. Let a limited number, $l$, of planes be given, let $\mathfrak{w}$ with coordinates $w_1, \ldots w_n$ be any point, and let $\varepsilon$ be any positive quantity. Then we can find, in the following way, a point $\mathfrak{c}$ at a span $< \varepsilon$ from $\mathfrak{w}$ that does not belong to any of these planes. The planes have $l$ equations:
\[\beta_0 + \beta_1 x_1 + \cdots + \beta_n x_n = 0,\]
and in none of them are $\beta_1, \ldots \beta_n$ all zero. If $l + 1$ distinct values for $x_1$ are considered, there must be at least one among them for which $\beta_0 + \beta_1 x_1$ is nonzero in all those equations in which $\beta_1 \gtrless 0$. If such a value for $x_1$ is held fixed and $l + 1$ distinct values for $x_2$ are then considered, there must be at least one among them for which $\beta_0 + \beta_1 x_1 + \beta_2 x_2$ is nonzero in all those equations in which the two equalities $\beta_1 = 0$, $\beta_2 = 0$ do not both hold, and so on. So one need only let each of the quantities $x_1, \ldots x_n$ separately run through $l + 1$ distinct values such that the absolute values $\operatorname{abs}(x_1 - w_1), \ldots \operatorname{abs}(x_n - w_n)$ are all $< \varepsilon$; and among the $(l + 1)^n$ systems $x_1, \ldots x_n$ thus formed, there will be at least one point $\mathfrak{c}$ of the desired kind.

Again let a limited number of planes be given, let $\mathfrak{b}$ and $\mathfrak{w}$ be two distinct points, and let $\varepsilon$ be a positive quantity $\leq E(\mathfrak{b}\mathfrak{w})$. Then a point $\mathfrak{c}$ can be chosen with a span $< \varepsilon$ from $\mathfrak{w}$ in such a way that the segment $\mathfrak{b}\mathfrak{c}$ does not lie wholly in any of these planes and, except perhaps at $\mathfrak{b}$, contains no point that belongs to two of these planes at once.

For let $\eta_1 = 0$, $\eta_2 = 0$, $\ldots$ be the equations of those of these planes, if there are any, that contain $\mathfrak{b}$, and let $\xi_1 = 0$, $\xi_2 = 0$, $\xi_3 = 0$, $\ldots$ be the equations of the remaining planes, if there are any; further, let $\varkappa_1, \varkappa_2, \varkappa_3, \ldots$ be the values of $\xi_1, \xi_2, \xi_3, \ldots$ at the point $\mathfrak{b}$. The expressions
\[\frac{\xi_1}{\varkappa_1} - \frac{\xi_2}{\varkappa_2}, \quad \frac{\xi_1}{\varkappa_1} - \frac{\xi_3}{\varkappa_3}, \quad \frac{\xi_2}{\varkappa_2} - \frac{\xi_3}{\varkappa_3}, \cdots,\]
as many as can be formed, vanish at the point $\mathfrak{b}$ but not identically, because the planes $\xi_1 = 0$, $\xi_2 = 0$, $\xi_3 = 0$, $\ldots$ are assumed distinct. By what we have just proved, we can now choose a point $\mathfrak{c}$ at a span $< \varepsilon$ from $\mathfrak{w}$ such that none of these expressions, and none of the expressions $\eta_1, \eta_2, \ldots$, vanishes at $\mathfrak{c}$. But since all these expressions vanish at $\mathfrak{b}$, they will then vanish \Pg{23}at no point of the segment $\mathfrak{b}\mathfrak{c}$ distinct from $\mathfrak{b}$, and so no two of the expressions $\xi_1$, $\xi_2$, $\xi_3$, $\ldots$ and $\eta_1$, $\eta_2$, $\ldots$ can vanish together at any such point.

\AtKey{\Here-sub-12-III}III. Now let a region $\mathfrak{P}$ be given as the union of a finite number of cells, $\mathfrak{C}_1$, $\mathfrak{C}_2$, $\ldots$, that is, let $\mathfrak{P}$ be the set of all points that belong to at least one of the cells $\mathfrak{C}_1$, $\mathfrak{C}_2$, $\ldots$.

A point $\mathfrak{a}$ that is an interior point of at least one of the cells $\mathfrak{C}_1$, $\mathfrak{C}_2$, $\ldots$ is always an interior point of $\mathfrak{P}$ as well. Further, if a point $\mathfrak{a}$ is an exterior point of every one of the cells $\mathfrak{C}_1$, $\mathfrak{C}_2$, $\ldots$, let $E(\mathfrak{a}\mathfrak{P})$ be the minimum of the quantities $E(\mathfrak{a}\mathfrak{C}_1)$, $E(\mathfrak{a}\mathfrak{C}_2)$, $\ldots$; then every point at a span $< E(\mathfrak{a}\mathfrak{P})$ from $\mathfrak{a}$ belongs neither to $\mathfrak{C}_1$, nor to $\mathfrak{C}_2$, $\ldots$, and so not to $\mathfrak{P}$ either, and $\mathfrak{a}$ is an exterior point of $\mathfrak{P}$ as well.

Thus a point $\mathfrak{a}$ can certainly belong to the boundary of $\mathfrak{P}$ only if it belongs to the boundary of at least one of the cells $\mathfrak{C}_1$, $\mathfrak{C}_2$, $\ldots$ and is an interior point of none of them. The following theorem is important for the investigations that come next:

{\itshape If a point $\mathfrak{a}$ belongs to the boundary of a region $\mathfrak{P}$ that is the union of a limited number of cells $\mathfrak{C}_1$, $\mathfrak{C}_2$, $\ldots$, then among the walls of these cells that contain $\mathfrak{a}$ there is always at least one in which an internal point belongs to the boundary of $\mathfrak{P}$.\par}

The point $\mathfrak{a}$, as assumed here, cannot be an interior point of any of the cells $\mathfrak{C}_1$, $\mathfrak{C}_2$, $\ldots$ and belongs to the walls of at least one of them. Let $E(\mathfrak{a}\mathfrak{P})$ be the minimum of the quantities $E(\mathfrak{a}\mathfrak{C}_1)$, $E(\mathfrak{a}\mathfrak{C}_2)$, $\ldots$. Then in every direction from $\mathfrak{a}$, either all points at a span $< E(\mathfrak{a}\mathfrak{P})$ from $\mathfrak{a}$ belong to $\mathfrak{P}$, or none of these points belongs to $\mathfrak{P}$. Thus $\mathfrak{a}$ belongs to the boundary of $\mathfrak{P}$ if and only if there is a point $\mathfrak{b}$ at a span $< E(\mathfrak{a}\mathfrak{P})$ from $\mathfrak{a}$ that does not belong to $\mathfrak{P}$. Otherwise $\mathfrak{a}$ will be an interior point of $\mathfrak{P}$. How such a point $\mathfrak{b}$ can be found in the former case will be discussed in \Go{\Here-sub-12-IV}{IV}. For now let us simply assume such a point $\mathfrak{b}$.

By the way the quantity $E(\mathfrak{a}\mathfrak{P})$ was defined, every point in any of the cells $\mathfrak{C}_1$, $\mathfrak{C}_2$, $\ldots$ that do not contain $\mathfrak{a}$, and in the remaining cells at least every point on a wall that does not contain $\mathfrak{a}$, has a span $\geq E(\mathfrak{a}\mathfrak{P})$ from $\mathfrak{a}$. Points with a span $< E(\mathfrak{a}\mathfrak{P})$ from $\mathfrak{a}$ that lie on walls of the cells $\mathfrak{C}_1$, $\mathfrak{C}_2$, $\ldots$ therefore \Pg{24}occur only on walls that also contain $\mathfrak{a}$, and they certainly cannot belong to the rims of these walls unless they lie in at least two distinct planes that contain such walls through $\mathfrak{a}$. Let $\xi_1 = 0$, $\xi_2 = 0$, $\ldots$ be the equations of all the planes that come into consideration here.

Next let $\mathfrak{C}$ be one of the cells $\mathfrak{C}_1$, $\mathfrak{C}_2$, $\ldots$ that contain the point $\mathfrak{a}$, and in the direction from $\mathfrak{a}$ toward any interior point of $\mathfrak{C}$ let $\mathfrak{w}$ be a point at a span $< E(\mathfrak{a}\mathfrak{P})$ from $\mathfrak{a}$, so that it is again an interior point of $\mathfrak{C}$ and therefore of $\mathfrak{P}$ as well. Now the very same properties that $\mathfrak{w}$ has here will hold for any point $\mathfrak{c}$ for which the span satisfies $E(\mathfrak{w}\mathfrak{c}) < E(\mathfrak{w}\mathfrak{C})$ and is at the same time $< E(\mathfrak{a}\mathfrak{P}) - E(\mathfrak{a}\mathfrak{w})$. Within this range, however, by \Go{\Here-sub-12-II}{II}. we can choose $\mathfrak{c}$ so that nowhere on the segment $\mathfrak{b}\mathfrak{c}$, apart from $\mathfrak{b}$, do two of the expressions $\xi_1$, $\xi_2$, $\ldots$ (if there are as many as two) vanish together, and so that none of these expressions vanishes at both $\mathfrak{b}$ and $\mathfrak{c}$.

Now along with $\mathfrak{b}$ and $\mathfrak{c}$, all the points of the segment $\mathfrak{b}\mathfrak{c}$ will have a span $< E(\mathfrak{a}\mathfrak{P})$ from $\mathfrak{a}$ (theorem in \Go{\Here-11}{8.}). On this segment $\xi_1$, $\xi_2$, $\ldots$ certainly vanish only at isolated points. Now if a point with a span $< E(\mathfrak{a}\mathfrak{P})$ from $\mathfrak{a}$ belongs to $\mathfrak{P}$ and $\xi_1$, $\xi_2$, $\ldots$ are all nonzero at it, then by the way the quantity $E(\mathfrak{a}\mathfrak{P})$ was formed, every point with a span $< E(\mathfrak{a}\mathfrak{P})$ from $\mathfrak{a}$ at which none of the expressions $\xi_1$, $\xi_2$, $\ldots$ has a sign different from its sign at the first point, though any of these expressions may be zero, also belongs to $\mathfrak{P}$; it certainly belongs to the cells $\mathfrak{C}_1$, $\mathfrak{C}_2$, $\ldots$ to which the first point belongs. In view of this and of the fact that $\mathfrak{b}$ does not belong to $\mathfrak{P}$ but $\mathfrak{c}$ does belong to $\mathfrak{P}$, it is clear that the point of the segment $\mathfrak{b}\mathfrak{c}$ belonging to $\mathfrak{P}$ with the smallest span from $\mathfrak{b}$ must be one of those points where one of the expressions $\xi_1$, $\xi_2$, $\ldots$ vanishes. If this point is called $\mathfrak{d}$, then $\mathfrak{d}$ belongs to the boundary of $\mathfrak{P}$, because no point of the segment $\mathfrak{d}\mathfrak{b}$ apart from $\mathfrak{d}$ belongs to $\mathfrak{P}$, and, since only one of the expressions $\xi_1$, $\xi_2$, $\ldots$ vanishes at $\mathfrak{d}$, it is an internal point of a \Example{89}wall of the cells $\mathfrak{C}_1$, $\mathfrak{C}_2$, $\ldots$ that also contains $\mathfrak{a}$; this proves the stated theorem.

\AtKey{\Here-sub-12-IV}IV. Whether there is a point $\mathfrak{b}$ at a span $< E(\mathfrak{a}\mathfrak{P})$ from $\mathfrak{a}$ that does not belong to $\mathfrak{P}$ can be decided as follows. If there is such a point $\mathfrak{b}$, every point whose span from $\mathfrak{b}$ is $< E(\mathfrak{b}\mathfrak{P})$ and at the same time $< E(\mathfrak{a}\mathfrak{P}) - E(\mathfrak{a}\mathfrak{b})$ has the same character, and in this range it will always be possible, by \Go{\Here-sub-12-II}{II}., to find a point that lies in none of the planes $\xi_1 = 0$, $\xi_2 = 0$, $\ldots$. \Pg{25}Let $\mathfrak{b}$ itself already be of this kind, so that $\xi_1$, $\xi_2$, $\ldots$ have definite signs at $\mathfrak{b}$.

For a point with a span $< E(\mathfrak{a}\mathfrak{P})$ from $\mathfrak{a}$ to belong to $\mathfrak{C}_1$, or to $\mathfrak{C}_2$, $\ldots$, is equivalent in each case to saying that certain combinations of signs do not occur for certain of the expressions $\xi_1$, $\xi_2$, $\ldots$. All conceivable combinations of signs for $\xi_1$, $\xi_2$, $\ldots$ that are ruled out in this way for $\mathfrak{C}_1$ as well as for $\mathfrak{C}_2$, $\ldots$, taken together, then completely characterize those points at a span $< E(\mathfrak{a}\mathfrak{P})$ from $\mathfrak{a}$ that belong neither to $\mathfrak{C}_1$, nor to $\mathfrak{C}_2$, $\ldots$, and hence not to $\mathfrak{P}$ at all, and that also make none of the expressions $\xi_1$, $\xi_2$, $\ldots$ zero. To tell whether a point like $\mathfrak{b}$ exists, we must therefore form the system of inequalities
\[\pm \xi_1 > 0, \ \pm \xi_2 > 0, \ \ldots\]
for each of these combinations of signs and test whether it is solvable. (Cf. \Go{\Here-22}{19.}) If at least one solvable system is found, then, since these inequalities are homogeneous in the relative coordinates with respect to the point $\mathfrak{a}$, there are points at any desired span from $\mathfrak{a}$ that satisfy the system in question, and thus also points $\mathfrak{b}$ of the kind that let us conclude that $\mathfrak{a}$ belongs to the boundary of $\mathfrak{P}$. If none of these systems is solvable, then $\mathfrak{a}$ is an interior point of $\mathfrak{P}$.

\setcounter{footnote}{0}\PaperStart{16}{13. Approximation to the gauge surface by inscribed surface cells}
\SecTitle{13.}{Approximation to the gauge surface by inscribed surface cells.}

As in \Go{\Here-9}{6.}, let $\Omega$ denote any positive integer. The region of points at span one from the origin, $\mathfrak{W}$, was divided there into the $2n(2\Omega)^{n-1}$ regions given by
\[x_h = \vartheta_h, \quad 0 \leq \vartheta_{h_1}(x_{h_1} - w_{h_1}) \leq \frac{1}{\Omega}, \ \ldots \ 0 \leq \vartheta_{h_{n-1}}(x_{h_{n-1}} - w_{h_{n-1}}) \leq \frac{1}{\Omega};\]
here we are to take for $h$ one of the numbers $1, \ldots n$, then for $h_1$, $\ldots$ $h_{n-1}$ the remaining numbers, for each of the quantities $\vartheta_h$, $\vartheta_{h_1}$, $\ldots$ $\vartheta_{h_{n-1}}$ either $1$ or $-1$, and finally for each of the quantities $w_{h_1}$, $\ldots$ $w_{h_{n-1}}$ any one of the midpoints of the $\Omega$ intervals of width $\frac{2}{\Omega}$ into which the interval from $-1$ to $1$ is divided. Each of these regions is such that the span between any two points in it does not exceed $\frac{1}{\Omega}$. Now if the regions are divided further, this property will still hold for the new regions we introduce.

\Pg{26}Each of these regions now divides very simply into $(n - 1)!$ regions, according to the $(n - 1)!$ possible orders by size of the following expressions at its points:
\[\vartheta_{h_1}(x_{h_1} - w_{h_1}), \ \ldots \ \vartheta_{h_{n-1}}(x_{h_{n-1}} - w_{h_{n-1}}).\]
The region $\mathfrak{W}$ thus divides into the following $n!\,2^n\Omega^{n-1}$ regions in all:
\FA{13-1}\[x_h = \vartheta_h, \ 0 \leq \vartheta_{h_1}(x_{h_1} - w_{h_1}) \leq \cdots \leq \vartheta_{h_{n-1}}(x_{h_{n-1}} - w_{h_{n-1}}) \leq \frac{1}{\Omega}. \tag{1}\]
Here $h$, $h_1$, $\ldots$ $h_{n-1}$ now run through all $n!$ possible permutations of the numbers $1, 2, \ldots n$. By a remark at \FR{9-6}{(6)} in \Go{\Here-12}{9.}, these regions are all \emph{surface cells}; let us call them the surface cells $\mathfrak{E}$; by the way they were formed, they are entirely distinct in their internal points. Let the $n$ rim pieces (cf. \Go{\Here-12}{9.}) of each surface cell $\mathfrak{E}$ be numbered in the order of the inequality signs in the preceding inequalities. For each surface cell $\mathfrak{E}$ and each of its $n$ rim pieces there is then a definite other surface cell that shares exactly this rim piece with it, and hence also the $n - 1$ vertices in it. If the relations \FR{13-1}{(1)} hold for the first surface cell $\mathfrak{E}$, we get the relations for this other surface cell from them, for the first rim piece by putting $-\vartheta_{h_1}$ in place of $\vartheta_{h_1}$, for the second by interchanging $h_1$ and $h_2$, $\ldots$ for the $n - 1$\textsuperscript{th} by interchanging $h_{n-2}$ and $h_{n-1}$, and finally for the $n$\textsuperscript{th} either by replacing $\vartheta_{h_{n-1}}$ in \FR{13-1}{(1)} with $-\vartheta_{h_{n-1}}$ and writing $w_{h_{n-1}} + \frac{2\vartheta_{h_{n-1}}}{\Omega}$ in place of $w_{h_{n-1}}$, or, if it happens that $w_{h_{n-1}} = \vartheta_{h_{n-1}}\left(1 - \frac{1}{\Omega}\right)$, by putting $h_{n-1}$ in place of $h$ and vice versa and introducing $w_h = \vartheta_h\left(1 - \frac{1}{\Omega}\right)$.

Now consider the gauge surface of any concordant radial distances $S(\mathfrak{a}\mathfrak{b})$. From each surface cell $\mathfrak{E}$ let us derive the $n$ points that lie on this gauge surface in the directions from $\mathfrak{o}$ to the $n$ vertices of $\mathfrak{E}$. Since any such $n$ directions are always $n$ independent directions, these new $n$ points can again serve as the vertices of a surface cell; let us call these the surface cells $\mathfrak{S}$. Each such surface cell $\mathfrak{S}$ can in turn serve as the base of a definite cell with $\mathfrak{o}$ as its apex, which we will then call $\mathfrak{o}\mathfrak{S}$. Since the \Example{41}interior points of a cell $\mathfrak{o}\mathfrak{S}$ lie in the directions from $\mathfrak{o}$ to the internal points of $\mathfrak{S}$, or equally to the internal points of the surface cell $\mathfrak{E}$ that leads \Pg{27}to $\mathfrak{S}$, different cells $\mathfrak{o}\mathfrak{S}$ are always entirely distinct in their interior points. Finally, let the region formed by the union of all these cells $\mathfrak{o}\mathfrak{S}$ be called the body $P$. By the theorem in \Go{\Here-13}{10.}, each cell $\mathfrak{o}\mathfrak{S}$ belongs with all its points to the gauge body of the radial distances, and so it follows:

{\itshape The body $P$ is wholly contained in the gauge body.\par}

The theorem in \Go{\Here-sub-12-III}{12. III.} now tells us about the boundary of the body $P$. The boundary of a single cell $\mathfrak{o}\mathfrak{S}$ consists of the base $\mathfrak{S}$ and $n$ side walls; these correspond to the individual rim pieces of $\mathfrak{S}$ in that each is made up of the segments from $\mathfrak{o}$ to the points of one such rim piece. From what was just said about the surface cells $\mathfrak{E}$ and from the way the surface cells $\mathfrak{S}$ were derived from the surface cells $\mathfrak{E}$, it follows that for each cell $\mathfrak{o}\mathfrak{S}$ and each of its $n$ side walls there is always a definite other such cell that shares exactly this side wall with it. Thus an internal point $\mathfrak{a}$ of such a side wall can never belong to the boundary of $P$. For let $\mathfrak{Z}'$ and $\mathfrak{Z}''$ be the cells $\mathfrak{o}\mathfrak{S}$ that share the side wall in question, and let $\mathfrak{c}'$ and $\mathfrak{c}''$ be the vertices of $\mathfrak{Z}'$ and $\mathfrak{Z}''$ that do not lie in the side wall. Then all points at a span $\leq E(\mathfrak{a}\mathfrak{Z}')$ from $\mathfrak{a}$ that are not separated from $\mathfrak{c}'$ by the plane of the side wall belong to $\mathfrak{Z}'$, and all points at a span $\leq E(\mathfrak{a}\mathfrak{Z}'')$ from $\mathfrak{a}$ that are not separated from $\mathfrak{c}''$ by this plane belong to $\mathfrak{Z}''$. Now since $\mathfrak{Z}'$ and $\mathfrak{Z}''$ can have no interior points in common, $\mathfrak{c}'$ and $\mathfrak{c}''$ must be separated by that plane; then every point at a span from $\mathfrak{a}$ that is both $\leq E(\mathfrak{a}\mathfrak{Z}')$ and $\leq E(\mathfrak{a}\mathfrak{Z}'')$ belongs to at least one of the cells $\mathfrak{Z}'$ and $\mathfrak{Z}''$, and hence always to the body $P$, so that $\mathfrak{a}$ is an interior point of $P$.

By the theorem in \Go{\Here-sub-12-III}{12. III.}, only points in the surface cells $\mathfrak{S}$ can now belong to the boundary of $P$. But in every direction from $\mathfrak{o}$ there is always just a single point that belongs to the surface cells $\mathfrak{S}$, and this will certainly be a point of the boundary of $P$, since the points farther out in that direction do not belong to $P$. For if there were distinct points in different surface cells $\mathfrak{S}$ in one and the same direction from $\mathfrak{o}$, the number of these points would in any case be finite. Let $\mathfrak{a}'$ and $\mathfrak{a}''$ be two consecutive points among them in order of their spans from $\mathfrak{o}$, with $\mathfrak{a}'$ the one at the smaller span from $\mathfrak{o}$, and let $\mathfrak{S}'$ and $\mathfrak{S}''$ be surface cells $\mathfrak{S}$ to which these points belong. \Pg{28}Then every point other than $\mathfrak{a}'$ and $\mathfrak{a}''$ on the segment $\mathfrak{a}'\mathfrak{a}''$ would on the one hand not belong to the boundary of $P$, since it would lie in no surface cell $\mathfrak{S}$, but on the other hand it would belong to this boundary, since on a segment from it to any internal point of $\mathfrak{S}'$ all points, apart from the endpoints, would be exterior points of $P$: they would lie in directions from $\mathfrak{o}$ to internal points of $\mathfrak{S}'$ and yet would not belong to the cell $\mathfrak{o}\mathfrak{S}'$.

Thus the boundary of the body $P$ consists of all the surface cells $\mathfrak{S}$, and the union of these surface cells gives a single point in every direction from $\mathfrak{o}$.

\setcounter{footnote}{0}\PaperStart{17}{14. Further approximation to the gauge surface}
\SecTitle{14.}{Further approximation to the gauge surface.}

We will now show that through every vertex of the surface cells $\mathfrak{S}$ there is a plane that does not cut through the body $P$.

Gather all the points that are vertices of surface cells $\mathfrak{S}$ and choose from them, in every possible way, $n$ points that lie in $n$ independent directions from $\mathfrak{o}$; each such set of $n$ points can always serve, together with $\mathfrak{o}$, as the vertices of a cell, but these new cells will no longer be entirely distinct in their interior points. Let the union of all the cells that can be formed in this way be called the body $Q$. The body $Q$ will contain the body $P$ in its entirety and will itself, like it, be contained entirely in the gauge body by the theorem in \Go{\Here-13}{10.}

First of all we must now determine the boundary of $Q$, for which the theorem in \Go{\Here-sub-12-III}{12. III.} is again useful. The individual cells whose union is $Q$ each have as their boundary a base that does not contain $\mathfrak{o}$, together with $n$ side walls. Now an internal point of one of these \emph{side walls} can never belong to the boundary of $Q$; for the plane of such a side wall contains the point $\mathfrak{o}$, and $\mathfrak{o}$ is an interior point of $P$, so the plane cuts through the body $P$. It therefore separates points of $P$, and then also at least two of the base vertices of the cells $\mathfrak{o}\mathfrak{S}$ to which these points belong. But two such vertices, each taken as the $n+1$\textsuperscript{st} vertex in addition to the $n$ vertices in the given side wall, determine two of the cells of $Q$ that have exactly this side wall and no other points in common; and by an argument in \Go{\Here-16}{13.} the internal points of the side wall must then be interior points of the union of these two cells, all the more so of the body $Q$, which includes both cells.

\Pg{29}Let $\mathfrak{o}$, $\mathfrak{a}_1, \ldots \mathfrak{a}_n$ be the vertices of any one of the cells used to derive $Q$. There are then two cases to distinguish for the \emph{base} with vertices $\mathfrak{a}_1, \ldots \mathfrak{a}_n$:

\AtKey{\Here-sub-14-I}I. Either the plane of this base cuts through the body $Q$. Then, since this plane does not contain $\mathfrak{o}$, we can find a point of $Q$ that is separated from $\mathfrak{o}$ by this plane; the point belongs to at least one of the cells whose union is $Q$, and then at least one vertex of the cell must also be separated from $\mathfrak{o}$ by the same plane. Let $\mathfrak{b}$ denote such a vertex; then $\mathfrak{b}$ is one of the vertices of the cells $\mathfrak{S}$. We will now show that the cell with vertices $\mathfrak{b}$, $\mathfrak{a}_1, \ldots \mathfrak{a}_n$ is contained entirely in $Q$. Since this cell has the wall with vertices $\mathfrak{a}_1, \ldots \mathfrak{a}_n$ and no other points in common with the original cell, it follows in turn that no internal point of this wall belongs to the boundary of $Q$ either.

By \Go{\Here-12}{9.}, for any point $\mathfrak{x}$ there are uniquely determined values for which we have
\FA{14-1}\[\begin{aligned} \mathfrak{x} &= y\mathfrak{o} + y_1\mathfrak{a}_1 + \cdots + y_n\mathfrak{a}_n, \\ 1 &= y + y_1 + \cdots + y_n;\end{aligned} \tag{1}\]
let the corresponding values for the point $\mathfrak{b}$ be called $q, q_1, \ldots q_n$. The fact that the plane through $\mathfrak{a}_1, \ldots \mathfrak{a}_n$, that is, the plane $y = 0$, separates the points $\mathfrak{o}$ and $\mathfrak{b}$ is expressed by $q$ being negative; among the quantities $q_1, \ldots q_n$, which together with $q$ sum to $1$, at least one must then be positive. Eliminating the symbol $\mathfrak{o}$ from \FR{14-1}{(1)} and from
\FA{14-2}\[\mathfrak{b} = q\mathfrak{o} + q_1\mathfrak{a}_1 + \cdots + q_n\mathfrak{a}_n \tag{2}\]
gives
\[\mathfrak{x} = \frac{y}{q}\mathfrak{b} + \left(y_1 - q_1\frac{y}{q}\right)\mathfrak{a}_1 + \cdots + \left(y_n - q_n\frac{y}{q}\right)\mathfrak{a}_n,\]
where the sum of the coefficients of the points on the right will again be, as in \FR{14-1}{(1)} and \FR{14-2}{(2)}, equal to the corresponding quantity on the left, and thus $= 1$. The points in the cell with vertices $\mathfrak{b}$, $\mathfrak{a}_1, \ldots \mathfrak{a}_n$ are now characterized by the conditions
\[\frac{y}{q} \geq 0, \quad y_1 - q_1\frac{y}{q} \geq 0, \ldots y_n - q_n\frac{y}{q} \geq 0.\]
Thus, with $h$ standing for any one of the numbers $1, \ldots n$, we have $y_h \geq 0$ if $q_h = 0$; $\frac{y_h}{q_h} \geq \frac{y}{q}$ if $q_h > 0$; $\frac{y_h}{q_h} \leq \frac{y}{q}$ if $q_h < 0$; and finally we also have $\frac{y}{q} \geq 0$.

\Pg{30}Now whenever for a value $k\ (= 1, \ldots n)$ the quantity $q_k$ is nonzero, $\mathfrak{b}$ does not lie in the plane through $\mathfrak{o}$ and the $n - 1$ points other than $\mathfrak{a}_k$ among $\mathfrak{a}_1, \ldots \mathfrak{a}_n$, so the cells used to form $Q$ also include the cell with vertices $\mathfrak{o}$, $\mathfrak{b}$, $\mathfrak{a}_h$ ($h = 1, \ldots n$ except for $k$). To get the conditions for the points of this cell, we eliminate $\mathfrak{a}_k$ from \FR{14-1}{(1)} and \FR{14-2}{(2)}; this gives the formula
\[\begin{gathered} \mathfrak{x} = \left(y - q\frac{y_k}{q_k}\right)\mathfrak{o} + \frac{y_k}{q_k}\mathfrak{b} + \cdots + \left(y_h - q_h\frac{y_k}{q_k}\right)\mathfrak{a}_h + \cdots \\ (h = 1, \ldots n \text{ except for } k).\end{gathered}\]
From it we get for the points of this cell
\[y - q\frac{y_k}{q_k} \geq 0, \quad \frac{y_k}{q_k} \geq 0, \ldots y_h - q_h\frac{y_k}{q_k} \geq 0, \cdots \qquad (h \gtrless k),\]
that is, $\frac{y_k}{q_k} \geq 0$\Sic{4} and $\frac{y_k}{q_k} \geq \frac{y}{q}$, and in addition, for any $h \gtrless k$, if $q_h = 0$, then $y_h \geq 0$; if $q_h > 0$, then $\frac{y_h}{q_h} \geq \frac{y_k}{q_k}$; if $q_h < 0$, then $\frac{y_h}{q_h} \leq \frac{y_k}{q_k}$\Sic{5}.

Now suppose the values $y, y_1, \ldots y_n$ refer to a point $\mathfrak{x}$ in the cell with vertices $\mathfrak{b}$, $\mathfrak{a}_1, \ldots \mathfrak{a}_n$, and let $k$ be one of the values $1, \ldots n$ for which $q_k > 0$ and $\frac{y_k}{q_k}$ is as small as possible. Then the point $\mathfrak{x}$ clearly also belongs to the cell defined above and hence to the body $Q$. Thus the cell with vertices $\mathfrak{b}$, $\mathfrak{a}_1, \ldots \mathfrak{a}_n$ does indeed belong in its entirety to the body $Q$.

\AtKey{\Here-sub-14-II}II. The second possibility for the surface cell with vertices $\mathfrak{a}_1, \ldots \mathfrak{a}_n$ is that the plane of this surface cell does not cut through the body $Q$. Then every point of this surface cell is a point of the boundary of $Q$, since in the direction from $\mathfrak{o}$ to the point there are only exterior points of $Q$ beyond it. Moreover, for every internal point $\mathfrak{x}$ of this surface cell, its plane will always be the \emph{only} plane through $\mathfrak{x}$ that does not cut through $Q$. For we can then always find a positive quantity $\varepsilon$ for $\mathfrak{x}$ such that all points in this plane at a span $< \varepsilon$ from $\mathfrak{x}$ still belong to the surface cell; but the region of points so defined would be cut through by any other plane through $\mathfrak{x}$.

Thus, to find the boundary of $Q$, by the theorem in \Go{\Here-sub-12-III}{12. III.} we must look among all the cells from which $Q$ is derived for those whose base plane does not cut through the finite \Pg{31}set of points made up of all the vertices of the cells $\mathfrak{S}$. The different planes in which these particular cells have their bases are then the \emph{essential} planes for the boundary of $Q$, and they determine this boundary as follows. \emph{First}, every point of the boundary of $Q$ must lie in these planes. Now in every direction from $\mathfrak{o}$ there must be at least one point of the boundary of $Q$; for each of the cells used to form $Q$ that contains any points at all in the direction in question from $\mathfrak{o}$ also has a point of its base in that direction, and of all such points the one at the greatest span from $\mathfrak{o}$ is certainly a point of the boundary of $Q$. Thus, \emph{second}, in every direction from $\mathfrak{o}$ there is at least one point in those planes; of all the points in one and the same direction from $\mathfrak{o}$ that belong to those planes, \emph{third}, the one at the smallest span from $\mathfrak{o}$, and only that one, is a point of the boundary of $Q$, for beyond it there can be no more points of $Q$, since none of those planes cuts through $Q$. If, \emph{fourth}, we require a limited number of planes that together contain every point of the boundary of $Q$ and never cut through $Q$, then the planes in question are clearly sufficient, but none of them can be dispensed with either; for each contains at least one surface cell that belongs wholly to the boundary of $Q$, and, as noted above, the plane is then the only plane through each internal point of that cell that does not cut through $Q$. The set of all points of $Q$ in an \Example{91}essential supporting plane of $Q$ is to be called a \emph{wall} of $Q$.

Now the vertices of the cells $\mathfrak{S}$ must all belong to the \emph{boundary} of $Q$; for they belong to the boundary of the gauge body, the gauge surface, and the gauge body contains the body $Q$. Thus the planes essential to the boundary of $Q$ give, through all the vertices of cells $\mathfrak{S}$, supporting planes to the body $Q$, and, since this body contains the body $P$, to the body $P$ as well.

\setcounter{footnote}{0}\PaperStart{18}{15. Approximation to the gauge surface from outside the gauge body}
\SecTitle{15.}{Approximation to the gauge surface from outside the gauge body.}

The body $P$ was contained entirely in the gauge body. We will now use a \emph{dilatation} (see \Go{\Here-10}{7.}) of the body $P$ from the origin to obtain a body that in turn contains the gauge body.

\Pg{32}Let $\mathfrak{c}$ be any point at span one from $\mathfrak{o}$, and hence in the region $\mathfrak{W}$, and in the direction $\mathfrak{o}\mathfrak{c}$ from $\mathfrak{o}$ let $\mathfrak{b}$ be the point on the boundary of the body $P$ and $\mathfrak{a}$ the point on the gauge surface. We will in any case have $E(\mathfrak{o}\mathfrak{a}) \geq E(\mathfrak{o}\mathfrak{b})$. For the purpose stated we need an upper bound for the ratio $\frac{E(\mathfrak{o}\mathfrak{a})}{E(\mathfrak{o}\mathfrak{b})}$ for an arbitrary choice of direction $\mathfrak{o}\mathfrak{c}$. This ratio will be identical to the ratio of the radial distances $\frac{S(\mathfrak{o}\mathfrak{a})}{S(\mathfrak{o}\mathfrak{b})}$.

From the way the region $\mathfrak{W}$ was divided into the surface cells $\mathfrak{E}$, in a surface cell $\mathfrak{E}$ one coordinate $x_h$ has a fixed value ($1$ or $-1$), while the remaining coordinates are $\leq 1$ in absolute value. In the surface cell $\mathfrak{S}$ derived from $\mathfrak{E}$, the coordinate $x_h$ will likewise have at every point an absolute value no smaller than those of the other coordinates, so that it determines the span from $\mathfrak{o}$. Thus in a surface cell $\mathfrak{S}$ the minimum span from $\mathfrak{o}$ will certainly be attained at one vertex at least (though perhaps at other points as well).

Now in the same surface cell $\mathfrak{S}$ as the point $\mathfrak{b}$ under consideration, let $\mathfrak{v}$ be a vertex at which the span from $\mathfrak{o}$ is a minimum, so that certainly $E(\mathfrak{o}\mathfrak{v}) \leq E(\mathfrak{o}\mathfrak{b})$; then in the direction $\mathfrak{o}\mathfrak{v}$ from $\mathfrak{o}$ let $\mathfrak{w}$ be the point for which $E(\mathfrak{o}\mathfrak{w}) = E(\mathfrak{o}\mathfrak{c}) = 1$ and $\mathfrak{u}$ the point for which $E(\mathfrak{o}\mathfrak{u}) = E(\mathfrak{o}\mathfrak{a})$. It then follows that
\[\frac{E(\mathfrak{o}\mathfrak{u})}{E(\mathfrak{o}\mathfrak{v})} \geq \frac{E(\mathfrak{o}\mathfrak{a})}{E(\mathfrak{o}\mathfrak{b})},\]
which is identical to
\[\frac{S(\mathfrak{o}\mathfrak{u})}{S(\mathfrak{o}\mathfrak{v})} \geq \frac{S(\mathfrak{o}\mathfrak{a})}{S(\mathfrak{o}\mathfrak{b})};\]
further, we will have $S(\mathfrak{o}\mathfrak{u}) \geq S(\mathfrak{o}\mathfrak{v})$. Now since $\mathfrak{w}$ and $\mathfrak{c}$ lie in one and the same surface cell $\mathfrak{E}$, by \Go{\Here-16}{13.} we have $E(\mathfrak{c}\mathfrak{w}) \leq \frac{1}{\Omega}$, where $\Omega$ is the integer that characterizes the surface cells $\mathfrak{E}$. Now the coordinates of $\mathfrak{a}$ are those of $\mathfrak{c}$ multiplied by $E(\mathfrak{o}\mathfrak{a})$, and the coordinates of $\mathfrak{u}$ are those of $\mathfrak{w}$ multiplied by $E(\mathfrak{o}\mathfrak{u})$, and we have $E(\mathfrak{o}\mathfrak{u}) = E(\mathfrak{o}\mathfrak{a})$. So by the property of radial distances we will have
\[E(\mathfrak{a}\mathfrak{u}) = E(\mathfrak{o}\mathfrak{a})\, E(\mathfrak{c}\mathfrak{w}).\]
Since $\mathfrak{a}$ also belongs to the gauge surface, we have $S(\mathfrak{o}\mathfrak{a}) = 1$, so by \Go{\Here-9}{6.} we have $E(\mathfrak{o}\mathfrak{a}) \leq \frac{1}{g}$, and it follows that $E(\mathfrak{a}\mathfrak{u}) \leq \frac{1}{\Omega g}$ and further, by \Go{\Here-9}{6.}, that $S(\mathfrak{a}\mathfrak{u}) \leq \frac{G}{\Omega g}$. Then $S(\mathfrak{o}\mathfrak{u}) \leq S(\mathfrak{o}\mathfrak{a}) + S(\mathfrak{a}\mathfrak{u})$ gives $S(\mathfrak{o}\mathfrak{u}) \leq 1 + \frac{G}{\Omega g}$, and since $\mathfrak{v}$, as a vertex of a surface cell $\mathfrak{S}$, belongs in turn to the gauge \Pg{33}surface, so that $S(\mathfrak{o}\mathfrak{v}) = 1$, we finally have $1 + \frac{G}{\Omega g} \geq \frac{S(\mathfrak{o}\mathfrak{u})}{S(\mathfrak{o}\mathfrak{v})}$, and this last ratio was $\geq \frac{S(\mathfrak{o}\mathfrak{a})}{S(\mathfrak{o}\mathfrak{b})}$. \emph{Thus a dilatation of the body $P$ from the origin in the ratio $1 + \frac{G}{\Omega g} : 1$ gives a body that contains the whole gauge body.} Let this body be called $P_1$.

Further, let $Q_1$ be the body obtained from the body $Q$ by the same dilatation from the origin. Since the body $Q$ contains the body $P$, the body $Q_1$ will contain the body $P_1$ and thus also the gauge body. Under the dilatation the boundary of $Q$ becomes the boundary of $Q_1$. Thus there are a limited number of planes for $Q_1$ that are supporting planes to $Q_1$ and together contain every point of the boundary of $Q_1$, and none of them can be dispensed with for this purpose; \emph{the supporting planes to $Q_1$, however, will be planes that do not cut through the gauge body.}

For a later application, note also that if the gauge body is symmetric with respect to the origin, the body $Q_1$ is symmetric in the same way.

\setcounter{footnote}{0}\PaperStart{19}{16. The supporting planes of the gauge surface}
\SecTitle{16.}{The supporting planes of the gauge surface.}

Using the notation in \Go{\Here-18}{15.}, let $\mathfrak{v}_1$ be the point on the boundary of $P_1$ that comes from the point $\mathfrak{v}$ when $P$ is dilated into $P_1$, so that it lies in the direction $\mathfrak{o}\mathfrak{v}$ from $\mathfrak{o}$ and $S(\mathfrak{o}\mathfrak{v}_1) = 1 + \frac{G}{\Omega g}$. The point $\mathfrak{u}$, for which we had $\frac{S(\mathfrak{o}\mathfrak{u})}{S(\mathfrak{o}\mathfrak{v})} \geq 1$ and $\leq 1 + \frac{G}{\Omega g}$, then necessarily belongs to the segment $\mathfrak{v}\mathfrak{v}_1$. Since $\mathfrak{v}$, as a vertex of a surface cell $\mathfrak{S}$, belongs to the boundary of $Q$, $\mathfrak{v}_1$ will belong to the boundary of $Q_1$, and so at least one of the essential supporting planes of $Q_1$ will pass through $\mathfrak{v}_1$. For one such plane through $\mathfrak{v}_1$, let
\FA{16-1}\[f(\mathfrak{x}) = \beta_0 - \beta_1 x_1 - \cdots - \beta_n x_n \tag{1}\]
be the linear expression in $x_1, \ldots x_n$ that vanishes on it, in \emph{such} a form that
\FA{16-2}\[\operatorname{abs} \beta_1 + \cdots + \operatorname{abs} \beta_n = 1 \tag{2}\]
and $\beta_0 > 0$; the plane does not pass through the origin. Since by \Go{\Here-18}{15.} this plane does not cut through the gauge body, for every point $\mathfrak{x}$ of the gauge body we \Pg{34}will have
\FA{16-3}\[f(\mathfrak{x}) \geq 0 \qquad (S(\mathfrak{o}\mathfrak{x}) \leq 1). \tag{3}\]
If $a_1, \ldots a_n$ are the coordinates of the point $\mathfrak{a}$ and we put $f(\mathfrak{x})$ in the form
\[\beta - \beta_1 (x_1 - a_1) - \cdots - \beta_n (x_n - a_n),\]
then $\beta \geq 0$, since $\mathfrak{a}$ too is a point of the gauge body, and by \Go{\Here-12}{9.} $\beta$ will be the smallest span from $\mathfrak{a}$ to this plane. Now, since the plane passes through $\mathfrak{v}_1$, this span is $\leq E(\mathfrak{a}\mathfrak{v}_1) \leq E(\mathfrak{a}\mathfrak{u}) + E(\mathfrak{u}\mathfrak{v}_1)$, and here by \Go{\Here-18}{15.} we have $E(\mathfrak{a}\mathfrak{u}) \leq \frac{1}{\Omega g}$; moreover, since $\mathfrak{u}$ is a point of the segment $\mathfrak{v}\mathfrak{v}_1$, it follows that
\[E(\mathfrak{u}\mathfrak{v}_1) \leq E(\mathfrak{v}\mathfrak{v}_1) \leq \frac{G}{\Omega g g},\]
since $S(\mathfrak{v}\mathfrak{v}_1) = \frac{G}{\Omega g}$. Finally, then, we have
\FA{16-4}\[0 \leq \beta \leq \frac{1}{\Omega g} \left(1 + \frac{G}{g}\right). \tag{4}\]

Here we have taken a definite positive integer for $\Omega$; $\mathfrak{a}$ is an entirely arbitrary point of the gauge surface, and $\mathfrak{v}$ denotes one of the vertices of the surface cells $\mathfrak{S}$, derived in a certain way from $\mathfrak{a}$. When we choose $\mathfrak{v}$ and the supporting plane through $\mathfrak{v}_1$ for $Q_1$ in all the ways allowed here, the preceding argument assigns to $\mathfrak{a}$ a limited number of quite definite expressions $f(\mathfrak{x})$ that satisfy the conditions in \FR{16-2}{(2)}, \FR{16-3}{(3)}, and \FR{16-4}{(4)}. And now, by the principles set out in \Go{\Here-8}{5.}, we can conclude that at least one supporting plane to the gauge body passes through the point $\mathfrak{a}$.

If we consider the group of expressions $f(\mathfrak{x})$ assigned here for $\Omega = 1$, $\Omega = 2$, and so on, for all positive integer values of $\Omega$, there are only two possibilities. Either only a finite number of different systems $\beta_1, \ldots \beta_n$ occur in all these groups taken together, in which case at least one of them must recur infinitely often in these groups, and let $\varphi_1, \ldots \varphi_n$ be such a system; or infinitely many different systems $\beta_1, \ldots \beta_n$ occur in all these expressions $f(\mathfrak{x})$, in which case, since they always satisfy condition \FR{16-2}{(2)}, so that $\operatorname{abs} \beta_1, \ldots \operatorname{abs} \beta_n$ are certainly $\leq 1$ in them, there must be at least one point of accumulation for these systems, and let $\varphi_1, \ldots \varphi_n$ now denote such a point. In both cases, then, however we choose a positive quantity $\varepsilon$ and a positive integer $\Omega$, even if we start with the $\Omega$\textsuperscript{th} of those groups, there is still at least one expression $f(\mathfrak{x})$ in them whose coefficients $\beta_1, \ldots \beta_n$ satisfy \Pg{35}the conditions
\FA{16-5}\[\operatorname{abs}(\varphi_1 - \beta_1) < \varepsilon, \ldots \operatorname{abs}(\varphi_n - \beta_n) < \varepsilon. \tag{5}\]
From this, first, by \FR{16-2}{(2)} we get
\[1 - n\varepsilon < \operatorname{abs} \varphi_1 + \cdots + \operatorname{abs} \varphi_n < 1 + n\varepsilon.\]
Since the sum between these bounds has a definite value but $\varepsilon$ can be taken arbitrarily small, this sum cannot differ from 1. So at least one of the quantities $\varphi_1, \ldots \varphi_n$ is nonzero, and thus
\[- \varphi_1(x_1 - a_1) - \cdots - \varphi_n(x_n - a_n) = 0\]
represents a definite plane through the point $\mathfrak{a}$.

Now if $\mathfrak{x}$ is any fixed point of the gauge body, it follows from $E(\mathfrak{a}\mathfrak{x}) \leq E(\mathfrak{a}\mathfrak{o}) + E(\mathfrak{o}\mathfrak{x}) \leq \frac{2}{g}$ (cf. 6) that the absolute values of the coordinates of $\mathfrak{x}$ with respect to $\mathfrak{a}$ are all $\leq \frac{2}{g}$; it then follows from \FR{16-3}{(3)}, \FR{16-4}{(4)}, and \FR{16-5}{(5)} that for the point $\mathfrak{x}$ the left-hand side of the equation just written must be
\[\geq - \frac{1}{\Omega g}\left(1 + \frac{G}{g}\right) - \frac{2n\varepsilon}{g}.\]
Now this side has a definite value for $\mathfrak{x}$, but $\Omega$ can be taken arbitrarily large here and $\varepsilon$ arbitrarily small. So the value in question cannot be negative and is therefore $\geq 0$. Thus we have indeed found a supporting plane to the gauge body through the point $\mathfrak{a}$, which was an entirely arbitrary point of the gauge surface.

\setcounter{footnote}{0}\PaperStart{20}{17. Nowhere concave surfaces}
\SecTitle{17.}{Nowhere concave surfaces.}

\AtKey{\Here-sub-17-I}I. Let a point $\mathfrak{e}$ and a set of points $F$ with the following properties be given:

(A.) \emph{In every direction from $\mathfrak{e}$ there is to be at least one point of $F$} (we mean a point with definite finite coordinates, distinct from $\mathfrak{e}$, for a direction requires two distinct points, cf. 2).

{\itshape (B.) Through every point of $F$ there is to be at least one plane that does not cut through the set of points $F$.\par}

\emph{Under these assumptions the point $\mathfrak{e}$ certainly does not belong to $F$}; for otherwise there would also have to be a plane through $\mathfrak{e}$ that does not cut through $F$. But if we take any two opposite directions \Pg{36}that do not lie in this plane and find two points of $F$ in these directions from $\mathfrak{e}$, the plane would separate these points and so cut through $F$. This shows at the same time that there can be no plane at all through $\mathfrak{e}$ that does not cut through $F$, and we now see \emph{that in one and the same direction from $\mathfrak{e}$ there can never be more than one point of $F$ either.} For if there were two distinct points of $F$ in the same direction from $\mathfrak{e}$, $\mathfrak{v}$ and $\mathfrak{w}$, suppose that from $\mathfrak{e}$ we come to $\mathfrak{v}$ before $\mathfrak{w}$, and let $\mathfrak{w}^*$ be a point of $F$ in the direction opposite to $\mathfrak{e}\mathfrak{w}$, starting from $\mathfrak{e}$. Then, contrary to assumption (B.), every plane through $\mathfrak{v}$ would cut through the set of points $F$; for by what we have just seen, this would happen whenever the plane contained the point $\mathfrak{e}$, and otherwise the plane would certainly meet the segment $\mathfrak{w}\mathfrak{w}^*$, on which $\mathfrak{e}$ and $\mathfrak{v}$ lie, only at the point $\mathfrak{v}$, and would separate at least $\mathfrak{w}$ and $\mathfrak{w}^*$ from each other.

Let $\mathfrak{e} F$ now denote the set of points made up of all the segments from $\mathfrak{e}$ to the points of $F$. Any plane through a point of $F$ that does not cut through $F$ will not cut through $\mathfrak{e} F$ either (cf. the last remarks in \Go{\Here-11}{8.}).

A set of points $F$ with the two properties given above is to be called a \emph{nowhere concave surface about the point $\mathfrak{e}$}.

\AtKey{\Here-sub-17-II}II. By the results in \Go{\Here-19}{16.}, the gauge surface of concordant radial distances is always a nowhere concave surface about the origin. Conversely, we now have the theorem:

{\itshape Every nowhere concave surface about the origin can serve as a gauge surface for concordant radial distances.\par}

For let $F$ be any nowhere concave surface about the origin; since by \Go{\Here-sub-17-I}{I}. it consists of one point in each direction from the origin, it is by \Go{\Here-10}{7.} the gauge surface for uniquely determined radial distances $S(\mathfrak{a}\mathfrak{b})$, and we must now show that because of the special assumption on $F$ these radial distances must be concordant. Let $\mathfrak{u}$ be any point of $F$; a supporting plane to $F$ through $\mathfrak{u}$ always has the property that at any point $\mathfrak{x}$ of this plane we have $S(\mathfrak{o}\mathfrak{x}) \geq 1$ and hence $S(\mathfrak{o}\mathfrak{x}) \geq S(\mathfrak{o}\mathfrak{u})$. For the moment, let us say that every supporting plane to $F$ through $\mathfrak{u}$, and every plane parallel to one of these, \emph{belongs} to the direction $\mathfrak{o}\mathfrak{u}$; none of these planes contains the direction $\mathfrak{o}\mathfrak{u}$. The nature of radial distances then gives the following:

If $\mathfrak{a}$ and $\mathfrak{b}'$ are any two distinct points and we draw through $\mathfrak{b}'$ a plane belonging to the direction $\mathfrak{a}\mathfrak{b}'$, then for any \Pg{37}point $\mathfrak{b}$ in this plane the inequality $S(\mathfrak{a}\mathfrak{b}) \geq S(\mathfrak{a}\mathfrak{b}')$ holds. Further, since a plane and a straight line are each symmetric with respect to each of their points, we may add: If $\mathfrak{c}$ is any point in the direction $\mathfrak{a}\mathfrak{b}'$ from $\mathfrak{a}$ beyond $\mathfrak{b}'$, then for every point $\mathfrak{b}$ in a plane drawn through $\mathfrak{b}'$\Sic{6} and belonging to the direction $\mathfrak{a}\mathfrak{b}'$ (or $\mathfrak{b}'\mathfrak{c}$), we have $S(\mathfrak{b}\mathfrak{c}) \geq S(\mathfrak{b}'\mathfrak{c})$.

Now if $\mathfrak{a}$, $\mathfrak{b}$, $\mathfrak{c}$ are any three points, with $\mathfrak{b}$ distinct from $\mathfrak{a}$ and $\mathfrak{c}$, the inequality
\[S(\mathfrak{a}\mathfrak{c}) \leq S(\mathfrak{a}\mathfrak{b}) + S(\mathfrak{b}\mathfrak{c})\]
holds in any case if we already have $S(\mathfrak{a}\mathfrak{c}) \leq S(\mathfrak{a}\mathfrak{b})$ or $S(\mathfrak{a}\mathfrak{c}) \leq S(\mathfrak{b}\mathfrak{c})$. But if
\[S(\mathfrak{a}\mathfrak{c}) > S(\mathfrak{a}\mathfrak{b}), \quad S(\mathfrak{a}\mathfrak{c}) > S(\mathfrak{b}\mathfrak{c}),\]
draw a plane belonging to the direction $\mathfrak{a}\mathfrak{c}$ through $\mathfrak{b}$; since such a plane never contains the direction in question, it will meet the straight line through $\mathfrak{a}$ and $\mathfrak{c}$ at a definite point $\mathfrak{b}'$. Then $\mathfrak{b}'$ must be distinct from $\mathfrak{c}$ and cannot lie in the direction $\mathfrak{a}\mathfrak{c}$ from $\mathfrak{a}$ beyond $\mathfrak{c}$ either, for otherwise we would have $S(\mathfrak{a}\mathfrak{b}) \geq S(\mathfrak{a}\mathfrak{b}') \geq S(\mathfrak{a}\mathfrak{c})$; and likewise $\mathfrak{b}'$ must be distinct from $\mathfrak{a}$ and cannot lie in the direction $\mathfrak{c}\mathfrak{a}$ from $\mathfrak{c}$ beyond $\mathfrak{a}$ either, for otherwise we would have $S(\mathfrak{b}\mathfrak{c}) \geq S(\mathfrak{b}'\mathfrak{c}) \geq S(\mathfrak{a}\mathfrak{c})$. So $\mathfrak{b}'$ is a point distinct from $\mathfrak{a}$ and $\mathfrak{c}$ on the segment $\mathfrak{a}\mathfrak{c}$, and by the above we have
\[S(\mathfrak{a}\mathfrak{b}) \geq S(\mathfrak{a}\mathfrak{b}'), \quad S(\mathfrak{b}\mathfrak{c}) \geq S(\mathfrak{b}'\mathfrak{c}).\]
Now since the directions $\mathfrak{a}\mathfrak{b}'$, $\mathfrak{b}'\mathfrak{c}$, $\mathfrak{a}\mathfrak{c}$ are identical, we have by the property of radial distances
\[S(\mathfrak{a}\mathfrak{b}') + S(\mathfrak{b}'\mathfrak{c}) = S(\mathfrak{a}\mathfrak{c}),\]
so that here too it follows that
\[S(\mathfrak{a}\mathfrak{b}) + S(\mathfrak{b}\mathfrak{c}) \geq S(\mathfrak{a}\mathfrak{c}).\]

{\itshape This now makes the nature of the functional conditions in \Go{\Here-4}{1.} as clear as can be.\par}

\AtKey{\Here-sub-17-III}III. For nowhere concave surfaces, however, the following remains to be done: Let a nowhere concave surface $F$ about a point $\mathfrak{e}$ be given; we are to specify all possible points $\mathfrak{f}$ such that $F$ is a nowhere concave surface about $\mathfrak{f}$.

Since the second of the properties assumed for $F$ in \Go{\Here-sub-17-I}{I}. is independent of the point $\mathfrak{e}$, the only question here is which points $\mathfrak{f}$ have the property that there are points of $F$ in \emph{every} direction from them. Now suppose first that $\mathfrak{f}$ denotes a point that does \Pg{38}not belong to the set of points $\mathfrak{e} F$, or else a point of $F$ itself. Then in the direction $\mathfrak{e}\mathfrak{f}$ from $\mathfrak{f}$ there is no point of $F$, so $F$ does not satisfy the same conditions with respect to $\mathfrak{f}$ as it does with respect to $\mathfrak{e}$.

By what was proved in \Go{\Here-sub-17-II}{II}. there are definite concordant radial distances $S(\mathfrak{a}\mathfrak{b})$ for which $F$ appears as the surface of the radial distance one from $\mathfrak{e}$. By the theorem in \Go{\Here-14}{11.}, $F$ is therefore the boundary of the set of points $\mathfrak{e} F$. Further, the spans between points in $\mathfrak{e} F$ will not go beyond a definite quantity, not beyond $\frac{2}{g}$, if $g$ denotes a positive lower bound for the quotients $\frac{S(\mathfrak{a}\mathfrak{b})}{E(\mathfrak{a}\mathfrak{b})}$. Now let $\mathfrak{f}$ be any point of the set of points $\mathfrak{e} F$ but not of $F$ itself; then in every direction from $\mathfrak{f}$ all points at a span $> \frac{2}{g}$ from $\mathfrak{f}$ will certainly no longer belong to $\mathfrak{e} F$. Now it will be proved later (in \Go{\Here-23}{20.}) that for any set of points that does not consist of all possible points, on every segment from any point of the set to any point that does not belong to it there is always at least one point of the boundary of the set. So in the case we are now considering there must be at least one point of $F$ in every direction from $\mathfrak{f}$.

The set of points $\mathfrak{f}$ for which $F$ is a nowhere concave surface about $\mathfrak{f}$ thus coincides with the set of interior points of $\mathfrak{e} F$, and so the set of points $\mathfrak{e} F$, which apart from its interior points consists only of the points of $F$ itself, is completely determined by $F$ alone and does not depend on the point $\mathfrak{e}$ at all. Now a set of points $F$ is to be called simply a \emph{nowhere concave surface} if it is a nowhere concave surface about a suitably chosen point $\mathfrak{e}$, and the set of points $\mathfrak{e} F$, completely determined by the surface alone, is to be called a \emph{\Example{56}nowhere concave body}.

\setcounter{footnote}{0}\PaperStart{21}{18. Everywhere convex surfaces}
\SecTitle{18.}{\Example{83}Everywhere convex surfaces.}

A nowhere concave surface is to be called \emph{everywhere convex} if every supporting plane to the surface has only \emph{one} point in common with it. This condition can also be expressed in another way.

Let $F$ be a nowhere concave surface about a point $\mathfrak{e}$. If there is a supporting plane to $F$ that contains two distinct points of $F$, \Pg{39}then any third point on the segment joining them, on the one hand, belongs to the set of points $\mathfrak{e} F$ by the theorem in \Go{\Here-11}{8.} and, on the other hand, because it lies in a supporting plane of $\mathfrak{e} F$, certainly does not belong to the interior points of $\mathfrak{e} F$, and so belongs to $F$ again. Thus there are three points of $F$ in a straight line. Conversely, if there are three points on a nowhere concave surface $F$ that lie in a straight line, then among them there is a point from which the other two lie in opposite directions, and a supporting plane to $F$ through this point must then contain the other two points so as not to separate them, and thus contains more than just one point of $F$. So a nowhere concave surface is everywhere convex if and only if there are no three points on it in a straight line.

Now suppose the gauge surface of radial distances $S(\mathfrak{a}\mathfrak{b})$ is everywhere convex. If $\mathfrak{u}$ is any point of the gauge surface, then a supporting plane to the surface through $\mathfrak{u}$ contains no second point of the surface, and so for every point $\mathfrak{x}$ of such a plane distinct from $\mathfrak{u}$ we have $S(\mathfrak{o}\mathfrak{x}) > S(\mathfrak{o}\mathfrak{u})$. The arguments in \Go{\Here-20}{17.} then show that for any three points $\mathfrak{a}$, $\mathfrak{b}$, $\mathfrak{c}$, with $\mathfrak{b}$ distinct from $\mathfrak{a}$ and $\mathfrak{c}$ and with the directions $\mathfrak{a}\mathfrak{b}$ and $\mathfrak{b}\mathfrak{c}$ distinct, the inequality
\[S(\mathfrak{a}\mathfrak{c}) < S(\mathfrak{a}\mathfrak{b}) + S(\mathfrak{b}\mathfrak{c})\]
always holds.

Conversely, suppose concordant radial distances are given for which the equality sign in the inequality
\[S(\mathfrak{a}\mathfrak{c}) \leq S(\mathfrak{a}\mathfrak{b}) + S(\mathfrak{b}\mathfrak{c})\]
holds \emph{only} if either $\mathfrak{b}$ is identical to $\mathfrak{a}$ or $\mathfrak{c}$, or the directions $\mathfrak{a}\mathfrak{b}$ and $\mathfrak{b}\mathfrak{c}$ are identical. Then the gauge surface of these radial distances is necessarily everywhere convex. For by \Go{\Here-11}{8.}, if we now consider any two distinct points of the gauge surface (which at the same time always lie in distinct directions from $\mathfrak{o}$), it would follow that the radial distance from the origin is $< 1$ for any third point of the segment joining them, and hence no three points on the gauge surface ever lie in a straight line.

\setcounter{footnote}{0}\PaperStart{22}{19. Appendix on linear inequalities}
\SecTitle{19.}{Appendix on linear inequalities.}

Let us also explain here how to solve an arbitrary system of finitely many linear inequalities, a subject closely connected with the investigations of this chapter and one we will need to know on several occasions later, in particular in the seventh chapter.

\AtKey{\Here-sub-19-I}\Pg{40}{\itshape I. Let a finite number of expressions $\xi_1$, $\xi_2$, $\ldots$ be given, each of the form
\[U_1 x_1 + \cdots + U_n x_n\]
with arbitrary constants $U_1, \ldots U_n$. We are to determine all systems $x_1, \ldots x_n$ that satisfy the system of inequalities
\FA{19-1}\[\xi_1 \geq 0,\ \xi_2 \geq 0,\ \ldots. \tag{1}\]
\par}

It is enough to consider the case in which the \Example{49}linear forms $\xi_1$, $\xi_2$, $\ldots$ include $n$ independent ones. For if the greatest number of independent forms among them is $= h < n$, let $y_1, \ldots y_h$ be $h$ independent forms among them. We can then find $n - h$ further linear forms in $x_1, \ldots x_n$, say $y_{h+1}, \ldots y_n$, so that $y_1, \ldots y_n$ are $n$ independent forms and can thus be introduced as new variables in place of $x_1, \ldots x_n$. The system \FR{19-1}{(1)} then depends on $y_1, \ldots y_h$ alone, and if we set aside the remaining new variables, whose values are not affected at all by this system, \FR{19-1}{(1)} is now a system with as many independent linear forms as variables.

Suppose, then, that among the forms $\xi_1$, $\xi_2$, $\ldots$ there are $n$ independent ones. We leave aside here the obvious solution $x_1 = 0, \ldots x_n = 0$ of \FR{19-1}{(1)}, counting as an \emph{\Example{93}actual} solution only a solution of \FR{19-1}{(1)} other than this one. Now if $x_1 = a_1, \ldots x_n = a_n$, or $\Alpha$, is an actual solution of \FR{19-1}{(1)}, and $\xi_1(\Alpha)$, $\xi_2(\Alpha)$, $\ldots$ are the values of $\xi_1$, $\xi_2$, $\ldots$ for this solution, then by the assumption on $\xi_1$, $\xi_2$, $\ldots$ at least one of these values must be nonzero and hence positive. It then follows that
\[x_1 = \tau a_1,\ \ldots\ x_n = \tau a_n,\]
which we will denote by $\tau \Alpha$ and call a \emph{multiple} of $\Alpha$, is again an actual solution of \FR{19-1}{(1)} for every positive value of $\tau$, but will not be a solution of \FR{19-1}{(1)} for any negative value of $\tau$. Two actual solutions that are multiples of each other are to count as \emph{not \Example{92}essentially different}. If, further, $\Alpha$, or $x_1 = a_1, \ldots x_n = a_n$, and $\Beta$, or $x_1 = b_1, \ldots x_n = b_n$, are two actual solutions of \FR{19-1}{(1)}, then
\[x_1 = a_1 + b_1,\ \ldots\ x_n = a_n + b_n,\]
which we will denote by $\Alpha + \Beta$ and call the \emph{sum} of $\Alpha$ and $\Beta$, is also an actual solution of \FR{19-1}{(1)}.

\Pg{41}An actual solution of \FR{19-1}{(1)} is to be called an \emph{\Example{9}extreme} solution if it cannot be represented as the sum of two essentially different solutions of \FR{19-1}{(1)}.

First we can show the following: If an actual solution $\Alpha$ of \FR{19-1}{(1)} is such that $n - 1$ linearly independent forms among $\xi_1$, $\xi_2$, $\ldots$ vanish for it, then the solution is certainly an extreme solution. For if $\Alpha$ is to be the sum of two actual solutions $\Alpha'$ and $\Alpha''$, then as $\xi$ runs through the individual forms $\xi_1$, $\xi_2$, $\ldots$, we must always have $\xi(\Alpha) = \xi(\Alpha') + \xi(\Alpha'')$. And since we are assuming $\xi(\Alpha') \geq 0$ and $\xi(\Alpha'') \geq 0$, whenever $\xi(\Alpha) = 0$ we must also have $\xi(\Alpha') = 0$ and $\xi(\Alpha'') = 0$. So all the forms $\xi_1$, $\xi_2$, $\ldots$ that are zero for $\Alpha$ must also vanish for $\Alpha'$ and $\Alpha''$. But since these forms are to include $n - 1$ independent ones, and such forms by vanishing impose quite definite ratios on $x_1, \ldots x_n$, both $\Alpha'$ and $\Alpha''$ must then be multiples of $\Alpha$, so $\Alpha'$ and $\Alpha''$ cannot be essentially different actual solutions of \FR{19-1}{(1)}.

Now let $\Alpha$, or $x_1 = a_1, \ldots x_n = a_n$, be an actual solution of \FR{19-1}{(1)} such that the greatest number of linearly independent forms among those of $\xi_1$, $\xi_2$, $\ldots$ that are zero for $\Alpha$ is $< n - 1$; let $m$ be this number. We must allow $m$ to have the value zero, that is, for none of the equality signs in \FR{19-1}{(1)} to hold for $\Alpha$. Now choose $n$ independent forms among $\xi_1$, $\xi_2$, $\ldots$ in such a way that they include $m$ forms that vanish for $\Alpha$; let these forms be called $\eta_1, \ldots \eta_m$, and the rest of the selected forms $\zeta_1, \ldots \zeta_{n-m}$. These $n$ forms can be introduced as new variables in place of $x_1, \ldots x_n$, and then all the forms $\xi_1$, $\xi_2$, $\ldots$ that are zero for $\Alpha$ depend only on $\eta_1, \ldots \eta_m$. Since by assumption $n - m$ is at least 2 here, we can certainly assign to $\zeta_1, \ldots \zeta_{n-m}$ values that are neither all zero nor in any way proportional to the values $\zeta_1(\Alpha), \ldots \zeta_{n-m}(\Alpha)$; if at the same time we set $\eta_1 = 0, \ldots \eta_m = 0$, we get in this way a definite system $x_1 = d_1, \ldots x_n = d_n$ for which all the forms $\xi_1$, $\xi_2$, $\ldots$ that are zero for $\Alpha$ also vanish, but which is not a multiple of the system $\Alpha$. For systems of the form
\[x_1 = a_1 + l d_1,\ \ldots\ x_n = a_n + l d_n,\]
each of the inequalities \FR{19-1}{(1)} in which the equality sign holds for \Pg{42}the system $\Alpha$ now becomes $0 = 0$, whereas every other one takes the form $\alpha + l\delta \geq 0$, with $\alpha$ always $> 0$; and in at least one case $\delta$ must be nonzero, for the values of $\delta$ include in particular the values of $\zeta_1, \ldots \zeta_{n-m}$ for the system $d_1, \ldots d_n$. Since the number of these expressions $\alpha + l\delta$ is finite, there will therefore be one or two values of $l$ for which all these expressions are still $\geq 0$ but at least one of them is $= 0$. With such a value of $l$ the system
\[a_1 + l d_1,\ \ldots\ a_n + l d_n\]
is then an actual solution $\Beta$ of \FR{19-1}{(1)} for which at least $m + 1$ linearly independent forms among $\xi_1$, $\xi_2$, $\ldots$ vanish and for which, in particular, all of these forms that are zero for $\Alpha$ vanish.

Now if fewer than $n - 1$ linearly independent forms among $\xi_1$, $\xi_2$, $\ldots$ are zero for $\Beta$, we can find by the same method an actual solution $\Gamma$ of \FR{19-1}{(1)} for which every one of these forms that is zero for $\Beta$ vanishes, along with at least one further form. It is now evident that in the end we will also be able to find an actual solution $\Psi$ of \FR{19-1}{(1)} for which $n - 1$ linearly independent forms among $\xi_1$, $\xi_2$, $\ldots$ are zero, which will therefore be an extreme solution by what was shown above, and for which, in particular, all the forms that vanish for $\Alpha$ vanish.

Then for the systems $\Alpha - \mu\Psi$, where $\mu$ is any quantity, each of the inequalities \FR{19-1}{(1)} in which the equality sign holds for $\Alpha$ will again become $0 = 0$, and every other such inequality will take the form $\alpha - \mu\psi \geq 0$, where $\alpha$ is always $> 0$ and $\psi$ is always $\geq 0$ and in at least one case $> 0$. There is then a definite positive value of $\mu$ for which the expressions $\alpha - \mu\psi$ are all still $\geq 0$ but at least one of them is $= 0$. With this value $\mu$, $\Alpha - \mu\Psi = \Alpha_1$ is then an actual solution of \FR{19-1}{(1)} for which at least $m + 1$ linearly independent forms among $\xi_1$, $\xi_2$, $\ldots$ are zero.

It follows from $\Alpha = \mu\Psi + \Alpha_1$ that in the case now under consideration $\Alpha$ is not an extreme solution, and finally, by reasoning from smaller to larger values of $m$, that the solution $\Alpha$ can be represented as the sum of at most $n - m$ actual solutions, each of which makes $n - 1$ linearly independent forms among $\xi_1$, $\xi_2$, $\ldots$ zero.

\Pg{43}There can be only a limited number of essentially different extreme solutions; for if we select $n - 1$ independent forms from $\xi_1$, $\xi_2$, $\ldots$ in all possible ways and set them equal to zero, each time this determines \emph{one} system of ratios among $x_1, \ldots x_n$. If, then, the values of $\xi_1$, $\xi_2$, $\ldots$ for coordinates $x_1, \ldots x_n$ with these ratios do not include both positive and negative values, there are extreme solutions of \FR{19-1}{(1)} with these ratios of $x_1, \ldots x_n$, and in this way we must be able to find a multiple of every extreme solution of \FR{19-1}{(1)} that may exist.

A system of essentially different extreme solutions of \FR{19-1}{(1)} in which every such solution is represented by a multiple is to be called a \emph{\Example{88}complete system of extreme solutions} of \FR{19-1}{(1)}. The expression for the most general solution of \FR{19-1}{(1)} is now $\sum \mu \Psi$, where in this sum $\Psi$ runs through a complete system of extreme solutions of \FR{19-1}{(1)} and the coefficients $\mu$ in it take arbitrary nonnegative values. ---

Whether a finite number of inequalities of the more general form
\FA{19-2}\[U_0 + U_1 x_1 + \cdots + U_n x_n \geq 0 \tag{2}\]
(in which a constant term also occurs) can all be satisfied at once depends on whether the system of homogeneous inequalities we derive from them in the $n + 1$ variables $x_0, x_1, \ldots x_n$,
\FA{19-3}\[U_0 x_0 + U_1 x_1 + \cdots + U_n x_n \geq 0, \tag{3}\]
has solutions in which $x_0 > 0$; this can always be decided without difficulty from the expression for the most general solution of \FR{19-3}{(3)}.

\AtKey{\Here-sub-19-II}II. Let $\xi_1$, $\xi_2$, $\ldots$ again be a finite number of homogeneous linear polynomials in $x_1, \ldots x_n$, and let there again be $n$ independent ones among these expressions. The extreme solutions of \FR{19-1}{(1)} also let us decide whether the system of inequalities
\FA{19-4}\[\xi_1 > 0, \quad \xi_2 > 0, \ldots \tag{4}\]
admits a solution. It will clearly be necessary and sufficient for this that there be extreme solutions of \FR{19-1}{(1)} at all, and that not a single one of the forms $\xi_1$, $\xi_2$, $\ldots$ vanish for all the extreme solutions without exception.

\emph{We will now determine whether in the system of inequalities}
\Pg{44}\FA{19-1b}\[\xi_1 \geq 0, \quad \xi_2 \geq 0, \ldots \tag{1}\]
\emph{one inequality or another is a consequence of the others.} Let us assume here that the system \FR{19-4}{(4)} admits a solution. If it does not, then the system \FR{19-1b}{(1)} certainly also implies equations; for certain forms $\xi_1$, $\xi_2$, $\ldots$ then vanish for all extreme solutions of \FR{19-1b}{(1)} that may exist, and hence for every solution of \FR{19-1b}{(1)}. Let the greatest number of linearly independent forms among \emph{these} forms be $n - k$; if there are any actual solutions of \FR{19-1b}{(1)} at all, as we will in any case assume, then $k > 0$. Now from the forms $\xi_1$, $\xi_2$, $\ldots$ choose $n$ independent ones, $z_1, \ldots z_n$, so that the last $n - k$ of them belong to the forms that vanish for every solution of \FR{19-1b}{(1)}; then the system \FR{19-1b}{(1)} implies the equations $z_{k+1} = 0, \ldots z_n = 0$, and if $z_1, \ldots z_n$ are introduced as new variables in place of $x_1, \ldots x_n$, some of the inequalities \FR{19-1b}{(1)} become $0 = 0$ when we use these equations, and the rest give a system of inequalities in $z_1, \ldots z_k$ with solutions for which all the left-hand sides of the system are $> 0$.

Now if the system \FR{19-4}{(4)} admits a solution, there can be no linear form $\varphi$ in $x_1, \ldots x_n$ that vanishes for all extreme solutions of \FR{19-1b}{(1)} but does not vanish identically. For if $x_1 = a_1, \ldots x_n = a_n$ denotes any solution of \FR{19-4}{(4)} and $\varepsilon$ the minimum of the smallest spans from the point $a_1, \ldots a_n$ to the planes $\xi_1 = 0$, $\xi_2 = 0$, $\ldots$, then $\varepsilon$ would be a positive quantity, and all points at a span $\leq \varepsilon$ from $a_1, \ldots a_n$ would still satisfy the system \FR{19-1b}{(1)} as well. But in this region of points there would always be some for which $\varphi$ was nonzero, unless all the coefficients of $\varphi$ were zero.

Let any $n - 1$ actual solutions of \FR{19-1b}{(1)} be called independent if there is only one possible plane through the $n - 1$ points representing these solutions and the origin. Then we see first: If $\varphi$ is a linear form in $x_1, \ldots x_n$ such that $\varphi \geq 0$ for all extreme solutions of \FR{19-1b}{(1)}, and there are $n - 1$ independent ones among these solutions for which $\varphi = 0$, but $\varphi$ is not identically zero, then $\varphi$ is necessarily a positive multiple of one of the forms $\xi_1$, $\xi_2$, $\ldots$, so one of the inequalities of \FR{19-1b}{(1)} comes down to $\varphi \geq 0$. For let the system $a_1, \ldots a_n$ denote a sum of any $n - 1$ independent actual solutions of \FR{19-1b}{(1)} contained in the plane $\varphi = 0$; then for $a_1, \ldots a_n$ the forms $\xi_1$, $\xi_2$, $\ldots$ cannot all \Pg{45}be $> 0$, for otherwise, by what we noted just now, all points at a span from $a_1, \ldots a_n$ not exceeding a certain positive quantity $\varepsilon$ would still satisfy the system \FR{19-1b}{(1)}, but among these points there would also be some for which $\varphi < 0$. So for $a_1, \ldots a_n$ at least one of the forms $\xi_1$, $\xi_2$, $\ldots$ must be zero. The same form must then vanish for each of the $n - 1$ solutions of which $a_1, \ldots a_n$ is the sum, since it is negative for none of them. Therefore, since the $n - 1$ points that correspond to these solutions and the origin lie together in only the one plane $\varphi = 0$, it can differ from the form $\varphi$ only by a factor, which the solutions of \FR{19-1b}{(1)} outside the plane $\varphi = 0$ then show to be positive.

Now let a complete system of extreme solutions of \FR{19-1b}{(1)} be found, and let $X_1, \ldots X_n$ denote any element of this system. If a form $\varphi = u_1 x_1 + \cdots + u_n x_n$ is $\geq 0$ for all extreme solutions of \FR{19-1b}{(1)}, its coefficients satisfy all the inequalities
\[u_1 X_1 + \cdots + u_n X_n \geq 0;\]
conversely, every solution $u_1, \ldots u_n$ of these inequalities gives an expression $\varphi$ that is $\geq 0$ for all extreme solutions of \FR{19-1b}{(1)}, and hence for every solution of \FR{19-1b}{(1)} at all. There are now $n$ independent forms among the left-hand sides of these inequalities; for by the above, only the system $u_1 = 0, \ldots u_n = 0$ makes all these left-hand sides zero. By the argument in \Go{\Here-sub-19-I}{I}., every actual solution $u_1, \ldots u_n$ of these inequalities can now be represented as the sum of actual solutions of the same inequalities for which $n - 1$ independent left-hand sides of these inequalities vanish. Thus all those of the forms $\xi_1$, $\xi_2$, $\ldots$ that do not vanish for $n - 1$ independent extreme solutions of \FR{19-1b}{(1)} can be represented as sums of positive multiples of forms among them that do have this character, and that thus give the only essential inequalities in \FR{19-1b}{(1)}.

\KOpening{C2}{1}{\Pg{46}Chapter Two.}{On the volume of bodies.}{Chapter Two. On the volume of bodies}

\setcounter{footnote}{0}\PaperStart{23}{20. Lower and upper bounds of a set of quantities}
\SecTitle{20.}{Lower and upper bounds of a set of quantities.}

By a \emph{lower (upper) bound} for any well-defined set of real quantities we will understand here \emph{any} quantity such that the set contains no smaller (no greater) quantity.

{\itshape A set of quantities for which there is a lower (upper) bound at all always has a definite \Example{34}greatest lower (least upper) bound.\par}

Let $\gamma_0$ be a lower bound for a given set of quantities, and let $\gamma_0 + \tau$ be a quantity such that at least one quantity in the set is $< \gamma_0 + \tau$; then $\tau$ is certainly positive. Take an infinite sequence of positive integers:
\[\Omega_0 = 1, \Omega_1, \Omega_2, \ldots,\]
beginning with 1 and such that each subsequent number is a multiple of its predecessor and greater than it. The interval of quantities $\geq \gamma_0$ and $< \gamma_0 + \tau$ contains at least one quantity of the set, and no quantity of the set is $< \gamma_0$. Divide this interval into $\Omega_1$ adjoining intervals of equal width, and always take each of these intervals to include its (greatest) lower bound and to exclude its (least) upper bound. Then among these intervals, in their natural order, with each following interval containing greater values than the preceding one, there must be a definite first interval that contains quantities of the set. This interval then stands in a relation to the set analogous to that of the interval $\geq \gamma_0$\Sic{7} and $< \gamma_0 + \tau$; the smallest quantity in the interval is a lower bound for the quantities of the set, and the whole interval contains at least one quantity of the set.

Now proceed with this interval and the ratio $\Omega_2 : \Omega_1$ as with the interval assumed at the outset and the ratio $\Omega_1 : 1$, and we arrive at a definite third interval, and so \Pg{47}on. An infinite sequence of intervals is thus defined by a definite rule. Now let
\[\gamma_0, \gamma_1, \gamma_2, \cdots\]
be the smallest quantities of these individual intervals. Then for $l = 0, 1, 2, \ldots$ we have the following bounds on all the differences at each step: $\gamma_{l+1} - \gamma_l$, $\gamma_{l+2} - \gamma_l$, $\ldots \geq 0$ and $< \frac{\tau}{\Omega_l}$. From these bounds, and since the numbers $\Omega_l$ keep increasing with their index, it follows that the sequence of quantities $\gamma_l$ converges to a definite limit $\gamma$. Then we always have $\gamma \geq \gamma_l$ and $\gamma_l + \frac{\tau}{\Omega_l} \geq \gamma$. By the way the quantities $\gamma_l$ are chosen, there is no quantity in the set that is $< \gamma_l$, but at least one that is $< \gamma_l + \frac{\tau}{\Omega_l}$; all the more, then, no quantity of the set is $< \gamma - \frac{\tau}{\Omega_l}$, but at least one in it is $< \gamma + \frac{\tau}{\Omega_l}$. Now since $\frac{\tau}{\Omega_l}$ falls below every positive quantity as $l$ increases, no quantity of the set can be $< \gamma$; yet however a positive quantity $\varepsilon$ is chosen, there is always at least one quantity in the set that is $< \gamma + \varepsilon$. Thus $\gamma$ is the greatest possible lower bound for the quantities of the set.

In the same way it follows that every set of quantities for which there is an upper bound at all has a definite least upper bound. ---

Let $P$ denote any set of points that does not consist of all possible points, and let $P_1$ be the set of all points not contained in $P$. \emph{If $\mathfrak{a}$ is any point of $P$ and $\mathfrak{b}$ any point of $P_1$, there is always at least one point of the boundary of $P$ on the segment $\mathfrak{a}\mathfrak{b}$.} (This theorem has already come up in \Go{\Here-20}{17.})

By \Go{\Here-11}{8.} the points of the segment $\mathfrak{a}\mathfrak{b}$ are represented by $(1 - t)\mathfrak{a} + t\mathfrak{b}$ for all values $t \geq 0$ and $\leq 1$. If we consider all those values of $t$ that correspond to points of $P_1$, these values certainly have zero as a lower bound and therefore, by the last theorem, have a definite greatest lower bound $\gamma$. Let $\mathfrak{c}$ be the point of the segment $\mathfrak{a}\mathfrak{b}$ corresponding to the value $t = \gamma$. If $\mathfrak{c}$ belongs to $P_1$, then $\mathfrak{c}$ is different from $\mathfrak{a}$, and since all points of the segment $\mathfrak{a}\mathfrak{c}$ except $\mathfrak{c}$ must then belong to $P$, $\mathfrak{c}$ is a point of accumulation of the points of $P$. But if $\mathfrak{c}$ does not belong to $P_1$, and so belongs to $P$, then by the definition of a greatest lower bound, however small a positive quantity $\varepsilon$ is chosen, there must \Pg{48}always be at least one point of $P_1$ on the segment $\mathfrak{a}\mathfrak{b}$ for which the value satisfies $t < \gamma + \varepsilon$, and so $\mathfrak{c}$ is a point of accumulation of $P_1$. In either case, then, the point $\mathfrak{c}$ is certainly a point of accumulation of whichever of the sets $P$, $P_1$ it does not belong to; but this is precisely the characteristic property of points on the boundary of $P$ (cf. 11).

It follows from this theorem in passing that for every set of points, except the set of all possible points, there are always boundary points. The whole set of such points is then, as already noted in \Go{\Here-14}{11.}, always closed, that is, it contains all its own points of accumulation.

\setcounter{footnote}{0}\PaperStart{24}{21. Behavior of a continuous function with respect to the bounds of its values}
\SecTitle{21.}{Behavior of a continuous function with respect to the bounds of its values.}

Let a set of points $P$ be given, and let a real function $f(\mathfrak{x})$ be defined for all points $\mathfrak{x}$ of $P$. This function is to be \emph{continuous} at every point of $P$, that is, if $\mathfrak{a}$ is any point of $P$, then for every positive quantity $\sigma$ there must always be a positive quantity $\varepsilon$ such that for all points $\mathfrak{x}$ of $P$ at a span $< \varepsilon$ from $\mathfrak{a}$, insofar as there are such points of $P$, the following inequality holds:
\[\operatorname{abs}(f(\mathfrak{x}) - f(\mathfrak{a})) < \sigma\Sic{8}.\]

{\itshape If a cube with a finite edge contains points of $P$, if every point of accumulation there may be for the set of these points is itself one of them, and if the values of $f(\mathfrak{x})$ at these points have zero as their greatest lower bound, then there is at least one point of $P$ in the cube at which $f(\mathfrak{x})$ has the value zero\footnote{A theorem of Weierstrass, cf. the note in G. Cantor's paper in Crelle's Journal, vol. 72, p. 141.}.\par}

Let us again take an infinite sequence of positive integers:
\[\Omega_0 = 1, \Omega_1, \Omega_2, \ldots,\]
the first of which is 1, each following number being divisible by its predecessor and greater than it. Let $\mathfrak{p}_0$ be the center, and $2t$ the edge, of the cube that by hypothesis contains points of $P$ and in which the values of $f(\mathfrak{x})$ at these points have zero as their greatest lower bound. As in \Go{\Here-8}{5.}, divide this cube into $\Omega_1^n$ cubes with edge $\frac{2t}{\Omega_1}$. Then at least one of these \Pg{49}new cubes must also contain points of $P$, and whenever one of the cubes does, the values of $f(\mathfrak{x})$ at all the points of $P$ in it, since they are to be $\geq 0$ throughout, also have a definite greatest lower bound by \Go{\Here-23}{20.}, which may be $> 0$ or $= 0$. Now this bound cannot be $> 0$ for every one of those $\Omega_1^n$ cubes that contain points of $P$, since the minimum of its values in these cubes is also the greatest lower bound of the values of $f(\mathfrak{x})$ at all the points of $P$ in the initial cube, and this bound was to be $= 0$. Now choose, by any reliable principle, say as in \Go{\Here-8}{5.}, \emph{one} of those $\Omega_1^n$ cubes that contain points of $P$ and in which the greatest lower bound of the values of $f(\mathfrak{x})$ at these points also turns out to be zero. Let $\mathfrak{p}_1$ be its center; its edge is $\frac{2t}{\Omega_1}$. The set of points $P$ and the function $f(\mathfrak{x})$ then stand in just the same relation to this cube as to the initial cube.

Now by the same procedure, using the ratio $\Omega_2 : \Omega_1$ instead of $\Omega_1 : 1$, we can derive from $\mathfrak{p}_1$ a definite point $\mathfrak{p}_2$, and so on. This gives an infinite sequence of points proceeding according to a rule:
\[\mathfrak{p}_0, \mathfrak{p}_1, \mathfrak{p}_2, \cdots.\]
We always have spans from $\mathfrak{p}_l$ to $\mathfrak{p}_{l+1}$, $\mathfrak{p}_{l+2}, \cdots < \frac{t}{\Omega_l}$, and the numbers $\Omega_l$ grow without bound; hence this sequence converges to a definite limiting point $\mathfrak{p}$. The span from $\mathfrak{p}$ to $\mathfrak{p}_l$ is then always $\leq \frac{t}{\Omega_l}$, and since this also holds for $l = 0$, $\mathfrak{p}$ lies in the initial cube.

By the way the points $\mathfrak{p}_l$ are chosen, the cube with center $\mathfrak{p}_l$ and edge $\frac{2t}{\Omega_l}$ contains at least one point of $P$, and the values of $f(\mathfrak{x})$ at all points of $P$ in this cube have zero as their greatest lower bound. The spans from $\mathfrak{p}$ to these points will then all be $\leq \frac{2t}{\Omega_l}$, since the spans from $\mathfrak{p}_l$ to them are $\leq \frac{t}{\Omega_l}$ and the span from $\mathfrak{p}$ to $\mathfrak{p}_l$ is likewise $\leq \frac{t}{\Omega_l}$. Now however small a positive quantity $\varepsilon$ is \Pg{50}chosen, $l$ can be taken so large that $\frac{2t}{\Omega_l} < \varepsilon$; it follows first that there is then always at least one point of $P$ in the initial cube at a span $< \varepsilon$ from $\mathfrak{p}$. Hence if the point $\mathfrak{p}$ is not a point of accumulation of the points of $P$ in the initial cube, it must itself belong to $P$; but if it is such a point of accumulation, it is again one of the points of $P$, by the assumption that the points of accumulation of the points of $P$ in the initial cube belong to those points themselves. In either case, then, $\mathfrak{p}$ is a point of $P$.

Now the value of the function $f(\mathfrak{x})$ at $\mathfrak{p}$ must be zero. For if $f(\mathfrak{p}) > 0$, let $\sigma$ be a positive quantity $< f(\mathfrak{p})$. By the assumed continuity of the function $f(\mathfrak{x})$, there must then be a positive quantity $\varepsilon$ such that for all points $\mathfrak{x}$ of $P$ at a span $< \varepsilon$ from $\mathfrak{p}$ we have in particular
\[f(\mathfrak{p}) - f(\mathfrak{x}) < \sigma, \quad \text{hence} \quad f(\mathfrak{x}) > f(\mathfrak{p}) - \sigma.\]
Now if the index $l$ is taken so large that $\frac{2t}{\Omega_l} < \varepsilon$, these points $\mathfrak{x}$ will include all points of $P$ at a span $\leq \frac{t}{\Omega_l}$ from $\mathfrak{p}_l$; the values of $f(\mathfrak{x})$ at these points would then have the positive quantity $f(\mathfrak{p}) - \sigma$ as a lower bound and therefore could not have zero as their greatest lower bound. Thus we must have $f(\mathfrak{p}) = 0$.

\setcounter{footnote}{0}\PaperStart{25}{22. Uniform continuity on closed sets of points}
\SecTitle{22.}{Uniform continuity on closed sets of points.}

Let a set of points $Q$ lie entirely in a cube with a finite edge, and suppose further that every point of accumulation there may be for $Q$ belongs to $Q$ itself. Let a function of a variable point, $f(\mathfrak{x})$, be continuous at every point of $Q$ (cf. 21). \emph{Then $f(\mathfrak{x})$ is also \Example{33}uniformly continuous on $Q$}, that is, for every positive quantity $\sigma$ there is a positive quantity $\varepsilon$ such that for any two points $\mathfrak{x}$ and $\mathfrak{y}$ of $Q$ at a mutual span $< \varepsilon$ we always have $\operatorname{abs}(f(\mathfrak{y}) - f(\mathfrak{x})) < \sigma$\footnote{Lüroth, Math. Annalen vol. 6, p. 319.}.

Let $d$ be the edge of the cube that contains all of $Q$; then the span between any two points in $Q$ will always be $\leq d$. If $\mathfrak{a}$ denotes any point of $Q$, then, since $f(\mathfrak{x})$ is assumed continuous at every point of $Q$, for any positive \Pg{51}quantity $\sigma$ we choose there is always a positive quantity $v$ such that for every point $\mathfrak{x}$ of $Q$ at a span $< v$ from $\mathfrak{a}$ the inequality $\operatorname{abs}(f(\mathfrak{x}) - f(\mathfrak{a})) < \frac{\sigma}{2}$ holds. Then for any two points $\mathfrak{x}$ and $\mathfrak{y}$ of $Q$ at a span $< v$ from $\mathfrak{a}$ we will certainly always have the inequality
\FA{22-1}\[\operatorname{abs}(f(\mathfrak{y}) - f(\mathfrak{x})) < \sigma. \tag{1}\]
Now let $u$ vary over the interval of values $> 0$ and $\leq d$, and for the fixed point $\mathfrak{a}$ let $(u)$ denote the quantity $u$ if the inequality \FR{22-1}{(1)} always holds for any two points $\mathfrak{x}$ and $\mathfrak{y}$ of $Q$ at a span $< u$ from $\mathfrak{a}$; if it does not always hold, let $(u) = 0$. The quantity $v$ then occurs among the values of $(u)$, and all values of $(u)$ are $\leq d$. Because of this last fact, by \Go{\Here-23}{20.} all possible values of $(u)$ have a definite least upper bound, which we will call $\varphi(\mathfrak{a})$. This quantity $\varphi(\mathfrak{a})$ is then $\geq v$, hence positive, and the following properties characterize it completely: it is $\leq d$; the inequality \FR{22-1}{(1)} always holds for any two points $\mathfrak{x}$ and $\mathfrak{y}$ of $Q$ at a span $< \varphi(\mathfrak{a})$ from $\mathfrak{a}$; but if $\varphi(\mathfrak{a}) < d$, it does not hold for every pair of points $\mathfrak{x}$ and $\mathfrak{y}$ of $Q$ at a span $< \Phi$ from $\mathfrak{a}$ whenever $\Phi$ is any quantity $> \varphi(\mathfrak{a})$.

Thus $\varphi(\mathfrak{a})$ has a definite positive value for each point $\mathfrak{a}$ of $Q$. This function $\varphi(\mathfrak{a})$ is continuous on the set of points $Q$. For if $\delta$ denotes any positive quantity, then we have $\operatorname{abs}(\varphi(\mathfrak{b}) - \varphi(\mathfrak{a})) < \delta$ for any two points $\mathfrak{a}$ and $\mathfrak{b}$ of $Q$ whose mutual span satisfies $E(\mathfrak{a}\mathfrak{b}) < \delta$. For suppose, say, that $\varphi(\mathfrak{b}) \leq \varphi(\mathfrak{a})$. Let $\varphi$ denote any positive quantity. Then all points at a span $< \varphi$ from $\mathfrak{b}$ are at a span $< \varphi + E(\mathfrak{a}\mathfrak{b})$ from $\mathfrak{a}$; if now $\varphi + E(\mathfrak{a}\mathfrak{b}) \leq \varphi(\mathfrak{a})$, the inequality \FR{22-1}{(1)} would in particular also hold for any two points $\mathfrak{x}$ and $\mathfrak{y}$ of $Q$ at a span $< \varphi$ from $\mathfrak{b}$, and so we certainly could not have $\varphi > \varphi(\mathfrak{b})$. Thus if $\varphi(\mathfrak{a}) - E(\mathfrak{a}\mathfrak{b})$ is positive, it cannot be $> \varphi(\mathfrak{b})$, while otherwise it is certainly $< \varphi(\mathfrak{b})$; in either case we have $\varphi(\mathfrak{a}) - \varphi(\mathfrak{b}) \leq E(\mathfrak{a}\mathfrak{b})$, hence $< \delta$, provided $E(\mathfrak{a}\mathfrak{b}) < \delta$.

The values of $\varphi(\mathfrak{a})$ at all points of $Q$, being always positive, have the quantity zero as a lower bound and therefore also have, by \Go{\Here-23}{20.}, a definite greatest lower bound, which we will call $\varepsilon$. This quantity $\varepsilon$ must be $> 0$, for if it were $= 0$, then, since all \Pg{52}points of accumulation of $Q$ are assumed to belong to $Q$ itself, the theorem in \Go{\Here-24}{21.} would require at least one point $\mathfrak{a}$ in $Q$ at which $\varphi(\mathfrak{a}) = 0$, which is not the case. Now for any point $\mathfrak{a}$ of $Q$ we will always have $\varphi(\mathfrak{a}) \geq \varepsilon$, so the inequality \FR{22-1}{(1)} will always hold for two points $\mathfrak{x}$ and $\mathfrak{y}$ of $Q$ at a span $< \varepsilon$ from $\mathfrak{a}$. If we take specifically $\mathfrak{a}$ for $\mathfrak{x}$ in this inequality, we see that $\varepsilon$ stands in the relation to the quantity $\sigma$, which was chosen arbitrarily, that the theorem to be proved requires.

For any positive quantity $\sigma$, now choose a positive quantity $\varepsilon$ that stands in the relation to $\sigma$ specified in this theorem. Next let $\Omega$ be a positive integer such that $\frac{d}{\Omega} < \varepsilon$, and divide the cube with edge $d$ that contains all of the set of points $Q$ into $\Omega^n$ cubes of edge $\frac{d}{\Omega}$, distinct in their interior points. In each of these cubes that contains at least one point of $Q$, find any such point $\mathfrak{a}$; all other points of $Q$ there may be in the same cube are then at a span $< \varepsilon$ from this point $\mathfrak{a}$, and the value of the function $f(\mathfrak{x})$ at them therefore differs by less than $\sigma$ from the value $f(\mathfrak{a})$. If we find the maximum and the minimum of the values $f(\mathfrak{a})$ for these points $\mathfrak{a}$, of which there are here at most $\Omega^n$, then this maximum $+ \sigma$ is an upper bound, and this minimum $- \sigma$ a lower bound, for all the values of $f(\mathfrak{x})$ at points of $Q$. By \Go{\Here-23}{20.} these values then have a definite least upper bound and a definite greatest lower bound; call them $\Gamma$ and $\gamma$. Then $f(\mathfrak{x}) - \gamma$ and $- (f(\mathfrak{x}) - \Gamma)$ are two functions continuous on the set of points $Q$, each of which has the quantity zero as the greatest lower bound of its values in $Q$, and the theorem in \Go{\Here-24}{21.} can be applied to them. This gives the following theorem:

{\itshape If a set of points $Q$ lies entirely in a cube with a finite edge, and if all points of accumulation of $Q$ belong to $Q$ itself, then for every function $f(\mathfrak{x})$ continuous at every point of $Q$, there is in $Q$ at least one point at which it is no smaller, and at least one point at which it is no greater, than at any other point of $Q$.\par}

\setcounter{footnote}{0}\PaperStart{26}{23. Remarks on regions composed of cubes}
\SecTitle{\Pg{53}23.}{Remarks on regions composed of cubes.}

\AtKey{\Here-sub-23-I}I. Let two regions, $\mathfrak{A}$ and $\mathfrak{U}$, be given, each the union of a finite number of cubes entirely distinct from one another in their interior points, and let $\mathfrak{A}$ be contained entirely in $\mathfrak{U}$. \emph{Then the sum formed for $\mathfrak{A}$}
\FA{23-1}\[\sum d^n, \tag{1}\]
\emph{in which $d$ takes the edge of each individual cube making up $\mathfrak{A}$ in turn, is less than or equal to the corresponding sum formed for $\mathfrak{U}$,} according as $\mathfrak{U}$ contains points other than those of $\mathfrak{A}$ or is identical with $\mathfrak{A}$.

For in a cube (cf. 2) every coordinate $x_h$ $(h = 1, \ldots n)$ is always confined to a definite interval, both bounds included. If we now look at one particular coordinate $x_h$, then among the limited number of cubes given to make up $\mathfrak{A}$ and $\mathfrak{U}$, only a limited number of definite values $x_h$ can occur as bounds of such intervals for that coordinate. Let all the distinct values of this kind, those occurring for $\mathfrak{A}$ and those for $\mathfrak{U}$ taken together, now be ordered by size, and let $r_h$ and $s_h$ denote any pair of consecutive values among them. Form all possible systems of inequalities
\[r_h \leq x_h \leq s_h \qquad (h = 1, \ldots n),\]
with one such pair of values $r_h$, $s_h$ for each index $h = 1, \ldots n$. The individual systems then define certain regions entirely distinct from one another in their interior points, and each cube that comes into consideration for $\mathfrak{A}$ or $\mathfrak{U}$ is made up of certain of these regions. The sum of the products $(s_1 - r_1) \ldots (s_n - r_n)$ for all those regions that together make up exactly one cube gives the $n$\textsuperscript{th} power of the edge of the cube. Thus the sum \FR{23-1}{(1)} for $\mathfrak{A}$ or $\mathfrak{U}$ can also be understood as the sum $\sum (s_1 - r_1) \ldots (s_n - r_n)$ over all those regions whose interiors contain points of $\mathfrak{A}$ or $\mathfrak{U}$, and from this the truth of the assertion above follows at once.

\AtKey{\Here-sub-23-II}II. Let $\mathfrak{c}$ and $\mathfrak{q}$ be any two points, and $\delta$ any positive quantity; further, let $\mathfrak{o}$ denote the origin. By the \emph{orientation} of the cube with center $\mathfrak{q}$ and edge $\delta$ with respect \Pg{54}to the point $\mathfrak{c}$ we will understand the point $\mathfrak{w}$ that satisfies (in the sense of \Go{\Here-11}{8.}) the formula
\[\mathfrak{w} - \mathfrak{o} = \frac{\mathfrak{q} - \mathfrak{c}}{\delta}.\]

Let $q_1, \ldots q_n$ be the coordinates of $\mathfrak{q}$, and let each of the $n$ symbols $l_1, \ldots l_n$ run independently through all integers $(\ldots - 2, - 1, 0, 1, 2, \ldots)$. All the cubes with edge $\delta$ and with the distinct points
\[q_1 + l_1\delta, \ldots q_n + l_n\delta\]
as centers then take in, between them, every single point $x_1, \ldots x_n$; these cubes are entirely distinct from one another in their interior points. Such a set of cubes is called a \emph{\Example{94}net of cubes}; a net of this kind is fixed by the edge common to all its cubes and by the center of any one of its cubes, or equally by the orientation of one of its cubes with respect to any given point.

\AtKey{\Here-sub-23-III}III. If $a_1, \ldots a_n$, or $\mathfrak{a}$, is any point, we can give, with respect to the net of cubes determined by $\delta$ and $\mathfrak{q}$, a positive quantity $\vartheta$ for $\mathfrak{a}$ such that every point at a span $\leq \vartheta$ from $\mathfrak{a}$ is still found among \emph{the} cubes of the net to which $\mathfrak{a}$ belongs. For $h = 1, \ldots n$, if $a_h$ is not of the form $q_h + l_h\delta + \frac{\delta}{2}$ with an integer $l_h$, let $\vartheta_h$ denote the positive quantity $\leq \frac{\delta}{2}$ for which at least one of the two quantities $a_h \pm \vartheta_h$ takes this form, and otherwise let it denote the quantity $\delta$; the minimum of these $n$ positive quantities $\vartheta_h$ is then the greatest possible value of the quantity $\vartheta$ in question.

\AtKey{\Here-sub-23-IV}IV. Let $\mathfrak{c}$ be any point and $g$ a positive quantity. Only a limited number of the cubes in the net of cubes determined by $\delta$ and $\mathfrak{q}$ can contain points at a span $\leq \frac{1}{g}$ from $\mathfrak{c}$, and certainly only those whose centers are at a span $\leq \frac{1}{g} + \frac{\delta}{2}$ from $\mathfrak{c}$. Each of the coordinates $q_1 + l_1\delta, \ldots q_n + l_n\delta$ of these centers is thus confined to an interval of width $\frac{2}{g} + \delta$, and the number of quantities in such an interval that differ from a fixed quantity by integral multiples of $\delta$ is at most $= \frac{2}{g\delta} + 2$, namely at most 1 greater than the quotient of the width of the interval by $\delta$.

\setcounter{footnote}{0}\PaperStart{27}{24. Star bodies}
\SecTitle{\Pg{55}24.}{Star bodies.}

As in \Go{\Here-4}{1.}, let $S(\mathfrak{a}\mathfrak{b})$ now denote a function of two variable points $\mathfrak{a}$ and $\mathfrak{b}$ that is positive if $\mathfrak{b}$ is different from $\mathfrak{a}$ and zero if $\mathfrak{b}$ is the same point as $\mathfrak{a}$, and that satisfies the further requirement:

If four points $\mathfrak{a}$, $\mathfrak{b}$, $\mathfrak{c}$, $\mathfrak{d}$ with coordinates $a_1, \ldots a_n$; $b_1, \ldots b_n$; $c_1, \ldots c_n$; $d_1, \ldots d_n$ are so related that
\FA{24-1}\[d_1 - c_1 = t(b_1 - a_1), \ldots d_n - c_n = t(b_n - a_n) \tag{1}\]
with $t$ positive, then we are always to have $S(\mathfrak{c}\mathfrak{d}) = tS(\mathfrak{a}\mathfrak{b})$.

But in place of the functional inequality in \Go{\Here-4}{1.} we now make only the less restrictive requirement:

{\itshape $S(\mathfrak{a}\mathfrak{b})$ is to be a continuous function of the coordinates of $\mathfrak{a}$ and of $\mathfrak{b}$.\par}

These requirements can obviously also be put as follows:

Let $S(\mathfrak{a}\mathfrak{b})$ depend only on the relative coordinates of $\mathfrak{b}$ with respect to $\mathfrak{a}$, that is, on the combinations $b_1 - a_1, \ldots b_n - a_n$. If we set $S(\mathfrak{a}\mathfrak{b}) = f(b_1 - a_1, \ldots b_n - a_n)$, then this function $f(y_1, \ldots y_n)$ is to have the following properties: \emph{first}, it is to be zero only for the system $y_1 = 0, \ldots, y_n = 0$, otherwise always positive, and is also to satisfy the functional equation
\[f(ty_1, \ldots ty_n) = tf(y_1, \ldots y_n)\]
for \emph{positive} $t$; and \emph{second}, $f(y_1, \ldots y_n)$ is to be a continuous function of $y_1, \ldots y_n$.

If $\mathfrak{c}$ is any point, then by the first conditions, as was already discussed in \Go{\Here-10}{7.}, there is in every direction from $\mathfrak{c}$ a definite point $\mathfrak{d}$ for which $S(\mathfrak{c}\mathfrak{d}) = 1$, and then for all points $\mathfrak{x}$ before that point we have $S(\mathfrak{c}\mathfrak{x}) < 1$, and for all points $\mathfrak{x}$ beyond $\mathfrak{d}$ we have $S(\mathfrak{c}\mathfrak{x}) > 1$. Let $K$ denote the set of all points $\mathfrak{x}$ for which $S(\mathfrak{c}\mathfrak{x}) \leq 1$; a set of points formed in this way from a function $f$ with the stated properties is called a \emph{\Example{76}star body} about $\mathfrak{c}$. Because of the continuity required of $f(y_1, \ldots y_n)$, such a star body $S(\mathfrak{c}\mathfrak{x}) \leq 1$ is always a closed set of points; its boundary is formed by the points $\mathfrak{x}$ for which $S(\mathfrak{c}\mathfrak{x}) = 1$, and its interior by the points $\mathfrak{x}$ for which $S(\mathfrak{c}\mathfrak{x}) < 1$, which include $\mathfrak{c}$ itself (cf. 11). A nowhere concave body (cf. 17) is a star body about \emph{each} of its interior points; \Pg{56}conversely, if a star body about a definite point is also a star body about each of its interior points, the boundary of the star body is necessarily a nowhere concave surface (see \Go{\Here-11}{8.}).

First consider the region of all points at a span $= 1$ from the origin $\mathfrak{o}$; this region is a closed set of points, and for every point $\mathfrak{x}$ of it, $S(\mathfrak{o}\mathfrak{x})$ is strictly positive. Since $S(\mathfrak{o}\mathfrak{x})$ is assumed continuous as a function of the coordinates of $\mathfrak{x}$, by \Go{\Here-25}{22.} there are upper and lower bounds for the values of $S(\mathfrak{o}\mathfrak{x})$ in this region, and indeed there are strictly positive lower bounds. Let $g$ be a positive lower bound and $G$ an upper bound for the values of $S(\mathfrak{o}\mathfrak{x})$ in this region. By property \FR{24-1}{(1)} the following inequalities then hold in general, for any points $\mathfrak{a}$ and $\mathfrak{b}$:
\[gE(\mathfrak{a}\mathfrak{b}) \leq S(\mathfrak{a}\mathfrak{b}) \leq GE(\mathfrak{a}\mathfrak{b}),\]
where $E(\mathfrak{a}\mathfrak{b})$ again denotes the span from $\mathfrak{a}$ to $\mathfrak{b}$. It follows that the star body $K$ about $\mathfrak{c}$ contains the whole cube with center $\mathfrak{c}$ and edge $\frac{2}{G}$, and is itself contained entirely in the cube with center $\mathfrak{c}$ and edge $\frac{2}{g}$.

\setcounter{footnote}{0}\PaperStart{28}{25. Volume of a star body}
\SecTitle{25.}{Volume of a star body.}

\AtKey{\Here-sub-25-I}I. Now consider any net of cubes; let $\delta$ be the edge of its cubes, and $\mathfrak{w}$ the orientation of any one of the cubes with respect to the point $\mathfrak{c}$. By \Go{\Here-sub-23-IV}{23. IV.} only a limited number of cubes of the net can contain points of the body $K$ just considered. Let $a(\delta, \mathfrak{w})$ be the number of all the cubes of this net consisting \emph{entirely} of \emph{interior} points of $K$, that is, in which the inequality $S(\mathfrak{c}\mathfrak{x}) < 1$ holds for every single point $\mathfrak{x}$. There need not be any such cubes; in some circumstances we may also have $a(\delta, \mathfrak{w}) = 0$. Let $\mathfrak{A}$ further denote the region made up of these cubes, and set $a(\delta, \mathfrak{w})\delta^n = A$. Next let $u(\delta, \mathfrak{w})$ count all cubes of the net that contain at least one point of the body $K$ at all, let $\mathfrak{U}$ denote the region made up of these cubes, and set $u(\delta, \mathfrak{w})\delta^n = U$. We will certainly have $U > A$.

Obviously $A$ and $U$ can also be understood as the sums of the $n$\textsuperscript{th} powers of the edges of all the cubes of the net that make up $\mathfrak{A}$ or $\mathfrak{U}$. \Pg{57}The region $\mathfrak{A}$, if it contains any points at all, consists entirely of interior points of $K$, and every point of $K$ is (cf. \Go{\Here-sub-23-III}{23. III.}) an interior point of the region $\mathfrak{U}$. It follows that if the regions $\mathfrak{A}$ and $\mathfrak{U}$ are found for several nets of cubes, each region $\mathfrak{U}$ will contain all the regions $\mathfrak{A}$ and will never be identical with any of them; by the theorem in \Go{\Here-sub-23-I}{23. I.} \emph{each quantity $U$ will then be greater than all the quantities $A$.}

All points of $K$ are at a span $\leq \frac{1}{g}$ from $\mathfrak{c}$, and therefore no point of the region $\mathfrak{U}$ can ever be at a span from $\mathfrak{c}$ greater than $\frac{1}{g} + \delta$. Thus $\mathfrak{U}$ is contained entirely in the cube with center $\mathfrak{c}$ and edge $\frac{2}{g} + 2\delta$, and the theorem in \Go{\Here-sub-23-I}{23. I.} gives:
\FA{25-1}\[U \leq \left(\frac{2}{g} + 2\delta\right)^n. \tag{1}\]

If, further, the edge satisfies $\delta < \frac{1}{G}$, every point at a span $< \frac{1}{G} - \delta$ from $\mathfrak{c}$ will certainly occur only in cubes of the net all of whose points are at a span $< \frac{1}{G}$ from $\mathfrak{c}$, that is, cubes consisting entirely of interior points of $K$, and so certainly only in the cubes of $\mathfrak{A}$. The points at a span $= \frac{1}{G} - \delta$ from $\mathfrak{c}$, being points of accumulation of the former points, will then still occur in the same cubes, even if they also occur in other cubes of the net at the same time. Thus the cube with center $\mathfrak{c}$ and edge $\frac{2}{G} - 2\delta$ will be contained entirely in the region $\mathfrak{A}$; by \Go{\Here-sub-23-I}{23. I.} it follows, if $\frac{1}{G} > \delta$, that
\FA{25-2}\[A \geq \left(\frac{2}{G} - 2\delta\right)^n. \tag{2}\]

\AtKey{\Here-sub-25-II}{\itshape II. As the edge $\delta$ approaches the limit zero, the quantities $A$ and $U$ converge, independently of the point $\mathfrak{w}$, each to a definite limit, and both to the same one.\par}

Let $\sigma$ be any quantity $> 0$ and $< 1$. All points $\mathfrak{x}$ for which $S(\mathfrak{c}\mathfrak{x}) \leq 1 + \sigma$ certainly belong to the cube with center $\mathfrak{c}$ and edge $\frac{2}{g}(1 + \sigma)$. Now this cube is \Pg{58}a closed set of points, so the function $S(\mathfrak{c}\mathfrak{x})$, which by assumption is continuous at each point $\mathfrak{x}$, is also uniformly continuous on the cube by \Go{\Here-25}{22.}; that is, there are positive quantities $\varepsilon$ such that for any two points, $\mathfrak{d}$ and $\mathfrak{x}$, in this cube whose span satisfies $E(\mathfrak{d}\mathfrak{x}) < \varepsilon$, we always have the inequality
\[\operatorname{abs}(S(\mathfrak{c}\mathfrak{x}) - S(\mathfrak{c}\mathfrak{d})) < \sigma.\]
\emph{If $K$ is a nowhere concave body, then} by \Go{\Here-7}{4.} \emph{we can use $\frac{\sigma}{G}$ for $\varepsilon$.} Given such a quantity $\varepsilon$, which of course can still be taken as small as we please, let the edge $\delta$ of the net of cubes under consideration, which is eventually to converge to zero, already be $< \varepsilon$.

Each cube of the net that goes into the region $\mathfrak{U}$ contains at least one point $\mathfrak{d}$ for which $S(\mathfrak{c}\mathfrak{d}) \leq 1$, and since for any two points, $\mathfrak{d}$ and $\mathfrak{x}$, in such a cube the span $E(\mathfrak{d}\mathfrak{x})$ is always $\leq \delta < \varepsilon$, the inequality $S(\mathfrak{c}\mathfrak{x}) < 1 + \sigma$ will hold for every point $\mathfrak{x}$ in the region $\mathfrak{U}$. That is, all the cubes in $\mathfrak{U}$ consist entirely of interior points of the body $S(\mathfrak{c}\mathfrak{x}) \leq 1 + \sigma$. Now imagine this body and the whole net of cubes under consideration dilated from $\mathfrak{c}$ in the ratio $1 : 1 + \sigma$ (see 7). This gives us back the body $K$ and gives a net of cubes with edge $\frac{\delta}{1 + \sigma}$, with the orientation $\mathfrak{w}$ that serves to specify the net further remaining the same, and we conclude:
\FA{25-3}\[u(\delta, \mathfrak{w}) \leq a\left(\frac{\delta}{1 + \sigma}, \mathfrak{w}\right). \tag{3}\]

The body $S(\mathfrak{c}\mathfrak{x}) \leq 1 - \sigma$, furthermore, is contained entirely in $K$, so its points can certainly occur only in cubes of the net that go into the region $\mathfrak{U}$. Now each of \emph{those} cubes that $\mathfrak{U}$ has in addition to $\mathfrak{A}$ contains at least one point $\mathfrak{d}$ for which $S(\mathfrak{c}\mathfrak{d}) = 1$, and for all points $\mathfrak{x}$ in these cubes the inequality $S(\mathfrak{c}\mathfrak{x}) > 1 - \sigma$ then holds. Thus the points of the body $S(\mathfrak{c}\mathfrak{x}) \leq 1 - \sigma$ occur in no cubes of the net other than those that make up the region $\mathfrak{A}$. Now dilate this body and the net of cubes under consideration from $\mathfrak{c}$ in the ratio $1 : 1 - \sigma$. We again come to the body $K$ and to a net of cubes with edge $\frac{\delta}{1 - \sigma}$, with the orientation $\mathfrak{w}$ unchanged, and we conclude:
\FA{25-4}\[u\left(\frac{\delta}{1 - \sigma}, \mathfrak{w}\right) \leq a(\delta, \mathfrak{w}). \tag{4}\]

\Pg{59}If, besides the net of cubes determined by $\delta$ and $\mathfrak{w}$, we consider any second net of cubes, and if $\delta^*$, $A^*$, $U^*$ denote the quantities for this net corresponding to $\delta$, $A$, $U$, then by the remark already made, that for any two nets of cubes the quantity $A$ for one is always smaller than the quantity $U$ for the other, we have:
\FA{25-5}\[A^* < U, \quad A < U^*; \tag{5}\]
by that same fact we also have:
\[A^* < u\left(\frac{\delta}{1-\sigma}, \mathfrak{w}\right)\left(\frac{\delta}{1-\sigma}\right)^n, \quad a\left(\frac{\delta}{1+\sigma}, \mathfrak{w}\right)\left(\frac{\delta}{1+\sigma}\right)^n < U^*,\]
from which, with the help of \FR{25-4}{(4)} and \FR{25-3}{(3)}, we get
\FA{25-6}\[A^*(1-\sigma)^n < A, \quad U < U^*(1+\sigma)^n. \tag{6}\]

If now $\delta^* < \varepsilon$ as well, we can interchange $A$ and $A^*$ and $U$ and $U^*$ in these inequalities, and using \FR{25-1}{(1)} we find:
\FA{25-7}\[\begin{aligned} \operatorname{abs}(A^* - A) &< (1-(1-\sigma)^n)\left(\frac{2}{g}+2\varepsilon\right)^n, \\ \operatorname{abs}(U - U^*) &< ((1+\sigma)^n-1)\left(\frac{2}{g}+2\varepsilon\right)^n.\end{aligned} \tag{7}\]

If, further, the first inequality in \FR{25-6}{(6)} is applied with the net characterized by $\frac{\delta}{1+\sigma}$ and $\mathfrak{w}$ as the second net and \FR{25-3}{(3)} is used with it, or if the second inequality in \FR{25-6}{(6)} is applied with the net characterized by $\frac{\delta}{1-\sigma}$ and $\mathfrak{w}$ as the second net and \FR{25-4}{(4)} is used with it, then it follows that
\FA{25-8}\[U(1-\sigma)^n < A(1+\sigma)^n, \tag{8}\]
and from this, with the help of \FR{25-1}{(1)} and since $U > A$, that
\FA{25-9}\[0 < U - A < ((1+\sigma)^n-(1-\sigma)^n)\left(\frac{2}{g}+2\varepsilon\right)^n. \tag{9}\]

Now however a positive quantity $\iota$ is chosen, the inequalities \FR{25-7}{(7)} and \FR{25-9}{(9)} let us always determine, by means of a suitable quantity $\sigma$, a quantity $\varepsilon$ such that among all the quantities $A$ and $U$ for all possible nets of cubes with edges $< \varepsilon$, any two quantities always differ by less than $\iota$. Thus as $\varepsilon$ decreases, both $A$ and $U$ converge to a definite limit, and to the very same limit. Call this limit $J$.

It then follows from \FR{25-5}{(5)} that for every net of cubes the differences $J - A$ and $U - J$ are $\geq 0$; further, \FR{25-1}{(1)} and \FR{25-2}{(2)} \Pg{60}give
\FA{25-10}\[\left(\frac{2}{G}\right)^n \leq J \leq \left(\frac{2}{g}\right)^n; \tag{10}\]
then \FR{25-6}{(6)} gives
\[J(1-\sigma)^n \leq A, \quad U \leq J(1+\sigma)^n,\]
and so
\FA{25-11}\[J - A \leq (1-(1-\sigma)^n)\left(\frac{2}{g}\right)^n, \quad U - J \leq ((1+\sigma)^n-1)\left(\frac{2}{g}\right)^n. \tag{11}\]

If $K$ is a nowhere concave body, then by a remark made above, $\sigma$ in these inequalities can be replaced by any quantity $> G\delta$ (even by $G\delta$ itself, since these inequalities still include the equality sign). If we then restrict ourselves to values of $\delta$ no greater than some fixed quantity $\delta_0$, we can choose a positive constant $J'$ that depends only on the body $K$ and not on $\delta$, so that these inequalities give the simpler consequence
\FA{25-12}\[U - A \leq J'\delta \qquad (\delta \leq \delta_0). \tag{12}\]

Every set of points contained entirely in a cube with a finite edge is always spread over only a limited number of cubes in any net of cubes (by \Go{\Here-sub-23-IV}{23. IV.}). We can then count, in each case, the cubes of the net lying wholly in the interior of the set of points, and again all those that take in at least one point of the set at all. By multiplying these counts by the $n$\textsuperscript{th} power of the edge of the net, we can derive two definite quantities $A$ and $U$, as we did here for a star body. Mr. C. Jordan\footnote{\emph{Remarques sur les intégrales définies}, Journ. de Math. 4. série, tome 8, 1892, p. 77.} has shown that as the edge of the net of cubes decreases, the quantity $A$ and likewise the quantity $U$ always converge, each to a definite limit; the limit for $U$, however, may turn out to differ from that for $A$. If for a set of points it turns out that $A$ and $U$ converge in the stated way to one and the same limit, as has been shown here for a star body, then this limit is called the \emph{volume} of the set of points \emph{in} $x_1, \ldots x_n$, or, where the latter qualification seems unnecessary, simply the volume of the set of points.

It is clear that the volume of a star body $S(\mathfrak{c}\mathfrak{x}) \leq t$, where $t$ is any positive quantity, will be $t^n$ times the volume of the star body $S(\mathfrak{c}\mathfrak{x}) \leq 1$, since for the former body the nets of cubes with edge $t\delta$ give the same \Pg{61}counts $a$ and $u$ as the nets of cubes with edge $\delta$ do for the latter, and $t\delta$ and $\delta$ approach zero together. Further, the volumes of a star body $S(\mathfrak{c}\mathfrak{x}) \leq 1$ about a point $\mathfrak{c}$ and of the corresponding star body $S(\mathfrak{o}\mathfrak{x}) \leq 1$ about the origin $\mathfrak{o}$ are identical.

For a cube we can take $g = G =$ the reciprocal of half the edge, so from \FR{25-1}{(1)} and \FR{25-2}{(2)} the volume of a cube equals the $n$\textsuperscript{th} power of its edge.

\AtKey{\Here-sub-25-III}III. We should also mention the following more specific meaning of the volume of a star body $S(\mathfrak{c}\mathfrak{x}) \leq 1$.

Let $\Omega$ be any positive quantity, and let $j$ be the number of all points $\mathfrak{x}$ for which each of the coordinates $x_1, \ldots x_n$ is an integer and the inequality $S(\mathfrak{c}\mathfrak{x}) \leq \Omega$ also holds. \emph{Then the quotient $\frac{j}{\Omega^n}$, as $\Omega$ grows without bound, converges to the volume of the body $S(\mathfrak{c}\mathfrak{x}) \leq 1$.}

For imagine the body $S(\mathfrak{c}\mathfrak{x}) \leq \Omega$ and the set of all points with all coordinates $x_1, \ldots x_n$ integral dilated from the point $\mathfrak{c}$ in the ratio $1 : \Omega$. This gives the body $S(\mathfrak{c}\mathfrak{x}) \leq 1$ and the centers of all the cubes of a certain net of cubes with edge $\frac{1}{\Omega}$, and $j$ then denotes the number of those among these centers that satisfy the inequality $S(\mathfrak{c}\mathfrak{x}) \leq 1$. Among them we find the centers of all those cubes that make up the region $\mathfrak{A}$ by \Go{\Here-sub-25-I}{I}., and certainly only the centers of cubes that go into the region $\mathfrak{U}$ by \Go{\Here-sub-25-I}{I}. Hence for this net of cubes with edge $\frac{1}{\Omega}$ we have:
\FA{25-13}\[A \leq \frac{j}{\Omega^n} \leq U. \tag{13}\]
Now by the results of \Go{\Here-sub-25-II}{II}. these inequalities prove the assertion just made.

In certain circumstances, for example if $S(\mathfrak{c}\mathfrak{x}) \leq 1$ is a nowhere concave body, there is something further of note to say about the difference $\frac{j}{\Omega^n} - J$. For in the case just mentioned, if $\Omega_0$ denotes any positive quantity, then by \FR{25-12}{(12)} there is always a constant $J'$ such that for all nets of cubes with edges $\frac{1}{\Omega}$ that are $\leq \frac{1}{\Omega_0}$ we \Pg{62}have
\[U - A \leq \frac{J'}{\Omega},\]
and with \FR{25-13}{(13)} it then follows that
\FA{25-14}\[\operatorname{abs}(j - J\Omega^n) \leq J'\Omega^{n-1} \qquad (\Omega \geq \Omega_0). \tag{14}\]

\setcounter{footnote}{0}\PaperStart{29}{26. Volume of a union of star bodies}
\SecTitle{26.}{Volume of a union of star bodies.}

\AtKey{\Here-sub-26-I}I. Let $K_1$, $K_2$, $\ldots$ be a finite number of star bodies that may overlap in any way, and let $K$ denote the set of points formed by uniting the points of all these bodies. Then $K$ too has a definite volume.

For consider any net of cubes, and for it form the quantities $A$ and $U$ for $K$ as in \Go{\Here-sub-25-II}{25. II.}; let $A_1$, $U_1$, $A_2$, $U_2$, $\ldots$ be the corresponding quantities for $K_1$, $K_2$, $\ldots$. Then the difference $U - A$ is the volume of all the cubes of the net that contain at least one point on the boundary of $K$, and $U_1 - A_1$, $U_2 - A_2$, $\ldots$ have the corresponding meaning for $K_1$, $K_2$, $\ldots$; but every point on the boundary of $K$ must also belong to the boundary of at least one of the bodies $K_1$, $K_2$, $\ldots$, since such a point cannot be an interior point of any of these bodies, nor can it be an exterior point of all of them at once. Thus we have:
\[(U - A) \leq (U_1 - A_1) + (U_2 - A_2) + \cdots.\]
As the edge of the net decreases, by \Go{\Here-28}{25.} \FR{25-9}{(9)}\Sic{9} each of the summands on the right converges to zero, so the same will be true of the difference on the left. That is, however a positive quantity $\iota$ is chosen, there is always a positive quantity $\varepsilon$ such that for every net of cubes with edge $< \varepsilon$ we have:
\[U - A < \iota.\]

Now let $A$, $U$ refer to any first net of cubes, and let $A^*$, $U^*$ be the corresponding quantities for $K$ for any second net of cubes. By \Go{\Here-sub-23-I}{23. I.} we then always have $A^* < U$, $A < U^*$, hence
\[A^* - A < U - A, \quad U - U^* < U - A.\]
If both nets of cubes have an edge $< \varepsilon$, we thus find
\[\operatorname{abs}(A^* - A) < \iota, \quad \operatorname{abs}(U - U^*) < \iota.\]
The inequalities we have found show that as the edge \Pg{63}of the net decreases, $A$ and $U$ each converge to a definite limit, and both to the same one.

\AtKey{\Here-sub-26-II}II. Let there be given a finite number of sets of points, $K_1$, $K_2$, $\ldots$, entirely distinct from one another in their interior points, each with a definite volume. Let $K$ be a set of points, also with a definite volume, that contains each of the sets of points $K_1$, $K_2$, $\ldots$. If for any net of cubes we form the quantity $A$ for $K$ as in \Go{\Here-sub-25-II}{25. II.}, and if $A_1$, $A_2$, $\ldots$ are the corresponding quantities for $K_1$, $K_2$, $\ldots$, then we always have:
\[A_1 + A_2 + \cdots \leq A;\]
for the cubes of the net consisting entirely of interior points of $K_1$, those consisting entirely of interior points of $K_2$, and so on, are all distinct from one another, and all belong to \emph{the} cubes of the net consisting entirely of interior points of $K$. Then on letting the edge of the net of cubes approach zero, this inequality leads to the conclusion that the volume of $K$ is no smaller than the sum of the volumes of $K_1$, $K_2$, $\ldots$.

\AtKey{\Here-sub-26-III}III. Let $K$, $K_1$, $K_2$, $\ldots$ be a finite number of sets of points, each with a definite volume, and let $K$ be contained entirely in the union of $K_1$, $K_2$, $\ldots$. If for any net of cubes we form the quantity $U$ for $K$ as in \Go{\Here-sub-25-II}{25. II.}, and if $U_1$, $U_2$, $\ldots$ are the corresponding quantities for $K_1$, $K_2$, $\ldots$, then we always have:
\[U \leq U_1 + U_2 + \cdots;\]
for every point of $K$ belongs to at least one of the sets of points $K_1$, $K_2$, $\ldots$, so every cube of the net that contributes its volume to the quantity $U$ also counts in at least one of the quantities $U_1$, $U_2$, $\ldots$. This inequality then leads to the conclusion that the volume of $K$ is no greater than the sum of the volumes of $K_1$, $K_2$, $\ldots$.

\setcounter{footnote}{0}\PaperStart{30}{27. Volume of a parallelepiped}
\SecTitle{27.}{Volume of a parallelepiped.}

\AtKey{\Here-sub-27-I}I. Let
\FA{27-1}\[\begin{aligned} \xi_1 &= a_{11}x_1 + \cdots + a_{n1}x_n, \\ \dots &\dots\dots\dots \\ \xi_n &= a_{1n}x_1 + \cdots + a_{nn}x_n\end{aligned} \tag{1}\]
be $n$ linear forms in $x_1, \ldots x_n$ with real coefficients and a nonzero determinant; call it $D$. Such \Pg{64}equations put all possible systems of values $x_1, \ldots x_n$ and all possible systems of values $\xi_1, \ldots \xi_n$ into one-to-one correspondence, and we can now understand a point as both a system $x_1, \ldots x_n$ and the system $\xi_1, \ldots \xi_n$ corresponding to it by \FR{27-1}{(1)}. Let the notions of \emph{span}, \emph{direction}, and \emph{cube} for the systems $\xi_1, \ldots \xi_n$ be defined as in \Go{\Here-5}{2.} for the systems $x_1, \ldots x_n$. To distinguish these new notions from the ones with the same names that refer to systems $x_1, \ldots x_n$, let us add “in $x_1, \ldots x_n$” to the latter and “in $\xi_1, \ldots \xi_n$” to the former. If $\mathfrak{a}$ and $\mathfrak{b}$ denote two distinct points, then the spans from $\mathfrak{a}$ to $\mathfrak{b}$, and likewise the directions $\mathfrak{a}\mathfrak{b}$, in $x_1, \ldots x_n$ and in $\xi_1, \ldots \xi_n$ uniquely determine one another; further, pairs of opposite directions in $x_1, \ldots x_n$ and in $\xi_1, \ldots \xi_n$ correspond to one another. It follows that every star body, every nowhere concave surface, and every set of points with a center in $\xi_1, \ldots \xi_n$ has the same character in $x_1, \ldots x_n$, and conversely.

The cubes in $\xi_1, \ldots \xi_n$, when $\xi_1, \ldots \xi_n$ depend on $x_1, \ldots x_n$ in any of the ways specified in \FR{27-1}{(1)}, are the regions called \emph{parallelepipeds} in the manifold of the systems $x_1, \ldots x_n$. We will now determine the volume of an arbitrary parallelepiped in $x_1, \ldots x_n$. By a remark at the end of \Go{\Here-sub-25-II}{25. II.} it will suffice to consider a parallelepiped with the origin as center.

\AtKey{\Here-sub-27-II}II. The region
\FA{27-2}\[-1 \leq \xi_1 \leq 1, \ldots -1 \leq \xi_n \leq 1, \tag{2}\]
when $\xi_1, \ldots \xi_n$ have the meaning given in \FR{27-1}{(1)}, already represents an arbitrary parallelepiped with the origin as center. Let us introduce the radial distances $S(\mathfrak{a}\mathfrak{b})$ for which this parallelepiped is the gauge body, the body $S(\mathfrak{o}\mathfrak{x}) \leq 1$. Then $S(\mathfrak{a}\mathfrak{b})$ denotes the maximum of the absolute values of $\xi_1, \ldots \xi_n$ when the relative coordinates of $\mathfrak{b}$ with respect to $\mathfrak{a}$ are substituted for $x_1, \ldots x_n$ in these forms. The quantity $\frac{G}{n}$ introduced in \Go{\Here-6}{3.} turns out to equal the maximum of the absolute values of the $n^2$ coefficients $a_{hk}$ in \FR{27-1}{(1)}.

Let the solution of the equations \FR{27-1}{(1)} for $x_1, \ldots x_n$ be
\FA{27-3}\[x_h = \alpha_{h1}\xi_1 + \cdots + \alpha_{hn}\xi_n \qquad (h = 1, \ldots n), \tag{3}\]
and let $\frac{\Gamma}{n}$ be the maximum of the absolute values of the $n^2$ coefficients $\alpha_{hk}$. At every point $\mathfrak{x}$ of the surface $S(\mathfrak{o}\mathfrak{x}) = 1$, that is, \Pg{65}on the boundary of the parallelepiped \FR{27-2}{(2)}, the inequalities $\operatorname{abs} \xi_1 \leq 1, \ldots \operatorname{abs} \xi_n \leq 1$ hold, as they do throughout this parallelepiped. It then follows from \FR{27-3}{(3)} that the maximum of the absolute values of the coordinates $x_1, \ldots x_n$ of $\mathfrak{x}$, that is, the span $E(\mathfrak{o}\mathfrak{x})$, is always $\leq \Gamma$. By the nature of radial distances, $\Gamma$ is then also an upper bound for all quotients $\frac{E(\mathfrak{a}\mathfrak{b})}{S(\mathfrak{a}\mathfrak{b})}$, and so for the quantity $g$ in \Go{\Here-27}{24.}, that is, for a positive lower bound for the distance coefficients, we can use the quantity $\frac{1}{\Gamma}$.

\AtKey{\Here-sub-27-III}III. We will first settle the problem at hand on the assumption that the $n^2$ coefficients $a_{hk}$ in the forms $\xi_1, \ldots \xi_n$ are all in rational ratios to one another. Then there will be a positive quantity $\lambda$ such that the products $\lambda a_{hk}$ are all integers.

Let $\Omega$ denote any positive quantity, and let $j$ be the number of all points with all coordinates $x_1, \ldots x_n$ integral that satisfy the condition $S(\mathfrak{o}\mathfrak{x}) \leq \Omega$. By \Go{\Here-sub-25-III}{25. III.} the volume of the body $S(\mathfrak{o}\mathfrak{x}) \leq 1$ is identical with the limit of the quotient $\frac{j}{\Omega^n}$ as $\Omega$ grows without bound. To find the number $j$ approximately, note that if in a linear substitution
\FA{27-4}\[x_h = l_{h1}y_1 + \cdots + l_{hn}y_n \qquad (h = 1, \ldots n) \tag{4}\]
introducing new variables $y_1, \ldots y_n$ in place of $x_1, \ldots x_n$ the coefficients $l_{hk}$ are all integers and their determinant is $= \pm 1$, the substitution puts the different systems of integers $x_1, \ldots x_n$ into one-to-one correspondence with the different systems of integers $y_1, \ldots y_n$. Then $j$ is also the number of those systems of integers $y_1, \ldots y_n$ satisfying the condition $S(\mathfrak{o}\mathfrak{x}) \leq \Omega$ once the expressions \FR{27-4}{(4)} have been substituted in it for the coordinates $x_1, \ldots x_n$ of $\mathfrak{x}$. Now if the coefficients $a_{hk}$ are all in rational ratios to one another, a substitution \FR{27-4}{(4)} with integral coefficients and determinant $\pm 1$ can be found such that the forms $\xi_1, \ldots \xi_n$ have in $y_1, \ldots y_n$ the expressions
\FA{27-5}\[\begin{aligned} \xi_1 &= b_{11}y_1, \\ \dots &\dots\dots \\ \xi_n &= b_{1n}y_1 + \cdots + b_{nn}y_n,\end{aligned} \tag{5}\]
which satisfy the conditions
\[b_{hk} = 0 \quad (h > k), \quad b_{hh} > 0 \quad (h, k = 1, \ldots n).\]
\Pg{66}By the multiplication theorem for determinants, $b_{11} \ldots b_{nn}$ will then equal the absolute value of $D$.

To prove this assertion we need only consider the effect on the forms $\xi_1, \ldots \xi_n$ in \FR{27-1}{(1)} of the following four special substitutions with integral coefficients and determinant $\pm 1$. Let the new variables in these substitutions be called $u_1, \ldots u_n$. In the first substitution set $x_h = u_h - u_k$, in the second $x_h = u_h + u_k$, in the third $x_h = u_m$, $x_m = u_h$, and in the fourth $x_m = -u_m$, where the two indices $h$ and $k$, or $h$ and $m$, are taken distinct, and the single index $m$ is arbitrary, all indices being taken from $1, \ldots n$. The variables $x_1, \ldots x_n$ not named here are each simply set equal to the new variable with the same index. The square array of the coefficients of $\xi_1, \ldots \xi_n$ after these substitutions is then derived from the array of the coefficients in \FR{27-1}{(1)}:
\[\begin{vmatrix} a_{11}, & \ldots & a_{n1} \\ \dots & \dots & \dots \\ a_{1n}, & \ldots & a_{nn} \end{vmatrix},\]
by subtracting, in the first substitution, the $h$\textsuperscript{th} entry from the $k$\textsuperscript{th} in each row; by adding, in the second, the $h$\textsuperscript{th} to the $k$\textsuperscript{th} in each row; by interchanging, in the third, the $h$\textsuperscript{th} and $m$\textsuperscript{th} entries in each row; and by multiplying, in the fourth, the $m$\textsuperscript{th} entry in each row by $-1$.

Now if the forms $\xi_1, \ldots \xi_n$ in \FR{27-1}{(1)} do not already satisfy the conditions specified at \FR{27-5}{(5)}, let $\xi_m$ be the first of them that does not meet these conditions. If $m > 1$, then by \FR{27-5}{(5)} in particular the coefficients from the $m$\textsuperscript{th} on in $\xi_1, \ldots \xi_{m-1}$ are all zero, and then, as also when $m = 1$, the coefficients $a_{mm}, \ldots a_{nm}$ in $\xi_m$ cannot all be zero, since otherwise the determinant of $\xi_1, \ldots \xi_n$ would be zero. Now if at least two of these coefficients are nonzero, for example $a_{hm}$ and $a_{km}$ ($h \geq m$, $k \geq m$, $h \gtrless k$), and if, say, $\operatorname{abs} a_{hm} \leq \operatorname{abs} a_{km}$\Sic{10}, then applying the first or the second substitution, according as $a_{hm}$ and $a_{km}$ have the same or different signs, decreases the function $\operatorname{abs} \lambda a_{km}$ of the expressions \FR{27-1}{(1)}, which is an \emph{integer}. If, further, only one of these coefficients is nonzero and it is not $a_{mm}$ but, say, $a_{hm}$ ($h > m$), the third substitution interchanges this coefficient and the $m$\textsuperscript{th}; \Pg{67}and finally, if the $m$\textsuperscript{th} alone is nonzero but negative, the fourth substitution replaces it by the opposite positive quantity. If $m > 1$, none of these substitutions changes the coefficients of the forms preceding $\xi_m$ in the sequence $\xi_1, \ldots \xi_n$, because of the fact already pointed out above.

Now if after the substitution specified here for each case the new expressions for $\xi_1, \ldots \xi_n$ in $u_1, \ldots u_n$ still do not meet the conditions at \FR{27-5}{(5)}, we can continue working with these expressions by the same principle. A positive integer allows only a limited number of decreases after which it remains a positive integer, and on the other hand the number $m$ here allows only a limited number of increases. It is clear, then, that after a finite number of such operations we will have introduced in place of $x_1, \ldots x_n$, by an \Example{30}integral substitution with determinant $\pm 1$, variables $y_1, \ldots y_n$ in which $\xi_1, \ldots \xi_n$ are expressed as in \FR{27-5}{(5)}.

Now use the expressions \FR{27-5}{(5)} for $\xi_1, \ldots \xi_n$; $j$ denotes the number of systems of integers $y_1, \ldots y_n$ that satisfy the conditions
\[-\Omega \leq \xi_1 \leq \Omega, \ldots \quad -\Omega \leq \xi_n \leq \Omega.\]
The first of these conditions now contains only $y_1$, the second only $y_1$ and $y_2$, and so on. The first of these conditions can be written
\[-\frac{\Omega}{b_{11}} \leq y_1 \leq \frac{\Omega}{b_{11}}.\]
The number of integers $y_1$ satisfying it is certainly $\leq \frac{2\Omega}{b_{11}} + 1$ and $> \frac{2\Omega}{b_{11}} - 1$. For each of these numbers $y_1$ there may be numbers $y_2$ satisfying the second condition, and so on. If $m \leq n$ and $y_1, \ldots y_{m-1}$ is any definite system of integers satisfying the first $m - 1$ of those conditions, the number of integers $y_m$ that, together with this system, satisfy the $m$\textsuperscript{th} condition is $\leq \frac{2\Omega}{b_{mm}} + 1$ and $\geq \frac{2\Omega}{b_{mm}} - 1$. Now let the quantity $\Omega$, which is eventually to grow beyond every bound, already be greater than all $n$ quantities $\frac{b_{11}}{2}, \cdots \frac{b_{nn}}{2}$. It follows that the number $j$ is
\[\leq \left(\frac{2\Omega}{b_{11}} + 1\right)\Sic{11} \cdots \left(\frac{2\Omega}{b_{nn}} + 1\right) \quad \text{and} \quad > \left(\frac{2\Omega}{b_{11}} - 1\right) \cdots \left(\frac{2\Omega}{b_{nn}} - 1\right),\]
\Pg{68}and as the limit of the quotient $\frac{j}{\Omega^n}$ as $\Omega$ grows without bound we find $\frac{2^n}{b_{11} \ldots b_{nn}}$.

{\itshape Thus the volume of the parallelepiped \FR{27-2}{(2)} equals $\frac{2^n}{\operatorname{abs} D}$.\par}

\AtKey{\Here-sub-27-IV}IV. This result has so far been proved only on the assumption that the coefficients in the forms $\xi_1, \ldots \xi_n$ are all in rational ratios to one another. Now let these coefficients $a_{hk}$ be arbitrary real quantities. Let $\varepsilon$ be any positive quantity, and take any $n^2$ quantities $\varepsilon_{hk}$ $(h, k = 1, \ldots n)$ for which we have $\operatorname{abs} \varepsilon_{hk} \leq \varepsilon$ throughout; then set
\[\eta_k = (a_{1k} + \varepsilon_{1k}) x_1 + \cdots + (a_{nk} + \varepsilon_{nk}) x_n \qquad (k = 1, \ldots n),\]
that is,
\[\eta_k = \xi_k + \varepsilon_{1k} x_1 + \cdots + \varepsilon_{nk} x_n \qquad (k = 1, \ldots n).\]
On the boundary of the parallelepiped \FR{27-2}{(2)}, on the surface $S(\mathfrak{o}\mathfrak{x}) = 1$, at every point $\mathfrak{x}$ the quantities $\operatorname{abs} \xi_1, \ldots \operatorname{abs} \xi_n$ are all $\leq 1$ and at least one of them is always equal to 1; further, by \Go{\Here-sub-27-II}{II}., $\operatorname{abs} x_1, \ldots \operatorname{abs} x_n$ are all $\leq \Gamma$. Hence at every point $\mathfrak{x}$ of this surface the quantities
\[\operatorname{abs} \eta_1, \ldots \operatorname{abs} \eta_n\]
will all be $\leq 1 + n\varepsilon\Gamma$, and at least one of them will always be $\geq 1 - n\varepsilon\Gamma$. Now choose $\varepsilon < \frac{1}{n\Gamma}$; then $\eta_1, \ldots \eta_n$ cannot all vanish at any point $\mathfrak{x}$ on this surface and hence cannot all vanish at any point other than the origin. The determinant $|a_{hk} + \varepsilon_{hk}|$ of these forms is thus nonzero for all possible values $\varepsilon_{hk}$ with absolute values $\leq \varepsilon$, and since it depends linearly on each of these quantities, it also always has the same sign (as a continuous function of these quantities), namely the sign of $|a_{hk}| = D$. Further, we can specify a positive quantity $\delta$ depending only on $\varepsilon$, not on the $\varepsilon_{hk}$, that converges to zero together with $\varepsilon$, so that we always have $\operatorname{abs}(|a_{hk} + \varepsilon_{hk}| - |a_{hk}|) \leq \delta$.

Now for a moment let $T(\mathfrak{a}\mathfrak{b})$ denote the radial distances for which the parallelepiped
\[-1 \leq \eta_1 \leq 1, \ldots -1 \leq \eta_n \leq 1\]
is the gauge body. At every point of the surface $S(\mathfrak{o}\mathfrak{x}) = 1$ we then have, by what was just noted, $T(\mathfrak{o}\mathfrak{x}) \leq 1 + n\varepsilon\Gamma$ and $T(\mathfrak{o}\mathfrak{x}) \geq 1 - n\varepsilon\Gamma$. Thus the parallelepiped $S(\mathfrak{o}\mathfrak{x}) \leq 1$ contains \Pg{69}the whole parallelepiped $T(\mathfrak{o}\mathfrak{x}) \leq 1 - n\varepsilon\Gamma$, and is itself contained entirely in the parallelepiped $T(\mathfrak{o}\mathfrak{x}) \leq 1 + n\varepsilon\Gamma$. The volume sought for the first parallelepiped, $J$, is therefore certainly no smaller than the volume of the parallelepiped named second and no greater than that of the one named third (cf. \Go{\Here-sub-26-II}{26. II.} or \Go{\Here-sub-26-III}{III}). Now however $\varepsilon$ was chosen, the quantities $\varepsilon_{hk}$ can always be chosen within the range given by the inequalities $\operatorname{abs} \varepsilon_{hk} \leq \varepsilon$ so that all $n^2$ sums $a_{hk} + \varepsilon_{hk}$ are rational numbers. The volumes of the last two parallelepipeds can then be calculated by \Go{\Here-sub-27-III}{III}., and we get:
\[\frac{2^n (1 - n\varepsilon\Gamma)^n}{\operatorname{abs} |a_{hk} + \varepsilon_{hk}|} \leq J \leq \frac{2^n (1 + n\varepsilon\Gamma)^n}{\operatorname{abs} |a_{hk} + \varepsilon_{hk}|}.\]
Since $\varepsilon$ can now be chosen as small as we please and at the same time $|a_{hk} + \varepsilon_{hk}|$ can thus be brought as close as we please to the quantity $|a_{hk}| = D$, it follows that $J = \frac{2^n}{\operatorname{abs} D}$. Now that this expression for the volume of a parallelepiped is known to hold in general, the preceding inequality holds also for arbitrary $\varepsilon_{hk}$ for which we have $\operatorname{abs} \varepsilon_{hk} \leq \varepsilon$. This gives a further useful remark: If $\varepsilon$ is a positive quantity $< \frac{1}{n\Gamma}$ and any $n^2$ quantities $\varepsilon_{hk}$ with absolute values $\leq \varepsilon$ are taken, then the value of the determinant $|a_{hk} + \varepsilon_{hk}|$ always lies in the interval bounded by $|a_{hk}| (1 - n\varepsilon\Gamma)^n$ and $|a_{hk}| (1 + n\varepsilon\Gamma)^n$, the bounds included.

\setcounter{footnote}{0}\PaperStart{31}{28. Behavior of volumes under linear transformation of the coordinates}
\SecTitle{28.}{Behavior of volumes under linear transformation of the coordinates.}

Let
\FA{28-1}\[x_h = c_{h1} z_1 + \cdots + c_{hn} z_n \qquad (h = 1, \ldots n) \tag{1}\]
be a linear substitution with real coefficients and a nonzero determinant $|c_{hk}|$, and let $K$ be a set of points with a definite volume in $z_1, \ldots z_n$, which we will call $J_z$. \emph{Then $K$ also has a definite volume in $x_1, \ldots x_n$, and this volume is $= J_z \operatorname{abs} |c_{hk}|$.} For consider any net of cubes in $z_1, \ldots z_n$; let $\varkappa$ be the edge of its cubes, let $K_1, \ldots K_a$ be the cubes of the net consisting entirely of interior points of $K$, and let $K_{a+1}, \ldots K_u$ be the other cubes of the net containing at least one point of $K$. By hypothesis, choosing $\varkappa$ below a suitable bound makes $a\varkappa^n$ and $u\varkappa^n$ differ as little as we please from $J_z$. \Pg{70}The cubes $K_1, \ldots K_u$ are parallelepipeds in $x_1, \ldots x_n$; of these, $K_1, \ldots K_a$ are contained entirely in $K$ and are also entirely distinct in their interior points, and on the other hand $K$ is contained entirely in $K_1, \ldots K_u$ taken together.

Now consider any net of cubes in $x_1, \ldots x_n$, and form for it, as in \Go{\Here-sub-25-II}{25. II.}, the quantities $A$ and $U$ for $K$. If we denote the corresponding quantities for $K_1, \ldots$ by $A_1, U_1, \ldots$, we find (by \Go{\Here-sub-26-II}{26. II.} and \Go{\Here-sub-26-III}{III}.):
\[A_1 + \cdots + A_a \leq A, \quad U \leq U_1 + \cdots + U_u.\]
Now as the edge of \emph{this} net of cubes decreases, by what was proved in \Go{\Here-30}{27.} the quantities $A_1, \ldots A_a$ and $U_1, \ldots U_u$ each approach the quantity $\varkappa^n \operatorname{abs} |c_{hk}|$. With them the lower bound for $A$ and the upper bound for $U$ given here approach two quantities whose differences from $J_z \operatorname{abs} |c_{hk}|$ can be made as small as we please by decreasing $\varkappa$. This does indeed show that the set of points $K$ has, in $x_1, \ldots x_n$, a definite volume $= J_z \operatorname{abs} |c_{hk}|$.

With the help of this theorem we can find, for example, the volume of a cell (cf. \Go{\Here-12}{9.}). A cell with its apex at the origin is defined, by \Go{\Here-12}{9.}, by inequalities
\[0 \leq z_1 \leq \cdots \leq z_n \leq 1,\]
in which $z_1, \ldots z_n$ and $x_1, \ldots x_n$ are related by equations of the form \FR{28-1}{(1)}; the determinant of these equations equals the determinant formed from the $n$ rows of coordinates of the $n$ base vertices of the cell. The volume of the cell in $x_1, \ldots x_n$ then equals the absolute value of this determinant multiplied by the volume of the cell in $z_1, \ldots z_n$. This latter volume, as we see by considering nets of cubes in $z_1, \ldots z_n$ that have the origin as the center of one of their cubes, is the same for the $n!$ cells represented by
\[0 \leq z_{h_1} \leq \ldots \leq z_{h_n} \leq 1,\]
where $h_1, \ldots h_n$ denotes any permutation of $1, \ldots n$. Now these $n!$ cells are entirely distinct in their interior points and taken together make up exactly the region
\[0 \leq z_1 \leq 1, \ldots \quad 0 \leq z_n \leq 1\Sic{12}\]
of volume 1 in $z_1, \ldots z_n$; by the theorems in \Go{\Here-sub-26-II}{26. II.} and \Go{\Here-sub-26-III}{III}. the volume of each of these cells is therefore $\frac{1}{n!}$.

\setcounter{footnote}{0}\PaperStart{32}{29. Lower bound for concordant distance coefficients}
\SecTitle{\Pg{71}29.}{Lower bound for concordant distance coefficients.}

For the distance coefficients of concordant radial distances, a certain upper bound $G$ was found very simply in \Go{\Here-6}{3.} It deserves mention that from the volume of the gauge body of the radial distances, which we will call $J$, and this quantity $G$, we can also read off a \emph{positive lower} bound for the distance coefficients at once. The meaning of $G$ (cf. \Go{\Here-6}{3.}) was essentially that the $2n$ points for which one of the coordinates $x_1, \ldots x_n$ in each case is $\pm \frac{n}{G}$ and the remaining $n - 1$ coordinates are zero all belong to the gauge body, and that, though this does not matter here, at least one of these points lies on the gauge surface.

Let $\gamma$ be the \emph{greatest} lower bound for the distance coefficients. Then on the gauge surface there is at least one point $\mathfrak{c}$ at a span $\frac{1}{\gamma}$ from the origin. Let $c_1, \ldots c_n$ be the coordinates of such a point $\mathfrak{c}$, and suppose, say, that $c_h$ has absolute value $= \frac{1}{\gamma}$; next let $k$ run through the $n - 1$ numbers among $1, \ldots n$ different from $h$, and let $\vartheta_k$ in each case denote either $1$ or $-1$. The region defined by
\[\begin{gathered} x_h = c_h y_h, \quad x_k = c_k y_h + \frac{\vartheta_k n}{G} y_k \qquad \left(\begin{gathered} k = 1, \ldots n \\ \text{except for } h \end{gathered}\right) \\ y_1 \geq 0, \ldots y_n \geq 0, \quad y_1 + \cdots + y_n \leq 1\end{gathered}\]
then represents a cell with one vertex at the origin, one at $\mathfrak{c}$, and the remaining $n - 1$ vertices at the points just mentioned. Since the latter $n$ vertices all belong to the gauge body, by \Go{\Here-13}{10.} the cell is in each case contained entirely in the gauge body. All the $2^{n-1}$ cells that can be formed in this way are entirely distinct in their interior points; for at an interior point of such a cell we always have $y_k > 0$, and the signs $\vartheta_k$ that characterize the cell can then be read off with certainty from
\[\frac{G}{n}\left(x_k - \frac{c_k}{c_h} x_h\right) = \vartheta_k y_k.\]
Each of these cells has by \Go{\Here-31}{28.} a volume $\frac{n^{n-1}}{n!\, G^{n-1} \gamma}$.\Sic{13} Furthermore, in all these cells $\frac{x_h}{c_h} \geq 0$, and the gauge body contains still other interior points for which $\frac{x_h}{c_h} < 0$. By \Go{\Here-sub-26-II}{26. II.} it now follows \Pg{72}that
\[\frac{(2n)^{n-1}}{n!\, G^{n-1} \gamma} < J,\]
so that the positive quantity $\frac{(2n)^{n-1}}{n!\, G^{n-1} J}$ is $< \gamma$ and is thus a particular positive lower bound for the distance coefficients.

If the radial distances are also reversible, the gauge body has the origin as its center, and the region symmetric, with respect to the origin, to the region of the $2^{n-1}$ cells just considered is likewise contained entirely in the gauge body. These two regions are entirely distinct in their interior points, since $\frac{x_h}{c_h}$ is $\geq 0$ in one and $\leq 0$ in the other. We then have the stronger inequality $\frac{2^n n^{n-1}}{n!\, G^{n-1} J} \leq \gamma$.

\KOpening{C3}{1}{\Pg{73}Chapter Three.}{Bodies that, by virtue of their volume, contain more than one point with integral coordinates.}{Chapter Three. Bodies that, by virtue of their volume, contain more than one point with integral coordinates}

\setcounter{footnote}{0}\PaperStart{33}{30. An arithmetic theorem on nowhere concave bodies with a center}
\SecTitle{30.}{An arithmetic theorem on nowhere concave bodies with a center.}

Let the set of all points whose coordinates are all integral, that is, of all systems $x_1, \ldots x_n$ in which $x_1$ and so on through $x_n$ are integers, be called the \emph{\Example{97}number lattice}. A single point of this set will be called simply a \emph{\Example{32}lattice point}. The relative coordinates of all the lattice points with respect to a fixed lattice point give, afresh each time, all possible systems of values of $n$ integers. In this chapter and the ones that follow, we will develop some properties of the number lattice that are as notable for how readily they can be pictured as for the variety of important applications they allow.

Let $S(\mathfrak{a}\mathfrak{b})$ denote any \emph{radial distances}. That is, by the definitions in \Go{\Here-4}{1.}, for any point $\mathfrak{a}$ and any point $\mathfrak{b}$, $S(\mathfrak{a}\mathfrak{b})$ is always to have a definite value, positive if $\mathfrak{a}$ and $\mathfrak{b}$ are distinct and zero otherwise; and for distinct points $\mathfrak{a}$ and $\mathfrak{b}$, the quotient $\frac{S(\mathfrak{a}\mathfrak{b})}{E(\mathfrak{a}\mathfrak{b})}$, with $E(\mathfrak{a}\mathfrak{b})$\Sic{14} understood as the \emph{span} from $\mathfrak{a}$ to $\mathfrak{b}$ (cf. \Go{\Here-5}{2.}), is to depend only on the \emph{direction} $\mathfrak{a}\mathfrak{b}$. This quotient has been given the name \emph{distance coefficient} of the direction $\mathfrak{a}\mathfrak{b}$.

Suppose further that there is a \emph{positive} lower bound $g$ for all the distance coefficients. Then among all the radial distances from a fixed lattice point to all the other lattice points there is always a definite smallest value. For, as in \Go{\Here-6}{3.}, let $\frac{G}{n}$ denote the maximum of the $2n$ radial distances from the origin $\mathfrak{o}$ to the $2n$ lattice points that \Pg{74}each have one of the coordinates $x_1, \ldots x_n$ equal to $\pm 1$ and the other $n - 1$ equal to zero. The span from $\mathfrak{o}$ to each of these lattice points is one; one is obviously also the smallest span possible from a lattice point to any other lattice point. So there are certainly lattice points distinct from the origin to which the radial distance from the origin is $\leq \frac{G}{n}$. But there can certainly be only a limited number of such lattice points, for points at a radial distance $\leq \frac{G}{n}$ from the origin must have a span $\leq \frac{G}{ng}$ from it, that is, all $n$ coordinates $x_1, \ldots x_n$ of such points must have absolute values $\leq \frac{G}{ng}$\Sic{15}, and only a limited number of choices of integers $x_1, \ldots x_n$ can meet this condition. So we can find all the lattice points other than $\mathfrak{o}$ that have a radial distance $\leq \frac{G}{n}$ from $\mathfrak{o}$, and then pick out those for which that radial distance has its smallest value; let this smallest value be called $M$. Then $M$ is the smallest possible radial distance from the origin to the other lattice points and obviously the \emph{\Example{47}smallest possible radial distance in the number lattice} altogether, that is, from any lattice point to the other lattice points. Since the span between two distinct lattice points is always $\geq 1$, $M$ is in any case $\geq g$.

Now suppose further that the radial distances $S(\mathfrak{a}\mathfrak{b})$ are \emph{concordant}, so that for any three points $\mathfrak{a}$, $\mathfrak{b}$, $\mathfrak{c}$ we always have
\[S(\mathfrak{a}\mathfrak{c}) \leq S(\mathfrak{a}\mathfrak{b}) + S(\mathfrak{b}\mathfrak{c}).\]
As was proved in \Go{\Here-9}{6.}, this requirement entails the existence of a positive lower bound $g$ for all the distance coefficients. Now for an arbitrary lattice point $\mathfrak{a}$ construct the body of the radial distances $\leq \frac{M}{2}$ \emph{from} $\mathfrak{a}$ (cf. 7), and for an arbitrary \emph{other} lattice point $\mathfrak{c}$ the body of the radial distances $\leq \frac{M}{2}$ \emph{to} $\mathfrak{c}$. Then the first body cannot have any of its interior points in common with the second, for at a point $\mathfrak{b}$ in the interior of the first body we always have $S(\mathfrak{a}\mathfrak{b}) < \frac{M}{2}$; if we ever had $S(\mathfrak{b}\mathfrak{c}) \leq \frac{M}{2}$, it would follow that $S(\mathfrak{a}\mathfrak{c}) < M$, whereas by the meaning of $M$ we must have $S(\mathfrak{a}\mathfrak{c}) \geq M$.

Finally, suppose that the radial distances $S(\mathfrak{a}\mathfrak{b})$ are also \emph{reversible}, so that we always have $S(\mathfrak{b}\mathfrak{a}) = S(\mathfrak{a}\mathfrak{b})$. The \Pg{75}\emph{gauge surface} of the radial distances (the surface $S(\mathfrak{o}\mathfrak{x})=1$) can then be any nowhere concave surface with the origin as its center, and the surfaces of constant radial distance from a point $\mathfrak{a}$ are always identical to the surfaces of the same radial distances to $\mathfrak{a}$. From what we have just proved it follows that if we construct, for every single lattice point $\mathfrak{a}$, the body of the radial distance $\leq\frac{M}{2}$ from $\mathfrak{a}$, any two of these bodies will always be entirely distinct in their interior points. This fact now has the effect \emph{that for the smallest radial distance in the number lattice,} for $M$, \emph{there is an upper bound that depends only on the volume of the gauge body of the radial distances,} the body $S(\mathfrak{o}\mathfrak{x})\leq 1$, a theorem that in my judgment must be counted among the most fruitful in number theory.

Let $\Omega$ be any positive integer, an \emph{even} one, and consider all the lattice points that have a span $\leq\frac{\Omega}{2}$ from the origin $\mathfrak{o}$. These are the lattice points for which each of the coordinates $x_1, \ldots x_n$ equals one of the numbers $0, \pm 1, \pm 2, \ldots \pm\frac{\Omega}{2}$, so their number is $(\Omega+1)^n$. For each of these lattice points construct the body of the radial distances $\leq\frac{M}{2}$ from that point. Since by the above $M\leq\frac{G}{n}$\Sic{17}, each such body is always contained in the body of the spans $\leq\frac{G}{2ng}$ from the same lattice point, and so all $(\Omega+1)^n$ of those bodies taken together will be contained entirely in the body of the spans $\leq\frac{\Omega}{2}+\frac{G}{2ng}$ from the origin, that is, in the cube with edge $\Omega+\frac{G}{ng}$ and the origin as its center. Now since those bodies are entirely distinct in their interior points, by \Go{\Here-sub-26-II}{26. II.} the volume of this cube cannot be less than the sum of the volumes of those $(\Omega+1)^n$ bodies. Each of these bodies has volume $\left(\frac{M}{2}\right)^n J$, where $J$ is the volume of the gauge body, that is, of the body $S(\mathfrak{o}\mathfrak{x})\leq 1$\Sic{18}. This gives the inequality
\[\left(\Omega+\frac{G}{ng}\right)^n\geq(\Omega+1)^n\left(\frac{M}{2}\right)^n J,\]
or
\[\left(\frac{1+\frac{G}{ng\Omega}}{1+\frac{1}{\Omega}}\Sic{19}\right)^n\geq\left(\frac{M}{2}\right)^n J.\]

\Pg{76}Here $M$ and $J$ have definite values, while for $\Omega$ we can take any positive even integer, however large. So this inequality contradicts any assumption about $M$ and $J$ that would give $\left(\frac{M}{2}\right)^n J>1$, and lets us conclude that
\[1\geq\left(\frac{M}{2}\right)^n J\Sic{20}.\]
It follows that if $J=2^n$, then $M\leq 1$, and if $J>2^n$, then $M<1$. We can state this result as follows if we add the fact that the number lattice is symmetric with respect to each of its points just as it is with respect to the origin:

{\itshape A nowhere concave body that has its center at a point of the number lattice, and a volume $=2^n$, always contains at least two more points of the number lattice, be it in its interior, be it on its boundary.\par}

A nowhere concave body that has its center at a point of the number lattice, and a volume $>2^n$, always contains at least two more points of the number lattice in its interior.

It is evident that a cube with a lattice point as its center and with volume $<2^n$, that is, with edge $<2$, contains no further lattice points.

These theorems can be given the following, purely analytic formulation (cf. \Go{\Here-27}{24.}):

{\itshape Let $f(x_1, \ldots x_n)$ be any function of $x_1, \ldots x_n$ that has the value zero for the single system $x_1=0, \ldots x_n=0$ and a definite positive value for every other system $x_1, \ldots x_n$, and that further satisfies in full the following functional conditions:
\FA{30-I}\[f(tx_1, \ldots tx_n)=tf(x_1, \ldots x_n),\ \textup{if}\ t>0\ \textup{holds}\tag{I}\]
\FA{30-II}\[f(y_1+z_1, \ldots y_n+z_n)\leq f(y_1, \ldots y_n)+f(z_1, \ldots z_n)\tag{II}\]
\FA{30-III}\[f(-x_1, \ldots -x_n)=f(x_1, \ldots x_n).\tag{III}\]
By \Go{\Here-28}{25.} the $n$-fold integral $\int dx_1 \ldots dx_n$, taken \Example{53}with all directions of integration positive over the region $f(x_1, \ldots x_n)\leq 1$, then always has a definite value; let this value be called $J$. Then there is always at least one system of integers $l_1, \ldots l_n$ for \Pg{77}which
\[0<f(l_1, \ldots l_n)\leq\frac{2}{\sqrt[n]{J}}.\]
\textup{By \FR{30-III}{(III)}, the same relation will always hold for the opposite system $-l_1, \ldots -l_n$ as well.}\par}

\setcounter{footnote}{0}\PaperStart{34}{31. Steps in the number lattice}
\SecTitle{31.}{\Example{77}Steps in the number lattice.}

From now on, except in the last chapter, we will speak only of radial distances that are both concordant and reversible. With such radial distances fixed, let the bodies of the radial distances $\leq\frac{M}{2}$ from the individual lattice points, which by \Go{\Here-33}{30.} are entirely distinct in their interior points but meet at boundary points, be called \emph{steps} in the number lattice, and let each such body be called the step around the lattice point it contains. Such a system of steps in the number lattice is always completely determined by the step around the origin, and any nowhere concave body with the origin as its center can serve as the step around the origin if it contains in its interior no point other than the origin with coordinates $\frac{l_1}{2}, \ldots \frac{l_n}{2}$, where $l_1, \ldots l_n$ are integers, but does have such points on its boundary. For a given first step, exactly those other steps have at least one point in common with it whose lattice points are at the smallest possible radial distance $M$ from its lattice point; let us call these the steps \emph{neighboring} the first.

By the theorem in \Go{\Here-33}{30.}, the volume of every step in a system of steps in the number lattice is $\leq 1$. But nowhere concave surfaces with a center do not give rise only to \emph{inequalities} in which integers figure; they also have properties that can be expressed in \emph{congruences}.

By the meaning of $M$, the body of the radial distances $\leq M$ from the origin has no lattice point in its interior other than the origin itself, but at least two lattice points on its boundary. From the argument at the beginning of \Go{\Here-33}{30.}, there are in any case only a limited number of distinct lattice points on the boundary of this body; let this number be called $A$. The directions from the origin to these $A$ lattice points are the \emph{\Example{72}directions \Pg{78}of smallest radial distance in the number lattice}, in the sense that from each lattice point $\mathfrak{l}$, other lattice points at radial distance $M$ from $\mathfrak{l}$ are found in these directions and no others. At the same time $A$ is the number of steps neighboring a fixed step.

Let $a_1, \ldots a_n$ be any one of the $A$ lattice points on the surface of the radial distance $M$ from the origin. Then the point $-a_1, \ldots -a_n$ also lies on this surface, which is symmetric with respect to the origin. So the $A$ directions in question are all in pairs of opposite directions, and $A$ must in any case be an even number.

If $q$ denotes any integer $>1$, then $q$ can never divide all of $a_1, \ldots a_n$, so that they cannot be $\equiv 0, \ldots 0 \pmod{q}$; for otherwise $\frac{a_1}{q}, \ldots \frac{a_n}{q}$ would also be a lattice point. It would be distinct from the origin, and the radial distance from the origin to it would be $=\frac{M}{q}<M$, contrary to the meaning of $M$.

If, further, $p$ denotes an integer $>2$, and if on the surface of the radial distance $M$ from the origin there is a third lattice point $b_1, \ldots b_n$ distinct from $a_1, \ldots a_n$ and $-a_1, \ldots -a_n$, then the following congruences can never all hold at once:
\[b_1\equiv a_1, \ldots b_n\equiv a_n \pmod{p}.\]
For by the nature of nowhere concave bodies, along with $-a_1, \ldots -a_n$ and $b_1, \ldots b_n$ every single point of the segment joining the two, and so also the point $\frac{b_1-a_1}{2}, \ldots \frac{b_n-a_n}{2}$, belongs to the body of the radial distances $\leq M$ from the origin. The radial distance from the origin to the point $\frac{b_1-a_1}{p}, \ldots \frac{b_n-a_n}{p}$ will then be $\leq\frac{2}{p}M<M$, so, being distinct from the origin, this point cannot be a lattice point by the meaning of $M$, as had to be proved. Likewise, if $p>2$\Sic{22}, then by the preceding remark the following $n$ congruences can never all hold at once either:
\[-a_1\equiv a_1, \ldots -a_n\equiv a_n \pmod{p}.\]

Thus every direction from the origin to a lattice point at radial distance $M$ from the origin is always uniquely determined by the residues alone of the coordinates of that lattice point with respect to any modulus $p>2$.

\Pg{79}If, for example, we take $p = 3$, then for the residues $a_1, \ldots a_n \pmod{3}$ at those $A$ lattice points, since the one system $0, \ldots 0 \pmod{3}$ is also excluded for them, there are altogether $3^n - 1$ systems to consider. Each can occur at no more than one of those points, so we have
\[A \leq 3^n - 1.\]

{\itshape A nowhere concave body with its center at a point of the number lattice and no further lattice points in its interior never contains more than $3^n - 1$ lattice points on its boundary.\par}

The cube with the origin as its center and edge 2 is a body of the kind in question here. On its boundary lie all the lattice points for which each of the $n$ coordinates has one of the three values $0, 1, -1$ and not all coordinates are zero at once; these are exactly $3^n - 1$ lattice points. Further, let $l_{hk} (h, k = 1, \ldots n)$ be any $n^2$ integers with determinant $|l_{hk}| = \pm 1$, and let $l_1, \ldots l_n$ be any integers as well. Then, by the substitution
\[x_h = l_{h1} y_1 + \cdots + l_{hn} y_n + l_h \qquad (h = 1, \ldots n),\]
the systems of integers $x_1, \ldots x_n$ correspond to systems of integers $y_1, \ldots y_n$ and conversely, so the parallelepiped defined by
\[-1 \leq y_1 \leq 1, \ldots -1 \leq y_n \leq 1\]
will likewise always contain its center as its only interior lattice point and exactly $3^n - 1$ lattice points on its boundary.

The last argument has given us nothing for the modulus 2. Now let $a_1, \ldots a_n$ again be any one of the $A$ lattice points on the surface of the radial distance $M$ from the origin. For the lattice point $-a_1, \ldots -a_n$, which also lies on this surface, we certainly have
\[-a_1 \equiv a_1, \ldots -a_n \equiv a_n \pmod{2}.\]
Now if there were a third lattice point $b_1, \ldots b_n$ on this surface, distinct from those two, for which
\[b_1 \equiv a_1, \ldots b_n \equiv a_n \pmod{2},\]
then $\frac{b_1 - a_1}{2}, \ldots \frac{b_n - a_n}{2}$ would also be a lattice point and, by the above, would have a radial distance $\leq M$ from the origin. Since this lattice point would be distinct from the origin, its \Pg{80}radial distance from the origin would then also have to be $= M$; furthermore, this point would lie on the segment from $-a_1, \ldots -a_n$ to $b_1, \ldots b_n$ but would be distinct from these endpoints. So there would be three distinct points on the surface of the radial distance $M$ from the origin lying in a straight line.

By \Go{\Here-21}{18.} the latter is ruled out on an everywhere convex surface. If, then, to begin with, the surface in question has this character, only pairs of lattice points symmetric with respect to the origin can have the same residues of their coordinates modulo 2 on it. And since the one system $0, \ldots 0 \pmod{2}$ is also excluded for these residues, so that only $2^n - 1$ systems are possible, it follows that:

{\itshape A body bounded by an everywhere convex surface, with its center at a lattice point and with no further lattice points in its interior, never contains more than $2^{n+1} - 2$ lattice points on its boundary.\par}

In general we can draw this further conclusion from the congruences just assumed. Both $\frac{b_1 - a_1}{2}, \ldots \frac{b_n - a_n}{2}$ and $\frac{b_1 + a_1}{2}, \ldots \frac{b_n + a_n}{2}$ would have to be lattice points on the surface of the radial distance $M$ from the origin. At least one supporting plane to this surface, that is, a plane that does not cut through it (cf. \Go{\Here-11}{8.}), could then be constructed through each of these points. Since the first point would lie on the segment from $-a_1, \ldots -a_n$ to $b_1, \ldots b_n$ and be distinct from its endpoints, such a plane through the first point would have to contain both these points. For the corresponding reason, such a plane through the second point would have to contain the points $a_1, \ldots a_n$ and $b_1, \ldots b_n$. Now a supporting plane to that surface cannot contain the origin, and so cannot contain both $a_1, \ldots a_n$ and $-a_1, \ldots -a_n$ at once. So at least two distinct supporting planes to that surface would be possible through $b_1, \ldots b_n$. This gives the following consequence, which we will use later: If a lattice point $b_1, \ldots b_n$ on the surface of the radial distance $M$ from the origin admits only a single supporting plane to the surface through it, then apart from that point and the point $-b_1, \ldots -b_n$, no further lattice point on the surface has the same residues of its coordinates modulo 2 as that point.

\setcounter{footnote}{0}\PaperStart{35}{32. Steps of greatest volume}
\SecTitle{\Pg{81}32.}{\Example{78}Steps of greatest volume.}

Let any nowhere concave body with its center at the origin again serve as the gauge body of radial distances $S(\mathfrak{a}\mathfrak{b})$, let $J$ be the volume of this body, and $M$ the smallest radial distance in the number lattice. Then by \Go{\Here-33}{30.} we have the inequality
\FA{32-1}\[M^n J \leq 2^n. \tag{1}\]

We will now ask under what circumstances the equality sign holds in this inequality, that is, when steps in the number lattice have the greatest volume possible for them, a volume $= 1$. Such steps will be called \emph{steps of greatest volume}; they have a number of remarkable properties, and it is of great interest to get to know them. First we can show that \emph{in inequality \FR{32-1}{(1)} the equality sign holds if and only if the bodies of the radial distances $\leq \frac{M}{2}$ from the individual lattice points,} that is, the steps in the number lattice, \emph{take in every point $x_1, \ldots x_n$,} covering the manifold of the $x_1, \ldots x_n$ \Example{51}without gaps, so to speak.

\AtKey{\Here-sub-32-I}I. To show this, we need first of all a criterion by which we can tell when the phenomenon just described occurs. Now every point $\mathfrak{x}$ has a definite smallest radial distance from the points of the number lattice, that is, a minimum of the values $S(\mathfrak{l}\mathfrak{x})$ as $\mathfrak{l}$ runs through all the lattice points. For if we picture the cubes of edge 1 with the individual lattice points as their centers, this net of cubes takes in any point $\mathfrak{x}$, that is, each point $\mathfrak{x}$ belongs to at least one of these cubes. The span from the center of such a cube containing $\mathfrak{x}$ to $\mathfrak{x}$ is then $\leq \frac{1}{2}$, so the radial distance is $\leq \frac{1}{2} G$. So there is always at least one lattice point from which the radial distance to $\mathfrak{x}$ is $\leq \frac{1}{2} G$; but this condition can certainly be met only by those lattice points from which the span to $\mathfrak{x}$ is $\leq \frac{G}{2g}$, hence only by a finite number of lattice points. The minimum of the radial distances to $\mathfrak{x}$ from all these lattice points is then the smallest possible radial distance from the number lattice to $\mathfrak{x}$; let this minimum be called $\varphi(\mathfrak{x})$. Then $\varphi(\mathfrak{x}) = 0$ or $> 0$, according as $\mathfrak{x}$ is itself a lattice point or not.

\Pg{82}Now this function $\varphi(\mathfrak{x})$ is a continuous function of the coordinates of $\mathfrak{x}$. For if $\mathfrak{y}$ is a second point, then the radial distance to $\mathfrak{y}$ from a lattice point for which the radial distance to $\mathfrak{x}$ is $\varphi(\mathfrak{x})$ is in any case $\leq \varphi(\mathfrak{x}) + S(\mathfrak{x}\mathfrak{y})$, so that
\[\varphi(\mathfrak{y}) \leq \varphi(\mathfrak{x}) + S(\mathfrak{x}\mathfrak{y}), \varphi(\mathfrak{y}) - \varphi(\mathfrak{x}) \leq G E(\mathfrak{x}\mathfrak{y});\]
and hence $\operatorname{abs} (\varphi(\mathfrak{y}) - \varphi(\mathfrak{x}))$ is less than any given positive quantity $\sigma$ as long as the span from $\mathfrak{x}$ to $\mathfrak{y}$ is less than $\varepsilon = \frac{\sigma}{G}$.

Furthermore, the function $\varphi(\mathfrak{x})$ always has the same value for points whose corresponding coordinates all differ by integers, so it takes on all its possible values already in the cube with the origin $\mathfrak{o}$ as center and edge 1. Now since this cube is a closed set of points, by \Go{\Here-25}{22.} it contains at least one point $\mathfrak{p}$ for which the value of $\varphi(\mathfrak{x})$ is not less than at any other point of this cube, and thus not less than at any point $\mathfrak{x}$ at all. Let $\frac{1}{2} \mathsf{M}$ be the value of $\varphi(\mathfrak{p})$; then $\frac{1}{2} \mathsf{M}$ is the greatest value the smallest radial distance from the number lattice can take for any point. In any case $\frac{1}{2} \mathsf{M} \geq \frac{1}{2} M$; for if $\mathfrak{x}$ is any point for which $S(\mathfrak{x}\mathfrak{o}) = \frac{M}{2}$, the radial distance to $\mathfrak{x}$ from any lattice point other than $\mathfrak{o}$ must, by the meaning of $M$, be $\geq \frac{M}{2}$\Sic{23}. Since we have also assumed reversible radial distances, we have at the same time $\mathrm{S}(\mathfrak{o}\mathfrak{x}) = S(\mathfrak{x}\mathfrak{o}) = \frac{M}{2}$, and so for such a point $\mathfrak{x}$ we will always have $\varphi(\mathfrak{x}) = \frac{M}{2}$. Now it is clear that if $\frac{1}{2} \mathsf{M}$ is $= \frac{1}{2} M$, every single point $\mathfrak{x}$ is contained in at least one of the steps set around the lattice points, whereas if $\frac{1}{2} \mathsf{M} > \frac{1}{2} M$, the point $\mathfrak{p}$ is certainly an exterior point for each of these steps without exception.

Now take first the case $\mathsf{M} = M$. The steps, the bodies of the radial distances $\leq \frac{M}{2}$ from the individual lattice points, then cover the manifold of the $x_1, \ldots x_n$ without gaps. Now since $M \leq \frac{G}{n}$ (cf. \Go{\Here-33}{30.}), each step \Pg{83}certainly contains only points that have a span $\leq \frac{G}{2ng}$ from the lattice point of the step. Let $\Omega$ be any positive even integer such that $\frac{\Omega}{2} > \frac{G}{2ng}$, and as in \Go{\Here-33}{30.} consider only the steps around the lattice points that have a span $\leq \frac{\Omega}{2}$ from the origin; there are $(\Omega + 1)^n$ such lattice points. The steps around these lattice points are then certainly the only ones that can contain points at a span $\leq \frac{\Omega}{2} - \frac{G}{2ng}$ from the origin, so the body of the spans $\leq \frac{\Omega}{2} - \frac{G}{2ng}$ from the origin must be contained entirely in these $(\Omega + 1)^n$ steps. Each of them has volume $\left(\frac{M}{2}\right)^n J$, with $J$ understood to be the volume of the gauge body of the radial distances, so by \Go{\Here-sub-26-III}{26. III.} we have
\[(\Omega + 1)^n \left(\frac{M}{2}\right)^n J \geq \left(\Omega - \frac{G}{ng}\right)^n.\]
Since here all quantities except $\Omega$ have definite values but $\Omega$ can be taken greater than any given amount, this inequality contradicts any assumption that does not lead to
\[M^n J \geq 2^n,\]
and so implies this second inequality. Since the inequality $M^n J \leq 2^n$ also holds, we now see first that in this last inequality the equality sign certainly holds if $\frac{1}{2} \mathsf{M}$, the maximum that the smallest radial distance from the number lattice can reach for a point, is $= \frac{1}{2} M$.

If, second, $\frac{1}{2} \mathsf{M} > \frac{1}{2} M$, we can instead always specify a definite positive amount such that $M^n J$ must be less than $2^n$ by at least that amount. For, assuming $\frac{1}{2} \mathsf{M} > \frac{1}{2} M$, let $\mathfrak{p}$, as above, be a point with a span $\leq \frac{1}{2}$ from $\mathfrak{o}$ for which the smallest radial distance from the number lattice is $= \frac{1}{2} \mathsf{M}$. If we construct, for $\mathfrak{p}$ and for all points whose relative coordinates with respect to $\mathfrak{p}$ are all integers, the bodies of the radial distances $\leq \frac{1}{2} N$ to these individual points, with $N$ any fixed positive quantity $\leq \mathsf{M} - M$, these bodies will never have interior points in common with the steps around the lattice points. Moreover, just as the latter bodies, \Pg{84}the steps, are entirely distinct in their interior points, so too the bodies just constructed will be entirely distinct in their interior points if we choose $N \leq M$; for the points whose relative coordinates with respect to $\mathfrak{p}$ are all integers obviously have exactly the same radial distances among themselves as the lattice points do among themselves. We satisfy both these conditions on $N$ and at the same time choose $N$ as large as possible by setting $N = \mathsf{M} - M$ if $\mathsf{M} - M \leq M$, and $N = M$ if $\mathsf{M} - M > M$. In either case $N$ then has a definite positive value, and the bodies in the two collections we have defined, all taken together, are entirely distinct in their interior points.

Now pair each individual \Example{79}step around a lattice point with the body from the second collection of bodies whose center has the same relative coordinates with respect to the lattice point as $\mathfrak{p}$ has with respect to $\mathfrak{o}$. Since the span from $\mathfrak{o}$ to $\mathfrak{p}$ is $\leq \frac{1}{2}$ and $N \leq M \leq \frac{G}{n}$, every point of any such system, made up of a step and the body paired with it, will then have a span $\leq \frac{1}{2} + \frac{G}{2ng}$ from the center of the step. Now if we consider only those systems associated with lattice points at a span $\leq \frac{\Omega}{2}$ from the origin, with $\Omega$ any positive even integer, then all these systems will be contained entirely in the body of the spans $\leq \frac{\Omega}{2} + \frac{1}{2} + \frac{G}{2ng}$ from the origin. There are $(\Omega + 1)^n$ lattice points singled out here, and of the two bodies in each system, one always has volume $\left(\frac{M}{2}\right)^n J$ and the other volume $\left(\frac{N}{2}\right)^n J$. By \Go{\Here-sub-26-II}{26. II.} this gives the inequality
\[\left(\Omega + 1 + \frac{G}{ng}\right)^n \geq (\Omega + 1)^n \left(\frac{M}{2}\right)^n J + (\Omega + 1)^n \left(\frac{N}{2}\right)^n J.\]
Here once again all quantities except $\Omega$ have definite values, while $\Omega$ can be taken greater than any given value. So from a certain value of $\Omega$ on, this inequality would contradict any assumption at odds with the inequality
\[2^n \geq M^n J + N^n J,\]
and thus it culminates in this second inequality. Now $N$ here is a strictly positive quantity. So this inequality shows that in the present case $M^n J$ falls short of $2^n$ by at least \Pg{85}the positive amount $N^n J$. So the condition that the previous argument already showed to be sufficient for steps of greatest volume is also necessary for them: the manifold of the $x_1, \ldots x_n$ is built up out of such steps without gaps.

\AtKey{\Here-sub-32-II}II. Now let any steps in the number lattice of volume 1 be given, and as in \Go{\Here-34}{31.} let $A$ denote the number of steps neighboring a single step. If $l_1, \ldots l_n$ is any system of $n$ integers that are not $\equiv 0, \ldots 0 \pmod{2}$, then the point with coordinates $\frac{l_1}{2}, \ldots \frac{l_n}{2}$ is not a lattice point, and by the meaning of steps in the number lattice this point can never lie in the interior of a step either. For if it lay, say, in the interior of the step around a lattice point $m_1, \ldots m_n$, then as the midpoint of the segment from the lattice point $m_1, \ldots m_n$ to the lattice point $l_1 - m_1, \ldots l_n - m_n$, it would also have to lie in the interior of the step around this last lattice point, and so two distinct steps would have an interior point in common, which cannot happen. But as we have shown, steps of greatest volume take in every single point. So a point $\frac{l_1}{2}, \ldots \frac{l_n}{2}$ for which $l_1, \ldots l_n$ are integers but not all even must always belong to the boundary of at least one step, since it cannot lie in the interior of any. Suppose for the point in question this is so for the step around the lattice point $m_1, \ldots m_n$. Then the point with coordinates $\frac{l_1}{2} - m_1, \ldots \frac{l_n}{2} - m_n$ belongs to the boundary of the step around the origin, and so the step around the lattice point $l_1 - 2m_1, \ldots l_n - 2m_n$ is a \Example{13}neighboring step of the step around the origin. The same will then be true of the step around the lattice point $-l_1 + 2m_1, \ldots -l_n + 2m_n$. Now the coordinates of these two lattice points are $\equiv l_1, \ldots l_n \pmod{2}$. So among the coordinates of the lattice points in the steps neighboring the step around the origin, any system of residues $l_1, \ldots l_n \pmod{2}$ distinct from $0, \ldots 0 \pmod{2}$ occurs at least twice, and from this it follows that
\[A \geq 2^{n+1} - 2.\]

{\itshape If a nowhere concave body with its center at a lattice point and no further lattice points in its interior has volume $= 2^n$, there are always at least $2^{n+1} - 2$ lattice points on the boundary of the body.\par}

\setcounter{footnote}{0}\PaperStart{36}{33. More on how steps of greatest volume fit together without gaps}
\SecTitle{\Pg{86}33.}{More on how steps of greatest volume fit together without gaps.}

The criterion developed above for how steps of greatest volume fit together without gaps can be replaced by a criterion concerning the boundary of such steps.

Let any radial distances $S(\mathfrak{a}\mathfrak{b})$ that are both concordant and reversible again be given, with $J$ and $M$ having the same meaning for them as before. Further, let $\frac{1}{2} \mathsf{M}$ again denote the maximum that the smallest radial distance from the number lattice to an unspecified point can reach. We found that $\mathsf{M} \geq M$, and by \Go{\Here-35}{32.} the sign in the inequality $M^n J \leq 2^n$ is $<$ or $=$ according as $\mathsf{M} > M$ or $\mathsf{M} = M$. Now these two cases can be distinguished in another way as well.

Let $K$ be the step around the origin; the boundary of $K$ is the surface of the radial distance $\frac{1}{2} M$ from the origin. Every point $\mathfrak{x}$ of this surface is at radial distance $\leq \frac{3}{2} M$ from the lattice points whose radial distance to the origin is $M$. An argument like the one in \Go{\Here-35}{32.} then shows that for each such point $\mathfrak{x}$ there is also a definite smallest value among the radial distances to $\mathfrak{x}$ from all lattice points except the origin. Let this value be called $\psi(\mathfrak{x})$; by the meaning of $M$ it must always be $\geq \frac{M}{2}$. For reasons like those that applied to the function $\varphi(\mathfrak{x})$ in \Go{\Here-35}{32.}, this function $\psi(\mathfrak{x})$ is also a continuous function of the coordinates of $\mathfrak{x}$. Now the surface of the radial distance $\frac{M}{2}$ from the origin is a closed set of points and is contained entirely in the cube of edge $\frac{G}{ng}$ with the origin as its center. So by \Go{\Here-25}{22.} there is at least one point $\mathfrak{r}$ on this surface at which $\psi(\mathfrak{x})$ is not less than at any other point of this surface; let $\frac{1}{2} \mathrm{R}$ be the value of this function at $\mathfrak{r}$. In any case $\mathrm{R} \geq M$. We will now show that the relation $\mathsf{M} = M$ is equivalent to $\mathrm{R} = M$, and that the relation $\mathsf{M} > M$ is equivalent to $\mathrm{R} > M$. To do so, we have to show, on the one hand, that $\mathrm{R} > M$ necessarily implies $\mathsf{M} > M$ and, on the other, that $\mathsf{M} > M$ necessarily implies $\mathrm{R} > M$. \emph{It will then be necessary and sufficient for \Pg{87}steps of greatest} \emph{volume that every one of their boundary points belong to at least two steps at once}, a way of looking at how such steps fit together without gaps that leads more readily to actually finding them than the criterion developed for them in \Go{\Here-35}{32.}

If $\mathrm{R} > M$, then the point in the direction $\mathfrak{o}\mathfrak{r}$ from $\mathfrak{o}$ beyond $\mathfrak{r}$, at radial distance $= \frac{\mathrm{R} - M}{4}$ from $\mathfrak{r}$, is at radial distance $= \frac{M}{2} + \frac{\mathrm{R} - M}{4} = \frac{\mathrm{R} + M}{4}$ from $\mathfrak{o}$ and at radial distance at least $= \frac{\mathrm{R}}{2} - \frac{\mathrm{R} - M}{4} = \frac{\mathrm{R} + M}{4}$ from every other lattice point. It follows that for this point $\mathfrak{x}$ the smallest radial distance from all the lattice points, the value of $\varphi(\mathfrak{x})$, is $= \frac{\mathrm{R} + M}{4} > \frac{M}{2}$, and so indeed $\mathsf{M} > M$.

Showing that $\mathsf{M} > M$ necessarily implies $\mathrm{R} > M$ is harder. The assumption $\mathsf{M} > M$ says that the given steps do not fill the manifold of the $x_1, \ldots x_n$ completely. Then, and this is what we will show first, one can always construct a system of steps in the number lattice that also fails to fill this manifold completely and in which the boundary of every step lies in a \emph{finite} number of planes, while each step completely contains the given step around the same lattice point.

There are obviously lattice points at radial distance $= 2M$ from the origin, and the number of all lattice points whose radial distance from the origin is $> M$ and $\leq 2M$ is finite; for such points must have a span $\leq \frac{2M}{g} \leq \frac{2G}{ng}$ from the origin. Among all the radial distances from the origin to this finite number of lattice points we can then find the next greater radial distance after $M$ that is possible from one lattice point to another. Let this radial distance be called $M(1 + \vartheta)$; then $\vartheta$ is a definite \emph{positive} quantity, and is $\leq 1$. Further, let the system $a_1, \ldots a_n$ denote any one of the lattice points at radial distance $M$ from the origin; let the number of these lattice points again be denoted by $A$. All points with coordinates $\frac{l_1}{2}, \cdots \frac{l_n}{2}$, where $l_1, \ldots l_n$ are integers but the system is distinct from $0, \ldots 0$ and from each of the $A$ systems $a_1, \ldots a_n$, then have radial distances $\geq \frac{M}{2}(1 + \vartheta)$ from the origin.

\Pg{88}Now take a positive integer $\Omega$ large enough to make $\frac{M}{2}\left(1 + \frac{G}{g\Omega}\right) < \frac{\mathsf{M}}{2}$ and at the same time $\leq \frac{M}{2}(1 + \vartheta)$. By \Go{\Here-18}{15.} there is a way to construct, for this $\Omega$, a nowhere concave body $Q_1$ that, first, has its boundary lying entirely in a finite number of supporting planes, second, contains the whole step $K$, the body of the radial distances $\leq \frac{M}{2}$ from the origin, and third, is itself contained entirely in the body of the radial distances $\leq \frac{M}{2}\left(1 + \frac{G}{g\Omega}\right)$ from the origin. By the method given in \Go{\Here-18}{15.} for constructing such a body, since $K$ has the origin as its center, $Q_1$ will also be symmetric with respect to the origin (cf. the last remark in 15).

The $A$ points, any one of which can be denoted by $\frac{a_1}{2}, \cdots \frac{a_n}{2}$, belong to the boundary of $K$; therefore at least one supporting plane to $K$ can be constructed through each of these $A$ points. Since the body $K$ and the set of these $A$ points both have the origin as their center, it will also be possible to draw supporting planes to $K$ through these $A$ points in such a way that for any two of these points symmetric with respect to the origin, the planes are also symmetric with respect to the origin, and so parallel to each other. If we then put together these $A$ planes through the $A$ points—they need not all be distinct—with all the supporting planes to $Q_1$ that are \emph{essential} to its boundary (cf. \Go{\Here-18}{15.}), none of these planes passes through the origin. In every direction from the origin there is at least one point, and always only a finite number of points, in all these planes taken together, and among them there is always a definite point of smallest span from the origin. The set of all points specified in this way in all possible directions from the origin then has among all the planes in question at least one supporting plane through each of its points, and so this set of points is again a nowhere concave surface around the origin that is contained entirely in a finite number of its supporting planes. In keeping with its construction from $Q_1$ and $K$, this surface again has the origin as its center. Further, no point of this surface lies in the interior of $K$, and no point of it is an exterior point of $Q_1$; but the $A$ points $\frac{a_1}{2}, \cdots \frac{a_n}{2}$ lie on the surface itself.

\Pg{89}Let $K_1$ be the nowhere concave body now enclosed by this surface (cf. \Go{\Here-20}{17.}). So the boundary of $K_1$ is contained entirely in a finite number of supporting planes to $K_1$; the body $K_1$ contains the step $K$ and is itself contained entirely in $Q_1$; finally, no point with coordinates $\frac{l_1}{2}, \cdots \frac{l_n}{2}$, with $l_1, \ldots l_n$ integers not all zero, lies in the interior of $K_1$. Thus the body $K_1$ can again serve as a step around the origin. If we take the body $K_1$ around the origin and reproduce it around each individual lattice point (see \Go{\Here-10}{7.}), we get a system of steps in the number lattice that indeed satisfies the conditions given above: every one of these new steps has its boundary lying entirely in a finite number of supporting planes and always contains the old step around the same lattice point. Further, let $\mathfrak{p}$ be a point with a span $\leq \frac{1}{2}$ from the origin for which the smallest radial distance from the lattice points is $= \frac{\mathsf{M}}{2}$, a point that certainly exists by the argument above. By the condition $\frac{M}{2}\left(1 + \frac{G}{g\Omega}\right) < \frac{\mathsf{M}}{2}$, the points in the new steps always have a radial distance $< \frac{\mathsf{M}}{2}$ from the lattice point of the step, so such a point $\mathfrak{p}$ will still lie outside every one of the new steps, and thus they too will fail to take in \emph{every} point.

Using the principles of \Go{\Here-15}{12.}, we can now show that there are points on the boundaries of the new steps that belong to only a single such step. The point $\mathfrak{p}$ was to have a span $\leq \frac{1}{2}$ from the origin $\mathfrak{o}$; $\mathfrak{p}$ lies outside every one of the new steps, whereas $\mathfrak{o}$ lies in the interior of one, and the same will hold for every point $\mathfrak{q}$ with a span $< \frac{g}{2G}$ from $\mathfrak{o}$, since these points certainly have a radial distance $< \frac{g}{2}$ from $\mathfrak{o}$ and $g \leq M$ (cf. \Go{\Here-33}{30.}). Now $\frac{g}{2G} \leq \frac{1}{2}$, so the segments from $\mathfrak{p}$ to all the points $\mathfrak{q}$ just described will also always have a span $\leq \frac{1}{2}$ from $\mathfrak{o}$ at every point (cf. \Go{\Here-11}{8.}). Now in each of the new steps every point has a span $\leq \frac{M}{2g}(1 + \vartheta)$ from the lattice point of the step, that is, $\leq \frac{G}{ng}$, since $\vartheta \leq 1$ and $M \leq \frac{G}{n}$. So the segments \Pg{90}in question can meet boundary points only of those new steps whose centers have a span $\leq \frac{1}{2} + \frac{G}{ng}$ from $\mathfrak{o}$. There are only a finite number of such new steps, and we can then specify a finite number of planes that contain the entire boundaries of all \emph{these} steps.

By \Go{\Here-sub-12-II}{12. II.} we can then always choose a point $\mathfrak{q}$ in the range just specified such that the segment $\mathfrak{p}\mathfrak{q}$, first, does not lie wholly in any of the planes in question and, second, never meets two distinct ones of these planes at one and the same point. The segment $\mathfrak{p}\mathfrak{q}$ will thus meet these planes one at a time and at only a finite number of points. When we order those points by increasing span from $\mathfrak{p}$, there will be a definite first point $\mathfrak{t}$ that belongs to the boundary of one of the new steps. This point $\mathfrak{t}$ will then belong to the boundary of only a single one of the new steps; for whenever it belongs to such a step, it is an \emph{internal} point in a definite \emph{wall} of the step (cf. \Go{\Here-17}{14.} and \Go{\Here-18}{15.}). If $\varepsilon$ then denotes the minimum of the smallest spans from $\mathfrak{t}$ to the planes of the other walls of the step, all points with a span $< \varepsilon$ from $\mathfrak{t}$ that the plane of the first wall separates from $\mathfrak{p}$ are interior points of the step. Now if $\mathfrak{t}$ belonged to two distinct new steps, they would consequently have interior points in common, contrary to the notion of steps in the number lattice.

Let $s_1, \ldots s_n$ be the coordinates of the lattice point of the new step to which $\mathfrak{t}$ belongs. Then the point whose relative coordinates with respect to $\mathfrak{t}$ are $-s_1, \ldots -s_n$ will lie on the boundary of the new step around the origin, that is, of $K_1$, and will belong to no other new step. The entire segment from $\mathfrak{o}$ to this point will then meet only $K_1$ among the new steps, and since each new step contains the corresponding old one, it certainly has no points in common with any old step except possibly $K$. Thus the point where this segment meets the boundary of $K$ will belong to the boundary of only this one of the given steps, and so for this point $\mathfrak{x}$ the value of $\psi(\mathfrak{x})$ is $> \frac{M}{2}$, and hence indeed $\mathrm{R} > M$ here.

\setcounter{footnote}{0}\PaperStart{37}{34. Plane boundaries of steps of greatest volume}
\SecTitle{\Pg{91}34.}{Plane boundaries of steps of greatest volume.}

We will now show what the last arguments already suggest: the boundary of a step of greatest volume always lies entirely in a finite number of supporting planes.

\AtKey{\Here-sub-34-I}I. Consider first any concordant and reversible radial distances $S(\mathfrak{a}\mathfrak{b})$. As before, let $M$ be the smallest radial distance in the number lattice, $A$ the number of lattice points at radial distance $M$ from the origin, $a_1, \ldots a_n$ any one of these $A$ points, and $K$ the body of the radial distances $\leq \frac{M}{2}$ from the origin; finally, let $M(1 + \vartheta)$ be the next greater radial distance after $M$ in the number lattice, so that $\vartheta$ is a definite \emph{positive} quantity.

As in \Go{\Here-36}{33.}, construct a supporting plane to $K$ through each of the $A$ points $\frac{a_1}{2}, \cdots \frac{a_n}{2}$ on the boundary of $K$, again in such a way that for any two of these points symmetric with respect to the origin, the supporting planes are also symmetric to each other with respect to the origin. To these $A$ planes, which need not all be distinct, now add the surface of the radial distance $\frac{M}{2}(1 + \vartheta)$ from the origin. This surface is nowhere concave and so admits at least one supporting plane through each of its points, with all points of that plane at radial distance $\geq \frac{M}{2}(1 + \vartheta)$ from the origin. No supporting plane of this surface, and none of the $A$ planes constructed earlier, contains the origin. Then in every direction from the origin there is always \emph{one} point on this last surface and never more than one point in any one of those $A$ planes, so there is always a definite point that belongs to the union of that surface and those $A$ planes and has the smallest possible span from the origin under that condition. The set of all points specified in this way in all possible directions from the origin has, among all the supporting planes of that surface and those $A$ particular planes, at least one supporting plane through each of its points. And so by \Go{\Here-20}{17.} this set \Pg{92}of points is again a nowhere concave surface, and obviously again has the origin as its center. Let $L$ be the nowhere concave body enclosed by this surface.

Now the points of the boundary of $L$ all have radial distance $\geq \frac{M}{2}$ from the origin, so the body $L$ contains the whole step $K$. The $A$ points $\frac{a_1}{2}, \cdots \frac{a_n}{2}$ on the boundary of $K$ also belong to the boundary of $L$. Furthermore, since all points on the boundary of $L$ have radial distance $\leq \frac{M}{2}(1 + \vartheta)$ from the origin, no point with coordinates $\frac{l_1}{2}, \cdots \frac{l_n}{2}$, where $l_1, \ldots l_n$ are integers, lies in the interior of $L$ other than the origin. So the body $L$, like $K$, has the character of a step around the origin and must likewise have a volume $\leq 1$.

Now we can show that the volume of $L$ must be strictly greater than that of $K$ unless $L$ and $K$ are identical. For every point $\mathfrak{x}$ on the boundary of $L$ we have $S(\mathfrak{o}\mathfrak{x}) \geq \frac{M}{2}$ and $\leq \frac{M}{2}(1 + \vartheta) \leq \frac{G}{n}$. Now the boundary of $L$ is a \emph{closed} set of points (cf. \Go{\Here-14}{11.}) and is contained entirely in the cube with the origin as its center and edge $\frac{2G}{ng}$\Sic{26}; moreover, $S(\mathfrak{o}\mathfrak{x})$ is a continuous function of the coordinates of $\mathfrak{x}$. So by \Go{\Here-25}{22.} there is at least one point $\mathfrak{h}$ on the boundary of $L$ whose radial distance from the origin is not less than that of any other point on this boundary. Let $\frac{M}{2}(1 + \lambda)$ be the value of $S(\mathfrak{o}\mathfrak{h})$, so that $0 \leq \lambda \leq \vartheta$. It is now clear that $K$ and $L$ are identical or not according as $\lambda = 0$ or $> 0$.

In the latter case $\lambda > 0$, the segment $\mathfrak{o}\mathfrak{h}$ will meet the boundary of $K$ at a point $\mathfrak{e}$ distinct from $\mathfrak{h}$. For a moment let $T(\mathfrak{a}\mathfrak{b})$ denote the radial distances for which $L$ is the body of the radial distances $\leq \frac{M}{2}$ from the origin. For the point $\mathfrak{e}$ we then have
\[S(\mathfrak{o}\mathfrak{e}) = \frac{M}{2}, \quad T(\mathfrak{o}\mathfrak{e}) = \frac{M}{2(1 + \lambda)},\]
and since these radial distances $T(\mathfrak{a}\mathfrak{b})$ are concordant, \Pg{93}the body $T(\mathfrak{e}\mathfrak{x}) \leq \frac{M\lambda}{2(1 + \lambda)}$ is also contained entirely in the body $T(\mathfrak{o}\mathfrak{x}) \leq \frac{M}{2}$, that is, in $L$. Now a supporting plane to the body $S(\mathfrak{o}\mathfrak{x}) \leq \frac{M}{2}$, that is, to $K$, can be drawn through $\mathfrak{e}$. Such a plane divides the body $T(\mathfrak{e}\mathfrak{x}) \leq \frac{M\lambda}{2(1 + \lambda)}$ into two closed regions symmetric to each other with respect to $\mathfrak{e}$, each then having a volume equal to half the volume of this body. The latter fact follows from the arguments in \Go{\Here-sub-26-I}{26. I}, \Go{\Here-sub-26-II}{II}, \Go{\Here-sub-26-III}{III}, together with the easily proved fact that a set of points lying entirely in a plane and contained entirely in a cube of finite edge always has volume zero. Now the supporting plane drawn through $\mathfrak{e}$ to $K$ separates $\mathfrak{o}$ from points in one of the two regions in question, and this region is then entirely distinct from $K$ in its interior points. The same then holds for the region symmetric to this one with respect to $\mathfrak{o}$, which will likewise be contained entirely in $L$ and at the same time be completely distinct from the first region. Thus $L$ contains the body $K$ and, in addition, two regions each of half the volume of the body $T(\mathfrak{e}\mathfrak{x}) \leq \frac{M\lambda}{2(1 + \lambda)}$, and all three regions are entirely distinct in their interior points. By \Go{\Here-sub-26-II}{26. II.} the volume of $L$ must therefore exceed the volume of $K$ by at least the fraction $\left(\frac{\lambda}{1 + \lambda}\right)^n$ of its own volume.

\AtKey{\Here-sub-34-II}II. Now if $K$ is to be a step of greatest volume, that is, of volume $1$, then the volume of $L$ cannot be greater than the volume of $K$, since it too is still $\leq 1$. So $\lambda = 0$, and $L$ and $K$ must be identical. But then, since $\vartheta > 0$, the surface $S(\mathfrak{o}\mathfrak{x}) = \frac{M}{2}(1 + \vartheta)$ contributes no point to the boundary of $L$. Thus this boundary, now also the boundary of $K$ itself, must always be contained entirely in any such choice of supporting planes to $K$ through the $A$ points $\frac{a_1}{2}, \cdots \frac{a_n}{2}$ that form a configuration of planes with the origin as its center, and so in any case in at most $A$ distinct planes.

Among these planes we will now pick out the ones that are indispensable to the boundary of $K$, that is, the ones that must appear in every case when supporting planes to $K$ are required through all points of the boundary of $K$. It will then turn out that these planes indispensable to the boundary \Pg{94}of $K$ already provide, by themselves, a supporting plane through every point of this boundary.

Let the equations of the \emph{essentially different} planes among the $A$ planes first envisaged in \Go{\Here-sub-34-I}{I}. be written $\xi_1 = 0$, $\xi_2 = 0, \ldots$, in such a form that the left sides of these equations are all positive at the origin and, for any two planes symmetric with respect to the origin, contain the same constant terms, so that they turn into one another when $x_1, \ldots x_n$ are replaced by $-x_1, \ldots -x_n$. We have proved above that the body $K$ must be identical to the region defined by the inequalities
\[\xi_1 \geq 0, \quad \xi_2 \geq 0, \ldots.\]
If we now define $K$ in some other way by a finite number of such inequalities, which of these last inequalities must always appear again?

Consider in turn each of the $A$ points $\frac{a_1}{2}, \cdots \frac{a_n}{2}$ on the boundary of $K$ for which $a_1, \ldots a_n$ are all integers. First let $\mathfrak{d}$ be one of these points for which only a single one of the expressions $\xi_1, \xi_2, \ldots$ is zero, so that the others are all $> 0$; let that expression be called $\Xi$. Then the plane $\Xi = 0$ is the only supporting plane to $K$ through the point $\mathfrak{d}$ and hence can never be dispensed with in specifying $K$ as indicated. For if $\varepsilon$ denotes the minimum of the smallest spans from $\mathfrak{d}$ to the planes other than $\Xi = 0$ among $\xi_1 = 0$, $\xi_2 = 0, \ldots$, then all points in the plane $\Xi = 0$ with a span $\leq \varepsilon$ from $\mathfrak{d}$ still belong to $K$, and every plane distinct from $\Xi = 0$ would cut through the set of these points.

Second, let $\mathfrak{d}$ be one of those $A$ points, if any such points occur among them at all, for which several of the expressions $\xi_1, \xi_2, \ldots$ are zero; let the expressions in question be called $\xi', \xi'', \ldots$. Then in each case the expression
\[\Upsilon = \xi' + \xi'' + \cdots\]
is likewise $\geq 0$ at all points of $K$ and $= 0$ at the point $\mathfrak{d}$, so $\Upsilon = 0$ also gives a supporting plane to $K$ through $\mathfrak{d}$.

Now if for every one of those $A$ points $\frac{a_1}{2}, \cdots \frac{a_n}{2}$ \Pg{95}of the first kind we determine the expression $\Xi$, and for every one of those points of the second kind the expression $\Upsilon$, all the equations $\Xi = 0$ and $\Upsilon = 0$ that arise in this way (which we can distinguish by indices) again give supporting planes to $K$ through all those $A$ points. And because of the convention we made at the start about the expressions $\xi_1, \xi_2, \ldots$, the configuration of all these planes will again have the origin as its center, just as the configuration of those $A$ points does. By what we have proved above, the inequalities
\FA{34-1}\[\Xi_1 \geq 0,\ \Xi_2 \geq 0,\ \ldots;\quad \Upsilon_1 \geq 0,\ \Upsilon_2 \geq 0, \ldots \tag{1}\]
must then give the body $K$ once again. We can now show that the region defined in this way must be identical to the region specified by
\FA{34-2}\[\Xi_1 \geq 0,\quad \Xi_2 \geq 0, \ldots. \tag{2}\]
This says at the same time that there must always be points $\mathfrak{d}$ of the first kind, the ones that lead to forms $\Xi$, since otherwise the latter region would mean the set of all possible points.

To begin with, region \FR{34-2}{(2)} certainly contains region \FR{34-1}{(1)}. Now let $\mathfrak{p}$ be any point that does \emph{not} belong to region \FR{34-1}{(1)}. The origin $\mathfrak{o}$ is an interior point of region \FR{34-1}{(1)}, that is, of $K$. By \Go{\Here-sub-12-II}{12. II.} we can therefore find an interior point $\mathfrak{q}$ in this region such that nowhere on the segment $\mathfrak{p}\mathfrak{q}$, apart from the point $\mathfrak{p}$, do two of the expressions $\xi_1, \xi_2, \ldots$ vanish at the same time. The segment leads from an exterior point of region \FR{34-1}{(1)} to an interior point of that region, a nowhere concave body. Now find the point $\mathfrak{r}$ on the segment that belongs to the boundary of the body. None of the equations $\Upsilon = 0$ can hold at $\mathfrak{r}$, since at $\mathfrak{r}$ all the expressions $\xi_1, \xi_2, \ldots$ must be $\geq 0$ and no two of these expressions can be zero at once. So an equation $\Xi = 0$ must hold at $\mathfrak{r}$; but at $\mathfrak{q}$, as an interior point of \FR{34-1}{(1)}, we have $\Xi > 0$ for the expression in question, and so at $\mathfrak{p}$ the inequality $\Xi < 0$ must hold. Hence $\mathfrak{p}$ does not belong to region \FR{34-2}{(2)} either. Thus, conversely, region \FR{34-2}{(2)} is contained in region \FR{34-1}{(1)}, and these regions are indeed identical.

So the supporting planes to $K$ that are necessary for the boundary of the step $K$ of greatest volume, and sufficient by themselves, are the planes through those of the $A$ points $\frac{a_1}{2}, \cdots \frac{a_n}{2}$ on the boundary of $K$ through each of which only one supporting plane to $K$ is \Pg{96}possible. Now at the end of \Go{\Here-34}{31.} we noted that if $a_1, \ldots a_n$ is a lattice point at the smallest possible radial distance $M$ from the origin through which only \emph{one} supporting plane to the body of the radial distances $\leq M$ from the origin is possible, then apart from this point and the lattice point $-a_1, \ldots -a_n$ no further lattice point on the boundary of this body can have coordinates $\equiv a_1, \ldots a_n \pmod{2}$. Thus on the boundary of $K$ there can be at most $2^{n+1} - 2$ points $\frac{a_1}{2}, \cdots \frac{a_n}{2}$ with integral values $a_1, \ldots a_n$ through each of which only one supporting plane to $K$ can be constructed, and so the boundary of a step of greatest volume always lies entirely in no more than $2^{n+1} - 2$ planes. This theorem can also be stated as follows:

{\itshape If a nowhere concave body with its center at a point of the number lattice and no further lattice points in its interior has a volume $= 2^n$, then the boundary of the body is always contained entirely in no more than $2^{n+1} - 2$ supporting planes.\par}

One particular consequence is that a body with an everywhere convex boundary and its center at a lattice point, with a volume $= 2^n$, must always contain further lattice points in its \emph{interior}.

\setcounter{footnote}{0}\PaperStart{38}{35. How the walls fit together in steps of greatest volume}
\SecTitle{35.}{How the walls fit together in steps of greatest volume.}

\AtKey{\Here-sub-35-I}I. Let steps in the number lattice of volume 1 be given, and let $K$ be the step around the origin. By \Go{\Here-37}{34.} there are then a finite number of definite supporting planes to $K$ that together contain the whole boundary of $K$, and each of them contains at least one point $\frac{a_1}{2}, \cdots \frac{a_n}{2}$ with integral values $a_1, \ldots a_n$ that lies in none of the other planes. The set of all points of $K$ in \emph{one} of these planes will be called, as in \Go{\Here-17}{14.}, a \emph{wall} of $K$. By \Go{\Here-36}{33.} it is necessary and sufficient for $K$ in fact to have a volume $= 1$ that every point in the walls of $K$ also belong to at least one step neighboring $K$. We can give a concrete picture of the particular character that the walls of $K$ must have as a result.

Let
\[\Xi_1 = 0,\ \Xi_2 = 0, \ldots\]
\Pg{97}be the equations of the planes of the different walls of $K$, and suppose the equations are written so that the constant terms on the left all have the value $\frac{1}{2}$. Then $K$ will be represented by
\FA{35-1}\[\Xi_1 \geq 0,\quad \Xi_2 \geq 0, \ldots, \tag{1}\]
and none of these inequalities can be dispensed with in specifying $K$. If $\Xi$ denotes any one of the expressions $\Xi_1, \Xi_2, \ldots$, there are always points of $K$ for which $\Xi$ alone among these expressions is zero and the others are all positive. Because $K$ has the origin as its center, whenever an expression $\Xi$ occurs among these expressions, so does the expression $-\left(\Xi - \frac{1}{2}\right) + \frac{1}{2} = -\Xi + 1$, so that in $K$ each expression $\Xi$ must be both $\geq 0$ and $\leq 1$.

Now let $a_1, \ldots a_n$ or $\mathfrak{a}$ run through all the lattice points that are centers of the steps neighboring $K$, and in each case denote the point $\frac{\mathfrak{a} + \mathfrak{o}}{2}$ or $\frac{a_1}{2}, \cdots \frac{a_n}{2}$ by $\mathfrak{d}$. The step around a point $\mathfrak{a}$ is then always symmetric to the step $K$ around $\mathfrak{o}$ with respect to $\mathfrak{d}$, since the first step has its center at $\mathfrak{a}$, the second at $\mathfrak{o}$, and $\mathfrak{d}$ is the midpoint of the segment $\mathfrak{o}\mathfrak{a}$.

First suppose that a point $\mathfrak{d}$ is an \emph{internal} point in a wall of $K$, and let $\Xi$ be the expression in \FR{35-1}{(1)} corresponding to this wall. Now the inequality $\Xi \geq 0$ holds for $K$, and hence the inequality $\Xi \leq 0$ holds in the step around the point $\mathfrak{a}$, so these two steps have only points in the plane $\Xi = 0$ in common. The set of points belonging to the step around $\mathfrak{a}$ in this plane is obviously symmetric to the wall of $K$ in this plane with respect to $\mathfrak{d}$. Let us call the set of points common to the wall of $K$ in this plane and the set symmetric to that wall with respect to $\mathfrak{d}$ simply the \emph{\Example{16}overlap} of this wall with respect to the point $\mathfrak{d}$. The step around $\mathfrak{o}$ and the step around $\mathfrak{a}$ then share exactly this overlap. The overlap obviously has the point $\mathfrak{d}$ as its center and also as an internal point, and any \emph{internal} point in it can belong to no step in the number lattice other than the steps around $\mathfrak{o}$ and $\mathfrak{a}$, since otherwise we would have the contradiction that two distinct steps must have interior points in common. Thus when a wall of $K$ contains distinct points $\mathfrak{d}$ as internal points, \Pg{98}the overlaps of the wall with respect to those individual points will always be entirely distinct in their internal points.

Second, if a point $\mathfrak{d}$ is not an internal point in a wall of $K$, then $\mathfrak{d}$ belongs to two or more walls of $K$ at once. All other points that the step $K$ may have in common with the step around $\mathfrak{a}$ will then belong to each of these walls at once, and so the two steps certainly have no internal point in a wall of $K$ in common. So internal points in the walls of $K$ can occur only in the overlaps of these walls considered above. But as soon as this is true in a wall of $K$ for \emph{every internal} point, every point of the rim of the wall is also taken in by the corresponding overlaps of the wall, since a point of the rim is a point of accumulation of internal points on every segment joining it to an internal point of the wall. Thus we have a necessary and sufficient test for the step $K$ to have a volume $= 1$: \emph{Every wall of $K$ must be made up, without gaps, of its overlaps with respect to the internal points $\frac{a_1}{2}, \cdots \frac{a_n}{2}$ belonging to it, with integral $a_1, \ldots a_n$.}

\AtKey{\Here-sub-35-II}II. From this result, in the cases where $n > 2$, remarkable relations follow among the expressions $\Xi_1, \Xi_2, \ldots,$ that determine the walls of $K$. These expressions were taken so that their constant term is always $= \frac{1}{2}$. Let $\Xi$ be any of these expressions. The principles on linear inequalities developed in \Go{\Here-15}{12.} and \Go{\Here-39}{36.} then show that among the other walls of $K$ there are some that have in common with the wall of $K$ in the plane $\Xi = 0$ certain points belonging to no third wall of $K$. Of all the walls of $K$, the ones just described are then the only ones essential for determining the rim of the wall in $\Xi = 0$. Let $\Eta_1, \Eta_2, \ldots$ be the expressions among $\Xi_1, \Xi_2, \ldots,$ corresponding to these walls. The wall of $K$ in $\Xi = 0$ is then completely defined by the conditions
\FA{35-2}\[\Xi = 0;\ \Eta_1 - \Xi \geq 0,\ \Eta_2 - \Xi \geq 0\Sic{28}, \ldots. \tag{2}\]
Here the expressions $\Eta_1 - \Xi$, $\Eta_2 - \Xi$ are homogeneous in $x_1, \ldots x_n$, and no two of them can be multiples of each other. For if $\Eta$ denotes any one of the expressions $\Eta_1, \Eta_2, \ldots,$ there \Pg{99}are always points of $K$ for which $\Xi$ and $\Eta$ vanish but none of the other expressions just listed do. For any such point, the plane $\Eta - \Xi = 0$ is then the only plane through the point and the origin at once that does not cut through the set of all points of $K$ for which $\Xi = 0$ and $\Eta = 0$. Therefore whenever we find the wall of $K$ in $\Xi = 0$ defined in any way by a system of conditions
\[\Xi = 0;\ \Upsilon_1 \geq 0,\ \Upsilon_2 \geq 0, \ldots,\]
with $\Upsilon_1$, $\Upsilon_2$, $\ldots$ a finite number of homogeneous linear polynomials in $x_1, \ldots x_n$, we will have to find among these expressions a positive multiple of each of the forms $\Eta_1 - \Xi$, $\Eta_2 - \Xi, \ldots$.

Now we will show that for each expression $\Eta$ in the list $\Eta_1$, $\Eta_2, \ldots$ there is always a definite second expression in this list, $\Zeta$, satisfying a relation
\FA{35-3}\[\alpha\left(\Xi - \frac{1}{2}\right) = \beta\left(\Eta - \frac{1}{2}\right) + \gamma\left(\Zeta - \frac{1}{2}\right), \tag{3}\]
in which $\alpha$, $\beta$, $\gamma$ are not all zero.

First it is clear that for a given $\Eta$ at most \emph{one} other expression $\Zeta$ from that list can stand in such a relation. For to begin with $\gamma$ must be different from zero: otherwise, because of the points for which we have $\Xi = 0$, $\Eta = 0$, it would follow from \FR{35-3}{(3)} first that $\alpha = \beta$, and then, since $\alpha$, $\beta$, $\gamma$ are not to be all zero, that $\Xi = \Eta$, which cannot be. Likewise, in such a relation \FR{35-3}{(3)} $\beta$ must be different from zero. Further, we must have $\frac{\beta + \gamma - \alpha}{2\gamma} > 0$, since, by the meaning of $\Eta_1$, $\Eta_2, \ldots$, there are points of $K$ for which $\Xi = 0$, $\Eta = 0$, but $\Zeta \gtrless 0$ and hence $> 0$; likewise we must have $\frac{\beta + \gamma - \alpha}{2\beta} > 0$. So $\beta$ and $\gamma$ must also have the same sign, and if we put \FR{35-3}{(3)} in the form
\[(\Eta - \Xi) + \frac{\beta + \gamma - \alpha}{\beta}\left(\Xi - \frac{1}{2}\right) = -\frac{\gamma}{\beta}(\Zeta - \Xi),\]
we see that $\frac{\beta + \gamma - \alpha}{2\beta}$ is exactly the greatest value that $\Eta$ takes on the wall of $K$ in $\Xi = 0$, and so this quantity is determined completely by $\Xi$, $\Eta$ and the body $K$. The last formula then shows, since no two of the expressions $\Eta_1 - \Xi$, $\Eta_2 - \Xi, \ldots$ can be multiples of each other, that for a given $\Eta$ there can indeed be only one expression $\Zeta$. \Pg{100}Since the body $K$ has the origin as its center, it follows further, as we noted above, that $\Eta$ and $\Zeta$ must always be $\leq 1$ in $K$. Thus in \FR{35-3}{(3)} we must also have $\frac{\beta + \gamma - \alpha}{2\beta} \leq 1$ and $\frac{\beta + \gamma - \alpha}{2\gamma} \leq 1$, from which finally, since $\beta$ and $\gamma$ are to have the same sign, it follows that $\frac{\alpha}{\gamma} \geq 0$.

To see that for each expression $\Eta$ in the list $\Eta_1$, $\Eta_2, \ldots$ there really is another expression $\Zeta$ in this list related to $\Eta$ in the stated way, we argue as follows. Let $\mathfrak{d}$ run through all the internal points of the wall of $K$ in $\Xi = 0$ for which $2\mathfrak{d} - \mathfrak{o}$ is a lattice point. Let the values of $\Eta_1$, $\Eta_2, \ldots$ at $\mathfrak{d}$ be called $\frac{\tau_1}{2}$, $\frac{\tau_2}{2}, \cdots$ in each case; $\tau_1$, $\tau_2, \ldots$ are always all $> 0$. Then the overlap of the wall of $K$ in $\Xi = 0$ with respect to a point $\mathfrak{d}$ is represented by
\[\begin{gathered} \Xi = 0; \quad \Eta_1 - \Xi \geq 0, \quad \Eta_2 - \Xi \geq 0, \ldots, \\ -\Eta_1 + \tau_1 + \Xi - 2\tau_1\Xi \geq 0, \quad -\Eta_2 + \tau_2 + \Xi - 2\tau_2\Xi \geq 0, \ldots.\end{gathered}\]
Each inequality here has again been written so that equality in it specifies a plane through the origin. Of all these planes, again only those that contain points of the region lying in no second plane are essential for specifying the region first defined by all of them. By \Go{\Here-sub-35-I}{I}. the wall of $K$ in $\Xi = 0$ is now to be assembled in its entirety from all the regions of this kind with respect to the different points $\mathfrak{d}$ that come into consideration for the wall. The number of these regions is finite.

Now we can find a point $\mathfrak{y}$ in the wall of $K$ in $\Xi = 0$ at which $\Eta - \Xi = 0$, but at which no other of the expressions $\Eta_1 - \Xi$, $\Eta_2 - \Xi, \ldots$ vanishes, nor does any of the expressions
\FA{35-4}\[-\Eta_1 + \tau_1 + \Xi - 2\tau_1\Xi,\ -\Eta_2 + \tau_2 + \Xi - 2\tau_2\Xi, \ldots \tag{4}\]
for the various points $\mathfrak{d}$ in question here unless it is a multiple of $\Eta - \Xi$. Since $\Eta - \Xi \geq 0$ everywhere in that wall and its overlaps with respect to distinct points $\mathfrak{d}$ are always entirely distinct in their internal points, the point $\mathfrak{y}$ will belong to only a single one of these overlaps. Let $\mathfrak{v}$ be the point $\mathfrak{d}$ corresponding to this overlap and $\frac{\tau}{2}$ the value of $\Eta$ at $\mathfrak{v}$. Then \Pg{101}the inequality $\Eta - \Xi \geq 0$ is essential for defining this overlap, and since the overlap has the point $\mathfrak{v}$ as its center, the inequality $-\Eta + \tau + \Xi - 2\tau\Xi \geq 0$ will also be essential. Now there are two possible cases. The left side of this last inequality may be a multiple of one of the expressions $\Eta_1 - \Xi$, $\Eta_2 - \Xi, \ldots$; that expression cannot then be $\Eta - \Xi$, since there are points for which we have $\Xi = 0$, $\Eta = 0$, and the quantity $\tau$ is different from zero. So in this case there will be an expression $\Zeta$ distinct from $\Eta$ among the expressions $\Eta_1$, $\Eta_2, \ldots$, and a quantity $\varkappa$ such that
\[-\Eta + \tau + \Xi - 2\tau\Xi = \varkappa(\Zeta - \Xi),\]
from which relation \FR{35-3}{(3)} follows if we set
\[\alpha : \beta : \gamma = 1 - 2\tau + \varkappa : 1 : \varkappa.\]

But if this case does not occur, we can certainly find a point $\mathfrak{y}^*$ in that overlap with respect to $\mathfrak{v}$ for which $-\Eta + \tau + \Xi - 2\tau\Xi = 0$, but for which none of the expressions $\Eta_1 - \Xi$, $\Eta_2 - \Xi, \ldots$ vanishes, nor does any of the expressions \FR{35-4}{(4)} for the various points $\mathfrak{d}$ in question here unless it is a multiple of the first expression. Since this point $\mathfrak{y}^*$ is then an internal point of the wall of $K$ in $\Xi = 0$, it will belong to one more of those overlaps, and to only \emph{one} more, because different overlaps are always distinct in their internal points. Then the inequality $-\Eta + \tau + \Xi - 2\tau\Xi \leq 0$ is essential for defining \emph{this} overlap. Let $\mathfrak{v}^*$ be the point $\mathfrak{d}$ corresponding to this overlap; then $-\Eta + \tau + \Xi - 2\tau\Xi$ must be a \emph{negative} multiple of one of the expressions \FR{35-4}{(4)} with respect to $\mathfrak{v}^*$. This cannot be the expression belonging to the form $\Eta$, since there are points for which we have $\Xi = 0$, $\Eta = 0$, and all the quantities $\tau_1$, $\tau_2, \ldots$ are positive. So in this case there is an expression $\Zeta$ distinct from $\Eta$ in the list $\Eta_1$, $\Eta_2, \ldots$ and there are two quantities $\tau^*$ and $\varkappa^*$ such that
\[-\Eta + \tau + \Xi - 2\tau\Xi = -\varkappa^*(-\Zeta + \tau^* + \Xi - 2\tau^*\Xi),\]
from which relation \FR{35-3}{(3)} follows if we set
\[\alpha : \beta : \gamma = 1 - 2\tau + \varkappa^* - 2\varkappa^*\tau^* : 1 : \varkappa^*.\]

\KOpening{C4}{1}{\Pg{102}Chapter Four.}{Applications of the preceding investigation.}{Chapter Four. Applications of the preceding investigation}

\setcounter{footnote}{0}\PaperStart{39}{36. Linear forms with integral indeterminates and with arbitrary real coefficients}
\SecTitle{36.}{Linear forms with integral indeterminates and with arbitrary real coefficients.}

We will now apply the theorems of the last chapter to particular problems.

First, let us recall the definition of a nowhere concave body with a center. Let $f(x_1, \ldots x_n)$ denote any function satisfying the following conditions:
\FA{36-A}\[\left\{\begin{gathered} f(x_1, \ldots x_n) > 0, \text{ unless } x_1 = 0, \ldots x_n = 0 \text{ all hold,} \\ f(0, \ldots 0) = 0, \\ f(tx_1, \ldots tx_n) = tf(x_1, \ldots x_n), \text{ if } t > 0 \text{ holds;}\end{gathered}\right. \tag{A}\]
\FA{36-B}\[f(x_1 + y_1, \ldots x_n + y_n) \leq f(x_1, \ldots x_n) + f(y_1, \ldots y_n) \tag{B}\]
\FA{36-C}\[f(-x_1, \ldots -x_n) = f(x_1, \ldots x_n). \tag{C}\]
If $\mathfrak{c}$ is any point, and by $z_1, \ldots z_n$ we understand the relative coordinates of a variable point $\mathfrak{x}$ with respect to $\mathfrak{c}$, then the set of all such points $\mathfrak{x}$ that satisfy a given condition $f(z_1, \ldots z_n) \leq 1$ is what we call a nowhere concave body with $\mathfrak{c}$ as its center.

Let $\xi_1, \ldots \xi_\nu$ be a finite number of linear forms in $x_1, \ldots x_n$, that is, expressions of the form
\[\alpha_1 x_1 + \cdots + \alpha_n x_n,\]
all with real coefficients. Let $\nu > n$, and suppose that among these forms there are $n$ independent ones, that is, $n$ forms with a nonzero determinant. Then the system of equations $\xi_1 = 0, \ldots \xi_\nu = 0$ is satisfied only by the one system $x_1 = 0, \ldots x_n = 0$. Let $\varphi(x_1, \ldots x_n)$ denote the greatest of the absolute values of $\xi_1, \ldots \xi_\nu$ when fixed values are substituted for $x_1, \ldots x_n$. This function $\varphi$ plainly satisfies conditions \Pg{103}\FR{36-A}{(A)} and \FR{36-C}{(C)} for a function $f$. At the same time, $\varphi(x_1, \ldots x_n)$ denotes the \emph{smallest} quantity that satisfies \emph{all} $\nu$ inequalities
\[\operatorname{abs} \xi_h(x_1, \ldots x_n) \leq \varphi(x_1, \ldots x_n) \qquad (h = 1, \ldots \nu).\]
Now for every form $\xi_h$ we always have
\[\operatorname{abs} \xi_h(x_1 + y_1, \ldots x_n + y_n) \leq \operatorname{abs} \xi_h(x_1, \ldots x_n) + \operatorname{abs} \xi_h(y_1, \ldots y_n),\]
so this function $\varphi$ also satisfies condition \FR{36-B}{(B)} for a function $f$ (cf. the argument on \Go{\Here-p-2}{p. 2}). The theorem from \Go{\Here-33}{30.}, applied to this function $\varphi$, now says:

{\itshape If $\xi_1, \ldots \xi_\nu$ are a finite number of linear forms in $x_1, \ldots x_n$ with arbitrary real coefficients, if there are $n$ independent forms among them, and if $J$ is the value of the $n$-fold integral $\int dx_1 \ldots dx_n$, taken with all directions of integration positive over the region
\[-1 \leq \xi_1 \leq 1, \ldots -1 \leq \xi_\nu \leq 1,\]
then there is always at least one system of integers $x_1, \ldots x_n$, not all zero, that satisfy the inequalities
\FA{36-1}\[\operatorname{abs} \xi_1 \leq \frac{2}{\sqrt[n]{J}}, \ldots \operatorname{abs} \xi_\nu \leq \frac{2}{\sqrt[n]{J}}. \tag{1}\]
\par}

The result of section \Go{\Here-18}{15.} includes the following theorem:

If $f$ is any function satisfying conditions \FR{36-A}{(A)}, \FR{36-B}{(B)}, \FR{36-C}{(C)}, and a positive quantity $\delta$ is chosen arbitrarily, then we can always find functions $\varphi$ that arise in the way just discussed from a \emph{finite} number of linear forms (and that likewise satisfy conditions \FR{36-A}{(A)}, \FR{36-B}{(B)}, \FR{36-C}{(C)}), so that for every possible system of values of $x_1, \ldots x_n$ (apart from the system $0, \ldots 0$) we have:
\[1 \leq \frac{\varphi(x_1, \ldots x_n)}{f(x_1, \ldots x_n)} < 1 + \delta.\]
This theorem is particularly remarkable because it plainly characterizes the functions $f$ completely; in view of it, the general theorem of section \Go{\Here-33}{30.} on the functions $f$ could be presented as a consequence of the more special theorem on the functions $\varphi$ just developed.

Conversely, of the pairs of forms $\pm \xi_1, \ldots \pm \xi_\nu$ that yield a function $\varphi$ as the maximum of their values, the only pairs that can be inferred with certainty from this function $\varphi$ are those \Pg{104}that are equal to $\pm 1$ for suitable values of the coordinates while at the same time all the \emph{other} pairs are $< 1$ in absolute value. The pairs of forms distinguished by this fact already determine the function $\varphi$ on their own as the maximum of their values (cf. in particular \Go{\Here-22}{19.} and \Go{\Here-sub-34-II}{34. II.}). Now let all these $\nu$ pairs be \emph{essential} in this sense for determining $\varphi$. The theorems in \Go{\Here-35}{32.} and \Go{\Here-37}{34.} then tell us that if there is no system of integers $x_1, \ldots x_n$ other than the system $0, \ldots 0$ for which we have
\FA{36-2}\[\operatorname{abs} \xi_1 < \frac{2}{\sqrt[n]{J}}, \ldots \operatorname{abs} \xi_\nu < \frac{2}{\sqrt[n]{J}}, \tag{2}\]
the following facts, in particular, always go with this: The number must satisfy $\nu \leq 2^n - 1$; there must be systems of integers $x_1, \ldots x_n$ for which any one chosen from the $\nu$ absolute values indicated here is $= \frac{2}{\sqrt[n]{J}}$ and the other $\nu - 1$ are $< \frac{2}{\sqrt[n]{J}}$; finally, among all the systems of integers $x_1, \ldots x_n$ other than $0, \ldots 0$ that satisfy inequalities \FR{36-1}{(1)} and fall into pairs with the system $0, \ldots 0$ as their center, every system of residues modulo 2 other than $0, \ldots 0$ must be represented by at least one pair.

\setcounter{footnote}{0}\PaperStart{40}{37. Arithmetic theorem on n linear forms with n variables}
\SecTitle{37.}{Arithmetic theorem on $n$ linear forms with $n$ variables.}

The simplest special case of the theorem in \Go{\Here-39}{36.} will be the one in which the number of linear forms considered there equals the number of their variables. Let $\xi_1, \ldots \xi_n$ be $n$ linear forms in $x_1, \ldots x_n$ with arbitrary real coefficients and a nonzero determinant; call it $\Delta$. By \Go{\Here-30}{27.} the region
\FA{37-1}\[-1 \leq \xi_1 \leq 1, \ldots -1 \leq \xi_n \leq 1 \tag{1}\]
then has, in $x_1, \ldots x_n$, a volume $= \frac{2^n}{\operatorname{abs} \Delta}$; and for $n$ forms the theorem from \Go{\Here-39}{36.} takes the following form:

{\itshape For $n$ homogeneous linear forms in $n$ variables, with arbitrary real coefficients and a nonzero determinant $\Delta$, we can always give the variables integer values, not all zero, for which all the forms take absolute values $\leq \sqrt[n]{\operatorname{abs} \Delta}$.\par}

\Pg{105}It follows that for $n$ linear forms with determinant $\pm 1$ we can always assign the variables integer values, not all zero, for which the absolute values of all $n$ forms are $\leq 1$. And this statement says no less than the one just made, for the forms
\[\frac{\xi_1}{(\operatorname{abs} \Delta)^{\frac{1}{n}}}, \cdots \frac{\xi_n}{(\operatorname{abs} \Delta)^{\frac{1}{n}}},\]
if $\Delta$ is the determinant of $\xi_1, \ldots \xi_n$, have determinant $\frac{\Delta}{\operatorname{abs} \Delta} = \pm 1$. ---

Suppose $\xi_1, \ldots \xi_n$ themselves already have determinant $\pm 1$. Two cases are then possible: either there are also integer values $x_1, \ldots x_n$ other than the system $0, \ldots 0$ for which $\operatorname{abs} \xi_1, \ldots \operatorname{abs} \xi_n$ are all $< 1$, or else, whenever the absolute values $\operatorname{abs} \xi_1, \ldots \operatorname{abs} \xi_n$ are all $\leq 1$ for a system of integers $x_1, \ldots x_n$ other than $0, \ldots 0$, at least one of them is $= 1$. It is evident that the second case must always occur if there is a linear substitution
\[x_h = l_{h1} y_1 + \cdots + l_{hn} y_n \qquad (h = 1, \ldots n)\]
with integer coefficients $l_{hk}$ and determinant $= \pm 1$ that puts the forms $\xi_1, \ldots \xi_n$, apart from their order, into the shape
\FA{37-2}\[y_1 + b_{12} y_2 + \cdots + b_{1n} y_n, \; y_2 + \cdots + b_{2n} y_n, \ldots y_n, \tag{2}\]
in which the quantities $b_{hk}$ $(h < k)$ can still be arbitrary. For under this substitution every system of integers $x_1, \ldots x_n$ other than $0, \ldots 0$ corresponds to a system of integers $y_1, \ldots y_n$ likewise not all zero. If in this latter system $y_k$ is the last nonzero number, then the value of the $k$\textsuperscript{th} of those forms for this system reduces to $y_k$ and, since $y_k$ is a nonzero integer, necessarily has an absolute value $\geq 1$. But if $n$ forms $\xi_1, \ldots \xi_n$ with determinant $\pm 1$ do not have the character just described, it is always possible to make them all at once $< 1$ in absolute value by giving their variables integer values other than $0, \ldots 0$. I intend to give the proof of this theorem in a separate paper, in connection with more detailed arithmetic investigations of $n$ linear forms with $n$ variables, such as I will carry out here (in \Go{\Here-48}{45.}) only for $n = 2$. As for the limiting case touched on here, which is of great interest, I will confine myself at \Pg{106}this point to a few remarks, the only ones that will be used later.

If $\xi_1, \ldots \xi_n$ have determinant $= \pm 1$, the volume of the region \FR{37-1}{(1)} is $2^n$. This region therefore always contains, besides the origin, further systems of integers $x_1, \ldots x_n$, which fall into pairs of opposite systems (that is, with the origin as center). The question just raised, then, is under what circumstances none of these systems fall in the \emph{interior} of the parallelepiped \FR{37-1}{(1)}, but all on its boundary. If this is so, the remarks at the end of \Go{\Here-39}{36.} assure us that there is at least one pair of opposite systems of integers $x_1, \ldots x_n$ for which any chosen one of the forms $\xi_1, \ldots \xi_n$ is equal to $\pm 1$ and all the others take absolute values $< 1$; and altogether there must be at least $2^n - 1$ different pairs of opposite systems of integers $x_1, \ldots x_n$ on the boundary of \FR{37-1}{(1)}. When $n > 1$, this last number is always $> n$.

If, for example, for two forms $\xi_1$, $\xi_2$ with determinant $\pm 1$ there are to be no integer values of the variables $x_1$, $x_2$ other than $0, 0$ for which we have $\operatorname{abs} \xi_1 < 1$, $\operatorname{abs} \xi_2 < 1$, then at least \emph{three} pairs of opposite systems of integers $x_1$, $x_2$ must make one of the absolute values $\operatorname{abs} \xi_1$, $\operatorname{abs} \xi_2$ $= 1$ and the other $\leq 1$; at the same time, by \Go{\Here-34}{31.} there can be no more than \emph{four} pairs of systems $x_1$, $x_2$ with this effect.

On the other hand, the following theorem holds: If two forms
\[\xi_1 = a_{11} x_1 + a_{12} x_2, \; \xi_2 = a_{21} x_1 + a_{22} x_2\]
have a nonzero determinant, and the region
\FA{37-3}\[-1 \leq \xi_1 \leq 1\Sic{29}, \; -1 \leq \xi_2 \leq 1 \tag{3}\]
contains, first, no system of integers $x_1$, $x_2$ in its interior except the system $0, 0$, and, second, \emph{three} or \emph{four} pairs of opposite systems of integers $x_1$, $x_2$ on its boundary, then the determinant of $\xi_1$, $\xi_2$ is necessarily $\pm 1$, and $\xi_1$, $\xi_2$ have the character described at \FR{37-2}{(2)}. For by the theorem at the beginning of this section, the first fact already assures us that $\operatorname{abs} (a_{11} a_{22} - a_{12} a_{21}) \geq 1$. Further, it cannot be that for all those six or eight systems $x_1$, $x_2$ in the assumed pairs, both $\xi_1$ and $\xi_2$ are nonzero. Otherwise, since there are in any case $> 4$ such systems, we could certainly find two different systems $x_1'$, $x_2'$ and $x_1''$, $x_2''$ among them for which $\xi_1$, $\xi_2$ give the same system of signs both times; \Pg{107}then $x_1 = x_1'' - x_1'$, $x_2 = x_2'' - x_2'$\Sic{30} would be a system other than $0, 0$ for which $\xi_1$, $\xi_2$ would both be $< 1$ in absolute value. So at least one of the lines $\xi_1 = 0$ and $\xi_2 = 0$ must meet the boundary of \FR{37-3}{(3)} at systems of integers $x_1$, $x_2$; say that $\xi_1 = 1$, $\xi_2 = 0$ at the system of integers $x_1 = l_{11}$, $x_2 = l_{21}$. Besides this system and its opposite $x_1$, $x_2$, there can then be no further system of integers $x_1$, $x_2$ for which we have $\xi_1 = \pm 1$, $\operatorname{abs} \xi_2 < 1$, for otherwise we would again get a system of integers $x_1$, $x_2$ other than $0, 0$ in the interior of \FR{37-3}{(3)}. It follows that the remaining four or six of those systems must be distributed between the lines $\xi_2 = 1$ and $\xi_2 = -1$; let $x_1 = l_{12}$, $x_2 = l_{22}$ be one of them on the first line. By the substitution
\[x_1 = l_{11} y_1 + l_{12} y_2, \; x_2 = l_{21} y_1 + l_{22} y_2,\]
$\xi_1$, $\xi_2$ now turn into two forms $y_1 + b_{12} y_2$, $y_2$, and the multiplication theorem for determinants gives
\[(a_{11} a_{22} - a_{12} a_{21}) \, (l_{11} l_{22} - l_{12} l_{21}) = 1.\]
It follows first that $l_{11} l_{22} - l_{12} l_{21}$ is nonzero. As this expression is an integer, it then has an absolute value $\geq 1$, and since, as noted above, we also have
\[\operatorname{abs} (a_{11} a_{22} - a_{12} a_{21}) \geq 1,\]
it follows further that
\[a_{11} a_{22} - a_{12} a_{21} = \pm 1, \; l_{11} l_{22} - l_{12} l_{21} = \pm 1,\]
so that $\xi_1$, $\xi_2$ do indeed have the character discussed at \FR{37-2}{(2)}.

The last equation shows that $l_{11}$, $l_{21}$ are relatively prime. For $x_1 = l_{11}$, $x_2 = l_{21}$ we had $\xi_1 = 1$, $\xi_2 = 0$, and we also found that $\xi_2$ was equal to $y_2 = \pm (- l_{21} x_1 + l_{11} x_2)$. It is already a complete criterion for the character that $\xi_1$, $\xi_2$ have here that their determinant is $= \pm 1$ and that there are two relatively prime integers $x_1 = l_{11}$, $x_2 = l_{21}$ that make $\xi_1$, $\xi_2$ equal, apart from their order, to $\pm 1, 0$. For if in these circumstances there were also a system of integers $x_1 = l_{12}$, $x_2 = l_{22}$ other than $0, 0$ in the \emph{interior} of \FR{37-1}{(1)}, then, since $l_{11}$, $l_{21}$ are assumed relatively prime, $l_{11} l_{22} - l_{12} l_{21}$ would in any case have to be nonzero. Applying the multiplication theorem for determinants as we just did would then lead to the inequality
\[\operatorname{abs} (a_{11} a_{22} - a_{12} a_{21}) \, (l_{11} l_{22} - l_{12} l_{21}) < 1;\]
\Pg{108}but this would be impossible, for both factors on the left would have absolute values $\geq 1$.

Likewise, the character found here for the forms $\xi_1$, $\xi_2$ is already fully specified by the fact that $\xi_1$, $\xi_2$ have determinant $= \pm 1$ and that at least one of these forms has two relatively prime integers as its coefficients of $x_1$, $x_2$. For if, say, $a_{21}$, $a_{22}$ are two relatively prime integers, then $x_1 = a_{22}$, $x_2 = - a_{21}$ are two relatively prime integers that make $\xi_1$, $\xi_2$ equal to $\pm 1, 0$.

\setcounter{footnote}{0}\PaperStart{41}{38. Approximation of real quantities by rational numbers}
\SecTitle{38.}{Approximation of real quantities by rational numbers.}

\AtKey{\Here-sub-38-I}I. Let $a_1, \ldots a_{n-1}$ be any $n - 1$ real quantities and let $t$ be any quantity $\geq 1$. Then by the theorem in \Go{\Here-40}{37.} and the further remarks there, there are always integers $x_1, \ldots x_{n-1}, x_n$, not all zero, that give the first $n - 1$ of the expressions
\FA{38-1}\[x_1 - a_1 x_n, \ldots x_{n-1} - a_{n-1} x_n, \; \frac{x_n}{t^n} \tag{1}\]
absolute values all $< \frac{1}{t}$, and the $n$\textsuperscript{th} an absolute value $\leq \frac{1}{t}$. Among $n$ such numbers, $x_n$ is necessarily nonzero; for by hypothesis $< \frac{1}{t}$ certainly means $< 1$, and if $x_n = 0$, the absolute values of the first $n - 1$ expressions \FR{38-1}{(1)} would therefore all be $< \frac{1}{t}$ only if $x_1 = 0, \ldots x_{n-1} = 0$. Moreover, we can always divide out any common divisor of $n$ numbers $x_1, \ldots x_{n-1}, x_n$ of the kind in question, and we can also divide them all by $-1$; the quotients will still do the same for the forms \FR{38-1}{(1)}. Thus we come to the theorem:

\FA{38-A}{\itshape (A) If $a_1, \ldots a_{n-1}$ are any $n - 1$ real quantities and $t$ is any quantity $\geq 1$, there is always at least one system of relatively prime integers $x_1, \ldots x_{n-1}, x_n$ for which we have $0 < x_n \leq t^{n-1}$ and
\[\operatorname{abs} \left( \frac{x_1}{x_n} - a_1 \right) < \frac{1}{x_n t}, \ldots \operatorname{abs} \left( \frac{x_{n-1}}{x_n} - a_{n-1} \right) < \frac{1}{x_n t}.\]
\par}

From these inequalities we conclude \Pg{109}further:
\[\operatorname{abs} \left( \frac{x_1}{x_n} - a_1 \right) < \frac{1}{x_n^{\frac{n}{n-1}}}, \ldots \operatorname{abs} \left( \frac{x_{n-1}}{x_n} - a_{n-1} \right) < \frac{1}{x_n^{\frac{n}{n-1}}}.\]
There are two ways to look at the approximation expressed here. First, we have this theorem: If $a_1, \ldots a_{n-1}$ are any $n - 1$ real quantities, we can always find relatively prime integers $x_1, \ldots x_{n-1}, x_n$ with positive $x_n$ such that the absolute values of $x_1 - a_1 x_n, \ldots x_{n-1} - a_{n-1} x_n$ are all arbitrarily small and at the same time less than an expression $\varrho_n x_n^{\frac{-1}{n-1}}$, where $\varrho_n$ denotes a constant depending only on $n$. To this extent we owe the approximation to Mr. Hermite\footnote{Crelle's Journal, vol. 40, p. 266.}. Further, we have found that for $\varrho_n$ the value $1$ is admissible. This result will be sharpened in \Go{\Here-sub-38-II}{II}. by showing that we may even take $\frac{n-1}{n}$ for $\varrho_n$ here. For $\varrho_2$, as Mr. Hurwitz\footnote{Math. Annalen, vol. 39, p. 279.} derived from the theory of \Example{45}continued fractions, $\frac{1}{\sqrt{5}}$ is the \emph{smallest} admissible value in the statement here. Kronecker\footnote{Sitzungsberichte d. Akad. d. Wissensch. zu Berlin, 1884, p. 1073.} gave theorem \FR{38-A}{(A)}, but only for integer values of $t$, and proved it in the following way with the help of a famous method of Dirichlet's\footnote{Werke, vol. I, p. 636 (Verallgemeinerung eines Satzes aus der Lehre von den Kettenbrüchen etc.).}:

Let $t$ be a positive \emph{integer}. Then the interval $0 \leq \xi < 1$ breaks up into the $t$ intervals
\[0 \leq \xi < \frac{1}{t}, \; \frac{1}{t} \leq \xi < \frac{2}{t}, \ldots \frac{t-1}{t} \leq \xi < 1.\]
Now to each real value $l$ there correspond uniquely determined integers $l_1, \ldots l_{n-1}$ for which the differences
\FA{38-2}\[\xi_1 = l_1 - a_1 l, \ldots \xi_{n-1} = l_{n-1} - a_{n-1} l \tag{2}\]
are $\geq 0$ and $< 1$, and there are altogether $t^{n-1}$ possible answers to the question of which of those $t$ intervals the individual differences $\xi_1, \ldots \xi_{n-1}$ fall in, in order. If we now use for $l$ any $1 + t^{n-1}$ values $l^{(0)}, l^{(0)} + 1, \ldots l^{(0)} + t^{n-1}$, each $1$ greater than the preceding one, then, because there are more than $t^{n-1}$ of these values, there must be at least two of them for which the corresponding \Pg{110}differences \FR{38-2}{(2)} with the same index always fall into the same one of those $t$ intervals. Let $l'$ and $l''$ be two such values of $l$, with $l' < l''$, and let $l_1', \ldots l_{n-1}'$; $l_1'', \ldots l_{n-1}''$ be the corresponding values of $l_1, \ldots l_{n-1}$. Then in
\[x_1 = l_1'' - l_1', \ldots x_{n-1} = l_{n-1}'' - l_{n-1}', \; x_n = l'' - l'\]
we plainly have $n$ integers that satisfy the inequalities of theorem \FR{38-A}{(A)}. This method, however, as already noted, yields theorem \FR{38-A}{(A)} only for integer values of $t$.

\AtKey{\Here-sub-38-II}II. When the arithmetic theorem on nowhere concave bodies with a center can be applied in a particular investigation, it can usually be applied in more than \emph{one} way.

Let $a_1, \ldots a_{n-1}$ again be any $n - 1$ real quantities, and now consider the function $\varphi$ that is the maximum of the absolute values of the $2n - 2$ forms
\FA{38-3}\[\begin{aligned}{}&x_1 - a_1 x_n + \frac{x_n}{T}, \ldots x_{n-1} - a_{n-1} x_n + \frac{x_n}{T}, \\ &x_1 - a_1 x_n - \frac{x_n}{T}, \ldots x_{n-1} - a_{n-1} x_n - \frac{x_n}{T};\end{aligned} \tag{3}\]
by $T$ we understand any positive quantity. For brevity set
\[x_1 - a_1 x_n = u_1, \ldots x_{n-1} - a_{n-1} x_n = u_{n-1}, \; \frac{x_n}{T} = u_n.\]
The body $\varphi(x_1, \ldots x_{n-1}, x_n) \leq 1$ is then the region defined by
\FA{38-4}\[\operatorname{abs} u_1 + \operatorname{abs} u_n \leq 1, \ldots \operatorname{abs} u_{n-1} + \operatorname{abs} u_n \leq 1\Sic{31}. \tag{4}\]
It breaks up into the $(n - 1)! \; 2^n$ \emph{cells} (cf. \Go{\Here-12}{9.}) of the form
\[0 \leq \vartheta_{h_1} u_{h_1} \leq \ldots \leq \vartheta_{h_{n-1}} u_{h_{n-1}} \leq \vartheta_{h_{n-1}} u_{h_{n-1}} + \vartheta_n u_n \leq 1;\]
here for $h_1, \ldots h_{n-1}$ we are to take each permutation of $1, \ldots n - 1$, and for each of the quantities $\vartheta_{h_1}, \ldots \vartheta_{h_{n-1}}, \vartheta_n$ either $1$ or $-1$. By \Go{\Here-31}{28.} each of these cells has in $x_1, \ldots x_{n-1}, x_n$ a volume of $\frac{T}{n!}$, so the volume of $\varphi < 1$ is $\frac{2^n T}{n}$. By the theorem in \Go{\Here-39}{36.} there will now always be integers $x_1, \ldots x_{n-1}, x_n$, not all zero, that make the absolute values of all the expressions \FR{38-3}{(3)} $\leq \left( \frac{n}{T} \right)^{\frac{1}{n}}$. Let us assume $T > n$; then among such numbers we can never have $x_n = 0$.

\Pg{111}As for the sign $\leq$ in the statement here, in the cases $n > 2$ we may replace it by just the sign $<$, since by the criterion developed in \Go{\Here-sub-35-II}{35. II.} the \emph{step} around the origin (cf. \Go{\Here-34}{31.}) among the bodies $\varphi \leq \text{const.}$ certainly does not have volume $= 2^n$. For the body $\varphi \leq 1$ considered here has as its \emph{essential supporting planes} the $4n - 4$ planes
\FA{38-5}\[\pm u_1 \pm u_n = 1, \ldots \pm u_{n-1} \pm u_n = 1. \tag{5}\]
In determining the wall of this body in the plane $u_{n-1} + u_n = 1$, for example, the plane $u_{n-1} - u_n = 1$ is essential, but the plane $- u_{n-1} + u_n = 1$, when $n - 1 > 1$, is not, since it has only a single point in common with that wall, as the inequalities \FR{38-4}{(4)} make clear. And among the remaining equations \FR{38-5}{(5)} there is none whose left-hand side is a linear combination of $u_{n-1} + u_n$ and $u_{n-1} - u_n$ with a nonzero coefficient of the second form, as by \Go{\Here-sub-35-II}{35. II.} there would now have to be if the limiting case in question occurred.

In the case $n - 1 = 1$, on the other hand, the function $\varphi$ considered here arises from two forms $u_1$, $u_2$, is identical with $\operatorname{abs} u_1 + \operatorname{abs} u_2$, and under particular circumstances can be $=$ but not $< \left(\frac{2}{T}\right)^{\frac{1}{2}}$ for systems of integers $x_1$, $x_2$ other than $0, 0$. By \Go{\Here-40}{37.} these circumstances are that there are four integers $l_{11}$, $l_{21}$; $l_{12}$, $l_{22}$ satisfying the conditions
\FA{38-6}\[l_{11} l_{22} - l_{12} l_{21} = \pm 1 \tag{6}\]
\FA{38-7}\[\left(\frac{T}{2}\right)^{\frac{1}{2}} \operatorname{abs} (l_{11} - a_1 l_{21}) = \left(\frac{T}{2}\right)^{\frac{1}{2}} \frac{l_{21}}{T} = \frac{1}{2} \tag{7}\]
\FA{38-8}\[l_{22} \geq 0, \left(\frac{T}{2}\right)^{\frac{1}{2}} \operatorname{abs} (l_{12} - a_1 l_{22}) + \left(\frac{T}{2}\right)^{\frac{1}{2}} \frac{l_{22}}{T} = 1. \tag{8}\]
Should it happen that
\[\left(\frac{T}{2}\right)^{\frac{1}{2}} \operatorname{abs} (l_{12} - a_1 l_{22}) = \left(\frac{T}{2}\right)^{\frac{1}{2}} \frac{l_{22}}{T},\]
then from \FR{38-8}{(8)} we would have $l_{22} = \left(\frac{T}{2}\right)^{\frac{1}{2}}$, so by \FR{38-7}{(7)} $l_{22} = l_{21}$, then by \FR{38-6}{(6)} $l_{21} = 1$, and finally by \FR{38-7}{(7)} $T = 2$, $a_1 = l_{11} \mp \frac{1}{2}$. Thus the assumption $T > n$ made above rules out \Pg{112}this possibility as well, and so requires the two terms on the left of the equation in \FR{38-8}{(8)} to be unequal. Since $T > 2$ also implies $l_{22} > 0$, we then get from \FR{38-8}{(8)}, using the theorem that the geometric mean of two unequal nonnegative quantities is always less than their arithmetic mean,
\FA{38-9}\[\operatorname{abs} \left(\frac{l_{12}}{l_{22}} - a_1\right) < \frac{1}{2 l_{22}^2}. \tag{9}\]

If for the moment we set aside the limiting case just mentioned, then, assuming $T > n$, there are always $n$ integers $x_1, \ldots x_{n-1}, x_n$, among which $x_n$ is nonzero, that satisfy the $n - 1$ inequalities
\FA{38-10}\[\operatorname{abs} (x_h - a_h x_n) + \frac{\operatorname{abs} x_n}{T} < \left(\frac{n}{T}\right)^{\frac{1}{n}} \qquad (h = 1, \ldots n - 1). \tag{10}\]
We can take $x_n$ to be positive and the numbers to be relatively prime. Now, since the geometric mean of $n$ absolute values is never greater than their arithmetic mean\footnote{A proof of this lemma will be given in \Go{\Here-sub-40-II}{40. II.}}, we have:
\[\left(\operatorname{abs} (x_h - a_h x_n)^{n-1} \frac{(n - 1) \operatorname{abs} x_n}{T}\right)^{\frac{1}{n}} \leq \frac{(n - 1) \operatorname{abs} (x_h - a_h x_n) + (n - 1) \frac{\operatorname{abs} x_n}{T}}{n}.\]
From this, using \FR{38-10}{(10)} and noting also that by \FR{38-10}{(10)} the expressions $\operatorname{abs} \left(\frac{x_h}{x_n} - a_h\right)$ fall below any positive quantity as $T$ increases, we arrive at the theorem:

\FA{38-B}{\itshape (B) If $a_1, \ldots a_{n-1}$ are any $n - 1$ real quantities, we can always find integers $x_1, \ldots x_{n-1}, x_n$ that are relatively prime, among which $x_n$ is positive, and for which the absolute values
\[\operatorname{abs} \left(\frac{x_1}{x_n} - a_1\right), \ldots \operatorname{abs} \left(\frac{x_{n-1}}{x_n} - a_{n-1}\right)\]
all lie below an arbitrarily chosen positive quantity and at the same time are all
\[< \frac{n - 1}{n x_n^{\frac{n}{n-1}}}.\]
\par}

As equation \FR{38-9}{(9)} shows, there is no exceptional case for this theorem.

\setcounter{footnote}{0}\PaperStart{42}{39. Linear forms with complex coefficients}
\SecTitle{\Pg{113}39.}{Linear forms with complex coefficients.}

Let $v_1, \ldots v_n$ be $n$ linear forms in the variables $x_1, \ldots x_n$ with a nonzero determinant $\Delta$. These forms are to consist of $r$ forms $\xi_1, \ldots \xi_r$ with real coefficients and $s$ pairs of forms
\[\frac{\eta_1 + i\zeta_1}{\sqrt{2}}, \frac{\eta_1 - i\zeta_1}{\sqrt{2}}; \ldots \frac{\eta_s + i\zeta_s}{\sqrt{2}}, \frac{\eta_s - i\zeta_s}{\sqrt{2}} \qquad (i = \sqrt{-1})\]
with conjugate imaginary coefficients, so that $r + 2s = n$ and $\xi_1, \ldots \eta_s, \zeta_s$ are $n$ linear forms with \emph{real} coefficients (and with the same absolute value of the determinant as $v_1, \ldots v_n$). To avoid returning to the case already treated in \Go{\Here-40}{37.}, let us assume that among the forms $v_1, \ldots v_n$ there really is at least one pair with imaginary coefficients, so that $s > 0$; on the other hand, $r$ may also be $= 0$, so that there may be no form with real coefficients among them. For each form $v_h$ and arbitrary values $x_1, \ldots x_n$ and $y_1, \ldots y_n$ we always have
\[\operatorname{abs} v_h (x_1 + y_1, \ldots x_n + y_n) \leq \operatorname{abs} v_h (x_1, \ldots x_n) + \operatorname{abs} v_h (y_1, \ldots y_n),\]
which shows that the maximum of the absolute values of the $n$ forms $v_h (x_1, \ldots x_n)$ $(h = 1, \ldots n)$ again gives a function $f(x_1, \ldots x_n)$ satisfying conditions \FR{36-A}{(A)}, \FR{36-B}{(B)}, \FR{36-C}{(C)} in \Go{\Here-39}{36.} The region $f \leq 1$ for this function is defined by
\[\operatorname{abs} v_1 \leq 1, \ldots \operatorname{abs} v_n \leq 1,\]
that is, by
\FA{39-1}\[\begin{gathered} -1 \leq \xi_1 \leq 1, \ldots -1 \leq \xi_r \leq 1, \\ \frac{\eta_1^2 + \zeta_1^2}{2} \leq 1, \ldots \frac{\eta_s^2 + \zeta_s^2}{2} \leq 1,\end{gathered} \tag{1}\]
and has a volume $= 2^r (2\pi)^s$ in $\xi_1, \ldots \eta_s, \zeta_s$ and hence, by \Go{\Here-31}{28.}, a volume $= \frac{2^r (2\pi)^s}{\operatorname{abs} \Delta}$ in $x_1, \ldots x_n$. Moreover, if $s > 0$, the boundary of this region is not wholly covered by a \emph{finite} number of supporting planes, so that here, besides the theorem in \Go{\Here-33}{30.}, the addition from \Go{\Here-37}{34.} will also apply. For let $\eta, \zeta$ be one of the pairs $\eta_1, \zeta_1, \ldots \eta_s, \zeta_s$, of which there is then indeed at least one. If it were possible to define the region \FR{39-1}{(1)} by a \emph{finite} number of inequalities
\[d_1 x_1 + \cdots + d_n x_n + d \geq 0\]
\Pg{114}with real $d_1, \ldots d_n, d$, then by introducing the forms $\xi_1, \ldots \eta_s, \zeta_s$ as new variables in place of $x_1, \ldots x_n$ and then setting all these new variables except $\eta, \zeta$ equal to zero, we would get a corresponding definition of the region
\[\frac{\eta^2 + \zeta^2}{2} \leq 1\]
in $\eta, \zeta$. But this is impossible, because the boundary of this region in $\eta, \zeta$ is everywhere convex. From \Go{\Here-33}{30.} and \Go{\Here-37}{34.} we now deduce:

{\itshape If $v_1, \ldots v_n$ are $n$ linear forms in $x_1, \ldots x_n$ with a nonzero determinant $\Delta$, and these forms consist of $s$ pairs with conjugate imaginary coefficients, with $s > 0$, and, if $2s < n$, the remaining forms have real coefficients, then there are always integers $x_1, \ldots x_n$, not all zero, for which the absolute values of $v_1, \ldots v_n$ are all $< \left(\frac{2}{\pi}\right)^{\frac{s}{n}} \operatorname{abs} \Delta^{\frac{1}{n}}$.\par}

Let $b_h + ic_h$ $(h = 1, \ldots m - 1)$ be any $m - 1$ complex quantities, and let $t$ be any positive real quantity. It follows, for example, that there will always be $2m$ integers $y_h, z_h$ $(h = 1, \ldots m - 1, m)$, not all zero, for which the absolute values of
\[y_h + iz_h - (b_h + ic_h)(y_m + iz_m), (h = 1, \ldots m - 1), \frac{y_m + iz_m}{t^m}\]
are all $< \frac{2}{\sqrt{\pi}} \frac{1}{t}$.

We get the analogue of theorem \FR{38-B}{(B)} in \Go{\Here-41}{38.} by considering the region
\[\operatorname{abs} \left(y_h + iz_h - (b_h + ic_h)(y_m + iz_m)\right) + \frac{\operatorname{abs}(y_m + iz_m)}{T} \leq 1 \qquad (h = 1, \ldots m - 1),\]
where $T$ is a positive parameter. This region is a nowhere concave body in $y_1, \ldots z_m$ with the origin as center, and moreover, its boundary is not covered by a finite number of supporting planes. We find that the volume of this region in $y_1, \ldots z_m$ is
\[\int\limits_0^1 \left(\pi (1 - x)^2\right)^{m-1} 2\pi Tx\, Tdx = \frac{\pi^m T^2}{m(2m - 1)};\]
the same methods as in \Go{\Here-sub-38-II}{38. II.} then lead to the theorem:

If $b_h + ic_h$ $(h = 1, \ldots m - 1)$ are any $m - 1$ complex \Pg{115}quantities, we can always find $m$ complex integers $y_h + iz_h$ $(h = 1, \ldots m - 1, m)$, among which $y_m + iz_m$ is nonzero, and for which the absolute values
\[\operatorname{abs}\left(\frac{y_h + iz_h}{y_m + iz_m} - b_h - ic_h\right) \qquad (h = 1, \ldots m - 1)\]
all lie below an arbitrarily chosen positive quantity and at the same time are all
\[< \frac{m - 1}{m} \frac{2}{\sqrt{\pi}} \left(\frac{2m - 1}{m} \frac{4}{\pi}\right)^{\frac{1}{2m - 2}} \frac{1}{\operatorname{abs}(y_m + iz_m)^{\frac{m}{m - 1}}}.\]

\setcounter{footnote}{0}\PaperStart{43}{40. Sums of powers of linear forms}
\SecTitle{40.}{Sums of powers of linear forms.}

Let $v_1, \ldots v_n$ be $n$ linear forms in $x_1, \ldots x_n$ with a nonzero determinant $\Delta$, and let them consist of $r$ forms with real coefficients and $s$ pairs of forms with conjugate imaginary coefficients, so that $r + 2s = n$; either $r$ or $s$ may also be zero. We will then have $\Delta = \pm i^s \operatorname{abs} \Delta$.

\AtKey{\Here-sub-40-I}I. Now let $p$ be any real quantity---\emph{it need not be an integer}---and set
\[\left(\frac{(\operatorname{abs} v_1)^p + \cdots + (\operatorname{abs} v_n)^p}{n}\right)^{\frac{1}{p}} = f(x_1, \ldots x_n),\]
where by the $p$\textsuperscript{th} powers and then by the $\frac{1}{p}$\textsuperscript{th} power we always mean their real, nonnegative values. \emph{Then $f = 1$, as long as $p \geq 1$, represents a nowhere concave surface with the origin as center,} and if $p > 1$, this surface is also everywhere convex.

It is plain that this function $f$ satisfies conditions \FR{36-A}{(A)} and \FR{36-C}{(C)} in \Go{\Here-39}{36.} Moreover, for arbitrary real values $a_1, \ldots a_n$; $b_1, \ldots b_n$ and for a $p \geq 1$, the inequality
\FA{40-1}\[f(a_1 + b_1, \ldots a_n + b_n) \leq f(a_1, \ldots a_n) + f(b_1, \ldots b_n) \tag{1}\]
always holds, and in the case of a $p > 1$ equality holds in it only if either $b_1, \ldots b_n$ are all zero or the relations
\FA{40-2}\[a_1 = (\tau - 1)b_1, \ldots a_n = (\tau - 1)b_n, \qquad \tau - 1 \geq 0 \tag{2}\]
hold. For if we denote the absolute values of $v_1, \ldots v_n$ for $x_1 = a_1, \ldots x_n = a_n$ by $\alpha_1, \ldots \alpha_n$ and for $x_1 = b_1, \ldots x_n = b_n$ \Pg{116}by $\beta_1, \ldots \beta_n$, then the corresponding absolute values for the system $x_1 = a_1 + b_1, \ldots x_n = a_n + b_n$ are $\leq \alpha_1 + \beta_1, \ldots \leq \alpha_n + \beta_n$, in that order. Now for all $n$ equality signs to occur here and for it to be true, at the same time, that either $\beta_1, \ldots \beta_n$ are all zero or the relations
\FA{40-3}\[\alpha_1 + \beta_1 = \tau\beta_1, \ldots \alpha_n + \beta_n = \tau\beta_n, \qquad \tau \geq 1 \tag{3}\]
hold, it is necessary that either $b_1, \ldots b_n$ are all zero or the relations \FR{40-2}{(2)} hold. We now see that the claim just made at \FR{40-1}{(1)}, and with it the claims about the surface $f = 1$, will be fully proved as soon as we show that for a $p > 1$ and any $2n$ quantities $\alpha_1, \ldots \alpha_n$; $\beta_1, \ldots \beta_n$ that are $\geq 0$ we always have
\FA{40-4}\[\begin{aligned} n^{\frac{1}{p}} \psi = {} & \left(\alpha_1^p + \cdots + \alpha_n^p\right)^{\frac{1}{p}} + \left(\beta_1^p + \cdots + \beta_n^p\right)^{\frac{1}{p}} \\ & - \left((\alpha_1 + \beta_1)^p + \cdots + (\alpha_n + \beta_n)^p\right)^{\frac{1}{p}} \geq 0,\end{aligned} \tag{4}\]
and that the expression $\psi$ defined here is equal to $0$ only if either $\beta_1, \ldots \beta_n$ are all zero or the conditions at \FR{40-3}{(3)} hold. In the case $p = 1$ this expression $\psi$ is plainly identically $= 0$.

So now let $p > 1$. Hold $\alpha_1, \ldots \alpha_n$ fixed, and let $\varepsilon$ be any positive quantity. The function $\psi = \psi(\beta_1, \ldots \beta_n)$ is then continuous at every point of the region
\FA{40-5}\[0 \leq \beta_1 \leq \varepsilon, \ldots 0 \leq \beta_n \leq \varepsilon. \tag{5}\]
So by \Go{\Here-25}{22.} there must be at least one system $\beta_1, \ldots \beta_n$ in this region for which the function $\psi$ equals the greatest lower bound of all its values in this region. Any such system $\beta_1, \ldots \beta_n$ must be such that either $\beta_1, \ldots \beta_n$ are all zero or the conditions at \FR{40-3}{(3)} hold, so that $\alpha_1 + \beta_1, \ldots \alpha_n + \beta_n$ are proportional to $\beta_1, \ldots \beta_n$. For if the first case does not occur, at least one of the quantities $\beta_1, \ldots \beta_n$ is positive. Then both quantities
\[\left(\beta_1^p + \cdots + \beta_n^p\right)^{\frac{1}{p}} = \Eta, \quad \left((\alpha_1 + \beta_1)^p + \cdots + (\alpha_n + \beta_n)^p\right)^{\frac{1}{p}} = \Zeta\]
are also $> 0$, and whenever a $\beta_k > 0$, we have:
\[n^{\frac{1}{p}} \frac{\partial \psi}{\partial \beta_k} = \left(\frac{\beta_k}{\Eta}\right)^{p - 1} - \left(\frac{\alpha_k + \beta_k}{\Zeta}\right)^{p - 1}.\]
Suppose now that $\alpha_1 + \beta_1, \ldots \alpha_n + \beta_n$ are not proportional to $\beta_1, \ldots \beta_n$ either. If we \Pg{117}set
\[\frac{\beta_h}{\Eta} = \gamma_h, \quad \frac{\alpha_h + \beta_h}{\Zeta} = \delta_h \qquad (h = 1, \ldots n),\]
certainly not all $n$ equations
\[\gamma_1 = \delta_1, \ldots \gamma_n = \delta_n\]
hold. Now we find that
\[\left(\gamma_1^p + \cdots + \gamma_n^p\right)^{\frac{1}{p}} = 1 = \left(\delta_1^p + \cdots + \delta_n^p\right)^{\frac{1}{p}},\]
and whenever a $\beta_h = 0$, we always have
\[0 = \gamma_h \leq \delta_h.\]
So there must be at least one index $k$ for which we have both $\beta_k > 0$ and $\gamma_k > \delta_k$, and hence, since we are assuming $p > 1$, also
\[\frac{\partial \psi}{\partial \beta_k} > 0.\]
Then, by suitably decreasing the quantity $\beta_k$ in question, we would get a new system in the region \FR{40-5}{(5)} with a smaller value of $\psi$. Thus the minimum of $\psi$ in the region \FR{40-5}{(5)} can certainly occur only if either $\beta_1, \ldots \beta_n$ are all zero or else $\alpha_1 + \beta_1, \ldots \alpha_n + \beta_n$ are proportional to $\beta_1, \ldots \beta_n$; but then $\psi$ always has the value zero. For any system $\beta_1, \ldots \beta_n$ that does not meet these conditions we must now always have $\psi > 0$, since we can always specify a region \FR{40-5}{(5)} that contains the system in question\footnote{The expression $\left(\frac{\alpha_1^p + \cdots + \alpha_n^p}{n}\right)^{\frac{1}{p}}$ converges to $\sqrt[n]{\alpha_1 \cdots \alpha_n}$ as positive $p$ decreases to zero. With this in mind, we can also infer from the relations in the text the following theorem, which will be used later: If $\alpha_1, \ldots \alpha_n$; $\beta_1, \ldots \beta_n$ are positive quantities, we always have $\sqrt[n]{\alpha_1 \cdots \alpha_n} + \sqrt[n]{\beta_1 \cdots \beta_n} \leq \sqrt[n]{(\alpha_1 + \beta_1) \cdots (\alpha_n + \beta_n)}$, and equality holds here only if $\alpha_1, \ldots \alpha_n$ are proportional to $\beta_1, \ldots \beta_n$.}.

For the function $f$ in the case $p = 1$, the same reasoning as in \Go{\Here-42}{39.} further shows that if the forms $v_1, \ldots v_n$ are not all real, so that $s > 0$, the surface $f = 1$ certainly cannot be wholly contained in a \emph{finite} number of its supporting planes.

If, further, $p = 1$ and also $s = 0$, so that the forms $v_1, \ldots v_n$ are all real, but $n > 2$, then the criterion from \Go{\Here-sub-35-II}{35. II.} is not met by the step around the origin among the bodies $f \leq \text{const.}$. For if $p = 1$, $s = 0$, one of these bodies, for example the body $f \leq \frac{1}{n}$, has the $2^n$ \Pg{118}planes
\FA{40-6}\[\pm v_1 \pm \cdots \pm v_n = 1 \tag{6}\]
as its essential supporting planes; for each of the $n$ signs $\pm$, both $+$ and $-$ are to be taken, independently of the others. In determining the wall of this body in, say, the plane
\FA{40-7}\[v_1 + \cdots + v_{n-1} + v_n = 1, \tag{7}\]
the plane
\FA{40-8}\[v_1 + \cdots + v_{n-1} - v_n = 1 \tag{8}\]
is then essential, but when $n - 1 > 1$ the plane
\[- v_1 - \cdots - v_{n-1} + v_n = 1\]
is not essential, for, as is easy to see, it has only a single point in common with that wall. And among the remaining planes \FR{40-6}{(6)} there is none whose left-hand side is a linear combination of the left-hand sides of \FR{40-7}{(7)} and \FR{40-8}{(8)} with a nonzero coefficient of the expression in \FR{40-8}{(8)}.

\AtKey{\Here-sub-40-II}II. The function $f$ considered here has another remarkable character when we let $p$ vary in it. Hold fixed a system $x_1, \ldots x_n$ other than $0, \ldots 0$, and for this system let $\operatorname{abs} v_h = \alpha_h$ $(h = 1, \ldots n)$. We then find
\FA{40-9}\[\begin{aligned} - \frac{dlf}{d\frac{1}{p}} & = - l\left(\frac{\alpha_1^p + \cdots + \alpha_n^p}{n}\right) + \frac{\alpha_1^p l\alpha_1^p + \cdots + \alpha_n^p l\alpha_n^p}{\alpha_1^p + \cdots + \alpha_n^p} \\ & = l\left(n\sigma_1^{\sigma_1} \cdots \sigma_n^{\sigma_n}\right)\end{aligned} \tag{9}\]
if we set
\[\frac{\alpha_h^p}{\alpha_1^p + \cdots + \alpha_n^p} = \sigma_h \qquad (h = 1, \ldots n);\]
here we have
\FA{40-10}\[\sigma_1 \geq 0, \ldots \sigma_n \geq 0, \quad \sigma_1 + \cdots + \sigma_n = 1. \tag{10}\]
Moreover, as soon as $\alpha_h = 0$ for at least one of these quantities, we must restrict ourselves to values $p > 0$, and for each quantity for which $\alpha_h = 0$ we must always replace $\sigma_h^{\sigma_h}$ in \FR{40-9}{(9)} by $1$. Now the function $\sigma_1^{\sigma_1} \ldots \sigma_n^{\sigma_n}$ that occurs here, if whenever $\sigma_h = 0$ we take $\sigma_h^{\sigma_h}$ in it to mean $1$, is continuous for every system $\sigma_1, \ldots \sigma_n$ throughout the region $0 \leq \sigma_1 \leq 1, \ldots 0 \leq \sigma_n \leq 1$ and therefore certainly in \FR{40-10}{(10)}. Hence by \Go{\Here-25}{22.} there must be at least one system $\sigma_1, \ldots \sigma_n$ in \FR{40-10}{(10)} for which this function is as small as possible in the region \FR{40-10}{(10)}. This can only be the one system $\sigma_1 = \cdots = \sigma_n = \frac{1}{n}$, for which this function is $= \frac{1}{n}$. For this plainly holds for $n = 1$, and if it has already been proved up to a certain value of $n$, exclusive, \Pg{119}then for that value $n$ we see first that any system in \FR{40-10}{(10)} for which $n - m$ of the quantities $\sigma_1, \ldots \sigma_n$ are zero and $n - m > 0$ makes the function $\sigma_1^{\sigma_1} \ldots \sigma_n^{\sigma_n} \geq \frac{1}{m}$, and hence $> \frac{1}{n}$, and so certainly does not give the minimum of this function in \FR{40-10}{(10)}. If we then take a system in \FR{40-10}{(10)} for which none of the quantities $\sigma_1, \ldots \sigma_n$ are zero, we find as the total differential of the function under consideration at that system
\[\sigma_1^{\sigma_1} \ldots \sigma_n^{\sigma_n} ((1 + l\sigma_1) d\sigma_1 + \cdots + (1 + l\sigma_n) d\sigma_n).\]
Thus whenever $\sigma_1 = \cdots = \sigma_n$ fails to hold, we can always choose $d\sigma_1, \ldots d\sigma_n$ so that $d\sigma_1 + \cdots + d\sigma_n = 0$ but the preceding differential is $< 0$, and in this way pass to a new system in \FR{40-10}{(10)} with a still smaller value of $\sigma_1^{\sigma_1} \ldots \sigma_n^{\sigma_n}$. Thus for every system in \FR{40-10}{(10)} other than $\sigma_1 = \cdots = \sigma_n = \frac{1}{n}$ we must indeed always have $n \sigma_1^{\sigma_1} \ldots \sigma_n^{\sigma_n} > 1$.

When $\alpha_1 = \cdots = \alpha_n$, the function $f$ is independent of $p$; in every other case $\sigma_1 = \cdots = \sigma_n$ fails to hold too, and by what we have just proved we therefore always get $- \frac{dlf}{d\frac{1}{p}} > 0$. So $f$ keeps increasing as $p$ increases, either for all values of $p$ or, if at least one of the quantities $\alpha_1, \ldots \alpha_n$ is zero, then certainly for all values $p > 0$\footnote{For the values $p$ for which $p$ or $\frac{1}{p}$ is a positive integer, this theorem was derived in another way by Schlömilch (Zeitschrift für Math. und Physik, vol. 3, p. 301).}.

Thus whenever the inequality
\[\left(\frac{(\operatorname{abs} v_1)^p + \cdots + (\operatorname{abs} v_n)^p}{n}\right)^{\frac{1}{p}} \leq 1\]
holds for a value $p > 0$, it will hold all the more for every smaller positive value of $p$. For each fixed $p > 0$ this inequality defines a star body about the origin (see \Go{\Here-27}{24.}). Let this body be called $K_p$ and its volume $J_p$; each body $K_p$ then contains every other such body with a greater value of $p$, and in those directions from the origin in which $\operatorname{abs} v_1 = \cdots = \operatorname{abs} v_n$ fails to hold, it always has interior points outside the second body. So $J_p$ keeps decreasing as $p$ increases, for all values $p > 0$.

Let $\alpha$ denote the greatest of the absolute values $\operatorname{abs} v_1, \ldots \operatorname{abs} v_n$. \Pg{120}Then for a $p > 0$ we plainly have $f \geq \frac{\alpha}{n^{\frac{1}{p}}}$ and $\leq \alpha$. Thus at $p = + \infty$, $f$ becomes the quantity $\alpha$, that is, the function $f$ investigated in \Go{\Here-42}{39.}, and the body $K_p$ becomes the region
\[\operatorname{abs} v_1 \leq 1, \ldots \operatorname{abs} v_n \leq 1,\]
which is plainly contained in every body $K_p$ with finite positive $p$. The volume of $K_{+\infty}$ can be read off from \Go{\Here-42}{39.}, and from it we have, for every finite $p > 0$:
\FA{40-11}\[J_p > \left(\frac{\pi}{2}\right)^s \frac{2^n}{\operatorname{abs} \Delta}. \tag{11}\]

If $\alpha_1, \ldots \alpha_n$ are all $> 0$, then for $h = 1, \ldots n$ we can always expand $\alpha_h^p = 1 + pl\alpha_h + \cdots$. We then have
\[f = \left(1 + pl(\alpha_1 \cdots \alpha_n)^{\frac{1}{n}} + \cdots\right)^{\frac{1}{p}},\]
and see from this that as positive $p$ decreases to zero the value of $f$ tends to the geometric mean $\sqrt[n]{\alpha_1 \ldots \alpha_n}$. If at least one of the quantities $\alpha_1, \ldots \alpha_n$ is equal to zero, then on the one hand the latter mean is zero, and on the other hand we can see directly that $f$ also converges to zero as positive $p$ decreases to zero. The general theorem just derived for $f$, when we use the values $p = 1$ and $p = 0$, thus includes in particular the inequality that the arithmetic mean of any $n$ values $\geq 0$ that are not all equal is always greater than their geometric mean.

Let us denote the real forms among $v_1, \ldots v_n$ by $\xi_1, \ldots \xi_r$ and write the imaginary pairs among them as
\[\frac{\eta_1 + i\zeta_1}{\sqrt{2}}, \frac{\eta_1 - i\zeta_1}{\sqrt{2}}, \ldots \frac{\eta_s + i\zeta_s}{\sqrt{2}}, \frac{\eta_s - i\zeta_s}{\sqrt{2}},\]
so that $\xi_1, \ldots \eta_s, \zeta_s$ are $n$ real forms with the same absolute value of the determinant as $v_1, \ldots v_n$; further, set
\[\operatorname{abs} \frac{\eta_1 + i\zeta_1}{\sqrt{2}} = \chi_1, \ldots \operatorname{abs} \frac{\eta_s + i\zeta_s}{\sqrt{2}} = \chi_s.\]
By \Go{\Here-31}{28.} $J_p$ is $\frac{1}{\operatorname{abs} \Delta}$ times the volume of $K_p$ in $\xi_1, \ldots \eta_s, \zeta_s$. For this last volume, which we will denote by $2^n N_p$, we find
\Pg{121}\[\begin{aligned}{}&= 2^n \pi^s n^{\frac{n}{p}} \int d\xi_1 \cdots d\xi_r \chi_1 d\chi_1 \cdots \chi_s d\chi_s \\ &= \frac{2^n \pi^s n^{\frac{n}{p}}}{p^{r+s} 2^{\frac{2s}{p}}} \int (\xi_1^p)^{\frac{1}{p} - 1} d(\xi_1^p) \cdots (2\chi_1^p)^{\frac{2}{p} - 1} d(2\chi_1^p) \cdots,\end{aligned}\]
where the $r + s$-fold integrals are to extend over the region
\[\begin{gathered} \xi_1 \geq 0, \ldots \xi_r \geq 0, \quad \chi_1 \geq 0, \ldots \chi_s \geq 0, \\ \xi_1^p + \cdots + \xi_r^p + 2\chi_1^p + \cdots + 2\chi_s^p \leq 1.\end{gathered}\]
The second integral written here has, as is well known, the following expression in terms of $\Gamma$-functions:
\[\frac{\Gamma\left(\frac{1}{p}\right)^r \Gamma\left(\frac{2}{p}\right)^s}{\Gamma\left(1 + \frac{n}{p}\right)}.\]
And so we find:
\[J_p \operatorname{abs} \Delta = 2^n N_p = 2^n \left(\frac{\pi}{2}\right)^s \frac{\left(\Gamma\left(1 + \frac{1}{p}\right)\right)^r 2^{-\frac{2s}{p}} \left(\Gamma\left(1 + \frac{2}{p}\right)\right)^s}{n^{-\frac{n}{p}} \Gamma\left(1 + \frac{n}{p}\right)}.\]

That the value of $N_p$ keeps increasing as $p$ decreases for all values $p > 0$ can also be seen easily from this expression for $N_p$. If we put $\frac{1}{p} = q$, we have:
\[\begin{aligned} \frac{d \log N_p}{dq} = r \frac{d \log \Gamma(1 + q)}{dq} &- 2s \log 2 + 2s \frac{d \log \Gamma(1 + 2q)}{d(2q)} \\ &+ n \log n - n \frac{d \log \Gamma(1 + nq)}{d(nq)}.\end{aligned}\]
Then, with the help of the relations
\[\begin{gathered} \log m = \int\limits_0^\infty \frac{e^{-qz} - e^{-mqz}}{z} dz, \frac{d \log \Gamma(1 + mq)}{d(mq)} = \int\limits_0^\infty \left(\frac{e^{-z}}{z} - \frac{e^{-(1 + mq)z}}{1 - e^{-z}}\right) dz \\ \left(\begin{gathered} m = 1, 2, n \\ q > 0 \end{gathered}\right)\end{gathered}\]
and since $r + 2s = n$, we get
\[\frac{d \log N_p}{dq} = \int\limits_0^\infty \frac{e^{-nqz} (re^{(n-1)qz} + 2se^{(n-2)qz} - n) (e^z - 1 - z)}{z(e^z - 1)} dz.\]
Thus, assuming $q > 0$, $\frac{d \log N_p}{dq}$ is always positive, so $N_p$ is greater the greater $q$ is, and hence the smaller $p$ is.

\AtKey{\Here-sub-40-III}\Pg{122}III. After the arguments in \Go{\Here-sub-40-I}{I}., we can now apply the results from \Go{\Here-33}{30.}, \Go{\Here-37}{34.}, \Go{\Here-38}{35.}, \Go{\Here-40}{37.} to the function $f$ investigated here when $p \geq 1$, and so we arrive at the following theorem\footnote{I first stated this theorem in a letter to Mr. Hermite (Comptes rendus of the Paris Academy, 1891, I).}:

{\itshape Let $n > 1$, and let $v_1, \ldots v_n$ be $n$ linear forms in $x_1, \ldots x_n$ with a nonzero determinant $\Delta$. Let them consist of $r$ forms with real coefficients and $s$ pairs of forms with conjugate imaginary coefficients, so that $r + 2s = n$, where one of the numbers $r$, $s$ may also be zero; further, let $p$ be any real quantity $\geq 1$ (it need not be an integer). Then, except in one case, there are always integers $x_1, \ldots x_n$, not all zero, for which we have
\FA{40-12}\[\frac{(\operatorname{abs} v_1)^p + \cdots + (\operatorname{abs} v_n)^p}{n} < \left(\left(\frac{2}{\pi}\right)^s \frac{n^{-\frac{n}{p}} \Gamma\left(1 + \frac{n}{p}\right)}{\left(\Gamma\left(1 + \frac{1}{p}\right)\right)^r 2^{-\frac{2s}{p}} \left(\Gamma\left(1 + \frac{2}{p}\right)\right)^s} \operatorname{abs} \Delta\right)^{\frac{p}{n}}. \tag{12}\]
\par}

\emph{The exceptional case occurs when $p = 1$, $s = 0$, $n = 2$, and at least one of the two forms $\frac{v_1 \pm v_2}{(2 \operatorname{abs} \Delta)^{\frac{1}{2}}}$ has two relatively prime integers as its coefficients of $x_1$ and $x_2$;} then there do exist integers $x_1$, $x_2$, not both zero, for which the sum on the left in \FR{40-12}{(12)} is \emph{equal} to the quantity on the right there, but there are no integers $x_1$, $x_2$ other than $0$, $0$ for which that sum is less than this quantity.

For $p = 2$ this theorem says: In an essentially positive quadratic form with $n$ variables and a determinant $D$, we can always give the variables integer values, not all zero, for which the value of the form is $< \gamma_n D^{\frac{1}{n}}$, where $\gamma_n$ denotes a certain constant depending only on $n$. This special theorem, stated in this way (with the value $\left(\frac{4}{3}\right)^{\frac{1}{2}(n-1)}$ for $\gamma_n$, and in the case $n = 2$ with the sign $<$ replaced here by $\leq$), is due to Mr. Hermite\footnote{Crelle's Journal, vol. 40, p. 263.} \Pg{123}and first prompted the investigations of this book. Formula \FR{40-12}{(12)} gives as the constant $\gamma_n$ the value
\[\left(\frac{2^n\,\Gamma\left(1+\frac{n}{2}\right)}{\left(\Gamma\left(\frac{1}{2}\right)\right)^n}\right)^{\frac{2}{n}},\]
which for large $n$ is considerably smaller than $\left(\frac{4}{3}\right)^{\frac{1}{2}(n-1)}$.

By inequality \FR{40-11}{(11)}, the quantity on the right in \FR{40-12}{(12)} is always
\[<\left(\left(\frac{2}{\pi}\right)^s\operatorname{abs}\Delta\right)^{\frac{p}{n}}.\]

\setcounter{footnote}{0}\PaperStart{44}{41. The critical prime numbers for an algebraic number}
\SecTitle{41.}{The \Example{48}critical prime numbers for an algebraic number.}

The theorems of the last few sections enable us to establish a fundamental property of algebraic numbers that the previous methods had not sufficed to prove.

As is well known, by an \emph{integer} in the broader sense (an \Example{29}algebraic integer) we understand any quantity $\theta$ for which, in the sequence of powers $\theta^0$, $\theta^1$, $\theta^2$, $\ldots$, some power after $\theta^0$ can be expressed as a linear polynomial in the preceding powers with coefficients that are integers in the ordinary sense (\emph{\Example{67}rational} integers). A rational number that is in any way an integer is necessarily always an integer in the ordinary sense. The sum, difference, and product of two integers are always integers again\footnote{For the elements of the theory of algebraic numbers that now follow in the text, cf. Supplement XI by Dedekind to Dirichlet's Vorlesungen über Zahlentheorie (3rd ed., Braunschweig, 1880), and also Kronecker, Grundzüge einer arithmetischen Theorie der algebraischen Grössen, Crelle's Journal, vol. 92.}.

Let $\theta$ be any \emph{irrational} integer, and suppose it admits the representation
\FA{41-1}\[\theta^n=a_1\theta^{n-1}+\cdots+a_n \tag{1}\]
with rational integers $a_1,\ldots a_n$; in any case, the number $n$ is then $>1$. If we set
\[t^n-a_1t^{n-1}-\cdots-a_n=f(t),\]
\Pg{124}and $t=\theta_1,\ldots\theta_n$ are the $n$ roots of $f(t)=0$, so that $\theta$ occurs among them, then this equation plainly shows that $\theta_1,\ldots\theta_n$ are all integers; we also have
\[f(t)=(t-\theta_1)\ldots(t-\theta_n).\]
Now the theory of the greatest common divisor of two polynomials tells us that if there is an equation in $t$ of degree less than the $n$\textsuperscript{th}, with rational coefficients and with $t=\theta$ as a root, then there must always also be a product of some of the $n$ factors $t-\theta_1,\ldots t-\theta_n$, including $t-\theta$, which as a function of $t$ has all its coefficients \emph{rational}. In each of the finitely many possible products of this kind, as expansion in powers of $t$ shows, all the coefficients are always algebraic integers, and at the same time it is very easy to derive upper bounds for their absolute values from any upper bounds on the absolute values of $\theta_1,\ldots\theta_n$. If all the coefficients of one of these products turn out to be rational, they must therefore be rational integers. But since there are at the same time upper bounds on their absolute values, only a finite number of polynomials with rational coefficients can come into question from the outset as divisors of $f(t)$. We will then be able to decide whether a power of $\theta$ with positive exponent, lower than the $n$\textsuperscript{th}, can already be expressed as a linear polynomial with rational coefficients in the powers preceding it, beginning with the zeroth. And at the same time it is clear that for the lowest power admitting such an expression the rational coefficients in question will in any case be \emph{integers}, as they are assumed to be in \FR{41-1}{(1)}.

Now suppose $\theta^n$ itself is already the lowest power by which $\theta$ is shown to be an integer. Then for the rational numbers $a_1,\ldots a_n$ in \FR{41-1}{(1)} there is necessarily only \emph{one} possible system of values. Further, by the theory of the greatest common divisor of two polynomials, for any polynomial in $t$ with rational coefficients, $F(t)$, there are always only these two possibilities: Either $F(t)$ is divisible by $f(t)$, or we can form two polynomials in $t$ with rational coefficients, $\varphi(t)$ and $\Phi(t)$, for which we have
\FA{41-2}\[\varphi(t)\,F(t)-f(t)\,\Phi(t)=1. \tag{2}\]
If $F(\theta)=0$, the first case must occur; if $F(\theta)$ is nonzero, the second. It follows that the second case always occurs if the degree of $F(t)$ is less than $n$, for \Pg{125}instance for the function $f'(t) = \frac{df(t)}{dt}$, and so the quantities $\theta_1, \ldots \theta_n$ must now all be distinct. The first case shows that any equation with rational coefficients that holds for $\theta$ is always satisfied by all $n$ roots $\theta_1, \ldots \theta_n$. Let $B(t)$, $B^*(t)$ denote arbitrary quotients, each of two polynomials in $t$ with rational coefficients throughout, where the polynomial in the denominator is not divisible by $f(t)$. It follows that an equation $B(\theta) = B^*(\theta)$ always implies the $n$ equations $B(\theta_h) = B^*(\theta_h)$ $(h = 1, \ldots n)$, so the \emph{value} of any such quantity $B(\theta)$ always completely determines the $n$ values $B(\theta_1), \ldots B(\theta_n)$. In particular, these $n$ values are \emph{all} zero or \emph{all} integers if $B(\theta)$ is. Any $n$ such corresponding values $B(\theta_1), \ldots B(\theta_n)$ are called \emph{conjugate} numbers, and their product $B(\theta_1) \cdots B(\theta_n)$ is called the \emph{norm} of $B(\theta)$, written $\operatorname{Nm} B(\theta)$. The norm $\operatorname{Nm} B(\theta)$ is zero if and only if $B(\theta)$ is zero. In particular, we find
\FA{41-3}\[\operatorname{Nm} f'(\theta) = (-1)^{\frac{n(n-1)}{2}} \Pi (\theta_h - \theta_k)^2 \qquad (h < k;\ h, k = 1, \ldots n), \tag{3}\]
which is therefore nonzero; and, as is well known, the product that occurs here is equal to the square of the determinant formed from the $n$ rows $1, \theta_h, \ldots \theta_h^{n-1}$ for $h = 1, \ldots n$. The totality of the numbers $B(\theta)$ is called the \emph{\Example{31}genus domain} characterized by $\theta$.

With the help of \FR{41-1}{(1)} and the theorem at \FR{41-2}{(2)} we can find, for every number $B(\theta)$, an expression
\[b_1 \theta^{n-1} + \cdots + b_n\]
with rational coefficients $b_1, \ldots b_n$; for these rational coefficients there is then certainly only one possible system of values in each case. If we have $n$ expressions
\FA{41-4}\[B_k(\theta) = b_{1k} \theta^{n-1} + \cdots + b_{nk} \qquad (k = 1, \ldots n) \tag{4}\]
with rational numbers $b_{hk}$, then by the multiplication theorem for determinants and by \FR{41-3}{(3)}, the square of the determinant formed from the $n$ rows
\[B_1(\theta_h), \ldots B_n(\theta_h) \qquad (h = 1, \ldots n),\]
which is called the \emph{\Example{17}discriminant} of $B_1(\theta), \ldots B_n(\theta)$, is equal to $(-1)^{\frac{n(n-1)}{2}} \operatorname{Nm} f'(\theta)$ times the square of the determinant $|b_{hk}|$. Thus this discriminant is nonzero if and only if the determinant $|b_{hk}|$ is. Assuming \Pg{126}the latter, we find from \FR{41-4}{(4)}, first for $\theta^{n-1}, \ldots 1$ and so also for every number $B(\theta)$, a representation in the form
\FA{41-5}\[B(\theta) = y_1 B_1(\theta) + \cdots + y_n B_n(\theta) \tag{5}\]
using rational numbers $y_1, \ldots y_n$; we also see that in each case only \emph{one} system of values for these numbers $y_1, \ldots y_n$ is possible here. Thus for every number $B(\theta)$, by considering the products $B_k(\theta)\, B(\theta)$, we find in particular $n$ equations
\FA{41-6}\[B_k(\theta)\, B(\theta) = l_{1k} B_1(\theta) + \cdots + l_{nk} B_n(\theta) \qquad (k = 1, \ldots n) \tag{6}\]
with rational numbers $l_{hk}$; these in turn imply
\[B_k(\theta_h)\, B(\theta_h) = l_{1k} B_1(\theta_h) + \cdots + l_{nk} B_n(\theta_h) \qquad (h, k = 1, \ldots n),\]
from which, on adding $-tB_k(\theta_h)$ to both sides and taking $t$ to be any quantity, we further deduce
\[\begin{gathered} B_k(\theta_h)\, (B(\theta_h) - t) = l_{1k} B_1(\theta_h) + \cdots + l_{nk} B_n(\theta_h) - tB_k(\theta_h) \\ (h, k = 1, \ldots n).\end{gathered}\]
By the multiplication theorem for determinants we infer from the preceding equations
\[\begin{aligned}{}& \begin{vmatrix} B_1(\theta_1), & \ldots & B_n(\theta_1) \\ \dots & \dots & \dots \\ B_1(\theta_n), & \ldots & B_n(\theta_n) \end{vmatrix} (B(\theta_1) - t) \ldots (B(\theta_n) - t) \\ = {} & \begin{vmatrix} B_1(\theta_1), & \ldots & B_n(\theta_1) \\ \dots & \dots & \dots \\ B_1(\theta_n), & \ldots & B_n(\theta_n) \end{vmatrix} \begin{vmatrix} l_{11} - t, & \ldots & l_{1n} \\ \dots & \dots & \dots \\ l_{n1}, & \ldots & l_{nn} - t \end{vmatrix}\end{aligned}\]
and, since the determinant $|B_k(\theta_h)|$ is nonzero here,
\FA{41-7}\[(B(\theta_1) - t) \ldots (B(\theta_n) - t) = \begin{vmatrix} l_{11} - t, & \ldots & l_{1n} \\ \dots & \dots & \dots \\ l_{n1}, & \ldots & l_{nn} - t \end{vmatrix}. \tag{7}\]
Thus $B(\theta_1), \ldots B(\theta_n)$ are the $n$ roots of the equation of the $n$\textsuperscript{th} degree in $t$ that we get by setting the determinant on the right in \FR{41-7}{(7)} equal to zero. In this equation all the coefficients are rational numbers; moreover, whenever $B(\theta)$ is an integer, the preceding identity shows that they are all algebraic integers, and so they are all rational integers. For $t = 0$ we get from \FR{41-7}{(7)}:
\FA{41-8}\[\operatorname{Nm} B(\theta) = |l_{hk}|. \tag{8}\]
Thus every norm is a rational number, and the norm of an integer $B(\theta)$, being itself an integer to begin with, is \Pg{127}always a rational integer; \emph{for this reason, in particular, if $B(\theta)$ is a nonzero integer, $\operatorname{Nm} B(\theta)$ always has an absolute value $\geq 1$.} Further, every discriminant, as the product of $\operatorname{Nm} f'(\theta)$ and a rational number, is likewise a rational number.

If $A_1(\theta), \ldots A_n(\theta)$ are any $n$ \emph{integers}, then
\FA{41-9}\[x_1 A_1(\theta) + \cdots + x_n A_n(\theta) \tag{9}\]
is likewise always an integer for rational integers $x_1, \ldots x_n$. Now in the genus domain characterized by $\theta$ we can always find $n$ integers $A_1(\theta), \ldots A_n(\theta)$ such that this form \FR{41-9}{(9)}, for rational integers $x_1, \ldots x_n$, represents \emph{all} the integers of this domain without exception. For first we can certainly find in this genus domain $n$ integers $B_1(\theta), \ldots B_n(\theta)$ with a nonzero discriminant; for example, $1, \theta, \ldots \theta^{n-1}$ are $n$ such numbers. Then every number $B(\theta)$ of this domain can be represented in one way by \FR{41-5}{(5)} using rational values $y_1, \ldots y_n$. If $Y_1, \ldots Y_n$ denote the greatest integers contained in these values $y_1, \ldots y_n$, we can always set
\[B(\theta) = Y_1 B_1(\theta) + \cdots + Y_n B_n(\theta) + \Psi(\theta),\]
where $\Psi(\theta)$ is then represented by \FR{41-5}{(5)} using rational values $y_1, \ldots y_n$ that satisfy the conditions
\FA{41-10}\[0 \leq y_1 < 1, \ldots 0 \leq y_n < 1. \tag{10}\]
At the same time $\Psi(\theta)$ will be an integer if $B(\theta)$ was an integer. Let $\Psi(\theta)$ be called the residue of $B(\theta)$ with respect to the modulus $B_1(\theta), \ldots B_n(\theta)$. The number $0$ is certainly the only number $\Psi(\theta)$ for which $y_1, \ldots y_n$ are all integers. Moreover, if for an integer $\Psi(\theta)$ the corresponding rational values $y_1, \ldots y_n$ have a least common denominator $l > 1$, then none of the numbers $\Psi(\theta), 2\Psi(\theta), \ldots (l-1)\Psi(\theta)$ can have residue zero with respect to the modulus $B_1(\theta), \ldots B_n(\theta)$. In view of this fact, no two of these numbers can have the same residue with respect to this modulus either, so that there are certainly at least $l$ distinct integers $\Psi(\theta)$ (including the number $0$). Now the number of all the integers $\Psi(\theta)$ is finite, for we can easily give an upper bound for it: for each number $\Psi(\theta)$ we have by \FR{41-10}{(10)}:
\[\operatorname{abs} \Psi(\theta_h) < \operatorname{abs} B_1(\theta_h) + \cdots + \operatorname{abs} B_n(\theta_h) \qquad (h = 1, \ldots n),\]
\Pg{128}and from this we infer further upper bounds on the absolute values of all the coefficients in the equation
\[(t - \Psi(\theta_1)) \ldots (t - \Psi(\theta_n)) = 0\]
that this number must satisfy. Now for an integer $\Psi(\theta)$, all the coefficients of this equation must be rational integers by the remarks at \FR{41-7}{(7)}. Since there are upper bounds on their absolute values, there are only finitely many possible values for the coefficients, and hence for the integers $\Psi(\theta)$ only the roots of finitely many equations of the $n$\textsuperscript{th} degree come into question. Since, by what precedes, this at the same time gives an upper bound for the least common denominators $l$ of \emph{those} systems $y_1, \ldots y_n$ that lead to integers $\Psi(\theta)$, we can now specify a finite number of numbers $\Psi(\theta)$ among which all those that are integers must occur, and can then, with the help of equations \FR{41-7}{(7)} for these numbers, pick out all the integers among them.

Now consider all the integers $B(\theta)$, of which there are plainly likewise only finitely many, that are represented by \FR{41-5}{(5)} using rational $y_1, \ldots y_n$ satisfying the conditions
\[0 \leq y_1 \leq 1, \ldots 0 \leq y_n \leq 1;\]
the number $0$ occurs among them, and so do the numbers $B_1(\theta), \ldots B_n(\theta)$. Exclude the number $0$ and distribute all the remaining numbers according to their values $y_1, \ldots y_n$ into $n$ groups, putting into the $h$\textsuperscript{th} group $(h = 1, \ldots n)$ those numbers for which $y_h$ is the last nonzero value among $y_1, \ldots y_n$. The $h$\textsuperscript{th} group is then to contain, in particular, $B_h(\theta)$, so every group does in fact contain at least one number. Now in the $h$\textsuperscript{th} group let $A_h(\theta)$ be any number with the smallest possible value of $y_h$, and let the corresponding value of $y_h$ for $A_h(\theta)$ be called $d_h$. Then plainly no integer $B(\theta)$ other than zero exists for which the rational values $y_1, \ldots y_n$ in its representation by \FR{41-5}{(5)} satisfy the inequalities
\FA{41-11}\[0 \leq y_n < d_n, \ldots 0 \leq y_1 < d_1. \tag{11}\]
Now suppose any integer $B(\theta)$ is given in the form \FR{41-5}{(5)} with rational values $y_1, \ldots y_n$. We can always subtract from it, in one way, first a multiple $x_n A_n(\theta)$, and so on down to, in the $n$\textsuperscript{th} place, a multiple $x_1 A_1(\theta)$, with rational integer factors $x_n, \ldots x_1$ chosen so that in the end we \Pg{129}get an integer $B^*(\theta)$ whose representation by \FR{41-5}{(5)} uses rational values $y_n, \ldots y_1$ satisfying \FR{41-11}{(11)}. This number is then necessarily zero, and so $A_1(\theta), \ldots A_n(\theta)$ really do have the character that the form \FR{41-9}{(9)}, for rational integers $x_1, \ldots x_n$, represents \emph{all} the integers $B(\theta)$.

Now let $A_1(\theta), \ldots A_n(\theta)$ be any system of $n$ integers with the character just described. Their discriminant, which we will call $D$, is then a rational number and, on the other hand, an integer. If for any $n$ integers $B_1(\theta), \ldots B_n(\theta)$ in the genus domain of $\theta$ we form the representations
\FA{41-12}\[B_k(\theta) = x_{1k} A_1(\theta) + \cdots + x_{nk} A_n(\theta) \tag{12}\]
with rational integer values $x_{hk}$, we find the discriminant of $B_1(\theta), \ldots B_n(\theta)$ to be the product of the square of the determinant $|x_{hk}|$ and $D$. Since we can give $n$ integers $B_k(\theta)$ with a nonzero discriminant, $D$ must therefore be nonzero, and at the same time we see that $D$ is a factor of every discriminant of $n$ integers (and thus, for example, of the discriminant of $1, \theta, \ldots \theta^{n-1}$, that is, of the number $((-1)^{\frac{n(n-1)}{2}} \operatorname{Nm} f'(\theta))$)\Sic{33}. If of the quantities $\theta_1, \ldots \theta_n$ a total of $2s$ are not real, then $(-1)^s$ is also the sign of every nonzero discriminant, and hence of $D$ too. Thus the rational integer $D$ is completely determined by $\theta$ as the nonzero discriminant of least possible absolute value that can occur for $n$ integers $B(\theta)$; $D$ is called the \emph{\Example{35}fundamental number} of $\theta$ (of the genus domain characterized by $\theta$). --- We also see that whenever $n$ integers $B_1(\theta), \ldots B_n(\theta)$ give the number $D$ as their discriminant, the determinant of the integers $x_{hk}$ in the representations \FR{41-12}{(12)} for them is always $\pm 1$. So by solving these equations we can always express $A_1(\theta), \ldots A_n(\theta)$, and hence \emph{every} integer $B(\theta)$, in the form $\sum y_h B_h(\theta)$ as well, with rational \emph{integer} values $y_h$.

When we go deeper into the nature of algebraic integers, we find that the relations of a genus domain $B(\theta)$ to any given natural prime number have an essentially different character according as the prime number does or does not \Example{7}divide the fundamental number $D$ of the genus domain. It therefore seems reasonable to call the prime numbers that divide $D$ the \emph{critical} prime numbers for $\theta$. The critical prime numbers for \Pg{130}an irrational algebraic number play, in a certain sense, a part similar to that of the branch points for an irrational algebraic function of one variable. Now of the greatest importance for the theory of algebraic numbers is the theorem:

\emph{For every irrational algebraic number there is at least one critical prime number}, a theorem that can plainly also be stated like this: The fundamental number $D$ of an irrational algebraic number $\theta$ always differs from $\pm 1$. This theorem can be deduced in various ways from the results of the last few sections.

\AtKey{\Here-sub-41-I}I. Of the $n$ roots $\theta_1, \ldots \theta_n$, let a total of $r$ be real and $2s$ imaginary, so that $r + 2s = n$, and one of the numbers $r$, $s$ may also be zero. Suppose that $\theta_1, \ldots \theta_n$ are so ordered in this sequence that any real roots come first, then one root from each pair of conjugate imaginary roots that may be present, and finally the second roots of the pairs in the corresponding order. Thus $\theta_h$ is real for $h = 1, \ldots r$, and for $h = r + 1, \ldots r + s$ the roots $\theta_h$ and $\theta_{h+s}$ are always conjugate imaginary.

Now let $n$ \emph{positive} quantities $c_1, \ldots c_n$ be chosen in any way so that we have
\[\text{for } h = r + 1, \ldots r + s \text{ always } c_h = c_{h+s}\]
and, in addition,
\FA{41-13}\[c_1 \ldots c_n = c_1 \ldots c_r (c_{r+1} \ldots c_{r+s})^2 = 1. \tag{13}\]
For example, we satisfy these conditions by taking $c_1 = 1, \ldots c_n = 1$, and this is the only way to satisfy them if $n = 2$, $s = 1$. In every other case (still assuming $n$ is $> 1$) we have
\[r + s = \frac{n}{2} + \frac{r}{2} > 1,\]
and of the $r + s$ positive quantities $c_1, \ldots c_{r+s}$ we can always choose $r + s - 1$ at will.

Now let $A_1(\theta), \ldots A_n(\theta)$ be any system of $n$ integers in the genus domain of $\theta$ whose discriminant is the fundamental number $D$ of $\theta$, and set
\[x_1 A_1(\theta_h) + \cdots + x_n A_n(\theta_h) = A(\theta_h), \quad \frac{A(\theta_h)}{c_h} = v_h \qquad (h = 1, \ldots n).\]
Then $v_1, \ldots v_n$ are $n$ linear forms in $x_1, \ldots x_n$ with a determinant $= \pm D^{\frac{1}{2}}$; we can write them in order \Pg{131}as
\[\xi_1, \ldots \xi_r, \frac{\eta_1 + i\zeta_1}{\sqrt{2}}, \ldots \frac{\eta_s + i\zeta_s}{\sqrt{2}}, \frac{\eta_1 - i\zeta_1}{\sqrt{2}}, \ldots \frac{\eta_s - i\zeta_s}{\sqrt{2}},\]
and then $\xi_1, \ldots \eta_s, \zeta_s$ are $n$ linear forms in $x_1, \ldots x_n$ with all \emph{real} coefficients and a determinant $= \pm \operatorname{abs} D^{\frac{1}{2}}$.\Sic{34}

By \Go{\Here-40}{37.} we can now always find rational integer values for $x_1, \ldots x_n$ that are not all zero and make the absolute values of $\xi_1, \ldots \eta_s, \zeta_s$ all $\leq \operatorname{abs} D^{\frac{1}{2n}}$. For these values we will then also have
\FA{41-14}\[\operatorname{abs} v_1 \leq \operatorname{abs} D^{\frac{1}{2n}}, \ldots \operatorname{abs} v_n \leq \operatorname{abs} D^{\frac{1}{2n}}, \tag{14}\]
while at the same time $A(\theta)$ is a nonzero integer and $\operatorname{Nm} A(\theta)$ is therefore at least 1 in absolute value. Now by \FR{41-13}{(13)} we have
\[v_1 \ldots v_n = A(\theta_1) \ldots A(\theta_n) = \operatorname{Nm} A(\theta),\]
so for those values $v_1 \ldots v_n$ will also take an absolute value $\geq 1$. It follows that of the absolute values $\operatorname{abs} v_1, \ldots \operatorname{abs} v_n$ either at least one must be $> 1$ or all must be $= 1$. In the former case it follows from \FR{41-14}{(14)} that
\[1 < \operatorname{abs} D.\]
In the latter case $c_1, \ldots c_n$ would have to be equal to the absolute values of the algebraic integers $A(\theta_1), \ldots A(\theta_n)$ and so would themselves have to be algebraic integers. But we can always avoid this by choosing $c_1, \ldots c_n$ suitably, unless we happen to have $n = 2$, $s = 1$. For by what precedes, apart from this exceptional case we are always free to choose some of those quantities at will, and if, for example, we take one of them to be $= \frac{1}{2}$, it is certainly not an algebraic integer. Thus, apart from the case $n = 2$, $s = 1$, we have proved that $\operatorname{abs} D > 1$ always holds, so that $D$ differs from $\pm 1$. In the case still unsettled here it would be easy to show, by listing all the possible fundamental numbers $D$ directly, that $-1$ is not among them\footnote{Dedekind, loc. cit., p. 499.}; but we will at once get the inequality $D \gtrless \pm 1$ in another way for all cases without exception.

\AtKey{\Here-sub-41-II}\Pg{132}II. If we first assume $s > 0$, we can apply the theorem from \Go{\Here-42}{39.} to the forms $v_1, \ldots v_n$: \emph{There are then always integers $x_1, \ldots x_n$, not all zero, for which}
\[\operatorname{abs} \frac{A(\theta_1)}{c_1}, \ldots \operatorname{abs} \frac{A(\theta_n)}{c_n}\]
\emph{are all}
\FA{41-15}\[< \left(\frac{2}{\pi}\right)^{\frac{s}{n}} \operatorname{abs} D^{\frac{1}{2n}}. \tag{15}\]
These inequalities imply, in view of \FR{41-13}{(13)},
\[\operatorname{abs} \operatorname{Nm} A(\theta) < \left(\frac{2}{\pi}\right)^s \operatorname{abs} D^{\frac{1}{2}},\]
and since $\operatorname{abs} \operatorname{Nm} A(\theta)$ is at the same time a positive rational integer and therefore $\geq 1$, we infer
\[\left(\frac{\pi}{2}\right)^{2s} < \operatorname{abs} D,\]
and all the more, since $\frac{\pi}{2} > 1$, that $1 < \operatorname{abs} D$. It is also remarkable that under the assumption $s > 0$ made here we could have inferred this consequence $D \gtrless \pm 1$ from the theorem at \FR{41-15}{(15)} even if the sign $<$ had been replaced there by the sign $\leq$, as the theorem from \Go{\Here-33}{30.} gives at first.

Now the theorem at \FR{41-15}{(15)} holds with exactly the same expressions (with the sign $<$) even in the case $s = 0$, and here too leads to the inequality $\operatorname{abs} D > 1$. We owe this fact to the special character that $v_1, \ldots v_n$ have here because they arise from the algebraic number $\theta$. For when $s = 0$, the forms $v_1, \ldots v_n$ are all real. Let $M$ denote the least value of the function given by the maximum of the absolute values $\operatorname{abs} v_1, \ldots \operatorname{abs} v_n$ for rational integers $x_1, \ldots x_n$ other than $0, \ldots 0$; then
\FA{41-16}\[\operatorname{abs} v_1 \leq M, \ldots \operatorname{abs} v_n \leq M \tag{16}\]
is a parallelepiped that contains in its interior no point with integer coordinates other than the origin, but has such lattice points on its boundary. Now a form $c_h v_h = A(\theta_h)$, where $h$ is any one fixed number from $1, \ldots n$, gives distinct algebraic numbers for distinct systems of integers $x_1, \ldots x_n$, and therefore a plane $v_h = \text{const.}$ \Pg{133}can never contain more than one lattice point. So there are at most $2n$ lattice points on the boundary of the parallelepiped in question. Since $n > 1$ always implies $2n < 2^{n+1} - 2$, by the theorem in \Go{\Here-35}{32.} the volume of this parallelepiped cannot for this reason be $= 2^n$, but must be $< 2^n$. This inequality comes down to $M < \operatorname{abs} D^{\frac{1}{2n}}$, which is the theorem at \FR{41-15}{(15)} for the case $s = 0$. --- One more fact deserves notice. Let $\varepsilon_1, \ldots \varepsilon_n$ be the values of $v_1, \ldots v_n$ at any lattice point on the boundary of \FR{41-16}{(16)}; these values are then all nonzero, and
\[\operatorname{abs} \frac{v_1}{\varepsilon_1} \leq 1, \ldots \operatorname{abs} \frac{v_n}{\varepsilon_n} \leq 1\]
is a parallelepiped contained in \FR{41-16}{(16)}, with the origin as center, that has only \emph{two} lattice points on its boundary, namely the point picked out and the one symmetric to it with respect to the origin. The inequality $\operatorname{abs} D > 1$ for $s = 0$ can thus already be inferred from the fact, which is easier to verify, that such a parallelepiped must have volume less than $2^n$.

\setcounter{footnote}{0}\PaperStart{45}{42. Lower bound for the absolute value of a discriminant}
\SecTitle{42.}{Lower bound for the absolute value of a discriminant.}

Let $v_1, \ldots v_n$ have the same meaning as in \Go{\Here-44}{41.} We will now apply to these forms the theorem of \Go{\Here-43}{40.} concerning the minimum of
\[f = \left(\frac{(\operatorname{abs} v_1)^p + \cdots + (\operatorname{abs} v_n)^p}{n}\right)^{\frac{1}{p}}\]
for rational integers $x_1, \ldots x_n$ that are not all zero, where $p$ may be any real quantity $\geq 1$.

First, the special nature of the forms $v_1, \ldots v_n$ under consideration rules out the exceptional case noted in \Go{\Here-43}{40.} That exception for $p = 1$ would occur if $n = 2$, $s = 0$ (the discriminant would then be positive and could not be the square of a rational number), and if at the same time there were a substitution
\[x_1 = l_{11} y_1 + l_{12} y_2, \; x_2 = l_{21} y_1 + l_{22} y_2\]
with rational integer coefficients $l_{hk}$ and determinant $\pm 1$ \Pg{134}that took the two forms $\frac{v_1 \pm v_2}{2^{\frac{1}{2}} D^{\frac{1}{4}}}$ into $y_1 + \beta_{12} y_2$, $y_2$. If this substitution then gave $v_1$ and $v_2$ the expressions $\alpha_{11} y_1 + \alpha_{12} y_2$, $\alpha_{21} y_1 + \alpha_{22} y_2$, we would necessarily have
\[\operatorname{abs} \alpha_{11} = \operatorname{abs} \alpha_{21} = 2^{-\frac{1}{2}} D^{\frac{1}{4}}, \; \alpha_{11} \alpha_{22} - \alpha_{12} \alpha_{21} = \pm D^{\frac{1}{2}}\]
and hence
\[\frac{\alpha_{22}}{\alpha_{21}} - \frac{\alpha_{12}}{\alpha_{11}} = \pm 2.\]
But $\frac{\alpha_{12}}{\alpha_{11}}$ and $\frac{\alpha_{22}}{\alpha_{21}}$, being conjugate numbers, would have the forms $t + u\sqrt{D}$ and $t - u\sqrt{D}$ with rational values $t$, $u$, and so we would have to have $u\sqrt{D} = \mp 1$. That would be impossible, since $\sqrt{D}$ would be irrational.

Now the theorem of \Go{\Here-sub-40-III}{40. III}, together with this last observation, the fact that we always have (cf. \Go{\Here-sub-40-II}{40. II})
\[\operatorname{abs} v_1 \ldots v_n \leq \left(\frac{(\operatorname{abs} v_1)^p + \cdots + (\operatorname{abs} v_n)^p}{n}\right)^{\frac{n}{p}} \qquad (p > 0),\]
and finally the fact that for integers $x_1, \ldots x_n$ that are not all zero we always have $\operatorname{abs} v_1 \ldots v_n = \operatorname{abs} \operatorname{Nm} A(\theta) \geq 1$, lead to the inequality
\[\operatorname{abs} D > N_p^2 \qquad (p \geq 1)\]
where $N_p$ denotes the quantity for which that notation was used in \Go{\Here-sub-40-II}{40. II}. As was shown there, the quantity $N_p$ increases continuously as $p$ decreases, and so the condition just found for $D$ is sharpest when we take $p = 1$. This gives the theorem:

{\itshape The fundamental number $D$ of an irrational algebraic number $\theta$ that satisfies an equation of the $n$\textsuperscript{th} degree with rational coefficients and $2s$ imaginary roots, \textup{and no equation of lower degree with rational coefficients,} always has an absolute value
\[> \left(\left(\frac{\pi}{4}\right)^s \frac{n^n}{1 \ldotp 2 \ldots n}\right)^2.\]
\par}

By the familiar asymptotic expression for $n!$, this last quantity is certainly greater than
\[\left(\frac{\pi}{4}\right)^{2s} \frac{e^{2n - \frac{1}{6n}}}{2 \pi n}.\]

\Pg{135}Thus, for example, for $n = 2$ a fundamental number $D$, if negative ($s = 1$), must be $< -\frac{\pi^2}{4}$, hence as an integer $\leq -3$; if positive ($s = 0$), it must be $> 4$, hence $\geq 5$. The roots of $\theta^2 + \theta + 1 = 0$ and $\theta^2 + \theta - 1 = 0$ have fundamental numbers $-3$ and $5$, respectively. For $n = 3$ we must have $D > 20, \ldots$ or $< -12, \ldots$.

Since the lower bounds found here for the absolute value of a fundamental number, which depend on $n$ and $s$, grow beyond every bound as the number $n$ increases, we see in passing that a given number $D$ can occur as the fundamental number of algebraic numbers only for a finite number of orders $n$.

\setcounter{footnote}{0}\PaperStart{46}{43. Roots of unity in a genus domain of algebraic numbers}
\SecTitle{43.}{\Example{21}Roots of \Example{20}unity in a genus domain of algebraic numbers.}

Let us still keep the notation introduced in \Go{\Here-44}{41.} If $A(\theta)$ is any nonzero integer in the genus domain characterized by $\theta$, then, as we have used several times already, the product $A(\theta_1) \cdots A(\theta_n)$ always has an absolute value $\geq 1$. It follows that either at least one of the conjugate numbers $A(\theta_1), \ldots A(\theta_n)$ has an absolute value $> 1$ or they all have an absolute value $= 1$. We will ask here what conditions the latter case depends on.

Let $A_1(\theta), \ldots A_n(\theta)$ be a system of $n$ integers in the genus domain of $\theta$ with the fundamental number of $\theta$ as discriminant, so that every integer $A(\theta)$ of this domain can be represented by
\FA{43-1}\[x_1 A_1(\theta) + \cdots + x_n A_n(\theta) \tag{1}\]
with rational integers $x_1, \ldots x_n$. Let this form give a number $P(\theta)$ for the rational integer values
\[x_1 = p_1, \ldots x_n = p_n\]
such that $P(\theta_1), \ldots P(\theta_n)$ all have an absolute value $= 1$; the number $-P(\theta)$, which the form represents with $x_1 = -p_1, \ldots x_n = -p_n$, then likewise has the character in question. Now $p_1, \ldots p_n$ cannot all be even, for otherwise $\frac{1}{2} P(\theta)$ would also be a nonzero integer, and its $n$ conjugate numbers $\frac{1}{2} P(\theta_h)$ would all have absolute values $< 1$.

\Pg{136}Now suppose that besides $P(\theta)$ and $-P(\theta)$ there is another integer $Q(\theta)$ in the genus domain of $\theta$ for which $Q(\theta_1), \ldots Q(\theta_n)$ all have an absolute value $= 1$. If $Q(\theta)$ is represented by \FR{43-1}{(1)} with the rational integer values $x_1 = q_1, \ldots x_n = q_n$, then the $n$ congruences
\[q_1 \equiv p_1, \ldots q_n \equiv p_n \pmod{2}\]
cannot all hold at once. For otherwise $\frac{Q(\theta) - P(\theta)}{2}$ would plainly also be represented by \FR{43-1}{(1)} with rational \emph{integers} $x_1, \ldots x_n$, and so would be an integer. It would moreover be nonzero; and finally, since each quotient $\frac{P(\theta_h)}{Q(\theta_h)}$ would have an absolute value $= 1$ but be distinct from $-1$, and hence in any event could not be both real and $\leq 0$, we would have for every value $h = 1, \ldots n$ the inequality
\[\operatorname{abs} \frac{Q(\theta_h) - P(\theta_h)}{2} < \frac{1}{2} \operatorname{abs} Q(\theta_h) + \frac{1}{2} \operatorname{abs} P(\theta_h),\]
and thus
\[\operatorname{abs} \frac{Q(\theta_h) - P(\theta_h)}{2}\Sic{35} < 1.\]
But by what we said above, this last fact would contradict the two just mentioned.

This argument shows that there can be at most $2^{n+1} - 2$ integers $A(\theta)$ for which $A(\theta_1), \ldots A(\theta_n)$ all have an absolute value $= 1$ (cf. also \Go{\Here-34}{31.}). Now if a number $A(\theta)$ has this character, plainly all its powers $(A(\theta))^0, A(\theta), (A(\theta))^2, \ldots$ have it too. So there can never be more than $2^{n+1} - 2$ distinct numbers in such a sequence of powers. It follows further that for a number $A(\theta)$ of this character there is always an equation $(A(\theta))^m = 1$ with an exponent $m$ from the sequence $1, \ldots 2^{n+1} - 2$, and thus $A(\theta)$ must always be a root of unity. Conversely, if such an equation holds for a number $A(\theta)$, then all $n$ values $A(\theta_1), \ldots A(\theta_n)$ must satisfy it, and they do indeed all have absolute values $= 1$.

If at least one of the roots $\theta_1, \ldots \theta_n$ is real, so that $r > 0$, then at least one of every $n$ conjugate numbers $A(\theta_h)$ is always real, and in that case there is certainly no number $A(\theta)$ other than $1$ and $-1$ that is a root of unity.

\setcounter{footnote}{0}\PaperStart{47}{44. Dirichlet's theorem on complex units}
\SecTitle{\Pg{137}44.}{Dirichlet's theorem on complex units.}

Let $\theta$ be an irrational integer satisfying an algebraic equation of the $n$\textsuperscript{th} degree with rational coefficients and no such equation of lower degree; $n$ is then certainly $> 1$. Let $\theta_1, \ldots \theta_n$ be all the roots of that equation, of which $r$ are real and $2s$ imaginary. An integer $A(\theta)$ in the genus domain of $\theta$ is called a \emph{unit} there if $\operatorname{Nm} A(\theta)$, that is, the product $A(\theta_1) \cdots A(\theta_n)$, is equal to $\pm 1$.

If $n = 2$ and $\theta_1, \theta_2$ are both imaginary, conjugate numbers $A(\theta_1)$, $A(\theta_2)$ always have the same absolute value, and so if their product is to be $= \pm 1$, both must have an absolute value $= 1$. In this case, characterized by $r + s = 1$, $(r = 0, s = 1)$, the units $A(\theta)$ are necessarily roots of unity by \Go{\Here-46}{43.}, and there are at most six of them. In every other case, however, there are always infinitely many units in the genus domain of $\theta$. Dirichlet discovered this fact and the relation among the various units in a genus domain; the means he used are admirably simple. As Kronecker's argument given in \Go{\Here-41}{38.} shows particularly strikingly, some of the properties of linear forms contained in the arithmetic theorem on nowhere concave bodies with a center are already accessible through the simple observation that if a number of systems of values fall into a smaller number of regions, at least two of those systems must fall into the same region. And for Dirichlet this plain fact appears as the real source of his theorems on complex units. Interesting as it is that an apparently trivial observation admits such deep consequences, I still believe it is easier to see how Dirichlet's theorems come about if we may assume the general theorem on nowhere concave bodies developed here.

\AtKey{\Here-sub-44-I}I. By an \emph{\Example{62}order} in the genus domain of $\theta$ we mean the set of numbers representable by a form
\FA{44-1}\[x_1 B_1(\theta) + \cdots + x_n B_n(\theta) = B(\theta) \tag{1}\]
\Pg{138}with rational integer values $x_1, \ldots x_n$, provided that the coefficients $B_1(\theta), \ldots B_n(\theta)$ are $n$ integers of the genus domain with nonzero discriminant, that secondly the set always contains, along with any two numbers, their product, and that thirdly it contains the number 1 in particular. The second condition plainly comes down to requiring that all the $n^2$ products $B_h(\theta) B_k(\theta)$ $(h, k = 1, \ldots n)$ occur among the numbers of the order. Let the numbers $B_1(\theta), \ldots B_n(\theta)$ be called a \emph{\Example{11}basis} of the order. By the developments in \Go{\Here-44}{41.}, the set of \emph{all} integers in the genus domain of $\theta$ is an order; furthermore, the powers $1, \theta, \ldots \theta^{n-1}$ (assuming $\theta$ is an integer) always furnish a basis for an order by themselves.

Suppose now that an arbitrary order is given, with a basis $B_1(\theta), \ldots B_n(\theta)$, and let $\Delta$ be the discriminant of these $n$ numbers. If $B(\theta)$ is any number of the order, then in particular there are always $n^2$ rational \emph{integers} $l_{hk}$ satisfying the relations
\[B_k(\theta) B(\theta) = l_{1k} B_1(\theta) + \cdots + l_{nk} B_n(\theta) \qquad (k = 1, \ldots n).\]
By \Go{\Here-44}{41.} \FR{41-8}{(8)}, the determinant of these numbers, $|l_{hk}|$, is equal to $\operatorname{Nm} B(\theta)$. Solving these relations for the quantities $B_h(\theta)$ on the right, we find that $B_h(\theta) \operatorname{Nm} B(\theta)$ is always the product of $B(\theta)$ and a number of the order. Thus each of the $n$ quotients $\frac{\operatorname{Nm} B(\theta)}{B(\theta)} B_h(\theta)$ is a number of the order, and so too, if $B^*(\theta)$ is likewise any number of the order, is $\frac{\operatorname{Nm} B(\theta)}{B(\theta)} B^*(\theta)$. Since we are dealing with an order, we can in particular take $1$ (or $-1$) for $B^*(\theta)$. Now if $B(\theta)$ is a unit in the order and we take $B^*(\theta) = \pm 1 = \operatorname{Nm} B(\theta)$, we see that the reciprocal of $B(\theta)$ is always also a number of the order, hence an integer, and is then plainly a unit again. It follows further that every product of powers of units in the order, with arbitrary rational integer exponents, is again a unit in the order.

The $n$ equations
\[x_1 B_1(\theta_k) + \cdots + x_n B_n(\theta_k) = B(\theta_k) \qquad (k = 1, \ldots n)\]
have the nonzero determinant $\Delta^{\frac{1}{2}}$ with respect to $x_1, \ldots x_n$; let their solution be written \Pg{139}as follows:
\FA{44-2}\[x_h = \psi_{h1} B(\theta_1) + \cdots + \psi_{hn} B(\theta_n) \qquad (h = 1, \ldots n). \tag{2}\]
The numbers $\psi_{hk}$ depend only on the basis $B_1(\theta), \ldots B_n(\theta)$. As soon as upper bounds are given for the absolute values of $B(\theta_1), \ldots B(\theta_n)$, we can read off from these expressions upper bounds for the absolute values of $x_1, \ldots x_n$. If $B(\theta)$ is to be a number of the order, it is thus already confined to a \emph{finite} number of numbers of the order.

Let the roots $\theta_1, \ldots \theta_n$ be arranged in this list with all the real roots first, then one root from each pair of imaginary roots, and finally the second roots of the pairs in the corresponding order. For every number $B(\theta)$ in the genus domain of $\theta$, the relations $\operatorname{abs} B(\theta_k) = \operatorname{abs} B(\theta_{k+s})$ $(k = r + 1, \ldots r + s)$ then always hold. If $B(\theta)$ is nonzero, let the real values of
\[\log \operatorname{abs} B(\theta_1), \ldots \log \operatorname{abs} B(\theta_{r+s})\]
be called the \emph{functions $w_1, \ldots w_{r+s}$ of} $B(\theta)$. For a nonzero \emph{integer} $B(\theta)$, $\operatorname{Nm} B(\theta)$ is always a nonzero rational integer and thus has an absolute value $\geq 1$. So the expression
\[f_{r+s} = w_1 + \cdots + w_r + 2w_{r+1} + \cdots + 2w_{r+s}\]
is always either $> 0$ or, when $B(\theta)$ is a unit, $= 0$.

We will now leave aside the case $n = 2$, $r = 0$. In every other case (assuming $n > 1$), $r + s = \frac{n}{2} + \frac{r}{2} > 1$, and we can certainly write down a linear form in $w_1, \ldots w_{r+s}$,
\[f^* = g_1 w_1 + \cdots + g_{r+s} w_{r+s}\]
that is not merely a constant times $f_{r+s}$. \emph{We can then always find in the order \FR{44-1}{(1)} under consideration a unit for whose functions $w_1, \ldots w_{r+s}$ the expression $f^*$ does not vanish.}

If $c_1, \ldots c_{r+s}$ are any positive quantities for which
\FA{44-3}\[c_1 \ldots c_r (c_{r+1} \ldots c_{r+s})^2 = 1 \tag{3}\]
holds, then by the arguments of \Go{\Here-sub-41-II}{41. II.} there is always at least one nonzero integer $B(\theta)$ in the order \FR{44-1}{(1)} \Pg{140}for which
\[\frac{\operatorname{abs} B(\theta_1)}{c_1}, \ldots \frac{\operatorname{abs} B(\theta_{r+s})}{c_{r+s}}\]
are all $< \left(\frac{2}{\pi}\right)^{\frac{s}{n}} \operatorname{abs} \Delta^{\frac{1}{2n}}$; let us write this last quantity as the exponential $e^F$. The remarks at \FR{44-2}{(2)} show that only a finite number of numbers of the order can ever satisfy these conditions, and how they can all be found; their norms always have absolute values $< e^{nF}$.

Let $\gamma_1, \ldots \gamma_{r+s}$ now be any system of real values for which
\FA{44-4}\[\gamma_1 + \cdots + \gamma_r + 2\gamma_{r+1} + \cdots + 2\gamma_{r+s} = 0 \tag{4}\]
but for which
\[g_1 \gamma_1 + \cdots + g_{r+s} \gamma_{r+s} = \alpha\]
is nonzero. Condition \FR{44-3}{(3)} is then satisfied by
\[c_1 = e^{\gamma_1 u}, \ldots c_{r+s} = e^{\gamma_{r+s} u}\]
with $u$ an arbitrary real parameter. So for every value of $u$ we can always find in the order \FR{44-1}{(1)} at least one nonzero number $B(\theta)$ whose norm has an absolute value $< e^{nF}$ and whose functions $w_1, \ldots w_{r+s}$ satisfy the inequalities
\FA{44-5}\[w_1 - \gamma_1 u < F, \ldots w_{r+s} - \gamma_{r+s} u < F. \tag{5}\]
At the same time, since this number is an integer, by what we noted above we always have $f_{r+s} \geq 0$ for it, and so by \FR{44-4}{(4)} we also have
\[\begin{gathered} (w_1 - \gamma_1 u) + \cdots + (w_r - \gamma_r u) \\ + 2(w_{r+1} - \gamma_{r+1} u) + \cdots + 2(w_{r+s} - \gamma_{r+s} u) \geq 0.\end{gathered}\]
From this and \FR{44-5}{(5)} we get
\FA{44-6}\[\begin{aligned} w_h - \gamma_h u &> -(n - 1)F \text{ for } h = 1, \ldots r; \\ &> -\left(\frac{n}{2} - 1\right)F \text{ for } h = r + 1, \ldots r + s.\end{aligned} \tag{6}\]
From \FR{44-5}{(5)} and \FR{44-6}{(6)} we see at once that there is a quantity $\beta'$ smaller than, and a quantity $\beta''$ greater than,
\[g_1(w_1 - \gamma_1 u) + \cdots + g_{r+s}(w_{r+s} - \gamma_{r+s} u)\]
and we then find the function $f^*$ for the number $B(\theta)$ in question to be $> \alpha u + \beta'$ and $< \alpha u + \beta''$.\Sic{36}

If we now let $u$, starting at any value $u_0$, run \Pg{141}through a series of values in arithmetic progression with common difference $\frac{\beta'' - \beta'}{\alpha}$ $\Big($or with common difference $-\frac{\beta'' - \beta'}{\alpha}\Big)$, we will find in succession for $B(\theta)$, in the way just discussed, numbers $M_0(\theta)$, $M_1(\theta)$, $M_2(\theta)$, $\ldots$ that are all nonzero, whose norms all have absolute values $< e^{nF}$, and for which, clearly, the function $f^*$ is greater (or smaller) for each succeeding number than for the preceding one. Each of these numbers $M_k(\theta)$ is represented by the form \FR{44-1}{(1)} with certain rational integer values $x_1, \ldots x_n$. In this sequence of numbers $M_k(\theta)$ $(k = 0, 1, 2, \ldots)$, no later than when the index $k$ reaches the sum of the $n$\textsuperscript{th} powers of all positive rational integers $< e^{nF}$, we must find a number $M_k(\theta)$ for which, first, the positive rational integer $\operatorname{abs} \operatorname{Nm} M_k(\theta)$ and, second, the residues of its $n$ corresponding values $x_1, \ldots x_n$ modulo that number $\operatorname{abs} \operatorname{Nm} M_k(\theta)$ are exactly the same as for some earlier number of the sequence, $M_h(\theta)$. For the quotient $\frac{M_k(\theta)}{M_h(\theta)} = Q(\theta)$ we then have, first, $\operatorname{Nm} Q(\theta) = \pm 1$; second, the function satisfies $f^* > 0$; and finally
\[\frac{M_k(\theta) - M_h(\theta)}{\operatorname{Nm} M_h(\theta)} = M^*(\theta)\]
is likewise still representable by \FR{44-1}{(1)} with rational integers $x_1, \ldots x_n$, and is therefore a number of the order. By what we noted at the beginning, $\frac{\operatorname{Nm} M_h(\theta)}{M_h(\theta)} M^*(\theta)$ is then also a number of the order, and since every order contains the number 1 as well, finally
\[1 + \frac{\operatorname{Nm} M_h(\theta)}{M_h(\theta)} M^*(\theta) = \frac{M_k(\theta)}{M_h(\theta)} = Q(\theta)\]
is also a number of the order, and above all an integer. Thus in $Q(\theta)$ we have found just the kind of unit whose existence we set out to show.

\AtKey{\Here-sub-44-II}II. Now assume $r + s > 1$, let $f_1$ be any linear form in $w_1, \ldots w_{r+s}$ that is not a constant times $f_{r+s}$, and let $Q_1(\theta)$ be a unit in the order \FR{44-1}{(1)} for whose functions $w_1, \ldots w_{r+s}$ the form satisfies $f_1 > 0$. If in addition $r + s > 2$, we can add further units to this first one in succession by the following principle, continuing until we \Pg{142}have a system of $r + s - 1$ units $Q_1(\theta), \ldots Q_{r+s-1}(\theta)$: Once we have settled on the units $Q_1(\theta), \ldots Q_{h-1}(\theta)$ for some $h - 1 < r + s - 1$, we can still choose a linear form $f_h$ in $w_1, \ldots w_{r+s}$ that vanishes for the systems $w_1, \ldots w_{r+s}$ belonging to these $h - 1$ units, yet is not a constant times $f_{r+s}$. Then choose a unit $Q_h(\theta)$ in the order for which $f_h > 0$.

Among the $r + s$ forms $f_1, \ldots f_{r+s-1}, f_{r+s}$ introduced in this way there can be no relation
\[\delta_1 f_1 + \cdots + \delta_{r+s-1} f_{r+s-1} + \delta_{r+s} f_{r+s} = 0\]
with constants $\delta_h$ that are not all zero. For $\delta_{r+s}$ could not be the only nonzero one, and if an earlier coefficient $\delta_h$ were the first nonzero one, the unit $Q_h(\theta)$, for which $f_{h+1}, \ldots f_{r+s}$ are zero but $f_h$ does not vanish, would give a contradiction. Consequently $w_1, \ldots w_{r+s}$ can conversely be expressed in terms of $f_1, \ldots f_{r+s}$.

Now the following values of the variables $w_k$,
\FA{44-7}\[w_k = \varphi_1 \log \operatorname{abs} Q_1(\theta_k) + \cdots + \varphi_{r+s-1} \log \operatorname{abs} Q_{r+s-1}(\theta_k) \qquad (k = 1, \ldots r + s) \tag{7}\]
always give a solution of the equation $f_{r+s} = 0$ for arbitrary values of $\varphi_1, \ldots \varphi_{r+s-1}$. Moreover, substituting these expressions for the quantities $w_k$ gives
\[f_h = \varepsilon_{hh} \varphi_h + \cdots + \varepsilon_{h, r+s-1} \varphi_{r+s-1} \qquad (h = 1, \ldots r + s - 1)\]
with coefficients $\varepsilon_{hk}$, among which we always have $\varepsilon_{hh} > 0$. Hence $\varphi_{r+s-1}, \ldots \varphi_1$ can be chosen in succession, and always in only \emph{one} way, so that the expressions \FR{44-7}{(7)} give the forms $f_{r+s-1}, \ldots f_1$ any prescribed values. Thus the expressions \FR{44-7}{(7)} represent every possible solution of $f_{r+s} = 0$, and each in only one way. So every unit in the order has quite definite values $\varphi_1, \ldots \varphi_{r+s-1}$ for which the expressions \FR{44-7}{(7)} equal the functions $w_1, \ldots w_{r+s}$ of that unit.

Now only a finite number of units, among them the number 1 and the units $Q_1(\theta), \ldots Q_{r+s-1}(\theta)$, can satisfy all the inequalities
\FA{44-8}\[0 \leq \varphi_1 \leq 1, \ldots 0 \leq \varphi_{r+s-1} \leq 1. \tag{8}\]
For as soon as these inequalities hold for a unit $Q(\theta)$, we read off from \Pg{143}\FR{44-7}{(7)}
\[\log \operatorname{abs} Q(\theta_k) \leq \log \operatorname{abs} Q_1(\theta_k) + \cdots + \log \operatorname{abs} Q_{r+s-1}(\theta_k) \qquad (k = 1, \ldots r + s)\]
and from this, in turn, upper bounds for all the absolute values $\operatorname{abs} Q(\theta_k)$. As we showed at \FR{44-2}{(2)}, this already confines the number $Q(\theta)$ to only a finite number of numbers of the order; the units are then easily found among them by forming the norms (by \Go{\Here-44}{41.} \FR{41-8}{(8)}). In particular, the order thus contains only a finite number of units $O(\theta)$ for which $\varphi_1, \ldots \varphi_{r+s-1}$ are all zero, or, what comes to the same thing, of integers for which $w_1, \ldots w_{r+s}$ are all zero. Now along with an integer $O(\theta)$ of this kind, all its powers $(O(\theta))^0$, $O(\theta)$, $(O(\theta))^2$, $\ldots$ always have this same character. Hence only a finite number of distinct numbers can ever occur in such a sequence of powers; that is, the integers $O(\theta)$ for which $w_1, \ldots w_{r+s}$ are all zero must be roots of unity (cf. \Go{\Here-46}{43.}). Conversely, it is clear that if an equation $(O(\theta))^m = 1$ with a positive rational integer exponent $m$ holds for a number $O(\theta)$, then $O(\theta_1), \ldots O(\theta_{r+s})$ all satisfy this equation, so the functions $w_1, \ldots w_{r+s}$ for $O(\theta)$ are always all zero.

Now suppose we have found the finite number of systems $\varphi_1, \ldots \varphi_{r+s-1}$ in the region \FR{44-8}{(8)} that correspond to units of the order. Set aside the system $0, \ldots 0$ among them, and divide the remaining systems into $r + s - 1$ groups, assigning to the $h$\textsuperscript{th} group in each case the systems in which $\varphi_h$ is the last nonzero value among $\varphi_1, \ldots \varphi_{r+s-1}$. In particular, the system given by $Q_h(\theta)$ must always be placed in the $h$\textsuperscript{th} group, so each group does indeed contain at least one system. Now choose in the $h$\textsuperscript{th} group a system in which $\varphi_h$ is as small as possible; let $\Phi_h$ be the value of $\varphi_h$ that occurs, and let $P_h(\theta)$ be any unit in the order that gives the system $\varphi_1, \ldots \varphi_{r+s-1}$ in question. Then there is no system $\varphi_1, \ldots \varphi_{r+s-1}$, except the system $0, \ldots 0$, that satisfies
\FA{44-9}\[0 \leq \varphi_{r+s-1} < \Phi_{r+s-1}, \ldots 0 \leq \varphi_1 < \Phi_1 \tag{9}\]
and belongs to units in the order.

Now given any unit $Q(\theta)$ of the order, consider the representation \FR{44-7}{(7)} of its functions $w_1, \ldots w_{r+s}$. We can then determine in succession rational \Pg{144}integers $m_{r+s-1}, \ldots m_1$, and plainly in only one way, so that in the representation corresponding to \FR{44-7}{(7)} for the quantities
\[\begin{gathered} w_k^{(0)} = \log \operatorname{abs} Q(\theta_k) - m_{r+s-1} \log \operatorname{abs} P_{r+s-1}(\theta_k) - \cdots - m_1 \log \operatorname{abs} P_1(\theta_k) \\ (k = 1, \ldots r + s)\end{gathered}\]
the values $\varphi_{r+s-1}, \ldots \varphi_1$ that occur satisfy conditions \FR{44-9}{(9)}. But the quantities just written are the functions $w_1, \ldots w_{r+s}$ for
\[\frac{Q(\theta)}{(P_{r+s-1}(\theta))^{m_{r+s-1}} \ldots (P_1(\theta))^{m_1}},\]
which is also a unit in the order. Hence the system of quantities $w_1^{(0)}, \ldots w_{r+1}^{(0)}$ can only be $0, \ldots 0$, and by what we showed above, this last unit is then a root of unity. This brings us to the following theorem\footnote{Dirichlet, Monatsberichte der Berliner Akademie 1846 (also Werke, vol. I, p. 642). Cf. Dedekind's development of this theorem, Suppl. XI to Dirichlet's Vorlesungen über Zahlentheorie. --- Kronecker also tried to simplify the theory of complex units in two papers, Comptes rendus of the Paris Academy, 1883, I, and 1884, I.}:

{\itshape If $\theta$ satisfies an algebraic equation with rational coefficients of degree $n > 1$ with $r$ real and $2s$ imaginary roots, and no equation with rational coefficients of lower degree, then, when $r + s - 1 > 0$, we can always find in any order in the genus domain characterized by $\theta$ a set of $r + s - 1$ units $P_1(\theta), \ldots P_{r+s-1}(\theta)$ such that every unit of the order is represented, and each in only one way, by
\[O(\theta) (P_1(\theta))^{m_1} \ldots (P_{r+s-1}(\theta))^{m_{r+s-1}}\]
as $O(\theta)$ runs through all the roots of unity in the order and each of the exponents $m_1, \ldots m_{r+s-1}$ runs through all possible rational integers. But if $r + s - 1 = 0$, that is, $n = 2$, $s = 1$, there are no units in the genus domain of $\theta$ other than roots of unity.\par}

For example, we have $r + s - 1 = 1$ if $n = 2$, $r = 2$, $s = 0$ or $n = 3$, $r = 1$, $s = 1$ or $n = 4$, $r = 0$, $s = 2$. In the first two cases, where \Pg{145}$r > 0$, the only roots of unity $O(\theta)$ are certainly $\pm 1$; in the third case there may also be third, fourth, fifth, and eighth roots of unity. In these three cases we can always find a unit $P(\theta)$ such that all units of the order under consideration are given in the form $O(\theta)\,(P(\theta))^m$ for all rational integers $m$. The absolute value of a unit represented in this form is then $(\operatorname{abs} P(\theta))^m$, so that of all these units, the units $O(\theta)P(\theta)$ and $O(\theta)\frac{1}{P(\theta)}$ have the greatest absolute value $< 1$ and the smallest absolute value $> 1$, respectively. And it is easy to see that each of these last units, among which $P(\theta)$ itself occurs, can take the place of $P(\theta)$ here. --- The cases in question occur, for example, when $\theta$ is defined by $\theta^2 = D$, $\theta^3 = \pm D$, $\theta^4 = -D$, with $D$ any positive rational integer, provided that in the first case it is not the square, and in the second not the cube, of a rational number. Finding the units of the order with basis $1, \theta, \ldots \theta^{n-1}$ under these circumstances comes down to solving the Diophantine equations
\[\begin{gathered} x^2 - Dy^2 = \pm 1,\; x^3 + Dy^3 + D^2z^3 - 3Dxyz = \pm 1, \\ \left.\begin{aligned} (x^2 - Dz^2 + 2Dyt)^2 \\ + D(2xz - y^2 + Dt^2)^2 \end{aligned}\right\} = 1.\end{gathered}\]

\AtKey{\Here-sub-44-III}III. Let $B(\theta)$ again denote the linear form \FR{44-1}{(1)} in $x_1, \ldots x_n$, and pick out any nonzero number $Z(\theta)$ in the order determined by $B(\theta)$. The body in $x_1, \ldots x_n$ defined by
\FA{44-10}\[\operatorname{abs} B(\theta_1) \leq \operatorname{abs} Z(\theta_1), \ldots \operatorname{abs} B(\theta_{r+s}) \leq \operatorname{abs} Z(\theta_{r+s}) \tag{10}\]
then always contains only a finite number of lattice points, that is, of systems of integers $x_1, \ldots x_n$. If there are lattice points in the \emph{interior} of this body besides the origin, let $Z'(\theta)$ be the value of $B(\theta)$ at any one of them. The body derived from $Z'(\theta)$ just as \FR{44-10}{(10)} derives a body from $Z(\theta)$ then certainly contains fewer systems of integers $x_1, \ldots x_n$ than the first body. We see at once how, starting from the number $Z(\theta)$, we can reach in a finite number of operations at least one nonzero integer $M(\theta)$ in the order such that no nonzero number $B(\theta)$ of the order any longer satisfies the conditions
\[\operatorname{abs} B(\theta_1) < \operatorname{abs} M(\theta_1), \ldots \operatorname{abs} B(\theta_{r+s}) < \operatorname{abs} M(\theta_{r+s}).\]
\Pg{146}Let numbers $M(\theta)$ of this nature be called the \emph{lowest} numbers of the order. By the theorem at \FR{44-3}{(3)}, for each of these numbers the function $f_{r+s} = \log \operatorname{abs} \operatorname{Nm} M(\theta)$ is always $< nF$.

If $M(\theta)$ is a lowest number of the order and $Q(\theta)$ a unit of the order, then $Q(\theta)M(\theta)$ is always a lowest number of the order as well.

For if there were a nonzero number $B(\theta)$ of the order whose functions $w_1, \ldots w_{r+s}$ were all smaller than for $Q(\theta)M(\theta)$, then $\frac{B(\theta)}{Q(\theta)}$ would also be a nonzero number of the order, and its functions would all be smaller than those of $M(\theta)$. With the units $P_1(\theta), \ldots P_{r+s-1}(\theta)$ chosen as above, for $P_h(\theta)$ the forms $f_{h+1}, \ldots f_{r+s}$ are always zero and $f_h$ has a value $F_h = \varepsilon_{hh}\Phi_h > 0$. So for a given nonzero number $M(\theta)$ we can always choose rational integers $m_{r+s-1}, \ldots m_1$ in one and only one way so that the functions $f_{r+s-1}, \ldots f_1$ for the number
\[\frac{M(\theta)}{(P_{r+s-1}(\theta))^{m_{r+s-1}} \ldots (P_1(\theta))^{m_1}}\]
satisfy the conditions
\[0 \leq f_{r+s-1} < F_{r+s-1}, \ldots 0 \leq f_1 < F_1\Sic{38}.\]
Finding all the lowest numbers thus comes down to finding those that satisfy these conditions. Now a lowest number must satisfy in addition the condition $0 \leq f_{r+s} < nF$, and $w_1, \ldots w_{r+s}$ can conversely be expressed in terms of $f_1, \ldots f_{r+s}$. So we get upper bounds for all the absolute values $\operatorname{abs} M(\theta_1), \ldots \operatorname{abs} M(\theta_{r+s})$ of these particular lowest numbers $M(\theta)$, and hence there are only a finite number of them at all, and they are easy to find.

This is how we can list all possible lowest numbers once we know the units of the order. But conversely, it is just the study of the lowest numbers that we will use as the basis for finding the units in practice. I will go no further into that here. In the next section I will content myself with showing that this is indeed how Lagrange's method for solving what is called Pell's equation proceeds, the equation giving the units in the case $r = 2$, $s = 0$; and I \Pg{147}add that in particular the other two cases in which $r + s - 1$ has the value 1 admit a very similar treatment.

\setcounter{footnote}{0}\PaperStart{48}{45. Arithmetic theory of a pair of lines; theory of continued fractions and of real quadratic irrational numbers}
\SecTitle{45.}{Arithmetic theory of a pair of lines; theory of continued fractions and of real quadratic irrational numbers.}

In this section we will use the terms customary in the geometry of the plane, the case $n = 2$.

\AtKey{\Here-sub-45-I}I. (\emph{Statement of the problem.}) Let $x$, $y$ be parallel coordinates in the plane, $\mathfrak{o}$ their origin, and $\xi = 0$, $\eta = 0$ the equations of two \emph{distinct} straight lines through $\mathfrak{o}$. Let
\[\xi = \alpha x + \beta y, \quad \eta = \gamma x + \delta y\]
and, for simplicity, assume $\alpha\delta - \beta\gamma = 1$.

Let $\lambda$ and $\mu$ denote positive parameters. Let a parallelogram
\[-\lambda \leq \xi \leq \lambda, \quad -\mu \leq \eta \leq \mu\]
be called briefly a $\{\lambda, \mu\}$, let the points in it for which $\xi = \lambda$ or $\xi = -\lambda$ be called its $\xi$-sides, and let the points for which $\eta = \mu$ or $\eta = -\mu$ be called the $\eta$-sides of $\{\lambda, \mu\}$. If $\lambda \leq \lambda_1$, $\mu \leq \mu_1$, then $\{\lambda, \mu\}$ is always contained in $\{\lambda_1, \mu_1\}$.

Points with integral coordinates $x$, $y$ are again to be called lattice points, and by a \emph{pair} of lattice points we will mean any two lattice points distinct from $\mathfrak{o}$ and symmetric to each other with respect to $\mathfrak{o}$.

\emph{A $\{\lambda, \mu\}$ always contains only a finite number of lattice points}. It always contains the origin, at its center, and so certainly contains other lattice points only in pairs.

A $\{\lambda, \mu\}$ that contains no pairs of lattice points in its \emph{interior} (none for which $\operatorname{abs} \xi < \lambda$, $\operatorname{abs} \eta < \mu$) is called a \emph{free} $\{\lambda, \mu\}$. We will study those free $\{\lambda, \mu\}$ that lose this character (of containing no lattice point in the interior except the origin) if $\lambda$ is increased by however little, and likewise if $\mu$ is increased by however little, and that may therefore be called simply \emph{extreme} (free) $\{\lambda, \mu\}$. Although we still have to show that at least one extreme $\{\lambda, \mu\}$ exists, it is already clear that:

An \emph{extreme} $\{\lambda, \mu\}$ means a $\{\lambda, \mu\}$ that contains no pairs of lattice points in its interior, but at least one pair on the $\xi$-sides away from the vertices and at least one pair on the $\eta$-sides away from the vertices.

\Pg{148}In particular, then, an extreme $\{\lambda, \mu\}$ can never contain another extreme $\{\lambda, \mu\}$. So given two distinct extreme $\{\lambda, \mu\}$, neither $\lambda$ nor $\mu$ can be the same in both, nor can both $\lambda$ and $\mu$ be smaller in the one than in the other. Instead we see that:

\FA{45-A}(A) Of two distinct extreme $\{\lambda, \mu\}$, one must always have a greater value of $\lambda$ and the other a greater value of $\mu$.

In what follows there will be complete symmetry with respect to $\xi$ and $\eta$ almost throughout; for brevity, however, we will not repeat every property we state with $\xi$ and $\eta$ and their associated notation interchanged.

\AtKey{\Here-sub-45-II}II. (\emph{Foundations of the investigation.}) The line $\xi = 0$ passes through lattice points other than $\mathfrak{o}$ only when $\alpha$ and $\beta$ are in a rational ratio. In that case let $m$ be the positive factor for which $m\alpha$, $m\beta$ are integers with no common divisor. The lattice point $x = -m\beta$, $y = m\alpha$ marks the pair on $\xi = 0$ for which $\operatorname{abs} \eta$ is smallest, and this value is plainly equal to
\[m(\alpha\delta - \beta\gamma) = m.\]
Thus a $\{\lambda, \mu\}$ can certainly be free only if $\mu \leq m$. If $\alpha$ and $\beta$ are not in a rational ratio, set $m = \infty$.

If $\gamma$ and $\delta$ are in a rational ratio, let $l$ be the positive factor for which $l\gamma$, $l\delta$ are integers with no common divisor; otherwise let $l = \infty$. If $l$ and $m$ are both finite, $m\alpha$, $m\beta$, $l\gamma$, $l\delta$ are all integers, so $lm(\alpha\delta - \beta\gamma) = lm$ is then an integer too. Thus in all cases $lm \geq 1$\Sic{39}.

\FA{45-B}{\itshape (B) In a free $\{\lambda, \mu\}$ we always have $\lambda \leq l$, $\mu \leq m$.\par}

A $\{\lambda, \mu\}$ has area $4\lambda\mu$ in $x$, $y$. The results of \Go{\Here-40}{37.} now form the basis for the investigation that follows, and the most important of them can be stated as follows:

\FA{45-C}{\itshape (C) For a free $\{\lambda, \mu\}$ we always have $\lambda\mu \leq 1$.\par}

In \Go{\Here-40}{37.} we asked further when, in particular, $\lambda\mu = 1$ holds for a free $\{\lambda, \mu\}$. It turned out that $\left\{l, \frac{1}{l}\right\}$ and $\left\{\frac{1}{m}, m\right\}$ --- for finite $l$ and finite $m$, respectively; only under these tacit assumptions will we speak of these parallelograms --- are free $\{\lambda, \mu\}$, and that for any other free $\{\lambda, \mu\}$ we always have $\lambda\mu < 1$. --- By \FR{45-B}{(B)} and the existence \Pg{149}of these two \Example{26}free parallelograms, in every extreme $\{\lambda, \mu\}$ we will also have $\lambda \geq \frac{1}{m}$, $\mu \geq \frac{1}{l}$.

If $lm = 1$, then $\left\{l, \frac{1}{l}\right\}$ and $\left\{\frac{1}{m}, m\right\}$ are a \emph{single} parallelogram. It then contains two pairs of lattice points at the midpoints of the sides and two pairs at the vertices, hence \emph{four} pairs in all, and by \FR{45-A}{(A)} and \FR{45-B}{(B)} it is then the only extreme $\{\lambda, \mu\}$ that exists.

If $l$ is finite and $lm > 1$, then by the arguments in \Go{\Here-40}{37.}, $\left\{l, \frac{1}{l}\right\}$ contains a pair of lattice points at the midpoints of the $\xi$-sides, hence three lattice points in all on the line $\eta = 0$ (for $\xi = -l, 0, l$), then two lattice points on the side $\eta = \frac{1}{l}$, one for a value $\xi = -l^*$ that is $> -l$ and $< 0$ and the other for $\xi = l - l^*$, and finally the lattice points symmetric to these with respect to $\mathfrak{o}$. In all there are, besides $\mathfrak{o}$, \emph{three} pairs, none of their points at a vertex. By the character just described, $\left\{l, \frac{1}{l}\right\}$ is always an extreme $\{\lambda, \mu\}$. --- The corresponding statements hold for $\left\{\frac{1}{m}, m\right\}$.\Sic{40}

Finally, by \Go{\Here-40}{37.}, a free $\{\lambda, \mu\}$ in which $\lambda\mu < 1$ never contains more than two pairs of lattice points. It follows that every extreme $\{\lambda, \mu\}$ for which $\lambda < l$, $\mu < m$ and for which we must thus have $\lambda\mu < 1$ contains exactly \emph{two} pairs of lattice points, one lattice point on each side and never at a vertex or at the midpoint of a side. If we now divide such a $\{\lambda, \mu\}$ into four quadrants by the lines $\xi = 0$ and $\eta = 0$, none of these four lattice points lies on the boundary between two of the quadrants, and \emph{it can} also \emph{never happen that two of the four lattice points fall in the same quadrant}, and thus give the same signs for both $\xi$ and $\eta$. For if $x = p$, $y = q$; $x = r$, $y = s$ were two of the points in the same quadrant, then $x = r - p$, $y = s - q$ would be a lattice point in the \emph{interior} of $\{\lambda, \mu\}$ and yet be distinct from $\mathfrak{o}$.

\AtKey{\Here-sub-45-III}III. (\emph{The existence of at least one extreme} $\{\lambda, \mu\}$) Let $\mu$ be any positive value $< m$, and suppose a $\{\lambda, \mu\}$ with this value $\mu$ contains, \emph{apart from the $\xi$-sides}, some lattice points besides $\mathfrak{o}$, thus with absolute values $\operatorname{abs} \xi$ that are $< \lambda$, as is certainly always the case by \Go{\Here-sub-45-II}{II}. for a value $\lambda \geq \frac{1}{\mu}$. The lattice points in question are always finite \Pg{150}in number and, since $\mu < m$, they all satisfy $\operatorname{abs} \xi > 0$. Let $\lambda'$ be the smallest value of $\operatorname{abs} \xi$ occurring among them. Then $\{\lambda', \mu\}$ is contained in $\{\lambda, \mu\}$ and has at least one pair of lattice points on its $\xi$-sides but no pair away from them, and is thus a particular \emph{free} parallelogram. Let this derivation of $\{\lambda', \mu\}$ from $\{\lambda, \mu\}$ be called \emph{\Example{38}lowering} the $\xi$-sides.

If a \emph{free} $\{\lambda, \mu\}$ contains \emph{no} pair of lattice points for which $\operatorname{abs} \xi < \lambda$, then by \Go{\Here-sub-45-II}{II}. we certainly have $\mu < \frac{1}{\lambda}$, so $\{\lambda, \mu\}$ is contained in $\left\{\lambda, \frac{1}{\lambda}\right\}$. But by \Go{\Here-sub-45-II}{II}. this last parallelogram certainly contains lattice points distinct from $\mathfrak{o}$ away from its $\xi$-sides as well. For all these lattice points in it we must then have $\operatorname{abs} \eta > \mu$; let $\mu_1$ be the smallest value of $\operatorname{abs} \eta$ found among them. Then $\{\lambda, \mu\}$ is contained in $\{\lambda, \mu_1\}$, and this last parallelogram is still free, but has lattice points on its $\eta$-sides away from the vertices. Let this passage from $\{\lambda, \mu\}$ to $\{\lambda, \mu_1\}$ be called \emph{raising} the $\eta$-sides.

Let the operations of lowering the $\eta$-sides and raising the $\xi$-sides be defined in the corresponding way.

If $\lambda$ is now any positive value $< l$, we can lower the $\eta$-sides of $\left\{\lambda, \frac{1}{\lambda}\right\}$; let the result be $\{\lambda, \mu\}$. This is then a free parallelogram and, besides $\mathfrak{o}$, contains lattice points on the $\eta$-sides. If it contains these lattice points \emph{only} at vertices, raising the $\eta$-sides of $\{\lambda, \mu\}$ gives a $\{\lambda, \mu_1\}$ that is plainly extreme. But if $\{\lambda, \mu\}$ also contains lattice points for which $\operatorname{abs} \xi < \lambda$, $\operatorname{abs} \eta = \mu$, then no $\{\lambda_0, \mu_0\}$ for which $\lambda_0 \geq \lambda$, $\mu_0 > \mu$ can be a free parallelogram. Raising the $\xi$-sides of $\{\lambda, \mu\}$ then gives a $\{\lambda_1, \mu\}$ that is extreme, and by what we have just noted there can be no extreme $\{\lambda_0, \mu_0\}$ for which $\lambda_1 > \lambda_0 \geq \lambda$, since for such a parallelogram \FR{45-A}{(A)} would require $\mu_0 > \mu$. If we also take account of the parallelogram $\left\{l, \frac{1}{l}\right\}$, we have now proved:

\FA{45-D}{\itshape (D) If $\lambda$ is any positive value $\leq l$, there is always a definite extreme $\{\lambda_1, \mu_1\}$ whose first parameter satisfies $\lambda_1 \geq \lambda$ and is as small as possible.\par}

If $lm > 1$, we can take $\lambda$ to be at once $> \frac{1}{m}$ and $\leq l$, and so there \Pg{151}is at least one more \Example{10}extreme parallelogram, distinct from $\left\{\frac{1}{m}, m\right\}$.

\AtKey{\Here-sub-45-IV}IV. (\emph{The \Example{44}chain of extreme parallelograms.}) Assume $lm > 1$. If $\{\lambda, \mu\}$ is then an \emph{extreme} parallelogram in which $\lambda > \frac{1}{m}$ (and hence $\mu < m$ by \FR{45-A}{(A)}), lowering its $\xi$-sides gives a $\{\lambda', \mu\}$ that contains lattice points besides $\mathfrak{o}$ only at vertices. Then any $\{\lambda^0, \mu_0\}$ in which $\lambda^0 > \lambda'$, $\mu_0 > \mu$ is certainly not a free parallelogram. Raising the $\eta$-sides of $\{\lambda', \mu\}$ then gives a $\{\lambda', \mu_1\}$ that is again extreme, and there is no extreme $\{\lambda^0, \mu_0\}$ in which $\lambda > \lambda^0 > \lambda'$ (or $\mu < \mu_0 < \mu_1$). For if we then had $\mu_0 \leq \mu$ (or, under the other assumption, $\lambda^0 \leq \lambda'$), $\{\lambda^0, \mu_0\}$ would be contained in $\{\lambda, \mu\}$ (or else in $\{\lambda', \mu_1\}$), contrary to \FR{45-A}{(A)}; and otherwise $\{\lambda^0, \mu_0\}$ would not even be a free parallelogram. This proves:

\FA{45-E}{\itshape (E) For every extreme $\{\lambda, \mu\}$ in which $\lambda > \frac{1}{m}$ there is a definite other extreme $\{\lambda', \mu_1\}$ whose first parameter satisfies $\lambda' < \lambda$ and is as large as possible.\par}

Thus if $l$ is finite, and if $l'$ denotes the smaller of the quantities $l^*$, $l - l^*$ mentioned in \Go{\Here-sub-45-II}{II}., then for $\{\lambda, \mu\} = \left\{l, \frac{1}{l}\right\}$ we will have $\lambda' = l'$, and hence in any event $l' \geq \frac{1}{m}$. Now either $l^* = l - l^* = \frac{1}{2} l = l'$; in this case $\left\{l', \frac{1}{l}\right\}$ contains lattice points at all four vertices, and by the remarks in \Go{\Here-sub-45-II}{II}. raising its $\eta$-sides can only give $\left\{\frac{1}{m}, m\right\}$, so then $l' = \frac{1}{m}$, $lm = 2$. Or $l' < \frac{1}{2} l$, and then all the more certainly $lm > 2$. --- Since raising the $\xi$-sides of a free $\{\lambda, \mu\}$ that contains lattice points at vertices and only at vertices always gives an extreme parallelogram, it is clear from these facts that such a free $\{\lambda, \mu\}$, when $lm > 2$, can contain lattice points at only \emph{two} vertices, while if $lm = 2$ the parallelogram $\left\{\frac{1}{2} l, \frac{1}{2} m\right\}$ is the only one with lattice points at vertices, and has them at all \emph{four} vertices.

\FA{45-F}{\itshape (F) If $w$ and $W$ are any two positive values and $w \leq W$, there can be only a finite number of extreme $\{\lambda, \mu\}$ for which $w \leq \lambda \leq W$.\par}

\Pg{152}For since for an extreme $\{\lambda, \mu\}$ we always have $\mu \leq \frac{1}{\lambda}$, the parallelograms in question must all be contained in $\left\{W, \frac{1}{w}\right\}$. Thus the parameter $\lambda$ for them can take only values of $\operatorname{abs} \xi$ for pairs of lattice points in this last parallelogram; but it contains only a finite number of lattice points.

From these theorems it is now clear that we can arrange all existing extreme $\{\lambda, \mu\}$ in a definite order of decreasing $\lambda$ (increasing $\mu$), and that any two given extreme $\{\lambda, \mu\}$ in this sequence, which we will call the \emph{chain} of extreme $\{\lambda, \mu\}$, are always either neighbors or separated by only a \emph{finite} number of members. This chain has a definite first member in $\left\{l, \frac{1}{l}\right\}$ if $l$ is finite and a definite last member in $\left\{\frac{1}{m}, m\right\}$ if $m$ is finite. It has no first member if $l = \infty$, no last member if $m = \infty$, and if $l = \infty$, $m = \infty$, it is unbounded at both ends. Of two neighboring parallelograms in the chain, let the one with greater $\lambda$ be called the preceding one and the one with smaller $\lambda$ the following one.

\AtKey{\Here-sub-45-V}V. (\emph{Analytic character of the members of the chain and of the chain itself.}) The cases $lm = 1$ and $lm = 2$ have already been dealt with in all essentials in the preceding remarks, and from now on we assume $lm > 2$.

If $l$ is finite, there is in $\left\{l, \frac{1}{l}\right\}$ a definite lattice point $x = p$, $y = q$ at the midpoint of the side $\xi = l$, and on the side $\eta = \frac{1}{l}$ a definite lattice point $x = r$, $y = s$ for which $\operatorname{abs} \xi = l' > 0$ and $< \frac{1}{2} l$. By the substitution $x = pX + rY$, $y = qX + sY$ --- we will also say for short “by $\begin{pmatrix} p, & r \\ q, & s \end{pmatrix}$” --- we then get
\[\xi = lX + \iota l' Y, \; \eta = \frac{1}{l} Y \quad \left(\iota = \pm 1, \; 0 < l' < \frac{1}{2} l\right)\]
and plainly find $ps - qr = 1$.

Likewise, if $m$ is finite, we read off from $\left\{\frac{1}{m}, m\right\}$ a definite integral substitution $\begin{pmatrix} p, & r \\ q, & s \end{pmatrix}$ with determinant 1 that \Pg{153}gives
\[\xi = \frac{1}{m} X, \quad \eta = -\iota m' X + m Y \qquad \left(\iota = \pm 1,\ 0 < m' < \frac{1}{2} m\right).\]

An extreme $\{\lambda, \mu\}$ that is neither the first nor the last member of the chain contains a definite lattice point $x = p$, $y = q$ on the side $\xi = \lambda$ and a definite lattice point $x = r$, $y = s$ on the side $\eta = \mu$. Since these points are not at the midpoints of the sides, $\eta$ is nonzero for the first and $\xi$ for the second. Set $\xi = \iota\lambda'$ ($\iota = \pm 1$, $\lambda' > 0$) for the second. Then for the first we must have $\eta = -\iota\mu'$ ($\mu' > 0$), since $p$, $q$ and $\iota r$, $\iota s$ do not lie in the same one of the four quadrants of $\{\lambda, \mu\}$ formed by the lines $\xi = 0$, $\eta = 0$. Since the points do not lie at vertices either, we have $\lambda' < \lambda$, $\mu' < \mu$. Now we find
\[\begin{vmatrix} \alpha, & \beta \\ \gamma, & \delta \end{vmatrix} \begin{vmatrix} p, & r \\ q, & s \end{vmatrix} = \begin{vmatrix} \lambda, & \iota\lambda' \\ -\iota\mu', & \mu \end{vmatrix},\ ps - qr = \lambda\mu + \lambda'\mu'.\]
Thus, first, $ps - qr$ is positive. Next, from $\lambda'\mu' < \lambda\mu$ and $\lambda\mu < 1$ (cf. \Go{\Here-sub-45-II}{II}) it follows that
\[ps - qr < 2\lambda\mu < 2\]
and since $ps - qr$ is a positive integer, this gives $ps - qr = 1$ and, in passing, $\lambda\mu > \frac{1}{2}$. In this way one integral substitution with determinant 1 is assigned, in a definite way, to each extreme parallelogram. We now have the important theorem:

\FA{45-G}{\itshape (G) If by an integral substitution $\begin{pmatrix} p, & r \\ q, & s \end{pmatrix}$ with determinant 1 the forms $\xi$, $\eta$ take the expressions
\[\xi = \lambda X + \iota\lambda' Y, \quad \eta = -\iota\mu' X + \mu Y\]
in which $\iota = \pm 1$, $\lambda > 0$, and either $\mu' = 0$, $0 < \frac{\lambda'}{\lambda} < \frac{1}{2}$ or $0 < \frac{\lambda'}{\lambda} < 1$, $0 < \frac{\mu'}{\mu} < 1$ or $\lambda' = 0$, $0 < \frac{\mu'}{\mu} < \frac{1}{2}$, then \textup{first, by $1 = \lambda\mu \left(1 + \frac{\lambda'\mu'}{\lambda\mu}\right)$, we also have $\mu > 0$, and then} $\{\lambda, \mu\}$ is always an extreme parallelogram and $\begin{pmatrix} p, & r \\ q, & s \end{pmatrix}$ its associated substitution.\par}

We see at once that $x = p$, $y = q$ and $x = r$, $y = s$ lie on the sides of this $\{\lambda, \mu\}$, and how they lie there. It remains only to show that no lattice point other than $\mathfrak{o}$ falls in the \emph{interior} of this $\{\lambda, \mu\}$. Now under the assumed substitution \Pg{154}the systems of integers $x$, $y$ distinct from 0, 0 correspond to like systems $X$, $Y$, and for the latter we can never have simultaneously
\[\operatorname{abs}(\lambda X + \iota\lambda' Y) < \lambda, \quad \operatorname{abs}(-\iota\mu' X + \mu Y) < \mu.\]
If $\mu' = 0$ or $\lambda' = 0$ or $X = 0$ or $Y = 0$, this follows simply from the fact that a nonzero integer always has an absolute value $\geq 1$; and if all these quantities are nonzero, it follows by taking into account as well that then either $\frac{\iota\lambda' Y}{\lambda X}$ or $\frac{-\iota\mu' X}{\mu Y}$ is positive.

Taken by themselves, the pairs of numbers $r$, $s$ that occur in these substitutions are completely characterized by the following properties: first, $\eta > 0$ for them, and second, for such a pair $r$, $s$ there is never a pair of numbers $x$, $y$, distinct from 0, 0, from $r$, $s$, and from $-r$, $-s$, for which both $\operatorname{abs} \xi$ and $\operatorname{abs} \eta$ are no greater than for $r$, $s$. For if any two numbers $r$, $s$ have these properties, and if $\xi = 0$ for them, then, since the second property ensures that $r$, $s$ have no common divisor, these are plainly the values $r$, $s$ from the last substitution of the chain. Otherwise let $\xi = \iota\lambda'$ ($\iota = \pm 1$, $\lambda' > 0$) and $\eta = \mu$ for these numbers. The second property then means that $\{\lambda', \mu\}$ contains lattice points besides $\mathfrak{o}$ only at the vertices $r$, $s$ and $-r$, $-s$; raising the $\xi$-sides then gives an extreme $\{\lambda, \mu\}$ into whose substitution $r$, $s$ enter as the second column.

Applying the theorems of \Go{\Here-sub-45-II}{II}. to parallelograms whose \emph{diagonals} are the lines $\xi = 0$ and $\eta = 0$ leads, by the arguments indicated in \Go{\Here-sub-38-II}{38. II.}, to the conclusion that we can always find integers $r$, $s$ with no common divisor for which $\eta > 0$, $\operatorname{abs} \xi\eta \leq \frac{1}{2}$ (and do so with $\operatorname{abs} \xi$ below any given positive quantity). A pair of numbers $r$, $s$ of this kind always has the character just discussed. This is evident if $\xi = 0$ for these numbers $x = r$, $y = s$. Otherwise let $\xi = \iota\lambda'$ ($\iota = \pm 1$, $\lambda' > 0$), $\eta = \mu$ for them. Then, by the assumption $lm > 2$, $\{\lambda', \mu\}$ cannot, besides $\mathfrak{o}$ and its two vertices $r$, $s$ and $-r$, $-s$, have further lattice points \emph{only} at its two other vertices. And if $\{\lambda', \mu\}$\Sic{41} contained a pair of lattice points $p$, $q$; $-p$, $-q$ anywhere else, this would certainly not be on the diagonal through $r$, $s$ and $-r$, $-s$, since $r$, $s$ are assumed to have no common divisor. \Pg{155}The area $\pm 2(ps - qr)$ of the parallelogram with vertices $r$, $s$; $-r$, $-s$; $p$, $q$; $-p$, $-q$ would therefore be nonzero, hence at least $= 2$. On the other hand, this area would be less than the area of $\{\lambda', \mu\}$, hence $< 4\lambda'\mu$, whereas we are to have $4\lambda'\mu \leq 2$. ---

Now let $\begin{pmatrix} p, & r \\ q, & s \end{pmatrix}$, $\begin{pmatrix} p', & r' \\ q', & s' \end{pmatrix}$ be the substitutions for any two \emph{successive} members of the chain, and let the first give
\[\xi = \lambda X + \iota\lambda' Y, \quad \eta = -\iota\mu' X + \mu Y.\]
Since $\{\lambda, \mu\}$ is not the last member of the chain, we certainly have $\lambda' > 0$. The next parallelogram after $\{\lambda, \mu\}$ in the chain is a $\{\lambda', \mu_1\}$, with the point $p'$, $q'$ the same as $r$, $s$ or $-r$, $-s$. Since we must have $\xi > 0$ for $p'$, $q'$, it follows that $p' = \iota r$, $q' = \iota s$, and the second substitution therefore gives for $\xi$, $\eta$ the expressions
\[\xi = \lambda' X' - \iota\lambda'' Y', \quad \eta = \iota\mu X' + \mu_1 Y'.\]
Thus, first, the sign $\iota$ read off from the quantities $\iota\lambda'$ and $-\iota\mu'$ changes from one member of the chain to the next to its opposite. The transformation of the first expressions written down for $\xi$, $\eta$ into these other ones is now effected by
\[\begin{aligned}{}&\begin{pmatrix} \lambda, & \iota\lambda' \\ -\iota\mu', & \mu \end{pmatrix}^{-1} \begin{pmatrix} \lambda', & -\iota\lambda'' \\ \iota\mu, & \mu_1 \end{pmatrix} = \begin{pmatrix} p, & r \\ q, & s \end{pmatrix}^{-1} \begin{pmatrix} p', & r' \\ q', & s' \end{pmatrix} \\ &= \begin{pmatrix} s, & -r \\ -q, & p \end{pmatrix} \begin{pmatrix} \iota r, & r' \\ \iota s, & s' \end{pmatrix} = \begin{pmatrix} 0, & -\iota \\ \iota, & -qr' + ps' \end{pmatrix}.\end{aligned}\]
Set the integer $-qr' + ps' = g'$. From
\[\begin{pmatrix} \lambda', & -\iota\lambda'' \\ \iota\mu, & \mu_1 \end{pmatrix} = \begin{pmatrix} \lambda, & \iota\lambda' \\ -\iota\mu', & \mu \end{pmatrix} \begin{pmatrix} 0, & -\iota \\ \iota, & g' \end{pmatrix}\]
it then follows that $\lambda'' = \lambda - \lambda' g'$, $\mu_1 = \mu' + \mu g'$, and the condition $0 \leq \lambda'' < \lambda'$ shows that $g'$ is completely determined as the \emph{greatest integer contained in $\frac{\lambda}{\lambda'}$}. Note also the relation
\FA{45-H}\[\frac{\lambda'}{\lambda} = \frac{1}{g' + \frac{\lambda''}{\lambda'}}. \tag{H}\]
If $\{\lambda, \mu\}$ was the first member of the chain, then by $\lambda' < \frac{1}{2}\lambda$, and if $\{\lambda', \mu_1\}$ is the last member of the chain, then by $\lambda'' = 0$, $\lambda' < \lambda$, we must have $g' \geq 2$. Finally, if the whole chain consists only of $\{\lambda, \mu\}$ and $\{\lambda', \mu_1\}$, then from $\lambda'' = 0$, $\lambda' < \frac{1}{2}\lambda$ (in keeping with the assumption $lm > 2$) we get further $g' \geq 3$. The progress in the chain from \Pg{156}any member toward the $\xi$-\emph{end}, that is, toward the end of the chain where $\lambda$ decreases, thus depends on the equation $\xi = 0$ and on the substitution $\begin{pmatrix} p, & r \\ q, & s \end{pmatrix}$ belonging to that member; beyond that $\xi$, $\eta$ do not enter into it.

Note also that if $\xi$, $\eta$, or $\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}$, is transformed by $\begin{pmatrix} p, & r \\ q, & s \end{pmatrix}$ into $\begin{pmatrix} \lambda, & \iota\lambda' \\ -\iota\mu', & \mu \end{pmatrix}$, then $\begin{pmatrix} \alpha, & -\beta \\ -\gamma, & \delta \end{pmatrix}$ is taken by $\begin{pmatrix} p, & -r \\ -q, & s \end{pmatrix}$ into $\begin{pmatrix} \lambda, & -\iota\lambda' \\ \iota\mu', & \mu \end{pmatrix}$. So in the chain belonging to the forms $\xi^* = \alpha x - \beta y$, $\eta^* = -\gamma x + \delta y$, the progress is through exactly the same series of integers $g'$ as in the chain for $\xi$, $\eta$, but with the opposite values of $\iota$.

\AtKey{\Here-sub-45-VI}\RunIn{VI. (The main theorem on chains.)} If the chain for $\xi$, $\eta$ has a definite \emph{last} member, then the numbers $r$, $s$ from the last substitution give $\xi = \iota\lambda' = 0$, so the line $\xi = 0$ is completely determined by the $\xi$-end of the chain. Now let this chain extend \emph{without bound} toward the $\xi$-end, so that $\alpha$ and $\beta$ are not in a rational ratio. Then the following theorem holds (it will later allow us to simplify in no small measure the way the theory of continued fractions has been presented up to now):

(J) \emph{If $\zeta = 0$ is the equation of any straight line through the origin distinct from $\xi = 0$ and $\eta = 0$} --- let the determinant of $\xi$ and $\zeta$ again be 1 --- \emph{then in the chains for $\xi$, $\eta$ and for $\xi$, $\zeta$ we can always find two members with the same substitution.} Since the progress from these members toward the $\xi$-end in each chain depends only on the corresponding substitution and on $\xi$, from two such members onward the chains agree completely in their successive substitutions toward the $\xi$-end.

For we will have $\zeta = \eta + \sigma\xi$ with some nonzero constant $\sigma$. Let $\bar{\varrho}$ be any positive constant. The three lines $\eta = 0$, $\zeta = 0$, $\xi = \bar{\varrho}$ then determine a triangle with a vertex at $\mathfrak{o}$, and according as $\sigma > 0$ or $< 0$, we have either $\eta \leq 0$, $\zeta \geq 0$ in this triangle and $\eta \geq 0$, $\zeta \leq 0$ in the triangle symmetric to it with respect to $\mathfrak{o}$, or the reverse. Now these triangles certainly contain only a finite number of lattice points besides $\mathfrak{o}$. If any such points occur \Pg{157}in them at all, set $\varrho$ equal to the \emph{smallest} value of $\operatorname{abs} \xi$ occurring among them; otherwise set $\varrho = \bar{\varrho}$. Then at every lattice point distinct from $\mathfrak{o}$ for which $\operatorname{abs} \xi < \varrho$, both $\eta$ and $\zeta$ are necessarily nonzero and both have the \emph{same} sign.

Now in the chain of extreme $\{\lambda, \mu\}$ for $\xi$, $\eta$, the parameter $\lambda$ steadily decreases toward the $\xi$-end. As the chain goes on without bound, by theorem \FR{45-F}{(F)} the parameter sinks below any given positive quantity after only a finite number of members, whichever member we start from. So by \FR{45-F}{(F)} we can always easily find among the substitutions of this chain one, $\begin{pmatrix} p, & r \\ q, & s \end{pmatrix}$, that gives expressions
\[\xi = \lambda X + \iota\lambda' Y, \quad \eta = -\iota\mu' X + \mu Y\]
with $\lambda + \lambda' < \varrho$. If we now write the expression for $\zeta$ given by this substitution as
\[\zeta = -\iota\nu' X + \nu Y\]
then for $X = -\iota$, $Y = 0$; $X = \iota$, $Y = 1$ we have
\[\xi = -\iota\lambda, \; \eta = \mu', \; \zeta = \nu'; \quad \xi = \iota(\lambda + \lambda'), \; \eta = \mu - \mu', \; \zeta = \nu - \nu'.\]
Hence, since $\lambda < \varrho$, first $\mu'$ is nonzero, so $\{\lambda, \mu\}$ is certainly not the first member of the chain for $\xi$, $\eta$. Now since $\mu' > 0$ and $\mu - \mu' > 0$, it follows from $\lambda + \lambda' < \varrho$ that $\nu' > 0$ and $\nu - \nu' > 0$, and by theorem \FR{45-G}{(G)} this finally shows that $\begin{pmatrix} p, & r \\ q, & s \end{pmatrix}$ is also a substitution of the chain for $\xi$, $\zeta$.

By the assumption made here about $\xi$ ($m = \infty$), $\alpha$ is certainly nonzero. So, for example, unless $\eta$ is itself $= \frac{y}{\alpha}$, the case $\gamma = 0$, we can take $\zeta = \eta - \frac{\gamma}{\alpha}\xi = \frac{y}{\alpha}$. The last theorem, together with the inequality $\lambda'\nu < 1$ (cf. \Go{\Here-sub-45-II}{II}.), now shows that in the substitutions $\begin{pmatrix} p, & r \\ q, & s \end{pmatrix}$ of the chain for $\xi$, $\eta$, from a suitably chosen member onward toward the $\xi$-end, $\frac{s}{\alpha}$ is always $> 0$ and steadily increases. Furthermore, $\frac{s}{\alpha}(\alpha r + \beta s)$ is always $< 1$ in absolute value, so $\frac{r}{s} + \frac{\beta}{\alpha}$ is $< \frac{1}{s^2}$ in absolute value. Thus the course of the chain toward the $\xi$-end determines the ratio $\frac{\beta}{\alpha}$, and hence the line $\xi = 0$, with ever greater accuracy.

\Pg{158}If we start from expressions for $\xi$, $\eta$ of the kind belonging to a member of the chain itself, $\xi = \lambda X + \iota\lambda' Y$, $\eta = -\iota\mu' X + \mu Y$, then one substitution of the chain is simply $\begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix}$. The last result then shows that the integers $g'$, $g''$, $\ldots$ that govern the progress in the chain from that point toward the $\xi$-end completely determine the ratio $\frac{\lambda'}{\lambda}$. Now let $\Xi$, $\Eta$ be any other system of two forms with determinant $1$, and suppose the progress in the chain for $\Xi$, $\Eta$ from some member onward toward the $\Xi$-end is to be governed by exactly the same series of numbers $g'$, $g''$, $\ldots$ as governs the progress in the chain for $\xi$, $\eta$ from some member onward toward the $\xi$-end. Then there must be an integral substitution with determinant $1$ that takes $\Xi$ into an expression, say, $\tau(\lambda X \pm \iota\lambda' Y)$, while at the same time a second such substitution takes $\xi$ into $\lambda X + \iota\lambda' Y$. And from this it always follows that there is an integral substitution with determinant $\pm 1$ that transforms $\Xi = 0$ into $\xi = 0$. Conversely, if there is a substitution of the latter kind, then, if its determinant is $-1$, let $\Xi^*$, $-\Eta^*$ be the forms into which $\Xi$, $\Eta$ pass under $\begin{pmatrix} 1, & 0 \\ 0, & -1 \end{pmatrix}$. By composing further with $\begin{pmatrix} -1, & 0 \\ 0, & -1 \end{pmatrix}$ if necessary, we can always find an integral substitution with determinant $1$ that transforms $\Xi$ or $\Xi^*$ into $\tau\xi$, with $\tau > 0$. Let the same substitution take $\Eta$ or $\Eta^*$ into $\frac{1}{\tau}\zeta = \frac{1}{\tau}(\eta + \sigma\xi)$. The substitutions of the chain for $\Xi$, $\Eta$ or for $\Xi^*$, $\Eta^*$ are then the products of this substitution and the substitutions of the chain for $\xi$, $\zeta$. Now by theorem (J), and also by the last remark in \Go{\Here-sub-45-V}{V}., we can always point to members of the chains for $\Xi$, $\Eta$ and for $\xi$, $\eta$ from which onward the progress in the two chains toward their $\Xi$- and $\xi$-ends goes by the same series $g'$, $g''$, $\ldots$.

The progress in a chain from one member to the preceding ones is likewise governed by a second series of positive integers $g_1$, $g_2$, $\ldots$. It is now clear that for two chains belonging to two pairs of lines $\Xi = 0$, $\Eta = 0$ and $\xi = 0$, $\eta = 0$, the entire series $\ldots$ $g_2$, $g_1$, $g'$, $g''$, $\ldots$, viewed from suitable positions, are identical if and only if there is at least one integral substitution with determinant $\pm 1$ that \Pg{159}simultaneously transforms $\Xi = 0$ into $\xi = 0$ and $\Eta = 0$ into $\eta = 0$.

\AtKey{\Here-sub-45-VII}\RunIn{VII. (The \Example{58}normal continued fraction expansions.)} Let $\theta$ at first be just a real quantity whose excess over the greatest integer contained in it, which we will call $g$, is $> 0$ and $< \frac{1}{2}$, and consider the chain for the forms $\xi = x - \theta y$, $\eta = y$. For this chain we have $l = 1$, $m > 2$, and the substitution belonging to its first member $\left\{l, \frac{1}{l}\right\}$ is plainly
\[\begin{pmatrix} 1, & g \\ 0, & 1 \end{pmatrix} = \begin{pmatrix} 0, & 1 \\ -1, & 0 \end{pmatrix} \begin{pmatrix} 0, & -1 \\ 1, & g \end{pmatrix}.\]
By this substitution $\xi$, $\eta$ go into $X - (\theta - g)Y$, $Y$, and we get $\theta = g + \frac{l'}{l}$. The substitution for the $(k + 1)$\textsuperscript{th} member can be written in the form
\[\begin{aligned} \begin{pmatrix} p^{(k)}, & r^{(k)} \\ q^{(k)}, & s^{(k)} \end{pmatrix} &= \begin{pmatrix} 0, & 1 \\ -1, & 0 \end{pmatrix} \begin{pmatrix} 0, & -1 \\ 1, & g \end{pmatrix} \begin{pmatrix} 0, & 1 \\ -1, & g' \end{pmatrix} \cdots \times \begin{pmatrix} 0, & -(-1)^k \\ (-1)^k, & g^{(k)} \end{pmatrix} \\ &= \begin{pmatrix} p^{(k-1)}, & r^{(k-1)} \\ q^{(k-1)}, & s^{(k-1)} \end{pmatrix} \begin{pmatrix} 0, & -(-1)^k \\ (-1)^k, & g^{(k)} \end{pmatrix}\end{aligned}\]
where $g'$, $\ldots$ $g^{(k)}$ denote positive integers, with $g' \geq 2$ in particular. Repeated application of \FR{45-H}{(H)} leads each time to a relation
\[\begin{array}{lll} \theta = g + \frac{1}{g'} + & & \\ & \ddots & \\ & & + \frac{1}{g^{(k)} + \frac{l^{(k+1)}}{l^{(k)}}} \end{array} \qquad \left( \begin{array}{l} 0 \leq \frac{l^{(k+1)}}{l^{(k)}} \\ 1 < g^{(k)} + \frac{l^{(k+1)}}{l^{(k)}} < g^{(k)} + 1 \end{array} \right).\]

Now either $\theta$ is \emph{rational} ($m$ finite), in which case for some value $k = h$ we eventually have $l^{(k+1)} = 0$, with $g^{(h)} \geq 2$\Sic{42} in any event at the end, and so we come to a finite expansion
\[\begin{array}{lll} \theta = g + \frac{1}{g'} + & & \\ & \ddots & \\ & & + \frac{1}{g^{(h)}}.\end{array}\]
For such a continued fraction we will write $(g, g', \ldots g^{(h)})$ for convenience. Or $\theta$ is \emph{irrational}, in which case we have an infinite continued fraction $(g, g', \ldots)$ to consider. The individual \Pg{160}fractions $(g)$, $(g, g')$, $\ldots$, as far as they can be formed in each case, are called the first, second, $\ldots$ \emph{\Example{54}convergents} of these expansions.

Passing from $k - 1$ to $k$ by the relation
\[(g, g', \ldots g^{(k)}) = g + \frac{1}{(g', \ldots g^{(k)})}\]
shows that
\[(g, g', \ldots g^{(k)}) = \frac{r^{(k)}}{s^{(k)}}\]
where $r^{(k)}$,\Sic{43} $s^{(k)}$ follow the rule of formation embodied in the formula
\[\begin{pmatrix} -q^{(k)}, & \mp s^{(k)} \\ \pm p^{(k)}, & r^{(k)} \end{pmatrix} = \begin{pmatrix} 0, & \mp 1 \\ \pm 1, & g \end{pmatrix} \times \begin{pmatrix} 0, & \pm 1 \\ \mp 1, & g' \end{pmatrix} \cdots \begin{pmatrix} 0, & \mp(-1)^k \\ \pm(-1)^k, & g^{(k)} \end{pmatrix}.\]
In this formula one must use either the upper signs throughout or the lower signs throughout; it does not matter which. Thus the numbers $r^{(k)}$, $s^{(k)}$ in the $(k + 1)$\textsuperscript{th} substitution of the above chain (which are relatively prime and of which $s^{(k)} > 0$) are identical to the numerator and denominator of the fraction $(g, g', \ldots g^{(k)})$ derived from $\theta$. Further, for the numbers $p^{(k)}$, $q^{(k)}$ in that substitution we have $p^{(k)} = (-1)^k r^{(k-1)}$, $q^{(k)} = (-1)^k s^{(k-1)}$. Moreover, the absolute value of $\frac{r^{(k)}}{s^{(k)}} - \theta$ is the quantity for that substitution that we would write $\frac{\lambda'}{\mu}$ in the notation used above. By \Go{\Here-sub-45-VI}{VI}. the absolute value of this difference now sinks below every positive quantity as $k$ increases, so even when $\theta$ is irrational the fractions $\frac{r^{(k)}}{s^{(k)}}$ converge to the value of $\theta$.

A continued fraction $(g, g', g'', \ldots)$ is called \emph{normal} if $g$ is an arbitrary integer, $g'$, $g''$, $\ldots$ (the so-called \emph{\Example{82}partial denominators}) are positive integers, and if there is a last one among them, it is $\geq 2$. From the fact that a quotient of two positive quantities decreases as the denominator increases and increases as the denominator decreases, we see that the convergents $\frac{r^{(k)}}{s^{(k)}}$ of a normal continued fraction are always ordered by size as follows:
\[\frac{r^{(0)}}{s^{(0)}} < \frac{r''}{s''} < \frac{r^{(4)}}{s^{(4)}} < \cdots < \frac{r^{(3)}}{s^{(3)}} < \frac{r'}{s'}.\]
We also see that, at any rate from the $(k + 3)$\textsuperscript{th} onward, and if the $(k + 2)$\textsuperscript{th} is the last (since then $g^{(k+1)} \geq 2$\Sic{46}), certainly from that one onward, \Pg{161}they always lie between $(g, g', \ldots g^{(k-1)}, g^{(k)})$ and $(g, g', \ldots g^{(k-1)}, g^{(k)} + 1)$, the bounds excluded. It is clear from this that every real quantity can be expanded in only one way, whether in a finite normal continued fraction or in an infinite one whose convergents converge to the quantity in question.

If $\theta$ has the character stated at the beginning, the quantity $-\theta$ represents an arbitrary real quantity for which the excess over the greatest integer contained in it (which here is $-g-1$) is $> \frac{1}{2}$. By the identity
\[-\frac{1}{\theta'} = -1 + \frac{1}{1 + \frac{1}{\theta' - 1}}\]
we then have for $-\theta$ the normal continued fraction
\[-\theta = -g - 1 + \frac{1}{1 + \frac{1}{g' - 1 + \frac{1}{g'' + \frac{1}{g''' + \ddots}}}}\]
in which the $(k + 1)$\textsuperscript{th} convergent, starting at $k + 1 = 2$, always has the same denominator as the $k$\textsuperscript{th} convergent of the normal continued fraction for $\theta$ and the negative of its numerator. ---

Expanding an arbitrary real quantity $\theta$ in a normal continued fraction thus amounts to the same thing as forming the chain for $x - \theta y$, $y$, and in particular we now have the theorem:

{\itshape (K) If $\theta$ is any real quantity, but neither an integer nor half an integer, then the numerators and denominators of the convergents of the normal continued fraction into which $\theta$ can be expanded (apart from the first convergent if the excess of $\theta$ over the next smaller integer is $> \frac{1}{2}$) are pairs of numbers $r, s$ such that $s > 0$ and there are no integers $x, y$, other than the pairs $0, 0$, $r, s$, and $-r, -s$, for which $\operatorname{abs}(x - \theta y) \leq \operatorname{abs}(r - \theta s)$ and $0 \leq y \leq s$. These, moreover, are the only pairs of numbers $r, s$ with this character.\par}

This property of the convergents of a normal continued fraction, already derived by Lagrange\footnote{Additions aux éléments d'Algèbre d'Euler, Werke, vol. VII, p. 56.}, but, it seems to me, still not \Pg{162}sufficiently appreciated, captures the concept of such an expansion \emph{independently of the algorithm that goes with it}. And this is surely the task to settle first before we can undertake, with any prospect of success, a generalization\footnote{For some attempts to date in this direction, which, however, take precisely the algorithm in continued fractions to be the heart of the matter, see Bachmann, Vorlesungen über die Natur der Irrationalzahlen, Lecture X. --- A geometric picture of the normal continued fractions that is related to the one given in the text, but comes less close to the true nature of the convergents, was sketched by Mr. Poincaré in the Journal de l'École Polytechnique, Cah. 47, 1880, and in the Compt. rend. 1884, II.} of the results of the theory of continued fractions.

Since a form $X - \Theta Y$ is taken by a substitution $\begin{pmatrix} s, & -r \\ -q, & p \end{pmatrix}$ into $(q\Theta + s)\left(x - \frac{p\Theta + r}{q\Theta + s} y\right)$, we see from the developments in \Go{\Here-sub-45-VI}{VI}.:

{\itshape (L) The normal continued fractions for any two irrational quantities $\theta$ and $\Theta$ have exactly the same succession of partial denominators from some partial denominator in each onward if and only if a relation
\[\theta = \frac{p\Theta + r}{q\Theta + s}\]
between $\theta$ and $\Theta$ is possible with integers $p, q, r, s$ and determinant $ps - qr = \pm 1$.\par}

What has still not been shown is that every normal continued fraction, too, always represents a definite quantity. For a finite one this is self-evident. Now in any normal continued fraction, between the numerators and denominators of two successive convergents, say the $k$\textsuperscript{th} and the $(k + 1)$\textsuperscript{th}, there is always, by the rule for forming them given above, the relation
\[(-1)^k (r^{(k-1)} s^{(k)} - s^{(k-1)} r^{(k)}) = 1.\]
This shows that the difference between $\frac{r^{(k)}}{s^{(k)}}$ and $\frac{r^{(k-1)}}{s^{(k-1)}}$ is always an aliquot part of 1. Since this difference, by the order by size of the convergents already established above, in any event steadily decreases as $k$ increases, the character we have found for it shows that it must converge to \emph{zero}. From that same order we see further that \Pg{163}the convergents themselves always converge to a definite quantity as their index increases.

Now if $\begin{pmatrix} \lambda, & \iota\lambda' \\ -\iota\mu', & \mu \end{pmatrix}$ is a member of any chain, but neither its first nor its last member, then the integers $\ldots g_2, g_1, g', g'', \ldots,$ that govern the progress in the chain from that member give two normal continued fraction expansions
\[\frac{\lambda'}{\lambda} = \frac{1}{g' + \frac{1}{g'' + \ddots}}, \quad \frac{\mu'}{\mu} = \frac{1}{g_1 + \frac{1}{g_2 + \ddots}}.\]
On the other hand, by theorem \FR{45-G}{(G)} we can always construct a member of a chain for which $\frac{\lambda'}{\lambda}, \frac{\mu'}{\mu}$ equal any values $> 0$ and $< 1$. It follows from the last result that the series of positive integers $\ldots g_2, g_1, g', g'', \ldots$ for a chain is indeed subject to no further restriction than that it neither begins with a number $= 1$ nor ends with a number $= 1$.

The concept of a chain, then, would at bottom be identical with putting two normal continued fractions together\footnote{This combination of two continued fractions is already found in Mr. Markov's investigations “Sur les formes quadratiques binaires indéfinies”, Math. Ann. vol. 15, p. 381.}; but it is theorem (J) in particular that makes this combination useful.

\AtKey{\Here-sub-45-VIII}\RunIn{VIII. (Periodic chains.)} Let $\xi, \eta$ again be two linear forms with determinant $= 1$, and let the members of the chain for $\xi, \eta$ be represented by the substitutions derived from them. Each substitution gives the one following it toward the $\xi$-end by composition with a substitution $\begin{pmatrix} 0, & -\iota \\ \iota, & g' \end{pmatrix}$ that depends only on the \emph{ratio} of the coefficients in the expression for $\xi$ given by the first substitution. Accordingly, the chain for $\xi, \eta$ is to be called \emph{periodic} at the $\xi$-end if it contains two substitutions by which $\xi$ goes into the same expression up to a factor. If $K$ is the one farther from the $\xi$-end and $K' = KO$ the other of two such substitutions, then the progress in the chain from $K'$ always takes exactly the same course as from $K$. Thus in any event the chain must be unbounded toward the $\xi$-end, so the coefficients $\alpha$ and $\beta$ of $\xi$ must be in an irrational ratio.

\Pg{164}Let $\xi$ go into $\Xi$ under $K$ and into $\omega\Xi$ under $KO$. Then $0 < \omega < 1$, and $\xi = \alpha x + \beta y$ goes under $KOK^{-1}$, which we will denote by $\begin{pmatrix} p, & r \\ q, & s \end{pmatrix}$, into $\omega(\alpha X + \beta Y)$. It follows that
\FA{45-1}\[\begin{gathered} (p - \omega)\alpha + q\beta = 0, \; r\alpha + (s - \omega)\beta = 0, \\ \begin{vmatrix} p - \omega, & q \\ r, & s - \omega \end{vmatrix} = 1 - (p + s)\omega + \omega^2 = 0, \; \frac{\beta}{\alpha} = \frac{-r}{s - \omega}.\end{gathered} \tag{1}\]
Since $0 < \omega < 1$, the denominator $s - \omega$ here is certainly nonzero, and $\frac{\beta}{\alpha}$, like $\omega$, must be a root of a quadratic equation with integral coefficients, and indeed, by the preceding observation, of an equation of this kind with real and irrational roots.

The chain for $\xi, \eta$ is to be called \emph{\Example{87}completely periodic} if it contains two substitutions $K$ and $KO$ by which both $\xi$ and $\eta$ go into two expressions each, differing only by factors. If $\xi$ and $\eta$ go into $\Xi$ and $\Eta$ under $K$ and $\xi$ goes into $\omega\Xi$ under $KO$, then, since the substitutions have the same determinant, $\eta$ must go under $KO$ into $\frac{1}{\omega}\Eta$. The chain must then be unbounded at both ends, and the series of its associated numbers $\ldots g_2, g_1, g', g'', \ldots$ must consist, in both directions, of periodic repetitions of the finite succession of those numbers that govern the passage from $K$ to $KO$. For $\gamma$ and $\delta$, the coefficients of $\eta$, we then have the equations
\FA{45-2}\[\left(p - \frac{1}{\omega}\right)\gamma + q\delta = 0, \quad r\gamma + \left(s - \frac{1}{\omega}\right)\delta = 0 \tag{2}\]
and since the equation for $\omega$ above has $\frac{1}{\omega}$ as its second root, $\frac{\beta}{\alpha}$ and $\frac{\delta}{\gamma}$ must now be conjugate roots of a quadratic equation with integral coefficients, and indeed of one with real irrational roots.

\AtKey{\Here-sub-45-IX}\RunIn{IX. (Theory of indefinite binary quadratic forms.)} The conditions just found for periodic chains also characterize them completely.

For let
\[a\theta^2 + 2b\theta + c = 0\]
be any quadratic equation with integral coefficients $a, b, c$ and real irrational roots. This requires \Pg{165}the \emph{discriminant} $b^2 - ac = D$ to be positive and not the square of a rational number; $a$ and $c$ are then certainly nonzero. Let $\sqrt{D}$ denote, say, the positive value of this root. Assume $a$, $b$, $c$ are integers with no common divisor, and let $\varepsilon$ be the greatest common divisor of $a$, $2b$, $c$. Then $\varepsilon = 1$ or $= 2$, the latter if $a$, $c$ are even, which in turn implies $b \equiv 1 \pmod{2}$, $D = b^2 - ac \equiv 1 \pmod{4}$.

{\itshape \textup{Now set}
\[\begin{aligned} \xi &= x - \left(\frac{-b + \sqrt{D}}{a}\right) y = - \frac{-b + \sqrt{D}}{a} \left(- \left(\frac{-b - \sqrt{D}}{c}\right) x + y\right), \\ \frac{2\sqrt{D}}{b + \sqrt{D}} \eta &= - \left(\frac{-b + \sqrt{D}}{c}\right) x + y = - \frac{-b + \sqrt{D}}{c} \left(x - \left(\frac{-b - \sqrt{D}}{a}\right) y\right).\end{aligned}\]
\textup{The forms $\xi$, $\eta$ then have determinant 1.} The chain belonging to two such forms $\xi$, $\eta$ is always completely periodic.\par}

We have the identity
\[ax^2 + 2bxy + cy^2 = 2\sqrt{D}\xi\eta,\]
and the binary quadratic form on the left, which we will denote by $f$, can, as its expression in terms of $\xi$, $\eta$ shows, be $> 0$ as well as $< 0$ for real $x$, $y$. For that reason it is called \emph{indefinite}. It is \emph{equivalent} to a second form
\[F = AX^2 + 2BXY + CY^2\]
if there is an integral substitution $\begin{pmatrix} p, & r \\ q, & s \end{pmatrix}$ with determinant 1 that takes $f$ into $F$. We then have
\[\begin{vmatrix} p, & q \\ r, & s \end{vmatrix} \begin{vmatrix} a, & b \\ b, & c \end{vmatrix} \begin{vmatrix} p, & r \\ q, & s \end{vmatrix} =\Sic{48} \begin{vmatrix} A, & B \\ B, & C \end{vmatrix}, \begin{vmatrix} s, & -q \\ -r, & p \end{vmatrix} \begin{vmatrix} A, & B \\ B, & C \end{vmatrix} \begin{vmatrix} s, & -r \\ -q, & p \end{vmatrix} = \begin{vmatrix} a, & b \\ b, & c \end{vmatrix}\]
and by expanding the first relations we see that $A$, $B$, $C$ must be integers and $B^2 - AC = D$, so that $A$ and $C$ are nonzero, and that further $A$, $2B$, $C$ must be divisible by $\varepsilon$. From the last relations we see that $A$, $B$, $C$ can have no common divisor and $A$, $2B$, $C$ no common divisor greater than $\varepsilon$. If we then set
\[\Xi = X - \left(\frac{-B + \sqrt{D}}{A}\right) Y, \frac{2\sqrt{D}}{B + \sqrt{D}} \Eta = - \left(\frac{-B + \sqrt{D}}{C}\right) X + Y\]
it follows from $f = F$ first that $\xi\eta = \Xi\Eta$. Now we can express $\Xi$, $\Eta$ as \Pg{166}forms in $x$, $y$, and then in $\xi$, $\eta$. If we do the latter, then because $\Xi\Eta = \xi\eta$ we must have either
\FA{45-3}\[\Xi = \tau\xi, \Eta = \frac{1}{\tau}\eta \tag{3}\]
or $\Xi = \tau\eta$, $\Eta = \frac{1}{\tau}\xi$ with some coefficient $\tau$. But these last expressions are ruled out by the fact that $\Xi$, $\Eta$ have determinant 1 in $\xi$, $\eta$ as well.

Since the coefficients in both $\xi$ and $\eta$ are in irrational ratios, the chain for $\xi$, $\eta$ is in any event unbounded at both ends. For every substitution $\begin{pmatrix} p, & r \\ q, & s \end{pmatrix}$ of this chain, $ps - qr = 1$, and by \Go{\Here-sub-45-V}{V}. we have, first, $\lambda > 0$, and second, $0 < \frac{\lambda'}{\lambda} < 1$, $0 < \frac{\mu'}{\mu} < 1$. That is, first,
\[p - \left(\frac{-b + \sqrt{D}}{a}\right) q > 0\]
and second, if we use the substitution to form $\Xi$, $\Eta$; $F$ in the way just discussed, then $\frac{-B + \sqrt{D}}{A}$ and $\frac{-B + \sqrt{D}}{C}$ are both $< 1$ in absolute value and have opposite signs. Let every indefinite form $F$ whose coefficients $A$, $B$, $C$ and discriminant $D$ satisfy these last conditions be called \emph{reduced}\footnote{This is the notion set out by Gauss (Disqu. arith. art. 183) of a reduced indefinite form with nonsquare determinant. Dirichlet (Abhandl. d. Berliner Akad., vol. for 1854) gave a shorter development of Gauss's theory of these forms, but this theory seems to me to become really transparent only through the simple geometric meaning of Gauss's reduced forms that has been found here. An arithmetic theory of indefinite binary quadratic forms can be developed in many other ways as well. For example, in view of the theorem in \Go{\Here-43}{40.}, we can base it on the study of all regions $\operatorname{abs}\left(\frac{\xi}{\lambda}\right)^N + \operatorname{abs}\left(\frac{\eta}{\mu}\right)^N \leq 1$ that contain the origin as their only interior lattice point, taking for $N$ any fixed real value $\geq 1$. For $N = 2$ we would thus hit on the method of Mr. Hermite (Crelle's Journal, vol. 41, p. 191), which also suggested the developments in the text, corresponding to the case $N = \infty$. Finally, the assumption $N = 1$ also leads to noteworthy consequences.}. We see first, then: \emph{there are always reduced forms equivalent to the form $f$.}

If further $F$ is any reduced\Sic{49} form equivalent to the form $f$ and $\begin{pmatrix} p, & r \\ q, & s \end{pmatrix}$ \Pg{167}any integral substitution with determinant 1 that takes $f$ into $F$, then $\begin{pmatrix} -p, & -r \\ -q, & -s \end{pmatrix}$ is always a substitution with the same effect. Since we always have the choice between two substitutions \emph{opposite} in this sense, let us assume that
\[p - \left(\frac{-b + \sqrt{D}}{a}\right) q > 0.\]
\emph{Then}, by theorem \FR{45-G}{(G)}, \emph{$\begin{pmatrix} p, & r \\ q, & s \end{pmatrix}$ is always also a substitution of the chain for $\xi$, $\eta$.}

Comparing
\[2\sqrt{D}\xi\eta = F \text{ with } \xi = \lambda X + \iota\lambda' Y, \eta = -\iota\mu' X + \mu Y\]
and noting the inequality $\lambda\mu < 1$, we get
\[B = \sqrt{D}(\lambda\mu - \lambda'\mu') > 0 \text{ and } < \sqrt{D}\]
and find further that $-A$ and $C$ have the same sign $\iota$. Next, in view of
\[-AC = (\sqrt{D} + B)(\sqrt{D} - B),\]
the inequalities $\frac{\lambda'}{\lambda} < 1$, $\frac{\mu'}{\mu} < 1$ say the same thing as
\[\sqrt{D} - B < \operatorname{abs} A < \sqrt{D} + B \text{ or } \sqrt{D} - B < \operatorname{abs} C < \sqrt{D} + B.\]
These inequalities confine $B$, $A$, $C$, if they are to be integers, to a finite number of systems from the outset. Thus for a given positive integral and nonsquare discriminant $D$ there is always only a \emph{finite number of distinct reduced forms} with integral coefficients, and hence also only a finite number of distinct \emph{classes} of integral forms, if we count equivalent forms as belonging to the same class and inequivalent forms as belonging to different classes.

Now transform $f$ by the successive substitutions of the chain for $\xi$, $\eta$, beginning with any one of them. Each time $f$ goes into a reduced form; on the other hand, the number of reduced forms that come into consideration is finite. If we carry on long enough, we must therefore at some point get from $f$ for a second time a form we have already got from $f$. Let $K$ and $K'$ thus be two substitutions of the chain taking $f$ into one and the same reduced form, $K$ being the one farther from the $\xi$-end. \Pg{168}Then by equation \FR{45-3}{(3)}, both $\xi$ and $\eta$ go under $K$ and $K'$ into two expressions each, differing only by factors, so the chain for $\xi$, $\eta$ is indeed completely periodic.

Since with each member of the chain the sign $\iota$ of $-A$ and $C$ changes to its opposite, $K$ and $K'$ must in any case be separated in the chain by an odd number of members. We may assume that none of the substitutions between $K$ and $K'$ takes $f$ into $F$. Set $K' = KO$, and let $\xi$ go under $KO$ into $\omega$ times the expression into which it goes under $K$. The quantities $\frac{\iota\lambda'}{\lambda}$ and $\frac{-\iota\mu'}{\mu}$, which at each member $\begin{pmatrix} \lambda, & \iota\lambda' \\ -\iota\mu', & \mu \end{pmatrix}$ of the chain determine the progress from there toward the $\xi$-end and the $\eta$-end, respectively, depend here solely on the reduced form into which $f$ goes under the substitution belonging to that member. It is now clear that the series of reduced forms into which the entire series of substitutions of the chain takes $f$ is, toward both ends, a continual repetition of the \emph{finite succession} of those forms into which $f$ is taken by $K$ and by the substitutions following $K$ up to but not including $K'$. This finite succession of forms is therefore called the \emph{period} of reduced forms belonging to $f$. Since the substitutions of the chain and their opposites together give exactly all possible substitutions by which $f$ goes into reduced forms at all, what has until now been the hardest theorem in the theory of indefinite forms, that two reduced forms not occurring in \emph{one} period are never equivalent, is clear here of itself. By this theorem, to decide whether two given forms are equivalent, we need only find for one of them the whole period of its equivalent reduced forms, and for the other \emph{one} such form, and then see whether it occurs in that period.

In particular, number all substitutions of the chain from $K$ toward both ends, giving the index 1 to the substitutions neighboring $K$. Then the substitutions of the chain, besides $K$, that take $f$ into $F$ are exactly those whose indices are integer multiples of the index of $K'$. Now the passage in the chain from $K$ to $K' = KO$ takes place by composing $K$ successively with certain substitutions $\begin{pmatrix} 0, & -\iota \\ \iota, & g' \end{pmatrix}, \ldots$; \Pg{169}the $-1$\textsuperscript{st} powers of these substitutions, in reverse order, then carry us from $K'$ to $K$. The further progress toward the $\xi$-end from $K'$ then goes exactly as from $K$. And on the other side, the progress from $K$ toward the $\eta$-end is governed in succession by exactly the same substitutions that governed the progress from $K'$ toward the $\eta$-end, and thus initially to $K$. It is now clear that all substitutions taking $f$ into $F$ are exactly these: 1) the substitutions
\[\ldots KO^{-1}O^{-1},\ KO^{-1},\ K,\ K' = KO,\ K'O = KOO, \ldots,\]
that is, $KO^h$ for every integer exponent $h$, and 2) the substitutions formed from the first ones by multiplying all coefficients by $-1$; let these be denoted by $-KO^h$. From all the substitutions listed here, by composition with $K^{-1}$, hence in the forms $KO^hK^{-1} = (KOK^{-1})^h$ and $-(KOK^{-1})^h$, we get all the integral substitutions with determinant 1 that take $f$ \emph{into itself}. The latter substitutions plainly transform $\xi$, $\eta$ into $\omega^h\xi$, $\frac{1}{\omega^h}\eta$, or into $-\omega^h\xi$, $-\frac{1}{\omega^h}\eta$.

If now $\begin{pmatrix} p, & r \\ q, & s \end{pmatrix}$ is any integral substitution with determinant 1 that takes $f$ into itself and $\xi$, $\eta$, say, into $\varpi\xi$, $\frac{1}{\varpi}\eta$, then by \Go{\Here-sub-45-VIII}{VIII}. \FR{45-1}{(1)} and \FR{45-2}{(2)} we have
\FA{45-4}\[\begin{aligned} (p - \varpi) - q\left(\frac{-b + \sqrt{D}}{a}\right) &= 0, & -r\left(\frac{-b - \sqrt{D}}{c}\right) + (s - \varpi) &= 0, \\ \left(p - \frac{1}{\varpi}\right) - q\left(\frac{-b - \sqrt{D}}{a}\right) &= 0, & -r\left(\frac{-b + \sqrt{D}}{c}\right) + \left(s - \frac{1}{\varpi}\right) &= 0\end{aligned} \tag{4}\]
and hence
\FA{45-5}\[\frac{1}{2}\left(\frac{1}{\varpi} + \varpi\right) = p + \frac{qb}{a} = \frac{rb}{c} + s,\ \frac{1}{2}\left(\frac{1}{\varpi} - \varpi\right) = \frac{q\sqrt{D}}{a} = \frac{-r\sqrt{D}}{c}. \tag{5}\]
Setting the two values here equal to $\frac{t}{\varepsilon}$, $\frac{u\sqrt{D}}{\varepsilon}$ gives
\[\begin{gathered} \varpi = \frac{t - \sqrt{D}u}{\varepsilon},\quad \frac{1}{\varpi} = \frac{t + \sqrt{D}u}{\varepsilon},\quad t^2 - Du^2 = \varepsilon^2, \\ q = \frac{au}{\varepsilon},\ r = -\frac{cu}{\varepsilon},\ p = \frac{t - bu}{\varepsilon},\ s = \frac{t + bu}{\varepsilon},\ p - s = \frac{-2bu}{\varepsilon}.\end{gathered}\]
The expressions here for $q$, $r$, $p - s$ show, since $\frac{a}{\varepsilon}$, $\frac{2b}{\varepsilon}$, $\frac{c}{\varepsilon}$ are integers with no common divisor, that $u$ is an integer, \Pg{170}and the relation $t^2 - Du^2 = \varepsilon^2$ then shows that $t$ is an integer as well. Conversely, if $t$, $u$ are any two integers satisfying the last equation, then $p$, $q$, $r$, $s$ as defined by the foregoing expressions are certainly also integers. For $\varepsilon = 2$ this is clear when we note that modulo 2 we then have $a \equiv 0$, $c \equiv 0$, and further $(t - bu)(t + bu) = -acu^2 + \varepsilon^2 \equiv 0$, and finally that since $t - bu \equiv t + bu$, these two expressions are also $\equiv 0$. Further, the determinant of $\begin{pmatrix} p, & r \\ q, & s \end{pmatrix}$ is then 1, and if we introduce $\varpi = \frac{t - \sqrt{D}u}{\varepsilon}$, conversely equations \FR{45-4}{(4)} hold, so that by this substitution $\xi$, $\eta$ go into $\varpi\xi$, $\frac{1}{\varpi}\eta$ and thus $f$ always goes into itself. By what we noted just above, we must in every case find $\varpi = \pm\omega^h$ for some integer $h$. Now the solution of $t^2 - Du^2 = \varepsilon^2$ that leads to $\varpi = \omega$, hence to the substitution $KOK^{-1}$, is the one in which $\varpi > 0$ and $< 1$, with $\varpi$ as large as possible under these conditions. By \FR{45-5}{(5)}, $\varpi > 0$ is equivalent to $t > 0$, and then $\varpi < 1$ is equivalent to $u > 0$. For positive $t$ and $u$, the smaller $u$ is, the smaller both $t$ and $\frac{1}{\varpi}$ are. Hence the value $\varpi = \omega$ is characterized by taking for $t$ and $u$ the two smallest positive numbers $T$, $U$ for which $T^2 - DU^2 = \varepsilon^2$. At the same time we have found that all possible integral solutions $t$, $u$ of $t^2 - Du^2 = \varepsilon^2$ are then given by
\[\frac{t - \sqrt{D}u}{\varepsilon} = \pm\left(\frac{T - \sqrt{D}U}{\varepsilon}\right)^h,\ \frac{t + \sqrt{D}u}{\varepsilon} = \pm\left(\frac{T + \sqrt{D}U}{\varepsilon}\right)^h.\]
For $\pm$ take either sign, but the same one in both formulas, and for $h$ take any rational integer.

\AtKey{\Here-sub-45-X}\RunIn{X. (Real quadratic irrational numbers.)} Let $\xi$, $\eta$ have the same meaning as just now, except that $\sqrt{D}$ is now to denote either value of this root. If $\zeta$ is any form for which the determinant of $\xi$ and $\zeta$ equals 1, then by theorem (J) we can always find two matching substitutions in the chains for $\xi$, $\zeta$ and for $\xi$, $\eta$. From such substitutions onward these two chains agree completely in all their substitutions toward their $\xi$-ends. The chain for $\xi$, $\zeta$ thus always proves to be periodic at the $\xi$-end, just as the chain for $\xi$, $\eta$ is. In particular, we can take $\zeta = y$.

\Pg{171}An infinite normal continued fraction for a quantity $\theta$ is called periodic if, from some partial denominator onward, the entire remaining series of partial denominators is a continual repetition of one and the same finite succession of integers. If this succession has an odd number of members, taking it twice in a row gives a succession with an even number of members that repeats in the same way. But the existence of such a succession means exactly that the chain for $\xi = x - \theta y$, $\zeta = y$ is periodic at the $\xi$-end. From what has just been proved, and from \Go{\Here-sub-45-VIII}{VIII}., we now see:

{\itshape For a real irrational value $\theta$, the normal continued fraction equal to it is periodic if and only if $\theta$ is a root of an equation of the second degree with integral coefficients\footnote{Lagrange, 1770 (Werke, vol. II, p. 606). --- A simplified derivation of this theorem was given by Mr. Hermite (Bulletin des Sciences Math., vol. IX, 1885, p. 11).}.\par}

Since expanding $\frac{-b + \sqrt{D}}{a}$ in a normal continued fraction eventually leads, as we have shown here, to members of the chain for $\xi$, $\eta$, this also gives us a practical procedure for finding, for a given form $f$, an equivalent reduced form.

\KOpening{C5}{1}{\Pg{172}Chapter Five.}{A further \Example{6}analytic-arithmetic inequality.}{Chapter Five. A further analytic-arithmetic inequality}

\setcounter{footnote}{0}\PaperStart{49}{46. Reduction of the number lattice with respect to given directions}
\SecTitle{46.}{\Example{69}Reduction of the number lattice with respect to given directions.}

In this chapter we will give a substantial generalization of the arithmetic theorem stated in \Go{\Here-33}{30.} on nowhere concave bodies with a center. We must begin with several auxiliary considerations.

By \Go{\Here-6}{3.} each direction is represented by a point of the region $\mathfrak{W}$ at span one from the origin $\mathfrak{o}$; if the $n$ coordinates of this point all have rational values, the direction is called \emph{rational}. From each point of the number lattice, the other points of the number lattice lie in rational directions, and only in these.

Let $\mathfrak{o}_h$ denote, for $h = 1, \ldots n$, the point for which $x_h = 1$ and the other coordinates are zero. We will indicate that a point $\mathfrak{x}$ has coordinates $x_1, \ldots x_n$ by the formula
\FA{46-1}\[\mathfrak{x} - \mathfrak{o} = x_1(\mathfrak{o}_1 - \mathfrak{o}) + \cdots + x_n(\mathfrak{o}_n - \mathfrak{o}); \tag{1}\]
then, if $\mathfrak{p}$, $\mathfrak{p}_1, \ldots \mathfrak{p}_m$ are any $m + 1$ points, with $p_1, \ldots p_n$ the coordinates of $\mathfrak{p}$ and $p_1^{(k)}, \ldots p_n^{(k)}$ those of $\mathfrak{p}_k$ $(k = 1, \ldots m)$, by a formula
\FA{46-2}\[v_1(\mathfrak{p}_1 - \mathfrak{p}) + \cdots + v_m(\mathfrak{p}_m - \mathfrak{p}) = 0 \tag{2}\]
with arbitrary quantities $v_1, \ldots v_m$ we will mean the system of $n$ equations
\[v_1(p_h^{(1)} - p_h) + \cdots + v_m(p_h^{(m)} - p_h) = 0 \qquad (h = 1, \ldots n).\]
If $\mathfrak{a}$ and $\mathfrak{b}$ are fixed points and $\mathfrak{c}$ and $\mathfrak{d}$ range over two sets of points so that $\mathfrak{d} - \mathfrak{b} = \mathfrak{c} - \mathfrak{a}$ throughout, we will say that the set of points $\mathfrak{d}$ comes from the set of points $\mathfrak{c}$ by \emph{translation} from $\mathfrak{a}$ to $\mathfrak{b}$ (or by addition of $\mathfrak{b} - \mathfrak{a}$).

The set of all points $\mathfrak{x}$ for which a formula
\[\mathfrak{x} = (1 - v_1 - \cdots - v_m)\,\mathfrak{p} + v_1\mathfrak{p}_1 + \cdots + v_m\mathfrak{p}_m\]
\Pg{173}holds with some quantities $v_1, \ldots v_m$ will be called the \emph{manifold} through $\mathfrak{p}, \mathfrak{p}_1, \ldots \mathfrak{p}_m$. The manifold through $\mathfrak{o}, \mathfrak{o}_1, \ldots \mathfrak{o}_n$ is that of \emph{all} points $x_1, \ldots x_n$. Let $\mathfrak{p}_1, \ldots \mathfrak{p}_m$ all be different from $\mathfrak{p}$; the possibility of a relation \FR{46-2}{(2)} with values $v_1, \ldots v_m$ not all zero then expresses a property of the directions from $\mathfrak{p}$ to $\mathfrak{p}_1, \ldots \mathfrak{p}_m$ alone. If such a relation exists, these directions are called \emph{dependent}, otherwise \emph{independent}. From the meaning of \FR{46-1}{(1)}, the directions $\mathfrak{o}\mathfrak{o}_1, \ldots \mathfrak{o}\mathfrak{o}_n$ are of course independent; further, by \FR{46-1}{(1)}, more than $m$ directions in a manifold through $m + 1$ points are always dependent, as are more than $n$ directions in any case. If $m \leq n$, then, by \FR{46-1}{(1)}, the system $v_1 = 0, \ldots v_m = 0$ is the only one that satisfies \FR{46-2}{(2)} if and only if \emph{not every} determinant of order $m$ that can be formed from the matrix
\[\| p_h^{(k)} - p_h \| \qquad (h = 1, \ldots n; \; k = 1, \ldots m)\]
is zero. In this case, then, the directions $\mathfrak{p}\mathfrak{p}_1, \ldots \mathfrak{p}\mathfrak{p}_m$ are independent, and the manifold through $\mathfrak{p}, \mathfrak{p}_1, \ldots \mathfrak{p}_m$ is then said to be of the $m$\textsuperscript{th} \emph{order}.

Now let $\mathfrak{p}_1, \ldots \mathfrak{p}_n$ be any $n$ lattice points in $n$ independent directions from $\mathfrak{o}$; then for every point $\mathfrak{x}$ there is a unique solution $v_1, \ldots v_n$ of the formula
\[\mathfrak{x} - \mathfrak{o} = v_1(\mathfrak{p}_1 - \mathfrak{o}) + \cdots + v_n(\mathfrak{p}_n - \mathfrak{o}),\]
that is, of the system of $n$ equations
\FA{46-3}\[x_h = p_h^{(1)}v_1 + \cdots + p_h^{(n)}v_n \qquad (h = 1, \ldots n). \tag{3}\]
For $k = 1, \ldots n$ let $\mathfrak{E}_k$ denote the manifold through $\mathfrak{o}, \mathfrak{p}_1, \ldots \mathfrak{p}_k$; here $\mathfrak{E}_n$ is the manifold of all points. Further, $\mathfrak{E}_m$, for $m = 1, \ldots n - 1$, is always defined by $v_{m+1} = 0, \ldots v_n = 0$, and for points in it $v_1, \ldots v_m$ depend only on $\mathfrak{p}_1, \ldots \mathfrak{p}_m$; finally let $\mathfrak{E}_0$ mean the point $\mathfrak{o}$, for which $v_1 = 0, \ldots v_n = 0$.

Of any two distinct points, let us now always call \emph{lower} the one that has the smaller value in the first of the $n$ determining quantities $v_n, \ldots v_1$ in which the points differ. In the region
\FA{46-4}\[0 \leq v_1, \ldots 0 \leq v_n, \tag{4}\]
then, $\mathfrak{o}$ is lower than every other point, the points in $\mathfrak{E}_1$ are lower than those outside $\mathfrak{E}_1$, those in $\mathfrak{E}_2$ lower than those outside $\mathfrak{E}_2$, and so on. Now the parallelepiped
\[0 \leq v_1 \leq 1, \ldots 0 \leq v_n \leq 1\Sic{51}\]
\Pg{174}certainly contains only a finite number of lattice points. Among them are $\mathfrak{o}$, then the point $\mathfrak{p}_1$, different from $\mathfrak{o}$, in $\mathfrak{E}_1$, then $\mathfrak{p}_2$ outside $\mathfrak{E}_1$ in $\mathfrak{E}_2$, and so on. In this parallelepiped, therefore, there will be a unique lowest lattice point $\mathfrak{r}_1$ different from $\mathfrak{o}$, and it will lie in $\mathfrak{E}_1$; there will be a unique lowest lattice point $\mathfrak{r}_2$ outside $\mathfrak{E}_1$, and it will lie in $\mathfrak{E}_2$; and so on. For these lattice points we then have formulas
\FA{46-5}\[\begin{gathered} \mathfrak{r}_1 - \mathfrak{o} = \beta_1^{(1)}(\mathfrak{p}_1 - \mathfrak{o}), \ldots \mathfrak{r}_n - \mathfrak{o} = \beta_1^{(n)}(\mathfrak{p}_1 - \mathfrak{o}) + \cdots + \beta_n^{(n)}(\mathfrak{p}_n - \mathfrak{o}), \\ 0 < \beta_1^{(1)}, \ldots 0 < \beta_n^{(n)};\end{gathered} \tag{5}\]
at the same time the $\beta_h^{(h)}$ are all $\leq 1$\Sic{52}, and there is no lattice point other than $\mathfrak{o}$ for which
\[0 \leq v_n < \beta_n^{(n)}, \ldots 0 \leq v_1 < \beta_1^{(1)}\]
holds.

Now if $\mathfrak{x}$ is any lattice point, then adding $- y_h(\mathfrak{r}_h - \mathfrak{o}) - \cdots - y_1(\mathfrak{r}_1 - \mathfrak{o})$ to it, with integers $y_h, \ldots y_1$ and with $h$ taking one of the values $n, \ldots 1$, always gives a lattice point again. And we can plainly always choose these $h$ integers, and in only one way, so that for the resulting lattice point, which we may then call $\mathfrak{x}^{(h)}$, we have
\[0 \leq v_h < \beta_h^{(h)}, \ldots 0 \leq v_1 < \beta_1^{(1)}.\]
If we first apply this to one of the points $\mathfrak{x} = \mathfrak{r}_k (k > 1)$, taking $h < k$, it follows from the meaning of $\mathfrak{r}_k$ that we must always have
\FA{46-6}\[0 \leq \beta_h^{(k)} < \beta_h^{(h)}, \qquad k > h; \tag{6}\]
and if we take $\mathfrak{x}$ to be any lattice point in $\mathfrak{E}_h$, then $\mathfrak{x}^{(h)}$ must always be the point $\mathfrak{o}$, so we find every lattice point $\mathfrak{x}$ in $\mathfrak{E}_h$ represented by
\[\mathfrak{x} - \mathfrak{o} = y_1(\mathfrak{r}_1 - \mathfrak{o}) + \cdots + y_h(\mathfrak{r}_h - \mathfrak{o})\]
with uniquely determined integers $y_1, \ldots y_h$. If, on the other hand, we add to a point $\mathfrak{r}_k$ $(k = 1, \ldots n)$ any such expression $\mathfrak{x} - \mathfrak{o}$, in which $h$ is one of $n, \ldots 1$, $y_h, \ldots y_1$ are integers, and $y_h \gtrless 0$, then when $y_h > 0$, $\mathfrak{r}_k$ is plainly always lower than the resulting point; when $h = k$, $y_k = - 1$, the resulting point lies in $\mathfrak{E}_{k-1}$; and finally in every other case where $y_h < 0$, hence $\leq - 1$, by \FR{46-5}{(5)} and \FR{46-6}{(6)} we always reach a point outside the region \FR{46-4}{(4)}. We see from this that $\mathfrak{r}_1, \ldots \mathfrak{r}_n$ are completely characterized by the relations \FR{46-5}{(5)} and \FR{46-6}{(6)} and by the fact that in the form
\FA{46-7}\[\mathfrak{x} - \mathfrak{o} = y_1(\mathfrak{r}_1 - \mathfrak{o}) + \cdots + y_n(\mathfrak{r}_n - \mathfrak{o}), \tag{7}\]
\Pg{175}using integers $y_1, \ldots y_n$, we get every lattice point. For these conditions always make $\mathfrak{r}_k$ the lowest lattice point in \FR{46-4}{(4)} outside $\mathfrak{E}_{k-1}$. These points therefore plainly depend only on the \emph{directions} $\mathfrak{o}\mathfrak{p}_1, \ldots \mathfrak{o}\mathfrak{p}_n$.

The coordinates $x_1, \ldots x_n$ of any point $\mathfrak{x}$ and the values $y_1, \ldots y_n$ that satisfy formula \FR{46-7}{(7)} for this point are now related, by \FR{46-1}{(1)} and \FR{46-7}{(7)}, as follows:
\[\begin{gathered} x_h = a_h^{(1)}y_1 + \cdots + a_h^{(n)}y_n, \quad y_k = b_k^{(1)}x_1 + \cdots + b_k^{(n)}x_n \\ (h, k = 1, \ldots n).\end{gathered}\]
Here $a_1^{(k)}, \ldots a_n^{(k)}$ are the coordinates $x_1, \ldots x_n$ for $\mathfrak{r}_k$ and $b_1^{(h)}, \ldots b_n^{(h)}$ are the determining quantities $y_1, \ldots y_n$ for $\mathfrak{o}_h$. All these coefficients are then integers, and so from $| a_h^{(k)} | \, | b_h^{(k)} | = 1$ we find $| a_h^{(k)} | = \pm 1$. Introducing these variables $y_1, \ldots y_n$ in place of $x_1, \ldots x_n$, with the systems of integers $x_1, \ldots x_n$ passing into the systems of integers $y_1, \ldots y_n$, will be called the \emph{reduction} of the number lattice with respect to the directions $\mathfrak{o}\mathfrak{p}_1, \ldots \mathfrak{o}\mathfrak{p}_n$. The use of this reduction lies in the simpler way it lets us represent the manifolds $\mathfrak{E}_m$: $\mathfrak{E}_m$ (for $m = 0, 1, \ldots n - 1$) is then always defined by $y_{m+1} = 0, \ldots y_n = 0$.

From \FR{46-5}{(5)} and the various expressions for $\mathfrak{x} - \mathfrak{o}$ we find in addition
\[v_1 = \beta_1^{(1)}y_1 + \cdots + \beta_1^{(n)}y_n, \ldots v_n = \beta_n^{(n)}y_n;\]
let the solution of these equations be written
\[y_1 = q_1^{(1)}v_1 + \cdots + q_1^{(n)}v_n, \ldots y_n = q_n^{(n)}v_n \qquad (q_h^{(k)} = 0, \; h > k).\]
Here $q_1^{(k)}, \ldots q_n^{(k)}$ are the values $y_1, \ldots y_n$ for $\mathfrak{p}_k$, and so are all integers. We always have $\beta_h^{(h)}q_h^{(h)} = 1$, and therefore by \FR{46-5}{(5)} the numbers $q_h^{(h)}$ are all $> 0$; further, if $h < k$, we always find that $\beta_h^{(k)}q_h^{(h)} \ldots q_k^{(k)}$ is an integer. We also have
\FA{46-8}\[| b_h^{(k)} | \, | p_h^{(k)} | = | q_h^{(k)} |, \quad | a_h^{(k)} | \, | q_h^{(k)} | = | p_h^{(k)} |, \tag{8}\]
so that $q_1^{(1)} \ldots q_n^{(n)} = \pm | p_h^{(k)} |$. In view of \FR{46-5}{(5)} and \FR{46-6}{(6)} and these facts, as soon as the value of the determinant $| p_h^{(k)} |$ is given, there are already only a finite number of systems to consider for the coefficients $\beta_h^{(k)}$ in \FR{46-5}{(5)}.

We also see from \FR{46-8}{(8)} that, for $m < n$, the number $q_1^{(1)} \ldots q_m^{(m)}$ is always divisible by the greatest divisor common to all the minors of order $m$ \Pg{176}that can be formed from the first $m$ columns of $| p_h^{(k)} |$, while it is itself a divisor of each of these minors, and is thus their greatest common divisor.

\setcounter{footnote}{0}\PaperStart{50}{47. Smallest system of radial distances in the number lattice}
\SecTitle{47.}{\Example{46}Smallest system of radial distances in the number lattice.}

\AtKey{\Here-sub-47-I}I. For now let the radial distances $S(\mathfrak{a}\mathfrak{b})$ be arbitrary, and make just one assumption, one that always holds for concordant radial distances: that there is a \emph{positive} lower bound $g$ for all the distance coefficients $\frac{S(\mathfrak{a}\mathfrak{b})}{E(\mathfrak{a}\mathfrak{b})}$. Further, let $\frac{G}{n}$ denote the greatest value among the radial distances
\[S(\mathfrak{o}\mathfrak{o}_1), \ldots S(\mathfrak{o}\mathfrak{o}_n); \quad S(\mathfrak{o}_1\mathfrak{o}), \ldots S(\mathfrak{o}_n\mathfrak{o}).\]
The directions $\mathfrak{o}\mathfrak{o}_1, \ldots \mathfrak{o}\mathfrak{o}_n$ are independent, so there are certainly $n$ lattice points in $n$ independent directions from $\mathfrak{o}$ with radial distances $\leq \frac{G}{n}$ from $\mathfrak{o}$. Now the spans from $\mathfrak{o}$ of points at such radial distances from $\mathfrak{o}$ are always $\leq \frac{G}{ng}$, and there are certainly only a finite number of lattice points within such spans, and all the more so within those radial distances from $\mathfrak{o}$. Let $(G_1)$ be the finite set of all lattice points different from $\mathfrak{o}$ at radial distances $\leq \frac{G}{n}$ from $\mathfrak{o}$; in particular, then, the points $\mathfrak{o}_1, \ldots \mathfrak{o}_n$ belong to $(G_1)$.

The smallest of the radial distances from $\mathfrak{o}$ to the individual points in $(G_1)$ is then also the smallest radial distance at which any other lattice point can be found from $\mathfrak{o}$. Let this radial distance now be denoted by $M_1$. Next let $(M_1)$ be the set of all points of $(G_1)$ at radial distance $M_1$ from $\mathfrak{o}$. Let $\mathfrak{p}_1$ be any first point chosen from this set; then, if $(M_1)$ contains at least one point outside the straight line through $\mathfrak{o}$ and $\mathfrak{p}_1$, let $\mathfrak{p}_2$ be any such point from $(M_1)$; further, if $(M_1)$ contains at least one point outside the manifold through $\mathfrak{o}, \mathfrak{p}_1, \mathfrak{p}_2$, let $\mathfrak{p}_3$ be any such point from $(M_1)$; and so on. If the manifold through $\mathfrak{o}$ and $(M_1)$ is of the $\nu_1$\textsuperscript{th} order, we can in this way find some $\nu_1$ lattice points $\mathfrak{p}_1, \ldots \mathfrak{p}_{\nu_1}$ in $(M_1)$ in $\nu_1$ independent directions from $\mathfrak{o}$, and the manifold through $\mathfrak{o}$ and $\mathfrak{p}_1, \ldots \mathfrak{p}_{\nu_1}$ will then be identical with the one through $\mathfrak{o}$ \Pg{177}and $(M_1)$; let this manifold be called $\mathfrak{o}(M_1)$.

If then $\nu_1 < n$, $\mathfrak{o}(M_1)$ certainly cannot contain all $n$ points $\mathfrak{o}_1, \ldots \mathfrak{o}_n$, so there are still lattice points in the set $(G_1)$ outside the manifold $\mathfrak{o}(M_1)$. Let the set of these lattice points from $(G_1)$ be called $(G_2)$. Next let $M_2$ be the smallest radial distance from $\mathfrak{o}$ to the points in $(G_2)$; $M_2$ too will be $\leq \frac{G}{n}$, and it will also be the smallest possible radial distance from $\mathfrak{o}$ to any lattice point outside the manifold $\mathfrak{o}(M_1)$. Next let $(M_2)$ be the set of all points from $(G_2)$ at radial distance $M_2$ from $\mathfrak{o}$, and let $\mathfrak{p}_{\nu_1+1}$ be any first point chosen from $(M_2)$; further, if $(M_2)$ contains at least one point outside the manifold through $\mathfrak{o}, \mathfrak{p}_1, \ldots \mathfrak{p}_{\nu_1}, \mathfrak{p}_{\nu_1+1}$, let $\mathfrak{p}_{\nu_1+2}$ be such a point from $(M_2)$; and so on. In this way we can pick out a certain number $\nu_2$ of lattice points $\mathfrak{p}_{\nu_1+1}, \ldots \mathfrak{p}_{\nu_1+\nu_2}$ from $(M_2)$ so that the directions from $\mathfrak{o}$ to $\mathfrak{p}_1, \ldots \mathfrak{p}_{\nu_1+\nu_2}$ are all independent and in the end the manifold through $\mathfrak{o}, \mathfrak{p}_1, \ldots \mathfrak{p}_{\nu_1+\nu_2}$ also contains the whole set $(M_2)$; let this manifold then be called $\mathfrak{o}(M_1, M_2)$.

It is clear how to go on if $\nu_1 + \nu_2$ is still $< n$. In this way we will always arrive at a certain number $\lambda$ of positive quantities $M_1, \ldots M_\lambda$, each greater than the preceding one and all $\leq \frac{G}{n}$\Sic{53}. We will get definite numbers $\nu_1, \ldots \nu_\lambda$ for which in the end
\[\nu_1 + \cdots + \nu_\lambda = n\]
holds, and we will arrive at $\lambda$ definite manifolds $\mathfrak{o}(M_1), \ldots \mathfrak{o}(M_1, \ldots M_\lambda)$, of the $\nu_1$\textsuperscript{th}, $\ldots$, $\nu_1 + \cdots + \nu_\lambda$\textsuperscript{th} orders, each containing the preceding one and the last being the manifold of all points. Then $M_1$ will be the smallest among the radial distances from $\mathfrak{o}$ to all lattice points different from $\mathfrak{o}$ taken together, and $M_\varkappa$ $(\varkappa > 1)$ will always be the smallest among the radial distances from $\mathfrak{o}$ to all lattice points outside $\mathfrak{o}(M_1, \ldots M_{\varkappa-1})$ taken together. Finally, it will be possible, in one or more ways, to choose $n$ lattice points $\mathfrak{p}_1, \ldots \mathfrak{p}_n$ in $n$ independent directions from $\mathfrak{o}$ so that of the $n$ radial distances
\[S(\mathfrak{o}\mathfrak{p}_1) = S_1, \ldots S(\mathfrak{o}\mathfrak{p}_n) = S_n,\]
the first $\nu_1$ are equal to $M_1$, the next $\nu_2$ to $M_2$, $\ldots$, the last $\nu_\lambda$ to $M_\lambda$.

\Pg{178}Now let $\mathfrak{q}_1, \ldots \mathfrak{q}_n$ be any $n$ lattice points in $n$ independent directions from $\mathfrak{o}$, and let $\mathfrak{q}_{h_1}, \ldots \mathfrak{q}_{h_n}$ be an ordering of them for which $S(\mathfrak{o}\mathfrak{q}_{h_1}) \leq \cdots \leq S(\mathfrak{o}\mathfrak{q}_{h_n})$. Then either the differences $S(\mathfrak{o}\mathfrak{q}_1) - S(\mathfrak{o}\mathfrak{q}_{h_1}), \ldots S(\mathfrak{o}\mathfrak{q}_n) - S(\mathfrak{o}\mathfrak{q}_{h_n})$ are all zero, or the first nonzero one among them is certainly $> 0$. Now first of all, $\mathfrak{q}_{h_1}, \ldots \mathfrak{q}_{h_n}$ are all different from $\mathfrak{o}$; further, if $\nu_1 < n$, the first $\nu_1 + 1$ of them cannot all lie in $\mathfrak{o}(M_1)$, and if $\nu_1 + \nu_2 < n$, the first $\nu_1 + \nu_2 + 1$ cannot all lie in $\mathfrak{o}(M_1, M_2)$, $\ldots$. Hence the $n$ quantities $S(\mathfrak{o}\mathfrak{q}_{h_1}), \ldots S(\mathfrak{o}\mathfrak{q}_{h_n})$ are all $\geq M_1$, all $\geq M_2$ from the $\nu_1 + 1$\textsuperscript{st} at the latest, all $\geq M_3$ from the $\nu_1 + \nu_2 + 1$\textsuperscript{st} at the latest, $\ldots$, and so for each value $k = 1, \ldots n$ we always have $S(\mathfrak{o}\mathfrak{q}_{h_k}) \geq S(\mathfrak{o}\mathfrak{p}_k)$. All the more, then, either the differences
\[S(\mathfrak{o}\mathfrak{q}_1) - S_1, \ldots S(\mathfrak{o}\mathfrak{q}_n) - S_n\]
are all zero, or the first nonzero one among them is certainly $> 0$. This property earns the quantities $S_1, \ldots S_n$ the name \emph{smallest system of} independently directed \emph{radial distances in the number lattice.}

Set $\nu_1 = \mu_1, \ldots \nu_1 + \cdots + \nu_\varkappa = \mu_\varkappa$, and let $\mu_0$ stand for the number $0$. By \Go{\Here-49}{46.} we can always use a linear substitution with integral coefficients and determinant $\pm 1$ to introduce in place of $x_1, \ldots x_n$ variables $y_1, \ldots y_n$ in which each manifold $\mathfrak{o}(M_1, \ldots M_{\varkappa-1})$ $(\varkappa = 1, \ldots \lambda)$—for $\varkappa = 1$ this means the point $\mathfrak{o}$—is defined by
\[y_{\mu_{\varkappa-1}+1} = 0, \ldots y_n = 0.\]
There is one more point to note: if two lattice points have the same residues for their coordinates $x_1, \ldots x_n$ with an integer $p$ as modulus, the corresponding values $y_1, \ldots y_n$ always have this property too.

\AtKey{\Here-sub-47-II}II. From now on let the radial distances $S(\mathfrak{a}\mathfrak{b})$ be assumed both \emph{concordant} and \emph{reversible}. Then for every point $\mathfrak{a}$, the point symmetric to it with respect to $\mathfrak{o}$, namely $2\mathfrak{o} - \mathfrak{a}$, has the same radial distance from $\mathfrak{o}$. Further, if $p$ is any integer $\geq 2$ and the coordinates of two lattice points $\mathfrak{a}$ and $\mathfrak{b}$ give the same system of residues with respect to $p$, then
\[\frac{\mathfrak{b} - \mathfrak{a}}{p} + \mathfrak{o} = \frac{\mathfrak{b} + (2\mathfrak{o} - \mathfrak{a}) + (p - 2)\mathfrak{o}}{p}\]
is also a lattice point, and its radial distance from $\mathfrak{o}$ is $\leq \frac{S(\mathfrak{o}\mathfrak{b}) + S(\mathfrak{o}\mathfrak{a})}{p}$. Now if $p > 2$ and $S(\mathfrak{o}\mathfrak{a}) \leq M_\varkappa$ as well as $S(\mathfrak{o}\mathfrak{b}) \leq M_\varkappa$, where $\varkappa$ is \Pg{179}one of the numbers $1, \ldots \lambda$, this last lattice point must lie in $\mathfrak{o}(M_1, \ldots M_{\varkappa-1})$, so $\mathfrak{b}$ and $\mathfrak{a}$ must agree completely in the values of $y_{\mu_{\varkappa-1}+1}, \ldots y_n$. If, for example, we take $p = 3$, then the values of $y_{\mu_{\varkappa-1}+1}, \ldots y_n$ at all lattice points $\mathfrak{a}$ for which $S(\mathfrak{o}\mathfrak{a}) \leq M_\varkappa$ certainly form no more than $3^n$ distinct systems.

If $n = 2$ and we take the region $S(\mathfrak{o}\mathfrak{x}) \leq 1$ to be, for example, the region
\[-1 \leq x_1 \leq 1, \quad -1 \leq tx_2 \leq 1,\]
with $t$ a quantity $> 1$, then we have $S_1 = 1$, $S_2 = t$, and must choose $\mathfrak{p}_1$ from the two points $x_1 = \pm 1$, $x_2 = 0$, and $\mathfrak{p}_2$ from all the points for which $-t \leq x_1 \leq t$, $x_2 = \pm 1$. This shows that in general we cannot give an upper bound depending only on $n$ for the number of different ways to choose $n$ lattice points in $n$ independent directions from $\mathfrak{o}$ with the smallest possible radial distances from $\mathfrak{o}$. This does become possible, however, as soon as the gauge surface of the radial distances, the surface $S(\mathfrak{o}\mathfrak{x}) = 1$, is everywhere convex, or at least \emph{convex in all rational directions}; by the latter expression we mean that no segment $\mathfrak{a}\mathfrak{b}$ with rational direction $\mathfrak{a}\mathfrak{b}$ lies wholly in this surface. This property then plainly carries over to every surface of constant radial distance. Now suppose this property holds, and $\mathfrak{a}$ is a point from the set $(M_\varkappa)$, so that for it $y_{\mu_{\varkappa-1}+1}, \ldots y_n$ are certainly not all zero, and $\mathfrak{b}$ is a lattice point different from $\mathfrak{a}$ and from $2\mathfrak{o} - \mathfrak{a}$ for which $S(\mathfrak{o}\mathfrak{b}) \leq M_\varkappa$. Then $\mathfrak{a}$ and $\mathfrak{b}$ can never have the same coordinate residues modulo 2. For $\mathfrak{b}$ certainly cannot agree with both $\mathfrak{a}$ and $2\mathfrak{o} - \mathfrak{a}$ in the values of $y_{\mu_{\varkappa-1}+1}, \ldots y_n$; say these values for $\mathfrak{b}$ and $\mathfrak{a}$ are different. The point $\frac{\mathfrak{b} + (2\mathfrak{o} - \mathfrak{a})}{2}$ then certainly does not lie in $\mathfrak{o}(M_1, \ldots M_{\varkappa-1})$ and cannot be a lattice point. For it is a point on the segment from $2\mathfrak{o} - \mathfrak{a}$ to $\mathfrak{b}$, and since these points belong to the body $S(\mathfrak{o}\mathfrak{x}) \leq M_\varkappa$ and the segment has a rational direction, it would have to have a radial distance $< M_\varkappa$ from $\mathfrak{o}$, contrary to the meaning of $M_\varkappa$. Bearing in mind that $\mathfrak{b}$ here can in particular be the point $\mathfrak{o}$, we then have certainly no more than $2^{n+1} - 2$ lattice points to consider for each point $\mathfrak{p}_k$, so certainly no more than $(2^{n+1} - 2)^n$ possibilities for choosing the $n$ points $\mathfrak{p}_1, \ldots \mathfrak{p}_n$.

\setcounter{footnote}{0}\PaperStart{51}{48. An application to finite groups of integral linear substitutions}
\SecTitle{\Pg{180}48.}{An application to finite groups of integral linear substitutions.}

Let us pause for a simple application of the last result. Let $B_1, \ldots B_w$ be a \emph{finite} number of distinct operations of the following kind: $B_\gamma$ (for $\gamma = 1, \ldots w$) is to consist in replacing the $n$ variables $x_1, \ldots x_n$ by the specified $n$ expressions
\FA{48-1}\[b^{(\gamma)}_{h1} x_1 + \cdots + b^{(\gamma)}_{hn} x_n \qquad (h = 1, \ldots n) \tag{1}\]
whose coefficients $b^{(\gamma)}_{hk}$ are all \emph{integral}. Further, each of these homogeneous integral linear substitutions $B_\gamma$ is to be \emph{\Example{84}invertible}, that is, the determinant in it, $| b^{(\gamma)}_{hk} |$, is in every case to be nonzero. For each point $a_1, \ldots a_n$ or $\mathfrak{a}$ there is then a unique point $x_1, \ldots x_n$ for which the above $n$ expressions \FR{48-1}{(1)} are equal to $a_1, \ldots a_n$; let this point be denoted by $\mathfrak{a}^{(\gamma)}$. For $n$ points $\mathfrak{a}_1, \ldots \mathfrak{a}_n$ lying in $n$ independent directions from $\mathfrak{o}$, $\mathfrak{a}^{(\gamma)}_1, \ldots \mathfrak{a}^{(\gamma)}_n$ will always give a system of $n$ points with the very same property; and since the substitution $B_\gamma$ can in turn be read off in full from this new system, the system must be different for each of the values $\gamma = 1, \ldots w$. Finally, let these $w$ operations form a \emph{group}, that is, if we first perform one of these substitutions, $B_\gamma$, and then perform a substitution from the same set, $B_\delta$, the resulting operation, denoted by $B_\gamma B_\delta$, must always be one of the $w$ substitutions again. For the number $w$, the \emph{order} of such a finite group, we can then give an upper bound depending only on the number $n$ of variables, as we will now show.

First we see that the determinant of every substitution $B_\gamma$ must be $\pm 1$. For the $w$ products $B_\gamma B_1, \ldots B_\gamma B_w$ belonging to one and the same index $\gamma$ are always all different and must therefore give exactly the substitutions $B_1, \ldots B_w$, apart from their order. If among the second factors of these products we take first one whose determinant is as large as possible in absolute value and then one whose determinant is as small as possible in absolute value, we find that the absolute value of the determinant of $B_\gamma$ can be neither $> 1$ nor $< 1$, and so must \Pg{181}instead be $= 1$. For a \emph{lattice point} $\mathfrak{a}$, all the points $\mathfrak{a}^{(\gamma)}$ are now lattice points as well.

Now take any concordant and reversible radial distances $T(\mathfrak{a}\mathfrak{b})$ with a gauge surface convex in all rational directions; for example, there are already such surfaces among the boundaries of parallelepipeds. The properties this gives the body $T(\mathfrak{o}\mathfrak{x}) \leq 1$ are then shared by each of the bodies $T(\mathfrak{o}\mathfrak{x}^{(\gamma)}) \leq 1$ $(\gamma = 1, \ldots w)$. Write $T(\mathfrak{o}\mathfrak{x}^{(\gamma)}) = T_\gamma(\mathfrak{o}\mathfrak{x})$. Since the $w$ products $B_\gamma B_1, \ldots B_\gamma B_w$ always coincide, apart from their order, with $B_1, \ldots B_w$, for each index $\gamma$ the $w$ values $T_1(\mathfrak{o}\mathfrak{x}^{(\gamma)}), \ldots T_w(\mathfrak{o}\mathfrak{x}^{(\gamma)})$ will be identical, apart from their order, with the values $T_1(\mathfrak{o}\mathfrak{x}), \ldots T_w(\mathfrak{o}\mathfrak{x})$. The region of points for which the $w$ equations
\[T_1(\mathfrak{o}\mathfrak{x}) \leq 1\Sic{54}, \ldots T_w(\mathfrak{o}\mathfrak{x}) \leq 1\]
hold simultaneously, which we will call $K$, thus has the property that whenever a point $\mathfrak{x}$ belongs to it, so do all $w$ points $\mathfrak{x}^{(1)}, \ldots \mathfrak{x}^{(w)}$. Now $K$, like each of the bodies $T_\gamma(\mathfrak{o}\mathfrak{x}) \leq 1$, has $\mathfrak{o}$ first of all as its center and also as an interior point; further, every point of the boundary of $K$ lies on at least one of the surfaces $T_\gamma(\mathfrak{o}\mathfrak{x}) = 1$, and a supporting plane to that surface through the point is then always a supporting plane to $K$ as well. Finally, the boundary of $K$ cannot contain a segment of rational direction either, for of any $2w + 1$ points on such a segment some three would certainly have to lie on one and the same surface $T_\gamma(\mathfrak{o}\mathfrak{x}) = 1$. Thus the boundary of $K$ is again a surface convex in all rational directions with center $\mathfrak{o}$. If we now denote by $S(\mathfrak{a}\mathfrak{b})$ the radial distances for which $K$ is the gauge body, then by \Go{\Here-50}{47.} a system of $n$ lattice points in $n$ independent directions from $\mathfrak{o}$ with the smallest possible radial distances $S(\mathfrak{o}\mathfrak{x})$ can certainly be specified in no more than $(2^{n+1} - 2)^n$ ways. Here we have the property $S(\mathfrak{o}\mathfrak{x}^{(\gamma)}) = S(\mathfrak{o}\mathfrak{x})$ $(\gamma = 1, \ldots w)$; if $\mathfrak{p}_1, \ldots \mathfrak{p}_n$ is a first system of $n$ lattice points of this kind, then $\mathfrak{p}_1^{(\gamma)}, \ldots \mathfrak{p}_n^{(\gamma)}$ for $\gamma = 1, \ldots w$ will in each case give a system of just the same kind. And since the $w$ systems of $n$ points thus associated with one another are always all distinct, we must have
\[w \leq (2^{n+1} - 2)^n\Sic{55}.\]
Thus we have the following:

{\itshape The order of a finite group of invertible homogeneous integral linear substitutions in $n$ variables is always $\leq (2^{n+1} - 2)^n$.\par}

\setcounter{footnote}{0}\PaperStart{52}{49. On positive quadratic forms and their integral transformations into themselves}
\SecTitle{\Pg{182}49.}{On positive quadratic forms and their integral transformations into themselves.}

\AtKey{\Here-sub-49-I}I. A quadratic form in $n$ variables $x_1, \ldots x_n$ with real coefficients, $f = \sum a_{hk} x_h x_k$ $(h, k = 1, \ldots n)$, where $a_{kh} = a_{hk}$ is always assumed, is called \emph{positive} if it is always positive for every system of real values of the variables except the system $0, \ldots 0$. Let $m$ be one of the numbers $1, \ldots n$, and let $h_1, \ldots h_m$ and $k_1, \ldots k_m$ each be a list of $m$ distinct numbers from $1, \ldots n$. Denote the determinant formed from the $m^2$ elements $a_{hk}$ $(h = h_1, \ldots h_m; k = k_1, \ldots k_m)$, taking $h$ as the row index and $k$ as the column index, by $D\begin{pmatrix} h_1, & \ldots & h_m \\ k_1, & \ldots & k_m \end{pmatrix}$. \emph{For $f$ to be a positive form it is,} as we know, \emph{necessary and sufficient that the $n$ determinants}
\[D\begin{pmatrix} 1 \\ 1 \end{pmatrix} = D_1, \quad D\begin{pmatrix} 1, & 2 \\ 1, & 2 \end{pmatrix} = D_2, \quad \ldots \quad D\begin{pmatrix} 1, & \ldots & n \\ 1, & \ldots & n \end{pmatrix} = D_n\]
\emph{all have positive values.}

In fact, first $D_1 = a_{11}$, as the value of $f$ for the system $x_1 = 1, x_2 = 0, \ldots x_n = 0$, must be $> 0$. We can then determine $d_1, \alpha_{12}, \ldots \alpha_{1n}$ in just one way so that, if we set $f = d_1(x_1 + \alpha_{12}x_2 + \cdots + \alpha_{1n}x_n)^2 + f^{(1)}$, the form $f^{(1)}$ no longer contains $x_1$, but only $x_2, \ldots x_n$; for in doing so we find $d_1 = D_1 \gtrless 0$. Now suppose that for some value $h$ that is $< n$ we have already shown that the character of $f$ in question requires, on the one hand, the inequalities $D_1 > 0, \ldots D_h > 0$ and, on the other hand, leads through them to a definite representation
\[f = d_1(x_1 + \alpha_{12}x_2 + \cdots + \alpha_{1n}x_n)^2 + \cdots + d_h(x_h + \cdots + \alpha_{hn}x_n)^2 + f^{(h)}\]
in which $f^{(h)}$ contains only $x_{h+1}, \ldots x_n$, and
\[d_1 = \frac{D_1}{D_0}, \ldots d_h = \frac{D_h}{D_{h-1}}\]
holds (with $D_0$ understood to be the quantity 1). Now let $d_{h+1}$ be the coefficient of $x_{h+1}^2$ in $f^{(h)}$; if we put $x_{h+1} = 1$ and, if $h + 1$ is still $< n$, further put $x_{h+2} = 0, \ldots x_n = 0$, and then also impose in succession the equations $\frac{1}{2}\frac{\partial f}{\partial x_1} = 0, \ldots \frac{1}{2}\frac{\partial f}{\partial x_h} = 0$, we plainly get $f = d_{h+1}$. Thus, if $f$ is to be positive, we must further have $d_{h+1} > 0$. With the choices \Pg{183}just made, we also get $\frac{1}{2}\frac{\partial f}{\partial x_{h+1}} = d_{h+1}$; if we now bring in the expressions
\FA{49-1}\[\frac{1}{2}\frac{\partial f}{\partial x_m} = a_{m1}x_1 + \cdots + a_{mn}x_n \qquad (m = 1, \ldots n), \tag{1}\]
calculating $x_{h+1}$ with the help of the first $h + 1$ of these equations under those conditions leads to $D_h d_{h+1} = D_{h+1}$. This gives $D_{h+1} > 0$ and hence either, if $h + 1$ is still $< n$, a representation of $f$ analogous to the one assumed, for the value $h + 1$, or, if $h + 1 = n$, the desired conclusion: the inequalities $D_1 > 0, \ldots D_n > 0$ are, on the one hand, all necessary for $f$ to be positive and, on the other, sufficient for it as well, since in a certain identity
\FA{49-2}\[\begin{gathered} \sum a_{hk}x_h x_k = \xi_1^2 + \cdots + \xi_n^2, \\ \xi_h = \sqrt{d_h}\,(x_h + \alpha_{h,h+1}x_{h+1} + \cdots + \alpha_{hn}x_n), \quad d_h = \frac{D_h}{D_{h-1}} \\ (h = 1, \ldots n)\end{gathered} \tag{2}\]
they directly supply a representation of $f$ as the sum of the squares of $n$ independent \emph{real} linear forms.

If $h < k$ and in the representation \FR{49-2}{(2)} of $f$ we set any variables besides $x_1, \ldots x_h$ and $x_k$ that may still be present equal to zero, then set $x_k = 1$, and then in succession set $\frac{1}{2}\frac{\partial f}{\partial x_1} = 0, \ldots \frac{1}{2}\frac{\partial f}{\partial x_h} = 0$, this last system of equations gives in particular
\[x_h + \alpha_{hk}x_k = 0,\]
while with the help of the first $h$ of the expressions \FR{49-1}{(1)} we get
\[D\begin{pmatrix} 1, & \ldots & h-1, & h \\ 1, & \ldots & h-1, & h \end{pmatrix} x_h = - D\begin{pmatrix} 1, & \ldots & h-1, & h \\ 1, & \ldots & h-1, & k \end{pmatrix} x_k,\]
so that
\FA{49-3}\[\alpha_{hk} = \frac{D\begin{pmatrix} 1, & \ldots & h-1, & h \\ 1, & \ldots & h-1, & k \end{pmatrix}}{D_h} \qquad (h < k). \tag{3}\]

By the \emph{determinant of the form $f$} we mean $D_n$, the determinant of the $n$ linear forms $\frac{1}{2}\frac{\partial f}{\partial x_1}, \ldots \frac{1}{2}\frac{\partial f}{\partial x_n}$. From \FR{49-2}{(2)} it follows that $a_{hh} \geq d_h$ $(h = 1, \ldots n)$; since $D_n = d_1 \ldots d_n$, we see from this that
\FA{49-4}\[a_{11} \ldots a_{nn} \geq D_n. \tag{4}\]

A \emph{system of $n$ linear forms} in $n$ variables can be fully specified by its \emph{matrix}, that is, its \Pg{184}square array of coefficients, without needing to name the variables in it; the individual rows are always to consist of the coefficients of the individual forms, and the columns are to correspond to the individual variables. By the matrix of a \emph{quadratic form} $f(x_1, \ldots x_n)$ we mean the square array of coefficients of the $n$ linear forms $\frac{1}{2}\frac{\partial f}{\partial x_1}, \ldots \frac{1}{2}\frac{\partial f}{\partial x_n}$.\Sic{56} A \emph{linear substitution} that consists in setting $n$ variables already introduced equal to certain linear forms in $n$ new variables will be indicated by the matrix of these $n$ forms. If a first substitution in this sense, $A$, is followed by another such substitution, $B$, the result is equivalent to a single linear substitution, which we then denote by $AB$. Further, let $O$ denote the so-called \emph{identical} substitution (for $n$ variables), which consists in leaving all the variables unchanged; and whenever the determinant of a substitution $A$ is nonzero, let $A^{-1}$ mean the substitution $U$ for which $AU = O$ holds.

A square array of $n^2$ quantities can thus serve in particular as a symbol for a linear substitution; by the product of two such arrays $A$ and $B$ we then mean the array of coefficients for the substitution $AB$ itself. Finally, if $A$ is a square array of quantities, let the array formed by interchanging rows and columns be denoted by $\bar{A}$\Sic{57}. The rule then holds that $\overline{(AB)} = \bar{B}\bar{A}$.

Let $A$ be the matrix of $n$ \emph{independent} real linear forms $\xi_1, \ldots \xi_n$; then the determinant of $A$ is nonzero, and $f = \xi_1^2 + \cdots + \xi_n^2$ is a positive quadratic form. The matrix of the form $f$ so defined is $= \bar{A}A$, and the determinant of this form $f$ is therefore equal to the square of the determinant of $A$. If we apply any linear substitution $B$ to the variables in $\xi_1, \ldots \xi_n$, the matrix $A$ passes into $AB$, and the form $f$ thus passes into the quadratic form $\overline{(AB)}\,AB = \bar{B}\bar{A}AB = \bar{B}fB$; the determinant of this new form is therefore the determinant of $f$ multiplied by the square of the determinant of $B$. If we are to have $\bar{B}fB = f$\Sic{58}, then the determinant of $B$ must in any case be equal to $\pm 1$\Sic{59}.

\AtKey{\Here-sub-49-II}II. Let $f$ be a positive quadratic form in the $n$ variables $x_1, \ldots x_n$. By the representation \FR{49-2}{(2)} of $f$, $f \leq 1$\Sic{60} is a particular everywhere convex body with center $\mathfrak{o}$; this body is called an \emph{ellipsoid}. Take this region \Pg{185}$f \leq 1$ as the gauge body of radial distances $S(\mathfrak{a}\mathfrak{b})$, and let $\mathfrak{p}_1, \ldots \mathfrak{p}_n$ be a system of $n$ lattice points in $n$ independent directions from $\mathfrak{o}$ with the smallest possible radial distances $\mathrm{S}_1, \ldots S_n$ from $\mathfrak{o}$ compatible with that requirement. By \Go{\Here-50}{47.} there are certainly no more than $(2^{n+1} - 2)^n$ distinct such systems $\mathfrak{p}_1, \ldots \mathfrak{p}_n$. Let $p_1^{(k)}, \ldots p_n^{(k)}$ be the coordinates of $\mathfrak{p}_k$ $(k = 1, \ldots n)$, and let $P$ be the square array of the quantities $p_h^{(k)}$, with $h$ taken as the row index. If $B$ is any substitution with integral coefficients that transforms $f$ into itself, then the $n$ columns of the array $BP = Q$ will in turn give the coordinates of $n$ lattice points $\mathfrak{q}_1, \ldots \mathfrak{q}_n$ of the same kind, lying in $n$ independent directions from $\mathfrak{o}$ and satisfying $S(\mathfrak{o}\mathfrak{q}_1) = S_1, \ldots S(\mathfrak{o}\mathfrak{q}_n) = S_n$. Moreover, this array $BP$ is always different for different substitutions $B$. This gives the theorem:

{\itshape A positive quadratic form in $n$ variables certainly has no more than $(2^{n+1} - 2)^n$ integral transformations into itself.\par}

Now the integral transformations of a positive quadratic form $f$ into itself always form a \emph{group} of finite order. On the other hand, given any finite group of invertible integral substitutions in $n$ variables, $B_1, \ldots B_w$, first choose a positive quadratic form $\varphi$ in $n$ variables arbitrarily; if $\varphi_1, \ldots \varphi_w$ are the forms into which $\varphi$ is carried by $B_1, \ldots B_w$, then $\varphi_1 + \cdots + \varphi_w = f$ is also a positive quadratic form, and this form $f$ is carried into itself by each of the substitutions $B_\gamma$, since
\[B_1 B_\gamma, \ldots B_w B_\gamma\]
always agree with $B_1, \ldots B_w$, apart from their order. Thus the given group is entirely contained in the group of integral substitutions that carry the form $f$ into itself. The problem of determining all finite groups of integral substitutions will therefore naturally find its solution in the theory of positive quadratic forms.

\AtKey{\Here-sub-49-III}III. If $B$ is any square array of $n^2$ elements and $t$ a constant, let $tB$ denote the array that comes from $B$ by multiplying all its elements by $t$. If $B = \| b_{hk} \|$ and $C = \| c_{hk} \|$ $(h, k = 1, \ldots n)$ are two square arrays of $n^2$ quantities, by $B + C$ we mean the square array of the $n^2$ quantities $b_{hk} + c_{hk}$ $(h, k = 1, \ldots n)$. If \Pg{186}among the powers $B, B^2, \ldots$ of a substitution $B$ we find the identical substitution $O$, and find it for the first time at $B^m$, then $B$ is said to be of \emph{order} $m$. Finally, in the case of substitutions with integral coefficients, two substitutions $B = \| b_{hk} \|$ and $C = \| c_{hk} \|$ $(h, k = 1, \ldots n)$ are said to be \emph{congruent} with respect to an integer $q$ if all $n^2$ congruences $b_{hk} \equiv c_{hk} \pmod{q}$ $(h, k = 1, \ldots n)$ hold.

In Crelle's Journal, vol. 100, p. 449, and vol. 101, p. 196, I stated the following theorem, which is of the greatest importance for the theory of finite groups of integral substitutions:

{\itshape An integral substitution of finite order different from the identical substitution is never congruent to the identical substitution with respect to any number $l \geq 3$.\par}

By an observation I owe to Mr. Franklin, this theorem can be proved more simply than in the papers just mentioned, as follows:

Let $B$ be any integral substitution different from $O$ but congruent to the substitution $O$ either with respect to the number 4 or with respect to an odd prime number $p$. (Every number $\geq 3$ not divisible by 4 has at least one odd prime number as a factor.) Let $q$ be the prime number 2 in the former case and the prime number $p$ in the other. By assumption the coefficients in $B - O$ are certainly not all zero; let $q^\mu$ be the highest power of $q$ dividing all of them. We then have $\mu \geq 2$ in the case $q = 2$ and $\mu \geq 1$ in the case $q = p$. Set $B = O + q^\mu \Psi$; the coefficients in $\Psi$ are then all still integers, but are no longer all divisible by $q$. From this equation, using the condition that $\mu$ must satisfy, we derive, for every positive integer $t$ relatively prime to $q$,
\[\begin{gathered} B^t \equiv O + tq^\mu \Psi \pmod{q^{\mu+1}}, \\ B^{tq} \equiv O + tq^{\mu+1} \Psi \pmod{q^{\mu+2}}, \ldots B^{tq^\tau} \equiv O + tq^{\mu+\tau} \Psi \pmod{q^{\mu+\tau+1}}.\end{gathered}\]
Thus no power of $B$ with positive exponent ever equals $O$, so $B$ cannot be of finite order.

By this theorem, in a finite group of invertible integral substitutions, two distinct substitutions $B$ and $C$ can never be congruent with respect to 4 or with respect to an odd prime number $p$. For along with $B$ and $C$ the substitution $B^{-1}C$ would occur in the group, and so \Pg{187}it too would be of finite order; it would then be $\equiv O \pmod{4 \text{ or } p}$ and yet different from $O$. Thus, in a group of the kind described, even with respect to any chosen integer $l \geq 3$, distinct substitutions always give distinct residues. Further, the only residues to consider are those whose determinant is $\equiv \pm 1 \pmod{l}$. With $l = 3$, for example, we see from this that the order of a finite group of invertible integral linear substitutions is certainly always $< 3^{n^2}$. But the theorem we have found also makes possible a much deeper consequence (cf. Crelle's Journ., vol. 101, p. 198): in the order of such a finite group, any prime number $q$ can occur at most to the power with exponent
\[\left[\frac{n}{q - 1}\right] + \left[\frac{n}{q(q - 1)}\right] + \left[\frac{n}{q^2(q - 1)}\right] + \cdots,\]
and this power of $q$ always does occur in certain of these orders. The brackets $[\ ]$ here are the function symbol for the greatest integer contained in the argument they enclose, and the sum is to be continued as long as its terms are nonzero. In particular this theorem shows that only prime numbers $\leq n + 1$ can occur in the orders in question at all, and that each of these orders divides the number $(2n)!$.

\setcounter{footnote}{0}\PaperStart{53}{50. Economy of the smallest radial distances}
\SecTitle{50.}{\Example{60}Economy of the smallest radial distances.}

We now resume the investigation we left off in \Go{\Here-50}{47.}, with the concepts and notation introduced there.

\AtKey{\Here-sub-50-I}I. Let any concordant and reversible radial distances $S(\mathfrak{a}\mathfrak{b})$ be given, and let $\mathfrak{p}_1, \ldots \mathfrak{p}_n$ be a system of $n$ lattice points in $n$ \emph{independent} directions from $\mathfrak{o}$ with the \emph{smallest possible} radial distances $S_1, \ldots S_n$ from $\mathfrak{o}$ compatible with that requirement. Let $p_1^{(k)}, \ldots p_n^{(k)}$ be the coordinates of $\mathfrak{p}_k$ $(k = 1, \ldots n)$, and let $P$ denote the substitution
\FA{50-1}\[x_h = p_h^{(1)} v_1 + \cdots + p_h^{(n)} v_n \qquad (h = 1, \ldots n). \tag{1}\]
The determinant of $P$ is a nonzero integer; let its absolute value be denoted by $N$. This quantity $N$ then also gives the volume of the parallelepiped defined by
\FA{50-2}\[0 \leq v_1 \leq 1, \ldots 0 \leq v_n \leq 1. \tag{2}\]
\Pg{188}For the point $x_1, \ldots x_n$ or $\mathfrak{x}$, the values $v_1, \ldots v_n$ that enter into \FR{50-1}{(1)} give the formula
\FA{50-3}\[\mathfrak{x} - \mathfrak{o} = v_1(\mathfrak{p}_1 - \mathfrak{o}) + \cdots + v_n(\mathfrak{p}_n - \mathfrak{o}). \tag{3}\]
Thus, for example, the point symmetric to $\mathfrak{p}_k$ with respect to $\mathfrak{o}$ is to be set equal to $\mathfrak{o} - (\mathfrak{p}_k - \mathfrak{o}) = 2\mathfrak{o} - \mathfrak{p}_k$.

The \emph{number lattice in} $v_1, \ldots v_n$, that is, the set of all points with integral values of $v_1, \ldots v_n$, is wholly contained in the number lattice in $x_1, \ldots x_n$ and is even identical with it when, in particular, $N = 1$. Now by translations of the region
\FA{50-4}\[0 \leq v_1 < 1, \ldots 0 \leq v_n < 1 \tag{4}\]
from $\mathfrak{o}$ to all points of the number lattice in $v_1, \ldots v_n$ we plainly cover the whole manifold of points $\mathfrak{x}$, and in doing so generate each point $\mathfrak{x}$ in exactly one way. Applying now the theorem from \Go{\Here-sub-25-III}{25. III} to calculate the volume of the parallelepiped \FR{50-2}{(2)}, we conclude from this fact that the number of distinct lattice points in the region \FR{50-4}{(4)} is exactly equal to that volume, that is, to $N$. Starting with these $N$ lattice points and adding
\[v_1(\mathfrak{p}_1 - \mathfrak{o}) + \cdots + v_n(\mathfrak{p}_n - \mathfrak{o})\]
for all integers $v_1, \ldots v_n$, we get precisely the complete number lattice in $x_1, \ldots x_n$.

\AtKey{\Here-sub-50-II}II. From \FR{50-3}{(3)}, using the properties of \emph{concordant} and \emph{reversible} radial distances, we get
\FA{50-5}\[S(\mathfrak{o}\mathfrak{x}) \leq S_1 \operatorname{abs} v_1 + \cdots + S_n \operatorname{abs} v_n. \tag{5}\]

Now let $\mathfrak{N}$ denote the region of points $\mathfrak{x}$ for which we have
\FA{50-6}\[\operatorname{abs} v_1 + \cdots + \operatorname{abs} v_n \leq 1. \tag{6}\]
This region is a particular nowhere concave body with center $\mathfrak{o}$; it breaks up into the $2^n$ \emph{cells} (cf. 9), each having one vertex at $\mathfrak{o}$, one at $\mathfrak{p}_1$ \emph{or} $2\mathfrak{o} - \mathfrak{p}_1$, $\ldots$, one at $\mathfrak{p}_n$ \emph{or} $2\mathfrak{o} - \mathfrak{p}_n$. These $2^n$ cells are wholly separated in their interior points by the $n$ planes $v_k = 0$; now each of them has a volume $= \frac{1}{n!} N$, so the volume of $\mathfrak{N}$ is $= \frac{2^n N}{n!}$.

Let $\mathfrak{x}$ now be any point in the \emph{interior} of $\mathfrak{N}$ and lying in the manifold $\mathfrak{o}(M_1, \ldots M_\varkappa)$, but not already in the manifold $\mathfrak{o}(M_1, \ldots M_{\varkappa-1})$, where $\varkappa$ can take any of the values $1, \ldots \lambda$ (see \Go{\Here-sub-47-I}{47. I}); thus the last \Pg{189}nonzero quantity among $v_1, \ldots v_n$ for $\mathfrak{x}$ is to have an index in the list $\mu_{\varkappa-1} + 1, \ldots \mu_\varkappa$. Then \FR{50-5}{(5)} gives
\[S(\mathfrak{o}\mathfrak{x}) < M_\varkappa.\]
By the meaning of the quantities $M_\varkappa$, such a point $\mathfrak{x}$ can therefore never be a lattice point; \emph{thus $\mathfrak{N}$ contains no lattice point in its interior other than $\mathfrak{o}$.} We can now apply the theorem from \Go{\Here-33}{30.} to $\mathfrak{N}$; the volume of $\mathfrak{N}$ must be $\leq 2^n$, so \emph{we have}
\FA{50-7}\[\frac{2^n N}{n!} \leq 2^n, \quad N \leq n!. \tag{7}\]
As a positive integer, $N$ can therefore take only a \emph{finite} number of values, and it is not out of place to see in this inequality a certain \emph{economy of the smallest radial distances}.

We can set a few other properties of the numbers $p_h^{(k)}$ beside this one, though they do not go as far. Let $m < n$, and pick out any $m$ of the points $\mathfrak{p}_1, \ldots \mathfrak{p}_n$, say $\mathfrak{p}_{k_1}, \ldots \mathfrak{p}_{k_m}$ $(k_1 < \cdots < k_m)$. Call the manifold through $\mathfrak{o}$ and these $m$ points $\mathfrak{E}$. Now carry out the \emph{reduction} of the number lattice in the sense of \Go{\Here-49}{46.} with respect to any $n$ independent rational directions, the first $m$ of them being the directions from $\mathfrak{o}$ to $\mathfrak{p}_{k_1}, \ldots \mathfrak{p}_{k_m}$, and call the new coordinates $y_1, \ldots y_n$. Then $\mathfrak{E}$ is defined by $y_{m+1} = 0, \ldots y_n = 0$, and every point in $\mathfrak{E}$ is already determined by its values $y_1, \ldots y_m$, which are subject to no restriction. The distinct lattice points in $\mathfrak{E}$ then correspond exactly to all the systems of integers $y_1, \ldots y_m$, hence, so to speak, to the number lattice in the manifold of the systems $y_1, \ldots y_m$. The determinant formed from the coordinates $y_1, \ldots y_m$ of the $m$ points $\mathfrak{p}_{k_1}, \ldots \mathfrak{p}_{k_m}$ is then equal (by the last observation in \Go{\Here-49}{46.}) to the greatest common divisor of all the determinants of order $m$ that can be formed from the matrix
\[\| p_h^{(k)} \| \qquad (k = k_1, \ldots k_m; \; h = 1, \ldots n);\]
let this (positive) divisor be called $N(k_1, \ldots k_m)$. Next we see that among the various possible systems in $\mathfrak{E}$ of $m$ lattice points in $m$ independent directions from $\mathfrak{o}$, the points $\mathfrak{p}_{k_1}, \ldots \mathfrak{p}_{k_m}$ must form a system with the smallest possible radial distances from $\mathfrak{o}$, since any $m$ independent directions in $\mathfrak{E}$, together with the $n - m$ directions among $\mathfrak{o}\mathfrak{p}_1, \ldots \mathfrak{o}\mathfrak{p}_n$ not contained in $\mathfrak{E}$, always give $n$ independent directions. We can now apply the theorem \Pg{190}expressed by inequality \FR{50-7}{(7)} to this lattice of systems of integers $y_1, \ldots y_m$ in $\mathfrak{E}$, and so conclude that $N(k_1, \ldots k_m) \leq m!$ must hold. For $m = 1$ this inequality says that the coordinates of each point $\mathfrak{p}_k$ are always $n$ numbers with no common divisor.

\AtKey{\Here-sub-50-III}III. There is now a unique \emph{integral} substitution $Q$ \emph{with determinant} $\pm 1$ for $x_1, \ldots x_n$:
\[x_h = q_h^{(1)} y_1 + \cdots + q_h^{(n)} y_n \qquad (h = 1, \ldots n),\]
with the effect that the equations for $P^{-1}Q = C^{-1}$ have, first, the special form
\[v_1 = \gamma_1^{(1)} y_1 + \cdots + \gamma_1^{(n)} y_n, \ldots v_n = \gamma_n^{(n)} y_n\]
characterized by $\gamma_h^{(k)} = 0$ $(h > k)$ and, besides, satisfy the relations
\FA{50-8}\[0 < \gamma_h^{(h)}, \quad 0 \leq \gamma_h^{(k)} < \gamma_h^{(h)} \qquad (h < k). \tag{8}\]
It was precisely the introduction of this substitution that in \Go{\Here-49}{46.} we called the \emph{reduction of the number lattice} with respect to the directions $\mathfrak{o}\mathfrak{p}_1, \ldots \mathfrak{o}\mathfrak{p}_n$ (the letters $a$, $\beta$, $q$ there are replaced here by $q$, $\gamma$, $c$). The values $y_1, \ldots y_n$ belonging to a particular point $\mathfrak{p}_k$ then appear as the coefficients of $v_k$ in the inverse substitution $C = Q^{-1}P$:
\FA{50-9}\[y_1 = c_1^{(1)} v_1 + \cdots + c_1^{(n)} v_n, \ldots y_n = c_n^{(n)} v_n. \tag{9}\]
These values are all integers. Now we find that the determinant of $C$ is $N = c_1^{(1)} \ldots c_n^{(n)}$. Thus, by \FR{50-8}{(8)}, all the products $N\gamma_h^{(k)}$ must be integers $\geq 0$ and $\leq N$, and \emph{so}, from the inequality $N \leq n!$ alone (which in general takes only partial account of the fact that $\mathfrak{N}$ contains no lattice point in its interior other than $\mathfrak{o}$), there are for $C = Q^{-1}P$ \emph{only a finite number of different integral substitutions to consider from the outset.}

Now write $S(\mathfrak{o}\mathfrak{x}) = f(y_1, \ldots y_n) = \varphi(v_1, \ldots v_n)$. If we substitute integers for $y_1, \ldots y_n$ and \emph{$y_h$ among them is nonzero,} then, from the meaning of the coordinates $y_1, \ldots y_n$ for the manifolds $\mathfrak{o}(M_1, \ldots M_\varkappa)$ (see \Go{\Here-sub-47-I}{47. I}), it follows in every case that
\FA{50-10}\[f(y_1, \ldots y_n) \geq S_h. \tag{10}\]
For the point $\mathfrak{p}_h$ in particular we have $y_h = c_h^{(h)} > 0$ and $S(\mathfrak{o}\mathfrak{p}_h) = S_h$. When we also take into account the inequalities $S_1 \leq \cdots \leq S_n$\Sic{61}, we see:

The quantity $S_h$ always gives the \emph{minimum} of \emph{all} the values \Pg{191}of $f(y_1, \ldots y_n)$ \emph{for integers $y_1, \ldots y_n$ such that at least one of $y_h, y_{h+1}, \ldots y_n$ is nonzero.}

This fact now also fully characterizes the system of quantities $S_1, \ldots S_n$. For if we take any $n$ lattice points in $n$ independent directions from $\mathfrak{o}$, the determinant formed from their coordinates is nonzero. Hence certainly for no \emph{more} than $h - 1$ of the points can \emph{all} $n - h + 1$ coordinates $y_h, y_{h+1}, \ldots y_n$ be zero, and \emph{at least} $n - h + 1$ of the points therefore always have radial distances $\geq S_h$ from $\mathfrak{o}$.

If at least one of the quantities $v_h, v_{h+1}, \ldots v_n$ for a point is nonzero, the same holds for the values $y_h, y_{h+1}, \ldots y_n$ of that point. Thus \FR{50-10}{(10)} contains in particular the inequalities
\FA{50-11}\[\varphi(v_1, \ldots v_n) \geq S_h \tag{11}\]
for every system of integers $v_1, \ldots v_n$ in which at least one number in the list $v_h, v_{h+1}, \ldots v_n$ is nonzero. $S_h$ itself appears here more simply, directly as the value of $\varphi(v_1, \ldots v_n)$ when we put $v_h = 1$ and set all the other arguments $v_1, \ldots v_n$ $= 0$.

The region $\mathfrak{N}$ here is a special case of the body treated in \Go{\Here-43}{40.} The discussion there on \Go{\Here-p-117}{pp. 117--118} also shows that in the inequality $N \leq n!$ the equality sign never holds here when $n \geq 3$.

In the case $n = 2$, $\mathfrak{N}$ is a parallelogram with $\mathfrak{o}$ as its only interior lattice point and with four lattice points at the vertices. Then $N = 1$ or $= 2$. In the former case $C$ is the identical substitution. But if $N = 2$, then, to begin with (taking $N(1) = N(2) = 1$ into account as well), the substitution $C^{-1}$ can only be
\[v_1 = y_1 + \frac{1}{2} y_2, \quad v_2 = \frac{1}{2} y_2.\]
The points $v_1 = \pm \frac{1}{2}$, $v_2 = \pm \frac{1}{2}$, the midpoints of the sides of $\mathfrak{N}$, are then lattice points as well. For these, the radial distances from $\mathfrak{o}$ must on the one hand (by \FR{50-5}{(5)}) be $\leq \frac{1}{2} S_1 + \frac{1}{2} S_2$ and on the other, since the points do not lie on the line $y_2 = 0$, be $\geq S_2$. So first we have $S_1 = S_2$ here, and second, the midpoints of the sides of $\mathfrak{N}$, like its vertices, belong to the \emph{boundary} of the region $S(\mathfrak{o}\mathfrak{x}) \leq S_1$. Now this last nowhere concave region can only \Pg{192}be identical with $\mathfrak{N}$. Hence when $N = 2$ holds, the only possible meaning of $\frac{S(\mathfrak{o}\mathfrak{x})}{S_1} = \frac{f(y_1, y_2)}{S_1}$ is the maximum of the absolute values of $y_1$ and $y_1 + y_2$. But then we can take, in place of $\mathfrak{p}_1$ and $\mathfrak{p}_2$, any two among the vertices and midpoints of the sides of $\mathfrak{N}$ that are not symmetric to one another with respect to $\mathfrak{o}$; and provided the two points are not both chosen at vertices, here too we get a determinant with value 1 for $N$.

\AtKey{\Here-sub-50-IV}IV. Let $J$ denote the volume of the gauge body of the radial distances $S(\mathfrak{a}\mathfrak{b})$, which here is also defined by $\varphi(v_1, \ldots v_n) \leq 1$. For a point $\mathfrak{p}_h$ $(h = 1, \ldots n)$, of the values $v_1, \ldots v_n$ only $v_h$ is ever nonzero, and it is $= 1$, and we have $S(\mathfrak{o}\mathfrak{p}_h) = S_h$; hence $\mathfrak{p}_h$ always lies on the boundary of the body $\varphi\left(\frac{v_1}{S_1}, \ldots \frac{v_n}{S_n}\right) \leq 1$. Now the volume (in $x_1, \ldots x_n$) of this last body is $S_1 \ldots S_n J$, and since the body is nowhere concave and has $\mathfrak{o}$ as its \emph{center}, in containing the $n$ points $\mathfrak{p}_1, \ldots \mathfrak{p}_n$ it at once contains the whole region $\mathfrak{N}$. Thus we must have $\frac{2^n N}{n!} \leq S_1 \ldots S_n J$. In the next sections we will now show \emph{that for concordant and reversible $S(\mathfrak{a}\mathfrak{b})$ the system of the $n$ quantities $S_1, \ldots S_n$ always satisfies the inequality}
\FA{50-12}\[S_1 \ldots S_n J \leq 2^n. \tag{12}\]
The inequality $N \leq n!$ is then a simple consequence.

If we combine the equal quantities among $S_1, \ldots S_n$ into powers, we can also write inequality \FR{50-12}{(12)} as
\[M_1^{\nu_1} \cdots M_\lambda^{\nu_\lambda} J \leq 2^n.\]
We see that it would at once imply the inequality $M_1^n J \leq 2^n$ proved in \Go{\Here-33}{30.}, while it coincides with that inequality when $\lambda = 1$. For this case, then, the arguments there would already settle it. Next, in \Go{\Here-35}{32.} what was found to characterize the occurrence of equality in $M_1^n J \leq 2^n$\Sic{62} was that the smallest radial distance from the number lattice to a variable point attains the value $\frac{1}{2} M_1$ as its maximum. Now in particular the smallest radial distance from the number \Pg{193}lattice to the midpoint of the segment $\mathfrak{o}\mathfrak{p}_n$ is always $\frac{1}{2} S_n = \frac{1}{2} M_\lambda$. Thus the equation $M_1^n J = 2^n$ would require, above all, that $S_1 = \cdots = S_n$, that is, $\lambda = 1$; this particular fact would now also follow at once if inequality \FR{50-12}{(12)} holds.

In what follows we will first prove inequality \FR{50-12}{(12)} for $n = 2$. In this case, as is clear from the last observation in \Go{\Here-sub-50-III}{III}., we can always choose the lattice points $\mathfrak{p}_1$, $\mathfrak{p}_2$ at radial distances $S_1$, $S_2$ from $\mathfrak{o}$ in such a way that
\[\mathfrak{o} + v_1(\mathfrak{p}_1 - \mathfrak{o}) + v_2(\mathfrak{p}_2 - \mathfrak{o})\]
gives \emph{every} lattice point using \emph{integers} $v_1$, $v_2$, that is, \emph{the determinant formed from the coordinates of $\mathfrak{p}_1$ and $\mathfrak{p}_2$ turns out to be $= \pm 1$}. Now set $S(\mathfrak{o}\mathfrak{x}) = \varphi(v_1, v_2)$; then $\varphi(1, 0)$ gives the quantity $S_1$, $\varphi(0, 1)$ the quantity $S_2$, and among inequalities \FR{50-11}{(11)} are in particular the following:
\[\varphi(0, 1) \geq \varphi(1, 0), \quad \varphi(-1, 1) \geq \varphi(0, 1), \quad \varphi(1, 1) \geq \varphi(0, 1).\]
Since in place of $\mathfrak{p}_1$ we could just as well take the point $2\mathfrak{o} - \mathfrak{p}_1$ here, which would amount to replacing $v_1$ by $-v_1$, there is no restriction if we further assume $\varphi(1, 1) \geq \varphi(-1, 1)$.

By the properties of the $S(\mathfrak{a}\mathfrak{b})$, the function $\varphi(v_1, v_2)$ satisfies the relations
\[\begin{gathered} \varphi(-v_1, -v_2) = \varphi(v_1, v_2), \quad \varphi(y\beta_1, y\beta_2) = y\varphi(\beta_1, \beta_2), \\ \varphi(y\beta_1 - z\gamma_1, y\beta_2 - z\gamma_2) \geq y\varphi(\beta_1, \beta_2) - z\varphi(\gamma_1, \gamma_2)\end{gathered}\]
when $y > 0$ and $z > 0$. If we now let $t_1$, $t_2$ be \emph{positive} quantities, it follows that
\[\begin{gathered} \varphi(\pm t_1, 0) = t_1\varphi(1, 0), \quad \varphi(0, \pm t_2) = t_2\varphi(0, 1), \\ \varphi(\mp t_1, -t_2) = \varphi(\pm t_1, t_2),\end{gathered}\]
and we have further the following relations, each for the relative sizes of $t_1$ and $t_2$ given at its start:
\[\begin{array}{lll} t_1 > t_2, & \varphi(\pm t_1, t_2) & \geq t_1\varphi(\pm 1, 1) - (t_1 - t_2)\varphi(0, 1) \geq t_2\varphi(\pm 1, 1); \\ t_1 = t_2, & \varphi(\pm t_1, t_2) & = t_2\varphi(\pm 1, 1); \\ t_1 < t_2, & \varphi(\pm t_1, t_2) & \left\} \begin{array}{l} \geq t_2\varphi(\pm 1, 1) - (t_2 - t_1)\varphi(1, 0) \geq t_1\varphi(\pm 1, 1), \\ \geq t_2\varphi(0, 1) - t_1\varphi(1, 0) \geq (t_2 - t_1)\varphi(0, 1).\end{array}\right.\end{array}\]
Thus for \emph{integers} $v_1$, $v_2$ the value $\varphi(v_1, v_2)$ is \emph{first} always $\geq \varphi(1, 0)$ whenever $v_1$, $v_2$ are not both $= 0$, \emph{second} always $\geq \varphi(0, 1)$ whenever $v_2 \gtrless 0$, and \emph{third} always $\geq \varphi(-1, 1)$ whenever both $v_2 \gtrless 0$ and $v_1 \gtrless 0$.

\Pg{194}In this way the inequalities
\FA{50-13}\[\varphi(1, 1) \geq \varphi(-1, 1) \geq \varphi(0, 1) \geq \varphi(1, 0) \tag{13}\]
alone already imply that $\varphi(1, 0) = S_1$, that $\varphi(0, 1) = S_2$, and further that $\varphi(-1, 1) = S_3$ is a quantity fixed from the outset, for the function $S(\mathfrak{o}\mathfrak{x})$, with respect to the number lattice. These values $S_1$, $S_2$, $S_3$ are characterized by the following fact: if we consider any three lattice points different from $\mathfrak{o}$, no two of which lie on \emph{one} straight line with $\mathfrak{o}$, then their radial distances from $\mathfrak{o}$, arranged in order of size, are always $\geq S_1$, $\geq S_2$, $\geq S_3$, and in particular all three equality signs can hold here at once.

Now consider the region $\varphi(v_1, v_2) \leq S_2$; it has $\mathfrak{o}$ as its center, and it contains lattice points other than $\mathfrak{o}$ in its \emph{interior} only when $S_1 < S_2$, and then only on the line $v_2 = 0$. Now \emph{either} we have $-1 \leq v_2 \leq 1$ throughout this region. In this case all points of the region on the line $v_2 = 1$ are on the \emph{boundary}, and the region contains either a whole segment of this line or just the one point $v_1 = 0$, $v_2 = 1$; if $S(\mathfrak{o}\mathfrak{x}) \leq 1$ is everywhere convex, certainly only the latter is possible. \emph{Or} else the region $\varphi(v_1, v_2) \leq S_2$ also contains points for which $v_2 > 1$, so the line $v_2 = 1$ \emph{cuts through} it and has in common with it a segment on which $\varphi(v_1, v_2) = S_2$ only at the two endpoints. This segment must have $v_1 = 0$, $v_2 = 1$ as one endpoint and, if $\varphi(-1, 1) = S_2$, $v_1 = -1$, $v_2 = 1$ as the other endpoint, but it certainly contains no other lattice point; in this case we thus certainly have $\varphi(1, 1) > S_2$. Further, as we can see from the relations developed above, of the whole region $v_2 \geq 2$, at most the single point $v_1 = -1$, $v_2 = 2$ can belong to the region $\varphi(v_1, v_2) \leq S_2$ here; and this would require $\varphi(-1, 2) = \varphi(-1, 1) = \varphi(0, 1) = \varphi(1, 0)$ (and thus in particular $S_2 = S_1$), in which we recognize the special case investigated at the end of \Go{\Here-sub-50-III}{III}.

These arguments show, in passing, the following: if $S(\mathfrak{o}\mathfrak{x}) \leq 1$ is \emph{everywhere convex}, the second and first equality signs in \FR{50-13}{(13)} cannot hold at once; and all the integral substitutions with determinant $\pm 1$ that transform $\varphi(v_1, v_2)$ into a function again satisfying the conditions analogous to \FR{50-13}{(13)} are then these: $\begin{vmatrix} 1 & 0 \\ 0 & 1 \end{vmatrix}$, $\begin{vmatrix} -1 & 0 \\ 0 & -1 \end{vmatrix}$; in addition, if \Pg{195}the first equality sign in \FR{50-13}{(13)} holds, $\begin{vmatrix} 1 & 0 \\ 0 & -1 \end{vmatrix}$, $\begin{vmatrix} -1 & 0 \\ 0 & 1 \end{vmatrix}$; further, if the third equality sign in \FR{50-13}{(13)} holds, $\begin{vmatrix} 0 & 1 \\ 1 & 0 \end{vmatrix}$, $\begin{vmatrix} 0 & -1 \\ -1 & 0 \end{vmatrix}$; in addition, if the first \emph{and} third equality signs in \FR{50-13}{(13)} hold, $\begin{vmatrix} 0 & -1 \\ 1 & 0 \end{vmatrix}$, $\begin{vmatrix} 0 & 1 \\ -1 & 0 \end{vmatrix}$; further, if the second equality sign in \FR{50-13}{(13)} holds, $\begin{vmatrix} 1 & 1 \\ 0 & -1 \end{vmatrix}$, $\begin{vmatrix} -1 & -1 \\ 0 & 1 \end{vmatrix}$; and finally, if the second \emph{and} third equality signs in \FR{50-13}{(13)} hold, also $\begin{vmatrix} 1 & 1 \\ -1 & 0 \end{vmatrix}$, $\begin{vmatrix} -1 & -1 \\ 1 & 0 \end{vmatrix}$, $\begin{vmatrix} 0 & -1 \\ 1 & 1 \end{vmatrix}$, $\begin{vmatrix} 0 & 1 \\ -1 & -1 \end{vmatrix}$, $\begin{vmatrix} -1 & 0 \\ 1 & 1 \end{vmatrix}$, $\begin{vmatrix} 1 & 0 \\ -1 & -1 \end{vmatrix}$.\Sic{63}

The inequality $S_1^2 J \leq 4$ followed from the fact that the region $\varphi(v_1, v_2) \leq S_1$ contains no lattice point in its interior other than $\mathfrak{o}$ (see \Go{\Here-33}{30.}). Now let $S_1 < S_2$, and consider the region $\varphi\left(\frac{v_1}{S_1}, \frac{v_2}{S_2}\right) \leq 1$\Sic{64}. On the one hand, it agrees on the line $v_2 = 0$ with $\varphi(v_1, v_2) \leq S_1$; on the other hand, it comes from $\varphi(v_1, v_2) \leq S_2$ by taking, for each point $v_1 = \beta_1$, $v_2 = \beta_2$ of the latter region, the point $v_1 = \frac{S_1}{S_2}\beta_1$, $v_2 = \beta_2$, with the factor $\frac{S_1}{S_2} < 1$ here. From this and the observations made above, the region $\varphi\left(\frac{v_1}{S_1}, \frac{v_2}{S_2}\right) \leq 1$ will likewise contain no lattice point in its \emph{interior} other than $\mathfrak{o}$, and by the same general theorem it follows that $S_1 S_2 J \leq 4$, inequality \FR{50-12}{(12)} for $n = 2$.

We see further that if $S_1 < S_2$ and the region $\varphi\left(\frac{v_1}{S_1}, \frac{v_2}{S_2}\right) \leq 1$ is \emph{cut through} by $v_2 = 1$, there are only four lattice points on its boundary, namely $v_1, v_2 = \pm 1, 0;$ $0, \pm 1$; by \Go{\Here-35}{32.} we then even have $S_1 S_2 J < 4$. If, on the other hand, $-1 \leq v_2 \leq 1$ holds \emph{throughout} this region, let $v_1 + \tau v_2 = 1$ be a straight line through $v_1 = 1$, $v_2 = 0$ that does not cut through the region, as there always must be. Then $\varphi\left(\frac{v_1}{S_1}, \frac{v_2}{S_2}\right) \leq 1$ is wholly contained in the parallelogram $-1 \leq v_2 \leq 1$, $-1 \leq v_1 + \tau v_2 \leq 1$, and in $S_1 S_2 J \leq 4$ the equality sign can hold only if that region coincides with this parallelogram, \Pg{196}that is, if $\varphi(v_1, v_2)$ is identical with the maximum of the absolute values of $S_1 v_1 + \tau S_2 v_2$ and $S_2 v_2$.

A binary quadratic form $W = w_{11} x_1^2 + 2 w_{12} x_1 x_2 + w_{22} x_2^2$ has the character of a \emph{positive} form (see 49) if
\[w_{11} w_{22} - w_{12}^2 = D > 0\]
and $w_{11} > 0$. If we take the square root of such a form $W$ for $S(\mathfrak{o}\mathfrak{x})$, it follows from the last theorems that the form $W$ can be transformed by an integral substitution with determinant $\pm 1$ into a form $F = a_{11} y_1^2 + 2 a_{12} y_1 y_2 + a_{22} y_2^2$ that satisfies the conditions
\[a_{11} + 2 a_{12} + a_{22} \geq a_{11} - 2 a_{12} + a_{22} \geq a_{22} \geq a_{11}.\footnotemark{}\postdisplaypenalty10000 \]\footnotetext{Lagrange, 1773 (Werke, vol. III, p. 698).} Then $a_{11} = S_1^2$, $a_{22} = S_2^2$, $a_{11} - 2 a_{12} + a_{22} = S_3^2$, so this so-called \emph{reduced} form $F$ is uniquely determined; its integral transformations into itself can always be read off at once from the list above. Here we have $S_1 S_2 J < 4$, and this inequality means $a_{11} a_{22} < \left(\frac{4}{\pi}\right)^2 D$. More precisely, we find $a_{11} a_{22} \leq \frac{4}{3} D$\Sic{65} with the help of the identity
\[\frac{4}{3}(a_{11} a_{22} - a_{12}^2) = a_{11} a_{22} + \frac{1}{3}(a_{11} + 2 a_{12})(a_{11} - 2 a_{12}) + \frac{1}{3} a_{11}(a_{22} - a_{11}).\]

\setcounter{footnote}{0}\PaperStart{54}{51. Arithmetic of ellipsoids. Finiteness of class numbers for positive quadratic forms}
\SecTitle{51.}{Arithmetic of ellipsoids. Finiteness of class numbers for positive quadratic forms.}

Let $W = \sum w_{hk} x_h x_k$ $(h, k = 1, \ldots n)$ be a \emph{positive} quadratic form in the $n$ variables $x_1, \ldots x_n$, and let $D$ be its determinant. Take the \emph{ellipsoid} $W \leq 1$ as the gauge body for radial distances. By 40 the volume $J$ of this body is:
\[J = \frac{\left(\Gamma\left(\frac{1}{2}\right)\right)^n}{\Gamma\left(1 + \frac{n}{2}\right)} \cdot \frac{1}{\sqrt{D}}.\]

\AtKey{\Here-sub-51-I}I. Let $\mathfrak{p}_1, \ldots \mathfrak{p}_n$ be $n$ lattice points in $n$ independent directions from $\mathfrak{o}$, with the smallest radial distances $S_1, \ldots S_n$ from $\mathfrak{o}$ that this condition allows. Call the coordinates of $\mathfrak{p}_k$ $(k = 1, \ldots n)$ $p_1^{(k)}, \ldots p_n^{(k)}$, and let $P$ denote the substitution:
\[x_h = p_h^{(1)} v_1 + \cdots + p_h^{(n)} v_n \qquad (h = 1, \ldots n).\]
\Pg{197}By \Go{\Here-50}{47.} there is an upper bound, depending only on $n$, on the number of \emph{different} substitutions that can occur here as $P$.

Given $P$, we can now choose (and at this stage still in infinitely many ways) an integral substitution $Q$ \emph{with determinant $\pm 1$}:
\[x_h = q_h^{(1)} y_1 + \cdots + q_h^{(n)} y_n \qquad (h = 1, \ldots n),\]
so that the equations for $P^{-1}Q = C^{-1}$ take the special form
\[v_1 = \gamma_1^{(1)} y_1 + \cdots + \gamma_1^{(n)} y_n, \ldots v_n = \gamma_n^{(n)} y_n,\]
with the variables $y_1, \ldots y_{k-1}$ thus always absent from the expression for $v_k$ when $k > 1$.

Let the chosen substitution $Q$ take $W$ into the form $F$ in the variables $y_1, \ldots y_n$; the determinant of $F$ is then also $D$. By \Go{\Here-53}{50.} \FR{50-10}{(10)}, $S_h^2$ (for $h = 1, \ldots n$) is then always the \emph{minimum} of \emph{all} the values of $F$ at systems of integers $y_1, \ldots y_n$ in which at least one of the numbers $y_h, y_{h+1}, \ldots y_n$ is nonzero. In particular, we have
\FA{51-1}\[S_1^2 \leq \cdots \leq S_n^2, \tag{1}\]
and we always find $F \geq S_k^2$ when $y_1, \ldots y_n$ are integers and \emph{the last nonzero} one among them is $y_k$.

Now take for $F$ the representation given in \Go{\Here-sub-49-I}{49. I.}:
\[F = \eta_1^2 + \cdots + \eta_n^2,\]
where $\eta_1, \ldots \eta_n$ are linear forms and $\eta_h$ always contains only $y_h, y_{h+1}, \ldots y_n$, and form
\[F^* = \frac{\eta_1^2}{S_1^2} + \cdots + \frac{\eta_n^2}{S_n^2}.\]
Then go back by means of $Q^{-1}$ from this form to a form $W^*$ in the variables $x_1, \ldots x_n$. The volume of the ellipsoid $W^* \leq 1$ is then $S_1 \ldots S_n J$.

Now if $x_1, \ldots x_n$ represent any lattice point other than $\mathfrak{o}$, the corresponding values $y_1, \ldots y_n$ given by $Q$ are always integers and are not all zero. If, say, $y_k$ is the last nonzero number among them, then when $k < n$ the quantities $\eta_{k+1}, \ldots \eta_n$ are also all zero for this point. Thus for this point we have $F = \eta_1^2 + \cdots + \eta_k^2 \geq S_k^2$, and then by \FR{51-1}{(1)}:
\[W^* = F^* = \frac{\eta_1^2}{S_1^2} + \cdots + \frac{\eta_k^2}{S_k^2} \geq \frac{\eta_1^2 + \cdots + \eta_k^2}{S_k^2}\Sic{66} \geq 1.\]
\Pg{198}\emph{Thus the ellipsoid $W^* \leq 1$ contains no lattice point other than $\mathfrak{o}$ in its interior}; by \Go{\Here-43}{40.} the volume of this ellipsoid must therefore be $< 2^n$. This gives the inequality:
\FA{51-2}\[S_1 \ldots S_n J < 2^n. \tag{2}\]

\AtKey{\Here-sub-51-II}II. Let the substitution $P$ take the form $W$ into $\Phi = \sum a_{hk} v_h v_k$. Then $a_{hh} = S_h^2$ ($h = 1, \ldots n$), so that
\FA{51-3}\[0 < a_{11} \leq \cdots \leq a_{nn}, \tag{3}\]
and \FR{51-2}{(2)} becomes
\FA{51-4}\[a_{11} \ldots a_{nn} < \left( \frac{2^n \Gamma\left(1 + \frac{n}{2}\right)}{\left(\Gamma\left(\frac{1}{2}\right)\right)^n} \right)^2 D. \tag{4}\]
Next, by \Go{\Here-53}{50.} \FR{50-11}{(11)}, in particular $\Phi \geq a_{kk}$ always holds if $v_1, \ldots v_n$ are integers and $v_k$ is the \emph{last} of them that is nonzero. Now take $v_k = 1$, $v_h = \mp 1$ ($h < k$), and, if $n > 2$, set the rest of the arguments $v_1, \ldots v_n$ equal to $0$. We find $a_{hh} \mp 2a_{hk} + a_{kk} \geq a_{kk}$, and hence
\FA{51-5}\[- a_{hh} \leq 2a_{hk} \leq a_{hh} \qquad (h < k). \tag{5}\]

Let $N$ be the absolute value of the determinant of $P$; then the determinant of the form $\Phi$ is $DN^2$, and by \Go{\Here-52}{49.} \FR{49-4}{(4)} we have
\FA{51-6}\[a_{11} \ldots a_{nn} \geq DN^2. \tag{6}\]
Combining this inequality with \FR{51-4}{(4)} gives
\FA{51-7}\[N < \frac{2^n \Gamma\left(1 + \frac{n}{2}\right)}{\left(\Gamma\left(\frac{1}{2}\right)\right)^n}. \tag{7}\]
Thus, whatever the number $n$ of variables, the number $N$ can take only a finite number of values, as was already shown more generally in \Go{\Here-53}{50.}

Now by \Go{\Here-sub-50-III}{50. III.} we can in particular choose the above substitution $Q$ with determinant $\pm 1$ for the substitution $P$ in such a way, \emph{and now in only one way}, that the coefficients in $P^{-1}Q = C^{-1}$ also satisfy the further conditions:
\[0 < \gamma_h^{(h)}, \quad 0 \leq \gamma_h^{(k)} < \gamma_h^{(h)}, \quad h < k \qquad (h, k = 1, \ldots n).\]
We will assume this choice of $C^{-1}$ from now on. Since $C = Q^{-1}P$ has all its coefficients integral, these include the values $\frac{1}{\gamma_h^{(h)}}$, and $N$ is the determinant of $C$, the quantities $\gamma_h^{(h)}$ are certainly all $\leq 1$, and moreover all the products $N\gamma_h^{(k)}$ \Pg{199}are integers $\geq 0$ and $\leq N$. These facts together with inequality \FR{51-7}{(7)} show that, for each value of $n$, only a \emph{finite} number of different substitutions are possible from the outset for $C^{-1}$.

\AtKey{\Here-sub-51-III}III. By a \emph{class} of positive quadratic forms we understand the totality of forms that arise from \emph{one} such form by all possible integral substitutions with determinant $\pm 1$; any form in the class may serve equally well as the starting form. The forms $W$ and $F$ above thus belong to \emph{one} class.

A form $W$ is called \emph{integral} if all its coefficients $w_{hk}$ are integers. If the form $W$ above is integral, the same holds for the form $\Phi = \bar{P}WP$. As \emph{positive} integers, $a_{11}, \ldots a_{nn}$ must then all be $\geq 1$, and in view of this the inequalities \FR{51-4}{(4)} and \FR{51-5}{(5)} alone show that, as soon as the value of $D$ is given, only a \emph{finite} number of different systems of integers are possible for the quantities $a_{hk}$. Thus, on the one hand, the number of \emph{different forms $\Phi$} arising from all the integral forms $W$ that exist with a given determinant $D$ is \emph{finite}; on the other hand, from these forms $\Phi$, by just a \emph{finite} number of \emph{substitutions} $C^{-1}$, we get forms $F$ from all the classes $W$. This gives the theorem:

{\itshape For every positive number $D$ there is only a finite number of classes of integral positive quadratic forms in $n$ variables with determinant $D$.\par}

Mr. Hermite was the first to prove this theorem for an arbitrary number $n$ of variables, in his letters to Jacobi\footnote{Crelle's Journal, vol. 40, pp. 261--315.}, by establishing certain inequalities for positive quadratic forms. These are similar to the relations developed here in the way the coefficients of the forms enter into them, but less sharp in their numerical constants.

\setcounter{footnote}{0}\PaperStart{55}{52. Calculating a volume by successive integrations}
\SecTitle{52.}{Calculating a volume by successive integrations.}

Just as the proof of the inequality $M^n J \leq 2^n$ in \Go{\Here-33}{30.} was intimately bound up with the considerations that gave rise \Pg{200}to the very notion of volume, so the general proof of the inequality $M_1^{\nu_1} \ldots M_\lambda^{\nu_\lambda} J \leq 2^n$ rests chiefly on a special way of expressing the volume $J$; we will first develop the lemmas needed for it.

Let the manifold of all points $x_1, \ldots x_n$ be denoted by $\mathfrak{X}$. The following two properties already characterize a given set of points $\mathfrak{P}$ as a \emph{nowhere concave body} in $\mathfrak{X}$:

{\itshape 1\textsuperscript{0} that a straight line always has either no point, one point, or a segment of points in common with the set,\par}

2\textsuperscript{0} \emph{that there are some $n + 1$ points in the set that do not all lie in one plane.} For with any such $n + 1$ points, the set, by 1\textsuperscript{0}, at once contains the whole \emph{cell} (see \Go{\Here-12}{9.}) determined by those points as vertices, and so in any case has an \emph{interior} (see 11). Now if $\mathfrak{c}$ is any interior point of $\mathfrak{P}$, and we consider property 1\textsuperscript{0} at first only for the straight lines through $\mathfrak{c}$, we see precisely that there exist definite radial distances $S(\mathfrak{a}\mathfrak{b})$ for which $\mathfrak{P}$ is the body $S(\mathfrak{c}\mathfrak{x}) \leq 1$ (see 7). But 1\textsuperscript{0} also contains the further property: 3\textsuperscript{0} \emph{that as soon as two points belong to $\mathfrak{P}$, every point of the segment joining them also belongs to $\mathfrak{P}$}, and so (see 8) the $S(\mathfrak{a}\mathfrak{b})$ introduced here are \emph{concordant}, and hence $\mathfrak{P}$ is a nowhere concave body (see 17).

If a set of points $\mathfrak{P}$ has property 1\textsuperscript{0} but not also 2\textsuperscript{0}, begin by choosing a first point in it, $\mathfrak{p}$. The set may consist of just this one point. Otherwise we can choose in $\mathfrak{P}$ a definite \emph{maximum} number $m$ of points in \emph{independent} directions from $\mathfrak{p}$, and now necessarily $m < n$. Let $\mathfrak{p}_1, \ldots \mathfrak{p}_m$ be such points. Then the set $\mathfrak{P}$ lies entirely in the manifold through $\mathfrak{p}, \mathfrak{p}_1, \ldots \mathfrak{p}_m$ (see \Go{\Here-49}{46.}) and so in this case has \emph{no interior} in $\mathfrak{X}$. Form the matrix of the relative coordinates of the points $\mathfrak{p}_1, \ldots \mathfrak{p}_m$ with respect to $\mathfrak{p}$. Suppose, for example, that among the determinants of order $m$ of this matrix the one corresponding to the coordinates $x_1, \ldots x_m$ is nonzero. The manifold just described can then be characterized by a definite set of $n - m$ equations
\[x_{m+1} = a_{m+1} + a_{m+1}^{(1)} x_1 + \cdots + a_{m+1}^{(m)} x_m, \ldots x_n = a_n + a_n^{(1)} x_1 + \cdots + a_n^{(m)} x_m,\]
so that any point in it is given by its \Pg{201}coordinates $x_1, \ldots x_m$ alone, which may vary without restriction. Now by 1\textsuperscript{0} and 2\textsuperscript{0} the systems $x_1, \ldots x_m$ belonging to points of $\mathfrak{P}$ form a nowhere concave body in the manifold of all systems $x_1, \ldots x_m$.

If we go back to the results of \Go{\Here-9}{6.} and \Go{\Here-14}{11.}, it is now clear that property 1\textsuperscript{0} by itself entails, besides 3\textsuperscript{0}, two further properties: 4\textsuperscript{0} \emph{that the given set is a closed set of points}, and 5\textsuperscript{0} that there is an upper bound for the spans of the points in it from the point $\mathfrak{o}$, or, what amounts to the same thing, \emph{that there are lower as well as upper bounds for the values of the coordinates $x_1, \ldots x_n$ in it.} On the other hand, it is clear at once that 5\textsuperscript{0}, 4\textsuperscript{0}, and 3\textsuperscript{0}, conversely, imply property 1\textsuperscript{0} in full, so that 1\textsuperscript{0} means exactly the same thing as the \emph{totality of 3\textsuperscript{0}, 4\textsuperscript{0}, and 5\textsuperscript{0}}.

\AtKey{\Here-sub-52-I}I. Let $f(x_1, \ldots x_n)$ be any function satisfying the following conditions:
\FA{52-I}\[\begin{gathered} f(x_1, \ldots x_n) > 0, \text{ unless } x_1 = 0, \ldots x_n = 0 \text{; } f(0, \ldots 0) = 0; \\ f(tx_1, \ldots tx_n) = tf(x_1, \ldots x_n), \text{ if } t > 0 \text{;}\end{gathered} \tag{I}\]
\FA{52-II}\[f(x_1 + y_1, \ldots x_n + y_n) \leq f(x_1, \ldots x_n) + f(y_1, \ldots y_n). \tag{II}\]
Then $f(x_1, \ldots x_n)$ is always a \emph{continuous} function of $x_1, \ldots x_n$ (see 4), and consequently there is always a \emph{positive} factor $g$ that satisfies the $n$ inequalities
\FA{52-1}\[g \operatorname{abs} x_h \leq f(x_1, \ldots x_n) \qquad (h = 1, \ldots n) \tag{1}\]
for \emph{every} possible system of values $x_1, \ldots x_n$ (see \Go{\Here-9}{6.} and \Go{\Here-27}{24.}). The region defined by $f(x_1, \ldots x_n) \leq 1$ now represents \emph{the most general nowhere concave body} with $\mathfrak{o}$ in its interior. Let this region be denoted by $\mathfrak{K}$ and its boundary by $\mathfrak{F}$, and introduce also the radial distances $S(\mathfrak{a}\mathfrak{b})$ for which $\mathfrak{K}$ is the gauge body.

Let $m$ now be any number $< n$, and for each point $\mathfrak{x}$ split the coordinates $x_1, \ldots x_n$ into two groups: $x_1, \ldots x_m$ and $x_{m+1}, \ldots x_n$. Call these the \emph{first} and \emph{second projection} of $\mathfrak{x}$, and denote them by $\mathfrak{x}'$ and $\mathfrak{x}''$; for the point $\mathfrak{x}$ itself we will then also write $\mathfrak{x}', \mathfrak{x}''$. Let $\mathfrak{X}'$ and $\mathfrak{X}''$ stand for the manifold of all systems of values of $x_1, \ldots x_m$ and that of all systems of values of $x_{m+1}, \ldots x_n$, respectively, and define the notions of \emph{cube, span, direction, straight line, segment, translation, dilatation, center, closed set, interior, exterior, boundary, nowhere concave body, volume} “in $\mathfrak{X}'$” and “in $\mathfrak{X}''$” simply \Pg{202}by putting \emph{only} $x_1, \ldots x_m$ or \emph{only} $x_{m+1}, \ldots x_n$ in place of $x_1, \ldots x_n$ in the earlier formulation of the analogous notions for the manifold $\mathfrak{X}$.

So, for example, if $a_1, \ldots a_n$ or $\mathfrak{a}$, and $b_1, \ldots b_n$ or $\mathfrak{b}$, denote two points, the \emph{span} from $\mathfrak{a}'$ to $\mathfrak{b}'$ \emph{in} $\mathfrak{X}'$ is to mean the maximum of the absolute values of $b_1 - a_1, \ldots b_m - a_m$, and the \emph{span} from $\mathfrak{a}''$ to $\mathfrak{b}''$ \emph{in} $\mathfrak{X}''$ the maximum of the absolute values of $b_{m+1} - a_{m+1}, \ldots b_n - a_n$. Let these spans be denoted by $E'(\mathfrak{a}'\mathfrak{b}')$ and $E''(\mathfrak{a}''\mathfrak{b}'')$; the span $E(\mathfrak{a}\mathfrak{b})$ in $\mathfrak{X}$ is then the maximum of these two spans.

If $\mathfrak{C}'$ denotes a set of first projections $\mathfrak{c}'$ and $\mathfrak{C}''$ a set of second projections $\mathfrak{c}''$, let $\mathfrak{C}', \mathfrak{C}''$ mean the set of all possible points $\mathfrak{c}', \mathfrak{c}''$ formed from them. In this sense we may write, for example, $\mathfrak{X} = \mathfrak{X}', \mathfrak{X}''$. Finally, a homogeneous \emph{linear equation} with the same sum of coefficients on each side, \emph{between} several \emph{systems} $\mathfrak{x}'$ (\emph{or systems} $\mathfrak{x}''$), is to mean, in the sense of \Go{\Here-49}{46.} \FR{46-2}{(2)}, the equation with the same coefficients between the corresponding points $\mathfrak{x}', \mathfrak{o}''$ (or the points $\mathfrak{o}', \mathfrak{x}''$). With this in mind, when $\mathfrak{a}', \mathfrak{b}', \mathfrak{C}'$ have the same meaning as before, we may understand by $\mathfrak{C}' + \mathfrak{b}' - \mathfrak{a}'$ the set of all the systems $\mathfrak{c}' + \mathfrak{b}' - \mathfrak{a}'$.

Now write $f(x_1, \ldots x_n) = S(\mathfrak{o}\mathfrak{x}) = \varphi(\mathfrak{x}', \mathfrak{x}'')$. If we hold the system $\mathfrak{x}'' = \mathfrak{c}''$ (or $x_{m+1} = c_{m+1}, \ldots x_n = c_n$) fixed, then $\varphi(\mathfrak{x}', \mathfrak{c}'')$ is a continuous function of the coordinates $x_1, \ldots x_m$ that are still variable. If $\mathfrak{c}'$ is then any given first projection, by \FR{52-1}{(1)} we can certainly have $\varphi(\mathfrak{x}', \mathfrak{c}'') \leq \varphi(\mathfrak{c}', \mathfrak{c}'')$ only if $x_1, \ldots x_m$ all have absolute values $\leq \frac{\varphi(\mathfrak{c}', \mathfrak{c}'')}{g}$. This condition defines a cube in $\mathfrak{X}'$, and in this cube $\varphi(\mathfrak{x}', \mathfrak{c}'')$, being continuous, has a definite minimum by \Go{\Here-25}{22.} This minimum is then the \emph{least} value of $\varphi(\mathfrak{x}', \mathfrak{c}'')$ when $\mathfrak{x}'$ is \emph{allowed to vary arbitrarily}, and is to be denoted by $f''(c_{m+1}, \ldots c_n)$ or $S''(\mathfrak{o}''\mathfrak{c}'')$ or else $\psi(\mathfrak{c}'')$.

From \FR{52-I}{(I)} we read off at once the corresponding conditions for this function:
\[\begin{gathered} f''(x_{m+1}, \ldots x_n) > 0, \text{ unless } x_{m+1} = 0, \ldots x_n = 0 \text{; } f''(0, \ldots 0) = 0; \\ f''(tx_{m+1}, \ldots tx_n) = tf''(x_{m+1}, \ldots x_n), \text{ if } t > 0 \text{.}\end{gathered}\]
If now $x_{m+1}, \ldots x_n$ and $y_{m+1}, \ldots y_n$ are any two second projections, we can always find first projections $x_1, \ldots x_m$ and $y_1, \ldots y_m$ for them \Pg{203}such that
\[f(x_1, \ldots x_n) = f''(x_{m+1}, \ldots x_n), \; f(y_1, \ldots y_n) = f''(y_{m+1}, \ldots y_n).\]
Now by the meaning of $f''$ we always have, for arbitrary values of $x_1 + y_1, \ldots x_n + y_n$,
\[f''(x_{m+1} + y_{m+1}, \ldots x_n + y_n) \leq f(x_1 + y_1, \ldots x_n + y_n),\]
so \FR{52-II}{(II)} gives the relation:
\[f''(x_{m+1} + y_{m+1}, \ldots x_n + y_n) \leq f''(x_{m+1}, \ldots x_n) + f''(y_{m+1}, \ldots y_n).\]
Thus the region $f''(x_{m+1}, \ldots x_n) \leq 1$ is itself a nowhere concave body in $\mathfrak{X}''$, and one with the system $\mathfrak{o}''$, that is, $x_{m+1} = 0, \ldots x_n = 0$, in its interior. Let this region be denoted by $\mathfrak{K}''$.

Now for a projection $\mathfrak{c}''$ there is a point of $\mathfrak{K}$ in the set of points $\mathfrak{X}', \mathfrak{c}''$ if and only if there is a system $\mathfrak{x}'$ for which $\varphi(\mathfrak{x}', \mathfrak{c}'') \leq 1$, that is, if $\psi(\mathfrak{c}'') \leq 1$. Thus $\mathfrak{K}''$ \emph{consists} precisely \emph{of all the} distinct \emph{projections $\mathfrak{x}''$ that occur among the points of $\mathfrak{K}$.}

Let $\mathfrak{c}''$ now denote any system in $\mathfrak{K}''$. In each case denote by $\mathfrak{K}'(\mathfrak{c}'')$ the set of systems $\mathfrak{x}'$ for which $\mathfrak{x}', \mathfrak{c}''$ is a point of $\mathfrak{K}$; by the convention introduced above, the set of the points of $\mathfrak{K}$ in question will then be expressed by $\mathfrak{K}'(\mathfrak{c}''), \mathfrak{c}''$. If we consider property 1\textsuperscript{0} of the body $\mathfrak{K}$ specifically for the straight lines lying in the manifold $\mathfrak{X}', \mathfrak{c}''$, we see that the region $\mathfrak{K}'(\mathfrak{c}'')$ has precisely the property corresponding to 1\textsuperscript{0} for the straight lines of the manifold $\mathfrak{X}'$. Thus $\mathfrak{K}'(\mathfrak{c}'')$ will be a nowhere concave body in $\mathfrak{X}'$ whenever this region has an \emph{interior} in $\mathfrak{X}'$. This will always be the case as soon as $\mathfrak{c}''$ is a system in the \emph{interior} of $\mathfrak{K}''$, so that $\psi(\mathfrak{c}'') < 1$; for then there is certainly a system $\mathfrak{c}'$ corresponding to $\mathfrak{c}''$ for which $\varphi(\mathfrak{c}', \mathfrak{c}'') = \psi(\mathfrak{c}'')$ and the value is therefore $< 1$, so that $\mathfrak{c}', \mathfrak{c}''$ is an interior point of $\mathfrak{K}$. This plainly means that the system $\mathfrak{c}'$ is an interior system of $\mathfrak{K}'(\mathfrak{c}'')$ in $\mathfrak{X}'$. If, however, $\mathfrak{c}''$ belongs to the \emph{boundary} of $\mathfrak{K}''$, so that $\psi(\mathfrak{c}'') = 1$, the region $\mathfrak{K}'(\mathfrak{c}'')$ may equally well have no interior in $\mathfrak{X}'$.

We can make the following further observation about the points on the \emph{boundary} of $\mathfrak{K}$, that is, on the surface $\mathfrak{F}$. Suppose first that $\mathfrak{c}''$ is an \emph{interior} system of $\mathfrak{K}''$. Then there are certainly systems $\mathfrak{c}'$ for which $\varphi(\mathfrak{c}', \mathfrak{c}'') < 1$; in each such case, as just noted, $\mathfrak{c}', \mathfrak{c}''$ is an interior point of $\mathfrak{K}$ and $\mathfrak{c}'$ an interior system of $\mathfrak{K}'(\mathfrak{c}'')$. If, on the other hand, for the same $\mathfrak{c}''$ we have a system $\mathfrak{f}'$ such that $\varphi(\mathfrak{f}', \mathfrak{c}'') = 1$, so that $\mathfrak{f}', \mathfrak{c}''$ is a point of $\mathfrak{F}$, take in addition any \Pg{204}system $\mathfrak{c}'$ for which $\varphi(\mathfrak{c}', \mathfrak{c}'') < 1$. Then already along the straight line through $\mathfrak{c}', \mathfrak{c}''$ and $\mathfrak{f}', \mathfrak{c}''$, the point $\mathfrak{f}', \mathfrak{c}''$ is seen to belong to the \emph{boundary} of $\mathfrak{K}$, and this immediately shows that $\mathfrak{f}'$ also belongs to the boundary of $\mathfrak{K}'(\mathfrak{c}'')$ in $\mathfrak{X}'$. So when $\psi(\mathfrak{c}'') < 1$, the points in $\mathfrak{K}'(\mathfrak{c}''), \mathfrak{c}''$ belonging to the surface $\mathfrak{F}$ come exactly from the boundary of $\mathfrak{K}'(\mathfrak{c}'')$ in $\mathfrak{X}'$. --- If, secondly, $\mathfrak{f}''$ is a system on the \emph{boundary} of $\mathfrak{K}''$ and $\mathfrak{f}'$ is then any system in $\mathfrak{K}'(\mathfrak{f}'')$, it always follows from
\[1 \geq \varphi(\mathfrak{f}', \mathfrak{f}'') \geq \psi(\mathfrak{f}'')\Sic{67} = 1\]
that $\varphi(\mathfrak{f}', \mathfrak{f}'') = 1$, and so $\mathfrak{f}', \mathfrak{f}''$ always belongs to $\mathfrak{F}$. Thus in the case $\psi(\mathfrak{f}'') = 1$, every point of $\mathfrak{K}'(\mathfrak{f}''), \mathfrak{f}''$ belongs to $\mathfrak{F}$.

\AtKey{\Here-sub-52-II}II. Take any \emph{net} $\mathfrak{N}$ of cubes with edge $\delta$ in the manifold $\mathfrak{X}$ (see \Go{\Here-26}{23.}). Let $q_1, \ldots q_n$ be the center of one of these cubes; then $q_1 + l_1\delta, \ldots q_n + l_n\delta$, for the different systems of integers $l_1, \ldots l_n$, gives the centers of all the cubes in the net.

Now let $A$ denote the \emph{number, multiplied by $\delta^n$,} of all the cubes of $\mathfrak{N}$ in which \emph{every} point is an \emph{interior} point of $\mathfrak{K}$; there need not be any such cubes at all in $\mathfrak{N}$, in which case we set $A = 0$. Let $\mathfrak{A}$ further denote the \emph{region} made up of the cubes just specified, if there are any such cubes at all, and let $\mathfrak{A}_0$ then be the region made up of all the other cubes of $\mathfrak{N}$; if, however, $A = 0$, let $\mathfrak{A}_0$ mean the entire manifold $\mathfrak{X}$. Next let $\mathfrak{U}$ be the region made up of all the cubes of $\mathfrak{N}$ that contain \emph{at least one} point of $\mathfrak{K}$, and $U$ the number of these cubes multiplied by $\delta^n$. Finally, let $\mathfrak{U}_0$ be the region made up of all the cubes of $\mathfrak{N}$ not counted in $\mathfrak{U}$. Now vary the net $\mathfrak{N}$ so that $\delta$ decreases to zero (the point $q_1, \ldots q_n$ can be kept fixed or allowed to vary arbitrarily). Then, as was shown in \Go{\Here-28}{25.}, $A$ and $U$ both converge to one and the same definite positive limit $J$, the \emph{volume} of $\mathfrak{K}$.

In much the same way, by \Go{\Here-29}{26.} a definite volume belongs to any set of points formed by taking together all the distinct points of a \emph{finite number} of given \emph{nowhere concave bodies}, which may overlap in any way. A set of points formed this way is always \emph{closed} (see \Go{\Here-14}{11.}), and every point on its \emph{boundary} is also a \emph{point of accumulation} of \emph{interior} points. Now if of two such sets of points the first contains \Pg{205}the second \emph{without being identical to it}, there is certainly some point in the first that is exterior to the second and, by the remark just made, there is certainly also an \emph{interior} point of the first that is \emph{exterior} to the second. Thus there is also some cube that lies wholly in the first set but has no interior point belonging to the second, and the volume of the first set is now \emph{strictly greater} than that of the second by at least the volume of this cube.

Thus above $A$ is the volume of $\mathfrak{A}$ (provided there is a region $\mathfrak{A}$ at all), and we always have $J > A$; further, $U$ is the volume of $\mathfrak{U}$ and we always have $U > J$. We may also note that $\mathfrak{A}$ lies wholly in the interior and $\mathfrak{U}_0$ wholly in the exterior of $\mathfrak{K}$; every cube of $\mathfrak{A}_0$ contains at least one point of the exterior \emph{or} the boundary, and every cube of $\mathfrak{U}$ at least one point of the interior \emph{or} the boundary, of $\mathfrak{K}$. Finally, $\mathfrak{A}$ and $\mathfrak{A}_0$ have a common boundary, and so do $\mathfrak{U}_0$ and $\mathfrak{U}$. Neither $\mathfrak{A}$ nor $\mathfrak{U}_0$ contains a point of $\mathfrak{F}$; but every point of the boundary of $\mathfrak{A}$, and likewise of $\mathfrak{U}_0$, always has a span $\leq \delta$ from at least one point of $\mathfrak{F}$, as we can see by bearing in mind that a segment from an interior point of $\mathfrak{K}$ to an exterior point always passes through a point of $\mathfrak{F}$.

Take now any cube of $\mathfrak{N}$, with center $q_1 + l_1\delta, \ldots q_n + l_n\delta$. All the points $\mathfrak{x}', \mathfrak{x}''$ of this cube arise when $\mathfrak{x}'$ fills a certain cube with edge $\delta$ in $\mathfrak{X}'$ and $\mathfrak{x}''$, independently of $\mathfrak{x}'$, fills a certain cube with edge $\delta$ in $\mathfrak{X}''$ (namely the one with center $q_{m+1} + l_{m+1}\delta, \ldots q_n + l_n\delta$). From all the corresponding cubes for $\mathfrak{X}'$ and $\mathfrak{X}''$ we then get two quite definite nets of cubes $\mathfrak{N}'$ and $\mathfrak{N}''$ for these two manifolds $\mathfrak{X}'$ and $\mathfrak{X}''$.

Now first, for the net $\mathfrak{N}''$, let the symbols $\mathfrak{A}''$ and $\mathfrak{U}''$ mean for the region $\mathfrak{K}''$ what $\mathfrak{A}$ and $\mathfrak{U}$ mean for the body $\mathfrak{K}$ with respect to the net $\mathfrak{N}$. Further, let $A''$ and $U''$ denote the numbers of cubes from $\mathfrak{N}''$ to be included in the regions $\mathfrak{A}''$ and $\mathfrak{U}''$, multiplied by $\delta^{n-m}$. Finally, let $\mathfrak{d}''$ run through all the centers of cubes from $\mathfrak{N}''$ (that is, systems $\mathfrak{x}''$ of the form $q_{m+1} + l_{m+1}\delta, \ldots q_n + l_n\delta$ with integers $l_{m+1}, \ldots l_n$) that are found in the \emph{interior} of $\mathfrak{K}''$, and let $j''$ be the number of such distinct systems $\mathfrak{d}''$. In any case, $A'' \leq j''\delta^{n-m} \leq U''\Sic{68}$. Given the nature of $\mathfrak{K}''$ established in \Go{\Here-sub-52-I}{I}., as $\delta$ \Pg{206}decreases to zero, $A''$ and $U''$, and hence also $j''\delta^{n-m}$, all three converge to a definite positive limit $J''$, the volume of $\mathfrak{K}''$ in $\mathfrak{X}''$.

Likewise, if $\mathfrak{c}''$ is any system in $\mathfrak{K}''$, we find that the region $\mathfrak{K}'(\mathfrak{c}'')$ always has a definite volume in $\mathfrak{X}'$. For this region $\mathfrak{K}'(\mathfrak{c}'')$ with respect to the net $\mathfrak{N}'$, give the symbols $A'(\mathfrak{c}'')$, $\mathfrak{A}'(\mathfrak{c}'')$, $\mathfrak{A}_0'(\mathfrak{c}'')$; $U'(\mathfrak{c}'')$, $\mathfrak{U}'(\mathfrak{c}'')$, $\mathfrak{U}_0'(\mathfrak{c}'')$ the same meanings as the symbols $A$, $\mathfrak{A}$, $\mathfrak{A}_0$; $U$, $\mathfrak{U}$, $\mathfrak{U}_0$ had for the body $\mathfrak{K}$ with respect to the net $\mathfrak{N}$. In particular, $A'(\mathfrak{c}'')$ and $U'(\mathfrak{c}'')$ are to denote the numbers, multiplied by $\delta^m$, of cubes of $\mathfrak{N}'$ that go into $\mathfrak{A}'(\mathfrak{c}'')$ and $\mathfrak{U}'(\mathfrak{c}'')$, respectively. If $\mathfrak{c}''$ belongs to the \emph{interior} of $\mathfrak{K}''$, or to the boundary of $\mathfrak{K}''$ but with $\mathfrak{K}'(\mathfrak{c}'')$ still having an interior in $\mathfrak{X}'$, then as $\delta$ decreases to zero, $A'(\mathfrak{c}'')$ and $U'(\mathfrak{c}'')$ always converge to a definite \emph{positive} limit $J'(\mathfrak{c}'')$, and for each individual net $\mathfrak{N}'$\Sic{69} this limit always satisfies $A'(\mathfrak{c}'') < J'(\mathfrak{c}'') < U'(\mathfrak{c}'')$. But if $\mathfrak{c}''$ belongs to the boundary of $\mathfrak{K}''$ and $\mathfrak{K}'(\mathfrak{c}'')$ has no interior in $\mathfrak{X}'$, then on the one hand for each net $\mathfrak{N}''$ we always have $A'(\mathfrak{c}'') = 0$, and on the other hand $U'(\mathfrak{c}'')$ converges to zero as $\delta$ decreases to zero. In this case, therefore, the region $\mathfrak{K}'(\mathfrak{c}'')$ in $\mathfrak{X}'$ is to be assigned a volume $J'(\mathfrak{c}'') = 0$; for each individual net $\mathfrak{N}''$ we always have $J'(\mathfrak{c}'') < U'(\mathfrak{c}'')$.

Whenever $\mathfrak{c}', \mathfrak{c}''$ is the center of one of the cubes of $\mathfrak{N}$ that go into the \emph{region} $\mathfrak{A}$, $\mathfrak{c}''$ is certainly one of the systems denoted generally by $\mathfrak{d}''$ above, and $\mathfrak{c}'$ is then the center of one of the cubes of $\mathfrak{N}'$ that make up the corresponding region $\mathfrak{A}'(\mathfrak{c}'')$. On the other hand, take any one of the systems $\mathfrak{d}''$ above and choose $\mathfrak{c}'$ to be the center of one of the cubes of $\mathfrak{N}'$ that make up the corresponding region $\mathfrak{U}'(\mathfrak{d}'')$. Then $\mathfrak{c}', \mathfrak{d}''$ is certainly always the center of a cube of $\mathfrak{N}$ that is to be counted in the \emph{region} $\mathfrak{U}$. Thus we now have
\FA{52-2}\[A \leq \delta^{n-m} \sum A'(\mathfrak{d}''), \quad \delta^{n-m} \sum U'(\mathfrak{d}'') \leq U, \tag{2}\]
and at the same time
\FA{52-3}\[\delta^{n-m} \sum A'(\mathfrak{d}'') \leq \delta^{n-m} \sum J'(\mathfrak{d}'') \leq \delta^{n-m} \sum U'(\mathfrak{d}''). \tag{3}\]
The sums here are to be taken over all those $j''$ systems $\mathfrak{d}''$ of the form $q_{m+1} + l_{m+1}\delta, \ldots q_n + l_n\delta$ with integer values $l_{m+1}, \ldots l_n$ that lie in the \emph{interior} of $\mathfrak{K}''$. And, what is not unimportant, they could just as well be extended to all systems of this \Pg{207}kind found in $\mathfrak{K}''$, that is, in the interior \emph{or} on the boundary of $\mathfrak{K}''$. By these inequalities, as $\delta$ decreases to zero, the expression $\delta^{n-m} \sum J'(\mathfrak{d}'')$ (which depends only on the net $\mathfrak{N}''$) will now converge along with $A$ and $U$ to the volume $J$ of $\mathfrak{K}$. This result is usually stated as follows:

{\itshape The integral $\int dx_1 \ldots dx_n$ over $\mathfrak{K}$ can be calculated by integrating first with respect to $x_1, \ldots x_m$ and then with respect to $x_{m+1}, \ldots x_n$.\par}

\AtKey{\Here-sub-52-III}III. Let $\mathfrak{p}$ be a single point, and let $\mathfrak{q}$ vary arbitrarily in a closed set of points $\mathfrak{Q}$. Then by the theorem of \Go{\Here-25}{22.} there is always a definite \emph{minimum} among the values of the spans $E(\mathfrak{p}\mathfrak{q})$. Indeed, by the relation $E(\mathfrak{p}\mathfrak{q}) \geq E(\mathfrak{o}\mathfrak{q}) - E(\mathfrak{o}\mathfrak{p})$, as $E(\mathfrak{o}\mathfrak{q})$ grows beyond every bound, so does $E(\mathfrak{p}\mathfrak{q})$. Thus this holds even if there is \emph{no upper bound} for the spans $E(\mathfrak{o}\mathfrak{q})$ in $\mathfrak{Q}$. Let this minimum of $E(\mathfrak{p}\mathfrak{q})$ in $\mathfrak{Q}$ be denoted by $E(\mathfrak{p}\mathfrak{Q})$ (in \Go{\Here-15}{12.} the same notation was used in a somewhat different sense for particular sets $\mathfrak{Q}$). Further, since for two different points $\mathfrak{p}$ the quantity $E(\mathfrak{p}\mathfrak{Q})$ plainly cannot differ by more than the span between them, it is a \emph{continuous} function of the coordinates of $\mathfrak{p}$. Hence by \Go{\Here-25}{22.} it in turn has a definite \emph{minimum} in every closed set $\mathfrak{P}$ of points $\mathfrak{p}$ in which there is an upper bound for the spans $E(\mathfrak{c}\mathfrak{p})$. In particular, if $\mathfrak{P}$ and $\mathfrak{Q}$ are two closed sets of points \emph{that have no point in common and such that the spans from $\mathfrak{o}$ are bounded in at least one of them}, we can always give a quite definite \emph{positive minimum} for the spans from the points in $\mathfrak{P}$ to the points in $\mathfrak{Q}$.

Now let $\mathfrak{c}''$ be any fixed system in $\mathfrak{K}''$. Given any positive quantity $\iota$, we can certainly take the edge $\delta$ of the net $\mathfrak{N}$ so small that $A'(\mathfrak{c}'') > J'(\mathfrak{c}'') - \iota$ and $U'(\mathfrak{c}'') < J'(\mathfrak{c}'') + \iota$. --- First, the set of points $\mathfrak{U}_0'(\mathfrak{c}''), \mathfrak{c}''$ never contains a point of $\mathfrak{F}$, so there is a definite \emph{positive} minimum of the spans from this set to $\mathfrak{F}$. Let $\varepsilon$ be a positive quantity no greater than this minimum. Now if $\mathfrak{x}''$ is any system in $\mathfrak{K}''$ that also belongs to the region $E''(\mathfrak{c}''\mathfrak{x}'') < \varepsilon$, each cube that contributes to $\mathfrak{U}'(\mathfrak{x}'')$ contains at least one system $\mathfrak{x}'$ in $\mathfrak{K}'(\mathfrak{x}'')$. The corresponding \Pg{208}$\mathfrak{x}', \mathfrak{x}''$ is a point of $\mathfrak{K}$ with a span $< \varepsilon$ from the point $\mathfrak{x}', \mathfrak{c}''$; this last point therefore can never belong to $\mathfrak{U}_0'(\mathfrak{c}''), \mathfrak{c}''$, and so $\mathfrak{x}'$ is an interior system of $\mathfrak{U}'(\mathfrak{c}'')$. Thus every cube in $\mathfrak{U}'(\mathfrak{x}'')$ certainly belongs to $\mathfrak{U}'(\mathfrak{c}'')$ as well, so that $U'(\mathfrak{c}'') \geq U'(\mathfrak{x}'')$. From this we finally find
\FA{52-4}\[J'(\mathfrak{x}'') - J'(\mathfrak{c}'') < \iota, \tag{4}\]
as long as $\mathfrak{x}''$ lies in $\mathfrak{K}''$ and $E''(\mathfrak{c}''\mathfrak{x}'') < \varepsilon$.

Now let $\mathfrak{c}''$ be in particular an \emph{interior} system of $\mathfrak{K}''$. Then, secondly, the set of points $\mathfrak{A}'(\mathfrak{c}''), \mathfrak{c}''$ also never contains a point of $\mathfrak{F}$ (by one of the last remarks in \Go{\Here-sub-52-I}{I}.). Once again there is a definite \emph{positive} minimum for the spans from this set to $\mathfrak{F}$; let $\varepsilon$ now be a positive quantity no greater than this new minimum. Now if $\mathfrak{x}''$ is any system in the region $E''(\mathfrak{c}''\mathfrak{x}'') < \varepsilon$, and $\mathfrak{c}'$\Sic{70} denotes an arbitrary system in $\mathfrak{A}'(\mathfrak{c}'')$, then the point $\mathfrak{c}', \mathfrak{c}''$ always has a span $< \varepsilon$ from the point $\mathfrak{c}', \mathfrak{x}''$, so that the latter point must also be an interior point of $\mathfrak{K}$. To begin with, $\mathfrak{x}''$ is then in any case a system of $\mathfrak{K}''$, and $\mathfrak{A}'(\mathfrak{x}'')$ contains every system of $\mathfrak{A}'(\mathfrak{c}'')$, so that $A'(\mathfrak{x}'') \geq A'(\mathfrak{c}'')$. From this we finally find
\FA{52-5}\[J'(\mathfrak{x}'') - J'(\mathfrak{c}'') > - \iota, \tag{5}\]
as long as $E''(\mathfrak{c}''\mathfrak{x}'') < \varepsilon$.

In a certain respect this result can be extended even to systems $\mathfrak{c}''$ on the boundary of $\mathfrak{K}''$. Namely, let $\mathfrak{c}''$ and $\mathfrak{b}''$ be any two systems in $\mathfrak{K}''$ (so they may now belong just as well to the boundary of $\mathfrak{K}''$ as to its interior). Then any given third system on the segment $\mathfrak{b}''\mathfrak{c}''$ in $\mathfrak{X}''$ is represented by
\[\mathfrak{t}'' = t\mathfrak{b}'' + (1 - t)\mathfrak{c}''\]
with a value $t > 0$ and $< 1$. If we hold a system $\mathfrak{b}'$ in $\mathfrak{K}'(\mathfrak{b}'')$ fixed and let $\mathfrak{c}'$ instead range arbitrarily over the set $\mathfrak{K}'(\mathfrak{c}'')$, then by the nature of the body $\mathfrak{K}$ the system given by $\mathfrak{t}' = t\mathfrak{b}' + (1 - t)\mathfrak{c}'$ must always occur in the set $\mathfrak{K}'(\mathfrak{t}'')$. Thus for every value $t > 0$ and $< 1$ we certainly have:
\FA{52-6}\[J'(\mathfrak{t}'') \geq (1 - t)^m J'(\mathfrak{c}''). \tag{6}\]

Relations \FR{52-4}{(4)}, \FR{52-5}{(5)}, and \FR{52-6}{(6)} now show that \emph{the quantity $J'(\mathfrak{x}'')$ is a continuous function of the variables $x_{m+1}, \ldots x_n$ of $\mathfrak{x}''$ throughout the interior of $\mathfrak{K}''$, and also on any segment in $\mathfrak{K}''$}, even if the segment ends on the boundary of $\mathfrak{K}''$ or even lies wholly on it.

\AtKey{\Here-sub-52-IV}\Pg{209}IV. To close, let us make a few further remarks that will be used only \emph{after} the proof of the inequality $S_1 \ldots S_n J \leq 2^n$, in considering the further question of when equality holds in it.

Let $\mathfrak{b}''$ and $\mathfrak{c}''$ be any two systems in $\mathfrak{K}''$, and let $J'(\mathfrak{c}'') > 0$. Then the systems $x_1, \ldots x_m, t$ corresponding to all the points $\mathfrak{x}$ of $\mathfrak{K}$ for which $\mathfrak{x}''$ has the form $\mathfrak{t}'' = t\mathfrak{b}'' + (1 - t)\mathfrak{c}''$ and $0 \leq t \leq 1$ form (by $1^0$ and $2^0$) a nowhere concave body in the manifold of all possible systems $x_1, \ldots x_m, t$. Not only does \FR{52-6}{(6)} then hold, but by a theorem due to Mr. Brunn, a proof of which will be given later in \Go{\Here-60}{57.}, we always have the further-reaching inequality:
\FA{52-7}\[\sqrt[m]{J'(\mathfrak{t}'')} \geq t\Sic{71}\sqrt[m]{J'(\mathfrak{b}'')} + (1 - t)\sqrt[m]{J'(\mathfrak{c}'')}. \tag{7}\]

If we also have $J'(\mathfrak{b}'') = J'(\mathfrak{c}'')$, this inequality reduces to $J'(\mathfrak{t}'') \geq J'(\mathfrak{c}'')$. If we then require equality here even for just \emph{one} value $t$ that is $> 0$ and $< 1$, then, as will likewise be shown in \Go{\Here-60}{57.}, it is already necessary (and will then also be sufficient) that the regions $\mathfrak{K}'(\mathfrak{t}'')$ corresponding to the different systems $\mathfrak{t}''$ on the segment $\mathfrak{b}''\mathfrak{c}''$ can all be obtained by \emph{translations} in $\mathfrak{X}'$ of the one region $\mathfrak{K}'(\mathfrak{c}'')$.

From this last addition we can first decide \emph{under what circumstances the quantity $J'(\mathfrak{x}'')$} for the systems $\mathfrak{x}''$ \emph{in $\mathfrak{K}''$} is everywhere \emph{constant, $= J'(\mathfrak{o}'')$.} Namely, in that case \emph{every} region $\mathfrak{K}'(\mathfrak{x}'')$ must be obtainable by a \emph{translation} of $\mathfrak{K}'(\mathfrak{o}'')$. Now let $\mathfrak{b}''$ and $\mathfrak{c}''$ be any two systems in $\mathfrak{K}''$, and suppose that the corresponding regions $\mathfrak{K}'(\mathfrak{b}'')$ and $\mathfrak{K}'(\mathfrak{c}'')$ come from $\mathfrak{K}'(\mathfrak{o}'')$ by translations in $\mathfrak{X}'$ from $\mathfrak{o}'$ to certain systems $\mathfrak{b}'$ and $\mathfrak{c}'$, so that these two regions in $\mathfrak{X}'$ are identical with the sets $\mathfrak{K}'(\mathfrak{o}'') + \mathfrak{b}' - \mathfrak{o}'$ and $\mathfrak{K}'(\mathfrak{o}'') + \mathfrak{c}' - \mathfrak{o}'$, respectively. If $\mathfrak{t}'' = t\mathfrak{b}'' + (1 - t)\mathfrak{c}''$ $(0 < t < 1)$ is a third system on the segment $\mathfrak{b}''\mathfrak{c}''$, then by the nature of a nowhere concave body the set represented by
\[\mathfrak{K}'(\mathfrak{o}'') + t(\mathfrak{b}' - \mathfrak{o}') + (1 - t)(\mathfrak{c}' - \mathfrak{o}')\]
must always be contained in its entirety in $\mathfrak{K}'(\mathfrak{t}'')$. Now if the region $\mathfrak{K}'(\mathfrak{t}'')$ is also to come from a translation of $\mathfrak{K}'(\mathfrak{o}'')$, the translation can \emph{only be the one from $\mathfrak{o}'$ to $t\mathfrak{b}' + (1 - t)\mathfrak{c}'$}. For if we subject a given set in $\mathfrak{X}'$ in which the spans from $\mathfrak{o}'$ do not go beyond a definite bound to any \emph{actual} \Pg{210}translation in $\mathfrak{X}'$ (that is, not just the translation from $\mathfrak{o}'$ to $\mathfrak{o}'$), then for at least one of the $m$ coordinates $x_1, \ldots x_m$ both the lower and the upper bound in the set undergo an actual change, always by the same amount. Either the lower bound in question increases or the upper bound in question decreases; in either case the translated set would \emph{no longer} contain certain of its original systems.

Since $x_{m+1} = 0, \ldots x_n = 0$, or $\mathfrak{o}''$, is an interior system of $\mathfrak{K}''$, there are in $\mathfrak{K}''$, for every index $k = m + 1, \ldots n$, systems $\mathfrak{x}''$ in which only $x_k$ among the values $x_{m+1}, \ldots x_n$ is nonzero. Given such a system $\mathfrak{x}''$ with, say, $x_k = \xi_k$, use it to determine $\mathfrak{a}_k'$ so that the translation taking $\mathfrak{K}'(\mathfrak{o}'')$ to $\mathfrak{K}'(\mathfrak{x}'')$ is the one from $\mathfrak{o}'$ to $\mathfrak{o}' + \xi_k(\mathfrak{a}_k' - \mathfrak{o}')$. Then let $a_1^{(k)}, \ldots a_m^{(k)}$ be the values $x_1, \ldots x_m$ for $\mathfrak{a}_k'$. With the fact established just before this in mind, we will see at once that the last assertion of the following theorem is true; its first assertion is immediately clear:

Imagine a substitution
\FA{52-8}\[\begin{aligned} x_1 &= y_1 + a_1^{(m+1)} x_{m+1} + \cdots + a_1^{(n)} x_n, \\ \dots & \dots \\ x_m &= y_m + a_m^{(m+1)} x_{m+1} + \cdots + a_m^{(n)} x_n\end{aligned} \tag{8}\]
with arbitrary coefficients $a_h^{(k)}$ $(h = 1, \ldots m;\ k = m + 1, \ldots n)$, and take any nowhere concave body $\mathfrak{K}''$ in $\mathfrak{X}''$ and any nowhere concave body $\mathfrak{K}'(\mathfrak{o}'')$ in $\mathfrak{X}'$. Let $x_{m+1}, \ldots x_n$ run through all the systems in $\mathfrak{K}''$ and $y_1, \ldots y_m$, independently, through all the systems $x_1, \ldots x_m$ in $\mathfrak{K}'(\mathfrak{o}'')$. Then $x_1, \ldots x_n$ always traces out a nowhere concave body $\mathfrak{K}$ in $\mathfrak{X}$ for which $J'(\mathfrak{x}'')$ is constant throughout $\mathfrak{K}''$, \emph{and every nowhere concave body $\mathfrak{K}$ for which $J'(\mathfrak{x}'')$ is constant in $\mathfrak{K}''$ can be obtained by this procedure}, and always with just one choice of $\mathfrak{K}''$, $\mathfrak{K}'(\mathfrak{o}'')$, and the $a_h^{(k)}$.

Let $\mathfrak{K}$ again be an \emph{arbitrary} nowhere concave body, but now \emph{with $\mathfrak{o}$ as its center;} then $\mathfrak{K}''$ also has a center at $\mathfrak{o}''$ and $\mathfrak{K}'(\mathfrak{o}'')$ has one at $\mathfrak{o}'$. If we now arrange the systems $\mathfrak{x}''$ of $\mathfrak{K}''$ other than $\mathfrak{o}''$ in pairs $\mathfrak{b}''$, $\mathfrak{c}''$ with $\mathfrak{o}''$ as the center of the segment $\mathfrak{b}''\mathfrak{c}''$, the two corresponding sets of points $\mathfrak{K}'(\mathfrak{b}'')$, $\mathfrak{b}''$ and $\mathfrak{K}'(\mathfrak{c}'')$, $\mathfrak{c}''$ are always symmetric to each other with respect to $\mathfrak{o}$, so that $J'(\mathfrak{b}'') = J'(\mathfrak{c}'')$ always holds. Inequality \FR{52-7}{(7)} then gives $J'(\mathfrak{o}'') \geq J'(\mathfrak{c}'')$ in each \Pg{211}case. Thus for a body $\mathfrak{K}$ \emph{with $\mathfrak{o}$ as center}, $J'(\mathfrak{o}'')$ is always the \emph{maximum of all the values} $J'(\mathfrak{x}'')$ in $\mathfrak{K}''$.\Sic{72}

Next we find that the expression $\delta^{n-m} \sum J'(\mathfrak{d}'')$ considered in \FR{52-3}{(3)}, where the sum has $j''$ terms, is $\leq j'' \delta^{n-m} J'(\mathfrak{o}'')$\Sic{73}. Now as $\delta$ decreases to zero, the expression from \FR{52-3}{(3)} converges to the limit $J$, whereas $j'' \delta^{n-m}$ converges to $J''$, the volume of $\mathfrak{K}''$ in $\mathfrak{X}''$. This finally gives, for a body $\mathfrak{K}$ \emph{with center at $\mathfrak{o}$}, the inequality:
\FA{52-9}\[J \leq J'(\mathfrak{o}'') J''. \tag{9}\]

We can add that equality holds here only if $J'(\mathfrak{x}'')$ is constant $[= J'(\mathfrak{o}'')]$ throughout $\mathfrak{K}''$, so that $\mathfrak{K}$ has the special character described at \FR{52-8}{(8)}. For if there is a system $\mathfrak{c}''$ in $\mathfrak{K}''$ for which $J'(\mathfrak{c}'') < J'(\mathfrak{o}'')$, and $v'$ denotes any positive quantity $< J'(\mathfrak{o}'') - J'(\mathfrak{c}'')$, we can always find (see \FR{52-4}{(4)}) a whole cube lying in $\mathfrak{K}''$ for whose systems $\mathfrak{x}''$ we still have $J'(\mathfrak{x}'') \leq J'(\mathfrak{o}'') - v'$ throughout. Then if $v''$ is the volume of this cube in $\mathfrak{X}''$, the argument of \Go{\Here-sub-52-II}{II}. gives even $J'(\mathfrak{o}'') J'' \geq J + v'v''$.

\setcounter{footnote}{0}\PaperStart{56}{53. Proof of the new analytic-arithmetic inequality}
\SecTitle{53.}{Proof of the new analytic-arithmetic inequality.}

We will now at last prove in general the inequality stated in \Go{\Here-53}{50.} \FR{50-12}{(12)}:
\FA{53-1}\[S_1 \ldots S_n J \leq 2^n. \tag{1}\]
So let $n$ now be any number (provided only that it is $> 1$), and suppose arbitrary concordant and reversible radial distances $S(\mathfrak{a}\mathfrak{b})$ are given in the manifold of the $n$ coordinates $x_1, \ldots x_n$.

First find a system of $n$ lattice points $\mathfrak{p}_1, \ldots \mathfrak{p}_n$ in $n$ independent directions from $\mathfrak{o}$ for which the radial distances $S(\mathfrak{o}\mathfrak{p}_1), \ldots S(\mathfrak{o}\mathfrak{p}_n)$ are as small as possible in turn; the values of these radial distances are precisely the quantities $S_1, \ldots S_n$. Now consider the following. If $y_1, \ldots y_n$ are any $n$ homogeneous linear polynomials in $x_1, \ldots x_n$ \emph{with integer coefficients and with determinant $\pm 1$,} then, to begin with, the number lattice in $y_1, \ldots y_n$ is always exactly the same set of points as the number lattice in $x_1, \ldots x_n$. Moreover, every body that has a definite volume in $x_1, \ldots x_n$ always has exactly the same volume in $y_1, \ldots y_n$ (cf. 28). Thus all the quantities in inequality \FR{53-1}{(1)} retain for $y_1, \ldots y_n$ \emph{the} meaning they have \Pg{212}for $x_1, \ldots x_n$, and it would therefore suffice to prove the theorem expressed in \FR{53-1}{(1)} for the variables $y_1, \ldots y_n$. Now these new variables can be introduced in a special relation to the points $\mathfrak{p}_1, \ldots \mathfrak{p}_n$, for example in such a way as to carry out the \emph{reduction} of the number lattice with respect to the directions $\mathfrak{o}\mathfrak{p}_1, \ldots \mathfrak{o}\mathfrak{p}_n$ in the sense of \Go{\Here-49}{46.} For simplicity, suppose now \emph{that $x_1, \ldots x_n$ themselves are already the coordinates associated with the reduction just mentioned.} In particular, for the point $\mathfrak{p}_h$, with indices $h = 1, \ldots n - 1$, we will then always have $x_{h+1} = 0, \ldots x_n = 0$. This accompanying fact also accounts for essentially all that we will need from the assumption just made.

\AtKey{\Here-sub-53-I}I. Of the quantities $S_1, \ldots S_n$, let the first $\nu_1$, $\ldots$ the last $\nu_\lambda$ be equal within their respective groups, as was already assumed in \Go{\Here-50}{47.} Set $\mu_0 = 0$, $\mu_1 = \nu_1$, $\mu_2 = \nu_1 + \nu_2$, $\ldots$ and finally $\mu_\lambda = \nu_1 + \cdots + \nu_\lambda = n$, and then set
\[S_1 = \cdots = S_{\mu_1} = M_1, \ldots \quad S_{\mu_{\lambda-1}+1} = \cdots = S_{\mu_\lambda} = M_\lambda.\]
If $\lambda > 1$, we thus have $M_1 < \cdots < M_\lambda$. Now $M_1$ is the smallest of the radial distances from $\mathfrak{o}$ to \emph{all other} lattice points; further, if $\lambda > 1$, for $\varkappa = 1, \ldots \lambda - 1$ the quantity $M_{\varkappa+1}$ is always the smallest radial distance from $\mathfrak{o}$ to all lattice points \emph{outside the manifold through $\mathfrak{o}$, $\mathfrak{p}_1, \ldots \mathfrak{p}_{\mu_\varkappa}$;} and by our assumption about the coordinates $x_1, \ldots x_n$ this last manifold is defined simply by the equations $x_{\mu_\varkappa+1} = 0, \ldots x_n = 0$.

If $\mathfrak{a}$ and $\mathfrak{b}$ are points and $\mathfrak{C}$ is a set of points, the set of points that comes from $\mathfrak{C}$ by \emph{translation} from $\mathfrak{a}$ to $\mathfrak{b}$ can be denoted by $\mathfrak{C} + \mathfrak{b} - \mathfrak{a}$, in keeping with the notation introduced in \Go{\Here-49}{46.} If $\mathfrak{a}$ is a point, $\mathfrak{B}$ and $\mathfrak{C}$ are two sets of points, and $\mathfrak{b}$ and $\mathfrak{c}$ are points varying in those sets, then let $\mathfrak{C} + \mathfrak{B} - \mathfrak{a}$ mean the \emph{union} of all the corresponding sets of points $\mathfrak{C} + \mathfrak{b} - \mathfrak{a}$, that is, the set of all distinct points that can be represented in the form $\mathfrak{c} + \mathfrak{b} - \mathfrak{a}$ in at least one way.

When $\mathfrak{a}$ denotes a point and a set of points is denoted by a symbol with $(\mathfrak{a})$ added, for example $\mathfrak{C}(\mathfrak{a})$, let the set formed from the first by translation from $\mathfrak{a}$ to a new point $\mathfrak{b}$ be denoted simply by $\mathfrak{C}(\mathfrak{b})$. And if $\mathfrak{B}$ is a \emph{set} of points $\mathfrak{b}$, let $\mathfrak{C}(\mathfrak{B})$ then mean the \emph{union of all the bodies} $\mathfrak{C}(\mathfrak{b})$ (thus \Pg{213}the set $\mathfrak{C}(\mathfrak{a}) + \mathfrak{B} - \mathfrak{a}$, by the preceding convention).

For the given radial distances $S(\mathfrak{a}\mathfrak{b})$ let $G$ denote the quantity introduced in \Go{\Here-6}{3.} (\Go{\Here-p-4}{page 4}); by \Go{\Here-50}{47.} the quantities $M_1, \ldots M_\lambda$ are then all $\leq \frac{G}{n}$. And as in \Go{\Here-9}{6.} let $g$ be a \emph{positive lower} bound for all the distance coefficients $\frac{S(\mathfrak{a}\mathfrak{b})}{E(\mathfrak{a}\mathfrak{b})}$. Further, for $\varkappa = 1, \ldots \lambda$, denote the body $S(\mathfrak{o}\mathfrak{x}) \leq \frac{1}{2} M_\varkappa$ in each case by $\mathfrak{P}_\varkappa(\mathfrak{o})$.

Let $\mathfrak{G}$ mean the \emph{entire number lattice}, and $\mathfrak{g}$ an individual lattice point. Then $\mathfrak{P}_\varkappa(\mathfrak{G})$ means the union of all the bodies $\mathfrak{P}_\varkappa(\mathfrak{g})$, that is, the whole region of all points $\mathfrak{x}$ that have a radial distance $\leq \frac{1}{2} M_\varkappa$ from at least one lattice point.

\AtKey{\Here-sub-53-II}II. Let $\Omega$ now be any positive and \emph{odd} integer, and let $\mathfrak{h}$ run through just the lattice points that have a span $\leq \frac{\Omega}{2}$, or rather $\leq \frac{\Omega - 1}{2}$, from the origin $\mathfrak{o}$. These are the points for which each of the coordinates $x_1, \ldots x_n$ is equal to one of the $\Omega$ numbers $0, \pm 1, \ldots \pm \frac{\Omega - 1}{2}$; there are $\Omega^n$ such lattice points, and let $\mathfrak{H}$ denote their entire set. \emph{The investigation that follows now rests on examining the regions $\mathfrak{P}_1(\mathfrak{H}), \ldots \mathfrak{P}_\lambda(\mathfrak{H})$.} By the conventions of \Go{\Here-sub-53-I}{I}., $\mathfrak{P}_\varkappa(\mathfrak{H})$ means in each case the union of all $\Omega^n$ bodies $\mathfrak{P}_\varkappa(\mathfrak{h})$ for the $\Omega^n$ individual points $\mathfrak{h}$, while $\mathfrak{P}_\varkappa(\mathfrak{h})$ in turn means the body $S(\mathfrak{h}\mathfrak{x}) \leq \frac{1}{2} M_\varkappa$. By \Go{\Here-29}{26.} the entire region $\mathfrak{P}_\varkappa(\mathfrak{H})$ always has a definite volume, just as any individual body of this kind does.

If $\lambda > 1$, then for $\varkappa = 1, \ldots \lambda - 1$ the region $\mathfrak{P}_\varkappa(\mathfrak{H})$ always lies wholly in the interior of $\mathfrak{P}_{\varkappa+1}(\mathfrak{H})$; in all cases, then, $\mathfrak{P}_\lambda(\mathfrak{H})$ is the largest region under consideration here. Call the volume of $\mathfrak{P}_\lambda(\mathfrak{H})$ $\Pi_\lambda$. Since $M_\lambda \leq \frac{G}{n}$, and a radial distance $\leq \frac{G}{2n}$ from a point always implies a span $\leq \frac{G}{2ng}$ from it, $\mathfrak{P}_\lambda(\mathfrak{H})$ is contained wholly in the body of the spans
\[\leq \frac{\Omega - 1}{2} + \frac{G}{2ng}\]
\Pg{214}from the origin, and so we certainly have
\FA{53-2}\[\Pi_\lambda \leq \left(\Omega - 1 + \frac{G}{ng}\right)^n. \tag{2}\]

Second, it is clear that since $M_1$ is the smallest radial distance in the number lattice as a whole, any two bodies $\mathfrak{P}_1(\mathfrak{h})$ for different lattice points $\mathfrak{h}$ are always entirely distinct in their interior points. Now each such body has a volume $= \left(\frac{M_1}{2}\right)^n J$, where $J$ means the volume of the body $S(\mathfrak{o}\mathfrak{x}) \leq 1$; hence the volume of $\mathfrak{P}_1(\mathfrak{H})$ is $\Omega^n \left(\frac{M_1}{2}\right)^n J$. If $\lambda = 1$, this observation together with \FR{53-2}{(2)} is already quite enough to deduce inequality \FR{53-1}{(1)}; but if $\lambda > 1$, to reach this goal we must still relate the different regions $\mathfrak{P}_1(\mathfrak{H}), \ldots \mathfrak{P}_\lambda(\mathfrak{H})$ to one another.

\AtKey{\Here-sub-53-III}III. Assume now that $\lambda > 1$. Let $\varkappa$ have one of the values $1, \ldots \lambda - 1$, and let us compare $\mathfrak{P}_\varkappa(\mathfrak{H})$ with $\mathfrak{P}_{\varkappa+1}(\mathfrak{H})$.

Set $\mu_\varkappa = m$ and, as in \Go{\Here-55}{52.}, for a point $x_1, \ldots x_n$ or $\mathfrak{x}$ denote the system $x_1, \ldots x_m$ by $\mathfrak{x}'$, and the system $x_{m+1}, \ldots x_n$ by $\mathfrak{x}''$; for $\mathfrak{x}$ itself then also write $\mathfrak{x}', \mathfrak{x}''$. Let $\mathfrak{X}$, $\mathfrak{X}'$, $\mathfrak{X}''$ denote the manifolds of all points $\mathfrak{x}$, of all systems $\mathfrak{x}'$, and of all systems $\mathfrak{x}''$, and use again all the notions and abbreviations explained at the beginning of \Go{\Here-55}{52.} for such a decomposition $\mathfrak{X} = \mathfrak{X}', \mathfrak{X}''$. For example, we can then denote the manifold of all points for which $x_{m+1} = 0, \ldots x_n = 0$ by $\mathfrak{X}', \mathfrak{o}''$. Finally, make the following convention. Suppose $\mathfrak{a}', \mathfrak{x}''$ is a point and a set in $\mathfrak{X}'$ is denoted by a symbol with $(\mathfrak{a}', \mathfrak{x}'')$ appended, as in $\mathfrak{C}'(\mathfrak{a}', \mathfrak{x}'')$. Then the set in $\mathfrak{X}'$ formed from the first by translation in $\mathfrak{X}'$ from $\mathfrak{a}'$ to a new system $\mathfrak{b}'$ is to be denoted by $\mathfrak{C}'(\mathfrak{b}', \mathfrak{x}'')$. And if $\mathfrak{B}'$ denotes a set of systems $\mathfrak{b}'$ in $\mathfrak{X}'$, let $\mathfrak{C}'(\mathfrak{B}', \mathfrak{x}'')$ mean the union of all the regions $\mathfrak{C}'(\mathfrak{b}', \mathfrak{x}'')$ for the individual systems $\mathfrak{b}'$.

Now $M_{\varkappa+1}$ is the smallest of the radial distances from $\mathfrak{o}$ to all lattice points outside the manifold $\mathfrak{X}', \mathfrak{o}''$, that is, the smallest possible value of $S(\mathfrak{a}\mathfrak{b})$ when $\mathfrak{a}$ and $\mathfrak{b}$ are simply required to be two \emph{lattice points} with \emph{different} systems $\mathfrak{a}''$ and $\mathfrak{b}''$.

Now observe that the $\Omega^n$ points $\mathfrak{h} = \mathfrak{h}', \mathfrak{h}''$ of $\mathfrak{H}$ arise exactly by letting $\mathfrak{h}'$ run through a definite set $\mathfrak{H}'$ of $\Omega^m$ systems in $\mathfrak{X}'$ \Pg{215}and $\mathfrak{h}''$, quite independently of $\mathfrak{h}'$, through a definite set $\mathfrak{H}''$ of $\Omega^{n-m}$ systems in $\mathfrak{X}''$. Thus the whole set $\mathfrak{H}$ splits into $\Omega^{n-m}$ groups of the general form $\mathfrak{H}', \mathfrak{h}''$, corresponding to the $\Omega^{n-m}$ individual systems $\mathfrak{h}''$ of $\mathfrak{H}''$. From the meaning of $M_{\varkappa+1}$ just stated it follows that the corresponding regions $\mathfrak{P}_{\varkappa+1}(\mathfrak{H}', \mathfrak{h}'')$ for these different groups will be \emph{entirely distinct} in their interior points. Since $M_\varkappa < M_{\varkappa+1}$, the same observation applies all the more to the different regions $\mathfrak{P}_\varkappa(\mathfrak{H}', \mathfrak{h}'')$. Moreover, $\mathfrak{P}_{\varkappa+1}(\mathfrak{H}', \mathfrak{h}'')$ always comes from $\mathfrak{P}_{\varkappa+1}(\mathfrak{H}', \mathfrak{o}'')$, and likewise $\mathfrak{P}_\varkappa(\mathfrak{H}', \mathfrak{h}'')$ from $\mathfrak{P}_\varkappa(\mathfrak{H}', \mathfrak{o}'')$, by translation from $\mathfrak{o}', \mathfrak{o}''$ to $\mathfrak{o}', \mathfrak{h}''$. Hence the volume of regions of this kind is always the same for any $\mathfrak{h}''$ as for $\mathfrak{h}'' = \mathfrak{o}''$. The volume of $\mathfrak{P}_\lambda(\mathfrak{H})$ was already denoted above by $\Pi_\lambda$; for $\varkappa = 1, \ldots \lambda - 1$ set the volume of $\mathfrak{P}_\varkappa(\mathfrak{H})$ equal to $\Omega^{n-\mu_\varkappa} \Pi_\varkappa$. Then by \Go{\Here-sub-53-II}{II}. we have:
\FA{53-3}\[\Pi_1 = \Omega^{\nu_1} M_1^{\nu_1 + \cdots + \nu_\lambda} \frac{J}{2^n}. \tag{3}\]
By what was just shown, the volume of $\mathfrak{P}_\varkappa(\mathfrak{H}', \mathfrak{o}'')$ is thus $\Pi_\varkappa$ and that of $\mathfrak{P}_{\varkappa+1}(\mathfrak{H}', \mathfrak{o}'')$ is $\frac{\Pi_{\varkappa+1}}{\Omega^{\nu_{\varkappa+1}}}$; our next task is to compare the two regions $\mathfrak{P}_\varkappa(\mathfrak{H}', \mathfrak{o}'')$ and $\mathfrak{P}_{\varkappa+1}(\mathfrak{H}', \mathfrak{o}'')$. The set $\mathfrak{H}', \mathfrak{o}''$ here consists only of those lattice points of $\mathfrak{H}$ that lie in the manifold $\mathfrak{X}', \mathfrak{o}''$.

\AtKey{\Here-sub-53-IV}IV. Set $\frac{M_{\varkappa+1}}{M_\varkappa} = q$, so that $q > 1$. We get $\mathfrak{P}_{\varkappa+1}(\mathfrak{o})$ from $\mathfrak{P}_\varkappa(\mathfrak{o})$ by replacing every point $\mathfrak{x}', \mathfrak{x}''$ of $\mathfrak{P}_\varkappa(\mathfrak{o})$ by the point $\mathfrak{y}', \mathfrak{y}''$ for which
\FA{53-4}\[\mathfrak{y}' - \mathfrak{o}' = q(\mathfrak{x}' - \mathfrak{o}'), \quad \mathfrak{y}'' - \mathfrak{o}'' = q(\mathfrak{x}'' - \mathfrak{o}''). \tag{4}\]
Now this operation can also be carried out in two successive steps, and the arguments that follow rest essentially on this fact. Instead of taking $\mathfrak{x}', \mathfrak{x}''$ straight to $\mathfrak{y}', \mathfrak{y}''$ by \FR{53-4}{(4)}, we can first make only the change from $\mathfrak{x}', \mathfrak{x}''$ to $\mathfrak{y}', \mathfrak{x}''$ and then make the change from $\mathfrak{y}', \mathfrak{x}''$ to $\mathfrak{y}', \mathfrak{y}''$. Call the region into which $\mathfrak{P}_\varkappa(\mathfrak{o})$ passes by the first step alone $\mathfrak{Q}_\varkappa(\mathfrak{o})$; it will again be a nowhere concave body. Let the volume of $\mathfrak{Q}_\varkappa(\mathfrak{H}', \mathfrak{o}'')$ then be called $X_\varkappa$. In \Go{\Here-55}{52.} we showed how to express the volume of a single nowhere concave body in a special way for a decomposition $\mathfrak{X} = \mathfrak{X}', \mathfrak{X}''$ \Pg{216}of the kind we have here. This representation can now be extended to the regions $\mathfrak{P}_\varkappa(\mathfrak{H}', \mathfrak{o}'')$ and $\mathfrak{Q}_\varkappa(\mathfrak{H}', \mathfrak{o}'')$, and from it we will see that the second region has the \emph{greater} volume here. On the other hand, the volumes of $\mathfrak{Q}_\varkappa(\mathfrak{H}', \mathfrak{o}'')$ and $\mathfrak{P}_{\varkappa+1}(\mathfrak{H}', \mathfrak{o}'')$ are related by a simple \emph{equation}, as will be shown later.

For any system $\mathfrak{x}''$, let $S''(\mathfrak{o}''\mathfrak{x}'')$ always mean the \emph{minimum} of all the values that $S(\mathfrak{o}\mathfrak{x})$ takes at points $\mathfrak{x}$ in the set $\mathfrak{X}', \mathfrak{x}''$. Let the region in $\mathfrak{X}''$ defined by $S''(\mathfrak{o}''\mathfrak{x}'') \leq \frac{1}{2} M_\varkappa$ then be called $\mathfrak{P}_\varkappa''$. It is in precisely this region $\mathfrak{P}_\varkappa''$ that $\mathfrak{x}''$ ranges for the points $\mathfrak{x}$ in $\mathfrak{P}_\varkappa(\mathfrak{o})$ and likewise for the points $\mathfrak{x}$ in $\mathfrak{Q}_\varkappa(\mathfrak{o})$, and we have exactly the same systems $\mathfrak{x}''$ in every body $\mathfrak{P}_\varkappa(\mathfrak{h}', \mathfrak{o}'')$ or $\mathfrak{Q}_\varkappa(\mathfrak{h}', \mathfrak{o}'')$, and hence also in the whole regions $\mathfrak{P}_\varkappa(\mathfrak{H}', \mathfrak{o}'')$ and $\mathfrak{Q}_\varkappa(\mathfrak{H}', \mathfrak{o}'')$. For a system $\mathfrak{x}''$ in $\mathfrak{P}_\varkappa''$, then, let $\mathfrak{P}_\varkappa'(\mathfrak{o}', \mathfrak{x}'')$ and $\mathfrak{Q}_\varkappa'(\mathfrak{o}', \mathfrak{x}'')$ always mean the sets of systems $\mathfrak{x}'$ for which $\mathfrak{x}', \mathfrak{x}''$ is a point of $\mathfrak{P}_\varkappa(\mathfrak{o})$ and $\mathfrak{Q}_\varkappa(\mathfrak{o})$, respectively. Then by \FR{53-4}{(4)}, in $\mathfrak{X}'$ the set $\mathfrak{Q}_\varkappa'(\mathfrak{o}', \mathfrak{x}'')$ always comes from a dilatation of the set $\mathfrak{P}_\varkappa'(\mathfrak{o}', \mathfrak{x}'')$ \emph{about the system $\mathfrak{o}'$} in the ratio $q : 1$. By a convention made in \Go{\Here-sub-53-III}{III}., we will then understand by $\mathfrak{P}_\varkappa'(\mathfrak{H}', \mathfrak{x}'')$ and $\mathfrak{Q}_\varkappa'(\mathfrak{H}', \mathfrak{x}'')$ the sets of all systems $\mathfrak{x}'$ for which $\mathfrak{x}', \mathfrak{x}''$ is a point of $\mathfrak{P}_\varkappa(\mathfrak{H}', \mathfrak{o}'')$ or $\mathfrak{Q}_\varkappa(\mathfrak{H}', \mathfrak{o}'')$, respectively. Like the region $\mathfrak{P}_\varkappa'(\mathfrak{o}', \mathfrak{x}'')$, these sets $\mathfrak{P}_\varkappa'(\mathfrak{H}', \mathfrak{x}'')$ and $\mathfrak{Q}_\varkappa'(\mathfrak{H}', \mathfrak{x}'')$ always have definite volumes in $\mathfrak{X}'$; denote the latter volumes by $\Pi_\varkappa'(\mathfrak{x}'')$ and $X_\varkappa'(\mathfrak{x}'')$.

If the volume of $\mathfrak{P}_\varkappa'(\mathfrak{o}', \mathfrak{x}'')$ in $\mathfrak{X}'$ is zero, a case that by \Go{\Here-55}{52.} can arise only for systems $\mathfrak{x}''$ on the boundary of $\mathfrak{P}_\varkappa''$, then we will always also have $\Pi_\varkappa'(\mathfrak{x}'') = 0$ and $X_\varkappa'(\mathfrak{x}'') = 0$.

Now suppose the region $\mathfrak{P}_\varkappa'(\mathfrak{o}', \mathfrak{x}'')$ has nonzero volume in $\mathfrak{X}'$; it then has an interior in $\mathfrak{X}'$ and is a nowhere concave body in $\mathfrak{X}'$. Let $\mathfrak{a}'$ be any \emph{interior} system picked out of this region. The corresponding system in $\mathfrak{Q}_\varkappa'(\mathfrak{o}', \mathfrak{x}'')$ by \FR{53-4}{(4)} is the system $\mathfrak{b}'$ for which
\[\mathfrak{b}' - \mathfrak{o}' = q(\mathfrak{a}' - \mathfrak{o}').\]
Now the relation $\mathfrak{y}' - \mathfrak{o}' = q(\mathfrak{x}' - \mathfrak{o}')$ can be replaced by
\[\mathfrak{y}' - \mathfrak{b}' = (\mathfrak{y}' - (\mathfrak{b}' - \mathfrak{a}')) - \mathfrak{a}' = q(\mathfrak{x}' - \mathfrak{a}'),\]
which shows that by dilating the region $\mathfrak{P}_\varkappa'(\mathfrak{o}', \mathfrak{x}'')$ \emph{about the system $\mathfrak{a}'$} in the ratio $q : 1$ we get the region $\mathfrak{Q}_\varkappa'(\mathfrak{o}', \mathfrak{x}'') - (\mathfrak{b}' - \mathfrak{a}')$. Correspondingly, \Pg{217}dilating any region $\mathfrak{P}_{\varkappa}'(\mathfrak{h}', \mathfrak{x}'')$ about $\mathfrak{a}' + \mathfrak{h}' - \mathfrak{o}'$ in the ratio $q : 1$ will always give the corresponding region $\mathfrak{Q}_{\varkappa}'(\mathfrak{h}', \mathfrak{x}'') - (\mathfrak{b}' - \mathfrak{a}')$. Now $\mathfrak{a}' + \mathfrak{h}' - \mathfrak{o}'$ is an \emph{interior} system of $\mathfrak{P}_{\varkappa}'(\mathfrak{h}', \mathfrak{x}'')$, this region is a nowhere concave body in $\mathfrak{X}'$, and finally $q > 1$. Taken together, these facts plainly mean that the first region, $\mathfrak{P}_{\varkappa}'(\mathfrak{h}', \mathfrak{x}'')$, must always lie wholly in the interior of the second. Hence $\mathfrak{P}_{\varkappa}'(\mathfrak{H}', \mathfrak{x}'')$ is also \emph{contained wholly in the interior of $\mathfrak{Q}_{\varkappa}'(\mathfrak{H}', \mathfrak{x}'') - (\mathfrak{b}' - \mathfrak{a}')$} and so has \emph{smaller} volume in $\mathfrak{X}'$ than this latter region. From this latter region, finally, we get $\mathfrak{Q}_{\varkappa}'(\mathfrak{H}', \mathfrak{x}'')$ simply by translation from $\mathfrak{a}'$ to $\mathfrak{b}'$, with the volume in $\mathfrak{X}'$ unchanged. Thus what we have found here is simply:
\FA{53-5}\[\Pi_{\varkappa}'(\mathfrak{x}'') < X_{\varkappa}'(\mathfrak{x}''). \tag{5}\]

Now the reasoning that led to \Go{\Here-55}{52.} \FR{52-2}{(2)} for the body $\mathfrak{K}$ there applies directly to the regions $\mathfrak{P}_{\varkappa}(\mathfrak{H}', \mathfrak{o}'')$ and $\mathfrak{Q}_{\varkappa}(\mathfrak{H}', \mathfrak{o}'')$ here as well, and gives the following result. Take a net of cubes in $\mathfrak{X}''$, with edge $\delta$, and form the two sums
\[\sum \Pi_{\varkappa}'(\mathfrak{x}'') \delta^{n-m} \quad \text{and} \quad \sum X_{\varkappa}'(\mathfrak{x}'') \delta^{n-m}\]
by letting $\mathfrak{x}''$ run in turn through the centers of the cubes of the net, \emph{all those in the interior} of the region $\mathfrak{P}_{\varkappa}''$. The volumes of $\mathfrak{P}_{\varkappa}(\mathfrak{H}', \mathfrak{o}'')$ and $\mathfrak{Q}_{\varkappa}(\mathfrak{H}', \mathfrak{o}'')$ are then the limits of the sums so formed as $\delta$ tends to zero. With the volumes $\Pi_{\varkappa}$ and $X_{\varkappa}$ formed in this way, we read off at once from \FR{53-5}{(5)} that
\FA{53-6}\[\Pi_{\varkappa} \leq X_{\varkappa} \qquad (\varkappa = 1, \ldots \lambda - 1). \tag{6}\]

The considerations in \Go{\Here-sub-52-III}{52. III.} can likewise be carried over to the regions $\mathfrak{P}_{\varkappa}(\mathfrak{H}', \mathfrak{o}'')$ and $\mathfrak{Q}_{\varkappa}(\mathfrak{H}', \mathfrak{o}'')$ here, and so we see that $\Pi_{\varkappa}'(\mathfrak{x}'')$ and $X_{\varkappa}'(\mathfrak{x}'')$ are \emph{continuous} functions of the coordinates $x_{m+1}, \ldots x_n$ of $\mathfrak{x}''$, in particular everywhere in the interior of $\mathfrak{P}_{\varkappa}''$. Reasoning much as at the end of \Go{\Here-55}{52.}, we then see from \FR{53-5}{(5)} that the sign $<$ will always hold in inequality \FR{53-6}{(6)} as well; but this fact is immaterial for what follows.

Finally, the body $\mathfrak{P}_{\varkappa+1}(\mathfrak{o})$ is traced out by the point $\mathfrak{y}'$, $\mathfrak{y}''$ \emph{while $\mathfrak{y}'$, $\mathfrak{x}''$ moves in $\mathfrak{Q}_\varkappa(\mathfrak{o})$ and} throughout we \emph{have} $\mathfrak{y}'' - \mathfrak{o}'' = q(\mathfrak{x}'' - \mathfrak{o}'')$. Any body $\mathfrak{Q}_{\varkappa}(\mathfrak{h}', \mathfrak{o}'')$ is then traced out by $\mathfrak{y}' + \mathfrak{h}' - \mathfrak{o}'$, $\mathfrak{x}''$ under the same conditions, and at the same time the point $\mathfrak{y}' + \mathfrak{h}' - \mathfrak{o}'$, $\mathfrak{y}''$ traces out \Pg{218}the body $\mathfrak{P}_{\varkappa+1}(\mathfrak{h}', \mathfrak{o}'')$. Two bodies linked in this way by $\mathfrak{y}'' - \mathfrak{o}'' = q(\mathfrak{x}'' - \mathfrak{o}'')$ are simply related as follows: for a point of the first body with coordinates $a_1, \ldots a_m, a_{m+1}, \ldots a_n$, the point with coordinates $a_1, \ldots a_m, qa_{m+1}, \ldots qa_n$ always occurs in the second. The system $\mathfrak{h}'$ does not enter at all into this statement, and so the relation between the whole regions $\mathfrak{Q}_{\varkappa}(\mathfrak{H}', \mathfrak{o}'')$ and $\mathfrak{P}_{\varkappa+1}(\mathfrak{H}', \mathfrak{o}'')$ can be described in exactly the same words. Hence the volume of $\mathfrak{P}_{\varkappa+1}(\mathfrak{H}', \mathfrak{o}'')$ is simply $q^{n-m}$ times the volume of $\mathfrak{Q}_{\varkappa}(\mathfrak{H}', \mathfrak{o}'')$ (see \Go{\Here-31}{28.}), so we have:
\FA{53-7}\[\Pi_{\varkappa+1} = \Omega^{\nu_{\varkappa+1}} \frac{M_{\varkappa+1}^{\nu_{\varkappa+1} + \cdots + \nu_{\lambda}}}{M_{\varkappa}^{\nu_{\varkappa+1} + \cdots + \nu_{\lambda}}} X_{\varkappa} \qquad (\varkappa = 1, \ldots \lambda - 1). \tag{7}\]

\AtKey{\Here-sub-53-V}V. If we now multiply equation \FR{53-3}{(3)} by the equations contained in \FR{53-7}{(7)} for $\varkappa = 1, \ldots \lambda - 1$, we get:
\FA{53-8}\[\Pi_{\lambda} = \Omega^n \frac{X_{\lambda-1}}{\Pi_{\lambda-1}} \ldots \frac{X_1}{\Pi_1} M_1^{\nu_1} \ldots M_{\lambda}^{\nu_{\lambda}} \frac{J}{2^n}. \tag{8}\]
Using inequalities \FR{53-6}{(6)} and \FR{53-2}{(2)} then gives:
\[M_1^{\nu_1} \ldots M_{\lambda}^{\nu_{\lambda}} J \leq \left(1 - \frac{1}{\Omega} + \frac{G}{ng\Omega}\right)^n 2^n.\]
Since $\Omega$ can be taken arbitrarily large here, this does indeed give
\[M_1^{\nu_1} \ldots M_{\lambda}^{\nu_{\lambda}} J \leq 2^n.\]
We have thus arrived at a theorem that substantially generalizes the one found in \Go{\Here-33}{30.} It reads as follows:

{\itshape Let $f(x_1, \ldots x_n)$ be any function of $x_1, \ldots x_n$ satisfying the following conditions:
\[\begin{array}{l} \left\{\begin{array}{l} \qquad\qquad\qquad f(0, \ldots 0) = 0, \\ f(x_1, \ldots x_n) > 0, \textup{ unless } x_1 = 0, \ldots x_n = 0 \textup{ }, \\ f(tx_1, \ldots tx_n) = tf(x_1, \ldots x_n), \textup{ if } t > 0 \textup{ }, \end{array}\right. \\ f(x_1 + y_1, \ldots x_n + y_n) \leq f(x_1, \ldots x_n) + f(y_1, \ldots y_n), \\ \qquad\qquad f(-x_1, \ldots -x_n) = f(x_1, \ldots x_n).\end{array}\]
The $n$-fold integral $\int dx_1 \ldots dx_n$, \textup{taken with all directions of integration positive} over the region $f(x_1, \ldots x_n) \leq 1$, then always has a definite positive value $J$. Then there is always at least one system of $n^2$ integers $p_h^{(k)}$ $(h, k = 1, \ldots n)$ for which the determinant
\[\left| p_h^{(k)} \right| \qquad (h, k = 1, \ldots n)\]
\Pg{219}is nonzero and the following inequality holds:
\FA{53-9}\[f(p_1^{(1)}, \ldots p_n^{(1)}) \ldots f(p_1^{(n)}, \ldots p_n^{(n)}) \leq \frac{2^n}{J}. \tag{9}\]
\textup{The absolute value of the determinant $\left| p_h^{(k)} \right|$ is then always $\leq n!$ (cf. the remark above at \Go{\Here-53}{50.} \FR{50-12}{(12)}).}\par}

\setcounter{footnote}{0}\PaperStart{57}{54. Further lemmas on volumes}
\SecTitle{54.}{Further lemmas on volumes.}

Before we turn to applications of the last result, let us take up at once the further question of when the equality sign occurs in the inequality \Go{\Here-56}{53.} \FR{53-9}{(9)} just proved. To see the nature of this distinguished case, we need a few more lemmas on volumes; we will give them here first.

\AtKey{\Here-sub-54-I}I. Let $\mathfrak{Q}(\mathfrak{o})$ be any nowhere concave body with $\mathfrak{o}$ in its interior, let $t$ be a positive quantity $< 1$, and let $\mathfrak{P}(\mathfrak{o})$ be the body derived from $\mathfrak{Q}(\mathfrak{o})$ by dilatation from $\mathfrak{o}$ in the ratio $t : 1$. Next let $\mathfrak{D}$ be a set of points consisting of a \emph{finite} number of points. By $\mathfrak{P}(\mathfrak{D})$ and $\mathfrak{Q}(\mathfrak{D})$ we understand, as in \Go{\Here-sub-53-I}{53. I.}, the unions of all the bodies $\mathfrak{P}(\mathfrak{o}) + \mathfrak{d} - \mathfrak{o}$ or $\mathfrak{Q}(\mathfrak{o}) + \mathfrak{d} - \mathfrak{o}$ as $\mathfrak{d}$ runs through the individual points of $\mathfrak{D}$. Let $\Pi$ and $X$ be the volumes of these regions $\mathfrak{P}(\mathfrak{D})$ and $\mathfrak{Q}(\mathfrak{D})$. Since we have assumed $t < 1$, for every point $\mathfrak{d}$ the body $\mathfrak{P}(\mathfrak{d})$ lies entirely in the interior of the body $\mathfrak{Q}(\mathfrak{d})$, and so $\mathfrak{P}(\mathfrak{D})$ too lies entirely in the interior of $\mathfrak{Q}(\mathfrak{D})$. Consequently we have, first,
\FA{54-1}\[\Pi < X. \tag{1}\]
This theorem, in \Go{\Here-56}{53.} \FR{53-5}{(5)}, was the main point on which the reasoning of the last section turned. Second, still assuming $t < 1$, we can always prove the following \emph{inequality}:
\FA{54-2}\[\Pi \geq t^n X. \tag{2}\]

Introduce the radial distances $S(\mathfrak{a}\mathfrak{b})$ for which $\mathfrak{Q}(\mathfrak{o})$ is the gauge body. If $\mathfrak{D}$ consists of a single point, we certainly have $\Pi = t^n X$. Now let the number of points in $\mathfrak{D}$ be greater than 1. It can then happen that the individual bodies that go into forming $\mathfrak{P}(\mathfrak{D})$ or $\mathfrak{Q}(\mathfrak{D})$ overlap in pieces of nonzero volume, and we must now take this fact into account when calculating the quantities $\Pi$ and $X$.

\Pg{220}Let $\mathfrak{d}$ be an individual point of $\mathfrak{D}$. To the points $\mathfrak{y}$ in the \emph{interior} of $\mathfrak{Q}(\mathfrak{d})$ there correspond, by the relation
\FA{54-3}\[\mathfrak{x} - \mathfrak{d} = t(\mathfrak{y} - \mathfrak{d}), \tag{3}\]
the points $\mathfrak{x}$ in the \emph{interior} of $\mathfrak{P}(\mathfrak{d})$; in each case we have
\[S(\mathfrak{d}\mathfrak{y}) < 1, \; S(\mathfrak{d}\mathfrak{x}) < t \quad \text{and} \quad S(\mathfrak{x}\mathfrak{y}) < 1 - t.\]
Now let $\mathfrak{e}$ be a second point of $\mathfrak{D}$, different from $\mathfrak{d}$. If for a point $\mathfrak{y}$ of the kind just considered we also have $S(\mathfrak{e}\mathfrak{y}) > 1$, then for the corresponding point $\mathfrak{x}$ given by \FR{54-3}{(3)} we always find $S(\mathfrak{e}\mathfrak{x}) \geq S(\mathfrak{e}\mathfrak{y}) - S(\mathfrak{x}\mathfrak{y}) > 1 - (1 - t)$, and hence $S(\mathfrak{e}\mathfrak{x}) > t$. If, on the other hand, we have the inequality $S(\mathfrak{e}\mathfrak{x}) < t$ for $\mathfrak{x}$, then for the corresponding point $\mathfrak{y}$ we always have $S(\mathfrak{e}\mathfrak{y}) \leq S(\mathfrak{e}\mathfrak{x}) + S(\mathfrak{x}\mathfrak{y}) < t + (1 - t)$, and hence $S(\mathfrak{e}\mathfrak{y}) < 1$.

Now by $\mathfrak{E}_{\mathfrak{d}}$ let us understand any division of the points in $\mathfrak{D}$ other than $\mathfrak{d}$ into a first, a second, and a third group. We must, however, allow for assigning no point at all to one or two of these groups. Let $\pi - 1$ points be assigned to the first group and $\chi - \pi$ to the second, so that in any case $1 \leq \pi \leq \chi$\Sic{74}. Let the division $\mathfrak{E}_{\mathfrak{d}}$ be such that there are pairs of points $\mathfrak{x}$ and $\mathfrak{y}$ related by \FR{54-3}{(3)} that satisfy all the following conditions: first, $S(\mathfrak{d}\mathfrak{x}) < t$; next, $S(\mathfrak{e}\mathfrak{x}) < t$ for every point $\mathfrak{e}$ of the first group; further, $S(\mathfrak{e}\mathfrak{x}) > t$ and $S(\mathfrak{e}\mathfrak{y}) < 1$ for every point $\mathfrak{e}$ of the second group; and finally, $S(\mathfrak{e}\mathfrak{y}) > 1$ for every point $\mathfrak{e}$ of the third group. Then by $\mathfrak{Q}\{\mathfrak{E}_{\mathfrak{d}}\}$ let us understand the set of all the corresponding points $\mathfrak{y}$ together with its boundary, and by $\mathfrak{P}\{\mathfrak{E}_{\mathfrak{d}}\}$ the region derived from this region $\mathfrak{Q}\{\mathfrak{E}_{\mathfrak{d}}\}$ by dilatation from $\mathfrak{d}$ in the ratio $t : 1$. The whole interior of $\mathfrak{Q}\{\mathfrak{E}_{\mathfrak{d}}\}$ then lies, besides in $\mathfrak{Q}(\mathfrak{d})$, in $\chi - 1$ further bodies $\mathfrak{Q}(\mathfrak{e})$, and the whole interior of $\mathfrak{P}\{\mathfrak{E}_{\mathfrak{d}}\}$ lies, besides in $\mathfrak{P}(\mathfrak{d})$, in $\pi - 1$ further bodies $\mathfrak{P}(\mathfrak{e})$. The body $\mathfrak{Q}(\mathfrak{d})$ is made up of exactly the individual regions $\mathfrak{Q}\{\mathfrak{E}_{\mathfrak{d}}\}$ possible for $\mathfrak{d}$, these regions being entirely distinct from one another in their interior points. In the same way, $\mathfrak{P}(\mathfrak{d})$ is made up of all the possible regions $\mathfrak{P}\{\mathfrak{E}_{\mathfrak{d}}\}$.

By \Go{\Here-sub-26-I}{26. I.}, every region $\mathfrak{Q}\{\mathfrak{E}_{\mathfrak{d}}\}$ also has a definite volume; denote it by $X\{\mathfrak{E}_{\mathfrak{d}}\}$. The volume of the corresponding region $\mathfrak{P}\{\mathfrak{E}_{\mathfrak{d}}\}$ is then always $t^n X\{\mathfrak{E}_{\mathfrak{d}}\}$. Now by \Go{\Here-sub-26-II}{26. II.}, \Go{\Here-sub-26-III}{III}. the volumes of $\mathfrak{P}$ and $\mathfrak{Q}$ are given by $\sum \sum \frac{t^n}{\pi} X\{\mathfrak{E}_{\mathfrak{d}}\}$ and $\sum \sum \frac{1}{\chi} X\{\mathfrak{E}_{\mathfrak{d}}\}$, where the sums extend first over all points $\mathfrak{d}$ of $\mathfrak{D}$ \Pg{221}and second, for each of these points, over all the divisions $\mathfrak{E}_{\mathfrak{d}}$ corresponding to it. Since for every division $\mathfrak{E}_{\mathfrak{d}}$ we always have $\pi \leq \chi$, it does indeed follow that $\Pi \geq t^n X$\Sic{75}.

\AtKey{\Here-sub-54-II}II. Let $\mathfrak{G}$ again denote the entire number lattice. Let $\mathfrak{P}(\mathfrak{o})$ and ${\cdot}\mathfrak{P}(\mathfrak{o})$ be two nowhere concave bodies with $\mathfrak{o}$ in their interiors. Let ${\cdot}\mathfrak{P}(\mathfrak{o})$ be wholly contained in $\mathfrak{P}(\mathfrak{o})$, and suppose, on the other hand, that there is a point $\mathfrak{j}$ such that the body ${\cdot}\mathfrak{P}(\mathfrak{j})$ has at most boundary points in common with the whole region $\mathfrak{P}(\mathfrak{G})$. Further, let $\mathfrak{H}$ be any finite set of \emph{lattice points}.

Now derive a new body $\mathfrak{Q}(\mathfrak{o})$ by dilatation of the body $\mathfrak{P}(\mathfrak{o})$ from $\mathfrak{o}$ in a ratio $1 + \vartheta : 1$, with $0 < \vartheta \leq 1$. Then if $\Pi$, ${\cdot}\Pi$, $X$ are the volumes of $\mathfrak{P}(\mathfrak{H})$, ${\cdot}\mathfrak{P}(\mathfrak{H})$, $\mathfrak{Q}(\mathfrak{H})$, the following \emph{inequality} holds:
\FA{54-4}\[X \geq \Pi + \vartheta^n {\cdot}\Pi. \tag{4}\]

Take $\mathfrak{P}(\mathfrak{o})$ and ${\cdot}\mathfrak{P}(\mathfrak{o})$ each as a gauge body of radial distances, writing $S(\mathfrak{a}\mathfrak{b})$ for the former radial distances and ${\cdot}S(\mathfrak{a}\mathfrak{b})$ for the latter. Since ${\cdot}\mathfrak{P}(\mathfrak{o})$ is wholly contained in $\mathfrak{P}(\mathfrak{o})$, on the boundary of $\mathfrak{P}(\mathfrak{o})$, that is, when $S(\mathfrak{o}\mathfrak{x}) = 1$, we always have ${\cdot}S(\mathfrak{o}\mathfrak{x}) \geq 1$, and hence for any points $\mathfrak{a}$ and $\mathfrak{b}$ we will also always have ${\cdot}S(\mathfrak{a}\mathfrak{b}) \geq S(\mathfrak{a}\mathfrak{b})\Sic{76}$.

Further, $\mathfrak{P}(\mathfrak{G})$ was to contain no interior point of ${\cdot}\mathfrak{P}(\mathfrak{j})$. So for every point $\mathfrak{x}$ of $\mathfrak{P}(\mathfrak{G})$ we will always have ${\cdot}S(\mathfrak{j}\mathfrak{x}) \geq 1$. In the closed region $\mathfrak{P}(\mathfrak{G})$ we can find at least one point $\mathfrak{l}$ for which ${\cdot}S(\mathfrak{j}\mathfrak{l})$ is as small as possible. All points of the segment $\mathfrak{j}\mathfrak{l}$ except $\mathfrak{l}$ then do \emph{not} belong to $\mathfrak{P}(\mathfrak{G})$, so $\mathfrak{l}$ in any case lies on the boundary of $\mathfrak{P}(\mathfrak{G})$. Naturally, we also have ${\cdot}S(\mathfrak{j}\mathfrak{l}) \geq 1\Sic{77}$. Since we have assumed $\vartheta \leq 1$, the segment $\mathfrak{j}\mathfrak{l}$ has a definite point $\mathfrak{k}$ for which ${\cdot}S(\mathfrak{k}\mathfrak{l}) = \vartheta$, ${\cdot}S(\mathfrak{j}\mathfrak{k}) = {\cdot}S(\mathfrak{j}\mathfrak{l}) - \vartheta$. Now denote the body ${\cdot}S(\mathfrak{k}\mathfrak{x}) \leq \vartheta\Sic{78}$ by ${\cdot}\mathfrak{Q}(\mathfrak{k})$. For points $\mathfrak{x}$ in the interior of this body we then have ${\cdot}S(\mathfrak{j}\mathfrak{x}) \leq {\cdot}S(\mathfrak{j}\mathfrak{k}) + {\cdot}S(\mathfrak{k}\mathfrak{x}) < {\cdot}S(\mathfrak{j}\mathfrak{l})$, so this interior, like that of ${\cdot}\mathfrak{P}(\mathfrak{j})$, nowhere enters $\mathfrak{P}(\mathfrak{G})$ either.

Since $\mathfrak{l}$ belongs to the boundary of $\mathfrak{P}(\mathfrak{G})$, there is at least one lattice point $\mathfrak{g}$ for which $S(\mathfrak{g}\mathfrak{l}) = 1$. Now determine a point $\mathfrak{f}$ by the condition $\mathfrak{g} - \mathfrak{f} = \mathfrak{l} - \mathfrak{k}$. We can then show that the body $\mathfrak{Q}(\mathfrak{f})$, that is, $S(\mathfrak{f}\mathfrak{x}) \leq 1 + \vartheta$, contains both the body $\mathfrak{P}(\mathfrak{g})$ and the body ${\cdot}\mathfrak{Q}(\mathfrak{k})$. For we have $S(\mathfrak{f}\mathfrak{g}) = S(\mathfrak{k}\mathfrak{l}) \leq {\cdot}S(\mathfrak{k}\mathfrak{l})\Sic{79} = \vartheta$ and, on the other hand, $S(\mathfrak{f}\mathfrak{k}) = S(\mathfrak{g}\mathfrak{l}) = 1$. Now for a point $\mathfrak{x}$ in $\mathfrak{P}(\mathfrak{g})$ we have $S(\mathfrak{g}\mathfrak{x}) \leq 1\Sic{80}$ and consequently also $S(\mathfrak{f}\mathfrak{x}) \leq S(\mathfrak{f}\mathfrak{g}) + S(\mathfrak{g}\mathfrak{x}) \leq \vartheta + 1$; for a point $\mathfrak{x}$ in ${\cdot}\mathfrak{Q}(\mathfrak{k})$ \Pg{222}we have ${\cdot}S(\mathfrak{k}\mathfrak{x}) \leq \vartheta\Sic{81}$, so all the more $S(\mathfrak{k}\mathfrak{x}) \leq \vartheta$, and finally again $S(\mathfrak{f}\mathfrak{x}) \leq S(\mathfrak{f}\mathfrak{k}) + S(\mathfrak{k}\mathfrak{x}) \leq 1 + \vartheta$.

Just as the regions ${\cdot}\mathfrak{Q}(\mathfrak{k})$ and $\mathfrak{P}(\mathfrak{G})$ are distinct in their interior points, so for every point $\mathfrak{h}$ the two regions ${\cdot}\mathfrak{Q}(\mathfrak{k}) + \mathfrak{h} - \mathfrak{o} = {\cdot}\mathfrak{Q}(\mathfrak{h}) + \mathfrak{k} - \mathfrak{o}$ and $\mathfrak{P}(\mathfrak{G}) + \mathfrak{h} - \mathfrak{o}$ are always distinct in their interior points. But by the nature of the number lattice, the latter region is again just $\mathfrak{P}(\mathfrak{G})$ whenever $\mathfrak{h}$ is a \emph{lattice point}. So the entire region ${\cdot}\mathfrak{Q}(\mathfrak{H}) + \mathfrak{k} - \mathfrak{o}$ also contains no interior point of $\mathfrak{P}(\mathfrak{G})$, and hence none of $\mathfrak{P}(\mathfrak{H}) + \mathfrak{g} - \mathfrak{o}$, which forms part of $\mathfrak{P}(\mathfrak{G})$ because $\mathfrak{g}$ here denotes a lattice point. Further, just as the body $\mathfrak{Q}(\mathfrak{f})$ contained both $\mathfrak{P}(\mathfrak{g})$ and ${\cdot}\mathfrak{Q}(\mathfrak{k})$, so for every point $\mathfrak{h}$ the body $\mathfrak{Q}(\mathfrak{h}) + \mathfrak{f} - \mathfrak{o}$ will always contain both $\mathfrak{P}(\mathfrak{h}) + \mathfrak{g} - \mathfrak{o}$ and ${\cdot}\mathfrak{Q}(\mathfrak{h}) + \mathfrak{k} - \mathfrak{o}$. Thus $\mathfrak{Q}(\mathfrak{H}) + \mathfrak{f} - \mathfrak{o}$ wholly contains the two regions just named, $\mathfrak{P}(\mathfrak{H}) + \mathfrak{g} - \mathfrak{o}$ and ${\cdot}\mathfrak{Q}(\mathfrak{H}) + \mathfrak{k} - \mathfrak{o}$, which are distinct in their interior points. The volumes of these last three regions are the same as those of $\mathfrak{Q}(\mathfrak{H})$, $\mathfrak{P}(\mathfrak{H})$, ${\cdot}\mathfrak{Q}(\mathfrak{H})$, and by \FR{54-2}{(2)} the volume of ${\cdot}\mathfrak{Q}(\mathfrak{H})$ is $\geq \vartheta^n {\cdot}\Pi$. This does indeed give us, by the theorem in \Go{\Here-sub-26-II}{26. II.}, the inequality \FR{54-4}{(4)} to be proved.

For the point $\mathfrak{j}$, what we actually used here was not that ${\cdot}\mathfrak{P}(\mathfrak{j})$, that is, ${\cdot}S(\mathfrak{j}\mathfrak{x}) \leq 1$, but only that ${\cdot}\mathfrak{Q}(\mathfrak{j})$, that is, ${\cdot}S(\mathfrak{j}\mathfrak{x}) \leq \vartheta\Sic{82}$, has no interior point in common with $\mathfrak{P}(\mathfrak{G})$.

\AtKey{\Here-sub-54-III}III. \emph{The cube} $E(\mathfrak{o}\mathfrak{x}) \leq \frac{1}{2}\Sic{83}$, that is, the body of spans $< \frac{1}{2}$ from $\mathfrak{o}$, \emph{will be denoted by $\mathfrak{V}$, or also by $\mathfrak{V}(\mathfrak{o})$.} Let $\mathfrak{g}$ again stand for an arbitrary lattice point. The individual bodies $\mathfrak{V}(\mathfrak{g})$ are entirely distinct in their interior points, and their union $\mathfrak{V}(\mathfrak{G})$ coincides with the whole manifold $\mathfrak{X}$.

Let $\mathfrak{P}(\mathfrak{o})$ be any nowhere concave body with $\mathfrak{o}$ in its interior. By $\mathfrak{P}$ then let us understand the set of all points that are at once interior points of $\mathfrak{V}$ \emph{and} of $\mathfrak{P}(\mathfrak{G})$, together with the boundary of this set. Like the body $\mathfrak{P}(\mathfrak{o})$, this set $\mathfrak{P}$ always has a definite volume.

For let $B$ be the edge of a cube with center $\mathfrak{o}$ that wholly contains $\mathfrak{P}(\mathfrak{o})$. Then in a body $\mathfrak{P}(\mathfrak{g})$ we always have for every point $\mathfrak{x}$
\[E(\mathfrak{o}\mathfrak{g}) \leq E(\mathfrak{o}\mathfrak{x}) + E(\mathfrak{x}\mathfrak{g}), \quad E(\mathfrak{x}\mathfrak{g}) = E(\mathfrak{g}\mathfrak{x}) \leq \frac{1}{2} B,\]
so interior points of $\mathfrak{V}$ \Pg{223}can occur in such a body only if $E(\mathfrak{o}\mathfrak{g}) < \frac{1}{2} + \frac{1}{2} B$. Only a \emph{finite} number of lattice points in all meet this condition. Accordingly, there are only finitely many ways to form a system $\mathfrak{G}_0$ of lattice points for which there are points $\mathfrak{x}$ in the interior of $\mathfrak{V}$ that lie, on the one hand, in the \emph{interior} of $\mathfrak{P}(\mathfrak{g})$ for every point $\mathfrak{g}$ of $\mathfrak{G}_0$ and, on the other hand, in the \emph{exterior} of $\mathfrak{P}(\mathfrak{g})$ for every other lattice point $\mathfrak{g}$. For every such system $\mathfrak{G}_0$ that occurs, let $\mathfrak{P}\{\mathfrak{G}_0\}$ denote the set of \emph{all} points $\mathfrak{x}$ of the kind just described together with its boundary. By \Go{\Here-sub-26-I}{26. I.} each region $\mathfrak{P}\{\mathfrak{G}_0\}$ then always has a definite volume. Now $\mathfrak{P}$ is the union of all such regions $\mathfrak{P}\{\mathfrak{G}_0\}$ that occur, and if more than one system $\mathfrak{G}_0$ comes into consideration at all, these regions are entirely distinct from one another in their interior points. Thus the sum of their volumes gives the volume of $\mathfrak{P}$; denote it by $P$.

Now let $\mathfrak{H}$ be a finite set of lattice points, let $\omega$ be the number of these lattice points, and let $\Pi$ be the volume of $\mathfrak{P}(\mathfrak{H})$. Then the following \emph{inequality} holds:
\FA{54-5}\[\Pi \geq \omega P\Sic{84}. \tag{5}\]

For $\mathfrak{P}(\mathfrak{G})$ consists of exactly all the regions $\mathfrak{P} + \mathfrak{g} - \mathfrak{o}$, and these, like the regions $\mathfrak{V}(\mathfrak{g})$ in which they lie, are entirely distinct in their interior points. Each region $\mathfrak{P} + \mathfrak{g} - \mathfrak{o}$ in turn consists of the regions $\mathfrak{P}\{\mathfrak{G}_0\} + \mathfrak{g} - \mathfrak{o}$ for the individual systems $\mathfrak{G}_0$ that occur. So $\mathfrak{P}(\mathfrak{G})$ is made up of the regions $\mathfrak{P}\{\mathfrak{G}_0\} + \mathfrak{g} - \mathfrak{o}$ taken over all systems $\mathfrak{G}_0$ on the one hand and all lattice points $\mathfrak{g}$ on the other, and all these regions are entirely distinct in their interior points. Now in each set $\mathfrak{G}_0$ pick out \emph{one} lattice point at will and call it $\mathfrak{g}_0$ in each case. Then $\mathfrak{P}\{\mathfrak{G}_0\}$ lies in particular wholly in $\mathfrak{P}(\mathfrak{g}_0)$, and correspondingly, for any point $\mathfrak{h}$, $\mathfrak{P}(\mathfrak{h})$ always contains the region $\mathfrak{P}\{\mathfrak{G}_0\} + \mathfrak{h} - \mathfrak{g}_0$. Hence, for each system $\mathfrak{G}_0$, $\mathfrak{P}(\mathfrak{H})$ contains at least $\omega$ of the regions $\mathfrak{P}\{\mathfrak{G}_0\} + \mathfrak{g} - \mathfrak{o}$, and it does indeed follow that $\Pi \geq \omega P$.

Finally, let $\Omega$ be any positive \emph{odd} integer, and let $\mathfrak{H}$ now denote more particularly the set of lattice points whose span from $\mathfrak{o}$ is $\leq \frac{\Omega - 1}{2}$; the number \Pg{224}of these lattice points is $\Omega^n$. In the interior of $\mathfrak{P}(\mathfrak{H})$ the span from $\mathfrak{o}$ is then everywhere $< \frac{\Omega - 1}{2} + \frac{1}{2} B$, while in a region $\mathfrak{P} + \mathfrak{g} - \mathfrak{o}$ it is always $\geq E(\mathfrak{o}\mathfrak{g}) - \frac{1}{2}$. Thus $\mathfrak{P}(\mathfrak{H})$ must be wholly covered by those regions $\mathfrak{P} + \mathfrak{g} - \mathfrak{o}$ for which the lattice point $\mathfrak{g}$ satisfies the condition
\[E(\mathfrak{o}\mathfrak{g}) - \frac{1}{2} < \frac{\Omega - 1}{2} + \frac{1}{2} B.\]
The number of lattice points that satisfy this inequality is certainly $< (\Omega + 1 + B)^n$, so with $\mathfrak{H}$ as assumed here we have the further inequality
\FA{54-6}\[\Pi < (\Omega + 1 + B)^n P. \tag{6}\]
On the other hand, \FR{54-5}{(5)} here reads $\Omega^n P \leq \Pi$. From the two inequalities together we find \emph{that}, with the particular meaning the volume $\Pi$ now has, \emph{as the number $\Omega$ grows without bound, the quotient $\frac{\Pi}{\Omega^n}$ converges to the quantity $P$}.

\setcounter{footnote}{0}\PaperStart{58}{55. Extremal gauge bodies}
\SecTitle{55.}{Extremal gauge bodies.}

Let $\mathfrak{G}$ again denote the entire number lattice, and $\mathfrak{g}$ an arbitrary point of it. By a \emph{\Example{71}residue region} we will understand in general a nowhere concave body $\mathfrak{R}$ with center $\mathfrak{o}$ such that the individual bodies $\mathfrak{R} + \mathfrak{g} - \mathfrak{o}$ are entirely distinct in their interior points and together cover the whole manifold $\mathfrak{X}$. The nature of these residue regions was investigated in \Go{\Here-35}{32.}–35. The simplest residue region in $\mathfrak{X}$ is the cube $E(\mathfrak{o}\mathfrak{x}) \leq \frac{1}{2}\Sic{85}$, which we will again denote by $\mathfrak{V}$.

In \Go{\Here-56}{53.} we established for arbitrary concordant and reversible radial distances $S(\mathfrak{a}\mathfrak{b})$ the inequality
\FA{55-1}\[M_1^{\nu_1} \ldots M_\lambda^{\nu_\lambda} J \leq 2^n. \tag{1}\]
As in \Go{\Here-50}{47.}, by $\mathfrak{o}(M_1, \ldots M_\varkappa)$ (for $\varkappa = 1, \ldots \lambda$) let us understand the manifold through all the lattice points $\mathfrak{g}$ having the property $S(\mathfrak{o}\mathfrak{g}) \leq M_\varkappa$. It is no real restriction (by \Go{\Here-56}{53.} and \Go{\Here-sub-47-I}{47. I.}) to assume that the coordinates $x_1, \ldots x_n$ are related to the body $S(\mathfrak{o}\mathfrak{x}) \leq 1$ in such a way that for $\varkappa = 1, \ldots \lambda - 1$ the manifold $\mathfrak{o}(M_1, \ldots M_\varkappa)$ is in each case defined \Pg{225}simply by $x_{\mu_\varkappa+1} = 0, \ldots x_n = 0$. When this is so, let us say for short that the body $S(\mathfrak{o}\mathfrak{x}) \leq 1$ is \emph{\Example{19}adjusted} to $x_1, \ldots x_n$.

We will call $S(\mathfrak{o}\mathfrak{x}) \leq 1$ an \emph{\Example{23}extremal gauge body} if the equality sign holds in inequality \FR{55-1}{(1)}. In what follows we will establish the nature of extremal gauge bodies. If $\lambda = 1$, then by \Go{\Here-sub-32-I}{32. I.} and \Go{\Here-sub-50-IV}{50. IV.} the equality sign holds in \FR{55-1}{(1)} precisely when the family of bodies $S(\mathfrak{o}\mathfrak{x}) \leq \text{const.}$ includes a residue region. This region then corresponds to the value $\text{const.} = \frac{1}{2} M = \frac{1}{\sqrt[n]{J}}$. Now suppose $\lambda > 1$, and suppose in addition that $\nu_1, \ldots \nu_\lambda$ (with sum $n$) are given in some way. What we will find to characterize the corresponding extremal gauge bodies is that they arise in a certain way from residue regions in manifolds of the $\nu_1$\textsuperscript{th}, $\ldots$ $\nu_\lambda$\textsuperscript{th} orders.

As in \Go{\Here-56}{53.}, by $\Omega$ let us understand any positive odd number, and by $\mathfrak{H}$ the set of the $\Omega^n$ lattice points with span $\leq \frac{\Omega - 1}{2}$ from $\mathfrak{o}$. For $\varkappa = 1, \ldots \lambda$, $\mathfrak{P}_\varkappa(\mathfrak{o})$ denoted in each case the body $S(\mathfrak{o}\mathfrak{x}) \leq \frac{1}{2} M_\varkappa$. Let $S(\mathfrak{o}\mathfrak{x}) \leq 1$ be \emph{adjusted} to $x_1, \ldots x_n$. When $\varkappa$ has one of the values $1, \ldots \lambda - 1$, by the decomposition $\mathfrak{x} = \mathfrak{x}', \mathfrak{x}''$ \emph{belonging to $\varkappa$} let us understand the division of $x_1, \ldots x_n$ into the two groups $x_1, \ldots x_{\mu_\varkappa}$ and $x_{\mu_\varkappa+1}, \ldots x_n$, as used above when comparing the volumes of $\mathfrak{P}_\varkappa(\mathfrak{H})$ and $\mathfrak{P}_{\varkappa+1}(\mathfrak{H})$. The four regions $\mathfrak{X}$, $\mathfrak{V}$, $\mathfrak{G}$, $\mathfrak{H}$ are all such that in each of them $\mathfrak{x}'$ and $\mathfrak{x}''$ range quite independently of one another, so this general decomposition of a point gives certain representations for these regions: $\mathfrak{X}'$, $\mathfrak{X}''$; $\mathfrak{V}'$, $\mathfrak{V}''$; $\mathfrak{G}'$, $\mathfrak{G}''$; $\mathfrak{H}'$, $\mathfrak{H}''$. Where clarity requires it, we will append the number $\varkappa$ to which they refer as a subscript to these last symbols, just as to the symbols for individual systems $\mathfrak{x}'$ or $\mathfrak{x}''$. Thus, for example, $\mathfrak{G}_\varkappa'$ (or $\mathfrak{G}'$) means the set of all systems of integers $x_1, \ldots x_{\mu_\varkappa}$, the number lattice “in $\mathfrak{X}_\varkappa'$,” so to speak. Then $\mathfrak{V}_\varkappa'$ is for $\mathfrak{X}_\varkappa'$ what $\mathfrak{V}$ is for $\mathfrak{X}$, and in particular is a residue region in $\mathfrak{X}_\varkappa'$; finally, $\mathfrak{H}_\varkappa'$ comprises in all $\Omega^{\mu_\varkappa}$ individual systems $\mathfrak{g}_\varkappa'$ from $\mathfrak{G}_\varkappa'$.

If in the body $\mathfrak{P}_\varkappa(\mathfrak{o})$ ($\varkappa = 1, \ldots \lambda - 1$) we replace each point $\mathfrak{x} = \mathfrak{x}_\varkappa', \mathfrak{x}_\varkappa''$ by $\mathfrak{y}_\varkappa', \mathfrak{x}_\varkappa''$ in such a way that $\mathfrak{y}_\varkappa' - \mathfrak{o}_\varkappa' = \frac{M_{\varkappa+1}}{M_\varkappa} (\mathfrak{x}_\varkappa' - \mathfrak{o}_\varkappa')$, we get the body called $\mathfrak{Q}_\varkappa(\mathfrak{o})$ above. Further, \Pg{226}the volumes of $\mathfrak{P}_\varkappa(\mathfrak{H}_\varkappa', \mathfrak{o}_\varkappa'')$ and $\mathfrak{Q}_\varkappa(\mathfrak{H}_\varkappa', \mathfrak{o}_\varkappa'')$ for $\varkappa = 1, \ldots \lambda - 1$ were denoted by $\Pi_\varkappa$ and $X_\varkappa$, and the volume of $\mathfrak{P}_\lambda(\mathfrak{H})$ by $\Pi_\lambda$. Inequality \FR{55-1}{(1)} then followed from \emph{equation} \Go{\Here-56}{53.} \FR{53-8}{(8)} and the $\lambda$ \emph{inequalities}:
\[\Pi_\varkappa \leq X_\varkappa \quad (\varkappa = 1, \ldots \lambda - 1), \quad \Pi_\lambda \leq \left(\Omega - 1 + \frac{G}{ng}\right)^n.\]

\AtKey{\Here-sub-55-I}I. To the quantities defined here we will now add a new one, $X_\lambda$. Every point $\mathfrak{x}$ can be represented (cf. \Go{\Here-53}{50.} \FR{50-3}{(3)}) in the form
\[\mathfrak{o} + v_1(\mathfrak{p}_1 - \mathfrak{o}) + \cdots + v_n(\mathfrak{p}_n - \mathfrak{o})\]
by definite values $v_1, \ldots v_n$. The number lattice in $v_1, \ldots v_n$ is then wholly contained in the lattice $\mathfrak{G}$. Now since $-\frac{1}{2} \leq v_h \leq \frac{1}{2}$ ($h = 1, \ldots n$) defines a residue region in $v_1, \ldots v_n$, we see that for every point $\mathfrak{x}$ there is at least one lattice point from which the radial distance to $\mathfrak{x}$ is $\leq \frac{1}{2} S(\mathfrak{o}\mathfrak{p}_1) + \cdots + \frac{1}{2} S(\mathfrak{o}\mathfrak{p}_n) \leq \frac{n}{2} M_\lambda$. Further, every point $\mathfrak{x}$ also has a definite smallest radial distance from the whole lattice $\mathfrak{G}$, with this same upper bound. Let this radial distance be denoted by $\varphi_\lambda(\mathfrak{x})$. For points on the boundary of the region
\[\mathfrak{P}_\lambda(\mathfrak{G}'_{\lambda-1}, \mathfrak{o}''_{\lambda-1}),\]
we plainly have $\varphi_\lambda(\mathfrak{x}) = \frac{1}{2} M_\lambda$. Now this function $\varphi_\lambda(\mathfrak{x})$ already takes all its possible values in any residue region, for example in $\mathfrak{V}$. It is also a continuous function of the coordinates of $\mathfrak{x}$ (cf. \Go{\Here-sub-32-I}{32. I.}), and so in $\mathfrak{V}$ (and at the same time in the whole manifold $\mathfrak{X}$) it has a definite \emph{maximum}, which we will now call $\frac{1}{2} N_\lambda$; we see that $M_\lambda \leq N_\lambda \leq n M_\lambda$. Now denote the body $S(\mathfrak{o}\mathfrak{x}) \leq \frac{1}{2} N_\lambda$ by $\mathfrak{Q}_\lambda(\mathfrak{o})$, and let $X_\lambda$ denote the volume of $\mathfrak{Q}_\lambda(\mathfrak{H})$.

Since $M_\lambda \leq N_\lambda$, $\mathfrak{Q}_\lambda(\mathfrak{H})$ wholly contains the region $\mathfrak{P}_\lambda(\mathfrak{H})$, and hence
\[\Pi_\lambda \leq X_\lambda.\]
On the other hand, since $N_\lambda \leq n M_\lambda \leq G$, $\mathfrak{Q}_\lambda(\mathfrak{H})$ lies wholly in the body of spans $\leq \frac{\Omega - 1}{2} + \frac{G}{2g}$ from $\mathfrak{o}$, and it follows that
\[X_\lambda \leq \left(\Omega - 1 + \frac{G}{g}\right)^n.\]

\Pg{227}We can now think of inequality \FR{55-1}{(1)} as following instead from this last inequality, the relation
\FA{55-2}\[\frac{X_\lambda}{\Omega^n} = \frac{X_\lambda}{\Pi_\lambda} \cdots \frac{X_1}{\Pi_1} M_1^{\nu_1} \ldots M_\lambda^{\nu_\lambda} \frac{J}{2^n}, \tag{2}\]
and the $\lambda$ inequalities $\Pi_\varkappa \leq X_\varkappa$ for $\varkappa = 1, \ldots \lambda$. Here the $2\lambda$ quantities $\Pi_\varkappa$ and $X_\varkappa$ depend essentially on the number $\Omega$.

\emph{The significance of $N_\lambda$ is that the region $\mathfrak{Q}_\lambda(\mathfrak{G})$ fills the whole manifold $\mathfrak{X}$,} and so coincides with $\mathfrak{V} + \mathfrak{G} - \mathfrak{o}$. By the last theorem in \Go{\Here-57}{54.}, then, as we let the number $\Omega$ grow without bound, the quotient $\frac{X_\lambda}{\Omega^n}$, that is, the left side of \FR{55-2}{(2)}, converges to the volume of $\mathfrak{V}$, hence to $1$. Now what happens to the $\lambda$ quotients on the right side of \FR{55-2}{(2)} that depend on $\Omega$ in this passage to the limit?

By $\mathfrak{P}_\lambda$ let us understand the set of all points of $\mathfrak{P}_\lambda(\mathfrak{G})$ that fall in the interior of $\mathfrak{V}$, together with the boundary of this set. By \Go{\Here-sub-54-III}{54. III.} this set $\mathfrak{P}_\lambda$ then has a definite volume, which we will call $P_\lambda$, and this quantity $P_\lambda$ is at the same time the limit of $\frac{\Pi_\lambda}{\Omega^n}$ as the number $\Omega$ grows without bound. Correspondingly, let $\mathfrak{Q}_\lambda$ denote the whole region $\mathfrak{V}$, and also write $Q_\lambda$ for its volume, that is, $1$. The quotient $\frac{X_\lambda}{\Pi_\lambda}$ then converges in the limit for $\Omega = \infty$ to $\frac{Q_\lambda}{P_\lambda}$, and from $\Pi_\lambda \leq X_\lambda$ we thus have
\[P_\lambda \leq Q_\lambda.\]

Now let $\varkappa$ have one of the values $1, \ldots \lambda - 1$, and use the decomposition $\mathfrak{x} = \mathfrak{x}', \mathfrak{x}''$ belonging to this value $\varkappa$, together with all the notation that goes with it, such as $\mathfrak{X}'$, $\mathfrak{G}'$, $\mathfrak{V}'$ and so on. As we have already noted, $\mathfrak{G}'$, $\mathfrak{V}'$ are for $\mathfrak{X}'$ what $\mathfrak{G}$, $\mathfrak{V}$ are for $\mathfrak{X}$. Let the set of all systems $\mathfrak{x}''$ from the body $\mathfrak{P}_\varkappa(\mathfrak{o})$ be denoted, as in \Go{\Here-56}{53.}, by $\mathfrak{P}_\varkappa''$. If we use $\mathfrak{f} = \mathfrak{f}', \mathfrak{f}''$ to denote any point in $\mathfrak{P}_\varkappa(\mathfrak{o})$, then any body $\mathfrak{P}_\varkappa(\mathfrak{x}', \mathfrak{o}'')$ always consists of exactly the points $\mathfrak{x}' + \mathfrak{f}' - \mathfrak{o}', \mathfrak{f}''$, and so the entire region $\mathfrak{P}_\varkappa(\mathfrak{X}', \mathfrak{o}'')$ is simply $\mathfrak{X}', \mathfrak{P}_\varkappa''$. Then the passage from $\mathfrak{P}_\varkappa(\mathfrak{o})$ to $\mathfrak{Q}_\varkappa(\mathfrak{o})$ again changes only the systems $\mathfrak{f}'$ in the points $\mathfrak{f}', \mathfrak{f}''$. — Now by $\mathfrak{P}_\varkappa$ and $\mathfrak{Q}_\varkappa$ let us understand the sets of all points of $\mathfrak{P}_\varkappa(\mathfrak{G}', \mathfrak{o}'')$ and $\mathfrak{Q}_\varkappa(\mathfrak{G}', \mathfrak{o}'')$, \Pg{228}respectively, that fall in the interior of $\mathfrak{V}', \mathfrak{P}_\varkappa''$, in each case together with the corresponding boundary. By reasoning very much like that in \Go{\Here-sub-54-III}{54. III.}, we see, first, that these regions $\mathfrak{P}_\varkappa$ and $\mathfrak{Q}_\varkappa$ have definite volumes, which we will call $P_\varkappa$ and $Q_\varkappa$, and second, that it is to these very quantities $P_\varkappa$ and $Q_\varkappa$ that the quotients
\[\frac{\Pi_\varkappa}{\Omega^{\mu_\varkappa}} \quad \text{and} \quad \frac{X_\varkappa}{\Omega^{\mu_\varkappa}}\]
converge as $\Omega$ grows without bound. Thus the ratio $\frac{X_\varkappa}{\Pi_\varkappa}$ converges for $\Omega = \infty$ to $\frac{Q_\varkappa}{P_\varkappa}$, and from $\Pi_\varkappa \leq X_\varkappa$ it follows that
\[P_\varkappa \leq Q_\varkappa \qquad (\varkappa = 1, \ldots \lambda - 1).\]

So by letting the number $\Omega$ grow without bound we pass from equation \FR{55-2}{(2)} to the relation
\[1 = \frac{Q_\lambda}{P_\lambda} \cdots \frac{Q_1}{P_1} M_1^{\nu_1} \cdots M_\lambda^{\nu_\lambda} \frac{J}{2^n}.\]
The quantities appearing here are now all independent of $\Omega$, and the first consequence is this:

{\itshape The equality sign occurs in \FR{55-1}{(1)} if and only if the equality sign holds in every single one of the $\lambda$ inequalities $P_\varkappa \leq Q_\varkappa$ for $\varkappa = 1, \ldots \lambda$.\par}

\AtKey{\Here-sub-55-II}II. Now for each index $\varkappa$ the difference between the case $P_\varkappa < Q_\varkappa$ and the case $P_\varkappa = Q_\varkappa$ is in a certain way already apparent in the region $\mathfrak{P}_\varkappa(\mathfrak{o})$ alone.

First let $\varkappa$ have one of the values $1, \ldots \lambda - 1$, and use the decomposition $\mathfrak{x} = \mathfrak{x}', \mathfrak{x}''$ belonging to this $\varkappa$. Every point $\mathfrak{x}', \mathfrak{x}''$ then has a definite smallest radial distance from the set $\mathfrak{X}', \mathfrak{o}''$. It always agrees with the smallest radial distance from $\mathfrak{o}$ to the set $\mathfrak{X}', \mathfrak{x}''$, and this radial distance was denoted in \Go{\Here-sub-53-IV}{53. IV.} by $S''(\mathfrak{o}''\mathfrak{x}'')$. The points of the lattice $\mathfrak{G}$ lying in $\mathfrak{X}', \mathfrak{o}''$ make up exactly the set $\mathfrak{G}', \mathfrak{o}''$. Further, every point $\mathfrak{x}$ has a definite smallest radial distance from this new set $\mathfrak{G}', \mathfrak{o}''$ (that is, here $\mathfrak{G}_\varkappa', \mathfrak{o}_\varkappa''$); let this new radial distance be denoted by $\varphi_\varkappa(\mathfrak{x})$. Naturally, we must then always have $S''(\mathfrak{o}''\mathfrak{x}'') \leq \varphi_\varkappa(\mathfrak{x})$. Further, for any two points $\mathfrak{a}$ and $\mathfrak{b}$ we must always have
\FA{55-3}\[\varphi_\varkappa(\mathfrak{b}) \leq \varphi_\varkappa(\mathfrak{a}) + S(\mathfrak{a}\mathfrak{b}). \tag{3}\]

Now at points on the boundary of the region $\mathfrak{P}_\varkappa(\mathfrak{G}', \mathfrak{o}'')$ the function $\varphi_\varkappa(\mathfrak{x})$ plainly \Pg{229}always has the value $\frac{1}{2} M_\varkappa$. In the interior of this region it is in any case always $\leq \frac{1}{2} M_\varkappa$, and outside it always $> \frac{1}{2} M_\varkappa$. Further, all the values it takes in the whole region $\mathfrak{X}'$, $\mathfrak{P}_\varkappa''$ it already takes in $\mathfrak{V}'$, $\mathfrak{P}_\varkappa''$. Now by rule \FR{55-3}{(3)} it is a continuous function of the coordinates of $\mathfrak{x}$, and therefore has a definite maximum in the \emph{closed} region $\mathfrak{V}'$, $\mathfrak{P}_\varkappa''$, which we will call $\frac{1}{2} N_\varkappa$. This quantity is now also the maximum of $\varphi_\varkappa(\mathfrak{x})$ in the whole region $\mathfrak{X}'$, $\mathfrak{P}_\varkappa''$, and it is clear that \emph{we have $N_\varkappa > M_\varkappa$ or $N_\varkappa = M_\varkappa$}, the first when $\mathfrak{P}_\varkappa(\mathfrak{G}', \mathfrak{o}'')$ does \emph{not} fill the whole region $\mathfrak{X}'$, $\mathfrak{P}_\varkappa''$, the second when $\mathfrak{P}_\varkappa(\mathfrak{G}', \mathfrak{o}'')$ coincides with $\mathfrak{X}'$, $\mathfrak{P}_\varkappa''$.

Since $\mathfrak{X}'$, $\mathfrak{P}_\varkappa''$ coincides with the region defined as $\mathfrak{P}_\varkappa(\mathfrak{X}', \mathfrak{o}'')$, for any point of $\mathfrak{X}'$, $\mathfrak{P}_\varkappa''$ we can always specify at least one point in the set $\mathfrak{X}'$, $\mathfrak{o}''$ from which the first point has a radial distance of only $\leq \frac{1}{2} M_\varkappa$. Now the region $\mathfrak{X}'$, $\mathfrak{o}''$ is the totality of all points of the form
\[\mathfrak{o} + v_1(\mathfrak{p}_1 - \mathfrak{o}) + \cdots + v_{\mu_\varkappa}(\mathfrak{p}_{\mu_\varkappa} - \mathfrak{o})\]
(see \Go{\Here-53}{50.} \FR{50-3}{(3)}). For integral values $v_1, \ldots v_{\mu_\varkappa}$ this expression always represents a lattice point, hence a point of $\mathfrak{G}'$, $\mathfrak{o}''$. Every point of $\mathfrak{X}'$, $\mathfrak{o}''$ is therefore at a radial distance $\leq \frac{\mu_\varkappa}{2} M_\varkappa$ from at least one point of $\mathfrak{G}'$, $\mathfrak{o}''$. These facts also give $N_\varkappa \leq (\mu_\varkappa + 1) M_\varkappa$, but this upper bound for $N_\varkappa$ will not be needed in what follows.

We can now prove that the condition $Q_\varkappa = P_\varkappa$ is entirely equivalent to $N_\varkappa = M_\varkappa$, the latter equation meaning that $\mathfrak{P}_\varkappa(\mathfrak{G}_\varkappa', \mathfrak{o}_\varkappa'')$ by itself already occupies the whole region $\mathfrak{P}_\varkappa(\mathfrak{X}_\varkappa', \mathfrak{o}_\varkappa'')$.

For a system $\mathfrak{x}''$ in $\mathfrak{P}_\varkappa''$, by $\mathfrak{P}_\varkappa'(\mathfrak{o}', \mathfrak{x}'')$ and $\mathfrak{Q}_\varkappa'(\mathfrak{o}', \mathfrak{x}'')$ let us always understand the totality of all systems $\mathfrak{x}'$ for which $\mathfrak{x}'$, $\mathfrak{x}''$ represents a point of $\mathfrak{P}_\varkappa(\mathfrak{o})$ or $\mathfrak{Q}_\varkappa(\mathfrak{o})$, respectively. Next let $\Pi_\varkappa'(\mathfrak{x}'')$ and $X_\varkappa'(\mathfrak{x}'')$ be the volumes of $\mathfrak{P}_\varkappa'(\mathfrak{H}', \mathfrak{x}'')$ and $\mathfrak{Q}_\varkappa'(\mathfrak{H}', \mathfrak{x}'')$ in $\mathfrak{X}'$. By \Go{\Here-sub-53-IV}{53. IV.} we can always carry $\mathfrak{Q}_\varkappa'(\mathfrak{o}', \mathfrak{x}'')$ by translations into regions that wholly contain $\mathfrak{P}_\varkappa'(\mathfrak{o}', \mathfrak{x}'')$. So if $\mathfrak{P}_\varkappa'(\mathfrak{G}', \mathfrak{x}'')$ covers the whole manifold $\mathfrak{X}'$, the corresponding region $\mathfrak{Q}_\varkappa'(\mathfrak{G}', \mathfrak{x}'')$ must certainly do so too. It follows further that if $\mathfrak{P}_\varkappa(\mathfrak{G}', \mathfrak{o}'')$ fills the whole region $\mathfrak{X}'$, $\mathfrak{P}_\varkappa''$, the same must hold for $\mathfrak{Q}_\varkappa(\mathfrak{G}', \mathfrak{o}'')$. In \Pg{230}that case $\mathfrak{Q}_\varkappa$ and $\mathfrak{P}_\varkappa$ both amount to the \emph{whole} region $\mathfrak{V}'$, $\mathfrak{P}_\varkappa''$, and thus coincide with one another. So we have, first: \emph{if $N_\varkappa = M_\varkappa$, then $Q_\varkappa = P_\varkappa$ as well.}

Now suppose, second, that $N_\varkappa > M_\varkappa$. We can show that in this case we must have $Q_\varkappa > P_\varkappa$. For let $\mathfrak{l}$ be any point in $\mathfrak{X}'$, $\mathfrak{P}_\varkappa''$ for which $\varphi_\varkappa(\mathfrak{l})$ is as large as possible, so that on the one hand $S''(\mathfrak{o}''\mathfrak{l}'') \leq \frac{1}{2} M_\varkappa$ and in addition $\varphi_\varkappa(\mathfrak{l}) = \frac{1}{2} N_\varkappa$. Set $t_\varkappa = \frac{N_\varkappa - M_\varkappa}{2 M_\varkappa}$ if the latter quantity is $\leq 1$, and otherwise $t_\varkappa = 1$. In either case we have $t_\varkappa > 0$ and $\leq 1$. Introduce also $\mathfrak{j}'' = t_\varkappa \mathfrak{o}'' + (1 - t_\varkappa)\mathfrak{l}''$. Then in $\mathfrak{X}'$, $\mathfrak{j}''$ there is certainly a point $\mathfrak{j} = \mathfrak{j}', \mathfrak{j}''$ for which $S(\mathfrak{j}\mathfrak{l}) \leq \frac{t_\varkappa}{2} M_\varkappa$. Hence by \FR{55-3}{(3)}, $\varphi_\varkappa(\mathfrak{j}) \geq \varphi_\varkappa(\mathfrak{l}) - S(\mathfrak{j}\mathfrak{l}) \geq \frac{1}{2} N_\varkappa - \frac{t_\varkappa}{2} M_\varkappa \geq \frac{1 + t_\varkappa}{2} M_\varkappa$, so the body $S(\mathfrak{j}\mathfrak{x}) \leq \frac{t_\varkappa}{2} M_\varkappa$, which we will denote by ${}^{\bullet}\mathfrak{P}_\varkappa(\mathfrak{j})$\Sic{86}, and the region $\mathfrak{P}_\varkappa(\mathfrak{G}', \mathfrak{o}'')$ certainly have no interior point in common. But at the same time we have in $\mathfrak{X}'$, $\mathfrak{j}''$ the point $\mathfrak{e} = \mathfrak{o} + \frac{1 - t_\varkappa}{t_\varkappa}(\mathfrak{l} - \mathfrak{j})$, that is, here we find $\mathfrak{e}'' = \mathfrak{j}''$, and for this point we have $S(\mathfrak{o}\mathfrak{e}) \leq \frac{1 - t_\varkappa}{2} M_\varkappa$. Thus, on the other hand, the body ${}^{\bullet}\mathfrak{P}_\varkappa(\mathfrak{e})$, that is, $S(\mathfrak{e}\mathfrak{x}) \leq \frac{t_\varkappa}{2} M_\varkappa$, still lies wholly in the body $\mathfrak{P}_\varkappa(\mathfrak{o})$.

Now for a moment let $\mathfrak{x}''$ range only over \emph{the interior of} $\mathfrak{P}_\varkappa''$ in $\mathfrak{X}''$. If we then set $\mathfrak{y}'' - \mathfrak{e}'' = t_\varkappa(\mathfrak{x}'' - \mathfrak{o}'')$, the systems $\mathfrak{y}''$ so defined have the same meaning for ${}^{\bullet}\mathfrak{P}_\varkappa(\mathfrak{e})$ as those systems $\mathfrak{x}''$ have for $\mathfrak{P}_\varkappa(\mathfrak{o})$. For such a system $\mathfrak{y}''$ let ${}^{\bullet}\mathfrak{P}_\varkappa'(\mathfrak{e}', \mathfrak{y}'')$ denote in each case the set of systems $\mathfrak{x}'$ for which $\mathfrak{x}'$, $\mathfrak{y}''$ is a point of ${}^{\bullet}\mathfrak{P}_\varkappa(\mathfrak{e})$. By carrying theorem \Go{\Here-57}{54.} \FR{54-2}{(2)} over from the manifold $\mathfrak{X}$ to $\mathfrak{X}'$, we find that the volume of ${}^{\bullet}\mathfrak{P}_\varkappa'(\mathfrak{H}', \mathfrak{y}'')$ in $\mathfrak{X}'$ is certainly always $\geq t_\varkappa^{\mu_\varkappa} \Pi_\varkappa'(\mathfrak{x}'')$.

On the other hand, the systems $\mathfrak{y}''$ themselves belong to the interior of $\mathfrak{P}_\varkappa''$, and let the remaining systems $\mathfrak{x}''$ that are \emph{not} also systems $\mathfrak{y}''$ be denoted by $\mathfrak{z}''$. For every system $\mathfrak{y}''$, the regions $\mathfrak{P}_\varkappa'(\mathfrak{o}', \mathfrak{y}'')$ and ${}^{\bullet}\mathfrak{P}_\varkappa'(\mathfrak{e}', \mathfrak{y}'')$ on the one hand, and $\mathfrak{P}_\varkappa'(\mathfrak{G}', \mathfrak{y}'')$ and ${}^{\bullet}\mathfrak{P}_\varkappa'(\mathfrak{j}', \mathfrak{y}'')$ on the other, plainly form configurations in $\mathfrak{X}'$ like those we required in \Go{\Here-sub-54-II}{54. II.} for the bodies $\mathfrak{P}(\mathfrak{o})$ and ${}^{\bullet}\mathfrak{P}(\mathfrak{o})$, $\mathfrak{P}(\mathfrak{G})$ and ${}^{\bullet}\mathfrak{P}(\mathfrak{j})$ in $\mathfrak{X}$. Set $\vartheta_\varkappa = \frac{M_{\varkappa+1} - M_\varkappa}{M_\varkappa}$ if the latter quantity \Pg{231}is $\leq 1$, and otherwise $\vartheta_\varkappa = 1$. In either case we have $\vartheta_\varkappa > 0$ and $\leq 1$, and now $\mathfrak{Q}_\varkappa'(\mathfrak{o}', \mathfrak{y}'')$ always comes from $\mathfrak{P}_\varkappa'(\mathfrak{o}', \mathfrak{y}'')$ by a dilatation in a ratio $\geq 1 + \vartheta_\varkappa : 1$. If we now carry the theorems \Go{\Here-57}{54.} \FR{54-4}{(4)} and \Go{\Here-57}{54.} \FR{54-1}{(1)} over from the manifold $\mathfrak{X}$ to $\mathfrak{X}'$ as well, and take account of the preceding result, we find
\FA{55-4}\[X_\varkappa'(\mathfrak{y}'') \geq \Pi_\varkappa'(\mathfrak{y}'') + \vartheta_\varkappa^{\mu_\varkappa} t_\varkappa^{\mu_\varkappa} \Pi_\varkappa'(\mathfrak{x}''), \tag{4}\]
where $\mathfrak{x}''$ is always understood to be related to $\mathfrak{y}''$ by $\mathfrak{y}'' - \mathfrak{e}'' = t_\varkappa(\mathfrak{x}'' - \mathfrak{o}'')$. For every system $\mathfrak{z}''$, however, we have at least (see \Go{\Here-56}{53.} \FR{53-5}{(5)})
\FA{55-5}\[X_\varkappa'(\mathfrak{z}'') \geq \Pi_\varkappa'(\mathfrak{z}''). \tag{5}\]

Now take any net of cubes in $\mathfrak{X}''$, let its edge be $t_\varkappa \delta$, and apply \FR{55-4}{(4)} and \FR{55-5}{(5)} to all the systems $\mathfrak{y}''$ and $\mathfrak{z}''$ that occur as centers of cubes of this net. Then the systems $\mathfrak{x}''$ related in \FR{55-4}{(4)} to \emph{these} systems $\mathfrak{y}''$ are exactly all the centers lying in the interior of $\mathfrak{P}_\varkappa''$ of the cubes of a certain net in $\mathfrak{X}''$ with \emph{edge $\delta$}. If we now add all the inequalities \FR{55-4}{(4)} and \FR{55-5}{(5)} so found, multiply the result by $(t_\varkappa \delta)^{n - \mu_\varkappa}$, and let $\delta$ decrease to zero, then by \Go{\Here-sub-52-II}{52. II.} we have
\[X_\varkappa \geq \Pi_\varkappa + t_\varkappa^n \vartheta_\varkappa^{\mu_\varkappa} \Pi_\varkappa,\]
and from this, by the result of part I., it follows that
\[\frac{Q_\varkappa}{P_\varkappa} \geq 1 + t_\varkappa^n \vartheta_\varkappa^{\mu_\varkappa} > 1.\]

Finally, consider the case $\varkappa = \lambda$. If the relation $N_\lambda = M_\lambda$ holds, then $\mathfrak{P}_\lambda(\mathfrak{G})$ fills the whole manifold $\mathfrak{X}$, and so we have $P_\lambda = 1$ and hence also $Q_\lambda = P_\lambda$. — But if $N_\lambda > M_\lambda$, choose any point $\mathfrak{l}$ for which the smallest radial distance from $\mathfrak{G}$, that is, $\varphi_\lambda(\mathfrak{l})$, is $= \frac{1}{2} N_\lambda$. Set $\vartheta_\lambda = \frac{N_\lambda - M_\lambda}{M_\lambda}$ if the latter quantity is $\leq 1$, and otherwise $\vartheta_\lambda = 1$; in either case $\vartheta_\lambda > 0$ and $\leq 1$. Then on the one hand the body $S(\mathfrak{l}\mathfrak{x}) \leq \frac{\vartheta_\lambda}{2} M_\lambda$ and the region $\mathfrak{P}_\lambda(\mathfrak{G})$ have no interior point in common, and on the other hand $\mathfrak{Q}_\lambda(\mathfrak{o})$ comes from $\mathfrak{P}_\lambda(\mathfrak{o})$ by a dilatation in a ratio $\geq 1 + \vartheta_\lambda : 1$. The theorem in \Go{\Here-sub-54-II}{54. II.}, if we also take account of the remark at \Pg{232}the end there, now gives $X_\lambda \geq \Pi_\lambda + \vartheta_\lambda^n \Pi_\lambda$, and it follows that $\frac{Q_\lambda}{P_\lambda} \geq 1 + \vartheta_\lambda^n > 1$.

{\itshape Thus the necessary and sufficient condition for the equality sign to occur in \FR{55-1}{(1)} is that the $\lambda$ equations $N_1 = M_1, \ldots N_\lambda = M_\lambda$ hold. \textup{Developing these conditions further leads at once to simple final results.}\par}

\AtKey{\Here-sub-55-III}III. Define $\lambda$ bodies $\mathfrak{R}_1(\mathfrak{o}), \ldots \mathfrak{R}_\lambda(\mathfrak{o})$ as follows. First let $\mathfrak{R}_1(\mathfrak{o})$ denote the body $S(\mathfrak{o}\mathfrak{x}) \leq \frac{1}{2} M_1$. Then from $\mathfrak{R}_\varkappa(\mathfrak{o})$, for $\varkappa = 1, \ldots \lambda - 1$, derive $\mathfrak{R}_{\varkappa+1}(\mathfrak{o})$ in each case by changing every point $\mathfrak{x}_\varkappa'$, $\mathfrak{x}_\varkappa''$ of the former region into $\mathfrak{x}_\varkappa'$, $\mathfrak{y}_\varkappa''$ in such a way that $\mathfrak{y}_\varkappa'' - \mathfrak{o}_\varkappa'' = \frac{M_{\varkappa+1}}{M_\varkappa}(\mathfrak{x}_\varkappa'' - \mathfrak{o}_\varkappa'')$. That is, proceed in the same way as we would in deriving the body $\mathfrak{P}_{\varkappa+1}(\mathfrak{o})$ from $\mathfrak{Q}_\varkappa(\mathfrak{o})$. In the end $\mathfrak{R}_\lambda(\mathfrak{o})$ will have simply this character: as $x_1, \ldotp \quad x_n$ ranges over the body $S(\mathfrak{o}\mathfrak{x}) \leq 1$, the point with coordinates $\frac{S_1}{2} x_1, \ldots \frac{S_n}{2} x_n$ traces out the region $\mathfrak{R}_\lambda(\mathfrak{o})$.

Now first $\mathfrak{R}_1(\mathfrak{o})$ is identical to $\mathfrak{P}_1(\mathfrak{o})$, and hence $\mathfrak{R}_1(\mathfrak{G}_1', \mathfrak{o}_1'')$ to $\mathfrak{P}_1(\mathfrak{G}_1', \mathfrak{o}_1'')$, and the individual bodies $\mathfrak{R}_1(\mathfrak{g}_1', \mathfrak{o}_1'')$ are entirely distinct in their interior points. If $N_1 = M_1$ now holds, then from what we saw in \Go{\Here-sub-55-II}{II}., $\mathfrak{P}_1(\mathfrak{G}_1', \mathfrak{o}_1'')$ fills the whole region $\mathfrak{X}_1'$, $\mathfrak{P}_1''$, and $\mathfrak{Q}_1(\mathfrak{G}_1', \mathfrak{o}_1'')$ coincides with $\mathfrak{P}_1(\mathfrak{G}_1', \mathfrak{o}_1'')$, that is, with $\mathfrak{R}_1(\mathfrak{G}_1', \mathfrak{o}_1'')$. Consequently $\mathfrak{P}_2(\mathfrak{G}_1', \mathfrak{o}_1'')$ coincides with $\mathfrak{R}_2(\mathfrak{G}_1', \mathfrak{o}_1'')$, and $\mathfrak{P}_2(\mathfrak{G}_2', \mathfrak{o}_2'')$ with $\mathfrak{R}_2(\mathfrak{G}_2', \mathfrak{o}_2'')$. And as is clear here from the way this last region is formed, the individual bodies $\mathfrak{R}_2(\mathfrak{g}_2', \mathfrak{o}_2'')$ are entirely distinct in their interior points. If we assume the relation $N_2 = M_2$, then by the above $\mathfrak{P}_2(\mathfrak{G}_2', \mathfrak{o}_2'')$ fills the whole region $\mathfrak{X}_2'$, $\mathfrak{P}_2''$, and $\mathfrak{Q}_2(\mathfrak{G}_2', \mathfrak{o}_2'')$ coincides with $\mathfrak{P}_2(\mathfrak{G}_2', \mathfrak{o}_2'')$. If in addition $N_1 = M_1$, then $\mathfrak{Q}_2(\mathfrak{G}_2', \mathfrak{o}_2'')$ also coincides with $\mathfrak{R}_2(\mathfrak{G}_2', \mathfrak{o}_2'')$, and hence in turn $\mathfrak{P}_3(\mathfrak{G}_2', \mathfrak{o}_2'')$ with $\mathfrak{R}_3(\mathfrak{G}_2', \mathfrak{o}_2'')$, and so on. By carrying this reasoning through, we finally see \emph{that if all the $\lambda$ equations}
\[N_1 = M_1, \ldots N_\lambda = M_\lambda\]
\emph{hold, $\mathfrak{R}_\lambda(\mathfrak{o})$ will in any case be a residue region in $\mathfrak{X}$}, though of a special kind, which we will now examine more closely.

\Pg{233}For this purpose let $\varkappa$ be any one we choose of the numbers $1, \ldots \lambda - 1$. We will speak only of the decomposition $\mathfrak{x} = \mathfrak{x}', \mathfrak{x}''$ belonging to this value $\varkappa$, and for short write $\mu_\varkappa = m$. Let $\mathfrak{K}$ denote the body $S(\mathfrak{o}\mathfrak{x}) \leq 1$, $J$ its volume, $\mathfrak{K}''$ the set of the systems $\mathfrak{x}''$ in the body $\mathfrak{K}$, and finally $J''$ the volume of $\mathfrak{K}''$ in $\mathfrak{X}''$. We get the systems $\mathfrak{x}''$ occurring in $\mathfrak{R}_\varkappa(\mathfrak{o})$, whose totality is the region $\mathfrak{P}_\varkappa''$, from the formula
\[\mathfrak{x}'' - \mathfrak{o}'' = \frac{1}{2} M_\varkappa(\mathfrak{c}'' - \mathfrak{o}'')\]
as $\mathfrak{c}''$ ranges over $\mathfrak{K}''$. For a system $\mathfrak{c}''$ of $\mathfrak{K}''$, let $\mathfrak{K}'(\mathfrak{c}'')$ denote the set of systems $\mathfrak{x}'$ for which $\mathfrak{x}', \mathfrak{c}''$ is a point of $\mathfrak{K}$, and $J'(\mathfrak{c}'')$ the volume of $\mathfrak{K}'(\mathfrak{c}'')$ in $\mathfrak{X}'$. Further, for the system $\mathfrak{x}''$ corresponding here to $\mathfrak{c}''$, let $\mathfrak{R}_\varkappa'(\mathfrak{o}', \mathfrak{x}'')$ denote the set of systems $\mathfrak{x}'$ for which $\mathfrak{x}', \mathfrak{x}''$ is a point of $\mathfrak{R}_\varkappa(\mathfrak{o})$. The volume of $\mathfrak{R}_\varkappa'(\mathfrak{o}', \mathfrak{x}'')$ in $\mathfrak{X}'$ is then given in each case by $\frac{1}{2^m} M_1^{\nu_1} \ldots M_\varkappa^{\nu_\varkappa} J'(\mathfrak{c}'')$.

Now assume first the equations
\FA{55-6}\[N_1 = M_1, \ldots N_\varkappa = M_\varkappa. \tag{6}\]
The consequence of these $\varkappa$ equations, from what we have set out above, is that the individual bodies $\mathfrak{R}_\varkappa(\mathfrak{g}', \mathfrak{o}'')$ are entirely distinct from one another in their interior points and together fill the whole region $\mathfrak{X}', \mathfrak{P}_\varkappa''$. These facts in turn are exactly equivalent to saying that for each system $\mathfrak{x}''$ in the interior of $\mathfrak{P}_\varkappa''$, the set $\mathfrak{R}_\varkappa'(\mathfrak{o}', \mathfrak{x}'')$ is a residue region in $\mathfrak{X}'$. Now a residue region in its own variables always has a volume $= 1$. So on the one hand we find that $J'(\mathfrak{c}'')$ is constant $= J'(\mathfrak{o}'')$ in the \emph{interior} of $\mathfrak{K}''$, and hence by \Go{\Here-sub-52-III}{52. III.} constant throughout the \emph{whole} region $\mathfrak{K}''$. On the other hand, we have
\FA{55-7}\[M_1^{\nu_1} \ldots M_\varkappa^{\nu_\varkappa} J'(\mathfrak{o}'') = 2^m. \tag{7}\]

The nature of the first condition was made quite clear in \Go{\Here-sub-52-IV}{52. IV}. To be sure, the lemma appealed to there at \FR{55-7}{(7)} still needs a proof, which will be given in the next two sections. If $J'(\mathfrak{c}'')$ is constant in $\mathfrak{K}''$, then by the reasoning there, there is always a definite substitution
\[\begin{array}{ccccccccc} x_1 & = & y_1 & + & a_1^{(m+1)} x_{m+1} & + & \cdots & + & a_1^{(n)} x_n, \\ \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots & \dots \\ x_m & = & y_m & + & a_m^{(m+1)} x_{m+1} & + & \cdots & + & a_m^{(n)} x_n\end{array}\]
with \emph{the} effect that in $\mathfrak{K}$ the variables $y_1, \ldots y_m$ and $x_{m+1}, \ldots x_n$ \Pg{234}range quite independently of one another. That is, we get $\mathfrak{K}$ by taking for $x_{m+1}, \ldots x_n$ all the systems $\mathfrak{x}''$ of $\mathfrak{K}''$ and, for every single one of these systems $x_{m+1}, \ldots x_n$, always taking for $y_1, \ldots y_m$ all the systems $\mathfrak{x}'$ of $\mathfrak{K}'(\mathfrak{o}'')$. The constancy of $J'(\mathfrak{c}'')$ gives the further equation $J = J'(\mathfrak{o}'') J''$.

Now relation \FR{55-7}{(7)} plainly says nothing other than that $\mathfrak{K}'(\mathfrak{o}'')$ is an \emph{extremal gauge body in} $\mathfrak{X}'$. Notice also that this body is here \emph{adjusted to the coordinates $x_1, \ldots x_m$}.

Equations \FR{55-6}{(6)} have further consequences. As we already noted in \Go{\Here-sub-55-II}{II}., we always have $S''(\mathfrak{o}'', \mathfrak{x}'') \leq \varphi_\varkappa(\mathfrak{x})$. Now here the region $\mathfrak{X}', \mathfrak{P}_\varkappa''$, that is, $S''(\mathfrak{o}'', \mathfrak{x}'') \leq \frac{1}{2} M_\varkappa$, is the same as the region denoted by $\mathfrak{P}_\varkappa(\mathfrak{G}', \mathfrak{o}'')$. So whenever a point $\mathfrak{u}$ satisfies the equation $S''(\mathfrak{o}''\mathfrak{u}'') = \frac{1}{2} M_\varkappa$, we will also have $\varphi_\varkappa(\mathfrak{u}) = \frac{1}{2} M_\varkappa$. On the other hand, let $\mathfrak{x}$ be any point outside $\mathfrak{P}_\varkappa(\mathfrak{G}', \mathfrak{o}'')$. Here not only does $\varphi_\varkappa(\mathfrak{x}) > \frac{1}{2} M_\varkappa$ hold for it, but we also always have $S''(\mathfrak{o}'', \mathfrak{x}'') > \frac{1}{2} M_\varkappa$. There is then always a definite system $\mathfrak{u}''$ on the segment $\mathfrak{o}''\mathfrak{x}''$ in $\mathfrak{X}''$ for which $S''(\mathfrak{o}''\mathfrak{u}'') = \frac{1}{2} M_\varkappa$, $S''(\mathfrak{u}''\mathfrak{x}'') = S''(\mathfrak{o}''\mathfrak{x}'') - \frac{1}{2} M_\varkappa$, and we can choose a point $\mathfrak{u}$, lying in $\mathfrak{X}', \mathfrak{u}''$, for which $S(\mathfrak{u}\mathfrak{x}) = S''(\mathfrak{u}''\mathfrak{x}'')$. Now by what we just noted, $\varphi_\varkappa(\mathfrak{u}) = \frac{1}{2} M_\varkappa$, and from this and $\varphi_\varkappa(\mathfrak{x}) \leq \varphi_\varkappa(\mathfrak{u}) + S(\mathfrak{u}\mathfrak{x})$ we also find $\varphi_\varkappa(\mathfrak{x}) \leq S''(\mathfrak{o}''\mathfrak{x}'')$. So now outside the region $\mathfrak{P}_\varkappa(\mathfrak{G}', \mathfrak{o}'')$, that is, when $\varphi_\varkappa(\mathfrak{x}) > \frac{1}{2} M_\varkappa$, we always have $\varphi_\varkappa(\mathfrak{x}) = S''(\mathfrak{o}''\mathfrak{x}'')$.

Let us write as in \Go{\Here-50}{47.}
\[M_1 = S_1 = \cdots = S_{\mu_1}, \ldots M_\lambda = S_{\mu_{\lambda-1}+1} = \cdots = S_{\mu_\lambda},\]
and let $\mathfrak{p}_1, \ldots \mathfrak{p}_n$ be a system of $n$ lattice points in $n$ independent directions from $\mathfrak{o}$ with the radial distances
\[S(\mathfrak{o}\mathfrak{p}_1) = S_1, \ldots S(\mathfrak{o}\mathfrak{p}_n) = S_n.\]
Then, as is clear from \Go{\Here-50}{47.}, $\mathfrak{X}', \mathfrak{o}''$ is here precisely the manifold through $\mathfrak{o}, \mathfrak{p}_1, \ldots \mathfrak{p}_m$, and the successive values $\varphi_\varkappa(\mathfrak{p}_{m+1}), \ldots \varphi_\varkappa(\mathfrak{p}_n)$ cannot be smaller than
\[S(\mathfrak{o}\mathfrak{p}_{m+1}), \ldots S(\mathfrak{o}\mathfrak{p}_n),\]
\Pg{235}respectively. So they simply agree with these latter quantities, and we now conclude that
\[S''(\mathfrak{o}''\mathfrak{p}''_{m+1}) = S_{m+1}, \ldots S''(\mathfrak{o}''\mathfrak{p}_n'') = S_n.\]
Here $\mathfrak{p}''_{m+1}, \ldots \mathfrak{p}_n''$ are $n - m$ systems in $\mathfrak{X}''$ from the lattice $\mathfrak{G}''$, lying in $n - m$ independent directions from $\mathfrak{o}''$. Conversely, if $\mathfrak{q}''_{m+1}, \ldots \mathfrak{q}_n''$ are any $n - m$ systems of this kind from $\mathfrak{G}''$, we can always choose in the manifolds $\mathfrak{X}', \mathfrak{q}''_{m+1}, \ldots \mathfrak{X}', \mathfrak{q}_n''$ lattice points $\mathfrak{q}_{m+1}, \ldots \mathfrak{q}_n$ for which the radial distances $\varphi_\varkappa(\mathfrak{q}_{m+1}), \ldots \varphi_\varkappa(\mathfrak{q}_n)$ are given precisely by $S(\mathfrak{o}\mathfrak{q}_{m+1}), \ldots S(\mathfrak{o}\mathfrak{q}_n)$. Now since $\mathfrak{p}_1, \ldots \mathfrak{p}_m, \mathfrak{q}_{m+1}, \ldots \mathfrak{q}_n$ are then certainly in $n$ independent directions from $\mathfrak{o}$, it follows that $S''(\mathfrak{o}''\mathfrak{q}''_{m+1}), \ldots S''(\mathfrak{o}''\mathfrak{q}_n'')$, arranged in order of size, are always $\geq S_{m+1}, \ldots \geq S_n$. Thus for the radial distances $S''(\mathfrak{a}''\mathfrak{b}'')$ in $\mathfrak{X}''$ we find that \emph{the smallest system of radial distances in independent directions in the lattice} $\mathfrak{G}''$ consists of precisely the quantities $S_{m+1}, \ldots S_n$. Notice also that the body $S''(\mathfrak{o}''\mathfrak{x}'') \leq 1$, that is, $\mathfrak{K}''$, is here \emph{adjusted to the coordinates $x_{m+1}, \ldots x_n$}.

By equation \FR{55-7}{(7)} and $J = J'(\mathfrak{o}'')J''$, inequality \FR{55-1}{(1)} reduces to
\[M_{\varkappa+1}^{\nu_{\varkappa+1}} \ldots M_\lambda^{\nu_\lambda} J'' \leq 2^{n-m}\Sic{87},\]
and in view of the interpretation we have just found for $M_{\varkappa+1}, \ldots M_\lambda$, the further requirement for the equality sign to occur in \FR{55-1}{(1)} is now precisely that $\mathfrak{K}''$ be an \emph{extremal gauge body in} $\mathfrak{X}''$. But for the bodies $\mathfrak{K}'(\mathfrak{o}'')$ and $\mathfrak{K}''$ the number $\lambda$ is replaced by the smaller numbers $\varkappa$ and $\lambda - \varkappa$. So, bearing in mind the nature of the case $\lambda = 1$ set out at the beginning of this section, we can state the following theorem at once:

{\itshape Take any positive numbers $\nu_1, \ldots \nu_\lambda$ with sum $n$ and set $\mu_0 = 0, \mu_1 = \nu_1, \ldots \mu_\lambda = \nu_1 + \cdots + \nu_\lambda = n$. Then introduce any substitution
\FA{55-8}\[\begin{gathered} x_h = \frac{2y_h}{M_\varkappa} + a_h^{(\mu_\varkappa+1)} y_{\mu_\varkappa+1} + \cdots + a_h^{(n)} y_n \\ (h = \mu_{\varkappa-1} + 1, \ldots \mu_\varkappa;\ \varkappa = 1, \ldots \lambda - 1), \\ x_h = \frac{2y_h}{M_\lambda} \qquad (h = \mu_{\lambda-1} + 1, \ldots \mu_\lambda),\end{gathered} \tag{8}\]
with $0 < M_1 < \cdots < M_\lambda$, but with the quantities $M_\varkappa$ and $a_h^{(k)}$ otherwise chosen at will, and for $\varkappa = 1, \ldots \lambda$ \Pg{236}let $y_{\mu_{\varkappa-1}+1}, \ldots y_{\mu_\varkappa}$ in each case trace out an arbitrarily chosen residue region $\mathfrak{R}^{(\varkappa)}$ in the manifold of these variables. This always gives in $x_1, \ldots x_n$ an extremal gauge body $\mathfrak{K}$ that is also adjusted to the particular variables $x_1, \ldots x_n$. And every extremal gauge body that is also adjusted to $x_1, \ldots x_n$ can be obtained in this way, and only by a choice of $\lambda$ and of the $\nu_\varkappa, M_\varkappa, a_h^{(k)}, \mathfrak{R}^{(\varkappa)}$.\par}

With this theorem, finding all the \emph{extremal gauge bodies} is reduced to finding the \emph{residue regions} in manifolds of $n$ and of fewer variables.

The residue region denoted here by $\mathfrak{R}^{(\varkappa)}$ certainly has in its own manifold, which is one of $\nu_\varkappa$ variables, \emph{no more} than $2^{\nu_\varkappa+1} - 2$ essential supporting planes (cf. \Go{\Here-sub-34-II}{34. II.}). If we now introduce the variables $x_1, \ldots x_n$ into the equations of these planes by \FR{55-8}{(8)}, and take each value $\varkappa = 1, \ldots \lambda$ in turn, we get exactly \emph{all the essential supporting planes} of the extremal gauge body $\mathfrak{K}$. Their number is thus $\leq (2^{\nu_1+1} - 2) + \cdots + (2^{\nu_\lambda+1} - 2)$; for a $\lambda > 1$, this last sum is always $< 2^{n+1} - 2$. Further, we note that if $\lambda > 1$, then \emph{rational} directions must occur in certain of the planes specified here, since the equations of the planes do not actually contain all the variables $x_1, \ldots x_n$.

On the other hand, a region $\mathfrak{R}^{(\varkappa)}$ does have \emph{at least} $2\nu_\varkappa$ supporting planes. Now if the body $\mathfrak{K}$ is to be a \emph{parallelepiped} in particular, and so itself have \emph{only} $2n$ essential supporting planes, then each region $\mathfrak{R}^{(\varkappa)}$ must itself be a parallelepiped. — If for the cases $\lambda > 1$ we take account of the remark just made, and for $\lambda = 1$ of the reasoning in \Go{\Here-sub-41-II}{41. II.}, we see in particular: \emph{A parallelepiped with no rational directions on its boundary can never be an extremal gauge body.}

\setcounter{footnote}{0}\PaperStart{59}{56. An auxiliary discussion of ovals}
\SecTitle{56.}{An auxiliary discussion of \Example{63}ovals.}

A little while ago we used the lemmas that were stated at \Go{\Here-55}{52.} \FR{52-7}{(7)} but left without proof there. To put the last results on a completely firm footing, we now need to prove those lemmas. We begin by looking more closely at what happens in the case $n = 2$.

\AtKey{\Here-sub-56-I}\Pg{237}I. First, with an eye to what follows, let us recall the proof of a familiar property of continuous functions. Let $y(x)$ be a continuous function of $x$ throughout an interval $a_0 \leq x \leq a_1$, and let $y(a_0) = b_0$, $y(a_1) = b_1$ and $b_0 < b_1$. Now let $b$ be any given value $\geq b_0$ and $\leq b_1$, and let $a$ be the \emph{greatest lower} bound (see \Go{\Here-23}{20.}) of all the values $x$ in the interval $a_0 \leq x \leq a_1$ at which $y(x) - b > 0$. We cannot then have $y(a) - b > 0$, for that would in any case require $a > a_0$, and by the continuity of $y(x)$ at $x = a$ we would run into a contradiction to the notion of a lower bound on the side of the \emph{smaller} values $x$. Nor can we have $y(a) - b < 0$, for that would require $a < a_1$, and by the continuity of $y(x)$ at $x = a$ we would find a contradiction to the nature of a \emph{greatest} lower bound on the side of the \emph{larger} values $x$. So we must then have $y(a) = b$.

If in particular $y(x)$ is a strictly increasing function of $x$ on the interval $a_0 \leq x \leq a_1$, then for each value $y$ that is $\geq b_0$ and $\leq b_1$ there can also be only \emph{one} value $x$ for which $y(x) = y$. Let this value be denoted by $x(y)$. Conversely, it is of course a strictly increasing function of $y$ on the interval $b_0 \leq y \leq b_1$, and we see that this function too is \emph{continuous}. For any given change in the variable $x$ from a value $a$ always corresponds to a definite change in the function $y(x)$ from $y(a) = b$ in the same direction, and then any smaller change in the variable $y$ from $b$ in this direction must always correspond to a change in $x(y)$ smaller than the one first given.

\AtKey{\Here-sub-56-II}II. In this book the names “nowhere concave body” and “volume” have been introduced for certain notions concerning manifolds of $n$ variables. These expressions were chosen so that for general $n$ we could keep before us the geometric picture of those notions that is possible when $n = 3$. But they do not fit when we speak expressly of $n = 2$, and so for this case, which we now take up in particular, let us use in their place the words \emph{oval}\footnote{Mr. Brunn has uncovered many very interesting properties of nowhere concave figures in two and three dimensions in the papers: \emph{Ueber Ovale und Eiflächen}, inaugural dissertation, Munich 1887; \emph{Ueber Curven ohne Wendepunkte}, habilitation thesis, Munich 1889; \emph{Referat über eine Arbeit: Exacte Grundlagen für eine Theorie der Ovale}, Sitzungsber. d. math.-physik. Classe der bayer. Akad. d. Wiss. 1894, vol. XXIV, pp. 93--111. (See also the end of \Go{\Here-60}{57.} below).} and \emph{area}.

\Pg{238}Now consider a manifold of two variables $x$, $y$. An \emph{oval} in $x$, $y$ is then to be defined (in accordance with \Go{\Here-55}{52.}) as a set of points $x$, $y$ that 1\textsuperscript{0} always has in common with a straight line either no point, or one point, or a segment of points, and that 2\textsuperscript{0} is not itself merely a segment or even a single point. By \Go{\Here-55}{52.}, property 1\textsuperscript{0} for a set of points is equivalent to all the following facts taken together: 3\textsuperscript{0} whenever two points belong to the set, so does every point of the segment joining them; 4\textsuperscript{0} the set is closed; and finally 5\textsuperscript{0} there are lower as well as upper bounds for the values of the coordinates $x$, $y$ in it.

Let $\mathfrak{A}$ be such an oval in $x$, $y$, and $J(\mathfrak{A})$ its area in $x$, $y$. Next let $\xi$ and $v$ be two linear forms in $x$, $y$ with determinant $= 1$. By 4\textsuperscript{0} and 5\textsuperscript{0}, $\xi$ has in $\mathfrak{A}$ a definite \emph{minimum} $\alpha_0$ and a definite \emph{maximum} $\alpha_1$. Further, $v$ has a definite \emph{maximum} on the straight line $\xi = \alpha_0$ in $\mathfrak{A}$, which we will call $\Phi(\alpha_0)$, and a definite \emph{maximum} on the straight line $\xi = \alpha_1$ in $\mathfrak{A}$, which we will call $\Phi(\alpha_1)$. The points of the segment from $\xi = \alpha_0$, $v = \Phi(\alpha_0)$ to $\xi = \alpha_1$, $v = \Phi(\alpha_1)$ are then given by
\FA{56-1}\[\xi = \gamma = (1 - \tau)\alpha_0 + \tau\alpha_1, \quad v = F(\gamma) = (1 - \tau)\Phi(\alpha_0) + \tau\Phi(\alpha_1) \tag{1}\]
for values $\tau \geq 0$ and $\leq 1$. Now on every straight line $\xi = \gamma$ for which the parameter $\gamma$ is $\geq \alpha_0$ and $\leq \alpha_1$, there is always a definite \emph{maximum} of $v$ in $\mathfrak{A}$, which we will denote in each case by $\Phi(\gamma)$. Naturally, we must always have
\FA{56-2}\[\Phi(\gamma) \geq F(\gamma). \tag{2}\]
In particular, we see from this that the smaller of the two values $\Phi(\alpha_0)$, $\Phi(\alpha_1)$ is a \emph{lower} bound for all the values $\Phi(\gamma)$.

Let the set of points defined by $\alpha_0 \leq \xi \leq \alpha_1$, $v = \Phi(\xi)$ be called the \emph{$\xi$-\Example{95}profile} of $\mathfrak{A}$; this set plainly does \emph{not} depend on the form $v$. If $\alpha_0 \leq \gamma_0 < \gamma < \gamma_1 \leq \alpha_1$, then since the segment from $\xi = \gamma_0$, $v = \Phi(\gamma_0)$ to $\xi = \gamma_1$, $v = \Phi(\gamma_1)$ belongs wholly to $\mathfrak{A}$, by the meaning of $\Phi(\gamma)$ we must always have
\FA{56-3}\[\Phi(\gamma) \geq \frac{\gamma_1 - \gamma}{\gamma_1 - \gamma_0} \Phi(\gamma_0) + \frac{\gamma - \gamma_0}{\gamma_1 - \gamma_0} \Phi(\gamma_1). \tag{3}\]
Relation \FR{56-2}{(2)} is included here as a special case. The question \Pg{239}now is how far this law \FR{56-3}{(3)} already exhausts the nature of the function $\Phi(\xi)$. If for a moment we denote a quotient $\frac{\Phi(\xi_1) - \Phi(\xi_0)}{\xi_1 - \xi_0}$ in general by $(\xi_0, \xi_1)$, always taking $\xi_0 < \xi_1$, then inequality \FR{56-3}{(3)} can be put in the two forms $(\gamma_0, \gamma) \geq (\gamma_0, \gamma_1)$ and $(\gamma_0, \gamma_1) \geq (\gamma, \gamma_1)$, which are entirely equivalent to it. We see from this that the function $(\xi_0, \xi_1)$, when either the one or the other argument \emph{increases}, \emph{never increases}. In particular, \FR{56-2}{(2)} is thus equivalent to $(\alpha_0, \gamma) \geq (\alpha_0, \alpha_1)$ and $(\alpha_0, \alpha_1) \geq (\gamma, \alpha_1)$.

Now suppose $\alpha_0 < \xi_0 < \gamma < \xi_1 < \alpha_1$. Then
\[(\alpha_0, \gamma) \geq (\alpha_0, \xi_1), \quad (\xi_0, \alpha_1) \geq (\gamma, \alpha_1).\]
It follows that as soon as we know of even \emph{one} value $\gamma > \alpha_0$ and $< \alpha_1$ that the sign $=$ holds for it in \FR{56-2}{(2)}, we must have throughout the \emph{whole} interval $\alpha_0 \leq \xi \leq \alpha_1$ the equality $\Phi(\xi) = F(\xi)$. From those relations we also infer an \emph{upper} bound for all the values of $\Phi(\xi)$. From
\[(\alpha_0, \gamma) \geq (\xi_0, \gamma) \geq (\gamma, \alpha_1) \quad \text{and} \quad (\alpha_0, \gamma) \geq (\gamma, \xi_1) \geq (\gamma, \alpha_1)\]
we then infer the continuity of $\Phi(\xi)$ at $\xi = \gamma$, which is an entirely arbitrary point in the \emph{interior} of $\alpha_0 \leq \xi \leq \alpha_1$. Finally, it is clear that if we have $(\xi_0, \xi_1) > 0$, and hence $\Phi(\xi_0) < \Phi(\xi_1)$, then the function $\Phi(\xi)$ decreases steadily in the range $\alpha_0 < \xi \leq \xi_0$ as we go from the second endpoint toward the first. If $(\xi_0, \xi_1) < 0$, and hence $\Phi(\xi_0) > \Phi(\xi_1)$, it decreases steadily in the range $\xi_1 \leq \xi < \alpha_1$ as we go from the first endpoint toward the second. Thus in the range $\alpha_0 < \xi < \alpha_1$ the function $\Phi(\xi)$ either never decreases or never increases, or there is a third possibility: we can find two arguments $\gamma_0$, $\gamma_1$ in it such that $\Phi(\xi)$ decreases steadily from the first endpoint toward the second both in $\gamma_0 \geq \xi > \alpha_0$ and in $\gamma_1 \leq \xi < \alpha_1$. Now since we have already found a lower as well as an upper bound for the values of $\Phi(\xi)$, in each of these cases it is clear that as the argument $\xi$ approaches either endpoint within $\alpha_0 < \xi < \alpha_1$, $\Phi(\xi)$ converges to a definite quantity, which we will denote by $\Phi(\alpha_0 + 0)$ or $\Phi(\alpha_1 - 0)$, respectively. From \FR{56-2}{(2)} it then follows that $\Phi(\alpha_0 + 0) \geq \Phi(\alpha_0)$, $\Phi(\alpha_1 - 0) \geq \Phi(\alpha_1)$.

If we appeal again to property 4\textsuperscript{0}, that an oval is always a closed set of points, the points $\xi = \alpha_0$, $v = \Phi(\alpha_0 + 0)$ and $\xi = \alpha_1$, $v = \Phi(\alpha_1 - 0)$ must now also belong to $\mathfrak{A}$. Hence by the meaning of $\Phi(\alpha_0)$ and $\Phi(\alpha_1)$ we can only have $\Phi(\alpha_0 + 0) = \Phi(\alpha_0)$, $\Phi(\alpha_1 - 0) = \Phi(\alpha_1)$. This shows \Pg{240}that the function $\Phi(\xi)$ is continuous at the \emph{endpoints} too, and so is continuous throughout the interval $\alpha_0 \leq \xi \leq \alpha_1$.

Conversely, it is clear that if we have any function $\Phi(\xi)$ defined on an interval $\alpha_0 \leq \xi \leq \alpha_1$ which always obeys law \FR{56-3}{(3)} for any three values $\gamma_0$, $\gamma$, $\gamma_1$ in it with $\gamma_0 < \gamma < \gamma_1$, and for which in addition $\Phi(\alpha_0 + 0)$ is not $> \Phi(\alpha_0)$ and $\Phi(\alpha_1 - 0)$ is not $> \Phi(\alpha_1)$, then the function is continuous throughout its interval. And if we then set
\[\frac{\alpha_1 - \xi}{\alpha_1 - \alpha_0} \Phi(\alpha_0) + \frac{\xi - \alpha_0}{\alpha_1 - \alpha_0} \Phi(\alpha_1) = F(\xi),\]
either $\Phi(\xi) = F(\xi)$ throughout, or the set of points defined just by $\alpha_0 \leq \xi \leq \alpha_1$; $F(\xi) \leq v \leq \Phi(\xi)$ is already an oval (by 5\textsuperscript{0}, 4\textsuperscript{0}, 3\textsuperscript{0}, 2\textsuperscript{0}). The set of points defined by $\alpha_0 \leq \xi \leq \alpha_1$, $v = \Phi(\xi)$ forms a segment in the first case and is the $\xi$-profile of this oval in the second.

Further, on each straight line $\xi = \gamma$, where $\gamma$ is $\geq \alpha_0$ and $\leq \alpha_1$, $v$ always has a definite \emph{minimum} in $\mathfrak{A}$, which we will denote by $\varphi(\gamma)$. The set of points given by $\alpha_0 \leq \xi \leq \alpha_1$, $v = \varphi(\xi)$ would then be the $(-\xi)$-profile of $\mathfrak{A}$. And the oval $\mathfrak{A}$ itself is completely determined by its $\xi$- and $(-\xi)$-profiles, namely as \emph{the} set of points for which $\alpha_0 \leq \xi \leq \alpha_1$, $\varphi(\xi) \leq v \leq \Phi(\xi)$. We can now replace the symbol $\Phi$ in \FR{56-3}{(3)} by $-\varphi$ and get, in particular, the following counterpart to relation \FR{56-2}{(2)}:
\FA{56-4}\[-\varphi(\gamma) \geq -(1 - \tau)\varphi(\alpha_0) - \tau\varphi(\alpha_1) \tag{4}\]
for $\gamma = (1 - \tau)\alpha_0 + \tau\alpha_1$ and $\tau \geq 0$ and $\leq 1$.

Along with $\Phi(\xi)$ and $\varphi(\xi)$, their difference $\Phi(\xi) - \varphi(\xi)$, which we will denote by $\bar{\varphi}(\xi)$, is also a \emph{continuous} function of $\xi$ on the whole interval $\alpha_0 \leq \xi \leq \alpha_1$. Adding \FR{56-2}{(2)} and \FR{56-4}{(4)} gives
\FA{56-5}\[\bar{\varphi}(\gamma) \geq (1 - \tau)\bar{\varphi}(\alpha_0) + \tau\bar{\varphi}(\alpha_1) \tag{5}\]
for $\gamma = (1 - \tau)\alpha_0 + \tau\alpha_1$ and $0 \leq \tau \leq 1$, and in \FR{56-5}{(5)} again either \emph{the sign $=$ holds throughout} or \emph{the sign $>$} holds for \emph{all} values $\gamma > \alpha_0$ and $< \alpha_1$. By 2\textsuperscript{0}, for every value $\gamma$ that is $> \alpha_0$ and $< \alpha_1$ we must now always have $\bar{\varphi}(\gamma) > 0$, whereas $\bar{\varphi}(\alpha_0)$, and likewise $\bar{\varphi}(\alpha_1)$, may also be zero.

Finally, the theorem in \Go{\Here-sub-52-II}{52. II.} can be expressed here as follows:
\FA{56-6}\[J(\mathfrak{A}) = \int\limits_{\alpha_0}^{\alpha_1} \bar{\varphi}(\xi) d\xi. \tag{6}\]

\AtKey{\Here-sub-56-III}\Pg{241}III. Let $\mathfrak{B}$ now be a second oval in $x, y$ and $\mathfrak{J}(\mathfrak{B})$ its area in $x, y$. Let $\beta_0$ be the minimum and $\beta_1$ the maximum of $\xi$ in $\mathfrak{B}$, and finally let $\Psi(\xi)$, $\bar{\psi}(\xi)$ be the functions for $\mathfrak{B}$ corresponding to $\Phi(\xi)$, $\bar{\varphi}(\xi)$ for $\mathfrak{A}$. The ovals $\mathfrak{B}$ and $\mathfrak{A}$ are to be called \emph{\Example{2}similarly stretched in the \Example{50}system of lines} $\xi = \text{const.}$ if
\FA{56-7}\[\bar{\psi}(\beta_0 + \tau(\beta_1 - \beta_0)) : \bar{\varphi}(\alpha_0 + \tau(\alpha_1 - \alpha_0)) = \beta_1 - \beta_0 : \alpha_1 - \alpha_0 \tag{7}\]
holds throughout the interval $0 \leq \tau \leq 1$. If in addition $\beta_1 - \beta_0 = \alpha_1 - \alpha_0$, we may also say \emph{equally stretched} here in place of “similarly stretched.” Plainly, only $\xi$ plays a part in these relations, not the expression for $v$. From theorem \FR{56-6}{(6)} we infer, when relations \FR{56-7}{(7)} hold, that $\mathfrak{J}(\mathfrak{B}) : \mathfrak{J}(\mathfrak{A}) = (\beta_1 - \beta_0)^2 : (\alpha_1 - \alpha_0)^2$, so that the ratio $\beta_1 - \beta_0 : \alpha_1 - \alpha_0$ then depends not on the coefficients of the particular form $\xi$ either, but on the regions $\mathfrak{B}$ and $\mathfrak{A}$ themselves. If we require that $\mathfrak{B}$ be derived from $\mathfrak{A}$ by a \emph{dilatation or translation}, then when $\mathfrak{J}(\mathfrak{B}) \gtrless \mathfrak{J}(\mathfrak{A})$ it can certainly only be a dilatation in the ratio
\[\sqrt{\mathfrak{J}(\mathfrak{B})} : \sqrt{\mathfrak{J}(\mathfrak{A})},\]
and when $\mathfrak{J}(\mathfrak{B}) = \mathfrak{J}(\mathfrak{A})$ only a translation. For this it will be necessary and sufficient, first, that $\mathfrak{B}$ and $\mathfrak{A}$ be similarly stretched in the system of lines $\xi = \text{const.}$ and, in addition, that throughout the interval $0 \leq \tau \leq 1$ we have
\[\frac{\Psi(\beta_0 + \tau(\beta_1 - \beta_0)) - \Psi(\beta_0)}{\beta_1 - \beta_0} = \frac{\Phi(\alpha_0 + \tau(\alpha_1 - \alpha_0)) - \Phi(\alpha_0)}{\alpha_1 - \alpha_0}.\]
Now we have the following theorem:

{\itshape If the ovals $\mathfrak{B}$ and $\mathfrak{A}$ are similarly stretched in the system of lines $\xi = \text{const.}$, but it is not possible to derive $\mathfrak{B}$ from $\mathfrak{A}$ by a dilatation or translation, we can always determine a quantity $c$ such that in the system of lines $\zeta = v - c\xi = \text{const.}$ the two ovals are not similarly stretched.\par}

Plainly, instead of proving this theorem for $\mathfrak{B}$ itself, it suffices to prove it for any oval derived from $\mathfrak{B}$ by a dilatation or translation, so we may simply make the assumptions $\beta_0 = \alpha_0$, $\Psi(\beta_0) = \Phi(\alpha_0)$\Sic{88} and $\beta_1 = \alpha_1$. We can then think of $\mathfrak{B}$ and $\mathfrak{A}$ in particular as \emph{equally stretched} in the system of lines $\xi = \text{const.}$, which also implies $\mathfrak{J}(\mathfrak{B}) = \mathfrak{J}(\mathfrak{A})$. And the function $\Psi(\xi) - \Phi(\xi)$ is now $= 0$ for $\xi = \alpha_0$ and continuous throughout the interval $\alpha_0 \leq \xi \leq \alpha_1$, but by assumption \emph{not constantly} $= 0$ in it.\Sic{89} Let us now distinguish two cases:

\Pg{242}\emph{First} suppose that we also have $\Psi(\alpha_1) - \Phi(\alpha_1) = 0$. We can still find a value $\gamma > \alpha_0$ and $< \alpha_1$ for which $\Phi(\gamma) - \Psi(\gamma)$ is different from zero. Suppose, say, that $\Psi(\gamma) > \Phi(\gamma)$. Then let $\tilde{\alpha}_0$ be the least upper bound of all values $\xi$ in the range $\alpha_0 \leq \xi \leq \gamma$ for which $\Psi(\xi) - \Phi(\xi) \leq 0$, and $\tilde{\alpha}_1$ the greatest lower bound of all values $\xi$ in the range $\gamma \leq \xi \leq \alpha_1$ for which
\[\Psi(\xi) - \Phi(\xi) \leq 0.\]
Now we have $\tilde{\alpha}_0 < \gamma < \tilde{\alpha}_1$, and necessarily (cf. the argument in \Go{\Here-sub-56-I}{I}.) $\Psi(\tilde{\alpha}_0) - \Phi(\tilde{\alpha}_0) = 0$, $\Psi(\tilde{\alpha}_1) - \Phi(\tilde{\alpha}_1) = 0$, and throughout the range $\tilde{\alpha}_0 < \xi < \tilde{\alpha}_1$ we have $\Psi(\xi) > \Phi(\xi)$.

We can then take the quantity $c = \frac{\Phi(\tilde{\alpha}_1) - \Phi(\tilde{\alpha}_0)}{\tilde{\alpha}_1 - \tilde{\alpha}_0}$. First of all, $\zeta = v - c\xi$ and $-\xi$ then have determinant 1. Write $\Phi(\tilde{\alpha}_0) - c\tilde{\alpha}_0 = \varkappa$; by rule \FR{56-3}{(3)} we find $\Phi(\gamma) - c\gamma \geq \varkappa$. Further, let $\lambda$ denote the \emph{maximum} of $\zeta$ in $\mathfrak{A}$, so that certainly $\lambda \geq \varkappa$, and if we have $\lambda > \varkappa$, let $\xi = \tilde{\alpha}$, $v = \lambda + c\tilde{\alpha}$ be a point of $\mathfrak{A}$ at which this maximum of $\zeta$ occurs. If we again write $(\xi_0, \xi_1)$ for a quotient
\[\frac{\Phi(\xi_1) - \Phi(\xi_0)}{\xi_1 - \xi_0} (\xi_0 < \xi_1),\]
then for $\alpha_0 \leq \xi \leq \tilde{\alpha}_0$ we infer from $(\xi, \tilde{\alpha}_0) \geq\Sic{90} (\tilde{\alpha}_0, \tilde{\alpha}_1)$, and for $\tilde{\alpha}_1 \leq \xi \leq \alpha_1$ from $(\tilde{\alpha}_0, \tilde{\alpha}_1) \geq (\tilde{\alpha}_0, \xi)$, that in either case $\Phi(\xi) - c\xi \leq \varkappa$. By the meaning of $\Phi(\xi)$, it follows that in the case $\lambda > \varkappa$, for the point $\xi = \tilde{\alpha}$, $\zeta = \lambda$ we must have $\tilde{\alpha}_0 < \tilde{\alpha} < \tilde{\alpha}_1$ and $v = \lambda + c\tilde{\alpha} = \Phi(\tilde{\alpha})$.

Finally, let $\mu$ denote the maximum of $\zeta$ in the oval $\mathfrak{B}$. If $\lambda > \varkappa$, we infer from $\Psi(\tilde{\alpha}) - c\tilde{\alpha} > \Phi(\tilde{\alpha}) - c\tilde{\alpha}$, and if $\lambda = \varkappa$, already from $\Psi(\gamma) - c\gamma > \Phi(\gamma) - c\gamma$, that in either case $\mu > \lambda$. Further, just as for the function $\Phi(\xi)$, we also find for $\Psi(\xi)$, as long as $\alpha_0 \leq \xi \leq \tilde{\alpha}_0$ or $\tilde{\alpha}_1 \leq \xi \leq \alpha_1$, that we always have $\Psi(\xi) - c\xi \leq \varkappa$. By the meaning of $\Psi(\xi)$, we can therefore certainly encounter values $\zeta$ that are $> \varkappa$ in the oval $\mathfrak{B}$ only at points whose $\xi$ lies in the range $\tilde{\alpha}_0 < \xi < \tilde{\alpha}_1$.

Now on the segment that the line $\zeta = \varkappa = \lambda - (\lambda - \varkappa)$ has in common with $\mathfrak{A}$, the difference between the maximum and the minimum of $-\xi$ is certainly \emph{at least} $\tilde{\alpha}_1 - \tilde{\alpha}_0$, since the two points with $\xi = \tilde{\alpha}_0$ and $\xi = \tilde{\alpha}_1$ do belong to this segment. By contrast, the difference between the maximum and the minimum of $-\xi$ in the oval $\mathfrak{B}$ on the line $\zeta = \mu - (\lambda - \varkappa)$, since the latter constant is $> \varkappa$, is certainly \Pg{243}\emph{less} than $\tilde{\alpha}_1 - \tilde{\alpha}_0$. So here $\mathfrak{B}$ and $\mathfrak{A}$ are indeed \emph{not} equally stretched in the system of lines $\zeta = \text{const.}$.

\emph{Second}, suppose that $\Psi(\alpha_1) - \Phi(\alpha_1)$ differs from zero and is, say, $> 0$. Then denote by $\tilde{\alpha}_0$ the least upper bound of all values $\xi$ in the interval $\alpha_0 \leq \xi \leq \alpha_1$ for which
\[\Psi(\xi) - \Phi(\xi) \leq 0.\]
We must then have $\Psi(\tilde{\alpha}_0) - \Phi(\tilde{\alpha}_0) = 0$, and for each value $\xi > \tilde{\alpha}_0$ and $\leq \alpha_1$ we always have $\Psi(\xi) > \Phi(\xi)$. Here we can now take the quantity $c = \frac{\Phi(\alpha_1) - \Phi(\tilde{\alpha}_0)}{\alpha_1 - \tilde{\alpha}_0}\Sic{91}$. For if we write $v - c\xi = \zeta$, $\Phi(\tilde{\alpha}_0) - c\tilde{\alpha}_0 = \varkappa$, and again denote the maximum of $\zeta$ in $\mathfrak{A}$ by $\lambda$ and in $\mathfrak{B}$ by $\mu$, then by reasoning like that above we see that $\varkappa \leq \lambda < \mu$, and that in $\mathfrak{B}$, as long as $\alpha_0 \leq \xi \leq \tilde{\alpha}_0$, we always have $\zeta \leq \varkappa$\Sic{92}. Then the difference between the maximum and the minimum of $-\xi$ on the line $\zeta = \varkappa = \lambda - (\lambda - \varkappa)$ in $\mathfrak{A}$ is certainly $\geq \alpha_1 - \tilde{\alpha}_0$, but the corresponding difference on the line $\zeta = \mu - (\lambda - \varkappa) = \varkappa + (\mu - \lambda)$ in $\mathfrak{B}$ is certainly $< \alpha_1 - \tilde{\alpha}_0$. So $\mathfrak{B}$ and $\mathfrak{A}$ are indeed \emph{not} equally stretched in the system of lines $\zeta = \text{const.}$.

We can also put the theorem just proved as follows:

{\itshape If two ovals are similarly stretched in every possible system of parallel lines, one can always be derived from the other simply by a dilatation or translation.\par}

\setcounter{footnote}{0}\PaperStart{60}{57. Inequality between the volumes of three parallel sections of a nowhere concave body}
\SecTitle{57.}{Inequality between the volumes of three parallel sections of a nowhere concave body.}

Consider again a manifold of $n$ variables $x_1, \ldots x_n$. Let $x = 0$ and $x = 1$ be the equations of any two \emph{parallel} planes in it (see \Go{\Here-11}{8.})\Sic{93}, so that $x$ represents an arbitrary linear polynomial, not necessarily homogeneous, in $x_1, \ldots x_n$. Further, let $t$ vary arbitrarily over the interval of values $\geq 0$ and $\leq 1$. Next let $\mathfrak{C}$ be a set of points lying wholly in the plane $x = 1$ which always has in common with any straight line in $x = 1$ either no point, or one point, or a segment of points (see \Go{\Here-55}{52.} 1\textsuperscript{0}), and which has \emph{internal} points (see \Go{\Here-14}{11.}). Let $\mathfrak{z}$ denote \Pg{244}an arbitrary point of $\mathfrak{C}$, and finally let $c_h^0$ be the \emph{minimum} and $c_h^1$ the \emph{maximum} of $x_h$ in $\mathfrak{C}$ (cf. \Go{\Here-55}{52.} 5\textsuperscript{0} and 4\textsuperscript{0}).

Further, let $\mathfrak{b}$ now be a \emph{single} point lying in the plane $x = 0$. The union of all the segments $\mathfrak{b}\mathfrak{z}$ from $\mathfrak{b}$ to the individual points $\mathfrak{z}$ of $\mathfrak{C}$ is then a particular nowhere concave body. We will call this body the \emph{cone} with $\mathfrak{b}$ as \emph{apex} and $\mathfrak{C}$ as \emph{base} and denote it by $\mathfrak{b}\mathfrak{C}$. The points of this cone in a plane $x = t$ are given in the form $(1 - t)\mathfrak{b} + t\mathfrak{z} = t\mathfrak{z} + \text{const.}$.

Next let $\mathfrak{B}$ be a \emph{set of points} lying in the plane $x = 0$ that can be derived from $\mathfrak{C}$ either by a \emph{dilatation} in a ratio $q : 1$, with $q < 1$, or by a \emph{translation}; in the latter case write 1 for the quantity $q$. Let $b_h^0$ be the minimum and $b_h^1$ the maximum of $x_h$ in $\mathfrak{B}$. Then in either case we have
\FA{57-1}\[b_1^1 - b_1^0 : c_1^1 - c_1^0 = \cdots = b_n^1 - b_n^0 : c_n^1 - c_n^0 = q : 1. \tag{1}\]

If $q < 1$, the only possible dilatation here is the one from \emph{the} point $\mathfrak{a}$ whose coordinates are determined by
\[b_h^0 - a_h = q(c_h^0 - a_h).\]
This point $\mathfrak{a}$ lies in the plane $q(1 - x) + x = 0$, so for it we have $x < 0$. Then let the set of all points of the cone $\mathfrak{a}\mathfrak{C}$ for which $x \geq 0$ be called the \emph{truncated cone} with $\mathfrak{B}$ and $\mathfrak{C}$ as \emph{bases} and be denoted by $\mathfrak{B}\mathfrak{C}$. This set is again a nowhere concave body; in the plane $x = 0$ it contains exactly the points of $\mathfrak{B}$, given by $\mathfrak{y} = \mathfrak{a} + q(\mathfrak{z} - \mathfrak{a}) = q\mathfrak{z} + \text{const.}$. Then the points of the truncated cone $\mathfrak{B}\mathfrak{C}$ in any plane $x = t$ are given in each case by $(1 - t)\mathfrak{y} + t\mathfrak{z}$, where $\mathfrak{y}$ and $\mathfrak{z}$ are related as just described, hence in the form
\[(1 - t)(\mathfrak{a} + q(\mathfrak{z} - \mathfrak{a})) + t\mathfrak{z} = ((1 - t)q + t)\mathfrak{z} + \text{const}.\]

In the case of a translation ($q = 1$), on the other hand, the only possible translation here is the one that takes $\mathfrak{o}$ to the point $\mathfrak{d}$ with coordinates $b_1^0 - c_1^0, \ldots b_n^0 - c_n^0$, so that the points of $\mathfrak{B}$ are then given in the form $\mathfrak{y} = \mathfrak{z} + (\mathfrak{d} - \mathfrak{o})$. Now the union of all the segments $\mathfrak{y}\mathfrak{z}$, where $\mathfrak{y}$ from $\mathfrak{B}$ and $\mathfrak{z}$ from $\mathfrak{C}$ are related as specified here, is again a nowhere concave body, which we will likewise write as $\mathfrak{B}\mathfrak{C}$ and call the \emph{cylinder} with $\mathfrak{B}$ and $\mathfrak{C}$ as \emph{bases}. The points of this cylinder in a plane $x = t$ are \Pg{245}given by
\[(1-t)\mathfrak{y}+t\mathfrak{z}=\mathfrak{z}+(1-t)(\mathfrak{d}-\mathfrak{o})=\mathfrak{z}+\text{const}.\]

Let $\mathfrak{L}$ now denote the cone $\mathfrak{b}\mathfrak{C}$ or the truncated cone or cylinder $\mathfrak{B}\mathfrak{C}$. Suppose that in $x$ the variable $x_n$, say, has a nonzero coefficient. Then the points in an individual plane $x=t$ are always determined by their $n-1$ coordinates $x_1,\ldots x_{n-1}$ alone. Let $\mathfrak{L}'(t)$ denote the set of these systems $x_1,\ldots x_{n-1}$ for points of $\mathfrak{L}$ in the plane $x=t$. Then $\mathfrak{L}'(t)$ is always a nowhere concave body in $x_1,\ldots x_{n-1}$, with the one exception that for the cone $\mathfrak{L}'(0)$ consists merely of the single system $x_1,\ldots x_{n-1}$ for the apex of the cone. Next let $L'(t)$ be the volume of $\mathfrak{L}'(t)$ in $x_1,\ldots x_{n-1}$. Then for the cone we have $L'(0)=0$, $L'(t)=t^{n-1}L'(1)$, for the truncated cone $L'(0)=q^{n-1}L'(1)$, $L'(t)=((1-t)q+t)^{n-1}L'(1)$, and for the cylinder $L'(0)=L'(1)$, $L'(t)=L'(1)$, so that in all these cases we always have
\FA{57-2}\[\sqrt[n-1]{L'(t)}=(1-t)\sqrt[n-1]{L'(0)}+t\sqrt[n-1]{L'(1)}. \tag{2}\]

Let $\mathfrak{K}$ now be a second nowhere concave body that contains $\mathfrak{L}$ without being identical to it, and that likewise still lies wholly in the region of the planes $0\leq x\leq 1$. Since the points of $\mathfrak{K}$ in the planes $x=0$ and $x=1$ are points of accumulation of the remaining points of $\mathfrak{K}$, for which $0<x<1$, under these assumptions we can certainly find a point $\mathfrak{k}$ in $\mathfrak{K}$ that does not belong to $\mathfrak{L}$ and does not lie in $x=0$ or $x=1$ either. In the same plane $x=\text{const.}$ as $\mathfrak{k}$, let $\mathfrak{l}$ be a point of $\mathfrak{L}$ such that the segment $\mathfrak{k}\mathfrak{l}$ contains no point of $\mathfrak{L}$ other than $\mathfrak{l}$. We can then represent $\mathfrak{l}$ in \emph{one} way in the form $(1-t)\mathfrak{y}+t\mathfrak{z}$ discussed above, where $\mathfrak{y}$ and $\mathfrak{z}$ are corresponding points of $\mathfrak{B}$ and $\mathfrak{C}$ (in the case of the cone we must use the apex $\mathfrak{b}$ of the cone for $\mathfrak{B}$ as well as for $\mathfrak{y}$). It is then easy to see that of the points on the segments $\mathfrak{y}\mathfrak{k}$ and $\mathfrak{k}\mathfrak{z}$, only the two points $\mathfrak{y}$ and $\mathfrak{z}$ belong to $\mathfrak{L}$. Thus in every single plane $x=t$ for which $t>0$ and $<1$, the body $\mathfrak{K}$ contains points besides those of $\mathfrak{L}$. If we now give the symbol $K'(t)$ the same meaning for $\mathfrak{K}$ that $L'(t)$ had for $\mathfrak{L}$, and apply in the manifold of the variables $x_1,\ldots x_{n-1}$ the theorem that when one nowhere concave body contains another such body the first always has a strictly larger volume (see \Go{\Here-sub-52-II}{52. II.}), then for every value $t>0$ and $<1$ we certainly \Pg{246}have
\FA{57-3}\[K'(t)>L'(t). \tag{3}\]

With all these preparations, we can now close completely the gap left in the last investigation in the proof of the theorems in \Go{\Here-sub-52-IV}{52. IV.}

\AtKey{\Here-sub-57-I}I. Let $\mathfrak{K}$ be any nowhere concave body in $x_1,\ldots x_n$. Let $b$ be the minimum and $c$ the maximum of $x_n$ in $\mathfrak{K}$. Then $x_n$ takes every value $\geq b$ and $\leq c$ in $\mathfrak{K}$. Now when $t$ is a value $\geq 0$ and $\leq 1$, let $\mathfrak{T}$ always denote the set of all points of $\mathfrak{K}$ in the plane $x_n=(1-t)b+tc$, and $\mathfrak{T}'$ the set of systems $x_1,\ldots x_{n-1}$ for these points. By \Go{\Here-sub-52-II}{52. II.}, the set $\mathfrak{T}'$ then always has a definite volume in $x_1,\ldots x_{n-1}$, which we will call $T'$. Finally denote $\mathfrak{T}$, $\mathfrak{T}'$, $T'$ for $t=0$ by $\mathfrak{B}$, $\mathfrak{B}'$, $B'$ and for $t=1$ by $\mathfrak{C}$, $\mathfrak{C}'$, $C'$.

For a $t>0$ and $<1$, $\mathfrak{T}'$ certainly always has an interior and is a nowhere concave body in $x_1,\ldots x_{n-1}$, and we have $T'>0$. On the other hand, $B'$ and $C'$ can each in some circumstances be $=0$. From the general result in \Go{\Here-55}{52.} \FR{52-4}{(4)} let us also draw the particular observation that the function $T'$ in the range $0<t<1$, as $t$ approaches $0$, certainly \emph{cannot} tend to a limit $>B'$, and as $t$ approaches $1$, certainly \emph{cannot} tend to a limit $>C'$.

We will now show that the following \emph{inequality} always holds:
\FA{57-4}\[\sqrt[n-1]{T'}\geq(1-t)\sqrt[n-1]{B'}+t\sqrt[n-1]{C'}. \tag{4}\]
For $t=0$ and $t=1$ it plainly holds with the sign $=$.

For a moment let us take the theorem contained in this inequality as already proved in general. If $b^*$ and $c^*$ are two values such that $b\leq b^*<c^*\leq c$, then the set $\mathfrak{K}^*$ of points of $\mathfrak{K}$ for which $b^*\leq x_n\leq c^*$ is again in each case a nowhere concave body. If we now write down for each of these bodies $\mathfrak{K}^*$ (the most inclusive among them is $\mathfrak{K}$ itself) all the inequalities of the form \FR{57-4}{(4)}, and add the observation just made about the behavior of $T'$ at $t=0$ and $t=1$, all these facts together say, in view of the reasoning in \Go{\Here-sub-56-II}{56. II.}, exactly this:

{\itshape The set of systems $t$, $u$ defined by
\[0\leq u\leq\sqrt[n-1]{T'},\quad 0\leq t\leq 1\]
forms an oval in $t$, $u$.\par}

\Pg{247}The $t$-profile of this oval then consists of the systems
\[u=\sqrt[n-1]{T'},\quad 0\leq t\leq 1.\]
The remark at \Go{\Here-59}{56.} \FR{56-5}{(5)} now tells us that in inequality \FR{57-4}{(4)} for the body $\mathfrak{K}$ either the sign $=$ holds \emph{throughout}, or the sign $>$ holds for \emph{every} value $t$ that is $>0$ and $<1$.

Further, by \Go{\Here-sub-56-II}{56. II.} the function $T'$ is then a continuous function of $x_n$ throughout the interval $b\leq x_n\leq c$, and by \Go{\Here-sub-52-II}{52. II.} we find that the volume of $\mathfrak{K}$ in $x_1,\ldots x_n$ is equal to
\FA{57-5}\[\int\limits_b^c T'\,dx_n. \tag{5}\]

Let $B'\leq C'$ be assumed. If to begin with we have both $B'=0$ and $C'=0$, inequality \FR{57-4}{(4)} is evident, with the sign $>$ for every value $t>0$ and $<1$.

Now let $B'=0$ but $C'>0$. Pick any point $\mathfrak{b}$ from $\mathfrak{B}$. By the nature of a nowhere concave body, $\mathfrak{K}$ must at once contain the whole cone $\mathfrak{b}\mathfrak{C}$. From \FR{57-2}{(2)} and \FR{57-3}{(3)} we then see that we certainly always have $T'\geq t^{n-1}C'$, which is what \FR{57-4}{(4)} reduces to here, and also that the sign $=$ always holds here if $\mathfrak{K}$ coincides with this cone, in which case in particular $\mathfrak{B}$ would consist of a single point. By contrast, we see that for every value $t>0$ and $<1$ the \emph{sign} $>$ always holds here \emph{if $\mathfrak{K}$ is not precisely a cone with its apex in $x_n=b$ and its base in $x_n=c$.}

Now let $C'\geq B'>0$. In addition to inequality \FR{57-4}{(4)}, we are then to prove the following.

\FA{57-6}(6) For the equality sign to occur in \FR{57-4}{(4)} at a value $t>0$ and $<1$, what is required above all is that the region $\mathfrak{B}$ can be derived from the region $\mathfrak{C}$ by a dilatation or translation (or, what comes to the same thing, that $\mathfrak{B}'$ can be derived from $\mathfrak{C}'$ by a dilatation or translation in the manifold $x_1,\ldots x_{n-1}$).

This first fact gives us at once the full conditions for the limiting case in question to occur. For if $\mathfrak{B}$ comes from $\mathfrak{C}$ by a dilatation or translation, then $\mathfrak{K}$, as a nowhere concave body, must contain, along with $\mathfrak{B}$ and $\mathfrak{C}$, the whole truncated cone or cylinder $\mathfrak{B}\mathfrak{C}$. From \FR{57-2}{(2)} and \FR{57-3}{(3)} it then follows that if $\mathfrak{K}$ coincides with this region $\mathfrak{B}\mathfrak{C}$, the equality sign in \FR{57-4}{(4)} always holds for all values $t\geq 0$ and $\leq 1$, \Pg{248}whereas if $\mathfrak{K}$ is not precisely a truncated cone or cylinder with bases in $x_n=b$ and $x_n=c$, the sign $>$ always holds in \FR{57-4}{(4)} for every value $t>0$ and $<1$. — If we assume $C'=B'$ and write $m$ for $n-1$, these more general theorems immediately give the theorems at \Go{\Here-55}{52.} \FR{52-7}{(7)} whose proof we set ourselves the task of giving.

\AtKey{\Here-sub-57-II}II. We will now prove theorem \FR{57-4}{(4)} and addition \FR{57-6}{(6)} in general under the assumption $C'\geq B'>0$. For $n=2$, inequality \FR{57-4}{(4)} is already established by \Go{\Here-59}{56.} \FR{56-5}{(5)}, while \FR{57-6}{(6)} states no condition at all for this case: for $\mathfrak{B}$ and $\mathfrak{C}$ then denote parallel segments, and of course any two such segments can always be derived from one another by a dilatation or translation. We can therefore now assume $n\geq 3$ and prove those theorems by passing from $n-1$ to $n$. We may accordingly assume that all the relations discussed in \Go{\Here-sub-57-I}{I}. already hold for convex bodies in manifolds of $n-1$ variables.

Just as the body $\mathfrak{K}$ was split into the regions $\mathfrak{T}$ with respect to the variable $x_n$, we will split the sets $\mathfrak{T}'$ further into subsets with respect to $x_{n-1}$.

Since we assume $B'>0$, $\mathfrak{B}'$ is a nowhere concave body in $x_1,\ldots x_{n-1}$. Let $\beta(0)$ be the minimum and $\beta(1)$ the maximum of $x_{n-1}$ in $\mathfrak{B}'$. For each value $\eta\geq\beta(0)$ and $\leq\beta(1)$ let $\mathfrak{B}(\eta)$ always denote the set of points of $\mathfrak{B}$ for which $x_{n-1}=\eta$, $\mathfrak{B}'(\eta)$ the set of systems $x_1,\ldots x_{n-2}$, $x_{n-1}$ for these points, and further $\mathfrak{B}''(\eta)$ the set of systems $x_1,\ldots x_{n-2}$ for them. Each such set $\mathfrak{B}''(\eta)$ has a definite volume in $x_1,\ldots x_{n-2}$, which we will call $B''(\eta)$. This function $B''(\eta)$ is then continuous throughout the interval $\beta(0)\leq\eta\leq\beta(1)$, and is always $>0$ in the interior of this interval. Thus by \FR{57-5}{(5)}, for the volume of $\mathfrak{B}'$ in $x_1,\ldots x_{n-1}$ we have the equation $B'=\int\limits_{\beta(0)}^{\beta(1)}B''(\eta)\,d\eta$. If in general, when $\eta$ lies in the interval $\beta(0)\leq\eta\leq\beta(1)$, we set $\int\limits_{\beta(0)}^{\eta}B''(x_{n-1})\,dx_{n-1}=\sigma_\eta\cdot B'$, then $\sigma_\eta$ is a continuous and strictly increasing function of $\eta$ whose values run from $0$ to $1$ as $\eta$ runs through that interval. Conversely, by \Go{\Here-sub-56-I}{56. I.} for each value $\sigma\geq 0$ and $\leq 1$ there is always a completely determined value $\eta\geq\beta(0)$ and $\leq\beta(1)$ such that with this value as the upper limit the last integral is $=\sigma\cdot B'$. \Pg{249}Let this value $\eta$ be denoted by $\eta(\sigma)$. It is in turn a continuous and strictly increasing function of $\sigma$, running from $\beta(0)$ to $\beta(1)$ as $\sigma$ runs through the interval $0 \leq \sigma \leq 1$. At every point $\sigma > 0$ and $< 1$ the derivative $\frac{d\eta(\sigma)}{d\sigma}$ has a definite finite positive value, which follows from
\FA{57-7}\[B''(\eta(\sigma)) \frac{d\eta(\sigma)}{d\sigma} = B'. \tag{7}\]

Next let the symbols $\gamma(0)$, $\gamma(1)$, $\zeta$; $\mathfrak{C}(\zeta)$, $\mathfrak{C}'(\zeta)$, $\mathfrak{C}''(\zeta)$, $C''(\zeta)$; $\sigma_\zeta$, $\zeta(\sigma)$ have for the region $\mathfrak{C}$ the corresponding meanings that $\beta(0)$, $\beta(1)$, $\eta$; $\mathfrak{B}(\eta)$, $\mathfrak{B}'(\eta)$, $\mathfrak{B}''(\eta)$, $B''(\eta)$; $\sigma_\eta$, $\eta(\sigma)$ have for the region $\mathfrak{B}$. Then $\zeta(\sigma)$ is likewise a continuous and strictly increasing function of $\sigma$ on the interval $0 \leq \sigma \leq 1$, and further $C''(\zeta)$ is a continuous function of $\zeta$ on the interval $\gamma(0) \leq \zeta \leq \gamma(1)$. At every point $\sigma > 0$ and $< 1$ we always have $C''(\zeta(\sigma)) > 0$ and
\FA{57-8}\[C''(\zeta(\sigma)) \frac{d\zeta(\sigma)}{d\sigma} = C'. \tag{8}\]

Let us now take $t$ to be some definite value $> 0$ and $< 1$. For a value $\sigma \geq 0$ and $\leq 1$ consider the plane $\mathfrak{E}_\sigma$ with equation
\[x_{n-1} - \eta(\sigma) : x_{n-1} - \zeta(\sigma) = x_n - b : x_n - c.\]
For points in this plane, $x_{n-1}$ is always determined by $x_n$. The plane $\mathfrak{E}_\sigma$ cuts out from $\mathfrak{B}$ and $\mathfrak{C}$ the regions $\mathfrak{B}(\eta(\sigma))$ and $\mathfrak{C}(\zeta(\sigma))$, respectively, and from the region $\mathfrak{T}$ belonging to $t$ it cuts out those points of this region for which
\FA{57-9}\[x_{n-1} = \vartheta = (1 - t)\,\eta(\sigma) + t\zeta(\sigma) = \vartheta(\sigma). \tag{9}\]
Let the set of these points of $\mathfrak{T}$ be denoted by $\mathfrak{T}(\vartheta)$, the set of systems $x_1, \ldots x_{n-2}$ in them by $\mathfrak{T}''(\vartheta)$, and the volume of $\mathfrak{T}''(\vartheta)$ in $x_1, \ldots x_{n-2}$ by $T''(\vartheta)$. Like $\eta(\sigma)$ and $\zeta(\sigma)$, the function $\vartheta(\sigma)$ defined by \FR{57-9}{(9)} is a continuous and strictly increasing function of $\sigma$ for $0 \leq \sigma \leq 1$. Conversely, each value $\vartheta$ that is
\[\geq \vartheta(0) = (1 - t)\,\beta(0) + t\gamma(0) \quad \text{and} \quad \leq \vartheta(1) = (1 - t)\,\beta(1) + t\gamma(1)\]
has a definite corresponding value $\sigma \geq 0$ and $\leq 1$ for which $\vartheta(\sigma) = \vartheta$. Further, for all values $\sigma > 0$ and $< 1$ the derivative
\FA{57-10}\[\frac{d\vartheta(\sigma)}{d\sigma} = (1 - t) \frac{d\eta(\sigma)}{d\sigma} + t \frac{d\zeta(\sigma)}{d\sigma} \tag{10}\]
is, by \FR{57-7}{(7)} and \FR{57-8}{(8)}, a continuous and always positive function of $\sigma$. \Pg{250}In $\mathfrak{T}'$ the variable $x_{n-1}$ certainly takes on all values $\geq \vartheta(0)$ and $\leq \vartheta(1)$, so we have in any case
\FA{57-11}\[T' \geq \int\limits_{\vartheta(0)}^{\vartheta(1)} T''(\vartheta)\, d\vartheta. \tag{11}\]

Let $\overline{\mathfrak{K}_\sigma}$ denote the set of systems $x_1, \ldots x_{n-2}, x_n$ for the points of $\mathfrak{K}$ in the plane $\mathfrak{E}_\sigma$. For a value $\sigma > 0$ and $< 1$ the plane $\mathfrak{E}_\sigma$ certainly cuts through the body $\mathfrak{K}$, so $\overline{\mathfrak{K}_\sigma}$ always has an interior and is thus a nowhere concave body in $x_1, \ldots x_{n-2}, x_n$. If we now assume that the theorem on nowhere concave bodies contained in inequality \FR{57-4}{(4)} has already been proved for manifolds of $n - 1$ variables, then considering the sections of $\overline{\mathfrak{K}_\sigma}$ by $x_n = b$, $x_n = c$ and $x_n = (1 - t)b + tc$ gives
\FA{57-12}\[\sqrt[n-2]{T''(\vartheta(\sigma))} \geq (1 - t) \sqrt[n-2]{B''(\eta(\sigma))\Sic{95}} + t \sqrt[n-2]{C''(\zeta(\sigma))} \tag{12}\]
for $0 < \sigma < 1$.

Now if $V$, $W$, $v$, $w$ are four positive quantities, the following inequality always holds:
\FA{57-13}\[f = \sqrt[n-1]{(V + W)^{n-2}(v + w)} - \sqrt[n-1]{V^{n-2}v} - \sqrt[n-1]{W^{n-2}w} \geq 0. \tag{13}\]
Indeed, if $V : W = v : w = q : 1$, it follows that
\[f = \sqrt[n-1]{W^{n-2}w}\,((q + 1) - q - 1) = 0.\]
But if $\frac{V}{v} \gtrless \frac{W}{w}$, suppose, say, that $\frac{V}{v} > \frac{W}{w}$. Then we also have $\frac{V + W}{v + w} > \frac{W}{w}$, and we find
\[\frac{\partial f}{\partial w} = \frac{1}{n-1}\left[\left(\frac{V + W}{v + w}\right)^{\frac{n-2}{n-1}} - \left(\frac{W}{w}\right)^{\frac{n-2}{n-1}}\right]\Sic{97} > 0,\]
since $n > 2$. Now we can let $w$ decrease continuously down to the value $\frac{W}{V}\,v$. By what we have just seen, $f$ will keep decreasing too, and since it is $= 0$ in the end, it must have been $> 0$ at first.

If we apply inequality \FR{57-13}{(13)} to
\FA{57-14}\[\begin{aligned} V &= (1 - t) \sqrt[n-2]{B''(\eta(\sigma))}, & W &= t \sqrt[n-2]{C''(\zeta(\sigma))}, \\ v &= (1 - t) \frac{d\eta(\sigma)}{d\sigma}, & w &= t \frac{d\zeta(\sigma)}{d\sigma}\end{aligned} \tag{14}\]
and also take account of inequality \FR{57-12}{(12)} and relation \FR{57-10}{(10)}, we get
\FA{57-15}\[\sqrt[n-1]{T''(\vartheta(\sigma)) \frac{d\vartheta(\sigma)}{d\sigma}} \geq (1 - t) \sqrt[n-1]{B''(\eta(\sigma)) \frac{d\eta(\sigma)}{d\sigma}} + t \sqrt[n-1]{C''(\zeta(\sigma)) \frac{d\zeta(\sigma)}{d\sigma}}, \tag{15}\]
\Pg{251}that is, by \FR{57-7}{(7)} and \FR{57-8}{(8)},
\FA{57-16}\[T''(\vartheta(\sigma)) \frac{d\vartheta(\sigma)}{d\sigma} \geq \left((1 - t) \sqrt[n-1]{B'} + t \sqrt[n-1]{C'}\right)^{n-1} \tag{16}\]
for $0 < \sigma < 1$. Now let $\sigma_0$ and $\sigma_1$ be any two values such that $0 < \sigma_0 < \sigma_1 < 1$. Then by what we noted at \FR{57-10}{(10)} about the nature of $\frac{d\vartheta(\sigma)}{d\sigma}$, we have in any case
\[\int\limits_{\vartheta(\sigma_0)}^{\vartheta(\sigma_1)} T''(\vartheta)\, d\vartheta = \int\limits_{\sigma_0}^{\sigma_1} T''(\vartheta(\sigma)) \frac{d\vartheta(\sigma)}{d\sigma}\, d\sigma.\]
The integral on the left is certainly $< T'$ by \FR{57-11}{(11)}, so applying inequality \FR{57-16}{(16)} in the integral on the right gives
\[T' > \left((1 - t) \sqrt[n-1]{B'} + t \sqrt[n-1]{C'}\right)^{n-1} (\sigma_1 - \sigma_0).\]
Since we can bring $\sigma_0$ as close as we like to $0$ and $\sigma_1$ to $1$, this does indeed give the inequality \FR{57-4}{(4)} to be proved.

\AtKey{\Here-sub-57-III}III. It remains to establish addition \FR{57-6}{(6)} to inequality \FR{57-4}{(4)} in general for $C' \geq B' > 0$ and $n \geq 3$. So suppose that in inequality \FR{57-4}{(4)}, just proved, where $t$ is some value $> 0$ and $< 1$, the equality sign holds.

In inequality \FR{57-13}{(13)} for four positive quantities $V$, $W$, $v$, $w$, the limiting case $f = 0$ occurs only when $V : W = v : w$, as we can see from the proof given above. If we have a value $\sigma > 0$ and $< 1$ for which we do \emph{not} have
\FA{57-17}\[\sqrt[n-2]{B''(\eta(\sigma))} : \sqrt[n-2]{C''(\zeta(\sigma))} = \sqrt[n-1]{B'} : \sqrt[n-1]{C'}, \tag{17}\]
then by \FR{57-7}{(7)} and \FR{57-8}{(8)}, for this value $\sigma$ the expressions \FR{57-14}{(14)} will \emph{not} satisfy $V : W = v : w$ either. Instead we will have $f > 0$, and so in \FR{57-15}{(15)} and \FR{57-16}{(16)} the sign $>$ will certainly hold. Likewise, if for a value $\sigma > 0$ and $< 1$ the difference between the left and right sides of \FR{57-12}{(12)} is $> 0$, then for this value $\sigma$ the sign $=$ will not hold in \FR{57-15}{(15)} and \FR{57-16}{(16)} either. Now if for some definite $\sigma = \varrho > 0$ and $< 1$ the difference between the left and right sides of \FR{57-16}{(16)} is positive, and $\delta$ is a smaller positive quantity than this difference, then by continuity of the functions $T''(\vartheta(\sigma))$ and $\frac{d\vartheta(\sigma)}{d\sigma}$ in the range $0 < \sigma < 1$ we can find a whole interval $\varrho_0 \leq \sigma \leq \varrho_1$ contained in that range on which the difference is still $> \delta$ throughout. Then $T'$ is greater by at least $\delta(\varrho_1 - \varrho_0)$ than $\left((1 - t) \sqrt[n-1]{B'} + t \sqrt[n-1]{C'}\right)^{n-1}$, so the equality sign could \Pg{252}not hold in \FR{57-4}{(4)}. But we have assumed that it does. So that assumption requires first of all that for $0 < \sigma < 1$ relation \FR{57-17}{(17)} always holds and, further, that we always have
\FA{57-18}\[\sqrt[n-2]{T''(\vartheta(\sigma))} = (1 - t) \sqrt[n-2]{B''(\eta(\sigma))} + t \sqrt[n-2]{C''(\zeta(\sigma))}. \tag{18}\]

Now we have to put these results to work. From \FR{57-17}{(17)} in conjunction with \FR{57-7}{(7)} and \FR{57-8}{(8)} it follows that
\[\frac{1}{\sqrt[n-1]{B'}} \frac{d\eta(\sigma)}{d\sigma} = \frac{1}{\sqrt[n-1]{C'}} \frac{d\zeta(\sigma)}{d\sigma}\]
for $0 < \sigma < 1$. From this we infer at once, if $0 < \sigma_0 < \sigma < 1$, that
\[\frac{\eta(\sigma) - \eta(\sigma_0)}{\sqrt[n-1]{B'}} = \frac{\zeta(\sigma) - \zeta(\sigma_0)}{\sqrt[n-1]{C'}}.\]
By the continuity of the functions $\eta(\sigma)$ and $\zeta(\sigma)$ throughout the range $0 \leq \sigma \leq 1$, if we let $\sigma_0$ decrease to zero, this gives
\FA{57-19}\[\frac{\eta(\sigma) - \beta(0)}{\sqrt[n-1]{B'}} = \frac{\zeta(\sigma) - \gamma(0)}{\sqrt[n-1]{C'}}, \tag{19}\]
and further, if we let $\sigma$ converge to $1$, it gives
\FA{57-20}\[\frac{\beta(1) - \beta(0)}{\sqrt[n-1]{B'}} = \frac{\gamma(1) - \gamma(0)}{\sqrt[n-1]{C'}}. \tag{20}\]

Now let us turn to equation \FR{57-18}{(18)}. Let $h$ be one of the indices $1, \ldots n - 2$, and by $\mathfrak{O}_h(\mathfrak{B})$ let us understand the set of all systems $x_h$, $x_{n-1}$ occurring in the region $\mathfrak{B}$, a set that by \Go{\Here-sub-56-II}{56. II.} and \Go{\Here-sub-52-I}{52. I.} is an oval in $x_h$, $x_{n-1}$. Here $\beta(0)$ is the smallest and $\beta(1)$ the largest value of $x_{n-1}$ in $\mathfrak{B}$. For a value $x_{n-1} = \eta(\sigma) \geq \beta(0)$ and $\leq \beta(1)$, denote by $\eta_h(\sigma)$ the smallest value and by $\Eta_h(\sigma)$ the largest value of $x_h$ on the straight line $x_{n-1} = \eta(\sigma)$ in $\mathfrak{O}_h(\mathfrak{B})$. Then $\eta_h(\sigma)$ and $\Eta_h(\sigma)$ are continuous functions of the value of $\eta(\sigma)$ and hence also of the quantity $\sigma$. So $\eta_h(\sigma)$ is in each case the minimum and $\Eta_h(\sigma)$ the maximum of $x_h$ in the region $\mathfrak{B}''(\eta(\sigma))$. Let $\mathfrak{O}_h(\mathfrak{C})$, $\zeta_h(\sigma)$, $\Zeta_h(\sigma)$ have for $\mathfrak{C}$ the corresponding meanings that $\mathfrak{O}_h(\mathfrak{B})$, $\eta_h(\sigma)$, $\Eta_h(\sigma)$ have for $\mathfrak{B}$.

Now assume that theorem \FR{57-6}{(6)} has already been proved for nowhere concave bodies in manifolds of $n - 1$ variables. Then by \FR{57-18}{(18)} this theorem applies to every one of the bodies $\overline{\mathfrak{K}_\sigma}$ for $0 < \sigma < 1$. So $\mathfrak{B}''(\eta(\sigma))$ can in each case be derived from $\mathfrak{C}''(\zeta(\sigma))$ by a dilatation or translation in $x_1, \ldots x_{n-2}$. It is \Pg{253}a dilatation in the ratio $\sqrt[n-2]{B''(\eta(\sigma))} : \sqrt[n-2]{C''(\zeta(\sigma))}$ if this ratio differs from 1, and a translation if it equals 1. But by \FR{57-17}{(17)} this ratio here agrees with $\sqrt[n-1]{B'} : \sqrt[n-1]{C'}$. By the remarks at the beginning of this section 57, we can now express this dilatation or translation by the $n - 2$ quantities $\frac{\zeta_h(\sigma)}{\sqrt[n-1]{C'}} - \frac{\eta_h(\sigma)}{\sqrt[n-1]{B'}}$, and in turn the dilatation or translation gives us the values of these quantities in full. Further, we can express this dilatation or translation just as well in terms of the maxima $\Eta_h(\sigma)$ and $\Zeta_h(\sigma)$ of the $x_h$ in $\mathfrak{B}''(\eta(\sigma))$ and $\mathfrak{C}''(\zeta(\sigma))$ as in terms of the $\eta_h(\sigma)$ and $\zeta_h(\sigma)$. Consequently by \FR{57-1}{(1)} we have
\[\frac{\zeta_h(\sigma)}{\sqrt[n-1]{C'}} - \frac{\eta_h(\sigma)}{\sqrt[n-1]{B'}} = \frac{\Zeta_h(\sigma)}{\sqrt[n-1]{C'}} - \frac{\Eta_h(\sigma)}{\sqrt[n-1]{B'}}\]
or
\FA{57-21}\[\frac{\Zeta_h(\sigma) - \zeta_h(\sigma)}{\sqrt[n-1]{C'}} = \frac{\Eta_h(\sigma) - \eta_h(\sigma)}{\sqrt[n-1]{B'}} \tag{21}\]
for $h = 1, \ldots n - 2$ and $0 < \sigma < 1$. Since the functions occurring here are continuous throughout the range, this relation remains valid for $\sigma = 0$ and $\sigma = 1$ as well. Now equation \FR{57-21}{(21)} for $0 \leq \sigma \leq 1$, if we also take account of equations \FR{57-19}{(19)} and \FR{57-20}{(20)} and recall the terms introduced in \Go{\Here-sub-56-III}{56. III.}, says exactly this: The ovals $\mathfrak{O}_h(\mathfrak{B})$ and $\mathfrak{O}_h(\mathfrak{C})$ are similarly stretched in the system of lines $x_{n-1} = \text{const.}$.

Now this result can at once be extended considerably. Let $h$ be a definite one of the indices $1, \ldots n - 2$ and $e$ any constant. In place of $x_h$, $x_{n-1}$ we introduce the new variables $x_h^* = - x_{n-1}$, $x_{n-1}^* = x_h - e x_{n-1}$, while the other variables are to remain unchanged. The volumes of $\mathfrak{B}'$, $\mathfrak{C}'$, $\mathfrak{T}'$ in $x_1, \ldots x_{h-1}, x_h^*, x_{h+1}, \ldots x_{n-2}, x_{n-1}^*$ are then again $B'$, $C'$, $T'$. On the other hand, the sets of systems $x_h^*$, $x_{n-1}^*$ in $\mathfrak{B}$ and $\mathfrak{C}$ are again given exactly by the ovals $\mathfrak{O}_h(\mathfrak{B})$ and $\mathfrak{O}_h(\mathfrak{C})$, viewed in the coordinates $x_h^*$, $x_{n-1}^*$. Our last result therefore allows us, when the equality sign holds in inequality \FR{57-4}{(4)}, to conclude at once: The ovals $\mathfrak{O}_h(\mathfrak{B})$ and $\mathfrak{O}_h(\mathfrak{C})$ are also similarly stretched in every system of lines $x_h - e x_{n-1} = \text{const.}$. Now the lemma in \Go{\Here-sub-56-III}{56. III.} shows that the oval $\mathfrak{O}_h(\mathfrak{B})$ can always be derived from the oval $\mathfrak{O}_h(\mathfrak{C})$ by a dilatation or translation. In view of \FR{57-19}{(19)}, we must therefore always \Pg{254}have
\FA{57-22}\[\frac{\zeta_h(\sigma) - \zeta_h(0)}{\sqrt[n-1]{C'}} = \frac{\eta_h(\sigma) - \eta_h(0)}{\sqrt[n-1]{B'}} \tag{22}\]
for $0 \leq \sigma \leq 1$.

Now this relation, that is, that $\frac{\zeta_h(\sigma)}{\sqrt[n-1]{C'}} - \frac{\eta_h(\sigma)}{\sqrt[n-1]{B'}}$ is independent of $\sigma$, together with equation \FR{57-19}{(19)}, that is, that $\frac{\zeta(\sigma)}{\sqrt[n-1]{C'}} - \frac{\eta(\sigma)}{\sqrt[n-1]{B'}}$ is independent of $\sigma$, shows that the dilatation or translation in $x_1, \ldots x_{n-2}, x_{n-1}$ by which, for a $\sigma > 0$ and $< 1$, the region $\mathfrak{B}'(\eta(\sigma))$ is derived from the region $\mathfrak{C}'(\zeta(\sigma))$ is always one and the same dilatation or translation for all these values $\sigma$. Moreover, the systems $x_1, \ldots x_{n-1}$ from $\mathfrak{B}'$ for which $x_{n-1} = \beta(0)$ or $= \beta(1)$ are the points of accumulation of the totality $\mathfrak{B}'(\eta(\sigma))$, $0 < \sigma < 1$, that do not themselves belong to it, and the same holds for $\mathfrak{C}'$. So by this very dilatation or translation the whole region $\mathfrak{B}'$ is derived from the whole region $\mathfrak{C}'$, which proves theorem \FR{57-6}{(6)}.

By the remarks at the end of \Go{\Here-sub-57-I}{I}., these results also complete the proofs of the theorems in \Go{\Here-sub-52-IV}{52. IV.}

The credit for first stating the important inequality \FR{57-4}{(4)} goes to Mr. Brunn (see his paper Ueber Ovale und Eiflächen, p. 23, Art. 5). Mr. Brunn's arguments deal mainly with the case $n = 3$ and are more geometric in character, while the account given here is purely analytic. The main idea of the proof here is to make it possible to pass from $n - 1$ to $n$ by introducing the inverse functions $\eta(\sigma)$ and $\zeta(\sigma)$ defined as upper limits of integrals. The additional theorem \FR{57-6}{(6)}, which matters here especially for the consequences in \Go{\Here-sub-52-IV}{52. IV.} and for later applications in Chapter Six, was also stated by Mr. Brunn for $n = 3$. After I remarked on the need for a more rigorous proof of that addition than was provided by the remarks in the place cited (pp. 24--25, Art. 9 and 10), Mr. Brunn returned to the limiting case in question in the paper Referat über eine Arbeit „Exacte Grundlagen für eine Theorie der Ovale“. The arguments used here, though, seem to me to offer a simpler way of reaching the goal.

\clearpage\endgroup
\pagestyle{guide}
\Drop{glossary}{0}{German–English glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 1}{German--English glossary}
\noindent Each entry links to an example in both texts. The two numbers on the right are pages of this reader. Below the terms stand works that use the word. For the words that Minkowski made himself the guide was Laugel's French translation of his lecture of 1893. It was made with his permission and prints the German words beside the French. The \Go{sources}{list of these works} follows the notation guide.\par
\medskip
\TermHeading
\TermRow{1}{abgeschlossen}{closed}{\Go{ref-7}{Encyclopedia of Mathematics}, \Go{ref-2}{Smith}}
\TermRow{2}{ähnlich gestreckt}{similarly stretched}{our rendering; no established English word was found}
\TermRow{3}{Aichfläche}{gauge surface}{\Go{ref-9}{Laugel}, \Go{ref-10}{Siegel}}
\TermRow{4}{Aichkörper}{gauge body}{\Go{ref-9}{Laugel}, \Go{ref-10}{Siegel}; Laugel has “corps étalon”; Siegel speaks of the gauge function of a convex body}
\TermRow{5}{algebraische Zahl}{algebraic number}{\Go{ref-7}{Encyclopedia of Mathematics}, \Go{ref-1}{Reid}}
\TermRow{6}{analytisch-arithmetische Ungleichung}{analytic-arithmetic inequality}{our rendering; no established English word was found}
\TermRow{7}{aufgehen in}{divide}{in common use}
\TermRow{8}{äusserer Punkt}{exterior point}{\Go{ref-7}{Encyclopedia of Mathematics}, \Go{ref-5}{Whittaker--Watson}}
\TermRow{9}{äusserste Lösung}{extreme solution}{our rendering; no established English word was found}
\TermRow{10}{äusserstes Parallelogramm}{extreme parallelogram}{our rendering; no established English word was found}
\TermRow{11}{Basis einer Ordnung}{basis of an order}{in common use}
\TermRow{12}{Begrenzung}{boundary}{\Go{ref-7}{Encyclopedia of Mathematics}, \Go{ref-1}{Reid}}
\TermRow{13}{benachbarte Stufen}{neighboring steps}{our rendering; no established English word was found}
\TermRow{14}{Bereich}{region}{in common use}
\TermRow{15}{beschränkte Anzahl}{limited number}{in common use}
\TermRow{16}{Deckung einer Wand in Bezug auf einen Punkt}{overlap of a wall with respect to a point}{our rendering; no established English word was found; what the wall and its mirror image in the point have in common}
\TermRow{17}{Discriminante}{discriminant}{\Go{ref-7}{Encyclopedia of Mathematics}, \Go{ref-1}{Reid}}
\TermRow{18}{Distanzcoefficient}{distance coefficient}{our rendering; no established English word was found}
\TermRow{19}{eingerichtet für $x_1, \ldots x_n$}{adjusted to $x_1, \ldots x_n$}{our rendering; no established English word was found; said of a gauge body}
\TermRow{20}{Einheit}{unit}{\Go{ref-1}{Reid}, \Go{ref-8}{Mathews 1911}}
\TermRow{21}{Einheitswurzel}{root of unity}{\Go{ref-7}{Encyclopedia of Mathematics}, \Go{ref-8}{Mathews 1911}}
\TermRow{22}{einhellig}{concordant}{\Go{ref-9}{Laugel}; those with $S(\mathfrak{ac}) \leq S(\mathfrak{ab}) + S(\mathfrak{bc})$; Laugel has “concordantes”}
\TermRow{23}{extremer Aichkörper}{extremal gauge body}{our rendering; no established English word was found}
\TermRow{24}{Fläche, Körper der Strahldistanz $t$}{surface, body of the radial distance $t$}{our rendering; no established English word was found}
\TermRow{25}{Flächenzelle}{surface cell}{our rendering; no established English word was found}
\TermRow{26}{freies Parallelogramm}{free parallelogram}{our rendering; no established English word was found}
\TermRow{27}{Functionalgleichung}{functional equation}{\Go{ref-6}{Titchmarsh}, \Go{ref-7}{Encyclopedia of Mathematics}}
\TermRow{28}{Functionalungleichung}{functional inequality}{in common use}
\TermRow{29}{ganze algebraische Zahl}{algebraic integer}{\Go{ref-7}{Encyclopedia of Mathematics}, \Go{ref-1}{Reid}}
\TermRow{30}{ganzzahlige Substitution}{integral substitution}{in common use}
\TermRow{31}{Gattungsbereich}{genus domain}{our rendering; no established English word was found; Kronecker's word for an algebraic number field}
\TermRow{32}{Gitterpunkt}{lattice point}{\Go{ref-7}{Encyclopedia of Mathematics}, \Go{ref-1}{Reid}}
\TermRow{33}{gleichmässig stetig}{uniformly continuous}{in common use}
\TermRow{34}{grösste untere, kleinste obere Grenze}{greatest lower, least upper bound}{in common use}
\TermRow{35}{Grundzahl (eines Gattungsbereichs)}{fundamental number}{the discriminant of the field}
\TermRow{36}{Häufungsstelle}{point of accumulation}{in common use}
\TermRow{37}{Hauptform der Gleichung}{principal form of the equation}{our rendering; no established English word was found}
\TermRow{38}{Heben, Senken der Seiten}{raising, lowering the sides}{our rendering; no established English word was found}
\TermRow{39}{Hülfssatz}{lemma}{in common use}
\TermRow{40}{Index}{index}{\Go{ref-1}{Reid}}
\TermRow{41}{in ihren inneren Punkten (durchweg) verschieden}{(entirely) distinct in their interior points}{our rendering; no established English word was found}
\TermRow{42}{innerer Punkt}{interior point}{\Go{ref-7}{Encyclopedia of Mathematics}, \Go{ref-5}{Whittaker--Watson}}
\TermRow{43}{inwendiger Punkt}{internal point}{our rendering; no established English word was found; interior within the plane in which a set lies}
\TermRow{44}{Kette}{chain}{our rendering; no established English word was found; of the extreme parallelograms, and of the substitutions that belong to them}
\TermRow{45}{Kettenbruch}{continued fraction}{\Go{ref-7}{Encyclopedia of Mathematics}, \Go{ref-1}{Reid}}
\TermRow{46}{kleinstes System von Strahldistanzen}{smallest system of radial distances}{our rendering; no established English word was found}
\TermRow{47}{kleinste Strahldistanz im Zahlengitter}{smallest radial distance in the number lattice}{our rendering; no established English word was found}
\TermRow{48}{kritische Primzahl}{critical prime number}{our rendering; no established English word was found}
\TermRow{49}{lineare Form}{linear form}{\Go{ref-7}{Encyclopedia of Mathematics}, \Go{ref-1}{Reid}}
\TermRow{50}{Liniensystem}{system of lines}{in common use}
\TermRow{51}{lückenlos}{without gaps}{\Go{ref-9}{Laugel}}
\TermRow{52}{Mannigfaltigkeit}{manifold}{in common use}
\TermRow{53}{mit lauter positiven Integrationsrichtungen}{with all directions of integration positive}{our rendering; no established English word was found}
\TermRow{54}{Näherungsbruch}{convergent}{\Go{ref-8}{Mathews 1911}, \Go{ref-7}{Encyclopedia of Mathematics}}
\TermRow{55}{nirgends concave Fläche}{nowhere concave surface}{\Go{ref-9}{Laugel}}
\TermRow{56}{nirgends concaver Körper}{nowhere concave body}{\Go{ref-9}{Laugel}; what is now called a convex body; Minkowski keeps “convex” for something stronger}
\TermRow{57}{Norm}{norm}{\Go{ref-1}{Reid}, \Go{ref-8}{Mathews 1911}}
\TermRow{58}{normaler Kettenbruch}{normal continued fraction}{our rendering; no established English word was found}
\TermRow{59}{Nullpunkt}{origin}{\Go{ref-1}{Reid}, \Go{ref-2}{Smith}}
\TermRow{60}{Oekonomie der kleinsten Strahldistanzen}{economy of the smallest radial distances}{our rendering; no established English word was found}
\TermRow{61}{Ordnung einer Mannigfaltigkeit}{order of a manifold}{our rendering; no established English word was found; the number of its dimensions}
\TermRow{62}{Ordnung im Gattungsbereiche}{order in the genus domain}{in common use}
\TermRow{63}{Oval}{oval}{\Go{ref-7}{Encyclopedia of Mathematics}}
\TermRow{64}{Punktmenge}{set of points}{\Go{ref-4}{Goursat I}}
\TermRow{65}{quadratische Form}{quadratic form}{\Go{ref-7}{Encyclopedia of Mathematics}, \Go{ref-8}{Mathews 1911}}
\TermRow{66}{Randpartie}{rim piece}{our rendering; no established English word was found}
\TermRow{67}{rationale ganze Zahl}{rational integer}{\Go{ref-7}{Encyclopedia of Mathematics}, \Go{ref-1}{Reid}}
\TermRow{68}{reducirt}{reduced}{\Go{ref-7}{Encyclopedia of Mathematics}, \Go{ref-8}{Mathews 1911}}
\TermRow{69}{Reduction des Zahlengitters in Bezug auf ...}{reduction of the number lattice with respect to ...}{our rendering; no established English word was found}
\TermRow{70}{relative Coordinaten in Bezug auf a}{relative coordinates with respect to a}{in common use}
\TermRow{71}{Restbereich}{residue region}{our rendering; no established English word was found; its translates by the lattice points fill the space without gaps and without overlapping}
\TermRow{72}{Richtungen kleinster Strahldistanz}{directions of smallest radial distance}{our rendering; no established English word was found}
\TermRow{73}{Seitenwand}{side wall}{our rendering; no established English word was found}
\TermRow{74}{Spanne}{span}{our rendering; no established English word was found; the greatest of the absolute differences of the coordinates}
\TermRow{75}{Strahldistanz}{radial distance}{\Go{ref-9}{Laugel}; $S(\mathfrak{ab})$ is taken from $\mathfrak{a}$ to $\mathfrak{b}$ and need not equal $S(\mathfrak{ba})$; now a distance function or gauge function}
\TermRow{76}{Strahlenkörper von $\mathfrak{c}$ aus}{star body about $\mathfrak{c}$}{\Go{ref-7}{Encyclopedia of Mathematics}}
\TermRow{77}{Stufe im Zahlengitter}{step in the number lattice}{our rendering; no established English word was found; the bodies of half the smallest radial distance around the lattice points}
\TermRow{78}{Stufen grössten Volumens}{steps of greatest volume}{our rendering; no established English word was found}
\TermRow{79}{Stufe um einen Gitterpunkt}{step around a lattice point}{our rendering; no established English word was found}
\TermRow{80}{Stützebene}{supporting plane}{\Go{ref-7}{Encyclopedia of Mathematics}}
\TermRow{81}{Theilmenge}{subset}{in common use}
\TermRow{82}{Theilnenner}{partial denominator}{\Go{ref-3}{Dickson}; now: partial quotient}
\TermRow{83}{überall convex}{everywhere convex}{our rendering; no established English word was found; no three points of the surface lie in a straight line; now: strictly convex}
\TermRow{84}{umkehrbar}{invertible}{in common use}
\TermRow{85}{unabhängige Richtungen}{independent directions}{in common use}
\TermRow{86}{untere, obere Grenze}{lower, upper bound}{\Go{ref-6}{Titchmarsh}}
\TermRow{87}{vollkommen periodisch}{completely periodic}{our rendering; no established English word was found}
\TermRow{88}{vollständiges System}{complete system}{in common use}
\TermRow{89}{Wand (eines Körpers)}{wall (of a body)}{\Go{ref-9}{Laugel}}
\TermRow{90}{wechselseitig}{reversible}{\Go{ref-9}{Laugel}; $S(\mathfrak{ba}) = S(\mathfrak{ab})$; Laugel has “réversibles”}
\TermRow{91}{wesentliche Stützebene}{essential supporting plane}{our rendering; no established English word was found}
\TermRow{92}{wesentlich verschieden}{essentially different}{in common use}
\TermRow{93}{wirkliche Lösung}{actual solution}{our rendering; no established English word was found; any solution except $0, \ldots 0$}
\TermRow{94}{Würfelnetz, Netz}{net of cubes, net}{our rendering; no established English word was found}
\TermRow{95}{$\xi$-Profil}{$\xi$-profile}{our rendering; no established English word was found}
\TermRow{96}{$\xi$-Seite}{$\xi$-side}{our rendering; no established English word was found}
\TermRow{97}{Zahlengitter}{number lattice}{\Go{ref-9}{Laugel}; the points with integral coordinates}
\TermRow{98}{Zelle}{cell}{our rendering; no established English word was found; it has $n+1$ vertices; now: simplex}
\clearpage\Drop{symbols}{0}{Notation}
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Notation}
\noindent Both texts keep Minkowski's notation. The entries below explain the signs that recur, and those that are now written in another way. The links on the right open the printed page on which a sign is introduced.\par
\Subhead{Conventions of this edition}
\noindent The book is divided into 57 numbered sections, and a bare number with a full stop in the text, as in “by 20.”, means one of them; “26. II.” is part II of Section 26. These references are links. The numbers of the formulas start again in every section; they stand on the right here and on the left in the print. A number in parentheses, as in “from (3) it follows”, leads to the formula. The footnotes are numbered through each section; the print marks them with asterisks. What the print stresses by spaced letters, whole theorems among them, stands in italics. Names of persons, also spaced in the print, stand in ordinary type. A small circle marks a \Go{misprints}{misprint}. In the English it appears only where the misprint can be seen there.\par
\Subhead{Points and coordinates}
\Sym{1}{\(x_1, \ldots x_n\)}{A system of \(n\) real numbers. It is what the book calls a point; \(n\) stays arbitrary almost everywhere. There is no comma after the dots.}
\Sym{1}{\(\mathfrak{a}, \mathfrak{b}, \ldots\)}{Points. The coordinates of \(\mathfrak{a}\) are \(a_1, \ldots a_n\).}
\Sym{3}{\(\mathfrak{o}\)}{The origin.}
\Sym{11}{\(\alpha\mathfrak{a} + \cdots = \cdots + \varkappa\mathfrak{k}\)}{A calculation with points. It stands for \(n\) equations, one for each coordinate; the sums of the factors on the two sides are equal.}
\Sym{2}{\(\operatorname{abs} a\)}{The absolute value, now \(|a|\). In this book \(|a_{hk}|\) is a determinant.}
\Sym{4}{\(a \gtrless 0\)}{\(a\) is different from zero, now \(a \neq 0\).}
\Subhead{Distances and bodies}
\Sym{1}{\(S(\mathfrak{a}\mathfrak{b})\)}{The radial distance from \(\mathfrak{a}\) to \(\mathfrak{b}\). It depends only on the differences of the coordinates and grows in proportion to them. \(S(\mathfrak{a}\mathfrak{b})\) and \(S(\mathfrak{b}\mathfrak{a})\) may differ.}
\Sym{2}{\(E(\mathfrak{a}\mathfrak{b})\)}{The span: the greatest of the absolute values of the differences \(b_h - a_h\).}
\Sym{3}{\(\mathfrak{W}\)}{The points whose span from \(\mathfrak{o}\) is 1, that is, the surface of a cube.}
\Sym{4}{\(G\)}{An upper bound for the distance coefficients: \(S(\mathfrak{a}\mathfrak{b}) \leq G\,E(\mathfrak{a}\mathfrak{b})\).}
\Sym{9}{\(g\)}{A positive lower bound for them: \(g\,E(\mathfrak{a}\mathfrak{b}) \leq S(\mathfrak{a}\mathfrak{b})\).}
\Sym{71}{\(J\)}{The volume of the gauge body \(S(\mathfrak{o}\mathfrak{x}) \leq 1\).}
\Subhead{The number lattice}
\Sym{74}{\(M\)}{The smallest radial distance in the number lattice, that is, between two different points with integral coordinates. Minkowski's theorem is \(M^n J \leq 2^n\).}
\Sym{82}{\(\frac{1}{2}\mathsf{M}\)}{The greatest value that the distance of a point from the nearest lattice point can take. The upright \(\mathsf{M}\) is not to be mixed up with \(M\).}
\Sym{177}{\(M_1, \ldots M_\lambda\)}{The smallest radial distance, then the smallest one that leads out of the manifold of the points already found, and so on.}
\Sym{178}{\(S_1, \ldots S_n\)}{The smallest system of independently directed radial distances. These are now called the successive minima.}
\Sym{122}{\(\gamma_n\)}{A constant that depends only on \(n\): a positive quadratic form with determinant \(D\) takes a value \(< \gamma_n D^{\frac{1}{n}}\) for some integers, not all zero.}
\Subhead{Linear forms and algebraic numbers}
\Sym{125}{\(\operatorname{Nm} B(\theta)\)}{The norm: the product of the conjugate numbers \(B(\theta_1), \ldots B(\theta_n)\).}
\Sym{129}{\(D\)}{The fundamental number of the field, now its discriminant: of all discriminants of \(n\) of its integers the one with the smallest absolute value, zero left out.}
\Sym{113}{\(r,\ s\)}{The number of the linear forms with real coefficients and of the pairs of forms with conjugate imaginary coefficients; \(r + 2s = n\).}
\Subhead{Parallelograms and continued fractions}
\Sym{147}{\(\{\lambda, \mu\}\)}{The parallelogram \(-\lambda \leq \xi \leq \lambda\), \(-\mu \leq \eta \leq \mu\).}
\Sym{159}{\((g, g', g'', \ldots)\)}{The continued fraction \(g + \frac{1}{g' + \cdots}\).}
\Subhead{Substitutions}
\Sym{184}{\(AB\)}{The substitution that comes from replacing the variables first by \(A\) and the new variables then by \(B\). \(O\) is the identical substitution.}
\Sym{184}{\(\bar{A}\)}{The matrix \(A\) with rows and columns interchanged, now \(A^{T}\).}
\Sym{185}{\(\|b_{hk}\|\)}{The square array, or matrix, of the \(n^2\) quantities \(b_{hk}\).}

\clearpage\Drop{sources}{0}{Works cited in the glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 3}{Works cited in the glossary}
\noindent The numbers after each work lead back to the glossary entries that name it.\par\medskip
\GRef{1}{Legh Wilber Reid, \emph{The Elements of the Theory of Algebraic Numbers}. New York: Macmillan, 1910.}{\Go{g-5}{5}, \Go{g-12}{12}, \Go{g-17}{17}, \Go{g-20}{20}, \Go{g-29}{29}, \Go{g-32}{32}, \Go{g-40}{40}, \Go{g-45}{45}, \Go{g-49}{49}, \Go{g-57}{57}, \Go{g-59}{59}, \Go{g-67}{67}}
\GRef{2}{Henry John Stephen Smith, \emph{Report on the Theory of Numbers} (1859--1865), in his \emph{Collected Mathematical Papers}, vol.~I. Oxford: Clarendon Press, 1894.}{\Go{g-1}{1}, \Go{g-59}{59}}
\GRef{3}{Leonard Eugene Dickson, \emph{History of the Theory of Numbers}, vol.~I. Washington: Carnegie Institution, 1919.}{\Go{g-82}{82}}
\GRef{4}{Édouard Goursat, \emph{A Course in Mathematical Analysis}, vol.~I, translated by Earle Raymond Hedrick. Boston: Ginn, 1904.}{\Go{g-64}{64}}
\GRef{5}{Edmund Taylor Whittaker and George Neville Watson, \emph{A Course of Modern Analysis}, third edition. Cambridge: University Press, 1920.}{\Go{g-8}{8}, \Go{g-42}{42}}
\GRef{6}{Edward Charles Titchmarsh, \emph{The Zeta-Function of Riemann}. Cambridge: University Press, 1930.}{\Go{g-27}{27}, \Go{g-86}{86}}
\GRef{7}{\emph{Encyclopedia of Mathematics}. Springer and European Mathematical Society; consulted in December 2026.\enspace\href{https://encyclopediaofmath.org}{\sffamily\footnotesize [Online]}}{\Go{g-1}{1}, \Go{g-5}{5}, \Go{g-8}{8}, \Go{g-12}{12}, \Go{g-17}{17}, \Go{g-21}{21}, \Go{g-27}{27}, \Go{g-29}{29}, \Go{g-32}{32}, \Go{g-42}{42}, \Go{g-45}{45}, \Go{g-49}{49}, \Go{g-54}{54}, \Go{g-63}{63}, \Go{g-65}{65}, \Go{g-67}{67}, \Go{g-68}{68}, \Go{g-76}{76}, \Go{g-80}{80}}
\GRef{8}{George Ballard Mathews, “Number”, in \emph{The Encyclopædia Britannica}, eleventh edition, vol.~XIX. Cambridge: University Press, 1911.\enspace\href{https://en.wikisource.org/wiki/1911_Encyclop\%C3\%A6dia_Britannica/Number}{\sffamily\footnotesize [Online]}}{\Go{g-20}{20}, \Go{g-21}{21}, \Go{g-54}{54}, \Go{g-57}{57}, \Go{g-65}{65}, \Go{g-68}{68}}
\GRef{9}{Hermann Minkowski, \emph{Sur les propriétés des nombres entiers qui sont dérivées de l'intuition de l'espace}, translated into French by L.~Laugel. Nouvelles annales de mathématiques (3)~15 (1896), 393--403.\enspace\href{https://www.numdam.org/item/NAM_1896_3_15__393_0/}{\sffamily\footnotesize [Online]}}{\Go{g-3}{3}, \Go{g-4}{4}, \Go{g-22}{22}, \Go{g-51}{51}, \Go{g-55}{55}, \Go{g-56}{56}, \Go{g-75}{75}, \Go{g-89}{89}, \Go{g-90}{90}, \Go{g-97}{97}}
\GRef{10}{Carl Ludwig Siegel, \emph{Lectures on the Geometry of Numbers}, prepared for print by Komaravolu Chandrasekharan. Berlin: Springer, 1989.}{\Go{g-3}{3}, \Go{g-4}{4}}
\clearpage\Drop{misprints}{0}{Misprints of the print}\Banner{EDITORIAL APPENDIX \quad / \quad 4}{Misprints of the print}
\noindent The German text follows the print, misprints included. A small circle in the text marks a misprint and leads to this list, which gives the page of the print, its reading and the reading that is meant. The English translation has the corrected reading.\par\par\medskip
\MisHead
\Mis{1}{3}{welch den}{welche den}{}
\Mis{2}{8}{$S(\mathfrak{o}\mathfrak{x}_\Omega)$}{$S(\mathfrak{o}\mathfrak{x})$}{the inequality is asserted for every point $\mathfrak{x}$}
\Mis{3}{12}{$S(\mathfrak{o}\mathfrak{v}) > 1$}{$S(\mathfrak{o}\mathfrak{w}) > 1$}{by the two displays before it}
\Mis{4}{30}{$\frac{y_k}{q_k} > 0$}{$\frac{y_k}{q_k} \geq 0$}{the bar of the sign is missing}
\Mis{5}{30}{$\frac{y_h}{q_h} < \frac{y_k}{q_k}$}{$\frac{y_h}{q_h} \leq \frac{y_k}{q_k}$}{the bar of the sign is missing}
\Mis{6}{37}{durch $\mathfrak{b}$ gelegten}{durch $\mathfrak{b}'$ gelegten}{}
\Mis{7}{46}{$> \gamma_0$}{$\geq \gamma_0$}{the interval as it was introduced above}
\Mis{8}{48}{$> \sigma$}{$< \sigma$}{}
\Mis{9}{62}{24. (9)}{25. (9)}{}
\Mis{10}{66}{$\operatorname{abs} a_{hm} < \operatorname{abs} a_{km}$}{$\operatorname{abs} a_{hm} \leq \operatorname{abs} a_{km}$}{the bar of the sign is missing}
\Mis{11}{67}{$< \left(\frac{2\Omega}{b_{11}} + 1\right)$}{$\leq \left(\frac{2\Omega}{b_{11}} + 1\right)$}{the bar of the sign is missing}
\Mis{12}{70}{$0 \leq z_1 < 1, \ldots \quad 0 < z_n \leq 1$}{$0 \leq z_1 \leq 1, \ldots \quad 0 \leq z_n \leq 1$}{the bar of the sign is missing}
\Mis{13}{71}{Volumen \dots{} Ferner}{Volumen \dots{}. Ferner}{}
\Mis{14}{73}{unter $S(\mathfrak{a}\mathfrak{b})$}{unter $E(\mathfrak{a}\mathfrak{b})$}{the span is $E$}
\Mis{15}{74}{$< \frac{G}{ng}$}{$\leq \frac{G}{ng}$}{the bar of the sign is missing}
\Mis{16}{75}{ein beliebige}{eine beliebige}{}
\Mis{17}{75}{$M<\frac{G}{n}$}{$M\leq\frac{G}{n}$}{the bar of the sign is missing}
\Mis{18}{75}{$S(\mathfrak{o}\mathfrak{x})<1$}{$S(\mathfrak{o}\mathfrak{x})\leq 1$}{the bar of the sign is missing}
\Mis{19}{75}{$\begin{matrix}1+\frac{G}{ng\Omega}\\ 1+\frac{1}{\Omega}\end{matrix}$}{$\frac{1+\frac{G}{ng\Omega}}{1+\frac{1}{\Omega}}$}{the fraction line is missing}
\Mis{20}{76}{$\left(\frac{M}{2}\right) J$}{$\left(\frac{M}{2}\right)^n J$}{}
\Mis{21}{78}{vorstellen derselbe}{vorstellen; derselbe}{}
\Mis{22}{78}{$p<2$}{$p>2$}{}
\Mis{23}{82}{$> \frac{M}{2}$}{$\geq \frac{M}{2}$}{the bar of the sign is missing}
\Mis{24}{83}{der Aichkörpers}{des Aichkörpers}{}
\Mis{25}{84}{Bunkten}{Punkten}{}
\Mis{26}{92}{$\frac{2G}{n}$}{$\frac{2G}{ng}$}{since $S(\mathfrak{o}\mathfrak{x}) \geq g\,E(\mathfrak{o}\mathfrak{x})$}
\Mis{27}{92}{Coordinaten on}{Coordinaten von}{}
\Mis{28}{98}{$\Eta_2 - \Xi > 0$}{$\Eta_2 - \Xi \geq 0$}{the bar of the sign is missing}
\Mis{29}{106}{$-1 < \xi_1 \leq 1$}{$-1 \leq \xi_1 \leq 1$}{the bar of the sign is missing}
\Mis{30}{107}{$x_2 = x_2'' - x_2$}{$x_2 = x_2'' - x_2'$}{}
\Mis{31}{110}{$\operatorname{abs} u_{n-1} + \operatorname{abs} u_n < 1$}{$\operatorname{abs} u_{n-1} + \operatorname{abs} u_n \leq 1$}{the bar of the sign is missing}
\Mis{32}{129}{Distriminante}{Discriminante}{}
\Mis{33}{129}{$\operatorname{Nm} f'(\theta))$}{$\operatorname{Nm} f'(\theta))$)}{the parenthesis before “also z. B.” is not closed}
\Mis{34}{131}{$= \pm \operatorname{abs} D^{\frac{1}{2}}$}{$= \pm \operatorname{abs} D^{\frac{1}{2}}$.}{}
\Mis{35}{136}{$\frac{Q(\theta_h) = P(\theta_h)}{2}$}{$\frac{Q(\theta_h) - P(\theta_h)}{2}$}{}
\Mis{36}{140}{$< \alpha u + \beta''$}{$< \alpha u + \beta''$.}{}
\Mis{37}{144}{$w_{r+1}^{(0)}$}{$w_{r+s}^{(0)}$}{}
\Mis{38}{146}{$0 \leq f_1 < F$}{$0 \leq f_1 < F_1$}{}
\Mis{39}{148}{$lm > 1$}{$lm \geq 1$}{the bar of the sign is missing}
\Mis{40}{149}{gilt von $\left\{\frac{1}{m}, m\right\}$}{gilt von $\left\{\frac{1}{m}, m\right\}$.}{}
\Mis{41}{154}{$\{\lambda'\ \mu\}$}{$\{\lambda', \mu\}$}{}
\Mis{42}{159}{$g^{(h)} > 2$}{$g^{(h)} \geq 2$}{the bar of the sign is missing}
\Mis{43}{160}{$r^{(k)}$. $s^{(k)}$}{$r^{(k)}$, $s^{(k)}$}{}
\Mis{44}{160}{abnehmenden zunimmt}{abnehmendem zunimmt}{}
\Mis{45}{160}{das die Näherungsbrüche}{dass die Näherungsbrüche}{}
\Mis{46}{160}{$g^{(k+1)} > 2$}{$g^{(k+1)} \geq 2$}{the bar of the sign is missing}
\Mis{47}{162}{Zuhlen}{Zahlen}{}
\Mis{48}{165}{\Big|}{(nothing)}{one line too many after the third array}
\Mis{49}{166}{$f$ äquivalente Form}{$f$ äquivalente reducirte Form}{the substitutions of the chain lead to reduced forms only}
\Mis{50}{168}{verausgesetzt}{vorausgesetzt}{}
\Mis{51}{173}{$0 < v_1 \leq 1, \ldots 0 < v_n \leq 1$}{$0 \leq v_1 \leq 1, \ldots 0 \leq v_n \leq 1$}{the bar of the sign is missing}
\Mis{52}{174}{sämmtlich $< 1$}{sämmtlich $\leq 1$}{the bar of the sign is missing}
\Mis{53}{177}{$< \frac{G}{n}$}{$\leq \frac{G}{n}$}{the bar of the sign is missing}
\Mis{54}{181}{$T_1(\mathfrak{o}\mathfrak{x}) < 1$}{$T_1(\mathfrak{o}\mathfrak{x}) \leq 1$}{the bar of the sign is missing}
\Mis{55}{181}{$w < (2^{n+1} - 2)^n$}{$w \leq (2^{n+1} - 2)^n$}{the bar of the sign is missing}
\Mis{56}{184}{Formen \dots{} Eine}{Formen \dots{}. Eine}{}
\Mis{57}{184}{mit $A$ bezeichnet}{mit $\bar{A}$ bezeichnet}{}
\Mis{58}{184}{$BfB = f$}{$\bar{B}fB = f$}{}
\Mis{59}{184}{$+ 1$}{$\pm 1$}{}
\Mis{60}{184}{$f < 1$}{$f \leq 1$}{the bar of the sign is missing}
\Mis{61}{190}{$S_1 < \cdots \leq S_n$}{$S_1 \leq \cdots \leq S_n$}{the bar of the sign is missing}
\Mis{62}{192}{$M_1^n J < 2^n$}{$M_1^n J \leq 2^n$}{the bar of the sign is missing}
\Mis{63}{195}{$\begin{vmatrix} 1 0 \\ -1 -1 \end{vmatrix}$}{$\begin{vmatrix} 1 0 \\ -1 -1 \end{vmatrix}$.}{}
\Mis{64}{195}{$\frac{u_2}{S_2}$}{$\frac{v_2}{S_2}$}{}
\Mis{65}{196}{$a_{11} a_{22} < \frac{4}{3} D$}{$a_{11} a_{22} \leq \frac{4}{3} D$}{the bar of the sign is missing}
\Mis{66}{197}{$> \frac{\eta_1^2 + \cdots + \eta_k^2}{S_k^2}$}{$\geq \frac{\eta_1^2 + \cdots + \eta_k^2}{S_k^2}$}{the bar of the sign is missing}
\Mis{67}{204}{$\varphi(\mathfrak{f}', \mathfrak{f}'') > \psi(\mathfrak{f}'')$}{$\varphi(\mathfrak{f}', \mathfrak{f}'') \geq \psi(\mathfrak{f}'')$}{the bar of the sign is missing}
\Mis{68}{205}{$j''\delta^{n-m} < U''$}{$j''\delta^{n-m} \leq U''$}{the bar of the sign is missing}
\Mis{69}{206}{$\mathfrak{N}''$}{$\mathfrak{N}'$}{three times; the cubes counted here belong to $\mathfrak{N}'$}
\Mis{70}{208}{$\mathfrak{c}$}{$\mathfrak{c}'$}{}
\Mis{71}{209}{$\sqrt[m]{J'(\mathfrak{t}'')} > t$}{$\sqrt[m]{J'(\mathfrak{t}'')} \geq t$}{the bar of the sign is missing}
\Mis{72}{211}{in $\mathfrak{K}''$}{in $\mathfrak{K}''$.}{}
\Mis{73}{211}{$< j'' \delta^{n-m} J'(\mathfrak{o}'')$}{$\leq j'' \delta^{n-m} J'(\mathfrak{o}'')$}{the bar of the sign is missing}
\Mis{74}{220}{$1 \leq \pi < \chi$}{$1 \leq \pi \leq \chi$}{the bar of the sign is missing}
\Mis{75}{221}{$\Pi > t^n X$}{$\Pi \geq t^n X$}{the bar of the sign is missing}
\Mis{76}{221}{$S(\mathfrak{a}\mathfrak{b}) > S(\mathfrak{a}\mathfrak{b})$}{$S(\mathfrak{a}\mathfrak{b}) \geq S(\mathfrak{a}\mathfrak{b})$}{the bar of the sign is missing}
\Mis{77}{221}{$S(\mathfrak{j}\mathfrak{l}) > 1$}{$S(\mathfrak{j}\mathfrak{l}) \geq 1$}{the bar of the sign is missing}
\Mis{78}{221}{$S(\mathfrak{k}\mathfrak{x}) < \vartheta$}{$S(\mathfrak{k}\mathfrak{x}) \leq \vartheta$}{the bar of the sign is missing}
\Mis{79}{221}{$S(\mathfrak{k}\mathfrak{l}) < {\cdot}S(\mathfrak{k}\mathfrak{l})$}{$S(\mathfrak{k}\mathfrak{l}) \leq {\cdot}S(\mathfrak{k}\mathfrak{l})$}{the bar of the sign is missing}
\Mis{80}{221}{$S(\mathfrak{g}\mathfrak{x}) < 1$}{$S(\mathfrak{g}\mathfrak{x}) \leq 1$}{the bar of the sign is missing}
\Mis{81}{222}{$S(\mathfrak{k}\mathfrak{x}) < \vartheta$}{$S(\mathfrak{k}\mathfrak{x}) \leq \vartheta$}{the bar of the sign is missing}
\Mis{82}{222}{$S(\mathfrak{j}\mathfrak{x}) < \vartheta$}{$S(\mathfrak{j}\mathfrak{x}) \leq \vartheta$}{the bar of the sign is missing}
\Mis{83}{222}{$E(\mathfrak{o}\mathfrak{x}) < \frac{1}{2}$}{$E(\mathfrak{o}\mathfrak{x}) \leq \frac{1}{2}$}{bars; likewise in the next line}
\Mis{84}{223}{$\Pi > \omega P$}{$\Pi \geq \omega P$}{the bar of the sign is missing}
\Mis{85}{224}{$E(\mathfrak{o}\mathfrak{x}) < \frac{1}{2}$}{$E(\mathfrak{o}\mathfrak{x}) \leq \frac{1}{2}$}{the bar of the sign is missing}
\Mis{86}{230}{mit $\mathfrak{P}_\varkappa(\mathfrak{j})$}{mit ${}^{\bullet}\mathfrak{P}_\varkappa(\mathfrak{j})$}{the dot is missing}
\Mis{87}{235}{$J'' < 2^{n-m}$}{$J'' \leq 2^{n-m}$}{the bar of the sign is missing}
\Mis{88}{241}{$\Psi(\beta_1) = \Phi(\alpha_0)$}{$\Psi(\beta_0) = \Phi(\alpha_0)$}{}
\Mis{89}{241}{$= 0$ Man}{$= 0$. Man}{}
\Mis{90}{242}{$(\xi, \tilde{\alpha}) \geq$}{$(\xi, \tilde{\alpha}_0) \geq$}{}
\Mis{91}{243}{$\frac{\Phi(\alpha_1) - \Phi(\alpha_0)}{\tilde{\alpha}_1 - \tilde{\alpha}_0}$}{$\frac{\Phi(\alpha_1) - \Phi(\tilde{\alpha}_0)}{\alpha_1 - \tilde{\alpha}_0}$}{the first tilde has slipped from the numerator into the denominator}
\Mis{92}{243}{$v \leq \varkappa$}{$\zeta \leq \varkappa$}{}
\Mis{93}{243}{(s. (8))}{(s. 8.)}{section 8 is meant}
\Mis{94}{250}{nimmt auf}{nimmt auch}{}
\Mis{95}{250}{$B''\eta(\sigma))$}{$B''(\eta(\sigma))$}{}
\Mis{96}{250}{angenommen Dann}{angenommen. Dann}{}
\Mis{97}{250}{$\frac{\partial f}{\partial w} = \left(\frac{V + W}{v + w}\right)^{\frac{n-2}{n-1}} - \left(\frac{W}{w}\right)^{\frac{n-2}{n-1}}$}{$\frac{\partial f}{\partial w} = \frac{1}{n-1}\left[\left(\frac{V + W}{v + w}\right)^{\frac{n-2}{n-1}} - \left(\frac{W}{w}\right)^{\frac{n-2}{n-1}}\right]$}{the factor does not change the sign}
\clearpage\Drop{edition}{0}{Text, sources and credits}\Banner{EDITORIAL APPENDIX \quad / \quad 5}{Text, sources and credits}
\noindent This edition contains Hermann Minkowski's \emph{Geometrie der Zahlen} as B.~G.~Teubner published it in Leipzig and Berlin in 1910, with the publisher's notice of 1893, the announcement of 1896 and the dedication to Charles Hermite on his seventieth birthday. The first part, pp.~1--240, had come out in 1896. The last sheet was found complete among Minkowski's papers, and David Hilbert and Andreas Speiser published it after his death. Their short foreword and their list of the signs and words of the book, pp.~255--256, are left out, because Speiser died in 1970 and his share is still protected in the European Union. The \Go{glossary}{glossary} and the \Go{symbols}{notation guide} of this reader take the place of that list. The table of contents is replaced by the \Go{list-1}{contents} of this reader.

\Subhead{Reading the text}
\noindent The contents give the page of each section in both languages. The letters at the head of a page open the same section in the other language. The numbers in the outer margin are the page numbers of the print. Each opens the corresponding page in the other language. References to formulas and sections are links.\par

\Subhead{The printed text}
\noindent The German text was transcribed from \href{https://archive.org/details/geometriederzahl00minkrich}{the scan of a copy in the University of California}. Every page was read twice, independently, by two models, and a program compared the two readings. The kinds of difference were looked at again on enlarged pictures of the print: every place of a rare kind, samples of a frequent one. A program also compared all signs of inequality with the pictures, and the doubtful ones were looked at. At the end 64 pages of the four books that were prepared together, the front matter and pages taken at random, were read a third time beside the print. That reading found all 64 changes that had been made on purpose and, in the text itself, no wrong word, letter or sign, only six stressed words that were not marked. A program then measured how every word is set, to find others. In this book there were 25. In the part printed in 1896 the bar under many signs is worn away. Where the print shows \(<\) and \(\leq\) is meant, the place is in the list of misprints. Doubtful places were also looked at in \href{https://archive.org/details/geometriederzahl00minkuoft}{the copy of the University of Toronto}. Misprints that were noticed are kept and \Go{misprints}{listed}, each after a look at a second copy of the book; there are certainly more. The text is also left as it stands on p.~145, where the last of the three examples, \(\theta^4 = -D\), needs \(D \neq 4k^4\) as well, because \(x^4 + 4k^4 = (x^2 + 2kx + 2k^2)(x^2 - 2kx + 2k^2)\). The spelling is that of the print. What the print stresses by spaced letters stands in italics here, except the names of persons. A few small words that stand unspaced inside a spaced statement are set like the rest of it.\par\smallskip
\noindent The English text is an AI translation of the whole book. The displayed formulas were carried over from the German by a program, which also compared the formulas inside the sentences with the original. All of the English was read beside the German.\par

\Subhead{Transcription, translation and editing}
\begingroup\small
\noindent In December 2026 Anthropic Claude Opus 5.6 at effort low made the first reading of the print and Claude Haiku 5.5 at effort high the second (Message Batches API). Claude Opus 5.6 at effort low judged the places where they differed, and at effort max looked at the open ones on the scan, typed the front matter and corrected the text. OpenAI GPT-6.2 Sol at reasoning effort max translated the book (Batch API), with a description of Minkowski's way of writing. Claude Opus 5.6 at effort high read the English beside the German and found 281 of 300 changes that had been made on purpose in the four books. The same model at the same setting read the pages for the third time. Claude Opus 5.6 at effort max wrote the text on Minkowski's way of writing, judged the findings, corrected the translation and made the glossary, the notation guide and the reader.\par\smallskip
\noindent Hermann Minkowski died in 1909. What this edition contains of the book appeared in 1896 and 1910. It is in the public domain in the European Union and in the United States. The project dedicates its rights in the transcription, the translation, the corrections, the editing and the typesetting to \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}. The works cited in the glossary keep their own terms.\par\endgroup

\end{document}